\documentclass[11pt,oneside,openany]{book}
\usepackage[paperwidth=7.4in,paperheight=10.4in,margin=.75in,headheight=20pt]{geometry}
\usepackage[LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[latin,german,ngerman,english]{babel}
\usepackage{textalpha}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{tabularx}
\usepackage{graphicx}
\makeatletter\@ifpackageloaded{microtype}{\microtypesetup{expansion=false}}{}\makeatother
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=-1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage]{zref}

\definecolor{EditionBlue}{HTML}{174972}
\hypersetup{linkcolor=EditionBlue,urlcolor=EditionBlue}
\newcommand{\Xplace}[1]{\raisebox{.86\baselineskip}[0pt][0pt]{\hypertarget{#1}{}}}
\newcommand{\Xnumber}[1]{\hyperlink{#1}{\strut\zref[abspage]{#1}}}
\newcommand{\Xpair}[3]{\par\noindent\hbox to\linewidth{\vtop{\hsize=.66\linewidth\raggedright\strut #1\strut\par}\hfil\hbox to.145\linewidth{\hfil\large\Xnumber{#2}}\hbox to.17\linewidth{\hfil\large\Xnumber{#3}}}\par}
\newcommand{\Xhist}[4]{\par\noindent\hbox to\linewidth{%
  \hbox to.074\linewidth{\hfil\if\relax\detokenize{#2}\relax\else\hyperlink{#1}{\strut #2}\fi\enspace}%
  \vtop{\hsize=.807\linewidth\raggedright\parindent=0pt\strut\hyperlink{#1}{#3}\strut\par}%
  \hfil\hyperlink{#1}{\strut #4}}\par}
\newcommand{\Xdivision}[2]{\par\addvspace{.36\baselineskip}\noindent
  \vbox{\hsize=\linewidth\raggedright\strut\hyperlink{#1}{#2}\strut\par}\par\nobreak}

\makeatletter
\newcommand{\Xleafrec}[5]{%
  \@ifundefined{Xmap#1}{\expandafter\gdef\csname Xmap#1\endcsname{}}{}%
  \expandafter\g@addto@macro\csname Xmap#1\endcsname{\Xdraw{#2}{#3}{#4}{#5}}}
\newdimen\Xtop
\newcommand{\Xdraw}[4]{\begingroup
  \Xtop=\dimexpr#1sp-\paperheight-3pt\relax
  \ifdim\Xtop>-52pt\Xtop=-52pt\fi
  \ifnum\pdfstrcmp{#3}{333}=0 \advance\Xtop by-14pt\fi
  \ifdim\Xtop<\dimexpr-\paperheight+55pt\relax\Xtop=\dimexpr-\paperheight+55pt\relax\fi
  \put(0,0){\makebox[0pt][l]{\kern5pt\raisebox{\Xtop}[0pt][0pt]{%
    \hbox to41pt{\hfil\normalfont\sffamily\fontsize{7.5}{10}\selectfont
    \hyperlink{#2-native-#3}{\strut #4}}}}}%
  \ifcsname GPmis-#3\endcsname\put(0,0){\makebox[0pt][l]{\kern5pt\raisebox{\dimexpr\Xtop-9pt\relax}[0pt][0pt]{%
    \hbox to41pt{\hfil\normalfont\sffamily\fontsize{7.5}{10}\selectfont\hyperlink{mis-#3}{\strut M}}}}}\fi
  \endgroup}
\AddToHook{shipout/foreground}{\csname Xmap\number\ReadonlyShipoutCounter\endcsname}
\newcommand{\Xleaf}[4]{%
  \ifhmode\raisebox{.98\baselineskip}[0pt][0pt]{\hypertarget{#1-native-#3}{}}\else\hypertarget{#1-native-#3}{}\fi\zlabel{#1-native-#3}%
  \pdfsavepos
  \begingroup\edef\Xnext{\noexpand\write\noexpand\@auxout{%
    \string\Xleafrec{\noexpand\number\noexpand\ReadonlyShipoutCounter}{\noexpand\the\noexpand\pdflastypos}{#2}{#3}{#4}}}\Xnext\endgroup}
\makeatother
\hypersetup{pdftitle={Carl Friedrich Gauss, Collected Works (Werke), Volume X, Part 2 (1922–1933). Essays by Bachmann, Stäckel, Bolza and Maennchen. AI-transcribed German with English AI translation},pdfauthor={Paul Bachmann, Paul Stäckel, Oskar Bolza, Philipp Maennchen}}
\newcommand{\EdPrefix}{}
\makeatletter\NewCommandCopy\Gauss@pdfbookmark*{\pdfbookmark}[3][0]{\begingroup\def\ {-}\def~{-}\let\protect\@empty\edef\x{\endgroup\noexpand\Gauss@pdfbookmark[#1]{\unexpanded{#2}}{#3}}\x}\makeatother
\makeatletter\newcommand{\GaussNewcommand}{\@ifstar{\Gauss@nc{*}}{\Gauss@nc{}}}\def\Gauss@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother

\makeatletter\@ifpackageloaded{graphicx}{}{\usepackage{graphicx}}\@ifpackageloaded{microtype}{}{\usepackage{microtype}}\@ifpackageloaded{adjustbox}{}{\usepackage{adjustbox}}\@ifpackageloaded{environ}{}{\usepackage{environ}}\makeatother
\providecommand{\addfontfeatures}[1]{\lsstyle}\providecommand{\addfontfeature}[1]{\lsstyle}
\newsavebox{\GaussPageBox}\newlength{\GaussPageRoom}
\newcommand{\GaussFitPage}[1]{\setlength{\GaussPageRoom}{\dimexpr\textheight-2\baselineskip\relax}\sbox{\GaussPageBox}{#1}\ifdim\dimexpr\ht\GaussPageBox+\dp\GaussPageBox\relax>\GaussPageRoom\resizebox*{!}{\GaussPageRoom}{\usebox{\GaussPageBox}}\else\usebox{\GaussPageBox}\fi}
\pdfglyphtounicode{tfm:lmex10/parenleftbig}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightbig}{0029}
\pdfglyphtounicode{tfm:lmex10/bracketleftbig}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightbig}{005D}
\pdfglyphtounicode{tfm:lmex10/braceleftbig}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightbig}{007D}
\pdfglyphtounicode{tfm:lmex10/radicalbig}{221A}
\pdfglyphtounicode{tfm:lmex10/parenleftBig}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightBig}{0029}
\pdfglyphtounicode{tfm:lmex10/bracketleftBig}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightBig}{005D}
\pdfglyphtounicode{tfm:lmex10/braceleftBig}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightBig}{007D}
\pdfglyphtounicode{tfm:lmex10/radicalBig}{221A}
\pdfglyphtounicode{tfm:lmex10/parenleftbigg}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightbigg}{0029}
\pdfglyphtounicode{tfm:lmex10/bracketleftbigg}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightbigg}{005D}
\pdfglyphtounicode{tfm:lmex10/braceleftbigg}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightbigg}{007D}
\pdfglyphtounicode{tfm:lmex10/radicalbigg}{221A}
\pdfglyphtounicode{tfm:lmex10/parenleftBigg}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightBigg}{0029}
\pdfglyphtounicode{tfm:lmex10/bracketleftBigg}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightBigg}{005D}
\pdfglyphtounicode{tfm:lmex10/braceleftBigg}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightBigg}{007D}
\pdfglyphtounicode{tfm:lmex10/radicalBigg}{221A}
\pdfglyphtounicode{tfm:lmex10/summationtext}{2211}
\pdfglyphtounicode{tfm:lmex10/producttext}{220F}
\pdfglyphtounicode{tfm:lmex10/integraltext}{222B}
\pdfglyphtounicode{tfm:lmex10/summationdisplay}{2211}
\pdfglyphtounicode{tfm:lmex10/productdisplay}{220F}
\pdfglyphtounicode{tfm:lmex10/integraldisplay}{222B}
\pdfglyphtounicode{tfm:lmex10/tildewide}{0303}
\pdfglyphtounicode{tfm:lmex10/vextendsingle}{23D0}
\pdfglyphtounicode{tfm:lmex10/vextenddouble}{2016}
\pdfglyphtounicode{tfm:lmex10/radicalbt}{23B7}
\pdfglyphtounicode{tfm:lmex10/radicaltp}{250C}
\pdfglyphtounicode{tfm:lmex10/radicalvertex}{2502}
\pdfglyphtounicode{tfm:lmex10/bracehtipdownleft}{256D}
\pdfglyphtounicode{tfm:lmex10/bracehtipdownright}{256E}
\pdfglyphtounicode{tfm:lmex10/bracehtipupleft}{2570}
\pdfglyphtounicode{tfm:lmex10/bracehtipupright}{256F}

\makeatletter
\newcommand{\GPspot}[1]{\Hy@raisedlink{\hypertarget{#1}{}}}
\newcommand{\GPmarkat}[2]{\GPspot{call-#1}\hyperlink{note-#1}{#2}}
\newcommand{\GPbackat}[2]{\GPspot{note-#1}\hyperlink{call-#1}{#2}}
\newcommand{\GPalsoat}[2]{\hyperlink{note-#1}{#2}}
\newcommand{\GPplainnote}[1]{%
  \let\GPoldmark\@makefnmark
  \def\@makefnmark{\GPbackat{#1}{\GPoldmark}}}
\newcommand{\GPbothways}[1]{%
  \let\GPoldmark\@makefnmark
  \let\GPoldtext\@makefntext
  \def\@makefnmark{\GPmarkat{#1}{\GPoldmark}}%
  \long\def\@makefntext##1{%
    \def\@makefnmark{\GPbackat{#1}{\GPoldmark}}%
    \GPoldtext{##1}}}
\makeatother
\expandafter\def\csname GPmis-14\endcsname{}
\expandafter\def\csname GPmis-18\endcsname{}
\expandafter\def\csname GPmis-31\endcsname{}
\expandafter\def\csname GPmis-34\endcsname{}
\expandafter\def\csname GPmis-42\endcsname{}
\expandafter\def\csname GPmis-45\endcsname{}
\expandafter\def\csname GPmis-46\endcsname{}
\expandafter\def\csname GPmis-48\endcsname{}
\expandafter\def\csname GPmis-49\endcsname{}
\expandafter\def\csname GPmis-53\endcsname{}
\expandafter\def\csname GPmis-55\endcsname{}
\expandafter\def\csname GPmis-59\endcsname{}
\expandafter\def\csname GPmis-61\endcsname{}
\expandafter\def\csname GPmis-65\endcsname{}
\expandafter\def\csname GPmis-69\endcsname{}
\expandafter\def\csname GPmis-334\endcsname{}
\expandafter\def\csname GPmis-335\endcsname{}
\expandafter\def\csname GPmis-350\endcsname{}
\expandafter\def\csname GPmis-359\endcsname{}
\expandafter\def\csname GPmis-361\endcsname{}
\expandafter\def\csname GPmis-371\endcsname{}
\expandafter\def\csname GPmis-374\endcsname{}
\expandafter\def\csname GPmis-375\endcsname{}
\expandafter\def\csname GPmis-378\endcsname{}
\expandafter\def\csname GPmis-384\endcsname{}
\expandafter\def\csname GPmis-397\endcsname{}
\expandafter\def\csname GPmis-398b\endcsname{}
\expandafter\def\csname GPmis-409a\endcsname{}
\expandafter\def\csname GPmis-411\endcsname{}
\expandafter\def\csname GPmis-421\endcsname{}
\expandafter\def\csname GPmis-430\endcsname{}
\expandafter\def\csname GPmis-431\endcsname{}
\expandafter\def\csname GPmis-435\endcsname{}
\expandafter\def\csname GPmis-436\endcsname{}
\expandafter\def\csname GPmis-437a\endcsname{}
\expandafter\def\csname GPmis-439\endcsname{}
\expandafter\def\csname GPmis-440\endcsname{}
\expandafter\def\csname GPmis-443\endcsname{}
\expandafter\def\csname GPmis-444\endcsname{}
\expandafter\def\csname GPmis-448\endcsname{}
\expandafter\def\csname GPmis-450b\endcsname{}
\expandafter\def\csname GPmis-463\endcsname{}
\expandafter\def\csname GPmis-471\endcsname{}
\expandafter\def\csname GPmis-472\endcsname{}
\expandafter\def\csname GPmis-475\endcsname{}
\expandafter\def\csname GPmis-487\endcsname{}
\expandafter\def\csname GPmis-492\endcsname{}
\expandafter\def\csname GPmis-506\endcsname{}
\expandafter\def\csname GPmis-509\endcsname{}
\expandafter\def\csname GPmis-511\endcsname{}
\expandafter\def\csname GPmis-526\endcsname{}
\expandafter\def\csname GPmis-527\endcsname{}
\expandafter\def\csname GPmis-529\endcsname{}
\expandafter\def\csname GPmis-534\endcsname{}
\expandafter\def\csname GPmis-539\endcsname{}
\expandafter\def\csname GPmis-542\endcsname{}
\expandafter\def\csname GPmis-548\endcsname{}
\expandafter\def\csname GPmis-560\endcsname{}
\expandafter\def\csname GPmis-563\endcsname{}
\expandafter\def\csname GPmis-573\endcsname{}
\expandafter\def\csname GPmis-575\endcsname{}
\expandafter\def\csname GPmis-579\endcsname{}
\expandafter\def\csname GPmis-581\endcsname{}
\expandafter\def\csname GPmis-584\endcsname{}
\expandafter\def\csname GPmis-585\endcsname{}
\expandafter\def\csname GPmis-586\endcsname{}
\expandafter\def\csname GPmis-588\endcsname{}
\expandafter\def\csname GPmis-589\endcsname{}
\expandafter\def\csname GPmis-592\endcsname{}
\expandafter\def\csname GPmis-593\endcsname{}
\expandafter\def\csname GPmis-596\endcsname{}
\expandafter\def\csname GPmis-599\endcsname{}
\expandafter\def\csname GPmis-601\endcsname{}
\expandafter\def\csname GPmis-609\endcsname{}
\expandafter\def\csname GPmis-612\endcsname{}
\expandafter\def\csname GPmis-614\endcsname{}
\expandafter\def\csname GPmis-615\endcsname{}
\expandafter\def\csname GPmis-617\endcsname{}
\begin{document}\frenchspacing
\frontmatter\pagenumbering{arabic}
\pdfbookmark[-1]{Title page}{deposit-title}
\begin{titlepage}
\centering
\vspace*{1cm}
{\Large Carl Friedrich Gauss\par}
\vspace{1.2em}
{\Huge Collected Works\par}
\smallskip{\large\itshape Werke\par}
\vspace{1.3em}
{\LARGE Volume X, Part 2\par}
\smallskip{\large Göttingen, 1922--1933\par}
\vspace{2em}
{\Large Selected essays on Gauss's work\\[3pt] in pure mathematics\par}
\medskip
{\large Paul Bachmann, Paul Stäckel,\\ Oskar Bolza and Philipp Maennchen\par}
\vfill
{\small\scshape Read the text\par}\medskip
{\Large\hyperlink{part-orig}{\strut AI-transcribed German original}\par}
\medskip
{\Large\hyperlink{part-en}{\strut AI-translated English text}\par}
\bigskip
\hyperlink{x2-guide}{Contents}\qquad\hyperlink{deposit-about}{About the edition}\qquad\hyperlink{misprints}{Misprints}\qquad\hyperlink{x2-terms}{Glossary}
\vfill
{\small This selection contains essays I, IV, V and VI.\\
The scope and attribution of the texts are given on
\hyperlink{deposit-about}{page~\zref[abspage]{deposit-about}}.\par}
\bigskip
{\small\bfseries Generated under the coordination of Floris Alderliefste\par}
\end{titlepage}
\setcounter{page}{2}
\chapter*{Contents}
\pdfbookmark[-1]{Contents}{deposit-contents}
\hypertarget{x2-guide}{}\zlabel{x2-guide}
\markboth{Contents}{Contents}
\noindent Choose a column to open a passage in German or English. The numbers here count PDF pages from the title page.\par\bigskip
\noindent\hbox to\linewidth{\textbf{Selected essays}\hfil\hbox to.145\linewidth{\hfil\textbf{Original}}\hbox to.17\linewidth{\hfil\textbf{English}}}\par
\smallskip\hrule\medskip
\Xpair{Title leaves}{part-orig}{part-en}\medskip
\Xpair{\textbf{I.\quad Paul Bachmann}\\On Gauss's number-theoretic works}{orig-div-8-0}{en-div-8-0}\smallskip
\Xpair{\hspace{1em}M.\,A. Stern's appendix}{orig-native-77}{en-native-77}\medskip
\Xpair{\textbf{IV.\quad Paul Stäckel}\\Gauss as geometer}{orig-div-332-0}{en-div-332-0}\smallskip
\Xpair{\hspace{1em}\textit{Contents of the essay}}{orig-native-453}{en-native-453}\medskip
\Xpair{\textbf{V.\quad Oskar Bolza}\\Gauss and the calculus of variations}{orig-div-458-0}{en-div-458-0}\smallskip
\Xpair{\hspace{1em}\textit{Contents of the essay}}{orig-native-551}{en-native-551}\medskip
\Xpair{\textbf{VI.\quad Philipp Maennchen}\\Gauss as a numerical calculator}{orig-div-556-0}{en-div-556-0}\smallskip
\Xpair{\hspace{1em}Appendix of letters}{orig-letters}{en-letters}\smallskip
\Xpair{\hspace{1em}\textit{Contents of the essay}}{orig-native-631}{en-native-631}\medskip
\Xpair{Edition notices}{orig-notice}{en-translation-notice}\medskip
\hrule\medskip
\noindent\hyperlink{deposit-about}{About the edition}\hfill\Xnumber{deposit-about}\par\smallskip
\noindent\hyperlink{misprints}{Misprints and slips of the print}\hfill\Xnumber{misprints}\par\smallskip
\noindent\hyperlink{x2-terms}{Terminology and notation}\hfill\Xnumber{x2-terms}\par
\vfill
{\small\noindent The margin links open the corresponding passage in the other text, and an M leads to the misprints of the page. For example, IV~46b is the second part of printed page~46 in essay~IV. An \textit{s} identifies a scan leaf. Each historical contents table retains its printed page numbers. Stäckel's entry for section~11 gives~49. Its link opens page~46. Maennchen's contents date Bessel's second letter to 1808. The letter on p.~71 is dated 1805.\par}

\chapter*{About the edition}
\pdfbookmark[-1]{About the edition}{deposit-about}\hypertarget{deposit-about}{}\zlabel{deposit-about}
\markboth{About the edition}{About the edition}

\section*{Abstract}
This selection pairs an AI transcription of the German texts with an English AI translation. Paul Bachmann, Paul Stäckel, Oskar Bolza and Philipp Maennchen examine Gauss’s work on number theory, geometry, the calculus of variations and numerical computation. Essays I, IV, V and VI include M.\,A.~Stern’s appendix and extracts from letters by Bessel and Gauss. Links connect the two texts at the printed page numbers.

\section*{The volume}
The Gesellschaft der Wissenschaften zu Göttingen issued the seven essays in \emph{Carl Friedrich Gauss, Werke}, Volume~X, Part~2, between 1922 and 1933. Each essay has its own pagination. B.~G.~Teubner in Leipzig issued I and V together in 1922 and IV in 1923. Julius Springer in Berlin issued VI in 1930, II and III together in 1933 and VII in 1933.

The four essays are Bachmann's \emph{Über Gauss' zahlentheoretische Arbeiten}, Stäckel's \emph{Gauss als Geometer}, Bolza's \emph{Gauss und die Variationsrechnung} and Maennchen's \emph{Gauss als Zahlenrechner}. The title notes identify earlier versions in the \emph{Materialien für eine wissenschaftliche Biographie von Gauss}. Bachmann's essay revises Heft~I (1911), Stäckel's reprints Heft~5 (1917) and Maennchen's reworks \emph{Die Wechselwirkung zwischen Zahlenrechnen und Zahlentheorie bei C.~F.~Gauss} from Heft~VII (1918).

The AI-transcribed German text in Part~I and the AI-translated English text in Part~II follow the same selection. The bookmarks open the title pages of the essays. The contents of Stäckel, Bolza and Maennchen follow the respective essays in each language. Select an entry to open a section or letter. A note mark opens the note. Its mark returns to the first call. In Maennchen, pp.~6 and~10, the print uses the mark~1 twice on each page. The second call on each page leads to the note on Euler or on the table of decimal fractions, respectively. The editable source keeps the historical running heads and gathering signatures. The page numbers in the footer refer to this PDF.

\section*{Source}
The text follows the copy of the volume at the G\"ottinger Digitalisierungszentrum, PPN236019856 (\url{https://gdz.sub.uni-goettingen.de/id/PPN236019856}). The page references in both source files cover scan leaves 6, 8, 10--81, 330, 332--454, 457, 458, 460--552, 554, 556, 558--631, 633. Leaf~333 has a reference only. The verso bears a library stamp. The publisher's lists on leaves 83, 457 and 633 are omitted. Only page references and omission notices remain for leaves 457 and 633. A second scan of the volume, held by the Hong Kong University of Science and Technology Library, was consulted (\url{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v10,2/pg00009.jpg}).

\section*{Who made it}
The transcription, translation, corrections and typesetting are AI-produced.
\begin{itemize}
\item The repository credits \mbox{OpenAI} GPT-6 Astra (reasoning effort max) with the original transcription, editable drawings and typesetting in October and November 2026.
\item Claude Opus~5.5 (Anthropic) transcribed leaves 4 and 333 via the Message Batches API on 8~December 2026 at effort xhigh and checked them line by line against the scan and typeset them on 9~December at effort max. This selection omits leaf~4. Only a page reference remains for leaf~333.
\item The English translation is by OpenAI GPT-6.2 Sol at reasoning effort max, over the OpenAI Batch API on 24~December 2026. It takes the place of a first translation by Claude Opus~5.5 (Anthropic) at efforts high and xhigh (15~December 2026), which remains in the headings, the contents, the tables and the words inside displayed formulas.
\item Claude Opus~5.6 (Anthropic) at effort max prepared this English and corrected it; Claude Opus~5.6 at effort high compared it with the original, sentence by sentence (24~December 2026).
\item Claude Opus~5.5 (effort max) prepared the single pdfLaTeX volume for Hexagon on 16~December 2026 and omitted the 1933 texts on 17~December. Claude Fable~5.2 (Anthropic, effort max) checked and submitted the earlier edition.
\item OpenAI Codex (GPT-6.3 Astra, reasoning effort ultra) compared selected passages with the sources and prepared attribution and omission notes. At effort max, Codex checked selected readings, revised the first English translation and the typesetting, and prepared the reading guide, navigation and glossary.
\end{itemize}
The separate books use XeLaTeX. This volume retains their page size, using Latin Modern and Greek fonts from the TeX distribution.

\section*{How the editions were made}
\emph{Transcription.} The original-language text includes the retained essays, notes, formulas, tables, and covers in editable LaTeX. The drawings use TikZ. The general title of 1933 and its portrait are omitted. Original spellings, punctuation and mathematical irregularities are kept. The sign in the description of $\varphi(m)$ on printed page~9 of Bachmann's essay and in the two inequalities on its page~24 is set as it appears, two horizontal strokes over a less-than sign.

\emph{The new English.} On 24~December 2026 the running text and its notes, 92,749 words of German, were translated anew from the original, so that you can hear the people who speak: Bachmann, St\"ackel, Bolza and Maennchen, and Gauss himself, whom they quote again and again. The translator was asked to imagine each of them speaking today: the voice stays theirs, a reader of today understands every sentence at once, the English is exactly as formal as they meant to sound, their images stay, and nothing is added. A program carried the displayed formulas over from the original and compared the formulas inside the sentences. Then all of it was read beside the original. To test that reading, changes of meaning had been planted in the copies that were read; it found 41 of the 42.

\emph{Translation.} It follows the original-language edition of 9~December 2026 and retains its divisions and references to the printed pages. The German text remains the source.

\section*{Scope of comparison}
On 24~December 2026 a program read every page of the scan, and the words it read were compared with the transcription. Claude Opus~5.6 (Anthropic), at effort high and at effort max, looked at the scan wherever they differed by more than the letters that such programs commonly confuse. 79 words and signs were corrected, mostly older spellings, endings and misprints that the transcription had smoothed over. The readers of the new English and the translator had also marked places in formulas, numbers and words that looked suspicious to them; 238 such places were compared with the scan, and 40 were wrong in the transcription and are corrected. Misprints of the printed edition stay as they are printed. The English has what is meant where a word is misprinted and in a few plain cases of dates and numbers, and for the rest keeps the print. The \hyperlink{misprints}{list of misprints and slips} at the end has all the places that were found, with the right reading. Worn commas, specks and lost dots over letters are not copied. Formulas that nobody had marked were not compared again.

OpenAI Codex compared selected passages with the print, including contents entries, letter headings and note marks. The line-by-line comparison reported for leaves 4 and 333 concerns the source edition.

\section*{Historical authors and editors}
Bachmann, St\"ackel, Bolza and Maennchen wrote the four essays included here. M.\,A. Stern wrote the appendix to Bachmann's essay, \emph{Über einen Satz von Gauss}, first printed in 1869. Bachmann and Ludwig Schlesinger signed the two remarks on it. Schlesinger also signed the closing remark on St\"ackel's essay, where he records his review with Friedrich Engel. Felix Klein and Martin Brendel collected Heft~I of the \emph{Materialien}, and Klein, Brendel and Schlesinger collected Hefte~5 and VII. Bolza thanks Felix Klein, Adolf Kneser, Georg Prange, Ludwig Schlesinger and Paul St\"ackel for their help. The letters in Maennchen's appendix are by Friedrich Wilhelm Bessel and Carl Friedrich Gauss. The note following the second extract derives from the 1880 edition of the correspondence edited by Arthur Auwers. The passage and diagram in essay~IV, pp.~52--53, follow the notes of August Ferdinand M\"obius as edited by Curt Reinhardt.

In essay~IV, St\"ackel draws on the documents he published with Friedrich Engel in \emph{Die Theorie der Parallellinien} (1895), on Engel's biography of Lobachevsky and on the Gauss--Bolyai correspondence edited by Franz Schmidt and St\"ackel (1899). The passage on p.~27 beginning \emph{Schauderhafte, riesige Arbeiten} comes from Wolfgang Bolyai's letter to his son of 4~April 1820. St\"ackel records that P\'eter Szab\'o supplied a German translation to supplement the earlier extracts (\emph{Wolfgang und Johann Bolyai}, vol.~I, 1913, pp.~77, 233--234). The English text here translates the German as quoted in the essay.

\section*{Rights}
The historical texts retain their original attributions. We dedicate all rights we hold in the AI-produced transcription, translation, editorial work and typesetting to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}). This dedication covers only our contributions.

The four essays reproduced here were issued between 1922 and 1930. Both parts mark shorter omissions in St\"ackel's essay on pp.~12, 35, 48, 50 and 51 (Gaede, H.\,S.~Carslaw, M.~Dehn and P.~Heegaard) and in Maennchen's essay on pp.~66--67 (Frischauf to Brendel). They also omit the following texts from the 1933 issues.
\begin{itemize}
\item Ludwig Schlesinger, \emph{\"Uber Gauss' Arbeiten zur Funktionentheorie}, the second essay of the volume, in its version of 1933, with its indexes and corrections (scan leaves 86--307). It first appeared in 1912, in Heft~III of the \emph{Materialien f\"ur eine wissenschaftliche Biographie von Gauss} collected by F.~Klein and M.~Brendel (\emph{Nachrichten der K.~Gesellschaft der Wissenschaften zu G\"ottingen}, mathematisch-physikalische Klasse, 1912; presented at the session of 20~July 1912), as the title note of 1933 says. The version of 1933 calls itself a reworking (\emph{Neubearbeitung}) of that essay, and it holds text written after 1912: its introduction reviews the posthumous papers as they were published later, in Volume~X.1 of the Werke (1917) and in Volume~XII (1929), and cites them by the pages of those volumes. St\"ackel quotes the 1912 text on p.~60 of essay~IV. The essay itself is omitted.
\Needspace{9\baselineskip}\item Alexander Ostrowski, \emph{\"Uber den ersten und vierten Gaussschen Beweis des Fundamentalsatzes der Algebra}, the third essay of the volume (scan leaves 310--327, its pages 1--18), between Schlesinger's essay and St\"ackel's. The title note identifies a reworking of the 1920 appendix to Heft~VIII of the \emph{Materialien}, pp.~50--58. Ostrowski died in 1986. Neither version is included.
\Needspace{8\baselineskip}\item Harald Geppert, \emph{\"Uber Gauss' Arbeiten zur Mechanik und Potentialtheorie}, the seventh essay of the volume, first published in 1933, with its title page (scan leaves 636--696).
\item The editors' closing remarks, \emph{Bemerkungen zur zweiten Abteilung des zehnten Bandes}, signed by M.~Brendel and L.~Schlesinger and first published in 1933 with the last essay (scan leaf 697).
\end{itemize}
Both parts also omit the half-title and general title with the portrait of Gauss (scan leaves 2 and 4), the joint cover of essays II and III and the cover of VII (84 and 634), the contents of the volume (698) and the publisher's lists on leaves 329 and 701. Leaves 699 and 700 are blank. The separate editions in the repository below include the essays omitted here. The two editions as separate books with their PDFs, together with the other volumes, are at \url{https://github.com/KokunoYumeto/gauss-collected-works}.

\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{orig-}
\pdfbookmark[-1]{Part I. Original text}{orig-edition}
\hypertarget{part-orig}{}\zlabel{part-orig}
\begingroup
\selectlanguage{german}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\NoSourceHead}{}
\fancyfoot[L]{\small\hyperlink{x2-guide}{Contents}}
\fancyfoot[R]{\small\hyperlink{x2-terms}{Glossary}}
\GaussNewcommand{\ArithmeticHead}[3]{}
\GaussNewcommand{\HistoricalFoot}[2]{}
\GaussNewcommand{\EqualAboveLess}{\mathrel{\vcenter{\hbox{\begin{tikzpicture}[x=1em,y=1ex,line width=.04em]
\draw(0,.95)--(.65,.95);\draw(0,.70)--(.65,.70);\draw(.65,.40)--(0,.04)--(.65,-.32);
\end{tikzpicture}}}}}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\SourceScope}{6, 8, 10--81, 330, 332--454, 457, 458, 460--552, 554, 556, 558--631, 633}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\clearpage\begingroup\NoSourceHead
\clearpage\Xleaf{orig}{en}{6}{s6}\NoSourceHead
\setlength{\fboxsep}{10pt}
\setlength{\fboxrule}{.4pt}
\noindent\fbox{\fbox{\begin{minipage}[t][.91\textheight][t]{\dimexpr\textwidth-4\fboxsep-4\fboxrule\relax}
\begin{center}
\vspace*{.62in}
{\Large CARL FRIEDRICH GAUSS}\\[.40in]
{\Huge WERKE}\\[.48in]
ZEHNTEN BANDES ZWEITE ABTEILUNG\\[.10in]
ABHANDLUNGEN I UND V\\[.50in]
{\small HERAUSGEGEBEN}\\[.32in]
{\small VON DER}\\[.30in]
GESELLSCHAFT DER WISSENSCHAFTEN\\[.30in]
{\small ZU}\\[.30in]
{\Large\textls[120]{GÖTTINGEN}}
\vfill
{\small IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG}\\[.12in]
1922.
\end{center}
\end{minipage}}}
\clearpage\endgroup

\clearpage\NoSourceHead\pdfbookmark[0]{ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN VON PAUL BACHMANN}{orig-div-8-0}\hypertarget{orig-div-8-0}{}\zlabel{orig-div-8-0}\Xleaf{orig}{en}{8}{s8}
\begin{center}
\vspace*{2em}
{\Large ÜBER\par}
\vspace{1em}
{\Large GAUSS’ ZAHLENTHEORETISCHE ARBEITEN\par}
\vspace{3em}
VON\par
\vspace{2em}
{\Large PAUL BACHMANN\par}
\end{center}
\vfill
\hrule\smallskip
\begin{center}\small
Durchgesehener Abdruck aus Heft I der \textit{Materialien für eine wissenschaftliche Biographie von Gauss}\par
gesammelt von F. \textsc{Klein} und M. \textsc{Brendel}.\par
Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen. Mathem.-physik. Klasse. 1911.\par
Vorgelegt in der Sitzung vom 29. Juli 1911.
\end{center}
\smallskip\hrule
\vspace{2em}
\HistoricalFoot{X\textsubscript{2}.}{1}
\clearpage

\clearpage\NoSourceHead\Xleaf{orig}{en}{10}{I 3}
\begin{center}\large\bfseries Einleitung.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Wer eine Darstellung alles dessen unternimmt, was die mathematischen Wissenschaften \textsc{Gauss} verdanken, muss füglich seine zahlentheoretischen Arbeiten an erster Stelle in Betracht ziehen. Nicht so sehr aus dem Grunde, weil die Disquisitiones arithmeticae, sein grösstes und zwar nicht dem Erscheinen, aber der Entstehung nach erstes Werk, der Zahlentheorie gewidmet sind, als vielmehr deswegen, weil in der Tat in dem Kranze von \textsc{Gauss}’ epochemachenden wissenschaftlichen Leistungen seine Entdeckungen im Gebiete der Zahlentheorie die grossartigsten und in ihrer Wirkung auf die weitere Entwicklung der Mathematik die bedeutendsten gewesen sind; von jenem monumentalen Jugendwerke an datieren wir erst in strengerem Sinne die \textls[100]{Wissenschaft der höheren Arithmetik}.

Im Folgenden wollen wir versuchen, eine zwar möglichst knappe, aber doch das Wesentliche erschöpfende systematische Skizze dieser zahlentheoretischen \textsc{Gauss}schen Ergebnisse zu zeichnen, indem wir zunächst von den hauptsächlichsten Teilen der D. A.\begingroup\GPbothways{orig-1}\footnote{Zur Abkürzung steht im Folgenden:\par
D. A. für Disquisitiones arithmeticae, A. R. für Analysis Residuorum, T. für Tagebuch von \textsc{Gauss}, W. für \textsc{Gauss}’ Werke.}\endgroup{} eine Analyse geben, und dann zeigen, wie die hier begründeten Theorien in den späteren Arbeiten von \textsc{Gauss} sich entwickelt und neue Früchte gezeitigt haben. Zugleich werden wir bemüht sein, dem Interesse an der Entstehungsgeschichte dieser Arbeiten oder einzelner Lehrsätze an der Hand der eigenen \textsc{Gauss}schen Aufzeichnungen darüber, soweit möglich, Rechnung zu tragen.
\HistoricalFoot{}{1*}
\par
\Needspace{8\baselineskip}
\Xleaf{orig}{en}{11}{I 4}\ArithmeticHead{4}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}
\begin{center}\large\bfseries I. Die Disquisitiones arithmeticae.\end{center}\nopagebreak[4]
\Needspace{7\baselineskip}\begin{center}\textls[100]{a. Die Entstehung der D. A. Die Analysis Residuorum.}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 1.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Die D. A. erschienen im Sommer des Jahres 1801. In der Vorrede zu seinem Werke setzt \textsc{Gauss} den Beginn seiner Beschäftigung mit dessen Gegenstande in den Anfang des Jahres 1795. Dies ist nun freilich nicht ganz genau zu nehmen. Schon vorher hat \textsc{Gauss} sich viel mit rechnerischen Versuchen beschäftigt, die hauptsächlich auf die Teilbarkeit der ganzen Zahlen, insbesondere auf die Eigenschaften der Primzahlen, auf die Reste, welche die Potenzen anderer Zahlen durch solche geteilt lassen, u. dgl. m. gerichtet gewesen sind. \textsc{Gauss} selbst erwähnt in einem an \textsc{Encke} gerichteten Briefe (W. II, S.~444), dass er bereits (im Jahre 1792 oder 1793) als 15jähriger, als er sich die \textsc{Lambert}schen Supplemente zu den Logarithmentafeln verschafft habe, mit einer der verzwicktesten Aufgaben der Zahlentheorie, der Frequenz der Primzahlen, rechnerisch sich beschäftigt habe. Bald hernach schon hat \textsc{Gauss} diesem Briefe zufolge die Tafel solcher Frequenz, welche W. II, S.~435 abgedruckt ist, begonnen, während ihre vollständige Berechnung erst späterer Zeit angehört. Auch entstammt jener Zeit wohl schon die Tafel des quadratischen Charakters der Primzahlen (W. II, S.~399), jedenfalls aber die Tafel zur Verwandlung gemeiner Brüche in Dezimalbrüche (W. II, S.~411), die beide nur zum Teil den artt. 99 resp. 316 der D. A. angefügt sind. Von der letzteren sagt \textsc{Gauss} a. a. O.: quam integram sive etiam ulterius continuatam occasione data publici juris faciemus. Sie besteht aus zwei Teilen, deren zweiter in der Handschrift des Nachlasses den Vermerk trägt: explicitus October 11. 1795. Ob nun dieser zweite Teil die geplante weitere Fortsetzung ausmache oder nicht, jedenfalls gehört diese Tabelle dem genannten Jahre an; im ersteren Falle aber dürfte man schliessen, dass der bezügliche Teil der D. A. schon vor jenem Tage verfasst sein müsse. Dieser Ansicht zu Hilfe käme eine andere Tabelle mit dem Titel: »I. Ausschliessung gewisser Zahlen beim Aufsuchen der Faktoren«, welche in einem Hefte des Nachlasses mit der Aufschrift »Neue Beiträge zu den mathematischen Tafeln besonders zur \Xleaf{orig}{en}{12}{I 5}\ArithmeticHead{5}{R}{DIE ENTSTEHUNG DER D. A. DIE ANALYSIS RESIDUORUM.}\nobreak{}Erleichterung der Zahlenrechnungen« und mit dem Datum März 1795 vorhanden ist. Sie bezieht sich auf die Methode der artt. 319—322 des sechsten Abschnitts der D. A., deren Inhalt hiernach, soweit er nicht die Theorie der quadratischen Formen voraussetzt, als von \textsc{Gauss} schon im Jahre 1795 gefunden angenommen werden darf. Die »Hülfstafel bei Auflösung der unbestimmten Gleichung \(A=fx^2+gy^2\) vermittelst der Ausschliessungsmethode« (W. II, S.~509), bei welcher schon der sechste Abschnitt der D. A. erwähnt wird, auf den sie sich bezieht, gehört erst späterer Zeit an.

\par\bigskip\Needspace{5\baselineskip}
\Needspace{6\baselineskip}\begin{center}\bfseries 2.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Zahlentabellen, wie die zuvor genannten, dienten damals wie später \textsc{Gauss} als numerisches Beobachtungsmaterial, um auf induktivem Wege arithmetische Gesetzmässigkeiten daraus zu erkennen, wie er denn in einem Briefe an den Hofrat \textsc{Zimmermann} vom 12. März 1797\begingroup\GPbothways{orig-2}\footnote{Dieser Brief ist abgedruckt W. X\textsubscript{1}, S.~19—21.}\endgroup{} sie als »vielleicht nützlich« bezeichnet, »in diesem Felde noch neue Erfindungen zu machen«. So geschah es denn auch, wie \textsc{Gauss} in der Vorrede der D. A. erzählt, dass zufällig bei einer anderen Arbeit im Anfange d. J. 1795 ein ausgezeichneter arithmetischer Satz (er meint den Satz des art. 108 vom quadratischen Charakter von \(-1\)) ihm aufstiess, der ihn nun reizte, seine tieferen Gründe und seinen Beweis aus denselben zu finden, und hieraus entsprangen dann schnell \textsc{Gauss}’ hierher gehörige theoretische Forschungen und Ergebnisse. Noch in demselben Jahre (1795) und zwar im Monat März (W. I, S.~476, Anm. zu art. 131) entdeckte \textsc{Gauss} durch Induktion das berühmte theorema fundamentale von den quadratischen Resten. Im Herbst d. J. siedelte er nach Göttingen über und fand hier schon am 8. April 1796 (Nr. 2 T.) seinen ersten Beweis des Fundamentaltheorems. Ohne Zweifel hat \textsc{Gauss} nun in Göttingen die bis dahin ihm fehlende Bekanntschaft (s. W. I, S.~6) mit den Arbeiten seiner Vorgänger \textsc{Euler}, \textsc{Lagrange}, \textsc{Legendre} schnell sich verschafft, von der seine Zitate in den D. A. Zeugnis geben. Nach seiner Aussage in der Vorrede zu den D. A. aber hatte er den grössten Teil ihrer ersten vier Abschnitte vorher schon »absolviert«. Hiernach und auf Grund der Daten, welche \textsc{Gauss} in seinem \textit{Tagebuch} für die auf jene Abschnitte bezüglichen Entdeckungen angegeben hat und die fast sämtlich in \Xleaf{orig}{en}{13}{I 6}\ArithmeticHead{6}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}das Jahr 1796 fallen, wie der schon erwähnte Beweis des Fundamentaltheorems, mit dem er den Höhepunkt dieser Teile der D. A. erreichte, darf man annehmen, dass er den Inhalt der ersten vier Abschnitte schon 1796 besass. Ob er sie aber damals bereits niedergeschrieben hatte?

In seinem Nachlasse befindet sich ein Manuskript mit dem Titel \textit{Analysis Residuorum}, das als eine frühere Niederschrift der letzten Abschnitte der D. A. zu betrachten ist. Sie besteht aus drei Kapiteln, dem 6., 7. und 8. Das letztere kann nicht vor dem September 1797 entstanden sein, da nach den Angaben des \textsc{Gauss}schen \textit{Tagebuchs} die Auffindung seiner Sätze oder Beweise zum grössten Teil über 1796 hinaus bis zum 9. September 1797 reicht. In art. 367 desselben (W. II, S.~235) aber heisst es von der kubischen Gleichung für die drei \(\frac{\nu-1}{3}\)-gliedrigen Perioden aus \(\nu^{\mathrm{ten}}\) Einheitswurzeln: quam in Cap. VI a priori determinandam docuimus. Diese Gleichung ist (Nr. 39 T.) am 1. Oktober 1796 auf induktivem Wege von \textsc{Gauss} ermittelt, aber erst am 20. Juli 1797 (Nr. 67 T.) wirklich hergeleitet worden. Da nun das 6. Kapitel der A. R. genau mit einem unvollendeten Versuche, dies zu leisten, abbricht, jene Gleichung selbst noch nicht darin auftritt, darf man vermuten, dass dies Kapitel vor dem letztbezeichneten Datum verfasst sei. Was es sonst von der Kreisteilung enthält, geht nicht über das Jahr 1796 hinaus. Das 7. Kapitel ferner, das bei einer nicht auf den Text bezüglichen Randzeichnung das Datum »1796 Januar« trägt, enthält im Wesentlichen genau dasselbe, was den sechsten Abschnitt der D. A. bis zu der Stelle ausmacht, wo die Theorie der quadratischen Formen zur Anwendung kommt, und man möchte also nach dem, was über die darauf bezüglichen Tabellen gesagt ist, annehmen, dass es spätestens schon 1796 niedergeschrieben sei. Für das 6. Kapitel würde dann dasselbe gelten. Müsste man aber die Notiz Nr. 68 T. auf die in der Annotatio des art. 251 (W. II, S.~209) bemerkte Schwierigkeit beziehen, die dann erst am 21. Juli 1797 behoben worden wäre, so könnte das 6. Kapitel nicht vor diesem Tage verfasst sein. Dasselbe würde gelten, wenn man die Worte Error \textsc{Lagrangii}, welche in der Handschrift dem 7. Kapitel vorangestellt sind, auf \textsc{Lagranges} von \textsc{Gauss} (W. II, S.~249) getadelte Meinung beziehen müsste. Jedenfalls aber wird es richtig sein, wenn man die Niederschrift der A. R. auf 1796 bis 1797 datiert.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{14}{I 7}\ArithmeticHead{7}{R}{DIE ENTSTEHUNG DER D. A. DIE ANALYSIS RESIDUORUM.}
\noindent\hspace*{\parindent}Die Niederschrift der vier ersten Abschnitte der D. A. wird vor jener und in der Hauptsache vor 1797 geschehen sein, doch kann die endgiltige Fassung der D. A. ihnen frühestens in diesem Jahre gegeben sein, da sich in \textsc{Gauss}’ \textit{Tagebuche} bis in letzteres hinein noch Angaben über gelungene Beweise für Sätze der vier ersten Abschnitte finden. In der Tat spricht \textsc{Gauss} in seinem Briefe an den Hofrat \textsc{Zimmermann} vom 12. März 1797\begingroup\GPbothways{orig-3}\footnote{Siehe W. X\textsubscript{1}, S.~19.}\endgroup{} von seinem Werke noch erst wie von einem Entwurfe, und seine Briefe an denselben vom 20. November und 24. Dezember 1797 zeigen, dass er erst in dieser Zeit beschäftigt ist, die ersten Bogen seines Werks für den Druck fertig zu stellen\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-4}\footnote{Auszüge aus den beiden letzteren Briefen sind abgedruckt in der Schrift: \textit{Karl Friedrich Gauss. Zwölf Kapitel aus seinem Leben} von L. \textsc{Hänselmann}. Leipzig 1878, S.~34—37. Die in dem Briefe vom 22. November (siehe a. a. O. S.~35) erwähnten Stellen accedere possunt S.~5 und eine andere S.~7 stehen W. I, S.~11 Zeile 9 v. u. resp. S.~13 Zeile 7—8.}\endgroup\endgroup. Der fünfte Abschnitt kann nicht wohl vor dem 22. Juni 1796 (nach Nr. 15 T.) begonnen sein, hatte aber im Sommer 1798 schon eine dritte Darstellung erhalten (Brief von \textsc{Gauss} an \textsc{Bolyai} vom 29. Nov. 1798\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{orig-5}\footnote{\textit{Briefwechsel zwischen C. F. Gauss und W. Bolyai}, herausgegeben von F. \textsc{Schmidt} und P. \textsc{Stäckel}. Leipzig 1899, S.~11.}\endgroup\endgroup). Seine vierte Bearbeitung stammt diesem Briefe und den Notizen in \textsc{Gauss}’ \textit{Tagebuch} zufolge bestimmt aus dem Winter 1798/9. \textsc{Gauss} schreibt u. a., dass es ihm bei jeder folgenden Bearbeitung geglückt sei, die Sache auf eine solche Art auszuführen, dass es seine bei der vorhergehenden gehegten kühnsten Hoffnungen überstieg, und er werde das in ein paar Tagen zum vierten Male vollendet haben, was er im ganzen vorigen Sommer zum dritten Male ausarbeitete. Diesmal war es offenbar die Theorie der ternären quadratischen Formen, welche solches Gelingen herbeiführte und deren Studium er in jenen Tagen begann (s. Nr. 95 und 96 T.). Die vierte Bearbeitung des fünften Abschnitts wird in der Hauptsache dessen endgiltige Fassung gewesen sein, wenngleich \textsc{Gauss} einen sehr wesentlichen Punkt der genannten Theorie erst im Februar 1800 erledigte (Nr. 103 T.). Es heisst weiter in dem erwähnten Briefe: »der sechste [Abschnitt] ist von keinem grossen Umfange; der siebente (der die Theorie der Polygone enthält) etwas grösser aber im Wesentlichen schon fertig und nur der letzte wird mich noch eine beträchtliche Zeit beschäftigen, da er die schwersten Materien enthält«. Dieser Teil ist bei Veröffentlichung der D. A. \Xleaf{orig}{en}{15}{I 8}\ArithmeticHead{8}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}wegen zu grossen Umfangs des Werkes — jedenfalls auch, weil \textsc{Gauss} seinen Inhalt noch nicht ausgereift genug fand — unterdrückt worden.

Das Fragment, welches unter dem Titel Sectio octava in W. II, S.~510 veröffentlicht ist, wird als eine zur Fortsetzung der D. A. unternommene Neubearbeitung der A. R. anzusehen und erst nach Vollendung der D. A. zu setzen sein, da die Artikelnummern unmittelbar an die der D. A. sich anschliessen. Nachdem \textsc{Gauss} auch diese einstweilen bei Seite gelegt, nahm er erst 1808 in dem andern Fragmente (W. II, S.~243) seine Absicht wieder auf, jedoch hat er deren Ausführung über seinen andern gleichzeitigen Untersuchungen auch bald wieder fallen lassen.

\par\bigskip\Needspace{6\baselineskip}
\Needspace{7\baselineskip}\begin{center}\textls[100]{b. Inhalt der Abschnitte I—IV der D. A.}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 3.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Wenden wir uns nun zum Inhalte der D. A. selbst. Ihre vier ersten Abschnitte geben die Elemente der heutigen Zahlentheorie, genauer desjenigen Teils derselben, den man multiplikative Zahlentheorie nennt, weil er wesentlich auf die Darstellbarkeit der Zahlen als Produkten von einfachsten Faktoren, den Primzahlen, gegründet und auf die Teilung der Zahlen durch einander, die Eigenschaften der Reste, welche dabei verbleiben, u. dgl. mehr gerichtet ist. Hier fand \textsc{Gauss} Vieles und Wichtiges von dem, was er selbständig erforscht hatte, schon von älteren Mathematikern, wie \textsc{Fermat}, \textsc{Euler}, \textsc{Lagrange} und \textsc{Legendre}, teils nur bemerkt, teils aber auch bewiesen. Er aber hat es Alles methodisch und in wissenschaftlichem Zusammenhange uns neu entwickelt und dargestellt.

Gleich die Einführung des Begriffes der Kongruenz, mit welcher \textls[100]{der erste Abschnitt} beginnt, eines Begriffs, der zwar auch sonst schon stillschweigend verwendet, aber bis dahin noch nicht formuliert und methodisch verwertet worden war, gilt eine Tat: zwei Zahlen \(a,\,b\) heissen einander kongruent nach einem Modul \(m\), in Zeichen:
\[
a\equiv b\ (\mathrm{mod.}\ m),
\]
wenn sie gleichen Rest lassen bei der Teilung durch \(m\). Und äusserst glücklich gewählt ist das Zeichen für solches Verhalten, weil es die weitgreifende Analogie, die sich alsbald zwischen Kongruenzen und Gleichungen herausstellt, \Xleaf{orig}{en}{16}{I 9}\ArithmeticHead{9}{R}{INHALT DER ABSCHNITTE I—IV DER D. A.}\nobreak{}zur lichten Anschauung bringt. So steht der Forderung, eine algebraische \textls[100]{Gleichung} \(n^{\mathrm{ten}}\) Grades
\[
ax^n+a_1x^{n-1}+\cdots+a_n=0
\]
aufzulösen, falls die Koeffizienten ganzzahlig gedacht werden, die Aufgabe zur Seite, die Wurzeln der \textls[100]{Kongruenz}
\[
ax^n+a_1x^{n-1}+\cdots+a_n\equiv0\ (\mathrm{mod.}\ m)
\]
d. h. die inkongruenten ganzzahligen Werte von \(x\) zu finden, die ihr genügen. \textls[100]{Der zweite Abschnitt} gibt neben Fundamentalsätzen über Teilbarkeit der Zahlen die Lösung jener Aufgabe für die Kongruenzen ersten Grades, welche im Grunde mit der schon von \textsc{Euler} und \textsc{Lagrange} nach verschiedenen Methoden behandelten Auflösung der unbestimmten Gleichung
\[
ax+by=c
\]
übereinkommt. Während \textsc{Gauss} die analoge Aufgabe für mehrere lineare Kongruenzen mit mehr als einer Unbekannten nur flüchtig behandelt, zieht er aus der Auffindung einer Zahl, welche nach mehreren gegebenen Moduln gegebene Reste lässt, eine neue Bestimmung des bereits von \textsc{Euler}\begingroup\GPbothways{orig-6}\footnote{Novi Comm. Acad. Petrop. \textbf{8} (1760/61) 1763, S.~74, Opera Omnia, Ser. I, vol. 2, S.~531.}\endgroup{} ermittelten Ausdrucks der Funktion \(\varphi(m)\), welche die Anzahl der zu \(m\) primen Zahlen, welche \(\EqualAboveLess m\), bezeichnet. Der Abschnitt schliesst mit dem nicht wesentlich von dem \textsc{Lagrange}schen\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-7}\footnote{Mémoires de l’Acad. Berlin (1768) 1770 \textbf{24}, S.~192, Oeuvres II, S.~667.}\endgroup\endgroup\ verschiedenen Beweise der Tatsache, dass eine Kongruenz in Bezug auf einen Primzahlmodul nicht mehr Wurzeln haben kann, als ihr Grad beträgt.

Etwas unvermittelt schiebt sich im art. 42 jener fundamentale \textsc{Gauss}sche Satz ein, dass, wenn eine ganze Funktion von \(x\) mit ganzzahligen Koeffizienten in ein Produkt zweier ganzer Funktionen mit rationalen Koeffizienten zerlegbar ist, diese Koeffizienten ebenfalls ganzzahlig sein müssen, ein Satz, welcher die Grundlage für die besonders von \textsc{Kronecker} ausgebildete Arithmetik der ganzen Funktionen bildet und auch in andern Disziplinen, u. a. für einen der wichtigsten Sätze über Ideale eines algebraischen Zahlenkörpers, sich grundlegend gezeigt hat. In \textsc{Gauss}’ \textit{Tagebuch} (Nr. 69) wird die Auffindung dieses Satzes
\HistoricalFoot{X\textsubscript{2}.}{2}
\Xleaf{orig}{en}{17}{I 10}\ArithmeticHead{10}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}verhältnismässig spät, erst auf den 23. Juli 1797 datiert; vermutlich den Studien zur Theorie der höheren Kongruenzen, welche der achte Abschnitt behandelt, entsprungen, ist er hier eingefügt.

\par\bigskip\Needspace{5\baselineskip}
\Needspace{6\baselineskip}\begin{center}\bfseries 4.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Der Fortgang von den Kongruenzen ersten zu denjenigen höheren Grades führt von selbst zur Theorie der Potenzreste d. i. zur Untersuchung der Reste, welche die Potenzen der verschiedenen Zahlen lassen, wenn sie durch einen gegebenen Modul geteilt werden, sowie der Bedingungen, unter denen eine gegebene Zahl ein solcher Rest einer Potenz von vorgeschriebenem Grade sein kann, u. a. mehr. Besonders interessiert hierbei der Fall, wo der Modul eine ungerade Primzahl \(p\) ist; \textsc{Gauss} behandelt daher \textls[100]{im dritten Abschnitte} diesen vorzugsweise. Für jede durch \(p\) nicht teilbare Zahl \(a\) gibt es eine kleinste Potenz \(a^d\), welche den Rest 1 lässt; dieser Exponent \(d\), zu welchem »\(a\ (\mathrm{mod.}\ p)\) gehört«, ist stets ein Teiler von \(p-1\), und aus diesem Umstande folgt sogleich der berühmte, schon von \textsc{Fermat}\begingroup\GPbothways{orig-8}\footnote{\textsc{Fermatii} Opera mathem., Tolosae 1679, S.~163, Oeuvres II, S.~209.}\endgroup{} ausgesprochene Satz, dass \(a^{p-1}\) stets kongruent 1 ist \((\mathrm{mod.}\ p)\). Der Beweis dieser Sätze durch die Methode der Exhaustion, wie \textsc{Gauss} ihn gibt, war durch eine im wesentlichen gleiche Betrachtung schon von \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-9}\footnote{Novi Comment. Acad. Petropol. \textbf{7} (1758/59) 1761, S.~49, Opera Omnia, Ser. I, vol. 2, S.~493.}\endgroup\endgroup\ erhalten, und schon früher\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{orig-10}\footnote{Comment. Acad. Petropol. \textbf{8} (1736) 1741, S.~141, Opera Omnia, Ser. I, vol. 2, S.~33 und Novi Comment. Acad. Petropol. \textbf{1} (1747/8) 1750, S.~20, Opera Omnia, Ser. I, vol. 2, S.~62.}\endgroup\endgroup\ hatte dieser den \textsc{Fermat}schen Satz mittels des binomischen Satzes begründet. \textsc{Gauss} fügte dem einen neuen Beweis mit Hilfe des polynomischen Satzes hinzu.

Wesentlich neu aber war die Bestimmung der Anzahl aller inkongruenten Zahlen, die zu einem gegebenen Teiler \(d\) von \(p-1\) als Exponenten gehören, aus welcher dann sofort die Tatsache der Existenz einer primitiven Wurzel \((\mathrm{mod.}\ p)\), d. i. einer Zahl \(g\), welche zum Exponenten \(p-1\) gehört, hervorging, eine Tatsache, welche nur irrtümlicherweise vordem \textsc{Euler} schon festgestellt zu haben gemeint hatte\begingroup\GaussNewcommand{\thefootnote}{†)}\begingroup\GPbothways{orig-11}\footnote{Novi Comment. Acad. Petropol. \textbf{18} (1773) 1774, S.~85.}\endgroup\endgroup. Die Potenzen
\[
1,g,g^2,\ldots,g^{p-2}
\]
\Xleaf{orig}{en}{18}{I 11}\ArithmeticHead{11}{R}{INHALT DER ABSCHNITTE I—IV DER D. A.}\nobreak{}einer solchen Wurzel haben die Eigenschaft, dass jede durch \(p\) nicht teilbare Zahl einer einzigen von ihnen \((\mathrm{mod.}\ p)\) kongruent ist. Dabei bestimmen die geraden Potenzen dieser Reihe die quadratischen Reste \((\mathrm{mod.}\ p)\), d. i. die Zahlen, welche \((\mathrm{mod.}\ p)\) einer Quadratzahl kongruent sein können. Aus dieser Bemerkung schloss \textsc{Euler}\begingroup\GPbothways{orig-12}\footnote{Opuscula analytica I (1783), S.~242, 268, vergl. aber Novi Comment. Acad. Petropol. \textbf{1} (1747/8) 1750, S.~20 und \textbf{7} (1758/9) 1761, S.~49, Opera Omnia, Ser. I, vol. 2, S.~62 und 493, wo in den Theorematis 11 der ersten und 19 der zweiten Abhandlung das \textsc{Euler}sche Kriterium ohne Zuhilfenahme einer primitiven Wurzel vollkommen streng begründet wird.}\endgroup{} — dem eben Gesagten zufolge aber ohne genügende Grundlage — sein bekanntes Kriterium für den quadratischen Charakter einer Zahl \(a\), nach welchem
\[
a^{\frac{p-1}{2}}\equiv\pm1\ (\mathrm{mod.}\ p)
\]
ist, jenachdem \(a\) ein quadratischer Rest \((\mathrm{mod.}\ p)\) ist oder nicht, und konnte ferner den Satz feststellen, dass für eine Primzahl \(p=4n+1\) stets ganze durch \(p\) nicht teilbare Zahlen \(x,\,y\) gefunden werden können, für welche \(x^2+y^2\) durch \(p\) teilbar wird\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-13}\footnote{Novi Comment. Acad. Petropol. \textbf{5} (1754/56) 1760, S.~3, Opera Omnia, Ser. I, vol. 2, S.~328.}\endgroup\endgroup.

Auf festerem und breiterem Grunde baute \textsc{Gauss} diese Sätze auf. Dem schon Gesagten gemäss gibt es in der obigen Reihe der Potenzen von \(g\) eine solche Potenz \(g^\alpha\), dass \(a\equiv g^\alpha\ (\mathrm{mod.}\ p)\); der Exponent \(\alpha\) heisst nach \textsc{Gauss} der Index von \(a\). Aus den Gesetzen, welche diese Indizes befolgen, lässt sich leicht ein Kriterium ableiten, nach welchem die allgemeine binomische Kongruenz
\[
x^n\equiv a\ (\mathrm{mod.}\ p)
\]
auflösbar ist: versteht man unter \(\delta\) den grössten gemeinsamen Teiler von \(n\) und \(p-1\), so muss
\[
a^{\frac{p-1}{\delta}}\equiv1\ (\mathrm{mod.}\ p)
\]
sein. Für \(n=2\) ergibt sich so von selbst das \textsc{Euler}sche Kriterium. Gehört ferner eine Zahl \(a\) zum Exponenten \(d\), so bilden die allein einander inkongruenten Potenzen \(1,\,a,\,a^2,\ldots,a^{d-1}\) derselben die sogenannte Periode der Zahl \(a\ (\mathrm{mod.}\ p)\) und ihr Produkt ist \(\equiv-(-1)^d\). Wird für \(a\) eine primitive
\HistoricalFoot{}{2*}
\Xleaf{orig}{en}{19}{I 12}\ArithmeticHead{12}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}Wurzel \(g\) gewählt, so findet sich hieraus sogleich der bereits von \textsc{Waring}\begingroup\GPbothways{orig-14}\footnote{\textit{Meditationes algebraicae}, Cantabrigae 1770, S.~218.}\endgroup{} mitgeteilte und \textsc{Wilson} zugeschriebene Satz, nach welchem das Produkt aller zu \(p\) primen Reste, nämlich
\[
1\,.\,2\,.\,3\,.\,.\,.(p-1)\equiv-1\ (\mathrm{mod.}\ p)
\]
ist. Diesen Satz bewies (unter Annahme der Existenz einer primitiven Wurzel) auf dem zuletzt angegebenen Wege vor \textsc{Gauss} schon \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-15}\footnote{Opuscula analytica I (Petropoli 1783), S.~329.}\endgroup\endgroup\ und aus wesentlich anderen Prinzipien \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{orig-16}\footnote{Nouv. Mémoires de l’Acad. Berlin (1771) 1773, \textbf{2}, S.~125, Oeuvres III, S.~425.}\endgroup\endgroup. \textsc{Gauss} aber gab noch einen neuen Beweis des Satzes, der, auf die sogenannten bezüglich \(p\) assoziierten Zahlen gegründet, den Vorzug hat, dass er sich auf den allgemeineren Fall eines zusammengesetzten Moduls übertragen lässt. Der von \textsc{Gauss} nur ausgesprochene, hier geltende verallgemeinerte \textsc{Wilson}sche Satz wurde später auf dem angedeuteten Wege von \textsc{Brennecke}\begingroup\GaussNewcommand{\thefootnote}{†)}\begingroup\GPbothways{orig-17}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{19} (1839), S.~319.}\endgroup\endgroup, dann von \textsc{Schering}\begingroup\GaussNewcommand{\thefootnote}{††)}\begingroup\GPbothways{orig-18}\footnote{Acta Mathematica \textbf{1} (1883), S.~153.}\endgroup\endgroup\ bewiesen.

\par\bigskip\Needspace{5\baselineskip}
\Needspace{6\baselineskip}\begin{center}\bfseries 5.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Einige andere Sätze übergehend wenden wir uns nun zur Theorie der quadratischen Reste, welcher \textls[100]{der vierte Abschnitt} gewidmet ist.

Die Frage nach den quadratischen Resten eines Moduls \(m\) ist identisch mit der Frage nach der Auflösbarkeit der binomischen Kongruenz zweiten Grades
\[
x^2\equiv a\ (\mathrm{mod.}\ m).
\]

Sie bietet aber eine zwiefache Seite dar, jenachdem man den Modul \(m\) oder den Rest \(a\) als gegeben betrachtet. In der erstern Annahme verursacht die Beantwortung der Frage keine erhebliche Schwierigkeit. Es ist leicht, sie auf den Fall zurückzuführen, wo der Modul eine Primzahlpotenz ist, und, da sie für den Modul \(2^n\) einfach erledigt und für den Modul \(p^n\), wo \(p\) eine ungerade Primzahl bedeutet, aus dem Falle des einfachen Moduls \(p\) entschieden werden kann, so handelt es sich schliesslich nur noch um die Kongruenz \Xleaf{orig}{en}{20}{I 13}\ArithmeticHead{13}{R}{INHALT DER ABSCHNITTE I—IV DER D. A.}\nobreak{}\(x^2\equiv a\ (\mathrm{mod.}\ p)\), wo \(a\) als durch \(p\) nicht teilbar gedacht werden darf. Jenachdem sie möglich ist oder nicht, heisst \(a\) nach \textsc{Euler}\begingroup\GPbothways{orig-19}\footnote{Siehe Novi Comment. Acad. Petropol. \textbf{5} (1754/55) 1760, S.~13, Opera Omnia, Ser. I, vol. 2, S.~338.}\endgroup{} quadratischer Rest oder Nichtrest (residuum oder nonresiduum) von \(p\), nach \textsc{Gauss} in Zeichen \(aRp\) oder \(aNp\). Nach \textsc{Legendre}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-20}\footnote{Théorie des Nombres, 3\textsuperscript{me} éd. (1830) I, S.~197.}\endgroup\endgroup\ bezeichnet man dieses verschiedene Verhalten, indem man dem Symbole \(\left(\frac{a}{p}\right)\) entsprechend den Wert \(+1\) oder \(-1\) beilegt. Es gibt der inkongruenten Zahlen \(a\) beider Arten gleichviel.

Bei weitem schwieriger aber erwies sich die Beantwortung der Frage in der zweiten der erwähnten Annahmen, der Frage: von welchen ungeraden Primzahlen \(p\) eine gegebene Zahl \(a\) quadratischer Rest bezw. quadratischer Nichtrest sei. Schon vor \textsc{Gauss} hatte \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{orig-21}\footnote{Opuscula Analytica I (1783), S.~135; Novi Comment. Acad. Petrop. \textbf{8} (1760/61) 1763, S.~105, Opera Omnia, Ser. I, vol. 2, S.~556.}\endgroup\endgroup\ die Antwort auf diese Frage für die Werte \(a=-1\) und 3, \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{†)}\begingroup\GPbothways{orig-22}\footnote{Nouv. Mém. de l’Acad. Berlin (1775) 1777, S.~351, 352, Oeuvres III, S.~791.}\endgroup\endgroup\ für \(a=2,\,5,\,7\) gefunden, und \textsc{Gauss} selbst begründet zunächst seinerseits die so erhaltenen Sätze. Der berühmte \textsc{Euler}sche Satz, der nach \textsc{Gauss}’ oben erwähnter Aussage der Ausgangspunkt seiner tieferen arithmetischen Forschungen geworden ist, der Satz, dass \(-1\) quadratischer Rest von jeder Primzahl von der Form \(4n+1\), Nichtrest von jeder Primzahl von der Form \(4n+3\) ist, was sich einfach ausspricht in der Gleichung
\[
\left(\frac{-1}{p}\right)=(-1)^{\frac{p-1}{2}},
\]
folgt unmittelbar aus dem \textsc{Euler}schen Kriterium oder lässt sich mittels assoziierter Zahlen oder auch auf Grund des \textsc{Wilson}schen Satzes erhärten. Für den ebenso schönen Satz, dass 2 quadratischer Rest von jeder Primzahl von einer der Formen \(8n+1,\,8n+7\), Nichtrest von jeder Primzahl von einer der beiden Formen \(8n+3,\,8n+5\), dass also in \textsc{Legendre}scher Bezeichnung
\[
\left(\frac{2}{p}\right)=(-1)^{\frac{p^2-1}{8}}
\]
ist, gab \textsc{Gauss} an dieser Stelle seiner D. A. zwei zum Teil von einander abweichende einfache Begründungen. Nun aber zeigte sich, dass für den \Xleaf{orig}{en}{21}{I 14}\ArithmeticHead{14}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}quadratischen Charakter einer ungeraden Primzahl \(q\) bezüglich einer andern solchen Primzahl \(p\) kein ähnlicher direkter Ausspruch angebbar, jener vielmehr nur umgekehrt durch den quadratischen Charakter von \(p\) in Bezug auf \(q\) bestimmbar ist. Das hier geltende eigentümliche Gesetz, das \textsc{Gauss} durch Induktion fand, war so auch vorher schon von \textsc{Legendre} ermittelt worden\begingroup\GPbothways{orig-23}\footnote{Histoire de l’Acad. des Sciences, Paris 1785, S.~465.}\endgroup, dem jedoch noch nicht gelang, es streng zu beweisen. Durch \textsc{Kronecker}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-24}\footnote{Berliner Monatsberichte 1875, S.~267.}\endgroup\endgroup\ aber ist zuerst bemerkt worden, dass \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{orig-25}\footnote{Opuscula Analytica I (1783), S.~64.}\endgroup\endgroup\ als Entdecker des Gesetzes gelten darf, da er es in einer mit der von \textsc{Gauss} gegebenen wesentlich identischen Formulierung schon vor \textsc{Legendre} ausgesprochen hat. Diese \textsc{Gauss}sche Fassung besagt:

Wenn \(p\) eine Primzahl von der Form \(4n+1\), so ist \(+p\), wenn es eine Primzahl von der Form \(4n+3\) ist, so ist \(-p\) Rest oder Nichtrest von jeder Primzahl, welche positiv gedacht Rest resp. Nichtrest von \(p\) ist.

Mit Recht hat \textsc{Gauss} diesen Satz das theorema fundamentale der quadratischen Reste genannt, da es nicht nur in ihrer Theorie den eigentlichen Kern ausmacht, sondern auch für weitere Teile der höheren Arithmetik grundlegende Bedeutung hat. Kaum aber hat er schon voraussehen können, wie gross dessen Bedeutung für die ganze Entwicklung der Zahlentheorie werden, wie schon seine eigenen weiteren Beweise des Satzes, von denen wir zu sprechen haben werden, sodann die ungefähr 40 andern Beweise, welche wir späteren Forschern zu danken haben, mit immer neuen Gesichtspunkten auch neue Richtungen der Forschung herbeiführen, wie endlich das Bedürfnis, den analogen Satz für Potenzreste höheren Grades zu erledigen, dem schon \textsc{Gauss} selbst, später besonders \textsc{Kummer}\begingroup\GaussNewcommand{\thefootnote}{†)}\begingroup\GPbothways{orig-26}\footnote{Vergl. \textit{Über die allgemeinen Reziprozitätsgesetze u. s. w.} Abhandl. der Berliner Akademie 1859.}\endgroup\endgroup\ und in unserer Zeit \textsc{Hilbert}\begingroup\GaussNewcommand{\thefootnote}{††)}\begingroup\GPbothways{orig-27}\footnote{Math. Annalen (1899) \textbf{51}, S.~1—127.}\endgroup\endgroup\ erfolgreich ihre Bemühungen gewidmet, ganz neue Welten mathematischer Ideen uns eröffnen und gewinnen lassen würde!

\par
\Needspace{8\baselineskip}\Xleaf{orig}{en}{22}{I 15}\ArithmeticHead{15}{R}{INHALT DER ABSCHNITTE I—IV DER D. A.}
\Needspace{6\baselineskip}\begin{center}\bfseries 6.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Den ersten strengen Beweis des Gesetzes gab also \textsc{Gauss}. Er beruht auf der Methode der allgemeinen Induktion und ist dadurch charakterisiert, dass er, ohne aus dem eigentlichsten Gebiete der Theorie der quadratischen Reste herauszutreten, allein mit dem Begriffe eines solchen operiert. Aber er ist recht umständlich, da er acht verschiedene Fälle einzeln zu erledigen nötigt. Mit Verwendung des \textsc{Legendre}schen Symbols gelang es später \textsc{Dirichlet} ihn sehr zu vereinfachen und die acht Fälle auf nur zwei verschiedene zusammenzuziehen. Wenn \textsc{Gauss} einmal\begingroup\GPbothways{orig-28}\footnote{\textit{Disq. Arithm.} art. 76, W. I, S.~60.}\endgroup{} gegen eine Äusserung von \textsc{Waring} einwendet, dass Beweise mehr ex \textls[100]{notionibus} quam ex \textls[100]{notationibus} geschöpft werden müssten,\linebreak eine Maxime, welcher die neuere Mathematik weithin Rechnung getragen hat, so hat er zwar mit seinem ersten Beweise des Fundamentaltheorems dies Ziel aufs beste erreicht, gleichwohl zeigt die so übersichtliche \textsc{Dirichlet}sche Darstellung\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-29}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{47} (1853), S.~139; Werke II, S 121.}\endgroup\endgroup, wie auch eine geeignete \textls[100]{notatio} von nicht zu unterschätzender Bedeutung sein kann. Spricht sich dies doch deutlich in der Fassung aus, welche zuerst \textsc{Legendre} dem Gesetze in der Gleichung
\[
\left(\frac{p}{q}\right)\cdot\left(\frac{q}{p}\right)=(-1)^{\frac{p-1}{2}\cdot\frac{q-1}{2}}
\]
gab, derzufolge wir es jetzt das Reziprozitätsgesetz der quadratischen Reste nennen und in welcher seine grosse Eleganz erst voll zur Erscheinung kommt. Bei beiden Darstellungen aber war es ein Fall, der eine ganz besondere Schwierigkeit verursachte: die für den Beweis erforderliche Tatsache, dass jede Primzahl \(p>5\) und von der Form \(4n+1\) positiv oder negativ genommen Nichtrest einer kleineren Primzahl sei; diese Tatsache ist für den Fall \(p\equiv5\ (\mathrm{mod.}\ 8)\) sehr einfach nachzuweisen, dagegen ist es nicht so für den andern Fall \(p\equiv1\ (\mathrm{mod.}\ 8)\). Nach \textsc{Gauss}’ eigener Aussage hat er ein volles Jahr mit dieser Schwierigkeit gerungen (W. II, S.~4: per integrum annum me torsit operamque enixissimam effugit), bis es ihm endlich gelang, durch eine einfache und doch tiefe Betrachtung, welche \textsc{Kronecker} mit Recht eine \Xleaf{orig}{en}{23}{I 16}\ArithmeticHead{16}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}Kraftprobe des \textsc{Gauss}schen Genius genannt hat, ihrer am 8. April 1796 (Nr. 2 T.) mächtig zu werden.

Nachdem so \textsc{Gauss} das für zwei Primzahlen \(p,\,q\) geltende Gesetz bewiesen, hat er ihm im art. 133 bereits auch diejenige Allgemeinheit gegeben (am 29. April 1796, Nr. 4 T.), welche mittels des von \textsc{Jacobi}\begingroup\GaussNewcommand{\thefootnote}{*)}\GPmarkat{orig-30}{\footnotemark}\GaussNewcommand{\thefootnote}{***)}\begingroup\GPplainnote{orig-30}\footnotetext{Berliner Monatsberichte 1837, S.~127; Werke VI, S.~254.}\endgroup\endgroup\ verallgemeinerten \textsc{Legendre}schen Symbols sich ausspricht in der Gleichung
\[
\left(\frac{P}{Q}\right)\cdot\left(\frac{Q}{P}\right)=(-1)^{\frac{P-1}{2}\cdot\frac{Q-1}{2}+\frac{\delta-1}{2}\cdot\frac{\varepsilon-1}{2}},
\]
worin \(P,\,Q\) zwei teilerfremde ungerade Zahlen und \(\delta,\,\varepsilon\) den Vorzeichen von \(P,\,Q\) resp. entsprechend gleich \(\pm1\) sind; wie er denn auch die sogenannten Ergänzungssätze d. i. die obigen Sätze für \(-1\) und 2, die nun aus dem Fundamentaltheoreme aufs neue bewiesen werden konnten (art. 145, nach Nr. 56 T. am 4. Febr. 1797), auf den Fall ausgedehnt hat, dass \(p\) eine zusammengesetzte positive ungerade Zahl ist. So ward es dann auch möglich, den quadratischen Charakter einer beliebigen Zahl in Bezug auf einen beliebigen zu ihr teilerfremden ungeraden Modul zu bestimmen, sowie die Linearformen der sogenannten Teiler und Nichtteiler von \(x^2-a\) d. i. der Primzahlen, von denen die Zahl \(a\) quadratischer Rest bezw. Nichtrest ist, aufzustellen.

\Needspace{7\baselineskip}\begin{center}\textls[100]{c) Binäre quadratische Formen.}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 7.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Das bisher Dargestellte ist in der Hauptsache von \textsc{Gauss} bereits gefunden, bevor er Kenntnis von der schon vor ihm vorhandenen Literatur gewann. Das Studium der Arbeiten von \textsc{Lagrange} und \textsc{Legendre} machte ihn aber mit einem Gebiete der Zahlentheorie bekannt, das seinem Interesse bis dahin fremd gewesen zu sein scheint, mit der Theorie der quadratischen Formen. Anfänge dieser Theorie als Probleme der additiven Zahlentheorie, wie die Frage nach der Zerfällbarkeit einer Zahl \(n\) in die Summe zweier Quadratzahlen oder in die Summe einer Quadratzahl und einer mehrfachen andern Quadratzahl, d. i. nach den Auflösungen der Diophantischen Gleichung
\Xleaf{orig}{en}{24}{I 17}\ArithmeticHead{17}{R}{BINÄRE QUADRATISCHE FORMEN.}\HistoricalFoot{X 2.}{3}
\[
n=x^2+my^2
\]
und Ähnliches fand sich schon bei \textsc{Fermat}\begingroup\GPbothways{orig-31}\footnote{Oeuvres II, S.~403 (Brief an \textsc{Kenelm Digby}).}\endgroup, besonders aber bei \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-32}\footnote{Comm. Acad. Petrop. \textbf{14} (1744/6) 1751, S.~151; Opera Omnia, Ser. I, vol. 2, S.~194; Novi Comm. Acad. Petrop. \textbf{18} (1773) 1774, S.~218.}\endgroup\endgroup, welcher auch bereits die eng damit verbundene allgemeine Gleichung zweiten Grades mit zwei Unbekannten durch ganze oder rationale Werte der letzteren zu lösen unternommen hatte\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{orig-33}\footnote{Comm. Acad. Petrop. \textbf{6} (1732/33) 1738, S.~175, Opera Omnia, Ser. I, vol. 2, S.~6, Novi Comm. Acad. Petrop. \textbf{9} (1762/63) 1764, S.~3, Opera Omnia, Ser. I, vol. 2, S.~576 und \textbf{18} (1773) 1774, S.~185.}\endgroup\endgroup. Hieran anknüpfend hatten \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\begingroup\GPbothways{orig-34}\footnote{Mém. de l’Acad. Berlin (1767) 1769, \textbf{23}, S.~165 u. (1768) 1770, \textbf{24}, S.~181, Oeuvres II, S.~375 u. S.~655; \textit{Additions aux Élémens d’Algèbre d’Euler}, 1774, § II, VII, VIII, Oeuvres VII, S.~45, 118, 157.}\endgroup\endgroup\ und \textsc{Legendre}\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger\dagger})}\begingroup\GPbothways{orig-35}\footnote{Mém. de l’Acad. Paris (1785) 1788, S.~465.}\endgroup\endgroup\ die allgemeinere Frage nach der Darstellung einer Zahl durch einen Ausdruck von der Gestalt
\[
ax^2+bxy+cy^2
\]
behandelt und bereits eine Fülle von schönen und wichtigen Ergebnissen gewonnen, als \textsc{Gauss} vom 22. Juni 1796 an (s. Nr. 15 T.) diesen Fragen nahe trat.

Im Vergleich zu seinen Arbeiten lassen diejenigen seiner Vorgänger, so tief sie auch schon eindrangen, sich ähnlich kennzeichnen, wie es \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger\dagger\dagger})}\begingroup\GPbothways{orig-36}\footnote{\textit{Disqu. Arithm.}, praefatio, W. I, S.~6.}\endgroup\endgroup\ von \textsc{Diophants} arithmetischen Arbeiten aussagt: dass sie mehr dexteritatem quandam scitamque tractationem quam principia profundiora gewiesen und, nimis specialia, nur selten ad conclusiones generaliores geführt hätten. Das Gold zum Ringe zu zwingen war ihnen noch nicht gelungen. Erst \textsc{Gauss} entwickelte im \textls[100]{fünften Abschnitte} seiner D. A. die Theorie der quadratischen Formen methodisch von sicherer Grundlage aus und führte sie zu bis dahin ungeahnten Höhen und Gesichtspunkten. Schon die konsequente Verwendung der Bezeichnung »quadratische Form« (\textls[100]{forma secundi gradus}) für die ganze homogene Funktion zweiten Grades mit zwei oder mehr Unbestimmten rührt von \textsc{Gauss} her; \textsc{Lagrange} wie \textsc{Legendre} nennen jene Ausdrücke expressions oder formules und sprechen nur beiläufig von den Teilern eines Ausdrucks \(x^2\pm my^2\) als einer forme linéaire oder quadratique; ähnlich auch \textsc{Euler}. Übrigens nimmt \textsc{Gauss} abweichend von \textsc{Legendre} die quadratische Form in
\Xleaf{orig}{en}{25}{I 18}\ArithmeticHead{18}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}der Gestalt
\[
f(x,y)=ax^2+2bxy+cy^2,
\]
die er, wo es auf die Unbestimmten nicht ankommt, kurz mit \(f=(a,b,c)\) bezeichnet, also mit geradem mittleren Koeffizienten. Das beruht auf dem Umstande, dass \textsc{Gauss} seine Theorie auf formal algebraischer Grundlage erbaut, wo er dann durch solche Beschränkung das Auftreten gebrochener Zahlen verhütet, es macht aber andererseits mancherlei Unterscheidungen, wie diejenige der Formen in eigentlich und uneigentlich primitive u. a. notwendig, wodurch die Theorie wieder beschwert wird und manche ihrer Ergebnisse an Einfachheit verlieren. Als es später gelang, aus der algebraischen Schale der Theorie ihren eigentlich arithmetischen Kern herauszuschälen, indem man sie als Theorie des quadratischen Zahlenkörpers erfasste und so von dem ursprünglich additiv-zahlentheoretischen Probleme der Darstellung einer Zahl durch eine quadratische Form wieder zur multiplikativen Zahlentheorie zurückkehrte, der \textsc{Legendre} mit dem Begriffe des quadratischen Teilers näher verbunden geblieben war als \textsc{Gauss}, musste man jene Beschränkung wieder aufgeben\begingroup\GPbothways{orig-37}\footnote{Das Verhältnis der Untersuchungen von \textsc{Gauss} und \textsc{Legendre}, die sich in vielen Punkten berühren, wird in dem weiter unten folgenden Aufsatze von P. \textsc{Stäckel} »Gauss als Geometer« zusammenfassend dargestellt; es ist darum in diesem Aufsatze auf die Arbeiten \textsc{Legendres} zur Zahlentheorie nicht ausführlicher eingegangen worden.}\endgroup.

\Needspace{6\baselineskip}\begin{center}\bfseries 8.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss} errichtet nun das Gebäude seiner Theorie auf zwei algebraischen Grundeigenschaften der quadratischen Formen.

Die eine von ihnen ist die Identität
\[
f(x,y)\mathbin{.}f(x',y')=[(ax+by)x'+(bx+cy)y']^2-D(xy'-x'y)^2,
\]
worin \(D\), die Verknüpfung der Koeffizienten
\[
D=b^2-ac,
\]
als eine die ganze Theorie beherrschende Zahl von \textsc{Gauss} als Determinante der Form benannt worden ist; je nach ihrem Vorzeichen zerfallen die Formen in zwei Gattungen, welche vielfach ein sehr verschiedenes Verhalten zeigen.
\Xleaf{orig}{en}{26}{I 19}\ArithmeticHead{19}{R}{BINÄRE QUADRATISCHE FORMEN.}\HistoricalFoot{}{3*}\nobreak{}Aus der obigen Identität ergibt sich sogleich die zur eigentlichen Darstellung von \(n\) durch \((a,b,c)\) d. i. zur Darstellung mittels teilerfremder Werte \(x,\,y\) notwendige Bedingung, dass \(D\) quadratischer Rest von \(n\) sei, sowie die Erkenntnis, dass zwischen den vorhandenen eigentlichen Darstellungen und den Wurzeln der Kongruenz
\[
z^2\equiv D\ (\mathrm{mod.}\ n)
\]
ein enger Zusammenhang besteht, dem gemäss jede solche Darstellung als zu einer bestimmten der Kongruenzwurzeln »gehörig« bezeichnet werden darf.

Die zweite Grundeigenschaft ist die Transformation einer quadratischen Form
\[
ax^2+2bxy+cy^2
\]
mittels einer linearen ganzzahligen Substitution
\[
x=\alpha x'+\beta y',\ y=\gamma x'+\delta y'
\]
in eine andere Form
\[
a'x'^2+2b'x'y'+c'y'^2,
\]
deren Determinante
\[
D'=D\mathbin{.}(\alpha\delta-\beta\gamma)^2
\]
ist und welche unter der ersteren enthalten, insbesondere, wenn der Substitutionsmodul \(\alpha\delta-\beta\gamma=\pm1\) ist, ihr äquivalent genannt wird. Die zuerst von \textsc{Gauss} getroffene Unterscheidung solcher Äquivalenz in eine eigentliche und uneigentliche je nach dem Vorzeichen von \(\pm1\) verleiht der ferneren Entwicklung erhebliche Klarheit und Einfachheit.

Das Problem der Darstellung einer Zahl \(n\) durch eine gegebene Form \(f\) wird nunmehr zurückgeführt auf die Frage, ob diese Form mit gewissen andern Formen \(F\) mit gleicher Determinante, von denen je eine der Wurzel entspricht, zu der die Darstellung gehörig gedacht wird, äquivalent sei. Die neue Frage aber entscheidet sich durch eine zwiefache Untersuchung. Die eine von ihnen lehrt, dass eine gegebene Form durch eine Kette von sogenannten benachbarten Formen, deren jede mit der vorhergehenden eigentlich äquivalent ist, in eine ihr eigentlich äquivalente Form übergeführt werden kann, deren Koeffizienten durch gewisse Ungleichheiten beschränkt sind und welche reduziert genannt wird,
\Xleaf{orig}{en}{27}{I 20}\ArithmeticHead{20}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}womit sich dann zugleich auch eine Transformation der gegebenen Form in die reduzierte ergiebt. Diesen Umstand und dass die Anzahl der reduzierten Formen nur endlich ist, fand \textsc{Gauss} schon als von \textsc{Lagrange}\begingroup\GPbothways{orig-38}\footnote{Nouv. Mém. de l’Acad. Berlin (1773) 1775, S.~265; Oeuvres III, S.~695.}\endgroup\ nachgewiesen vor. Durch die andere Untersuchung wird festgestellt, ob zwei solche reduzierte Formen selbst einander äquivalent sind oder nicht, und im erstern Falle eine Transformation der einen in die andere gegeben. Hierdurch ermöglicht sich nicht nur die Entscheidung jener Frage für jede der gedachten Formen \(F\), sondern auch im Falle der Äquivalenz eine Transformation der gegebenen Form in jede ihr äquivalente unter diesen.

Die Bestimmung der reduzierten Formen ist aber eine ganz verschiedene, jenachdem die Determinante \(D\) eine positive (nicht quadratische) oder negative Zahl ist. Während im letztern Falle die zweite Untersuchung sehr einfach ist, bereitet sie im erstern grössere Schwierigkeit. In ihm zerfallen die reduzierten Formen in eine endliche Anzahl von Perioden benachbarter Formen, welche also einander äquivalent sind; dass aber Formen verschiedener Perioden es nicht sind, erfordert einen umständlicheren Beweis, der, wenn man auf sein Wesen sieht, auf die Entwicklung der sogenannten »Wurzeln« einer reduzierten Form in einen Kettenbruch begründet ist, wie später \textsc{Dirichlet}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-39}\footnote{Vergl. \textit{Vorlesungen über Zahlentheorie}, herausg. von \textsc{Dedekind}, 4. Aufl. 1894 § 79—82.}\endgroup\endgroup\ sehr schön und einfach klargelegt hat. Wenn nun auf dem angedeuteten Wege eine Transformation der Form \(f\) in eine der Formen \(F\) ermittelt ist, so lassen sie sich \textls[100]{sämtlich} aufstellen, sobald man alle Auflösungen der von \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{orig-40}\footnote{Comment. Acad. Petrop. \textbf{6} (1732/3) 1738, S.~175, Opera omnia, Ser. I, vol. 2, S.~6; Novi comment. Acad. Petrop. \textbf{11} (1765) 1767, S.~28; \textit{Vollständige Anleitung zur Algebra} (1770), II. Teil, II. Abschnitt, Kap. 7; Opuscula analytica I (1783), S.~310.}\endgroup\endgroup\ als \textsc{Pell}schen bezeichneten Gleichung
\[
t^2-Du^2=1
\]
anzugeben weiss. Diesen Teil der Aufgabe, der für eine negative Determinante sich unmittelbar erledigt, löste für den Fall einer positiven Determinante schon \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\begingroup\GPbothways{orig-41}\footnote{Miscell. Taur. \textbf{4} (1766/9), S.~19; Oeuvres I, S.~669; Mém. de l’Acad. Berlin (1767) 1769, \textbf{23}, S.~165, Oeuvres II, S.~375; \textit{Additions aux Elémens d’Algèbre par L. Euler}, § II, VIII, Oeuvres VII, S.~45, 157.}\endgroup\endgroup, der auch zuerst die Existenz einer Auflösung nachwies, auf Grund der Kettenbruchentwicklung für die Quadratwurzel aus \(D\). Die für den
\Xleaf{orig}{en}{28}{I 21}\ArithmeticHead{21}{R}{BINÄRE QUADRATISCHE FORMEN.}\nobreak{}gleichen Zweck von \textsc{Gauss} gegebene Analyse, von der er sagt, sie sei ex principiis omnino diversis petita, und welche durch Verbindung der Transformation einer reduzierten Form in die erste in ihrer Periode ihr gleiche mit der identischen Transformation zum Ziele gelangt, kommt gleichwohl, da die Äquivalenz der aufeinanderfolgenden reduzierten Formen mit der Äquivalenz ihrer Wurzeln identisch, die letztere aber mit jener Kettenbruchentwicklung aufs engste verbunden ist, im Wesen mit der von \textsc{Lagrange} überein.

So haben wir die Ergebnisse der von \textsc{Gauss} in streng logischer Verkettung und mit grösster Vollständigkeit unter Berücksichtigung aller Nebenumstände, wie der Formen mit quadratischer oder der Null gleicher Determinante usw., entwickelten Elemente der Theorie in der Hauptsache geschildert. Als deren Abschluss können wir die Verteilung aller Formen mit einer gegebenen Determinante auf eine endliche Anzahl von Klassen unter einander äquivalenter Formen, die übrigens schon \textsc{Lagrange}\begingroup\GPbothways{orig-42}\footnote{Nouv. Mém. de l’Acad. Berlin (1773) 1775, S.~265; Oeuvres III, S.~695.}\endgroup\ zugehört, betrachten. Aus der allgemeinen Theorie aber fliessen nun als aus ihrer eigentlich wissenschaftlichen Quelle die schon von \textsc{Fermat}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-43}\footnote{Oeuvres II, S.~403 ff.}\endgroup\endgroup\ erkannten Sätze von der Darstellbarkeit einer Primzahl von der Form \(4n+1\), von einer der Formen \(8n+1\) oder \(8n+3\), und von der Form \(6n+1\) bezw. in den Formen \(x^2+y^2,\ x^2+2y^2,\ x^2+3y^2\), von denen der erste durch \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{orig-44}\footnote{Novi Comment. Acad. Petrop. \textbf{1} (1747/8) 1750, S.~20; \textbf{4} (1752/3) 1758, S.~3; \textbf{5} (1754/5) 1760, S.~3, Opera Omnia, Ser. I, vol. 2, S.~62; 295; 328.}\endgroup\endgroup, der zweite durch \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\begingroup\GPbothways{orig-45}\footnote{Nouv. Mém. de l’Acad. Berlin (1775) 1777, S.~323, Oeuvres III, S.~759. Vgl. auch \textsc{Euler}, Novi Comment. Acad. Petrop. \textbf{6} (1756/7) 1761, S.~185, Opera Omnia, Ser. I, vol. 2, S.~459.}\endgroup\endgroup, der dritte wieder durch \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger\dagger})}\begingroup\GPbothways{orig-46}\footnote{Novi Comment. Acad. Petrop. \textbf{8} (1760/1) 1763, S.~105, Opera Omnia, Ser. I, vol. 2, S.~556.}\endgroup\endgroup\ zuerst bewiesen worden war. Den ersten derselben hat \textsc{Gauss} an einer späteren Stelle der D. A. (art. 265) noch einmal aus tieferen Prinzipien wieder hergeleitet.

\Needspace{6\baselineskip}\begin{center}\bfseries 9.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Nunmehr aber beginnt das üppig fruchtbare Neuland, um welches \textsc{Gauss}’ eigenste Forschung die Lehre von den quadratischen Formen bereichert hat. Zur Einteilung der Formen mit gegebener Determinante \(D\) in Klassen tritt
\Xleaf{orig}{en}{29}{I 22}\ArithmeticHead{22}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}hinzu die weitere Einteilung dieser Klassen in Ordnungen, je nach dem grössten gemeinsamen Teiler \(m\) der Koeffizienten \(a,\,2b,\,c\) ihrer Formen \((a,b,c)\), der für alle Formen einer Klasse derselbe ist. Hervorzuheben sind hier die eigentlich — und eventuell die uneigentlich — primitive Ordnung, für welche \(m=1\) resp. \(m=2\) ist. Die Klassen einer primitiven Ordnung zerfallen nun wieder in mehrere Geschlechter. Für alle zu \(2D\) teilerfremden Zahlen \(n\) nämlich, welche durch eine primitive Form darstellbar sind, sind ihre quadratischen Charaktere bezüglich der einzelnen Primfaktoren der Determinante und in besonderen Fällen auch bezüglich der Moduln 4 oder 8 die gleichen. Diese Einzelcharaktere, deren Anzahl \(\lambda\) heisse, bilden zusammen den Gesamtcharakter der Form und auch der Klasse, der sie angehört, und alle Klassen, deren Gesamtcharakter derselbe ist, bilden ein Geschlecht. Die Anzahl aller denkbaren Gesamtcharaktere ist \(\chi=2^\lambda\), und es entsteht die Frage, ob für jeden von ihnen ein entsprechendes Geschlecht wirklich vorhanden ist.

Zu ihrer Beantwortung dient eine eigentümliche Rechnung, deren Elemente nicht Zahlen, sondern Formenklassen sind. Sie gründet sich auf die sogenannte Zusammensetzung quadratischer Formen, für welche die oben (S.~18) eingeführte \textsc{Gauss}sche Grundformel das einfachste Beispiel ist: eine Form
\[
AX^2+2BXY+CY^2
\]
heisst aus den beiden andern:
\[
ax^2+2bxy+cy^2,\ a'x'^2+2b'x'y'+c'y'^2
\]
zusammengesetzt, wenn sie durch eine bilineare Substitution, deren Koeffizienten gewisse Bedingungen erfüllen, in ihr Produkt übergeht. Aus der von \textsc{Gauss} wieder im Gewande algebraischer Beziehungen gehaltenen ausführlichen allgemeinen Theorie solcher Zusammensetzung entnehmen wir hier nur die wesentlichsten Folgesätze. Ist \(F\) eine aus den Formen \(f,f'\) und \(F_1\) eine aus den Formen \(f_1,f'_1\) zusammengesetzte Form, so gehören \(F,\ F_1\) derselben Klasse an, wenn sowohl von \(f,f_1\) als auch von \(f',f'_1\) je dasselbe gilt. Somit darf die Klasse von \(F\) aus den Klassen von \(f,f'\) zusammengesetzt heissen.

\textsc{Gauss} fasst diese Zusammensetzung zweier Klassen \(C,\ C'\) als eine additive Verknüpfung \(C+C'\) derselben; zweckmässiger ist es, sie als eine \Xleaf{orig}{en}{30}{I 23}\ArithmeticHead{23}{R}{BINÄRE QUADRATISCHE FORMEN.}\nobreak{}Multiplikation zu fassen und die zusammengesetzte Klasse als Produkt der beiden andern durch \(C\mathbin{.}C'\) zu bezeichnen. Auf Grund dieser Definition liefert nun die Gesamtheit der primitiven Formenklassen — abgesehen etwa von den Potenzen einer primitiven Wurzel (\(\mathrm{mod.}\ p\)), auf deren Analogie \textsc{Gauss} selbst (art. 306, VI) hingewiesen hat — das erste Beispiel eines Begriffes, der bald nach \textsc{Gauss} in der gesamten Mathematik weitreichende Herrschaft eingenommen hat, des Begriffs der Gruppe, speziell der \textsc{Abel}schen Gruppe. Die Zusammensetzung der Formenklassen ist kommutativ und assoziativ; nennt man die Form \(x^2-Dy^2\) die Hauptform, die Klasse, der sie angehört, die Hauptklasse, das Geschlecht, welches die letztere enthält, das Hauptgeschlecht, so spielt die Hauptklasse bei der Zusammensetzung die Rolle der Einheit, indem jede Klasse bei der Zusammensetzung mit ihr ungeändert bleibt; zwei entgegengesetzte Klassen, nämlich solche, in denen entgegengesetzte Formen \((a,b,c),\ (a,-b,c)\) auftreten, sind einander reziprok d. h. sie setzen sich zur Hauptklasse zusammen.

Aus diesen von \textsc{Gauss} hergeleiteten Sätzen folgt nun nach einem allgemeinen für \textsc{Abel}sche Gruppen von \textsc{Kronecker}\begingroup\GPbothways{orig-47}\footnote{Berliner Monatsberichte 1870, S.~881, Werke I, S.~271.}\endgroup\ bewiesenen Satze, was speziell für die Gruppe der Formenklassen vorher schon \textsc{Schering}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-48}\footnote{\textit{Die Fundamental-Classen der zusammensetzbaren arithmetischen Formen}, Göttinger Abhandlungen \textbf{14} (1869), Werke I, S.~135.}\endgroup\endgroup\ gezeigt hat, dass alle Klassen eindeutig aus einer kleinsten Anzahl fundamentaler Klassen zusammensetzbar sind. Soweit ist aber \textsc{Gauss} noch nicht gelangt, wenigstens enthalten seine Aufzeichnungen nichts, was sich darauf bezieht; er hat nur noch an einer späteren Stelle der D. A. (in artt. 305 u. 306) sowie in einem nachgelassenen, aus dem Jahre 1801 (s. W. II, S.~268) stammenden Fragmente (W. II, S.~266) für diejenige Untergruppe, welche aus den Klassen des Hauptgeschlechtes besteht, solche Darstellung ihrer Klassen mittels fundamentaler begonnen. Lassen sie sich sämtlich durch den Zyklus \(C,\ C^2,\ C^3,\ .\,.\,.,\ C^k\) der verschiedenen Potenzen einer einzigen darstellen, so nennt er die Determinante \(D\) regulär, andernfalls irregulär, und bezeichnet, wenn dann jener Zyklus der grösste der vorhandenen ist, den Quotienten \(\frac{g}{k}\), in welchem \(g\) die Anzahl aller Klassen des Hauptgeschlechts bedeutet, als den Exponenten der Irregularität; der art. 306, VIII. (W. I, S.~374) enthält hierüber noch mancherlei Aussagen,
\Xleaf{orig}{en}{31}{I 24}\ArithmeticHead{24}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}u. a. dass die Determinante stets regulär ist, wenn \(g\) keinen quadratischen Teiler hat, dass in der wachsenden Reihe der negativen Determinanten die Menge der irregulären stets zuzunehmen scheint, usw.

\Needspace{6\baselineskip}\begin{center}\bfseries 10.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Zu den früheren Betrachtungen zurückkehrend begegnen wir der Frage nach dem Verhältnis der Anzahl der Klassen in irgend einer Ordnung \(O\) zur Anzahl der eigentlich primitiven Klassen. Es findet sich gleich der Anzahl der letzteren Formen, welche mit einer besonderen Form jener Ordnung zusammengesetzt diese Form reproduzieren. Heisst diese \((A,B,C)\), so sind das diejenigen eigentlich primitiven Formen, durch welche \(A^2\) darstellbar ist. \textsc{Gauss} hat ihre Anzahl berechnet für negative Determinanten, für positive aber nur zwischen ihr und der Fundamentalauflösung der \textsc{Pell}schen Gleichung einen Zusammenhang erkannt, den erst nach ihm \textsc{Dirichlet} klargelegt und bestimmt hat\begingroup\GPbothways{orig-49}\footnote{\textit{Recherches sur diverses applications de l’Analyse infinitésimale à la théorie des nombres} § 8, \textsc{Crelles} Journal für Mathematik \textbf{21}, 1840, S.~10, Werke I, S.~470.}\endgroup.

Ferner heben wir den Satz hervor, dass in jedem Geschlechte derselben Ordnung gleichviel Klassen befindlich sind, beschränken fortan die Betrachtung auf die eigentlich primitive Ordnung und müssen nun besonders der sogenannten Anzepsklassen gedenken, die dadurch charakterisiert sind, dass sie durch Duplikation d. i. durch Zusammensetzung mit sich selbst die Hauptklasse hervorbringen. Von grösster Wichtigkeit ist die \textsc{Gauss}sche Bestimmung ihrer Anzahl \(\alpha\), welche gleich der halben Anzahl aller angebbaren Gesamtcharaktere: \(\alpha=\frac12\chi\) gefunden wird. Andererseits ist die Anzahl aller eigentlich primitiven Klassen \(h=g\mathbin{.}\gamma\), wo \(\gamma\) die Anzahl ihrer Geschlechter, während sich zeigen lässt, dass auch \(h=\alpha\mathbin{.}\delta\) gesetzt werden kann, wenn \(\delta\) die Anzahl derjenigen unter jenen Klassen bedeutet, welche durch Duplikation entstehen können. Da alle diese aber zum Hauptgeschlechte gehören müssen, sodass \(\delta\EqualAboveLess g\) sein muss, so ergibt sich \(\gamma\EqualAboveLess\alpha\) d. h. der Satz, dass die Anzahl der Geschlechter höchstens halb so gross, wie die aller angebbaren Gesamtcharaktere, dass also für die Hälfte der letztern gewiss kein entsprechendes Geschlecht vorhanden ist.

Nur beiläufig und doch als ein Glanzpunkt in der Reihe dieser \Xleaf{orig}{en}{32}{I 25}\ArithmeticHead{25}{R}{TERNÄRE QUADRATISCHE FORMEN.\quad DER VI. ABSCHNITT DER D. A.}\HistoricalFoot{X 2.}{4}\nobreak{}Betrachtungen knüpft sich an das letztere Ergebnis, indem es auf den Fall angewandt wird, wo die Determinante eine positive oder negative Primzahl bezw. das Produkt von zwei solchen ist, der zweite, am 27. Juni 1796 (Nr. 16 T.) gefundene \textsc{Gauss}sche Beweis des Reziprozitätsgesetzes und seiner beiden Ergänzungssätze an, ein Beweis, der, in seiner Grundlage scheinbar so gänzlich fremd der Frage, auf welche er zielt, eben wegen der Verbindung ganz verschiedener Gedankenreihen, die er knüpft, als der tiefste all’ seiner Beweise des Gesetzes bezeichnet werden darf.

\Needspace{7\baselineskip}\begin{center}\textls[100]{d. Ternäre quadratische Formen.\\Der VI. Abschnitt der D. A.}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 11.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Noch tiefer dringend aber ist das von \textsc{Gauss} erkannte Mittel, um die durch den zuvor angeführten Satz nur beschränkte Anzahl \(\gamma\) der Geschlechter genau zu bestimmen. Es ist die Theorie der ternären quadratischen Formen
\[
f=ax^2+a'x'^2+a''x''^2+2bx'x''+2b'x''x+2b''xx',
\]
für welche der Ausdruck
\[
\Delta=ab^2+a'b'^2+a''b''^2-aa'a''-2bb'b''
\]
die Determinante der Form genannt wird. An sich zwar lag der verallgemeinernde Fortschritt von den binären quadratischen Formen zu den quadratischen Formen mit mehreren Unbestimmten oder auch zu Formen höheren Grades nahe genug. Immerhin hat \textsc{Gauss} mit dem am 14. Februar 1799 (Nr. 96 T.) begonnenen erfolgreichen Beschreiten dieser Richtung der weiteren Forschung ein schier unermessliches Feld gewiesen, auf welchem dann später die Bemühungen von \textsc{Eisenstein}\begingroup\GPbothways{orig-50}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{35} (1847), S.~117, Gesammelte Abhandlungen, S.~177; Berliner Monatsberichte 1852, S.~356.}\endgroup, von H. St. \textsc{Smith}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-51}\footnote{London Transactions \textbf{157} (1867), S.~255, Papers I, S.~455. Mém. Sav. Étrang. Paris \textsuperscript{(2)} \textbf{29} (1887) Nr. 1, S.~55, Papers II, S.~677.}\endgroup\endgroup\ und \textsc{Minkowski}\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{orig-52}\footnote{Mém. Sav. Étrang. Paris \textsuperscript{(2)} \textbf{29} (1887) Nr. 2, S.~159, 164.}\endgroup\endgroup\ u. A. den reichsten Ertrag geliefert haben. Für seinen Zweck bedurfte \textsc{Gauss} nur der ersten Elemente der Theorie. Diese laufen, obwohl sie mannigfaltigere
\Xleaf{orig}{en}{33}{I 26}\ArithmeticHead{26}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}Verhältnisse und neue Probleme darbieten, denjenigen der binären Formen ganz parallel.

Zur Seite einer Form \(f\) ist stets eine zweite \(F\), ihre Adjungierte, zu betrachten, deren Koeffizienten durch diejenigen der Form \(f\) bestimmt sind, deren Determinante gleich \(\Delta^2\), und deren eigene Adjungierte im wesentlichen wieder mit \(f\) selbst identisch ist. Auch hier ist dann jede Form einer reduzierten äquivalent, in welcher ebenso wie in der dazu Adjungierten die Koeffizienten durch gewisse Ungleichheiten beschränkt sind; die Anzahl der reduzierten Formen ist endlich. Neben Zahlen sind aber durch ternäre Formen auch binäre Formen darstellbar, und zwar entspricht einer Darstellung der binären Form \(\varphi=(p,q,r)\) durch eine ternäre Form \(f\) eine Darstellung ihrer Determinante \(D\) durch deren Adjungierte \(F\) und umgekehrt; die letztern Darstellungen lassen sich also auf die erstern zurückführen. Diese aber gehören wieder zu gewissen Kongruenzwurzelpaaren \(g,\,h\ (\mathrm{mod.}\ D)\), nämlich zu einer Lösung der Kongruenzen
\[
g^2\equiv\Delta p,\ gh\equiv-\Delta q,\ h^2\equiv\Delta r\ (\mathrm{mod.}\ D)
\]
oder, wie \textsc{Gauss} kurz sagt, zur Wurzel \(\sqrt{\Delta(p,-q,r)}\ (\mathrm{mod.}\ D)\), und die Aufgabe, sie sämtlich zu finden, läuft auf die andere hinaus, die ganzzahligen Transformationen der gegebenen Form \(f\) in gewisse andere, jenen Lösungen verbundene Formen mit derselben Determinante und in sich selbst zu ermitteln.

Die Lösung der letztern Aufgabe jedoch wurde von \textsc{Gauss} nicht mehr allgemein gegeben. In den D. A. findet sie sich nur noch für die Form
\[
ax^2+a'x'^2+a''x''^2
\]
mit positiven \(a,\,a',\,a''\), und in einer kurzen, in einem am 22. November 1799 begonnenen Notizhefte (Scheda Ac, S.~22) des Nachlasses enthaltenen Notiz (W. II, p. 311) für die Form \(x^2+x'^2-x''^2\). Für Formen, durch welche nur positive Zahlen darstellbar sind, hat in der Folge ein Schüler von \textsc{Gauss}, L. A. \textsc{Seeber}, ausgehend von kristallographischen Fragestellungen, diese Aufgabe wieder aufgenommen\begingroup\GPbothways{orig-53}\footnote{Siehe \textsc{Seebers} Arbeiten: \textit{Versuch einer Erklärung des innern Baues der festen Körper}, \textsc{Gilberts} Annalen der Physik \textbf{76}, 1824, S.~229 und S.~349; \textit{Untersuchung über die Eigenschaften der positiven ternären quadratischen Formen}, Freiburg im Breisgau 1831. In der ersten Arbeit wird für eine Teilung des ganzen Raumes »in kleine Parallelepipede, die sowohl einander selbst, als den parallelepipedischen Molekulen gleich sind«, das Quadrat des Abstands zweier Eckpunkte durch eine positive ternäre Form dargestellt (a. a. O. S.~353) und so eine geometrische Deutung dieser Formen gegeben. In dem Vorwort zu der Schrift von 1831 heisst es dann (S. II) in bezug auf die Aufgabe, die Kriterien für die Äquivalenz aufzustellen: »Ein Versuch, die Art, auf welche die festen Körper aus den kleinsten Teilen der Materie gebildet sind, aus den Gesetzen der Mechanik zu erklären, führte mich zur Auflösung dieser Aufgabe« und weiter (S. VIII) »Mithin ist die Theorie der positiven ternären quadratischen Formen wenigstens ein nützliches oder sogar notwendiges Hilfsmittel der Kristallographie«.}\endgroup. Seine Arbeit von 1831 bedeutete aber auch darin
\Xleaf{orig}{en}{34}{I 27}\ArithmeticHead{27}{R}{TERNÄRE QUADRATISCHE FORMEN.\quad DER VI. ABSCHNITT DER D. A.}\HistoricalFoot{}{4*}\nobreak{}einen Fortschritt über \textsc{Gauss}’ Darstellung der Theorie, dass es ihm gelungen ist, die Bedingungen für reduzierte Formen so zu fassen, dass in jeder Klasse nur eine von diesen vorhanden ist, sodass die schwierige Frage nach der Äquivalenz reduzierter Formen ganz wegfällt. \textsc{Gauss} sah sich durch seine Anzeige von \textsc{Seebers} Arbeit (Gött. gel. Anz. vom 9. Juli 1831, W. II, S.~188) veranlasst, sich aufs Neue mit den ternären quadratischen Formen zu befassen, und gab zunächst den Beweis der von \textsc{Seeber} nur induktiv gemachten Bemerkung, dass für die reduzierten Formen stets \(aa'a''<2\Delta\) sei.

\textsc{Gauss} ist aber bei dieser Gelegenheit auch auf die geometrische Deutung der Theorie der quadratischen Formen, sowohl der binären wie der ternären, eingegangen, indem er ihren Zusammenhang mit den sogenannten Zahlengittern in der Ebene und im Raume, den geometrischen Sinn der eigentlichen wie der uneigentlichen Äquivalenz sowie der zuvor angeführten \textsc{Seeber}schen Ungleichheit klarlegte und im Anschluss an \textsc{Seeber} den Wert der Theorie der ternären Formen als eines Hilfsmittels für die Kristallographie hervorhob; in einem kurzen, aus dem Juli 1831 (W. II, S.~311) stammenden Fragmente (W. II, S.~305) hat \textsc{Gauss} seine bezüglichen Andeutungen durch eine Reihe raumgeometrischer Sätze weiter ausgeführt und für die letztgenannte Disziplin verwertet. Übrigens war ihm die Vorstellung der ebenen Zahlengitter, wenigstens solcher von besonderer Art, lange vor jener späten Veröffentlichung schon vertraut. Schon die doppelte Periodizität der lemniskatischen, allgemeiner der elliptischen Funktionen, deren Untersuchung ihn bereits zu der Zeit der D. A. beschäftigte, konnte sie ihm nahe legen. Als ihm dann, mit unter dem Einflusse dieser Untersuchungen, der Gedanke kam, der Theorie der biquadratischen Reste die komplexen ganzen Zahlen \(a+bi\) zu Grunde zu legen, boten sich ihm die quadratischen, bei den kubischen Resten auch die parallelogrammatischen Zahlengitter dar, von denen er sowohl
\Xleaf{orig}{en}{35}{I 28}\ArithmeticHead{28}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}in seinen Abhandlungen W. II, S.~65 u. 93, wie in den nachgelassenen Schriftstücken W. II, S.~313—374 und VIII, S.~18 verschiedentlich Gebrauch gemacht hat; desgleichen auch bei dem geometrischen Hilfssatze W. II, S.~271, 277, auf welchen er seine Bestimmung der Klassenanzahl quadratischer Formen stützt. In der Theorie der letztern aber, wie die D. A. sie enthalten, tritt die gedachte geometrische Vorstellung nirgends zu Tage, so wenig wie die damit verwandte Zerlegbarbeit der Formen in irrationale Linearfaktoren, zu der namentlich die Lehre von der Komposition der Formen den besten Anlass bot\begingroup\GPbothways{orig-54}\footnote{Es möge hier noch darauf hingewiesen werden, dass \textsc{Euler} (\textit{Vollständige Anleitung zur Algebra} II, 1770, 2. Abschnitt, 11. und 12. Kapitel, Opera omnia, Ser. I, vol. 1, S.~414 ff.) und \textsc{Lagrange} (siehe dessen \textit{Additions aux Élémens d’Algèbre d’Euler}, 1774, § IX, Oeuvres VII, S.~164) die irrationalen Linearfaktoren einer binären quadratischen Form herangezogen haben, um Fälle zu finden, unter denen eine solche Form ein Quadrat oder sonst irgend eine Potenz darstellt. \textsc{Lagrange} hat a. a. O. auch die Zusammensetzung binärer quadratischer Formen, wie überhaupt solcher Formen, die sich in Linearfaktoren zerlegen lassen, mit sich selbst bewerkstelligt, indem er von dieser Zerlegung ausgeht und die Linearfaktoren dann in abgeänderter Reihenfolge mit einander multipliziert.}\endgroup; erst \textsc{Dirichlet}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-55}\footnote{\textsc{Crelles} Journal f. Mathem. \textbf{19} (1839), S.~324 und \textbf{24} (1842) S.~291, Werke I, S.~411 und S.~533.}\endgroup\endgroup\ hat von der letzteren ausgiebigeren Gebrauch gemacht und in neuerer Zeit hat F. \textsc{Klein}\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{orig-56}\footnote{Göttinger Nachrichten 1893, S.~106, ausführlicher in den Autographierten Vorlesungsheften: \textit{Ausgewählte Kapitel der Zahlentheorie} (1895/6) II 1897, S.~118.}\endgroup\endgroup\ gezeigt, wie schön die Zahlengitter zur Veranschaulichung der Kompositionslehre benutzt werden können. Welche ganz neuen arithmetischen Probleme aber aus der Gittervorstellung entspringen, hat dann \textsc{Minkowski} in seiner \textit{Geometrie der Zahlen} (Leipzig, 1896) und in den bezüglichen späteren Arbeiten in weitem Umfange entwickelt.

\GaussNewcommand{\ThreeHollowSquares}{\tikz[baseline=-.3ex,x=1ex,y=1ex,line width=.09ex]{\draw(0,0)rectangle(.65,.65);\draw(1.3,0)rectangle(1.95,.65);\draw(.65,1)rectangle(1.3,1.65);}}
\Needspace{6\baselineskip}\begin{center}\bfseries 12.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In den D. A. leistet die Theorie der ternären quadratischen Formen aber den ebenso wichtigen Dienst, durch ihre Anwendung auf die Darstellung einer binären Form durch die besondere ternäre Form \(x^2-2x'x''\) erkennen zu lassen, dass jede Klasse des Hauptgeschlechts binärer Formen durch Duplikation entsteht, mithin \(\delta=g\), also auch \(\gamma=\alpha=\frac12\chi\) und somit für die eine Hälfte aller Gesamtcharaktere stets ein dem betreffenden Charakter entsprechendes Geschlecht vorhanden ist. Das Reziprozitätsgesetz gestattet auch, diese Hälfte der Gesamtcharaktere näher zu bestimmen; sie umfasst diejenigen, für welche
\Xleaf{orig}{en}{36}{I 29}\ArithmeticHead{29}{R}{TERNÄRE QUADRATISCHE FORMEN.\quad DER VI. ABSCHNITT DER D. A.}\nobreak{}\(\left(\frac{D}{n}\right)=1\) ist, wenn \(n\) eine durch eine Form des entsprechenden Geschlechts darstellbare, zu \(2D\) teilerfremde Zahl bedeutet.

\textsc{Gauss} hat sich nicht getäuscht, wenn er (art. 287 Schluss) meinte, diese so einfach lautenden und doch so tief wurzelnden Sätze zu den allerschönsten der ganzen Arithmetik rechnen zu dürfen.

Nachdem \textsc{Gauss} diesen hochbedeutsamen Punkt festgestellt hatte, führte ihn die Theorie der ternären Formen auch zu andern schönen Ergebnissen. Er bestimmte die Anzahl eigentlicher Darstellungen sowohl einer Zahl wie einer binären Form als Summe dreier Quadrate. Während für die Zahlen von den Formen \(8\kappa,\ 8\kappa+4,\ 8\kappa+7\) keine solche möglich ist, lässt jede andere Zahl \(n\) eine Anzahl von Darstellungen zu, welche bemerkenswerter Weise von der Anzahl der Klassen im Hauptgeschlechte derjenigen binären Formen abhängt, deren Determinante \(-n\) ist. So lieferte schon \textsc{Gauss} ein ausgezeichnetes Beispiel viel allgemeinerer Ergebnisse, zu denen nach ihm namentlich H. St. \textsc{Smith} und \textsc{Minkowski} gelangt sind und bei denen der von \textsc{Eisenstein}\begingroup\GPbothways{orig-57}\footnote{\textsc{Crelles} Journal f. Mathematik \textbf{35} (1847), S.~120; \textbf{41} (1850), S.~151.}\endgroup\ neu eingeführte Begriff des Masses von Formen oder Darstellungen als bestimmend in den Vordergrund tritt.

In Ea5 des Nachlasses (W. X 1, S.~80) findet sich ein Satz und Bruchstücke zu seinem Beweise, der als Vorläufer zu dem berühmten Satze der D. A. art. 291 betrachtet werden kann. Aus der Darstellung als Summe dreier Quadratzahlen folgerte \textsc{Gauss} dann leicht auch den zuvor noch unbewiesenen \textsc{Fermat}schen Satz, dass jede Zahl als Summe dreier Dreieckszahlen darstellbar sei. Das {ΕΥΡΗΚΑ}, mit welchem \textsc{Gauss} in Nr. 18 T. unter dem 10. Juli 1796 seinen auf diesen Satz bezüglichen Fund hervorhebt, lässt auf den Wert schliessen, den er ihm beigemessen hat, und gestattet die Folgerung, dass, was er gefunden, neu für ihn war. Wenn es die induktive Tatsache des \textsc{Fermat}schen Ausspruchs war, so musste er ihm damals also noch unbekannt sein. Ein direkter, von der Theorie der ternären quadratischen Formen unabhängiger Beweis ist es gewiss nicht gewesen, ihn würde \textsc{Gauss} sicherlich in seinen D. A. mitgeteilt haben. Andererseits zeigt zwar Nr. 17 T. vom 3. Juli 1796, dass er damals wenigstens schon mit der besonderen ternären Form \(x^2+x'^2+x''^2\) sich befasst und für diese gefunden, was später, als er
\Xleaf{orig}{en}{37}{I 30}\ArithmeticHead{30}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}die Theorie der ternären quadratischen Formen regelrecht durchführte, in art. 280 allgemein von ihm festgestellt worden ist. Da er aber für die Sätze der artt. 288, 289 über die Darstellung von Zahlen durch jene Form erst viel später (April 1798, Nr. 84 T.) den sicheren Boden fand (das betreffende Resultat ist zu art. 288 erforderlich), bleibt die Annahme eines Induktionsschlusses wahrscheinlich, es müsste denn \textsc{Gauss} insbesondere der Darstellbarkeit der Zahlen \(8n+3\) irgendwie schon gewiss geworden sein und aus ihr den \textsc{Fermat}schen Satz wie in den D. A. gefolgert haben. Vielleicht findet letztere Meinung eine Stütze in der Bemerkung: »Cap. 5. In demonstratione nostra de connexione discerptionum in \ThreeHollowSquares\ et formarum [Linearformen?] ad formas ubi \(\alpha=8n+3\) respiciendum«, welche nebst mehreren anderen unter der Überschrift: »Inserenda in opere meo de Residuis« (wohl einer frühen oder erst beabsichtigten Niederschrift seiner D. A.) bei \textsc{Gauss}’ Auszügen aus den Miscell. Taurin. vol. I—IV zu finden ist. Übrigens liest man auch schon in \textsc{Gauss}’ durchschossenem Exemplar von \textsc{Leiste}, \textit{Arithmetik und Algebra} zu S.~68 (W. X 1, S.~78) den Satz »Jede Zahl besteht aus drei Trigonalzahlen« und im Anschluss daran die Angabe, dass jede Zahl von den Formen \(8n+1,\ 8n+3,\ 8n+5\) als Summe von drei, jede Zahl von der Form \(8n+7\) als Summe von vier Quadraten darstellbar sei, mit Angabe zugleich von deren Parität oder Imparität.

Ferner gewährte die allgemeine Theorie der ternären Formen die Herleitung der Bedingungen für die Auflösbarkeit der Gleichung
\[
ax^2+a'x'^2+a''x''^2=0,
\]
die ebenfalls in \textsc{Leiste} zu S.~111 (W. X 1, S.~86) ausgesprochen sind\begingroup\GPbothways{orig-58}\footnote{Diese Bedingungen waren schon früher von \textsc{Legendre} angegeben worden, siehe dessen \textit{Recherches d’Analyse indéterminée}, 3. article, Histoire de l’Académie de Paris (1785) 1788, Mémoires, S.~507.}\endgroup, sowie eine Methode zur Auflösung der allgemeinen Gleichung zweiten Grades mit zwei Unbestimmten in rationalen Werten der letztern, während ihre ganzzahlige Auflösung schon an früherer Stelle der D. A. (art. 216 sqq.) mittels Zurückführung auf die Darstellung einer ganzen Zahl durch eine binäre Form geleistet worden war. Die Aufgabe, die allgemeine Gleichung
\[
ax^2+a'x'^2+a''x''^2+2bx'x''+2b'x''x+2b''xx'=0
\]
\Xleaf{orig}{en}{38}{I 31}\ArithmeticHead{31}{R}{TERNÄRE QUADRATISCHE FORMEN.\quad DER VI. ABSCHNITT DER D. A.}\nobreak{}in ganzen Zahlen zu lösen, findet sich kurz skizziert auch in einem im Juli 1800 begonnenen Notizbüchlein des Nachlasses (Scheda Ae, S.~4, 5, abgedruckt W. X 1, S.~88) behandelt und auf dieselben Prinzipien zurückgeführt, welche \textsc{Gauss} für die Auflösung der genannten einfacheren Gleichung benutzt hat. Es ist dabei bemerkenswert, dass er die Bedingungen für ihre Auflösbarkeit, die aus den für jene einfachere Gleichung geltenden ableitbar und zuerst von H. St. \textsc{Smith}\begingroup\GPbothways{orig-59}\footnote{Proceed. of the R. Soc. London \textbf{13}, S.~110, Papers I, S.~410.}\endgroup\ bekannt gemacht worden sind, a. a. O. in völliger Übereinstimmung mit dem Letztern ausgedrückt hat.

Noch sei bemerkt, dass aus einer kurzen Notiz des Nachlasses (Ed 3, abgedruckt W. X 1, S.~92) hervorgeht, dass \textsc{Gauss} auch schon quadratische Formen von der Art, die man \textsc{Hermite}sche nennt, betrachtet hat (siehe a. a. O. S.~94). Dort gibt er die Transformation einer Form
\[
axx'+bx'y+b'xy'+cyy'
\]
mit reellen \(a,c\) und konjugiert komplexen \(b,b'\), für welche er \(\Delta=bb'-ac\) als Determinante benennt, mittels der Substitution
\[
\begin{aligned}
x&=-u,\ y=t+mu\\
x'&=-u',\ y'=t'+m'u',
\end{aligned}
\]
wobei die akzentuierten Grössen die konjugiert imaginären zu den nicht akzentuierten sind. Eine andere Notiz über »duplicierte quadratische Formen«, in welcher auch schon die kubische Form
\[
x^3+ny^3+n^2z^3-3nxyz
\]
auftritt (im Handbuche 18, Bd, vom Oktober 1805, S.~151) deutet durch den dort auftretenden Ausdruck
\[
a+b\sqrt{-3}\mathbin{.}x+c\sqrt{-7}\mathbin{.}y+d\sqrt{21}\mathbin{.}xy
\]
auf eine Beschäftigung mit den biquadratischen Formen hin, welche Normen komplexer, aus zwei Quadratwurzeln gebildeter Zahlen sind. Dies bestätigt eine Notiz in einem der \textsc{Gauss}schen Handexemplare der D. A., nach welcher jede Primzahl von der Form \(8n+1\) als Norm der komplexen Zahl
\Xleaf{orig}{en}{39}{I 32}\ArithmeticHead{32}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}
\[
\alpha+\beta\sqrt{-1}+\gamma\sqrt{-2}+\delta\sqrt{-1}\sqrt{-2}
\]
in der Gestalt
\[
p=(\alpha^2+\beta^2-2\gamma^2-2\delta^2)^2+8(\alpha\gamma+\beta\delta)^2
\]
darstellbar sei.

\textls[100]{Der sechste Abschnitt} der D. A. enthält nur einige Anwendungen des Vorhergehenden teils zur Zerlegung eines Bruchs \(\frac{m}{n}\) in sogenannte Partialbrüche, deren Nenner die in \(n\) enthaltenen Primzahlpotenzen sind, teils zu seiner Entwicklung in einen periodischen Dezimalbruch und zur Bestimmung der Grösse von dessen Periode aus den Exponenten, zu welchen die Zahl 10 bezüglich jener Potenzen als Moduln gehört; ferner Methoden zur Unterscheidung der Primzahlen von den zusammengesetzten Zahlen und im Zusammenhange damit zur Lösung der Kongruenz \(x^2\equiv A\ (\mathrm{mod.}\ M)\), der Gleichung \(mx^2+ny^2=A\) u. s. w., was alles mehr praktisches als theoretisches Interesse erweckt.

\begin{center}\bfseries e.\quad\textls[100]{Kreisteilung}\begingroup\GPbothways{orig-60}\footnote{Vergl. die einschlägigen Abschnitte der weiter unten folgenden Aufsätze »Über Gauss’ algebraische Arbeiten« von K. \textsc{Hensel} und »Gauss als Geometer« von P. \textsc{Stäckel}.}\endgroup.\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 13.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Der \textls[100]{Fortgang zum siebenten Abschnitte} der D. A. führt uns nun zu Ergebnissen, welche wohl unter \textsc{Gauss}’ arithmetischen Entdeckungen das vielseitigste Interesse darbieten. Eigentlich nur eine ganz einfache Anwendung eines elementaren arithmetischen Satzes, sind sie gleichwohl zur Quelle der schönsten zahlentheoretischen Erkenntnisse geworden, ja schliesslich zur Grundlage der stolzesten Gebilde, welche die neuere Zahlentheorie in ihrer Lehre von den Zahlenkörpern und deren Idealen geschaffen hat. Andererseits aber hat eben jene Anwendung die engste Verbindung herbeigeführt zwischen der höheren Arithmetik auf der einen, und der Theorie der algebraischen Gleichungen auf der anderen Seite, und wieder durch die Natur der in Frage kommenden Gleichungen jene Wissenschaft auch als Ursprung tiefliegender Wahrheiten der Geometrie erwiesen, eines Gebietes, das an sich gänzlich ihr
\Xleaf{orig}{en}{40}{I 33}\ArithmeticHead{33}{R}{KREISTEILUNG.}\HistoricalFoot{X\textsubscript{2}.}{5}\nobreak{}abseits zu liegen schien. Hatte die Lösung der Aufgabe, die Kreisperipherie in eine Anzahl gleicher Teile zu teilen, völlig auf dem Standpunkte beharrt, den sie vor 2000 Jahren schon erreicht und auf dem sie scheinbar sich erschöpft hatte, so lehrte jene arithmetische Anwendung neben den schon bekannten noch mancherlei Teiler kennen, für welche die Aufgabe ebenfalls mit Zirkel und Lineal ausführbar ist, insbesondere die Konstruktion des regelmässigen Siebzehnecks. Wie ein neuer glänzender Stern am Firmamente musste diese Entdeckung Aufsehen erregen, und \textsc{Gauss} selbst schätzte sie gebührend hoch ein, indem er damit sein \textit{Tagebuch} begann und von seinem am 30. März 1796 (Nr. 1 T.) gefundenen Forschungsresultate in Nr. 66 des Intelligenzblatts der allgemeinen Litteraturzeitung vom 1. Juni 1796 (W. X 1, S.~3) unter dem Datum des 18. April schon vor der Veröffentlichung seiner erst teilweise fertigen Theorie Kenntnis gab.

Wie \textsc{Gauss} zu seiner Theorie geführt sein mag? Kaum wohl von Seiten der Geometrie, der sein Interesse, will man \textsc{Sartorius v. Waltershausen} glauben\begingroup\GPbothways{orig-61}\footnote{\textit{Gauss zum Gedächtniss}, Leipzig 1856, S.~80, 81.}\endgroup, in seiner Jugend weniger zugewendet war, wahrscheinlicher durch algebraische Studien, welchen er ohne Zweifel neben seinen arithmetischen schon frühzeitig obgelegen hat und aus denen dann seine Doktorarbeit (1799, W. III, S.~1) hervorgegangen ist. Welche Gleichung höheren Grades konnte ihm näher liegen, als die Gleichung \(x^p=1\), deren Wurzeln dann das Problem der Kreisteilung von selber in den Gesichtskreis zogen! Wie bedeutsam erscheint dabei, dass \textsc{Gauss} diese einfachere Gleichung jenen andern, durch welche die trigonometrischen Funktionen von \(\frac{2\pi}{p}\) selbst bestimmt werden, vorzog, obwohl ihre Wurzeln zu den imaginären Grössen zählen, deren Bürgerrecht in der Wissenschaft damals noch so umstritten war, dass er sie in seiner Doktorarbeit geflissentlich vermied.

Bedenkt man aber, dass in Kap. 6 der A. R. die Theorie der \textls[100]{Gleichung} \(x^p=1\) erst derjenigen der \textls[100]{Kongruenz} \(x^p\equiv1\) nachfolgt und dass die Methode zur Auflösung dieser Kongruenz das genaue Vorbild für die Auflösung der Kreisteilungsgleichung ist, so darf man wohl auf den rein \textls[100]{arithmetischen} Ursprung von \textsc{Gauss}’ Beschäftigung mit der letzteren schliessen. Ist doch das Prinzip seiner Methode von dieser Art. Die Wurzeln jener Gleichung oder
\Xleaf{orig}{en}{41}{I 34}\ArithmeticHead{34}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}genauer der Gleichung
\[
X=\frac{x^p-1}{x-1}=0,
\]
die, wenn wir
\[
r=\cos\frac{2\pi}{p}+\sqrt{-1}\sin\frac{2\pi}{p}
\]
setzen, durch die Potenzen \(r,r^2,r^3,\ldots,r^{p-1}\) dargestellt sind, zeigen, wenn \(p\) als eine ungerade Primzahl vorausgesetzt wird, auf Grund des arithmetischen Satzes, dass die Potenzen \(1,g,g^2,\ldots g^{p-2}\) einer primitiven Wurzel \(g\ (\mathrm{mod.}\ p)\) den Resten \(1,2,3,\ldots,p-1\), von der Ordnung abgesehen, kongruent sind, das eigentümliche Verhalten, dass bei der zyklischen Anordnung \(r,r^g,r^{g^2},\ldots,r^{g^{p-2}}\) jede die gleiche rationale Funktion (nämlich die \(g^{\mathrm{te}}\) Potenz) der vorhergehenden ist. \textls[100]{Mit dieser Einsicht war der schöpferische Gedanke\linebreak{} gewonnen, aus welchem die ganze \textsc{Gauss}sche Theorie der Kreisteilungsgleichung entsprang.}

Die Verallgemeinerung der \textsc{Gauss}schen Betrachtung, welche wir \textsc{Abel} verdanken\begingroup\GPbothways{orig-62}\footnote{Siehe \textsc{Crelles} Journal für Mathematik \textbf{4} (1829), S.~131, Oeuvres, nouvelle édition I, S.~478.}\endgroup, liess später die algebraische Auflösbarkeit aller Gleichungen erkennen, deren Wurzeln analoge Eigenschaft zeigen, und eröffnete den Weg zu den bahnbrechenden Ergebnissen von \textsc{Galois} und \textsc{Kronecker} über die algebraische Auflösung der Gleichungen, deren wir uns jetzt erfreuen. Übrigens war sich \textsc{Gauss} selbst schon zur Zeit der D. A. bewusst, dass seine Methode zur Auflösung der Kreisteilungsgleichung viel weiter reiche. Im art. 335 weist er in dieser Hinsicht auf die Funktionen hin, die aus dem Integrale
\[
\int\frac{dx}{\sqrt{1-x^4}}
\]
entspringen und für die Lemniskate gleiche Bedeutung haben, wie die trigonometrischen für den Kreis, und er hat nach den Angaben seines Tagebuchs schon am 19. März 1797 (Nr. 60 T.) die Gleichung untersucht, die zur Teilung der Lemniskate dient, und am 21. desselben Monats (Nr. 62 T.) die Tatsache festgestellt, dass die Fünfteilung auch für diese Kurve geometrisch mittels Zirkel und Lineal ausführbar ist.

\par
\Needspace{8\baselineskip}\Xleaf{orig}{en}{42}{I 35}\ArithmeticHead{35}{R}{KREISTEILUNG.}\HistoricalFoot{}{5*}
\Needspace{6\baselineskip}\begin{center}\bfseries 14.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss}’ Methode beruht nun einerseits auf der Irreduzibilität der Gleichung \(X=0\), für welche er in art. 341 der D. A. den ersten der vielen Beweise gab, die man jetzt dafür kennt; nach Nr. 40 des \textit{Tagebuchs} war er aber erst am 9. Oktober 1796 im Besitze dieses Beweises und hat dann (Nr. 136 T.) am 12. Juni 1808 auch für die Irreduzibilität der Gleichung, welche die primitiven \(p^{\mathrm{ten}}\) Wurzeln der Einheit bestimmt, falls \(p\) eine zusammengesetzte Zahl ist, einen Beweis gehabt. Diese Gleichung selbst sowie einige Grundgedanken des Beweises finden sich in dem im Oktober 1805 begonnenen und über 1808 hinaus fortgeführten Handbuche (18, Bd) des \textsc{Gauss}schen Nachlasses (siehe W. X 1, S.~116); man darf mithin wohl der betreffenden Notiz auch jenes Datum des Tagebuchs beilegen.

Der andere Grundpfeiler seiner Theorie ist die Einteilung der Wurzeln in sogenannte Perioden. Ist \(p-1=e\mathbin{.}f\), so erhält man \(e\) Perioden von \(f\) Gliedern:
\[
\begin{gathered}
\eta_i=r^{g^i}+r^{g^{i+e}}+r^{g^{i+2e}}+\ldots+r^{g^{i+(f-1)e}}\\
(i=0,1,2,\ldots,e-1).
\end{gathered}
\]
Sie sind die Wurzeln einer Gleichung \(X_e=0\) vom \(e^{\mathrm{ten}}\) Grade, deren Koeffizienten rationale ganze Zahlen sind, und welcher dieselbe charakteristische Grundeigenschaft zukommt, wie der Gleichung \(X=0\), nämlich dass in der zyklischen Anordnung \(\eta_0,\eta_1,\eta_2,\ldots,\eta_{e-1}\) ihrer Wurzeln jede die gleiche rationale Funktion von der vorhergehenden ist. Diese Gleichung gestattet somit eine entsprechende Behandlung. Zerlegt man die \(f\)-gliedrigen Perioden, indem man \(e=e'\mathbin{.}f'\) setzt, jede in \(e'\) Perioden von \(f'\) Gliedern, so sind die \(e'\) Perioden
\[
\begin{gathered}
\eta'_i=r^{g^i}+r^{g^{i+ee'}}+\ldots+r^{g^{i+(f'-1)ee'}},\\
(i=0,1,2,\ldots,e'-1)
\end{gathered}
\]
welche die Periode \(\eta_0\) zusammensetzen, die Wurzeln einer Gleichung \(X'_{e'}=0\) vom Grade \(e'\), deren Koeffizienten rational (genauer: linear) durch die \(f\)-gliedrigen Perioden ausdrückbar und somit nach Auflösung der Gleichung \(X_e=0\) bekannt sind. Auch diese Gleichung ist von demselben Charakter, wie die
\Xleaf{orig}{en}{43}{I 36}\ArithmeticHead{36}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}vorigen, und kann daher ebenso behandelt werden, u. s. w. Hiernach kommt, wenn irgendwie
\[
p-1=ee'e''\ldots e^{(\nu-1)}
\]
gesetzt wird, die Auflösung der Kreisteilungsgleichung darauf zurück, der Reihe nach die Hilfsgleichungen
\[
X_e=0,\ X'_{e'}=0,\ldots,X^{(\nu-1)}_{e^{(\nu-1)}}=0
\]
von den Graden \(e,e',\ldots,e^{(\nu-1)}\) aufzulösen. Man erhält die Hilfsgleichungen kleinsten Grades, wenn man \(p-1\) als Produkt von Primzahlpotenzen:
\[
p-1=a^\alpha b^\beta\ldots c^\gamma
\]
darstellt, und hat dann \(\alpha\) Gleichungen vom Grade \(a\), \(\beta\) Gleichungen vom Grade \(b,\ldots,\gamma\) Gleichungen vom Grade \(c\) zu lösen. Nur in dem Falle \(p=2^{2^k}+1\) sind alle Hilfsgleichungen quadratisch, die Kreisperipherie also mittels Zirkel und Lineal in \(p\) gleiche Teile zerlegbar; in jedem andern Falle tritt mindestens eine Hilfsgleichung höheren Grades auf, und mit gesperrtem Druck ist in art. 365 von \textsc{Gauss} bemerkt worden, dass sie dann auf keine Weise zu vermeiden oder zu erniedrigen ist (omni rigore demonstrare possumus, has aequationes elevatas nullo modo nec evitari nec ad inferiores reduci posse). Dieser Passus ist offenbar dem Werke noch in letzter Stunde während des Drucks eingefügt worden, da (nach Nr. 116 T.) \textsc{Gauss} erst am 6. April 1801 zu solcher Gewissheit gelangte, die D. A. aber im Sommer dieses Jahres erschienen, und er zeigt, wie tiefe Blicke \textsc{Gauss} schon in die algebraische Auflösung der Gleichungen getan haben muss. Der Beweis selbst ist aber weder in den Schriften noch im Nachlasse von \textsc{Gauss} vorhanden. Das Siebzehneck gehört zu den erstbezeichneten Fällen, ist also mit Zirkel und Lineal konstruierbar; es ist in Übereinstimmung mit der \textsc{Gauss}schen Theorie zuerst von \textsc{Paucker}, dann von \textsc{Erchinger} rein geometrisch konstruiert worden\begingroup\GPbothways{orig-63}\footnote{\textsc{Magnus Georg v. Paucker}, \textit{Geometrische Verzeichnung des regelmässigen 17-Ecks und 257-Ecks in den Kreis}, Jahresverhandlungen der Kurländischen Gesellschaft für Litteratur und Kunst \textbf{2}, 1822, S.~160—219; \textit{Die ebene Geometrie der geraden Linie und des Kreises} I, Königsberg 1823, S.~187. Die Abhandlung von \textsc{Johannes Erchinger}, über die \textsc{Gauss} 1825 in den Göttingischen gelehrten Anzeigen berichtet hat (siehe W. II, S.~186), ist wie es scheint überhaupt nicht gedruckt worden. Diese Vermutung stützt sich auf eine Bemerkung, die der Tübinger Professor der Rechte \textsc{Heinrich Schrader} in einem an \textsc{Gauss} gerichteten Briefe vom 1. September 1825 macht. Der Brief handelt eingehend von \textsc{Erchingers} Lebensschicksalen und von seinem in Rede stehenden Aufsatz, von dem gesagt wird: »dass er ohne neue Ausarbeitung der äussern Form nach kaum druckreif sein mögte«. Als älteste Konstruktion des regelmässigen Siebzehnecks dürfte die aus dem Jahre 1802 stammende und W. X 1, S.~120 zum ersten Male veröffentlichte des Tübinger Professors der Mathematik \textsc{Christoph Friedrich v. Pfleiderer} anzusehen sein.}\endgroup.

\par
\Needspace{8\baselineskip}\Xleaf{orig}{en}{44}{I 37}\ArithmeticHead{37}{R}{KREISTEILUNG.}
\Needspace{6\baselineskip}\begin{center}\bfseries 15.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss} hat aber ferner jede der Hilfsgleichungen auf eine reine Gleichung zurückzuführen gelehrt, indem er sich dazu der Resolvente von \textsc{Lagrange} bediente. Die Verwendung der Resolvente ist in \textsc{Gauss}’ \textit{Tagebuch} (Nr. 65, 66 T.) auf den 17. Juli 1797 datiert, denn die dort angegebene deductio secunda ist nichts anderes, als die in art. 360 der D. A. gelehrte Methode, wie aus dem Passus: »quae theoriam secundam aequationum purarum in art. 360 D. A. inchoatam magis illustrant« (W. II, S.~263, Ende von Nr. 18) deutlich hervorgeht, während mit der Notiz Nr. 55 T. vom 19. Januar 1797 die \textls[100]{erste} Methode der sukzessiven Hilfsgleichungen gemeint sein dürfte.

Übrigens tritt der Gedanke an das Mittel der Resolvente schon früher (am 17. Sept. 1796, Nr. 37 T.) anscheinend selbständig bei \textsc{Gauss} auf, wie er denn auch andere, elementarere Stücke der Lehre von den Gleichungen, wie die \textsc{Newton}schen Formeln (Nr. 6 T. 23. Mai 1796; Nr. 28 T. 21. Aug. 1796) die nebst ihrer Umkehrung sich in \textsc{Leiste}, \textit{Arithm. u. Algebra} zu S.~6 u. 7 notiert finden (siehe W. X 1, S.~127), und Anderes für die Entwicklung seiner Kreisteilungstheorie sich erst selbst zurechtgelegt zu haben scheint. Setzt man nun, unter \(R\) eine primitive \(e^{\mathrm{te}}\) Einheitswurzel verstehend,
\[
\begin{gathered}
\relax[r,R^i]=r+R^i r^g+R^{2i}r^{g^2}+\ldots+R^{(p-2)i}r^{g^{p-2}},\\
(i=1,2,\ldots,e-1)
\end{gathered}
\]
wofür auch
\[
\begin{gathered}
\relax[r,R^i]=\eta_0+R^i\eta_1+R^{2i}\eta_2+\ldots+R^{(e-1)i}\eta_{e-1}\\
(i=1,2,\ldots,e-1)
\end{gathered}
\]
geschrieben werden kann, so findet sich
\[
[r,R^i]^e=T_i,
\]
\Xleaf{orig}{en}{45}{I 38}\ArithmeticHead{38}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}wo \(T_i\) gleichzeitig mit der Wurzel \(R\) als bekannt betrachtet werden kann. Durch Auflösung dieser \(e-1\) reinen Gleichungen \(e^{\mathrm{ten}}\) Grades und mit Zuhilfenahme der Gleichung \([r,1]=-1\) findet sich dann sogleich
\[
\eta_0=\frac1e\bigl(-1+\sqrt[e]{T_1}+\sqrt[e]{T_2}+\ldots+\sqrt[e]{T_{e-1}}\bigr),
\]
d. i. die Auflösung der Gleichung \(X_e=0\), und ähnlicherweise werden die übrigen Hilfsgleichungen gelöst. Die allzugrosse Vieldeutigkeit dieser Formel beschränkt man auf das zutreffende Mass, wenn man beachtet, dass allgemein auch der Ausdruck
\[
[r,R^i]\mathbin{.}[r,R]^{e-i}=T^{(i)}
\]
eine bekannte Grösse ist, sodass die vorige Formel auch in die Gestalt
\[
\eta_0=\frac1e\biggl(-1+\sqrt[e]{T_1}+\frac{T^{(2)}}{T_1}\mathbin{.}(\sqrt[e]{T_1})^2+\ldots+\frac{T^{(e-1)}}{T_1}\mathbin{.}(\sqrt[e]{T_1})^{e-1}\biggr)
\]
gesetzt werden kann, aus welcher dann die übrigen Perioden \(\eta_1,\eta_2,\ldots,\eta_{e-1}\) hervorgehen, wenn der einen noch auftretenden Wurzel ihre sämtlichen Werte beigelegt werden. Nur irrtümlicherweise konnte, wie \textsc{Gauss} bemerkt hat (W. II, S.~249), \textsc{Lagrange}\begingroup\GPbothways{orig-64}\footnote{\textit{Traité de la résolution des équations numériques}, 2. éd, 1808, Note XIV, art. 41, Oeuvres VIII, S.~367.}\endgroup\ die erstere Formel als die vorzüglichere bezeichnen. Der hierbei auftretende Zweifel, ob \(T_1=[r,R]\) auch nicht Null sei, kann, wie schon \textsc{Gauss} bemerkt, aber nicht weiter bewiesen hat, behoben werden. Auch gab schon \textsc{Gauss} (W. II, S.~252) in einer Abhandlung, welche aus dem Jahre 1808 stammt (W. II, S.~265, Bemerkungen), den später von \textsc{Jacobi} u. A. hergeleiteten Summen-Ausdruck für den Quotienten
\[
\frac{[r,R^i]\mathbin{.}[r,R^k]}{[r,R^{i+k}]},
\]
insbesondere auch die Formel
\[
[r,R^i]\mathbin{.}[r,R^{-i}]=(-1)^i\mathbin{.}p
\]
und zeigte (W. II, S.~250), dass zur Bestimmung von \(\sqrt[e]{T_1}\) bei Hinzunahme der \(e^{\mathrm{ten}}\) Einheitswurzeln, d. h. neben der Teilung der ganzen Peripherie in \(e\) gleiche Teile, die Teilung eines gegebenen Winkels in ebensoviel gleiche Teile
\Xleaf{orig}{en}{46}{I 39}\ArithmeticHead{39}{R}{KREISTEILUNG.}\nobreak{}nebst der Ausziehung der Quadratwurzel aus einer bekannten Grösse genügt. Insonderheit erfordert die Auflösung der Kreisteilungsgleichung \(X=0\) selbst, d. h. die Teilung des Kreises in \(p\) gleiche Teile, nur die Teilung des Kreises und die eines dann gegebenen Winkels in \(p-1\) gleiche Teile nebst der Ausziehung der Quadratwurzel aus einer bekannten Grösse, nämlich aus \(p\).

Die Wurzeln von \(X=0\), welche einer der \(f\)-gliedrigen Perioden \(\eta_i\) angehören, sind Wurzeln einer anderen Gleichung vom Grade \(f\), deren Koeffizienten linear durch die Perioden \(\eta_i\) ausdrückbar sind. Daher zerfällt, wenn die letzteren bekannt geworden sind, der Ausdruck \(X\) in \(e\) Faktoren \(f^{\mathrm{ten}}\) Grades mit rational bekannten Koeffizienten. Als Gleichung für die zwei \(\frac{p-1}{2}\)-gliedrigen Perioden fand \textsc{Gauss} die folgende:
\[
x^2+x+\tfrac12\bigl(1-(-1)^{\frac{p-1}{2}}p\bigr)=0
\]
und die zugehörige Zerlegung
\[
4X=Y^2-(-1)^{\frac{p-1}{2}}pZ^2,
\]
wo \(Y,Z\) ganze ganzzahlige Funktionen von \(x\) sind. Auf jener Gleichung beruhen die beiden Beweise des Reziprozitätsgesetzes, welche die A. R. (W. II, S.~234) enthält; den \textsc{Gauss}schen Tagebuchnotizen zufolge (s. Nr. 30 T.) muss sie ihm also schon vor dem 2. September 1796 bekannt gewesen sein. Der Herleitung dieser Gleichung entnahm er aber auch (D. A. art. 356) einen neuen Beweis für den quadratischen Charakter \(\left(\frac{-1}{p}\right)\) und ward hier schon auf die sogenannten \textsc{Gauss}schen Summen geführt, die uns noch nachher beschäftigen werden. Desgleichen fand er am 1. Oktober 1796 zunächst durch Induktion (Nr. 39 T.) die Gleichung für die drei \(\frac{p-1}{3}\)-gliedrigen Perioden\begingroup\GPbothways{orig-65}\footnote{Diese Gleichung, auf deren Aufsuchung schon anderweitige Notizen, wie die in \textsc{Leiste}, \textit{Arithm. u. Algebra} zu S.~8 und in \textsc{Hellwig}, \textit{Anfangsgründe der Mathematik} (siehe W. X 1, S.~111) deuten, wird in einer in \textsc{Lamberts} \textit{Tabellen} bei S.~223 befindlichen Aufzeichnung von \textsc{Gauss} unter der Form
\[
z^3-3pz-p(9a-p-1)=0
\]
gegeben, wobei
\[
4p=3N^2+(9a-p-1)^2.
\]
}\endgroup\ und versah sie (Nr. 67 T.) dann am 20. Juli 1797 mit dem Beweise, welchen art. 358 der D. A. enthält und in dessen Verlaufe nebenbei die Zerlegung
\Xleaf{orig}{en}{47}{I 40}\ArithmeticHead{40}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}\(4p=x^2+27y^2\) für die Primzahlen von der Form \(p=6n+1\) gefunden wird; nach Nr. 135 des \textit{Tagebuchs} hat er diesen Beweis am 10. Mai 1808 auf wesentlich einfachere Grundsätze zurückgeführt, ohne jedoch letztere näher zu bezeichnen. Ebensowenig findet sich in seinen Schriften die Zerlegung von \(X\) in vier den Wurzeln der \(\frac{p-1}{4}\)-gliedrigen Perioden entsprechende Faktoren, die er (nach Nr. 128 T.) im Jahre 1806 noch ausgeführt hat. Nur die Hilfsmittel zur Bildung der dazu erforderlichen Hilfsgleichung vierten Grades liegen in den Betrachtungen der artt. 15—20 der ersten Abhandlung über die biquadratischen Reste bereit, mit denen sie, wie \textsc{Gauss} selbst in art. 22 dort angemerkt hat, aufs engste verbunden ist.

Aus den in dieser Skizze angegebenen Daten ist ersichtlich, dass zur Zeit, als \textsc{Gauss} seine Entdeckung bezüglich des Siebzehnecks bekannt gab, also im Juni 1796, ihm, wie er selbst dabei ausgesagt hat, zu einer vollständigen, logisch festgefügten Theorie der Kreisteilung doch noch eine ganze Reihe wesentlicher Sätze fehlte. Kaum wird man daher fehl gehen, wenn man jene Entdeckung als einen glücklichen Wurf, weniger als Ergebnis denn als Quelle der allgemeinen Methode betrachtet. In der Tat schreibt \textsc{Gauss} am 6. Januar 1819 an \textsc{Gerling} (siehe W. X 1, S.~125), dass ihm schon in seinem ersten Semester alles, was sich auf die Verteilung der Wurzeln in zwei Perioden bezieht, bekannt gewesen sei, aber erst am frühen Morgen des 29. März 1796 sei es ihm geglückt, den Zusammenhang der Wurzeln unter einander, d. i. das arithmetische Prinzip ihrer zyklischen Anordnung zu erkennen; und nun führte ihn bei der Siebzehnteilung die wiederholte Zweiteilung der Perioden nicht nur zum glücklichen Ziele, sondern auch zur Erkenntnis der allgemeinen Methode, deren Erfolg er sicher genug übersah, um ungeachtet der noch vorhandenen Lücken die oben erwähnte Anzeige wagen zu können.
\begin{center}\rule{.18\textwidth}{.3pt}\end{center}

\par
\Needspace{8\baselineskip}\Xleaf{orig}{en}{48}{I 41}\ArithmeticHead{41}{R}{DIE ANALYSIS RESIDUORUM.}\HistoricalFoot{X\textsubscript{2}.}{6}
\begin{center}\bfseries II.\quad Gauss’ arithmetische Abhandlungen und Nachlass.\end{center}
\begin{center}\bfseries a.\quad\textls[100]{Die Analysis Residuorum.}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 16.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}An die D. A. fügen wir nun naturgemäss die Betrachtungen der A. R., deren weitere Ausführung \textsc{Gauss} als Fortsetzung der D. A. geplant hatte. Im ersten Teile der A. R. (W. II, S.~199—211) wird die Lösung der binomischen Kongruenz \(x^n\equiv1\) in Bezug auf einen Primzahlmodul \(p\) gelehrt. Man darf \(n\) als Teiler von \(p-1\) und als eine Primzahlpotenz voraussetzen; ist \(\varphi(n)=a^\alpha b^\beta\ldots\), so kommt die Auflösung der Kongruenz auf \(\alpha\) Kongruenzen vom Grade \(a\), \(\beta\) Kongruenzen vom Grade \(b,\ldots\) zurück. Dies zeigt sich für eine Primzahl \(n\) in ganz entsprechender Weise wie bei der Gleichung \(x^n=1\). Sei \(r\) primitive Wurzel von
\[
x^n\equiv1\ (\mathrm{mod.}\ p),
\]
\(\rho\) primitive Wurzel von
\[
x^{\varphi(n)}\equiv1\ (\mathrm{mod.}\ n)
\]
und \(\varphi(n)=e\mathbin{.}f\), und bildet man die Perioden
\[
\begin{gathered}
\eta_i=r^\rho+r^{\rho^{e+i}}+r^{\rho^{2e+i}}+\ldots+r^{\rho^{(f-1)e+i}},\\
(i=0,1,2,\ldots,e-1)
\end{gathered}
\]
so ist
\[
\eta_i\eta_k\equiv C+m_0\eta_0+\ldots+m_{e-1}\eta_{e-1}\ (\mathrm{mod.}\ p),
\]
wo \(C\) und die \(m\) ganze Zahlen bedeuten. Setzt man ferner \(e=e'f'\) und zerlegt \(\eta_i\) in kleinere Perioden
\[
\eta_i=\eta'_{0i}+\eta'_{1i}+\ldots+\eta'_{e'-1,i},
\]
so ist die Summe
\[
\eta'_{0h}\mathbin{.}\eta'_{0k}+\eta'_{1h}\mathbin{.}\eta'_{1k}+\ldots+\eta'_{e'-1,h}\mathbin{.}\eta'_{e'-1,k}
\]
eine lineare Funktion von den \(\eta_i\). Daher kann man, wenn die letzteren bekannt sind, die Potenzsummen
\Xleaf{orig}{en}{49}{I 42}\ArithmeticHead{42}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}
\[
\eta_{0i}'{}^m+\eta_{1i}'{}^m+\ldots\eta_{e-1,i}'{}^m
\]
bilden und mittels ihrer eine Kongruenz, deren Wurzeln die kleineren Perioden sind. Die Fortsetzung dieses Verfahrens führt das obgenannte Ergebnis herbei. Dabei ist zu beachten, dass aus einer Periode \(\eta_0\) die übrigen mittels linearer Kongruenzen von der Gestalt
\[
\begin{gathered}
\eta_0^h\equiv C_h+m_0^{(h)}\eta_0+m_1^{(h)}\eta_1+\ldots+m_{e-1}^{(h)}\eta_{e-1}\\
(h=0,1,2,\ldots,e-1)
\end{gathered}
\]
bestimmt werden können, vorausgesetzt, dass die Determinante dieser Kongruenzen nicht durch \(p\) teilbar ist. Die hier bleibende Lücke hat \textsc{Gauss}, wenn seine Tagebuchnotiz vom 21. Juli 1797 (Nr. 68 T.) hierauf zu beziehen ist, zu ergänzen gewusst, indem er die Theorie der Kongruenzen zu Hilfe zog, die in Bezug auf einen Primzahlpotenzmodul gedacht werden; in welcher Weise aber, das tritt nicht zu Tage.

Von der besonderen Kongruenz \(x^n\equiv1\) wendet sich \textsc{Gauss} (W. II, S.~212—242) allgemein zur Betrachtung der Kongruenzen höheren Grades
\[
F(x)\equiv0\ (\mathrm{mod.}\ p).
\]
Da die Aufgabe, eine Wurzel einer solchen zu finden, nur ein spezieller Fall der allgemeinen ist, die Funktion \(F(x)\ (\mathrm{mod.}\ p)\) in ihre einfachsten Faktoren zu zerlegen, so sieht man sich zu Untersuchungen geführt, welche denjenigen der Theorie der rationalen ganzen Zahlen völlig analog sind, indem die ganzen Funktionen \(F(x)\) an Stelle der letzteren treten. In solcher Analogie ist später die Theorie systematisch von \textsc{Dedekind}\begingroup\GPbothways{orig-66}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{54} (1857), S.~1.}\endgroup\ entwickelt worden, nachdem schon früher \textsc{Schönemann}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-67}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{31} (1846), S.~269; \textbf{32} (1846), S.~93.}\endgroup\endgroup\ sie auf anderen Grundlagen aufgebaut hatte.

\textsc{Gauss}’ Darstellung derselben nimmt mehr \textsc{Dedekinds} Weg und liefert bereits die grösste Anzahl der allgemeinen Sätze, zu denen Dieser gelangt ist. Nach Definition der Teilbarkeit einer Funktion \(F(x)\ (\mathrm{mod.}\ p)\) treten die \Xplace{orig-bachmann-term}\hyperlink{bachmann-terms}{Primfunktionen} als Grundelemente hervor, in die jede andere Funktion eindeutig zerlegbar ist; für relative Primfunktionen \(A(x),B(x)\) lassen sich andere \Xleaf{orig}{en}{50}{I 43}\ArithmeticHead{43}{R}{DIE ANALYSIS RESIDUORUM.}\nobreak{}Funktionen \(C(x),D(x)\) finden derart, dass
\[
A(x)\mathbin{.}C(x)+B(x)\mathbin{.}D(x)\equiv1\ (\mathrm{mod.}\ p)
\]
(s. die Notiz vom 19. Aug. 1796, Nr. 27 T.). Die Anzahl der inkrongruenten Funktionen \(m^{\mathrm{ten}}\) Grades \((\mathrm{mod.}\ p)\) ist \(p^m\). Die Anzahl \((m)\) der inkongruenten Primfunktionen \(m^{\mathrm{ten}}\) Grades hat \textsc{Gauss} (am 26. Aug. 1797, Nr. 75 T.) sehr einfach auf analytischem Wege mittels einer sie erzeugenden Funktion bestimmt, nachdem er sie früher auf zwei andern Wegen, deren einer in der Handschrift der A. R. mitgeteilt ist, umständlicher erhalten hatte, und hat so die Formel gefunden
\[
p^m=\textstyle\sum d\mathbin{.}(d),
\]
in welcher die Summe auf alle Teiler \(d\) von \(m\) sich erstreckt und aus deren Umkehrung \((m)\) sich ergibt, eine Formel, welche, wenn \(m\) als Primzahl gedacht wird, einen neuen Beweis des \textsc{Fermat}schen Satzes herbeiführt.

\HistoricalFoot{}{6*}
\Needspace{6\baselineskip}\begin{center}\bfseries 17.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Die Beantwortung der Frage nun nach den Teilern einer Funktion \((\mathrm{mod.}\ p)\), das Grundproblem der Lehre von den Kongruenzen, welche in Bezug auf einen Doppelmodul oder — in \textsc{Kronecker}scher Ausdrucksweise — in Bezug auf ein Modulsystem zweiter Stufe gedacht werden, gründet sich bei \textsc{Gauss} auf eine Reihe von Hilfssätzen. Einerseits lehrt er für eine Gleichung \(P(x)=0\) die andere Gleichung \(P_p(x)=0\) bilden, welche zu Wurzeln die \(p^{\mathrm{ten}}\) Potenzen von den Wurzeln der ersteren hat, und den (am 18. Aug. 1796, Nr. 26 T.) von ihm gefundenen Satz, dass \(P_p(x)\equiv P(x)\ (\mathrm{mod.}\ p)\) sei, wenn \(p\) eine Primzahl. Andererseits zeigt er, dass es für jede von \(x\) verschiedene Funktion \(P(x)\) einen kleinsten Exponenten \(\nu\) gibt, für welchen \(x^\nu-1\ (\mathrm{mod.}\ p)\) durch \(P(x)\) teilbar ist; und \(\nu\) ist ein Teiler von \(p^m-1\), falls \(P(x)\) Primfunktion vom Grade \(m\). Jede solche teilt also \((\mathrm{mod.}\ p)\) die Funktion \(x^{p^m-1}-1\); z. B. teilt jede von \(x\) verschiedene Primfunktion ersten Grades den Ausdruck \(x^{p-1}-1\), womit aufs Neue wieder der \textsc{Fermat}sche Satz bewiesen ist.

Aus diesen Ergebnissen folgt auf der einen Seite, dass \(x^{p^m-1}-1\ (\mathrm{mod.}\ p)\) dem Produkte aller inkongruenten von \(x\) verschiedenen Primfunktionen \Xleaf{orig}{en}{51}{I 44}\ArithmeticHead{44}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}kongruent ist, deren Grade Teiler von \(m\) sind; auf der andern kann \(x^\nu-1\) nur solche primitive d. h. in keinem ähnlichen Ausdrucke geringeren Grades aufgehende Primteiler \((\mathrm{mod.}\ p)\) haben, deren Grad \(m\) den Exponenten bezeichnet, zu welchem \(p\ (\mathrm{mod.}\ \nu)\) gehört, derart, dass \(p^m\equiv1\ (\mathrm{mod.}\ \nu)\) (Nr. 30 T.). Auf solcher Grundlage kann nun für jede Funktion \(x^\nu-1\) nicht nur die Anzahl ihrer Primteiler eines bestimmten Grades ermittelt (art. 360, W. II, S.~230), sondern auch eine Methode gegeben werden, ihre (primitiven) Primteiler selbst zu finden. Dazu dient der am 30./31. August 1797 (Nr. 76, 77 T.) von \textsc{Gauss} erzielte Satz, dass jede ganze symmetrische Funktion der Grössen
\[
x,x^p,x^{p^2},\ldots,x^{p^{m-1}}
\]
in Bezug auf den Doppelmodul \(p,P(x)\), wenn \(P(x)\) eine Primfunktion \(m^{\mathrm{ten}}\) Grades bezeichnet, einer ganzen Zahl und die Koeffizienten von \(P(x)\) den elementaren symmetrischen Funktionen jener Potenzen kongruent sind; andererseits die Einteilung der Potenzen \(x^\alpha,x^\beta,\ldots\), wo \(\alpha,\beta,\ldots\) die zu \(\nu\) teilerfremden Zahlen \(<\nu\) bezeichnen, in Perioden, ähnlich den Perioden der Kreisteilungsgleichung, welche durch Kongruenzen bestimmt werden, die \((\mathrm{mod.}\ p)\) auflösbar sind, solange die Perioden noch aus solchen von der Gestalt
\[
x^k+x^{kp}+x^{kp^2}+\ldots+x^{kp^{m-1}}
\]
zusammengesetzt sind.

Schon viel früher hatte \textsc{Gauss} den Zusammenhang dieser Untersuchungen mit dem Fundamentaltheoreme erkannt (13. Aug. 1796, Nr. 23 T.); in der Tat führte ihn am 2. September 1796 (Nr. 30 T.) die Anwendung seiner Methoden auf den Fall, wo \(\nu\) eine ungerade Primzahl ist, zu zwei neuen Beweisen jenes Gesetzes, deren zweiter gewissermassen den umgekehrten Gang nimmt wie der erste. Zweifelsohne vor dem letztangegebenen Tag datiert eine Notiz in \textsc{Gauss}’ Nachlass (Ea 5, abgedruckt W. X 1, S.~114), in welcher er bezüglich der Gleichung, deren Wurzeln die \(e\) Perioden von \(f\) Gliedern \(p^{\mathrm{ter}}\) Einheitswurzeln sind, unter der Überschrift »der goldene Lehrsatz« den Satz unterstreicht: »diese Gleichung ist möglich für jeden Primmodulus \(=\sqrt[f]{1}\ (\mathrm{Mod.}\ p)\)« d. h. welcher zum Exponenten \(f\ (\mathrm{mod.}\ p)\) gehört, ein Satz, der als ein Theorema generale demonstrandum schon im \textsc{Leiste} bei Seite 108 (W. X 1, S.~115) aufgezeichnet ist. Die Quelle, aus der die genannten zwei Beweise des \Xleaf{orig}{en}{52}{I 45}\ArithmeticHead{45}{R}{DIE SPÄTEREN BEWEISE DES FUNDAMENTALTHEOREMS.}\nobreak{}Reziprozitätsgesetzes fliessen, ist nur ein Spezialfall dieses allgemeinen Satzes, und so erklärt es sich, dass \textsc{Gauss} in seinem \textit{Tagebuche} am 27. Juni 1796 (Nr. 16 T.) den Ausdruck Theorema aureum auch für das Fundamentaltheorem verwendet.

Die A. R. schliesst mit einigen Sätzen ab, mit denen \textsc{Gauss} begonnen hat, die Theorie der Zerlegung der Funktionen auf den Fall auszudehnen, wo der Modul eine Primzahlpotenz oder allgemeiner eine beliebig zusammengesetzte Zahl ist (Nr. 77, 78 T. Ende August 1797), und diese Fälle auf den einfacheren eines Primzahlmoduls zurückzuführen (9. Sept. 1797, Nr. 79 T.). Hierin scheint er die Hilfsmittel gefunden zu haben, gewisse Schwierigkeiten, die jener einfachere Fall noch bot, zu beheben (s. art. 251, W. II, S.~209; art. 363 Ende, W. II, S.~232).

\Needspace{7\baselineskip}\begin{center}\textls[100]{b. Die späteren Beweise des Fundamentaltheorems (1808—1818).}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 18.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Nach den D. A. veröffentlichte \textsc{Gauss} zunächst die drei Abhandlungen: \textit{Theorematis arithmetici demonstratio nova} (Comm. Gotting. \textbf{16}, 1808, vorgelegt 15. Januar); \textit{Summatio quarundam serierum singularium} (Comm. Gotting. rec. \textbf{1}, 1811, vorgelegt am 24. Aug. 1808); \textit{Theorematis fundamentalis in doctrina de residuis quadraticis demonstrationes et ampliationes novae} (ebendas. \textbf{4}, 1818, vorgelegt am 10. Febr. 1817). Sie enthalten vier neue Beweise des Fundamentaltheorems. Die zweite von ihnen ist, wie die \textit{Disquisitionum circa aequationes puras ulterior evolutio}, deren Fortsetzung sie ursprünglich zu bilden bestimmt war (s. W. II, S.~265, Bemerkungen), unmittelbar aus der Kreisteilung hervorgegangen. Dort finden sich im art. 356 der D. A. bereits die sogenannten \textsc{Gauss}schen Summen, denen man zusammenfassend die Gestalt
\[
W_q=\sum_{i=0}^{n-1}r^{qi^2}
\]
geben kann, wo
\[
r=\cos\frac{2\pi}{n}+\sqrt{-1}\sin\frac{2\pi}{n}
\]
gesetzt ist, und deren Wert für den Fall einer ungeraden Primzahl \(n\), bis auf das Vorzeichen einer Quadratwurzel genau, dort angegeben ist. Auch
\Xleaf{orig}{en}{53}{I 46}\ArithmeticHead{46}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}ohne dieses letztere zu bestimmen, erkannte \textsc{Gauss} hier schon Mitte Mai 1801 (Nr. 118 T.) einen neuen Weg zum Beweise des Reziprozitätsgesetzes. Aber die Bestimmung des Vorzeichens selbst gestaltete sich zu einer ebenso reizvollen wie schwierigen Aufgabe, die zu bewältigen vier Jahre erforderlich waren. An mehreren Stellen (W. II, S.~16, 156; Nr. 123 T.), mit besonderer Lebhaftigkeit aber in einem Briefe an \textsc{Olbers} vom September 1805 (W. X 1, S.~25) hat \textsc{Gauss} die Mühen geschildert, die ihm aus jener Aufgabe erwuchsen, bis ihm endlich — wie der Blitz einschlägt und ohne dass er sagen könne, wodurch — der befreiende Gedanke kam (30. August 1805, Nr. 123 T.). Die Lösung beruht einerseits auf der Umformung der Summe \(W_q\) in ein Produkt, andererseits auf den Eigenschaften der beiden eigentümlich gebauten Reihen
\[
f(x,m)=\sum_{i=0}^{\infty}(-1)^i\mathbin{.}(m,i),\quad F(x,m)=\sum_{i=0}^{\infty}x^{\frac{i}{2}}\mathbin{.}(m,i),
\]
wo
\[
(m,i)=\frac{(1-x^m)(1-x^{m-1})\ldots(1-x^{m-+1})}{(1-x)(1-x^2)\ldots(1-x^i)},
\]
und deren jede geeignet ist, jene Umformung zu leisten. Aus ihren Eigenschaften entspringt u. a. die für die additive Zahlentheorie bedeutsame Formel
\[
\prod_{i=1}^{\infty}\frac{1-x^{2i}}{1-x^{2i-1}}=1+\sum_{i=1}^{\infty}x^{\frac{i(i-1)}{2}},
\]
sowie für den Fall eines ungeraden \(n\) die Gleichung
\[
W_q=(r^q-r^{-q})(r^{2q}-r^{-2q})\ldots(r^{(n-2)q}-r^{-(n-2)q})
\]
und hieraus für ein ungerades \(n\)
\[
W_1=+\sqrt{(-1)^{\frac{n-1}{2}}\mathbin{.}n},
\]
während \(W_1=+(1+i)\sqrt{n}\) oder gleich Null ist, jenachdem \(n\equiv0\) oder \(n\equiv2\) (mod. 4). Ferner folgt, wenn \(n\) eine ungerade Primzahl ist, allgemein
\[
W_q=\left(\frac{q}{n}\right)\mathbin{.}\sqrt{(-1)^{\frac{n-1}{2}}\mathbin{.}n}.
\]
\Xleaf{orig}{en}{54}{I 47}\ArithmeticHead{47}{R}{DIE SPÄTEREN BEWEISE DES FUNDAMENTALTHEOREMS.}\nobreak{}Ist aber \(n=abc\ldots\) ein Produkt verschiedener ungerader Primzahlen, so besteht die Beziehung
\[
W_1=\prod_{a,b,c,\ldots}\biggl(1+r^{\frac{n^2}{a^2}}+r^{4\frac{n^2}{a^2}}+\ldots+r^{(a-1)^2\frac{n^2}{a^2}}\biggr),
\]
aus welcher folgender Satz hervorgeht: Die Anzahl der \(a,b,c,\ldots\), von denen bezw. \(\frac{n}{a},\frac{n}{b},\frac{n}{c},\ldots\) Nichtreste sind, ist gerade oder ungerade, je nachdem die Anzahl \(\nu\) der Zahlen \(a,b,c,\ldots\) welche die Form \(4\mu+3\) haben, kongruent \(0,1\) oder \(2,3\) (mod. 4) ist. Wird \(n\) als Produkt von nur zwei solchen Primzahlen gedacht, so folgt hieraus das Reziprozitätsgesetz. Ähnliche Betrachtungen ergeben auch die beiden Ergänzungssätze.

Im Anfang seiner Abhandlung bezeichnet \textsc{Gauss} die Summen \(W_q\) als eine reiche Quelle für Untersuchungen, deren Darstellung er für eine andere Stelle verheisst. Ob \textsc{Gauss} hier Beziehungen dieser Summen zu den \(\theta\)-Reihen gemeint habe, die nach aufgefundenen Stellen des Nachlasses\begingroup\GPbothways{orig-68}\footnote{Siehe insbesondere W. III, S.~433 ff. und die Nachträge zur Analysis in W. X 1, S.~145 ff.; vergl. auch den weiter unten folgenden Aufsatz »Über Gauss’ Arbeiten zur Funktionentheorie« von L. \textsc{Schlesinger}.}\endgroup\ ihm nicht unbekannt geblieben sind, stehe dahin. Wahrscheinlicher ist hier die mit art. 19 beginnende, aber schnell abbrechende Fortsetzung der \textit{Disquisitionum circa aequationes puras ulterior evolutio} (W. II, S.~263—65) gemeint, möglicherweise aber auch der zweite der beiden Beweise des Fundamentaltheorems, welche die dritte der oben genannten Abhandlungen enthält. Auch er entstammt der Kreisteilung, ist aber von \textsc{Gauss} in einer Form dargestellt, die ihn der Theorie der höheren Kongruenzen näher bringt. Bedeutet \(g\) eine primitive Wurzel für die ungerade Primzahl \(p\) und \(\xi\) den Ausdruck
\[
x-x^g+x^{g^2}-\ldots-x^{g^{p-2}},
\]
so lässt sich zeigen, dass \(\xi^2-(-1)^{\frac{p-1}{2}}\mathbin{.}p\), also auch, wenn \(q\) eine andere ungerade Primzahl bedeutet,
\[
\xi^{q-1}-(-1)^{\frac{p-1}{2}\mathbin{.}\frac{q-1}{2}}\mathbin{.}p^{\frac{q-1}{2}}
\]
durch \(\frac{1-x^p}{1-x}\) teilbar ist, desgleichen
\Xleaf{orig}{en}{55}{I 48}\ArithmeticHead{48}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}
\[
x^q-x^{qg}+x^{qg^2}-\ldots-x^{qg^{p-2}}-\left(\frac{q}{p}\right)\mathbin{.}\xi.
\]
Durch Verbindung dieser Umstände mit der Kongruenz
\[
x^q-x^{qg}+x^{qg^2}-\ldots-x^{qg^{p-2}}\equiv\xi^q\ (\mathrm{mod.}\ q)
\]
wird man einfach zum Reziprozitätsgesetze geführt.

\Needspace{6\baselineskip}\begin{center}\bfseries 19.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Auf wesentlich anderer, ganz elementarer Grundlage beruhen die beiden andern Beweise des Reziprozitätsgesetzes. Wie \textsc{Gauss} (W. II, S.~50, 161) aussagt, sind sie den Bemühungen zu danken, die er aufwandte, um den analogen Sätzen der Lehre von den kubischen und biquadratischen Resten beizukommen. Einmutlich führte ihn die hierbei sich darbietende Einteilung der Reste nach einem gegebenen Modul in Drittel resp. Viertel ihrer Gesamtanzahl zur Verteilung der absolut kleinsten Reste (mod. \(p\)) in die beiden Hälften, welche positiv und welche negativ sind, und die Verbindung mit dem \textsc{Euler}schen Kriterium zu dem wichtigen Satze, der als \textsc{Gauss}sches Lemma benannt wird und wie folgt lautet: Ist \((q,p)\) die Anzahl der Zahlen
\[
q,2q,3q,\ldots,\frac{p-1}{2}q,
\]
deren absolut kleinste Reste (mod. \(p\)) negativ sind, so ist
\[
q^{\frac{p-1}{2}}\equiv(-1)^{(q,p)}\ (\mathrm{mod.}\ p).
\]
Die Ermittlung der von \textsc{Gauss} mit dem Namen »Dezident« belegten Zahl \((q,p)\) geschieht nun bei dem ersten der erwähnten Beweise (in der Abhandlung vom Januar 1808) mit Hilfe der an dieser Stelle von \textsc{Gauss} eingeführten Funktion \([x]\), welche die grösste ganze Zahl bezeichnet, die nicht grösser als \(x\) ist, eine Funktion, die seitdem in Arbeiten von \textsc{Kronecker} und jüngeren Mathematikern zu den mannigfaltigsten Untersuchungen Anlass gegeben hat. \textsc{Gauss}’ Betrachtung beruht im wesentlichen auf der Bestimmung des »Dezidenten« durch die Beziehung
\[
(q,p)=\sum_i\left[\frac{2iq}{p}\right]-2\mathbin{.}\sum_i\left[\frac{iq}{p}\right],
\]
\Xleaf{orig}{en}{56}{I 49}\ArithmeticHead{49}{R}{DIE SPÄTEREN BEWEISE DES FUNDAMENTALTHEOREMS.}\HistoricalFoot{X\textsubscript{2}.}{7}\nobreak{}wo \(i=1,2,\ldots,\frac{p-1}{2}\), sowie auf der durch die Gleichung
\[
\sum_{i=1}^n[ix]+\sum_{k=1}^{[nx]}\left[\frac{k}{x}\right]=n\mathbin{.}[nx]
\]
ausgedrückten Eigenschaft der gedachten Funktion. Mit ihrer Hilfe lässt sich nachweisen, dass jeder der Ausdrücke
\[
L=(q,p)+\sum_{i=1}^{\frac{p-1}{2}}\left[\frac{iq}{p}\right],\quad M=(p,q)+\sum_{k=1}^{\frac{q-1}{2}}\left[\frac{kp}{q}\right]
\]
einer geraden Zahl gleich, und dass
\[
L+M=(q,p)+(p,q)+\frac{(p-1)(q-1)}4
\]
ist, woraus sich dann das Reziprozitätsgesetz sogleich ergibt.

Auf dasselbe \textsc{Gauss}sche Lemma begründet, findet der zweite jener Beweise (in der Abhandlung vom Jahre 1818) die Beziehung zwischen den beiden Dezidenten \((p,q),\ (q,p)\), welche das Gesetz bedingt, durch eine Verteilung der Zahlen \(\gamma=1,2,3,\ldots,\frac{pq-1}{2}\) in acht Gruppen je nach den Vorzeichen von \(\mathfrak{R}\left(\frac{\gamma}{p}\right),\ \mathfrak{R}\left(\frac{\gamma}{q}\right)\), wo \(\mathfrak{R}(x)\) das \textsc{Kronecker}sche Zeichen für den Unterschied zwischen \(x\) und der nächstgelegenen ganzen Zahl bedeutet, und durch die Beziehungen, welche zwischen den Anzahlen der in diesen einzelnen Gruppen vorhandenen Zahlen bestehen und aus denen sich erschliessen lässt, dass von den drei Zahlen \((p,q),\ (q,p),\ \frac{(p-1)(q-1)}4\) entweder nur eine oder alle drei gerade sind.

An diese Beweise schliesst sich endlich ein einfacher Algorithmus, durch welchen der quadratische Charakter einer Zahl bezüglich einer andern bestimmt werden kann. Er beruht auf dem \textsc{Euklidischen} Algorithmus und auf der Gleichung
\[
\varphi(a,b)+\varphi(b,a)=a'\mathbin{.}b',
\]
in welcher \(a'=\left[\frac{a}{2}\right],\ b'=\left[\frac{b}{2}\right]\) und
\[
\varphi(a,b)=\sum_{i=1}^{a'}\left[\frac{ib}{a}\right]
\]
ist.

\par
\Needspace{8\baselineskip}\Xleaf{orig}{en}{57}{I 50}\ArithmeticHead{50}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}
\Needspace{6\baselineskip}\begin{center}\bfseries 20.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Werfen wir noch einen Blick auf die Chronologie der acht \textsc{Gauss}schen Beweise für das Fundamentaltheorem. Datieren wir sie nach der Zeit ihrer Veröffentlichung, und zählen sie, wie es \textsc{Gauss} in seinen Publikationen tut, dementsprechend, so ist
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rllccr@{}}
Beweis & I & (D. A. art. 135 sqq, W. I, S.~104) & vom & Jahre & 1801\\
„ & II & (ebendas. art. 262, W. I, S.~292) & „ & „ & 1801\\
„ & III & (Comm. Gotting. \textbf{16}, W. II, S.~1) & „ & „ & 1808\\
„ & IV & (Comm. Gott. rec. \textbf{1}, W. II, S.~9) & „ & „ & 1811\\
„ & V u. VI & (Comm. Gott. rec. \textbf{4}, W. II, S.~47) & „ & „ & 1818\\
„ & VII u. VIII & (Nachlass, W. II, S.~234) & „ & „ & 1863.
\end{tabular}\end{center}\nopagebreak[4]
\noindent Von diesen Beweisen ist I der zeitlich \textls[100]{erste} und am 8. April 1796 (Nr. 2 T.) von \textsc{Gauss} gefunden; Beweis II ist der \textls[100]{zweite}, am 27. Juni 1796 (Nr. 16 T.) gefunden, die Beweise VII und VIII, die im Grunde nur einen vollen Beweis bilden, sind spätestens am 2. September 1796 (Nr. 30 T.) von \textsc{Gauss} erhalten und in seinem Nachlass als \textls[100]{dritter und vierter} (W. II, S.~234) ausdrücklich bezeichnet. Der Beweis IV ist schon Mitte Mai 1801 (Nr. 118 T.) von \textsc{Gauss} gefunden und dort als \textls[100]{fünfter} gezählt worden. Die übrigen Beweise entstammen, wie bemerkt, nach seiner eigenen Aussage seinen Bemühungen um die kubischen und biquadratischen Reste, die erst 1805 einsetzten; sicherlich ist die in Nr. 134 T. auf den 6. Mai 1807 datierte »demonstratio principiis omnino elementaribus innixa« der Beweis III. Ein Anfang desselben, insbesondere die oben angegebene Formel für den Dezidenten \((q,p)\) findet sich schon im Handbuche (18, Bd) vom Oktober 1805 des \textsc{Gauss}schen Nachlasses S.~164 (abgedruckt W. X1, S.~26) vor der Notiz über den Beweis der Irreduzibilität der allgemeinen Kreisteilungsgleichung, also vor dem 12. Juni 1808.

In einem andern im September 1813 begonnenen Handbuche (21, Bg) steht S.~6—8 ein Aufsatz mit dem Titel »\textit{Dritter Beweis des Fundamentaltheorems bei den quadratischen Resten in einer neuen Einkleidung}« und mit dem Datum Novb. 12, jedenfalls 1813 (abgedruckt W. X1, S.~33), der mit den Worten endigt: »Bei dieser Einkleidung des Beweises ist der wahre Nerf desselben mehr in die Augen fallend als bei derjenigen, in welcher er in den Göttingischen Commentationen Bd. XVI erscheint«. Da dieser Aufsatz im Prinzip
\Xleaf{orig}{en}{58}{I 51}\ArithmeticHead{51}{R}{DIE SPÄTEREN BEWEISE DES FUNDAMENTALTHEOREMS.}\HistoricalFoot{}{7*}\nobreak{}mit dem Beweise V identisch und, nur in der Entwicklung desselben von ihm abweichend, eine blosse Modifikation desselben ist, so ist ersichtlich auch Beweis V erst durch eine vereinfachende Neubearbeitung aus Beweis III hervorgegangen, also später als dieser. Da aber (W. II, S.~50) die Beweise V und VI als die vor neun Jahren versprochenen, nämlich (W. II, S.~43) als die bei Veröffentlichung von Beweis IV (24. August 1808) schon vorhandenen Beweise bezeichnet werden, so muss Beweis V zwischen dem 6. Mai 1807 und dem 24. August 1808 entstanden sein. Im \textit{Tagebuch} geschieht seiner keine Erwähnung, ebensowenig des Beweises VI, dessen Datierung am unsichersten bleibt.

Beim Beweise III (W. II, S.~4) und in der Anzeige desselben (W. II, S.~153) erwähnt \textsc{Gauss} drei Beweise, die er nach dem Beweise I gefunden und welche »sehr tiefliegende und ihrem Inhalte nach ganz heterogene Untersuchungen voraussetzen«; einer davon sei der Beweis II. Von den beiden übrigen ist unter dem einen zweifelsohne der Beweis IV gemeint; der andere kann Beweis V nicht sein, der, wie gesagt, später als Beweis III ist, und auf welchen die erwähnte Charakterisierung nicht passt. Es bleibt also nur die Wahl zwischen dem Doppelbeweise der A. R. (der demonstratio tertia und quarta, welche eigentlich erst zusammen eine einzige »demonstratio completa« ausmachen) und dem — ihm übrigens nahestehenden — Beweise VI, und man möchte sich \textsc{Kronecker} entgegen für den erstern entscheiden, da es wunderbar scheinen muss, dass \textsc{Gauss} diesen mit Stillschweigen übergangen haben sollte. Jenachdem man nun sein Zitat auf den Beweis VI bezieht oder nicht, würde dieser Beweis vor Beweis III d. i. vor den 6. Mai 1807 oder, wie Beweis V, zwischen diesen Zeitpunkt und den 24. August 1808 zu datieren sein; ob dann vor den Beweis V oder nach denselben, muss dahingestellt bleiben.

Der deutschen Darstellung des Beweises V geht in dem Handbuche (21, Bg) vom September 1813 auf S.~4, 5 auch eine (im wesentlichen mit der lateinischen übereinstimmende) deutsche Darstellung des Beweises VI vorauf (abgedruckt W. X1, S.~28), die als \textls[100]{fünfter} Beweis gezählt wird, umgekehrt wie in den Commentationen, wo er dem Beweise V folgt und als Demonstratio sexta bezeichnet wird. Da die lateinischen Fassungen dieser Beweise in den Comm. Gott. rec. \textbf{4} von \textsc{Gauss} erst 1817 der Öffentlichkeit übergeben
\Xleaf{orig}{en}{59}{I 52}\ArithmeticHead{52}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}sind, möchte man annehmen, dass die deutschen Darstellungen die ursprüngliche Fassung der schon 1808 vorhanden gewesenen Beweise wiedergeben. Der Algorithmus zur Bestimmung des quadratischen Charakters einer Zahl \(B\) in bezug auf eine andere \(A\), mit welchem die dritte Abhandlung schliesst, kann hinwiederum nicht wohl vor dem August 1808 gefunden sein, da er in dem Handbuche vom Oktober 1805 erst S.~213 nach astronomischen Beobachtungen von jenem Datum aufgeführt wird.

\Needspace{7\baselineskip}\begin{center}\textls[100]{c. Kubische und biquadratische Reste. Komplexe ganze Zahlen.}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 21.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Wie gesagt, sind die letzten Beweise des Reziprozitätsgesetzes zumeist durch die Untersuchungen hervorgerufen, welche \textsc{Gauss} über kubische und biquadratische Reste unternahm, Untersuchungen, zu denen überzugehen für ihn nahe lag, nachdem er die Theorie der quadratischen Reste erledigt hatte. Er sagt darüber in einem Briefe an \textsc{Dirichlet} vom 30. Mai 1828 (W. II, S.~516), was folgt: »Die ganze Untersuchung, deren Stoff ich schon seit 23 Jahren vollständig besitze, die Beweise der Haupttheoreme aber (zu welchen das in der ersten Commentation noch nicht zu rechnen ist) seit etwa 14 Jahren« usw. — Fällt hiernach der Beginn seiner bezüglichen Forschungen spätestens in das Jahr 1805, so wird dieses Jahr von \textsc{Gauss} auch früher schon, wo seine Erinnerung sicher zuverlässig war, zu wiederholten Malen (s. W. II, S.~50 und 161, \textit{Comm. prima}, W. II, S.~67 und S.~165 in der Anzeige derselben, \textit{Comm. secunda} W. II, S.~102) bestimmt als deren Anfang angegeben. Dem braucht die Tagebuchnotiz Nr. 130 vom 15. Februar 1807: »theoria residuorum cubicorum et biquadraticorum incepta« nicht zu widersprechen, da man in ihr den Anfang einer planmässig geordneten Entwicklung oder Darstellung seiner Ergebnisse erblicken darf, welche nach den Nummern 132, 133 T. und nach \textsc{Gauss}’ am 30. April 1807 an \textsc{Sophie Germain} gerichteten Briefe (abgedruckt W. X1, S.~70) schon eine gewisse Höhe erreicht hatten. Diese Ergebnisse finden sich dann schliesslich in zwei Abhandlungen, der \textit{Theoria residuorum biquadraticorum, Comm. I u. II.} (Comm. Gotting. rec. \textbf{6}, 1828, vorgelegt am 5. April 1828 und \textbf{7}, 1832, vorgelegt am 15. April 1831), welche \textsc{Gauss} als näher verwandt mit derjenigen der quadratischen Reste einer Darstellung der kubischen \Xleaf{orig}{en}{60}{I 53}\ArithmeticHead{53}{R}{KUBISCHE UND BIQUADRATISCHE RESTE. KOMPLEXE GANZE ZAHLEN.}\nobreak{}vorzog, wenn auch leider nur zu einem Teile veröffentlicht. Sie müssen zunächst in raschem Fortschritte gelungen sein, wie die Notizen Nr. 131—133 T. vom 17., 22., 24. Februar bezeugen, die ohne Zweifel die Auffindung der wesentlichsten Sätze der \textit{Comm. prima} bedeuten. Dies sind in der Hauptsache die folgenden.

Beschränkt man sich auf den Fall der Primzahlen \(p=4n+1\), welcher einzig Schwierigkeiten verursacht, so zerfallen die modulo \(p\) inkongruenten Zahlen \(z\), welche sich bisher nur in zwei Klassen, quadratische Reste und Nichtreste, unterschieden, jenachdem \(z^{\frac{p-1}{2}}\equiv+1\) oder \(-1\) (mod. \(p\)) war, in der Theorie der biquadratischen Reste in vier Klassen \(A,B,C,D\) von je \(\frac{p-1}{4}\) Zahlen, die bezüglich den Kongruenzen
\[
z^{\frac{p-1}{4}}\equiv1,f,f^2,f^3\ (\mathrm{mod.}\ p)
\]
genügen, in denen \(f^2\equiv-1\) (mod. \(p\)); die Klassen \(A,C\) zusammen sind die quadratischen Reste, \(B,D\) zusammen die quadratischen Nichtreste.

Die \textit{Comm. prima} lehrt nun, in welche dieser Klassen die Zahlen \(-1\) und \(2\) gehören. Die erstere gehört zu \(A\) oder \(C\), jenachdem \(p\equiv1\) oder \(5\) (mod. 8). Die Zahl \(2\) ist quadratischer Nichtrest bezüglich der Moduln \(p\equiv5\) (mod. 8). Ist aber \(p\equiv1\) (mod. 8), so liess die Induktion \textsc{Gauss} einen Zusammenhang der Frage mit der Zerlegung \(p=\alpha^2+2\beta^2\) erkennen, wonach \(2\) zu \(A\) oder \(C\) gehört, jenachdem \(\alpha\equiv\pm1\) oder \(\pm3\) (mod 8) ist, ein Satz, der unschwer zu begründen war.

Hierdurch fand sich nun \textsc{Gauss} zu der Untersuchung geführt, ob ein ähnlicher Zusammenhang auch mit der für jede Primzahl \(p=4n+1\) möglichen Zerlegung \(p=a^2+b^2\) stattfinde. Das ist in der Tat der Fall, aber er liegt tiefer. Die gedachte Zerlegung ist zunächst eng mit den Zahlen \(m_k^{(h)}\) verbunden, welche bei der Bildung der biquadratischen Gleichung für die vier \(\frac{p-1}{4}\)-gliedrigen Perioden \(p^{\mathrm{ter}}\) Einheitswurzeln auftreten und die Anzahl der Lösungen \(t,u\) der Kongruenz
\[
1+g^{4t+h}\equiv g^{4u+k}\ (\mathrm{mod.}\ p)
\]
bezeichnen, wo \(g\) eine primitive Wurzel (mod. \(p\)) ist. Die Beziehungen zwischen ihnen, sowie die Werte von \(a,b\) bei der durch sie gelieferten Zerlegung
\Xleaf{orig}{en}{61}{I 54}\ArithmeticHead{54}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}\(p=a^2+b^2\) ergeben den Satz, dass \(2\) beziehungsweise zu \(A,B,C,D\) gehört, jenachdem
\[
\frac{b}{2}\equiv0,1,2,3\ (\mathrm{mod.}\ 4).
\]
Übrigens hängt das Vorzeichen von \(b\) und somit die Zugehörigkeit von \(2\) zu einer der Klassen \(B,D\) von der Wahl der Zahl \(f\) unter den beiden Wurzeln der Kongruenz \(f^2\equiv-1\), d. i. von der Wahl der primitiven Wurzel \(g\) ab, und es besteht zwischen \(a,b\) und \(f\) die Kongruenz \(b\equiv af\) (mod. \(p\)), eine Tatsache, die \textsc{Gauss} (Nr. 133 T.) am 24. Februar 1807 gefunden zu haben scheint, und welche verstattet, den biquadratischen Charakter der Zahl \(2\) auch durch die Kongruenz
\[
b'^{\frac{a'b'}{2}}\equiv a'^{\frac{a'b'}{2}}\mathbin{.}2^{\frac{p-1}{4}}\ (\mathrm{mod.}\ p),
\]
wo \(a',b'\) in der Formel \(p=a'^2+b'^2\) positiv, \(a'\) ungerade gedacht sind, auszusprechen (W. II, S.~96). Nebenbei finden sich \(a,b\) mittels der Entwicklung von
\[
(x^4+1)^{\frac{p-1}{4}}\ (\mathrm{mod.}\ p)
\]
als die absolut kleinsten Reste modulo \(p\), welche den Kongruenzen
\[
2a\equiv\frac{r}{s},\quad 2b\equiv\pm r^2\ (\mathrm{mod.}\ p)
\]
mit
\[
s=1\mathbin{.}2\mathbin{.}3\ldots\frac{p-1}{4},\quad r=\frac{p+3}{4}\mathbin{.}\frac{p+7}{4}\ldots\frac{p-1}{2}
\]
genügen. Ihnen zufolge ist \(a\equiv1\) (mod. 4) und hierdurch seinem Vorzeichen nach bestimmt, während über dasjenige von \(b\) sich ohne weiteres nicht entscheiden lässt (s. unten S.~69). Ähnliche Sätze hat \textsc{Gauss} noch mehrere gegeben in einer Notiz des Nachlasses, die W. X1, S.~39 abgedruckt ist.

\Needspace{6\baselineskip}\begin{center}\bfseries 22.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Bei den Versuchen, auch für andere Zahlen den biquadratischen Charakter zu ermitteln, sah sich \textsc{Gauss} zwar durch Induktion zu mancherlei Einzelresultaten geführt, beim Beweise derselben wie in der Erkenntnis allgemeinerer Sätze aber durch Schwierigkeiten gehemmt, die er in keiner Weise mit
\Xleaf{orig}{en}{62}{I 55}\ArithmeticHead{55}{R}{KUBISCHE UND BIQUADRATISCHE RESTE. KOMPLEXE GANZE ZAHLEN.}\nobreak{}den Mitteln der rationalen Zahlentheorie zu überwinden vermochte. Da kam ihm eine erlösende Eingebung, die zugleich die Grundlage des wichtigsten Gebietes der ganzen neueren Zahlentheorie, der Arithmetik der Zahlenkörper, geworden ist: »mox vero comperimus, principia Arithmeticae hactenus usitata ad theoriam generalem neutiquam sufficere, quin potius hanc necessario postulare, ut campus Arithmeticae sublimioris infinities quasi promoveatur« (W. II, S.~67). Er erfand die Theorie der komplexen ganzen Zahlen.

Über die Berechtigung komplexer Grössen hatte \textsc{Gauss} schon zur Zeit der D. A. sich eigene Gedanken gebildet, die er im art. 91 derselben gelegentlich zu entwickeln in Aussicht stellt — ein im Jahre 1831 in der Anzeige der \textit{Comm. secunda} (W. II, S.~174—178) eingelöstes Versprechen — und die Lehre von der Kreisteilung, mehr noch seine Untersuchungen über die lemniskatischen Funktionen hatten sie ihm immer zwingender aufgedrängt; vielleicht, dass in der Notiz Nr. 95 T. vom Oktober 1798 unter dem novus in analysi campus die Theorie der Funktionen einer komplexen Variabeln verstanden werden muss.

So lag es ihm nahe, auch komplexe ganze Zahlen in Betracht zu ziehen. Man geht aber wohl nicht fehl, wenn man für den Gedanken, sie zur Grundlage der kubischen und biquadratischen Reste zu machen, die Quelle in der Beziehung erblickt, welche zwischen dem biquadratischen Charakter der Zahl 2 und der Darstellung \(p=a^2+b^2\), ebenso zwischen ihrem kubischen Charakter und der Darstellung \(4p=a^2+27b^2\) (Nr. 133 T.) d. h. den Darstellungen von \(p\) als Norm komplexer ganzer Zahlen von \textsc{Gauss} erkannt worden war. Die Verwendung dieser komplexen Faktoren von \(p\) tritt grundlegend auch in den handschriftlichen Fragmenten über kubische und biquadratische Reste zu Tage, welche W. VIII, S.~5—14 abgedruckt und von \textsc{Fricke} erläutert sind und etwa aus derselben Zeit stammen, wie die Tagebuchnotizen Nr. 130—133, d. h. aus dem Februar 1807.

In diese Zeit fallen dann auch \textsc{Gauss}’ Versuche, zu neuen Beweisen des quadratischen Fundamentaltheorems zu gelangen, in der Hoffnung, dass diese auch auf das höhere Gebiet ausdehnbar sein möchten, eine Hoffnung, die ihn nicht trog, denn sie führten ihn zum \textsc{Gauss}schen Lemma, dessen Erweiterung auf das Gebiet der komplexen Zahlen \(a+bi\) die Grundlage seiner bezüglichen Beweisführungen bildet.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{63}{I 56}\ArithmeticHead{56}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}
\noindent\hspace*{\parindent}Neben induktiven Studien beschäftigten nun \textsc{Gauss} mannigfache Versuche, den sogenannten Dezidenten einer Zahl für einen gegebenen Modul zu berechnen bezw. das gesamte Restsystem eines Moduls in geeignete Viertel einzuteilen und dgl. mehr, wie die von \textsc{Schering} erläuterten und in die Zeit nach 1811 datierten Fragmente (W. II, S.~313—85) und andere, ihnen zeitlich wohl voraufgehende handschriftliche Notizen des Nachlasses (in Ec 3, abgedruckt W. X1, S.~56, und im Handbuch 18, Bd, vom Oktober 1805, S.~248—256) beweisen. Wohl gelegentlich solcher Versuche wurde \textsc{Gauss} auch zu dem Satze geführt, der W. X1, S.~51 aus seinem Nachlass abgedruckt ist, und der eng mit einem andern von M. A. \textsc{Stern}\begingroup\GPbothways{orig-69}\footnote{Göttinger Nachrichten 1869, S.~330. Die \textsc{Stern}sche Notiz wird weiter unten als Anhang zu dem vorliegenden Aufsatze abgedruckt.}\endgroup\ mitgeteilten \textsc{Gauss}schen Satze zusammenhängt.

Es muss Wunder nehmen, dass \textsc{Gauss} nirgends in seinem \textit{Tagebuche} der Einführung der komplexen Zahlen, dieses von ihm selbst für so wichtig erkannten Fortschrittes der Arithmetik, Erwähnung tut. Man könnte geneigt sein, die Nummern 144, 145 T. vom 23. Oktober 1813 dahin zu deuten; doch könnte damit unmöglich der erste Gebrauch komplexer Zahlen gemeint sein, der, wie bemerkt, viel früher datiert, vielmehr nur etwa ihre systematische Grundlegung für die allgemeine Theorie der biquadratischen Reste, wie die \textit{Comm. secunda} sie enthält. Wahrscheinlicher aber dünkt uns, dass \textsc{Gauss} jetzt aus dieser Theorie die Hilfsmittel gewonnen hat, um die (von dem Satze über den biquadratischen Charakter der Zahl 2 verschiedenen) Haupttheoreme zu beweisen, von denen er im oben erwähnten Briefe an \textsc{Dirichlet} schreibt, dass er ihre Beweise gerade etwa in dieser Zeit gefunden habe. Nach seiner Anzeige der \textit{Comm. secunda} vom 23. April 1831 (siehe W. II, S.~173) waren ihm freilich diese Beweise schon »seit 20 Jahren« bekannt, doch ist diese Angabe wohl nur als eine abgerundete zu betrachten. Vielleicht sind die Nummern 144, 145 des \textit{Tagebuchs} aber auch so zu verstehen, dass \textsc{Gauss} in der Kreisteilung, wenn nicht gar, wie \textsc{Eisenstein}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-70}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{30} (1846), S.~185.}\endgroup\endgroup, in der Lemniskatenteilung die Hilfsmittel zu jenen Beweisen gefunden hat; für das letztere könnte die anschliessende letzte Tagebuchnotiz Nr. 146, die einzige, in welcher von den komplexen Zahlen \(a+bi\) die Rede ist, einigen Anhalt bieten.

\par
\Needspace{8\baselineskip}\Xleaf{orig}{en}{64}{I 57}\ArithmeticHead{57}{R}{KUBISCHE UND BIQUADRATISCHE RESTE. KOMPLEXE GANZE ZAHLEN.}\HistoricalFoot{X\textsubscript{2}.}{8}
\Needspace{6\baselineskip}\begin{center}\bfseries 23.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss} hat die Darlegung der Beweise für die biquadratischen Haupttheoreme einer dritten Abhandlung vorbehalten, die aber niemals geschrieben worden ist. Die zweite gibt nur den Wortlaut des allgemeinen quadratischen (W. II, S.~130), sowie auch des allgemeinen biquadratischen Reziprozitätsgesetzes (W. II, S.~138), das zwischen zwei (primären) komplexen Primzahlen besteht, und beweist den sogenannten Ergänzungssatz, durch welchen der biquadratische Charakter der Zahl \(1+i\) und ihrer sogenannten Assoziierten bestimmt wird. Vorauf geht eine, der Arithmetik rationaler Zahlen völlig parallellaufende, nur entsprechend reichere Arithmetik der komplexen Zahlen \(a+bi\), gegründet auf das \textsc{Euklidische} Verfahren zur Bestimmung des grössten gemeinsamen Teilers von zwei solchen Zahlen; hieraus folgt die eindeutige Zerlegbarkeit jeder komplexen Zahl in sogenannte primäre Primfaktoren, deren es ausser der Zahl \(1+i\) zwei Arten gibt, nämlich die reellen Primzahlen \(q\equiv3\) (mod. 4) und die konjugiert komplexen Faktoren der reellen Primzahlen \(p\equiv1\) (mod. 4).

Aus dem verallgemeinerten \textsc{Fermat}schen Lehrsatze, nach welchem, wenn \(\pi\) eine komplexe Primzahl und \(n\) ihre Norm bedeutet, jede durch \(\pi\) nicht teilbare komplexe Zahl \(\kappa\) der Kongruenz
\[
\kappa^{n-1}\equiv1\ (\mathrm{mod.}\ \pi)
\]
genügt, entspringt eine Einteilung aller Reste von \(\pi\) in vier Klassen von gleichviel Zahlen, jenachdem
\[
\kappa^{\frac{n-1}{4}}\equiv1,i,-1,-i\ (\mathrm{mod.}\ \pi)
\]
ist, und die Frage, welcher dieser Klassen eine gegebene Zahl zugehört, ist die Frage nach ihrem biquadratischen Charakter. Verteilt man aber alle Reste in vier Gruppen \(C,C',C'',C'''\) derart, dass aus den Zahlen \(r\) der Gruppe \(C\) die der übrigen durch Multiplikation beziehungsweise mit \(i,-1,-i\) entstehen, ist ferner \(\kappa\) eine durch \(\pi\) nicht teilbare komplexe Zahl und bezeichnet man bezw. mit \(c,c',c'',c'''\) die Anzahlen derjenigen Reste der Produkte \(\kappa r\), die den Gruppen \(C,C',C'',C'''\) angehören, so besteht die Kongruenz
\Xleaf{orig}{en}{65}{I 58}\ArithmeticHead{58}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}
\[
\kappa^{\frac{n-1}{4}}\equiv i^{c'+2c''+3c'''}\ (\mathrm{mod.}\ \pi),
\]
die ersichtlich das Analogon des \textsc{Gauss}schen Lemma ist. Im Verein mit den Eigenschaften des schon in den Comm. Gotting. rec. \textbf{4} (W. II, S.~61) auftretenden Ausdrucks \(\varphi(a,b)\) genügt sie zur Herleitung des biquadratischen Charakters von \(1+i\).

\textsc{Gauss} hat, wie bemerkt, einen Beweis des biquadratischen Fundamentaltheorems nicht veröffentlicht. Umso interessanter ist es, dass in seinem Nachlasse (in Ec 3, abgedruckt W. X1, S.~65) auf vier Oktavseiten geschrieben die flüchtige Skizze eines vollständigen Beweises gefunden worden ist, welcher, auf die Kreisteilung gegründet, dem Beweise VI des quadratischen Reziprozitätsgesetzes entspricht. Es scheint diese Skizze einer späteren Zeit zu entstammen, vielleicht hervorgerufen durch \textsc{Eisensteins} bezügliche Arbeiten\begingroup\GPbothways{orig-71}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{28}, 1844, S.~53 und 223.}\endgroup, dessen Symbol \(\left[\frac{\kappa}{m}\right]\) hier auch von \textsc{Gauss} zur Bezeichnung des biquadratischen Charakters von \(\kappa\) bezüglich \(m\) für den Fall einer komplexen Primzahl \(m\) verwandt wird, während er für den allgemeineren Fall einer zusammengesetzten Zahl \(m\) das Symbol \(\left(\frac{\kappa}{m}\right)\) benutzt. Sicherlich wohl enthält sie das, was nach einer von \textsc{Eisenstein} an \textsc{Riemann} getanen und von diesem an \textsc{Schering} weitergegebenen Aussage\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-72}\footnote{Siehe \textsc{Schering}, Göttinger Nachrichten 1879, S.~384.}\endgroup\endgroup\ \textsc{Gauss} an \textsc{Eisenstein} brieflich mitgeteilt hat. Das Gesetz wird hier in etwas anderer Fassung als in der \textit{Comm. secunda} dahin ausgesprochen, dass, wenn \(m=a+bi,\ M=A+Bi\) zwei ungerade komplexe Zahlen ohne gemeinsamen Teiler und \(a,A\) ungerade sind,
\[
\left(\frac{m}{M}\right)=i^{\frac12 bB}\mathbin{.}\left(\frac{M}{m}\right)
\]
sei. An einer andern Stelle des Nachlasses (in Ec 2) sind noch verschiedene abweichende Formulierungen des Gesetzes vorhanden, deren eine hier mitgeteilt werden möge. Bezeichnen \(m=a+bi,\ m'=a'+b'i\) zwei verschiedene ungerade komplexe Primzahlen, wobei \(a,a'\) ungerade, und setzt man
\[
m'^{\frac14(a^2+b^2-1)}\equiv i^\mu\ (\mathrm{mod.}\ m),\quad m^{\frac14(a'^2+b'^2-1)}\equiv i^{\mu'}\ (\mathrm{mod.}\ m'),
\]
so ist
\[
\mu-\mu'-\tfrac12\bigl((a'-1)b+(a-1)b'+bb'\bigr)\equiv0\ (\mathrm{mod.}\ 4).
\]
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{66}{I 59}\ArithmeticHead{59}{R}{KUBISCHE UND BIQUADRATISCHE RESTE. KOMPLEXE GANZE ZAHLEN.}\HistoricalFoot{}{8*}
\noindent\hspace*{\parindent}Eine im wesentlichen gleiche Formulierung steht auch in dem im September 1813 begonnenen Handbuche 21, Bg, S.~24 (abgedruckt W. X1, S.~55), d. h. hinter den dort ebenfalls niedergeschriebenen Beweisen V und VI des quadratischen Reziprozitätsgesetzes (W. X1, S.~33 und 28), sie ist also vermutlich auch jüngeren Datums als 12. November 1813, was sich mit \textsc{Gauss}’ Angaben in dem erwähnten Briefe an \textsc{Dirichlet} wohl verträgt.

\Needspace{6\baselineskip}\begin{center}\bfseries 24.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Von dem, was \textsc{Gauss} in der Theorie der kubischen Reste, die er von Anfang an zugleich mit derjenigen der biquadratischen durchdachte, erarbeitet hat, geben uns nur die zuvor erwähnten Fragmente (W. VIII, S.~5—14) einige Kunde. Von ihnen finden sich die auf S.~5—8 abgedruckten in einem mit der Überschrift \textit{Uraniae sacrum} versehenen, im November 1802 begonnenen Hefte (Al) des Nachlasses unmittelbar auf astronomische und magnetische Rechnungen folgend, die bis 1805 ausgedehnte Beobachtungen benutzen; sie werden also vermutlich nicht sehr viel später aufgezeichnet sein. Teils hat \textsc{Gauss} in ihnen den kubischen Charakter einer Zahl (mod. \(p\)) in Zusammenhang gebracht mit der Darstellbarkeit von \(p\) durch gewisse binäre quadratische Formen, teils ihn mit Hilfe der Kreisteilung festzustellen gelehrt. So wird neben einem ähnlichen Satze über biquadratische Reste folgende Aussage von ihm gegeben (W. VIII, S.~7): Seien \(p\equiv1,\ q\equiv\pm1\) (mod. 3) zwei verschiedene Primzahlen und es werde entsprechend den doppelten Vorzeichen
\[
(a+3b\sqrt{-3})^{\frac{q\mp1}{3}}\equiv A\pm B\sqrt{-3}\ (\mathrm{mod.}\ q)
\]
gesetzt; je nach den drei möglichen Fällen
\[
B\equiv0,\ B\equiv A,\ B\equiv-A\ (\mathrm{mod.}\ q)
\]
ist dann
\[
q^{\frac{p-1}{3}}\equiv1,\ -\frac12-\frac12\mathbin{.}\frac{a}{3b},\ -\frac12+\frac12\mathbin{.}\frac{a}{3b}\ (\mathrm{mod.}\ p).
\]

In dieser Aussage liegt unmittelbar, wenn man sich \(p\) in seine komplexen Faktoren zerlegt denkt, das kubische Fundamentaltheorem für den Fall
\Xleaf{orig}{en}{67}{I 60}\ArithmeticHead{60}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}\(q\equiv-1\) (mod. 3). \textsc{Gauss}’ im Nachlassteile Ec 1 befindlicher, W. VIII, S.~9 abgedruckter Beweis desselben aber, der später gefunden sein wird als die vorerwähnten Untersuchungen, entspringt aus dem gleichen Ideenkreise, wie sein Beweis VI des quadratischen und der erwähnte Beweis des biquadratischen Gesetzes, nämlich aus den Eigenschaften des Ausdrucks
\[
r+\rho r^g+\rho^2r^{g^2}+\ldots+\rho^{p-2}r^{g^{p-2}},
\]
wo \(g\) eine primitive Wurzel (mod. \(p\)) und \(\rho\) eine kubische Einheitswurzel bedeutet. Da nach den \textsc{Fricke}schen Erläuterungen (W. VIII, S.~11) aus jener Aussage auch für den Fall \(q\equiv+1\) (mod. 3) das kubische Reziprozitätsgesetz, wie es später von \textsc{Jacobi}\begingroup\GPbothways{orig-73}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{2} (1827), S.~66, Werke VI, S.~233.}\endgroup\ und \textsc{Eisenstein}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{orig-74}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{27}, S.~289; \textbf{28}, S.~28 (1844).}\endgroup\endgroup\ bewiesen wurde, sich erschliessen lässt, ist mittelbar durch die \textsc{Gauss}sche Methode dieses Gesetz schon vordem in seiner ganzen Allgemeinheit festgestellt worden.

Ein weiteres Fragment (abgedruckt W. VIII, S.~15) zeigt \textsc{Gauss} bemüht, die Methode seiner Beweise III und V durch geeignete Einteilung des gesamten Restsystems eines Moduls in Drittel, wobei die Gittervorstellung benutzt wird, auf kubische Reste auszudehnen. Dass ein auf die Zahl Drei und einen Modul \(p=3n+1\) bezüglicher Beweis ihm in ähnlicher Weise geglückt sein muss, zeigt die vom 6. Januar 1809 datierte Tagebuchnotiz (Nr. 138 T.), aus der wohl zu schliessen ist, dass das letztgenannte Fragment vor diesem Datum verfasst worden ist. Andererseits kann es nicht vor dem August 1808 geschrieben sein, da es in \textsc{Gauss}’ Handbuch 18, Bd, vom Oktober 1805 erst S.~205—213 auf astronomische Beobachtungen aus diesem Monate folgt.

\Needspace{6\baselineskip}\begin{center}\bfseries 25.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Aus etwa derselben Zeit d. h. also aus dem letzten Drittel des Jahres 1808 (s. W. II, S.~398) stammen andere handschriftliche Aufzeichnungen, welche allgemeiner die Theorie der aus einer dritten Einheitswurzel \(\rho\) gebildeten komplexen ganzen Zahlen zum Gegenstande haben (W. II, S.~387—398).

Ist \(a+b\rho+c\rho^2\), wo \(\rho\) eine dritte Einheitswurzel bedeutet, eine komplexe Zahl mit rationalen \(a,b,c\), so lässt sich eine nächstgelegene ganze komplexe
\Xleaf{orig}{en}{68}{I 61}\ArithmeticHead{61}{R}{KUBISCHE UND BIQUADRATISCHE RESTE. KOMPLEXE GANZE ZAHLEN.}\nobreak{}Zahl so bestimmen, dass der »Determinant« (d. i. die Norm) der Differenz kleiner als 1 wird. Infolge hiervon ist der \textsc{Euklidische} Algorithmus anwendbar und folglich herrscht auch im Gebiete dieser komplexen ganzen Zahlen eindeutige Zerlegbarkeit. Hiermit hatte \textsc{Gauss} die Grundlage gewonnen, um das »letzte \textsc{Fermat}sche Theorem« für den dritten Grad, nämlich die Unlösbarkeit der kubischen Gleichung
\[
x^3+y^3+z^3=0
\]
nicht nur in rationalen, sondern allgemeiner in komplexen ganzen Zahlen der gedachten Art zu beweisen. Dieselben Identitäten benutzend, deren auch \textsc{Legendre} und die späteren Forscher sich bedient haben, zeigt \textsc{Gauss} zunächst, dass, wenn jene kubische Gleichung bestehen soll, eine der drei Zahlen \(x,y,z\) durch \(1-\rho\) teilbar sein muss, und leitet dann (auf zwiefachem Wege) aus einer vorausgesetzten Lösung in teilerfremden Zahlen eine zweite (und dritte) von gleicher Beschaffenheit her. Bei der auf dem zweiten Wege erhaltenen neuen Lösung ist die durch \(1-\rho\) teilbare Zahl nicht mehr ebenso oft durch \(1-\rho\) teilbar wie früher, wodurch der Beweis erbracht ist. Hier tritt auch schon der später von \textsc{Kummer}\begingroup\GPbothways{orig-75}\footnote{\textit{De numeris complexis, qui radicibus unitatis et numeris integris realibus constant}, Vratislaviae typis universitatis, 1844; vergl. \textsc{Crelles} Journal für Mathematik \textbf{35} (1847), S.~362.}\endgroup\ begründete Satz auf, dass eine komplexe ganze Zahl \(f(\rho)\), deren analytischer Modul gleich 1 ist, \(\pm\rho^n\) sein muss.

Was endlich die Fragmente W. VIII, S.~21 anbelangt, so finden sich die beiden ersten von ihnen in \textsc{Gauss}’ Handbuch 18, Bd vom Oktober 1805, S.~201—204, also nach den schon bei dem Fragmente W. VIII, S.~15 erwähnten Beobachtungen vom August 1808, aber vor diesem Fragmente selbst und sind demnach zwischen denselben Daten verfasst wie dieses. Die im zweiten derselben behandelte kubische Form
\[
x^3+ny^3+n^2z^3-3nxyz
\]
tritt schon auf S.~151 jenes Handbuchs auf d. i. vor dem Beweise für die Irreduzibilität der allgemeinen Kreisteilungsgleichung, den man auf den 12. Juni 1808 datieren darf, und findet sich auch an andern Stellen des Nachlasses, so z. B. auf einer leider undatierten Rechnung für die Sternwarte in Göttingen in Ec 1, woher auch das dritte der Fragmente (W. VIII, S.~23)
\Xleaf{orig}{en}{69}{I 62}\ArithmeticHead{62}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}entnommen ist. Alle diese Notizen stammen wohl ziemlich aus der gleichen Zeit. Die gedachten Fragmente lassen nun ersehen, dass \textsc{Gauss} auch die aus einer beliebigen Kubikwurzel \(r=\sqrt[3]{n}\) für ein ganzzahliges \(n\) gebildeten komplexen ganzen Zahlen in den Bereich seiner Untersuchungen gezogen hat. Ist \(a+b\nu+c\nu^2\) eine solche, so ist ihre Norm
\[
N=a^3+nb^3+n^2c^3-3nabc
\]
und \(n\) ist kubischer Rest in Bezug auf jeden Teiler von \(N\). Durch die Substitution
\[
\begin{aligned}
x&=ax'+ncy'+nbz'\\
y&=bx'+ay'+ncz'\\
z&=cx'+by'+az'
\end{aligned}
\]
geht die Form \(x^3+ny^3+n^2z^3-3nxyz\) über in
\[
N\mathbin{.}(x'^3+ny'^3+n^2z'^3-3nx'y'z'),
\]
ein Satz, welcher die Reproduktion dieser Form durch Zusammensetzung mit sich selbst ausspricht und eine Grundlage bildet für die Auflösung der Gleichung
\[
x^3+ny^3+n^2z^3-3nxyz=1,
\]
mit der sich \textsc{Gauss} (Nr. 137 T.) vom 23. Dezember 1808 an ebenfalls beschäftigt hat.

\Needspace{7\baselineskip}\begin{center}\textls[100]{d. Transzendente Zahlen. Asymptotische Gesetze und mittlere Werte.}\\\textls[100]{Bestimmung der Klassenanzahl.}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 26.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Um vollständig zu sein, muss noch erwähnt werden, dass \textsc{Gauss} auch der Frage nach der arithmetischen Beschaffenheit der Zahl \(\pi\) nahe getreten ist und einen eigenen Beweis für die Irrationalität der Tangenten rationaler Bögen gegeben hat (W. VIII, S.~27) nebst kritischen Bemerkungen über die voraufgegangenen bezüglichen Arbeiten von \textsc{Lambert} und \textsc{Legendre}\begingroup\GPbothways{orig-76}\footnote{Die kritischen Bemerkungen, von denen im Text die Rede ist, werden von R. \textsc{Fricke} in seiner Bemerkung W. VIII, S.~29 erwähnt, sind aber nicht abgedruckt. Sie stehen auf mehreren Kleinoktavblättern und sind augenscheinlich früher geschrieben als der auf einem Grossquartblatte stehende, W. VIII, S.~27, 28 abgedruckte »Beweis« (beides in Ee, Kapsel 45). Von diesem »Beweis« findet sich übrigens auch noch eine von fremder Hand herrührende Abschrift, die am Schluss die Angabe enthält »\textsc{Gauss} 1850 August 20«. Die kritischen Bemerkungen beziehen sich auf die von \textsc{Legendre} in seinen \textit{Élémens de Géométrie} (S.~295 in der 7. Ausgabe von 1808) erwähnte Abhandlung von \textsc{Lambert} »in den Mem. de l’Ac. de Berlin 1761«. Gemeint ist offenbar die Abhandlung \textit{Mémoire sur quelques propriétés remarquables des quantités transcendantes circulaires et logarithmiques}, lu en 1767, Histoire de l’Académie, Berlin (1761) 1768, S.~265. \textsc{Gauss} sagt in bezug auf den dort von \textsc{Lambert} gegebenen Beweis für die Irrationalität von \(\pi\): »Dieser Beweis ist auf eine ziemlich schwerfällige und verworrene Art dargestellt, und man könnte sagen, dass die Denkschrift nicht sowohl einen klar entwickelten Beweis enthalte, als vielmehr nur das Material zu dem Beweise. Folgende Erläuterungen können dazu dienen, das Verständnis zu erleichtern«. In bezug auf diese Abhandlung \textsc{Lamberts} vergl. man den Aufsatz von A. \textsc{Pringsheim} »\textit{Über die ersten Beweise der Irrationalität von \(e\) und \(\pi\)}«, Münchener Sitzungsberichte \textbf{28}, 1898, S.~325, wo auch \textsc{Euler} als Vorgänger von \textsc{Lambert} zu seinem Rechte kommt.}\endgroup. Desgleichen
\Xleaf{orig}{en}{70}{I 63}\ArithmeticHead{63}{R}{TRANSZENDENTE ZAHLEN.}\nobreak{}sind hier die umfangreichen Rechnungen und Tabellen (W. II, S.~477—495) zur Zyklotechnie zu nennen, die \textsc{Gauss} ausgeführt hat und welche den Zweck verfolgen, die Bögen, deren Kotangenten gegebene rationale Zahlen sind, genau zu berechnen. Auf Grund der Formel
\[
\operatorname{arc\,cotg}\frac{y}{a}=\operatorname{arc\,cotg}\frac{y+x}{a}+\operatorname{arc\,cotg}\frac{y+z}{a}
\]
für
\[
y^2+a^2=xz
\]
lassen sich die Bögen für kleine Kotangenten aus denen für grosse bestimmen, für welche die bekannten Reihen stärker konvergieren. So hat \textsc{Gauss} u. a. (s. W. II, S.~501) für \(\frac\pi4\) die beiden Ausdrücke
\[
\begin{aligned}
\frac\pi4&=12(18)+8(57)-5(239)\\
&=12(38)+20(57)+7(239)+24(268)
\end{aligned}
\]
gegeben, in denen \((18)=\operatorname{arc\,cotg}18\) usw. ist, und die wesentlich schneller zum Ziele führen als frühere, von \textsc{Machin}, \textsc{Euler}, \textsc{Vega} u. A. gegebene ähnliche Formeln.

Veröffentlicht hat \textsc{Gauss} weitere zahlentheoretische Arbeiten nicht, obwohl er zweifelsohne noch Manches gewusst hat, dessen Kenntnis für uns wertvoll gewesen sein würde. Wir haben nun aber, auf die Zeit der D. A. zurückgehend, in Anknüpfung an die artt. 301 und 302 derselben noch von einem andern Gebiete zu handeln, dessen Aufschliessung wir gewohnt sind, \textsc{Dirichlet}
\Xleaf{orig}{en}{71}{I 64}\ArithmeticHead{64}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}zuzusprechen, wenn wir von seinen »analytischen Methoden der Zahlentheorie« reden. Den selbständigen Leistungen dieses Forschers geschieht kein Abbruch, wenn man auch nach dem Zeugnis des handschriftlichen Nachlasses von \textsc{Gauss} anerkennen muss, dass vor \textsc{Dirichlet} schon \textsc{Gauss} auch in diesem Gebiete Pfadfinder gewesen ist.

Es handelt sich zunächst um asymptotische Gesetze der Zahlentheorie\begingroup\GPbothways{orig-77}\footnote{Zum Folgenden vergl. W. X1, S.~11 ff., wo die im Text besprochenen Nachlassstücke abgedruckt sind; in den Bemerkungen S.~16 ff. findet man auch Hinweise auf die neuere Literatur.}\endgroup. Hier hatte \textsc{Gauss}, wie erwähnt, mit der Abzählung der Primzahlen frühzeitig begonnen, sie nach 1811 von Zeit zu Zeit fortgesetzt und später durch \textsc{Goldschmidt} bis zum Umfange der Tafel W. II, S.~435 weiterführen lassen; auch hatte er bald schon den Integrallogarithmus als geeigneten asymptotischen Ausdruck für die Menge der Primzahlen unter einer gegebenen Grenze erkannt. In der Tat finden sich in \textsc{Gauss}’ Exemplar der \textit{logarithmischen Tafeln} von \textsc{Schulze} Aufzeichnungen vom Mai 1796 (vergl. Nr. 9 T. vom 31. Mai 1796), nach denen die Menge der Primzahlen unterhalb \(a\) asymptotisch durch \(\frac{a}{\log a}\), die Menge der Zahlen, welche aus zwei Primfaktoren zusammengesetzt sind, durch \(\log\log a\mathbin{.}\frac{a}{\log a}\) und »wahrscheinlich« die Menge derjenigen, welche aus drei Primfaktoren bestehen, durch \(\frac12(\log\log a)^2\mathbin{.}\frac{a}{\log a}\) usw. in infinitum ausgedrückt werde. Ferner gibt \textsc{Gauss} an derselben Stelle für die Menge der Zahlen unterhalb \(a\) ohne gleiche Faktoren den asymptotischen Ausdruck
\[
\frac{a}{\displaystyle\sum_n\frac1{n^2}},
\]
allgemeiner für die Menge derjenigen, welche höchstens \(\kappa=2,3,\ldots\) gleiche Faktoren haben, den Ausdruck
\[
\frac{a}{\displaystyle\sum_n\frac1{n^{\kappa+1}}}.
\]
Desgleichen findet er für die Summe der reziproken Primzahlen unterhalb \(x\) die Gleichung
\[
\sum\frac1p=\log\log x+V,
\]
\Xleaf{orig}{en}{72}{I 65}\ArithmeticHead{65}{R}{ASYMPTOTISCHE GESETZE.}\HistoricalFoot{X\textsubscript{2}.}{9}\nobreak{}wo \(V\) wahrscheinlich eine der Zahl \(1{,}266\) nahe Konstante sei und für das entsprechende Produkt
\[
\prod\frac1{1-\frac1p}
\]
den Ausdruck \(a\mathbin{.}\log x\), wo \(a\) eine der Zahl \(1{,}874\) nahe Konstante. Noch findet sich der Ausspruch: numerus factorum usque ad \(n\)
\[
(\log\log n+1)n.
\]

In \textsc{Gauss}’ Exemplar der \textsc{Lambert}schen \textit{Tabellen} wird für die Anzahl aller nur aus den Faktoren \(2,3,5,7\) bestehenden Zahlen unterhalb \(n\) der (nicht korrekte) asymptotische Ausdruck gegeben:
\[
\frac{\frac18(\log n)^4}{\log2\mathbin{.}\log3\mathbin{.}\log4\mathbin{.}\log5}.
\]
Desgleichen steht in einem im November 1799 begonnenen Hefte des Nachlasses (Ac) S.~19 der Satz, dass die Summe
\[
\sum_1^n\frac{\varphi(n)}{n^2},
\]
wo \(\varphi(n)\) die \textsc{Euler}sche Funktion, quam proxime durch \(\frac6{\pi^2}\log n+\mathrm{const.}\) ausgedrückt werde, während die Konstante etwa \(0{,}697413\) sei; und in einem andern im Juli 1800 begonnenen Hefte (Ae) wird S.~39 für die Anzahl \(\psi(M)\) der Teiler einer Zahl \(M\) die asymptotische Formel
\[
\sum\psi(M)=M(\log M+0{,}15443)+?
\]
gegeben. Die Notizen Nr. 14 und 31 des \textsc{Gauss}schen \textit{Tagebuchs} vom 20. Juni und 6. September 1796 sprechen ferner zwei asymptotische Gesetze aus, für die zuerst \textsc{Dirichlet} einen Beweis bekannt gemacht hat, und welche mit Benutzung des \textsc{Euler}schen Zeichens \(\int n\) für die Summe der Teiler einer Zahl \(n\) sowie der \textsc{Euler}schen Funktion \(\varphi(n)\) in den Formeln
\[
\frac{\int1+\int2+\ldots+\int n}{\frac{n(n+1)}2}=\frac{\pi^2}{6}
\]
d. i.
\[
\frac{\int1+\int2+\ldots+\int n}{n}=\frac{\pi^2}{12}\mathbin{.}n
\]
\Xleaf{orig}{en}{73}{I 66}\ArithmeticHead{66}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}beziehungsweise
\[
2\mathbin{.}\frac{\varphi(2)+\varphi(3)+\ldots+\varphi(n)}{n^2}=\frac6{\pi^2}
\]
ihren Ausdruck finden. Die letztere Formel hat \textsc{Gauss} auch auf einem aus den letzten Augusttagen des Jahres 1796 stammenden \textit{Exercitationes mathematicae} betitelten Blättchen (abgedruckt W. X1, S.~138, siehe besonders S.~140) aufgezeichnet.

Bei dem gänzlichen Fehlen jeder Andeutung einer für die Auffindung dieser Formeln dienenden Methode hat es fast den Anschein, als ob alle diese Ergebnisse nur induktiv gefunden seien, so schwer es andererseits zu denken ist, dass derartig verborgen liegende Beziehungen ohne den Anhalt bestimmter theoretischer Gesichtspunkte erkannt sein sollten.

\Needspace{7\baselineskip}\begin{center}\textbf{27.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Neben diesen nur handschriftlich vorhandenen Sätzen stehen die in den genannten Artikeln der D. A. angeführten asymptotischen Bestimmungen des dort definierten »Mittelwerts« für die Anzahl der Geschlechter eigentlich primitiver binärer quadratischer Formen als Funktion ihrer Determinante \(\pm D\):
\[
\frac4{\pi^2}\mathbin{.}\log D+\frac8{\pi^2}C+\frac{48}{\pi^4}\mathbin{.}\sum\frac{\log n}{n^2}-\frac{2\log2}{3\pi^2},
\]
wo \(C\) die \textsc{Euler}–\textsc{Mascheroni}sche Konstante bedeutet, und des Mittelwerts für die Anzahl ihrer Klassen bei negativer Determinante \(-D\):
\[
\frac{2\pi}{7\mathbin{.}\displaystyle\sum\frac1{n^3}}\mathbin{.}\sqrt D-\frac2{\pi^2}.
\]
Obwohl auch hier jede Andeutung der angewandten Methode fehlt, wird doch ausdrücklich von \textsc{Gauss} ausgesprochen (art. 304), dass er durch eine theoretische Untersuchung, deren Grundsätze er bei anderer Gelegenheit mitteilen wolle, zu diesen Formeln gelangt sei, und ein schriftlicher Vermerk (W. I, S.~476, Anmerkung zum art. 302) in seinem Handexemplare der D. A. setzt die Entstehung derselben auf den Anfang des Jahres 1799. In der Tat findet man in \textsc{Gauss}’ im November 1799 begonnenen Heftchen (Ac) S.~19 (abgedruckt W. X1, S.~15) die erstere Anzahl, freilich erst in der unbestimmteren Form
\Xleaf{orig}{en}{74}{I 67}\ArithmeticHead{67}{R}{MITTLERE WERTE. BESTIMMUNG DER KLASSENANZAHL.}\HistoricalFoot{}{9*}
\[
a\log D+\beta,
\]
und an anderer Stelle (Eb) schon etwas bestimmter und mit dem Zusatz: »Multitudo generum per disquisitionem theoreticam inventa est« durch
\[
\frac8{\pi^2}\log D+\mathrm{const.}\GPmarkat{orig-78}{\footnotemark}
\]
\begingroup\GPplainnote{orig-78}\footnotetext{Im Nachlasse steht in diesen Formeln \(N\) statt \(D\), sicher aber in gleicher Bedeutung.}\endgroup{}
ausgesprochen. Der für die zweite Anzahl angegebene Ausdruck, abgesehen von der Konstanten \(\frac{-2}{\pi^2}\), welche \textsc{Gauss} auch an späterer Stelle (W. II, S.~284) unterdrückt hat, tritt bereits in \textsc{Gauss}’ im November 1798 begonnenem Heft (Ab) S.~8 auf, ohne Angabe seiner Bedeutung. Die entsprechende Untersuchung für Formen mit positiver Determinante, deren Resultat schon in art. 304 D. A. richtig vermutet wird, erledigte sich nach dem Additamentum ad. art. 306 X (W. I, S.~466) und der Anmerkung zu demselben (ebendas. S.~476) erst am Ende des Jahres 1800. In dieser Zwischenzeit muss \textsc{Gauss} die analytischen Betrachtungen ausgebildet haben, die er in zwei Abhandlungen aus den Jahren 1834, 1837 niedergelegt hat und die (W. II, S.~269) mit ausführlichen Erläuterungen \textsc{Dedekinds} abgedruckt sind, Betrachtungen, welche ihn schon vor \textsc{Dirichlet} zur Bestimmung des wahren Wertes der Klassenanzahl geführt haben.

Sie gründen sich auf denselben geometrischen Hilfssatz wie bei \textsc{Dirichlet}. Denkt man sich im rechtwinkligen Gitter ganzzahliger Punkte, wie es bei den komplexen ganzen Zahlen \(a+bi\) auftritt, eine geschlossene Kurve vom Inhalte \(V\) und nennt \(M\) die Anzahl der Gitterpunkte (oder Quadrate \(\kappa^2\)), welche in ihr Inneres fallen, so ist, wenn die Kurve gleichmässig nach allen Richtungen unendlich erweitert wird, \(\lim\frac MV=1\), oder anders ausgedrückt: bleibt \(V\) konstant, nehmen aber die Quadrate unendlich ab, so ist
\[
\lim_{\kappa=0}\frac{M\kappa^2}{V}=1.
\]
Da die Anzahl der Punkte innerhalb der Kurve
\[
ax^2+2bxy+cy^2=A
\]
bei negativer Determinante \(-D\) die Anzahl \(F(A)\) der Darstellungen aller Zahlen \(1,2,3,\ldots A\) mittels der Form \((a,b,c)\) ist, so ergibt sich dem \Xleaf{orig}{en}{75}{I 68}\ArithmeticHead{68}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN.}\nobreak{}Hilfssatze zufolge für die mittlere Anzahl der Darstellungen einer Zahl \(A\) durch dieselbe Form die Gleichung
\[
\lim_{A=\infty}\frac{F(A)}A=\frac\pi{\sqrt D}.
\]
Da sie nur von der Determinante \(D\) abhängt, so erschliesst man für die mittlere Anzahl der Darstellungen einer Zahl \(A\) durch das gesamte Formensystem mit der Determinante \(-D\) den Wert
\[
h\mathbin{.}\frac\pi{\sqrt D},
\]
in welchem \(h\) die Klassenzahl dieses Systems bedeutet.

Stimmen soweit die Methoden beider Forscher mit einander überein, so unterscheiden sie sich in der Herleitung eines zweiten Grenzwertes für dieselbe mittlere Anzahl d. i. in deren Zurückführung auf die Summe
\[
\sum_{n=1}^{\infty}\left(\frac Dn\right)\frac1n,
\]
bezüglich welcher auch die erhaltenen \textsc{Gauss}schen Notizen nicht genügenden Aufschluss geben. An einem besonders glücklichen Tage aber, dem 30. November 1800 (Nr. 114 T.), gelang es \textsc{Gauss}, die Klassenanzahl für Formen mit negativer Determinante unter dreifacher Gestalt zu bestimmen: einmal mittels der gedachten Summe, ein zweites Mal unter der Gestalt eines unendlichen Produktes, ein drittes Mal mittels trigonometrischer Funktionen (s. W. II, S.~285, wo auch für die Klassenanzahl bei positiver Determinante entsprechende Ausdrücke gegeben sind), und er fand endlich noch am 3. Dezember desselben Jahres (Nr. 115 T.) für Formen mit negativer Determinante \(-D\) jenen einfachen, nur aus der Menge der Zahlen unterhalb \(D\), welche Teiler bezw. Nichtteiler der Form \(x^2+D\) sind, gebildeten Ausdruck (s. ihn W. II, S.~286, [VII] für den Fall, wo \(D\) eine Primzahl von der Form \(4n+1\) ist), den für diesen einfachsten Fall einer Primzahldeterminante \(-p\) zuerst \textsc{Jacobi}\begingroup\GPbothways{orig-79}\footnote{\textsc{Crelles} Journal für Mathematik \textbf{9} (1832), S.~189, Werke VI, S.~420.}\endgroup{} bekannt gemacht hat.

Mit Hilfe dieses Ausdrucks konnte \textsc{Gauss} eine Reihe von Sätzen über die
\Xleaf{orig}{en}{76}{I 69}\ArithmeticHead{69}{R}{BESTIMMUNG DER KLASSENANZAHL.}\nobreak{}Verteilung der quadratischen Reste \((\mathrm{mod.}\ p)\) auf die Achtel bezw. Zwölftel des Intervalls \(1\) bis \(p\) aufstellen (W. II, S.~288—291, 301—303), sowie endlich auch, was gelegentlich der \textit{Comm. prima} über biquadratische Reste noch als eine Lücke angedeutet worden, für den Fall \(p\equiv5\ (\mathrm{mod.}\ 8)\) die, für den andern Fall \(p\equiv1\ (\mathrm{mod.}\ 8)\) bis auf den heutigen Tag noch ungelöste Frage entscheiden (W. II, S.~287), mit welchem Vorzeichen behaftet die Basis \(b\) der Zerlegung \(p=a^2+b^2\) im Schlusstheoreme jener Abhandlung erhalten werde. Diese Verknüpfung einander scheinbar sehr entlegener Gegenstände und Gedanken, hat \textsc{Gauss} selbst als eine sehr verschlungene und interessante bezeichnet (Brief an \textsc{Dirichlet} vom 30. Mai 1828, W. II, S.~516).

\bigskip
So sehen wir, wohin wir uns auch wenden, \textsc{Gauss}’ Forschung schon in jedes der verschiedenen Gebiete, welche die heutige Wissenschaft der höheren Arithmetik umfasst, tief und bahnbrechend eindringen; keins, das nicht — die additive Zahlentheorie etwa ausgenommen — auf \textsc{Gauss}’ Arbeiten als seine Grundlage oder den Keim seiner Entwicklung zu weisen hätte. Denn auch die Idealtheorie der algebraischen Zahlenkörper weist uns auf die von \textsc{Gauss} erkannte Notwendigkeit der Zahlen \(a+bi\) zurück und ist nur ihr Analogon auf höherer Stufe.

\begin{center}\small SCHLUSSBEMERKUNG.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Die meisten textlichen Änderungen und neu hinzugekommenen Fussnoten, die der vorstehende Abdruck meines Aufsatzes gegenüber der ursprünglichen, 1911 erschienenen Fassung aufweist, sind aus Mitteilungen der Herren \textsc{F. Klein}, \textsc{L. Schlesinger} und \textsc{P. Stäckel} hervorgegangen. Herrn \textsc{Schlesinger} ist auch die übersichtliche Gliederung zu verdanken, die der Aufsatz erhalten hat.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\endgroup
\begin{center}\rule{.24\textwidth}{.3pt}\end{center}

\par
\Needspace{8\baselineskip}\Xleaf{orig}{en}{77}{I 70}\NoSourceHead
\begin{center}
{\Large ANHANG.}\par\bigskip
{\Large ÜBER EINEN SATZ VON GAUSS.}\par\medskip
Von M. A. \textsc{Stern.}\par\medskip
\rule{.65\textwidth}{.3pt}\par
{\small Nachrichten von der Königlichen Gesellschaft der Wissenschaften\par
und der G. A.-Universität zu Göttingen, 1869, S.~330—334.}\par
\rule{.65\textwidth}{.3pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Unter den wissenschaftlichen Papieren meines verstorbenen Freundes Dr. M. \textsc{Reiss}, deren Durchsicht ich im Auftrage seiner Familie unternommen habe, findet sich ein aus 32 Quartseiten bestehendes Heft, welches ohne Zweifel gänzlich von \textsc{Gauss} geschrieben ist. Es besteht fast nur aus Formeln und Rechnungen, selten sind einzelne Worte eingestreut. Die Entstehung dieses Heftes ist leicht zu erklären. \textsc{Reiss} hat nemlich von Ostern 1823 bis Ostern 1825 hier in Göttingen studirt und bei \textsc{Gauss} Privatissima gehört. Das erwähnte Heft enthält die Entwickelungen, welche \textsc{Gauss} während des mündlichen Vortrages niederschrieb. Es ergiebt sich dies deutlich aus einem andern von \textsc{Reiss} geschriebenen und unter seinen Papieren befindlichen Hefte, welches die Aufschrift hat: \textit{Ausarbeitung des in dem Vortrage des Herrn Hofrath Gauss Enthaltenen, angefangen den 8. Nov. 1824.} Dieses \textsc{Reiss}sche Heft nebst einigen dazu gehörenden losen Blättern enthält, wie die Übereinstimmung der Formeln zeigt, die Ausarbeitung dessen, was auf den ersten 10 Seiten des von \textsc{Gauss} geschriebenen Heftes vorkommt und z. B. den Beweis des \textsc{Harriot}schen Lehrsatzes, welchen \textsc{Gauss} später in dem \textsc{Crelle}schen Journal f. d. Mathematik [\textbf{3}, 1828, S.~1, Werke III, S.~65] bekannt gemacht hat. Mehr habe ich nicht aufgefunden. An einer Stelle des \textsc{Reiss}schen Heftes wird eine von \textsc{Gauss} im Sommer 1824 ersonnene Methode erwähnt. Man kann hieraus in Verbindung mit dem oben erwähnten Datum schliessen, dass das von \textsc{Gauss} geschriebene Heft im Laufe des Wintersemesters 1824—1825 entstanden ist.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{78}{I 71}\ArithmeticHead{71}{R}{M. A. STERN, ÜBER EINEN SATZ VON GAUSS.}
Nur an einer Stelle dieses Heftes findet sich eine grössere Zahl zusammenhängender Worte und diese enthalten einen Satz aus der höheren Arithmetik. Die Worte lauten:
\begin{center}\begin{tabular}{@{}l@{}}
\(a\) ganze (pos. oder neg.) Zahl von der Form \(4k+1\)\\
\(n\) beliebige ganze positive Zahl ungerade\\
\(a\) und \(n\) sollen keinen gemeinschaftlichen Theiler haben\\
\(f\) alle ungeraden Zahlen \(1,3,5,7,\ldots,n-2\)\\
\(q\) ganzer Theil des Quotienten \(\frac{af}n\).
\end{tabular}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Unter allen \(q\) finden sich ebensoviele von der Form \(4k+2\) wie von der Form \(4k+3\).

Hierauf folgen Formeln, welche offenbar in keiner Beziehung zu diesen Worten stehen. Dann aber kommen Andeutungen eines Beweises des in diesen Worten enthaltenen Satzes, welche man leicht ergänzen kann. Ich lasse hier diesen Beweis folgen, indem ich bemerke, dass ich das von mir hinzugefügte in Klammern eingeschlossen habe; alles Übrige steht in dem Hefte.

[Es bezeichne]
\begin{center}\begin{tabular}{@{}l@{}}
\(f\) die Zahlen \(1,3,5,7,9,\ldots,n-2\)\\
\(g\) die Zahlen \(2,4,6,8,10,\ldots,n-1\)\\
\(h\) die Zahlen \(1,2,3,4,\ldots,\frac12(n-1)\)\\
\(i\) die Zahlen \(\frac12(n+1),\ \frac12(n+3),\ldots,n-1,\)
\end{tabular}\end{center}
\begin{center}\begin{tabular}{@{}l@{}}
\(f^0\) die Zahlen \(\frac{af}n\), deren ganzer Theil von der Form \(4k\)\\[3pt]
\(f'\) die Zahlen \(\frac{af}n\), deren ganzer Theil von der Form \(4k+1\)\\[3pt]
\([f''\) die Zahlen \(\frac{af}n\), deren ganzer Theil von der Form \(4k+2\)\\[3pt]
\(f'''\) die Zahlen \(\frac{af}n\), deren ganzer Theil von der Form \(4k+3]\)\\[3pt]
\(g^0\) die Zahlen \(\frac{ag}n\), deren ganzer Theil von der Form \(4k,\)
\end{tabular}\end{center}\nopagebreak[4]
\noindent [ebenso bezeichne \(g',g'',g'''\) die Zahlen \(\frac{ag}n\), deren ganzer Theil bezüglich von der Form \(4k+1,\ 4k+2,\ 4k+3\) ist und \(h^0,h',h'',h'''\) die Zahlen \(\frac{ah}n\), deren ganzer Theil bezüglich von der Form \(4k,4k+1,4k+2,4k+3\) ist, ferner \(i^0,i',i'',i'''\) die Zahlen \(\frac{ai}n\), deren ganzer Theil bezüglich von der Form \(4k,4k+1,4k+2,4k+3\) ist. Sei \(F^0,F',F'',F'''\) bezüglich die Anzahl der \(f^0,f',f'',f'''\), dieselbe
\Xleaf{orig}{en}{79}{I 72}\ArithmeticHead{72}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN. ANHANG.}\nobreak{}Bedeutung sollen \(G^0,G',G'',G'''\) in Beziehung auf \(g\), \(H^0,H',H'',H'''\) in Beziehung auf \(h\), \(I^0,I',I'',I'''\) in Beziehung auf \(i\) haben. Dann ist:]
\[
\begin{aligned}
F^0+G^0&=H^0+I^0\\
F'+G'&=H'+I'\\
F''+G''&=H''+I''\\
F'''+G'''&=H'''+I'''.
\end{aligned}
\]
\begin{center}\begin{tabular}{@{}l@{}}
Jedes \(2h^0\) ist entweder ein \(g^0\) oder \(g'\)\\
Jedes \(2h'\) ist entweder ein \(g''\) oder \(g'''\)\\
Jedes \(2h''\) ist entweder ein \(g^0\) oder \(g'\)\\
Jedes \(2h'''\) ist entweder ein \(g''\) oder \(g''',\)
\end{tabular}\end{center}
\begin{center}\begin{tabular}{@{}rl@{}}
also & [die] \(2h^0\) vereinigt mit den \(2h''\) [giebt] \(g^0\) oder \(g'\)\\
& [die] \(2h'\) vereinigt mit den \(2h'''\) [giebt] \(g''\) oder \(g'''.\)
\end{tabular}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}[Hieraus folgt]
\[
\begin{aligned}
H^0+H''&=G^0+G'\\
H'+H'''&=G''+G'''
\end{aligned}
\]
[und da \(F'''+G'''=H'''+I'''\)]
\[
\begin{aligned}
G'''&=H'''+I'''-F'''\\
&=H'+H'''-G''
\end{aligned}
\]
also
\[
I'''-F'''=H'-G''
\]
oder
\[
I'''-H'=F'''-G''.
\]
[Nun liegt] \(ai^0\) zwischen \(4kn\) und \(4kn+n\) [, also] \(a(n-i^0)\) zwischen \(an-(4kn+n)\) und \(an-4kn\).

[Ist] \(a=4\lambda+1\) [, so liegt] \(a(n-i^0)\) zwischen \(4(\lambda-k)n\) und \(4(\lambda-k)n+n\) [, d. h. es giebt so viel Zahlen \(i^0\) als \(h^0\). Ebenso findet man, dass es soviel Zahlen \(i'\) als \(h'''\), soviel Zahlen \(i''\) als \(h''\) und soviel Zahlen \(i'''\) als \(h'\) giebt. Also:]
\[
\begin{aligned}
I^0&=H^0\\
I'&=H'''\\
I''&=H''\\
I'''&=H'.
\end{aligned}
\]
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{80}{I 73}\ArithmeticHead{73}{R}{M. A. STERN, ÜBER EINEN SATZ VON GAUSS.}\HistoricalFoot{X\textsubscript{2}.}{10}\noindent \nobreak{}[Aus der letzten Gleichung folgt]
\[
F'''=G''.
\]
[Aus denselben Betrachtungen findet man aber auch]
\[
\begin{aligned}
F^0&=G^0\\
F'&=G'''\\
F''&=G''\\
F'''&=G',
\end{aligned}
\]
[also]
\[
F''=F''',
\]
[was zu beweisen war, und]
\[
G'=G''[\hbox{\GPmarkat{orig-80}{\footnotemark}}].
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}
\begingroup\GPplainnote{orig-80}\footnotetext{In dem Manuskripte steht] \(F'=F''',\ G'=G'''\).}\endgroup
\endgroup

Ich bemerke noch schliesslich, dass ich diesen Satz auf ähnliche Weise in dem \textsc{Crelle}schen Journal für d. Mathematik Bd. 59 [, 1861, S.~146] bewiesen habe.

\begin{center}\small BEMERKUNGEN ZU DER VORSTEHENDEN NOTE.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}I. Der von \textsc{Stern} mitgeteilte \textsc{Gauss}sche Satz steht in nächster Beziehung zu dem Werke X1, S 51 aus \textsc{Gauss}’ Nachlass abgedruckten Satze, der, soweit er sich auf ein ungerades \(n\) bezieht, leicht aus ihm ableitbar ist. Mit Beibehaltung der in der vorstehenden Note angewandten Bezeichnung und indem
\[
af=qn+r,\ 0\EqualAboveLess r<n;\quad q'=\left[\frac q4\right]
\]
gesetzt wird, entsprechen den Werten
\[
f=f^0,f',f'',f'''
\]
die Werte
\[
\begin{aligned}
\left[\frac{af}{4n}+\frac12\right]&=q',q',q'+1,q'+1\\
\left[\frac{af}{4n}\right]&=q',q',q',q'\\
\left[\frac{af}{4n}+\frac12\right]-\left[\frac{af}{4n}\right]&=0,0,1,1.
\end{aligned}
\]
Daher ist
\[
\Sigma_f\left(\left[\frac{af}{4n}+\frac12\right]-\left[\frac{af}{4n}\right]\right)=F''+F'''.
\]
Ebenso findet sich
\[
\Sigma_h\left(\left[\frac{ah}{4n}+\frac12\right]-\left[\frac{ah}{4n}+\frac14\right]\right)=H''.
\]
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{81}{I 74}\ArithmeticHead{74}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN. ANHANG.}\noindent \nobreak{}Nach der vorstehenden Note ist aber
\[
F''+G''=H''+I'',
\]
andererseits
\[
G''=F''',\ H''=I'',
\]
also
\[
F''+F'''=2H'',
\]
wie in dem Satze Werke X1, S.~51 ausgesagt wird. Da \(F''=F'''\) ist, so folgt noch
\[
F''=F'''=H''.
\]
\begin{flushright}\textsc{Bachmann.}\end{flushright}

II. Angaben über Leben und Schriften von \textsc{Michel Reiss} (geb. 1805 zu Frankfurt a. M., gest. ebendaselbst 1869) findet man in der \textit{Allgemeinen Deutschen Biographie} XXVIII (1889), S.~143 und in \textsc{Poggendorffs} \textit{Biograph.-Literar. Handwörterbuch} III (1898), S.~1104. Die in der Einleitung zu der vorstehenden Note erwähnten Hefte hat der Sohn von M. A. \textsc{Stern}, Professor \textsc{Alfred Stern} (Zürich) nach dem Tode seines Vaters (1894) der Königl. Gesellschaft der Wissenschaften zu Göttingen geschenkt.
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\endgroup\ArithmeticHead{74}{L}{BACHMANN, ÜBER GAUSS’ ZAHLENTHEORETISCHE ARBEITEN. ANHANG.}
\bigskip\begin{center}\rule{.24\textwidth}{.3pt}\end{center}


\par\medskip\Needspace{3\baselineskip}\NoSourceHead\noindent[\textit{Die Abhandlung von Ludwig Schlesinger in der Fassung von 1933 ist hier ausgelassen.}]\par

\par\medskip\Needspace{3\baselineskip}\NoSourceHead\noindent[\textit{Die Abhandlung von Alexander Ostrowski in der Fassung von 1933 ist hier ausgelassen.}]\par

\clearpage\begingroup\NoSourceHead\Xleaf{orig}{en}{330}{s330}
\setlength{\fboxsep}{9pt}
\noindent\fbox{\fbox{\begin{minipage}[c][7.5in][c]{\dimexpr\textwidth-4\fboxsep-4\fboxrule\relax}
\begin{center}
{\Large\bfseries CARL FRIEDRICH GAUSS\par}
\vspace{.55in}
{\Huge\bfseries WERKE\par}
\vspace{.55in}
{\large\bfseries ZEHNTEN BANDES ZWEITE ABTEILUNG\par}
\medskip ABHANDLUNG IV
\vspace{.55in}

{\small HERAUSGEGEBEN\par}
\vspace{.3in}
{\small VON DER\par}
\vspace{.3in}
{\large GESELLSCHAFT DER WISSENSCHAFTEN\par}
\vspace{.3in}
{\small ZU\par}
\vspace{.3in}
{\large\bfseries\textls[180]{GÖTTINGEN}\par}
\vspace{.65in}
IN KOMMISSION BEI B. G. TEUBNER IN LEIPZIG\par
\medskip 1923.
\end{center}
\end{minipage}}}
\clearpage\pdfbookmark[0]{GAUSS ALS GEOMETER VON PAUL STÄCKEL}{orig-div-332-0}\hypertarget{orig-div-332-0}{}\zlabel{orig-div-332-0}\Xleaf{orig}{en}{332}{s332}\NoSourceHead
\HistoricalFoot{X\textsubscript{2} Abh. 4.}{1}
\begin{center}
\vspace*{.5in}
{\LARGE GAUSS ALS GEOMETER\par}
\vspace{1in}
VON
\vspace{.6in}

{\large PAUL STÄCKEL\par}
\vfill
\rule{\linewidth}{.4pt}\par
{\small Abdruck aus Heft 5 der \textit{Materialien für eine wissenschaftliche Biographie von Gauss}\par
gesammelt von F. \textsc{Klein}, M. \textsc{Brendel} und L. \textsc{Schlesinger}.\par
Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen. Mathem.-physik. Klasse. 1917.\par
Vorgelegt in der Sitzung vom 26. Oktober 1917.\par}
\rule{\linewidth}{.4pt}
\end{center}
\clearpage\Xleaf{orig}{en}{333}{s333}\Xleaf{orig}{en}{334}{IV 3}\NoSourceHead\HistoricalFoot{}{1\textsuperscript{*}}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-IV-s1}\textbf{1.}\par\medskip\textbf{\textls[80]{Einleitung}\GPmarkat{orig-81}{\footnotemark[1]}.}\end{center}
\begingroup\GPplainnote{orig-81}\footnotetext[1]{\textls[100]{Verzeichnis der Abkürzungen.}\par
\noindent W. für C. F. \textsc{Gauss}, Werke I—XI.\par
\noindent T. für das Wissenschaftliche Tagebuch, W. X\textsubscript{1}, S.~488—572.\par
\noindent Br. G.-\textsc{Sch.} für Briefwechsel zwischen \textsc{Gauss} und \textsc{Schumacher} I—VI, Altona 1860—1865.\par
\noindent Br. G.-O. für Briefwechsel zwischen \textsc{Gauss} und \textsc{Olbers}, in W. \textsc{Olbers}, Sein Leben und seine Werke II\textsubscript{1} und II\textsubscript{2}, Berlin 1900 und 1909.\par
\noindent Br. G.-\textsc{Bessel} für Briefwechsel zwischen \textsc{Gauss} und \textsc{Bessel}, Leipzig 1880.\par
\noindent Br. G.-\textsc{Bolyai} für Briefwechsel zwischen \textsc{Gauss} und W. \textsc{Bolyai}, Leipzig 1899.\par
\noindent P. Th. für P. \textsc{Stäckel} und F. \textsc{Engel}, Die Theorie der Parallellinien von \textsc{Euklid} bis auf \textsc{Gauss}, eine Urkundensammlung zur Vorgeschichte der nichteuklidischen Geometrie, Leipzig 1895.\par
\noindent \textsc{Bol.} für W. und J. \textsc{Bolyai}, Geometrische Untersuchungen herausgegeben von P. \textsc{Stäckel}; I. Leben und Schriften der beiden \textsc{Bolyai}, II. Stücke aus den Schriften der beiden \textsc{Bolyai}, Leipzig 1913.\par
\noindent \textsc{Lob.} für N. \textsc{Iw. Lobatschefskij}, zwei geometrische Abhandlungen, aus dem Russischen übersetzt, mit Anmerkungen und mit einer Biographie des Verfassers von F. \textsc{Engel}, Leipzig 1898—99.\par
\noindent \textsc{Sartorius} für W. \textsc{Sartorius v. Waltershausen}, \textsc{Gauss} zum Gedächtniss, Leipzig 1856.\par
\noindent \textsc{Bachmann} für P. \textsc{Bachmann}, Über \textsc{Gauss}' zahlentheoretische Arbeiten, Materialien für eine wissenschaftliche Biographie von \textsc{Gauss}, Heft I, 1911; W. X\textsubscript{2}, Abh. I.\par
\noindent \textsc{Schlesinger} für L. \textsc{Schlesinger}, Über \textsc{Gauss}' Arbeiten zur Funktionentheorie, Materialien usw., Heft III, 1912; W. X\textsubscript{2}, Abh. II.}\endgroup
\noindent\hspace*{\parindent}\textsc{Gauss} gehört zu den grossen Mathematikern, deren eigentümliche Begabung
schon in der ersten Jugend durch ungewöhnliche Leistungen im
Zahlenrechnen hervortrat. Auch während er das Collegium Carolinum zu
Braunschweig besuchte (1792—1795), hat er viel gerechnet; schon im Jahre
1794 erfand er die Methode der kleinsten Quadrate. Auf umfangreiches
numerisches Beobachtungsmaterial gründen sich auch die 1775 beginnenden
Untersuchungen in der höheren Arithmetik, die 1801 in den \textit{Disquisitiones
arithmeticae} einen ersten Abschluss erhalten. Neben die zahlentheoretischen
Untersuchungen treten in diesen Jahren höchster Schaffenskraft die
\Xleaf{orig}{en}{335}{IV 4}\ArithmeticHead{4}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\setcounter{footnote}{0}\nobreak{}Entdeckungen auf dem Gebiete der elliptischen Funktionen, und auch die Algebra
gehört, wie das \textit{Tagebuch}\begingroup\GPbothways{orig-82}\footnote{Das von \textsc{Gauss} während der Jahre 1799 bis 1815 geführte wissenschaftliche Tagebuch oder Notizenjournal ist abgedruckt W. X\textsubscript{1}, S.~488—572; es wird im Folgenden mit T. angeführt.}\endgroup{} zeigt und die Dissertation (1799) bestätigt,
zu den mathematischen Gegenständen, denen sich der junge \textsc{Gauss} zuwendet.
Im Vergleich zur Analysis steht die Geometrie im Hintergrunde; doch lässt
eine Aufzeichnung im \textit{Tagebuch} vom September 1799 (T. Nr. 99) schon die
grosse Frage nach den Gründen der Geometrie anklingen.
\par
Die nun einsetzende astronomische Periode, die sich bis etwa 1816 erstreckt,
bringt nach Aussen hin keine wesentliche Änderung, denn unter den
Veröffentlichungen kommen nur Beiträge zur elementaren Geometrie in Betracht.
Nachlass und Briefwechsel zeigen jedoch, dass die Forschungen über
die Grundlagen der Geometrie nicht geruht haben, und gerade in der Zeit
zwischen 1810 und 1816 ist \textsc{Gauss} zu den grundlegenden Begriffen und Sätzen
aus der Lehre von den krummen Flächen gelangt.
\par
Mit dem Jahre 1816 beginnt die Zeit der Geodäsie. Vorbereitet durch
theoretische Arbeiten über die kürzesten Linien auf dem Sphäroide, betätigt
sich \textsc{Gauss} 1821 bis 1825 bei den Messungen im Felde. Den Weg zu
Grösserem bahnend, verfasst er 1822 die Kopenhagener Preisschrift über die
konforme Abbildung krummer Flächen, und 1828 erscheinen, als reife Frucht
langer Mühen, die \textit{Disquisitiones generales circa superficies curvas}, in denen aus
den Anwendungen heraus ein neuer Zweig der reinen Mathematik selbständiges
Leben gewinnt.
\par
Noch zu einer zweiten Reihe von Untersuchungen hat die geodätische
Tätigkeit den Anstoss gegeben, zu sehr eingehenden Forschungen über die
Grundlagen der Geometrie. Hier ist \textsc{Gauss} nicht dazu gelangt, seine Gedanken
ausführlich niederzuschreiben, und wir sind auf spärliche Notizen und einzelne
Stellen in Briefen angewiesen.
\par
Es folgt die Periode der mathematischen Physik. Als diese etwa 1841
geendet hat, kommt es zu einer Nachblüte der geometrischen Forschung. Es
entstehen die beiden Abhandlungen über Gegenstände der höheren Geodäsie
(1843 und 1846); die Grundlagen der Geometrie werden wieder aufgenommen
und erweiterte Auffassungen gewonnen, geometrische Aufgaben verschiedener
Art werden behandelt, und \textsc{Gauss} kehrt auch zu zwei Gebieten zurück, die
\Xleaf{orig}{en}{336}{IV 5}\ArithmeticHead{5}{R}{EINLEITUNG.}
\setcounter{footnote}{0}\nobreak{}ihn von jeher angezogen hatten und denen er hohe Bedeutung beimass: zur
Geometria situs und zur geometrischen Versinnlichung der komplexen Grössen.
\par
Wie \textsc{Sartorius}\begingroup\GPbothways{orig-83}\footnote{\textsc{Sartorius von Waltershausen}, \textit{Gauss zum Gedächtnis}, Leipzig 1856; im Folgenden mit \textsc{Sartorius} angeführt.}\endgroup{} berichtet (S.~80), hat \textsc{Gauss} sich dahin geäussert, »in
seiner frühesten Jugend habe ihm die Geometrie wenig Interesse eingeflösst,
welches sich erst später bei ihm in hohem Masse entwickelt habe«. Die
Arithmetik war und blieb ihm die »Königin der Mathematik«, deren Hofstaat
die andern Zweige der Analysis angehörten. Gewiss war ihm das geometrisch-anschauliche
Denken nicht fremd, aber bei seinen geometrischen Untersuchungen
hat er fast überall die analytischen Methoden bevorzugt. »Es ist nicht zu
leugnen«, heisst es in der Besprechung der \textit{Géométrie descriptive} von \textsc{Monge}
(W. IV, S.~359), »dass die Vorzüge der analytischen Behandlung vor der
geometrischen, ihre Kürze, Einfachheit, ihr gleichförmiger Gang, und besonders
ihre Allgemeinheit, sich gewöhnlich um so entschiedener zeigen, je
schwieriger und verwickelter die Untersuchungen sind«. Er war sich jedoch
dessen wohl bewusst, dass »die logischen Hilfsmittel für sich nichts zu leisten
vermögen und nur taube Blüten treiben, wenn nicht die befruchtende, lebendige
Anschauung des Gegenstandes überall waltet« (W. IV, S.~366). Die Pflege
der rein geometrischen Methoden hielt er für »unentbehrlich beim frühern
jugendlichen Studium, um Einseitigkeit zu verhüten, den Sinn für Strenge
und Klarheit zu schärfen und den Einsichten eine Lebendigkeit und Unmittelbarkeit
zu geben, welche durch die analytischen Methoden weit weniger befördert,
mitunter eher gefährdet werden« (W. IV, S.~360), und er wünschte,
»dass auch die rein geometrischen Behandlungen fortwährend kultiviert werden
und dass die Geometrie wenigstens einen Teil der neuen Felder, die die Analyse
erobert, sich aneigne« (W. II, S.~186).
\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{337}{IV 6}\ArithmeticHead{6}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\begin{center}
\Xplace{orig-IV-h1}\textls[100]{Abschnitt I.}\par\medskip
\textbf{Die Grundlagen der Geometrie.}\par\medskip
\Xplace{orig-IV-s2}\textbf{2.}\par\medskip
\textls[80]{Allgemeines über die Arbeitsweise von \textsc{Gauss}.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Bei den Grundlagen der Geometrie zeigt sich in hohem Masse eine Erscheinung,
der wir bei \textsc{Gauss} wiederholt begegnen: der Reichtum der Gedanken,
die ihm, besonders in der Jugend, in solcher Fülle zuströmten, dass er ihrer
kaum Herr werden konnte (\textsc{Sartorius}, S.~78), steht in Gegensatz zu dem geringen
Umfang dessen, was er aufgezeichnet, ausgearbeitet und veröffentlicht
hat. Wenn daher auch der folgende Bericht über die Arbeitsweise von \textsc{Gauss}
mehr in eine (noch fehlende) Schilderung seiner gesamten wissenschaftlichen
Persönlichkeit als in eine Darlegung seiner Arbeiten auf einem Teilgebiet der
Mathematik zu gehören scheint, so dürfte er doch als Grundlage für das Verständnis
der folgenden Ausführungen nützlich sein, zumal dabei der Zusammenhang
mit den Grundlagen der Geometrie nicht aus dem Auge verloren wird.
\par
Ein erster Grund für die Erscheinung, auf die wir hingewiesen haben,
liegt darin, dass die Grösse des mathematischen Genies, das sich in \textsc{Gauss}
offenbarte, in der Vereinigung schöpferischer und kritischer Kraft wurzelt.
Diese Eigentümlichkeit erkennt man schon in der Dissertation, und sie zeigt
sich nicht weniger in den \textit{Disquisitiones arithmeticae}. In den späteren Veröffentlichungen
tritt die Kritik an den Leistungen anderer zurück, aber es bleibt
als auszeichnendes Merkmal die »\textsc{Gauss}sche Strenge«.
\par
Die \textsc{Gauss}sche Strenge erkennen wir schon äusserlich in der Form der
Darstellung. »Es war zu aller Zeit \textsc{Gauss}' Streben, seinen Untersuchungen
die Form vollendeter Kunstwerke zu geben; eher ruhete er nicht, und er hat
daher nie eine Arbeit veröffentlicht, bevor sie diese von ihm gewünschte,
durchaus vollendete Form erhalten hatte. Man dürfe einem Bauwerke, pflegte
er zu sagen, nach seiner Vollendung nicht mehr das Gerüste ansehen« (\textsc{Sartorius},
S.~82). Dieser Grundsatz spricht sich auch in dem Siegel aus, das
\textsc{Gauss} benutzte; es zeigt einen Baum mit wenigen Früchten und der Umschrift:
Pauca, sed matura.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{338}{IV 7}\ArithmeticHead{7}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}In Briefen an \textsc{Schumacher}, \textsc{Encke} und \textsc{Bessel} hat \textsc{Gauss} sich darüber
geäussert, warum er von dieser klassischen Darstellungsart nicht abgehen
wollte und konnte.
\par
Als er nach Abschluss der geodätischen Messungen im Felde im Winter
1825/26 seine theoretischen Arbeiten wieder aufnimmt, klagt er am 21. November
1825 \textsc{Schumacher} gegenüber: »Der Wunsch, den ich immer bei meinen
Arbeiten gehabt habe, ihnen eine solche Vollendung zu geben, ut nihil amplius
desiderari possit\begingroup\GPbothways{orig-84}\footnote{Diese Wendung findet sich bei \textsc{Euler}, siehe z. B. Nova acta acad. sc. Petrop. \textbf{4} (1786), 1789, S.~73.}\endgroup, erschwert sie mir freilich ausserordentlich« (W. VIII, S.~400).
\textsc{Schumacher} antwortet am 2. Dezember 1825: »In Bezug auf Ihre Arbeiten und
den Grundsatz, ut nihil amplius desiderari possit, möchte ich fast wünschen,
und zum Besten der Wissenschaft wünschen, Sie hielten nicht so strenge daran.
Von dem unendlichen Reichtum Ihrer Ideen würde dann mehr uns werden
als jetzt, und mir scheint die Materie wichtiger als die möglich vollendetste
Form, deren die Materie fähig ist. Doch schreibe ich meine Meinung mit
Scheu hin, da Sie gewiss längst das pro und contra möglichst erwogen haben«
(Br. G.-\textsc{Sch.} II, S.~41). \textsc{Gauss} erwiedert am 12. Februar 1826: »Ich war etwas
verwundert über Ihre Äusserung, als ob mein Fehler darin bestehe, die Materie
zu sehr der vollendeten Form hintanzusetzen. Ich habe während meines
ganzen wissenschaftlichen Lebens immer das Gefühl gerade vom Gegenteil
gehabt, d. i. ich fühle, dass oft die Form vollendeter hätte sein können und
dass darin Nachlässigkeiten zurückgeblieben sind. Denn so werden Sie es
doch nicht verstehen, als ob ich \textls[100]{mehr für die Wissenschaft leisten
würde}, wenn ich mich damit begnügte, einzelne Mauersteine, Ziegel etc. zu
liefern, anstatt eines Gebäudes, sei es nun ein Tempel oder eine Hütte, da
gewissermassen das Gebäude auch nur Form der Backsteine ist. Aber ungern
stelle ich ein Gebäude auf, worin Hauptteile fehlen, wenngleich ich wenig
auf den äusseren Aufputz gebe. Auf keinen Fall aber, wenn Sie sonst mit
Ihrem Vorwurf auch Recht hätten, passt er auf meine Klagen über die gegenwärtigen
Arbeiten, wo es nur das gilt, was ich Materie nenne; und ebenso
kann ich Ihnen bestimmt versichern, dass, wenn ich gern auch eine gefällige
Form gebe, \textls[100]{diese} vergleichungsweise nur sehr wenig Zeit und Kraft in Anspruch
nimmt oder bei früheren Arbeiten genommen hat« (Br. G.-\textsc{Sch.} II, S.~46).
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{339}{IV 8}\ArithmeticHead{8}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\noindent\hspace*{\parindent}Als \textsc{Gauss} bald darauf an \textsc{Schumacher} eine kleine Abhandlung über den
Heliotropen für die Astronomischen Nachrichten sendet (W. IX, S.~472), fügt
er hinzu: »Diesmal habe ich gewiss den Vorwurf nicht verdient, als ob ich der
Form auf Kosten der Materie \textls[100]{zuviel} eingeräumt hätte, sondern eher das Gegenteil«
(Brief vom 28. November 1826, Br. G.-\textsc{Sch.} II, S.~81), und \textsc{Schumacher}
sieht sich jetzt veranlasst, seine Meinung ausführlich auseinanderzusetzen. Am
Schluss heisst es: »Ich glaubte, dies Ausfeilen könne ebenso gut ein anderer
tun, und darin \textls[100]{kann} ich mich geirrt haben; worin ich mich aber nicht geirrt
habe, ist die Behauptung, dass Sie das Erfinden nicht einem andern übertragen
können. Jedes Jahr Ihres Lebens mehrt die Ihnen nur verständlichen Andeutungen
neuer Ideen. Soll alles dieses verloren sein?« (Brief vom 2. Dezember
1826, Br. G.-\textsc{Sch.} II, S.~83).
\par
\textsc{Gauss} verhielt sich solchen Anregungen gegenüber durchaus ablehnend.
»Ich weiss«, schreibt er am 18. August 1832 an \textsc{Encke}, »dass einige meiner
Freunde wünschen, dass ich weniger in diesem Geiste arbeiten möchte: das
wird aber nie geschehen; ich kann einmal an Lückenhaftem keine rechte
Freude haben, und eine Arbeit, an der ich keine Freude habe, ist mir nur
eine Qual. Möge auch jeder in \textls[100]{dem} Geiste arbeiten, der ihm am meisten
zusagt« (W. XI\textsubscript{1}, S.~84).
\par
Am 15. Januar 1827 berichtet er seinem Freunde \textsc{Schumacher}, er sei mit
der Ausarbeitung der Abhandlung über die krummen Flächen ein gut Stück
vorgerückt. »Ich finde dabei viele Schwierigkeiten, allein das, was man \textls[100]{Ausfeilen}
oder \textls[100]{Form} mit Recht nennen könnte, ist doch keineswegs, was erheblich
aufhält (wenn ich die Sprödigkeit der lateinischen Sprache ausnehme),
vielmehr ist es die innige Verkettung der Wahrheiten in ihrem Zusammenhange,
und eine solche Arbeit ist erst dann gelungen, wenn der Leser die
grosse Mühe, die bei der Ausführung stattgefunden hat, gar nicht mehr erkennt.
Ich kann daher nicht leugnen, dass ich keinen recht klaren Begriff
davon habe, wie ich meine Arbeiten solcher Art anders, als ich gewohnt bin,
ausführen könnte, ohne, wie ich mich schon einmal ausgedrückt habe, Mauersteine
anstatt eines Gebäudes zu liefern. Ich habe wohl zuweilen versucht,
über diesen oder jenen Gegenstand bloss Andeutungen ins Publikum zu
bringen; entweder aber sind sie von Niemand beachtet oder wie z. B. einige
Äusserungen in einer Rezension G. G. Anz. 1816, p. 619 [W. IV, S.~364,
\Xleaf{orig}{en}{340}{IV 9}\ArithmeticHead{9}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\HistoricalFoot{X\textsubscript{2} Abh. 4.}{2}\nobreak{}VIII, S.~170], es ist mit Kot darnach geworfen. Also, insofern von wichtigen
Gegenständen die Rede ist, etwas im Wesen Vollendetes oder gar nichts«
(Br. G.-\textsc{Sch.} II, S.~93). Solche Andeutungen finden sich zahlreich in den
Jugendwerken, sie fehlen aber auch nicht in den späteren Schriften. Wie
sorgfältig \textsc{Gauss} dabei verfuhr, zeigt der Brief an \textsc{Encke} vom 18. August 1832,
wo es heisst: »Es ist von jeher mein gewissenhaft befolgter Grundsatz gewesen,
solche Andeutungen, die aufmerksame Leser in jeder meiner Schriften in grosser
Menge finden (sehen Sie z. B. meine \textit{Disquis. arithmet.} pag. 593 [art. 335]) stets
dann erst zu machen, wenn ich den Gegenstand für mich selbst ganz abgemacht
habe« (W. XI\textsubscript{1}, S.~84). Hiernach wird man im besonderen die vorher
erwähnten Andeutungen in den Göttinger Anzeigen vom Jahre 1816 zu bewerten
haben, die sich auf die Unbeweisbarkeit des Parallelenaxioms beziehen.
\par
Es ist ein merkwürdiger Zufall, dass \textsc{Gauss} bald, nachdem er sich bei
\textsc{Schumacher} über die Erfolglosigkeit seiner Andeutungen beklagt hatte, am
24. Juli und 14. August 1827 (Br. G.-\textsc{Sch.} II, S.~105, 111) durch seinen Freund
die beiden Briefe \textsc{Jacobis} erhielt, mit denen dessen Untersuchungen über die
elliptischen Funktionen beginnen (\textsc{Jacobi}, Werke I, S.~29), und dass er nicht
lange danach \textsc{Abels} \textit{Recherches} kennen lernte, die ihm von seinen eigenen
Untersuchungen »wohl ein Drittel vorwegnahmen« (Brief vom 30. Mai 1828,
Br. G.-\textsc{Sch.} II, S.~177). Der ausschlaggebende Einfluss, den die berühmte
Stelle im art. 335 der \textit{Disquisitiones arithmeticae} (W. I, S.~412) auf \textsc{Abel} und
\textsc{Jacobi} geübt hat, ist anerkannt. Hier hat ein von \textsc{Gauss} ausgestreutes Samenkorn
hundertfältige Frucht getragen, und auch andere Andeutungen sind nicht
auf steinigen Boden gefallen.
\par
Fast ein Vierteljahrhundert später ist derselbe Streitpunkt zwischen den
beiden Freunden noch einmal aufgetaucht, als nämlich \textsc{Schumacher} in den
Astronomischen Nachrichten \textsc{Jacobis} Bearbeitung der \textsc{Carlini}schen Abhandlung
über die \textsc{Kepler}sche Gleichung abdruckte und \textsc{Gauss} jenem mitteilte (Brief
vom 4. Dezember 1849, Br. G.-\textsc{Sch.} VI, S.~51), er habe die Aufgabe schon
vor langer Zeit »auf eine ohne allen Vergleich kürzere Art aufgelöst« (W. X\textsubscript{1},
S.~420—428). »Wenn ich nicht wüsste«, hatte \textsc{Schumacher} geantwortet, »wieviel
Zeit Ihnen die letzte Feile Ihrer Arbeiten kostet, so würde ich um Ihre
Abhandlung bitten« (Brief vom 5. Dezember 1849, Br. G.-\textsc{Sch.} VI, S.~52).
\textsc{Gauss} erwidert, er sei nicht abgeneigt, eine ihm zu Teil werdende Musse
\Xleaf{orig}{en}{341}{IV 10}\ArithmeticHead{10}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}zur Ausarbeitung einer Abhandlung über den Gegenstand zu verwenden; es
werde aber erhebliche Zeit erfordert werden, um die ganze Theorie in einer
ihm selbst genügenden Gestalt auszuführen. »Sie sind ganz im Irrtum, wenn
Sie glauben, dass ich darunter nur die letzte Politur in Beziehung auf Sprache
und Eleganz der Darstellung verstehe. Diese kosten vergleichungsweise nur
unbedeutenden Zeitaufwand; was ich meine, ist die \textls[100]{innere} Vollkommenheit.
In manchen meiner Arbeiten sind solche Inzidenzpunkte, die mich jahrelanges
Nachdenken gekostet haben, und deren in kleinem Raum konzentrierte Darstellung
nachher niemand die Schwierigkeit anmerkt, die erst überwunden
werden muss[te]« (Brief vom 5. Februar 1850, Br. G.-\textsc{Sch.} VI, S.~58).
\par
Ähnliche Äusserungen finden sich in dem Briefe an \textsc{Bessel} vom 28. Februar
1839 (Br. G.-\textsc{Bessel}, S.~524); ihnen gegenüber vertritt \textsc{Bessel} in dem
Briefe vom 28. Juni 1839 (Br. G.-\textsc{Bessel}, S.~526) mit grosser Wärme den
Standpunkt, den \textsc{Schumacher} in dem Briefe vom 2. Dez. 1826 eingenommen
hatte.
\par
Die vollendete Darstellung, bei der \textsc{Archimedes} und \textsc{Newton} für \textsc{Gauss}
die Vorbilder waren, sollte nur das äussere Zeichen der inneren Vollkommenheit
sein, und hier erst gewinnt das Wort von der \textsc{Gauss}schen Strenge seine
wahre Bedeutung. Von den Geometern des 18. Jahrhunderts war in der
Freude über die Fülle neuer Entdeckungen, zu denen die Infinitesimalrechnung
die Mittel bot, die Sicherung der Grundlagen ausser Acht gelassen
worden. Sehr stark tritt das bei \textsc{Euler} hervor, bei dem gerade die grundlegenden
Betrachtungen viel zu wünschen übrig lassen\begingroup\GPbothways{orig-85}\footnote{Vgl. etwa L. \textsc{Schlesinger} und F. \textsc{Engel} in der Vorrede zu \textsc{Eulers} \textit{Institutiones calculi integralis}, Opera omnia, ser. I, vol. 11, Leipzig 1913, S. XIII.}\endgroup.
Dagegen finden sich
schon bei \textsc{d'Alembert} Ansätze zu einer kritischen oder besser skeptischen
Auffassung, und \textsc{Lagrange} hat in der \textit{Théorie des fonctions analytiques} geradezu
das Ziel erstrebt, den Beweisen den Charakter einleuchtender Gewissheit und
Strenge zu geben, der die Lösungen der Alten auszeichnet\begingroup\GPbothways{orig-86}\footnote{J. L. \textsc{Lagrange}, \textit{Théorie des fonctions analytiques}, Paris 1797; Oeuvres, t. 9, S.~184.}\endgroup.
Der »rigor apud
veteres consuetus« ist es, den der junge \textsc{Gauss} im bewussten Gegensatz zu
den Gepflogenheiten des 18. Jahrhunderts auf seine Fahne geschrieben hat\begingroup\GPbothways{orig-87}\footnote{C. F. \textsc{Gauss}, \textit{Disquisitiones arithmeticae}, Lipsiae 1801, Praefatio; W. I, S.~5.}\endgroup.
Im hohen Alter hat er \textsc{Schumacher} gegenüber seine Überzeugung mit folgenden
\Xleaf{orig}{en}{342}{IV 11}\ArithmeticHead{11}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\HistoricalFoot{}{2\textsuperscript{*}}\nobreak{}Worten ausgesprochen: »Es ist der Charakter der Mathematik der neueren
Zeit (im Gegensatz gegen das Altertum), dass durch unsere Zeichensprache
und Namengebungen wir einen Hebel besitzen, wodurch die verwickeltsten
Argumentationen auf einen gewissen Mechanismus reduziert werden. An
Reichtum hat dadurch die Wissenschaft unendlich gewonnen, an Schönheit
und Solidität aber, wie das Geschäft gewöhnlich betrieben wird, eben so sehr
verloren. Wie oft wird jener Hebel eben nur mechanisch angewandt, obgleich
die Befugnis dazu in den meisten Fällen gewisse stillschweigende Voraussetzungen
impliziert. Ich fordere, man soll bei allem Gebrauch des Kalküls,
bei allen Begriffsverwendungen sich immer der ursprünglichen Bedingungen
bewusst bleiben, und \textls[100]{alle} Produkte des Mechanismus niemals über die klare
Befugnis hinaus als Eigentum betrachten. Der gewöhnliche Gang ist aber
der, dass man für die Analysis einen Charakter der Allgemeinheit in Anspruch
nimmt und dem \textls[100]{Andern}, der so herausgebrachte Resultate noch nicht für
bewiesen anerkennt, zumutet, er solle das Gegenteil nachweisen. Die Zumutung
darf man aber nur an den stellen, der seinerseits \textls[100]{behauptet}, ein
Resultat sei falsch, nicht aber dem, der ein Resultat nicht für bewiesen anerkennt,
welches auf einem Mechanismus beruhet, dessen ursprüngliche, wesentliche
Bedingungen in dem vorliegenden Fall gar nicht zutreffen« (Brief an
\textsc{Schumacher} vom 1. September 1850, W. X\textsubscript{1}, S.~434).
\par
Ein zweiter Grund für das Missverhältnis zwischen dem Reichtum an
Gedanken, die »bei der unglaublichen Produktivität in dem mächtigen Gehirn
auftauchten« (\textsc{Sartorius}, S.~79), und dem verhältnismässig geringen Umfang
der rein mathematischen Veröffentlichungen von \textsc{Gauss} liegt in Hemmungen
innerer und äusserer Art, die bei seiner Art des Arbeitens dem Druckfertigmachen
entgegenstanden.
\par
In dem schon erwähnten Briefe an \textsc{Bessel} vom 28. Februar 1839 hatte
\textsc{Gauss} mit einer bei ihm ungewöhnlichen Heftigkeit des Tones hervorgehoben,
er brauche zum Ausarbeiten »Zeit, viel Zeit, viel mehr Zeit, als Sie sich wohl
vorstellen mögen. Und meine Zeit ist vielfach beschränkt, sehr beschränkt«.
Solche Klagen über Mangel an Zeit für die theoretischen Untersuchungen
wiederholen sich beständig in den Briefen. Die glücklichste Zeit seines Lebens
sind wohl jene neun Jahre von 1799 bis 1807 gewesen, die er als Schützling
des »edlen Fürsten, dem er alles, was er war, verdankte« (Brief an \textsc{Olbers}
\Xleaf{orig}{en}{343}{IV 12}\ArithmeticHead{12}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}vom 23. Februar 1802, Br. G.-O. 1, S.~14) in Braunschweig zugebracht hat.
Noch im Alter hat er dieser Jahre mit Rührung und Dankbarkeit gedacht.
So schreibt er am 15. Februar 1845 an \textsc{Encke} über \textsc{Eisenstein}, der damals
mit Unterstützung des Königs von Preussen in freier Musse seinen mathematischen
Forschungen nachging: »Er lebt noch in der glücklichen Zeit, wo
er sich ganz seiner Begabung hingeben kann, ohne dass er nötig hätte, sich
durch irgend etwas Fremdartiges stören zu lassen. Ich werde lebhaft an die
— längst verflossenen — Jahre erinnert, wo ich in ähnlichen Verhältnissen
lebte. Von der andern Seite erfordern auch gerade die rein mathematischen
Spekulationen eine unverkümmerte und unzerstückelte Zeit« (Brief im \textsc{Gauss}-Archiv).
\par
Die Pflichten der Professur haben schwer auf \textsc{Gauss} gelastet, zunächst
sein Amt als Leiter der Göttinger Sternwarte. »So sehr ich die Astronomie
liebe«, schreibt er am 28. Juni 1820 an \textsc{Bessel} (Br. G.-\textsc{Bessel}, S.~353), »fühle ich
doch das Beschwerliche des Lebens eines praktischen Astronomen, ohne Hilfe,
oft nur zu sehr, am peinlichsten aber darin, dass ich darüber fast gar nicht
zu irgend einer zusammenhängenden grösseren theoretischen Arbeit kommen
kann«.
\par
Hierzu traten seit 1821 die geodätischen Messungen, und wenn auch die
mühsamen und zeitraubenden Arbeiten im Felde für \textsc{Gauss} selbst mit dem
Jahre 1825 beendet waren, so behielt er doch die Oberaufsicht über die Triangulationen
und führte die abschliessenden Rechnungen. [\textit{Zitat von Gaede ausgelassen, IV, S.~12.}]\begingroup\GPbothways{orig-88}\footnote{\textsc{Gaede}, \textit{Beiträge zur Kenntnis von Gauss' praktisch-geodätischen Arbeiten}, Zeitschrift für Vermessungswesen, Bd. 14, 1885; auch als selbständiges Werk, Karlsruhe 1885, erschienen, S.~68.}\endgroup
\par
Dazu kam die Verpflichtung, Vorlesungen zu halten. »Für eine mathematische
Lehrstelle hat er eine ganz entschiedene Abneigung«, hatte \textsc{Olbers}
\Xleaf{orig}{en}{344}{IV 13}\ArithmeticHead{13}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\nobreak{}am 3. November 1802 an \textsc{Heeren} in Göttingen geschrieben, als es sich um
eine Berufung von \textsc{Gauss} an die dortige Universität handelte, »sein Lieblingswunsch
ist, Astronom bei irgend einer Sternwarte zu werden, um seine ganze
Zeit zwischen Beobachtungen und feinen, tiefsinnigen Untersuchungen zur Erweiterung
der Wissenschaft teilen zu können« (\textsc{Sartorius}, S.~31). Allein seine
Stellung an der Universität brachte es mit sich, dass er »das Handwerk eines
Professors« (\textsc{Sartorius}, S.~96) ausüben musste. Er hat es mit der ihm eigenen
Gewissenhaftigkeit getan, aber schon in dem Briefe an \textsc{Bessel} vom 27. Januar
1816 (Br. G.-\textsc{Bessel}, S.~232) nennt er das Kollegienlesen »ein sehr lästiges,
undankbares Geschäft«, und ganz besonders bitter werden seine Klagen, als
die Last der geodätischen Messungen hinzukommt. Die in Aussicht stehende
Berufung nach Berlin veranlasst ihn 1824 zu dem Ausruf: »Ich bin ja hier
so weit davon entfernt, Herr meiner Zeit zu sein. Ich muss sie teilen zwischen
Kollegia lesen (wogegen ich von jeher einen Widerwillen gehabt habe, der,
wenn auch nicht entstanden, doch vergrössert ist durch das Gefühl, welches
mich immer dabei begleitet, meine Zeit wegzuwerfen) und praktisch astronomische
Arbeiten.\ .\ .\ .\quad Was bleibt mir also für solche Arbeiten, auf die ich
selbst einen höhern Wert legen könnte, als flüchtige \textls[100]{Nebenstunden}? Ein
anderer Charakter als der meinige, weniger empfindlich für unangenehme Eindrücke,
oder ich selbst, wenn manches andere anders wäre, als es ist, würde
vielleicht auch solchen Nebenstunden noch mehr abgewinnen, als ich es im
\textls[100]{allgemeinen} kann« (Brief an \textsc{Bessel} vom 14. März 1824, Br. G.-\textsc{Bessel},
S.~428). Es liessen sich den Briefen an die vertrauten Freunde noch zahlreiche
Klagen dieser Art entnehmen. Hier möge nur noch eine Stelle aus
dem Briefe an \textsc{Olbers} vom 19. Februar 1826 (Br. G.-O. 2, S.~438) angeführt
werden: »\textls[100]{Unabhängigkeit}, das ist das grosse Losungswort für die Geistesarbeiten
in die Tiefe. Aber wenn ich meinen Kopf voll von in der Luft
schwebenden geistigen Bildern habe, die Stunde heranrückt, wo ich Kollegien
lesen muss, so kann ich Ihnen nicht beschreiben, wie angreifend das Abspringen,
das Anfrischen heterogener Ideen für mich ist, und wie schwer mir
oft Dinge werden, die ich unter andern Umständen für eine erbärmliche ABC-Arbeit
halten würde.\ .\ .\ .\quad Inzwischen, lieber \textsc{Olbers}, will ich Sie nicht mit
Klagen über Dinge [er]müden, die nicht zu ändern sind; meine ganze Stellung
\endgroup
\begingroup\Xleaf{orig}{en}{345}{IV 14}\ArithmeticHead{14}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\nobreak{}im Leben müsste eine andere sein, wenn dergleichen Widerwärtigkeiten nicht
öfter eintreffen sollten«.
\par
Aus den vorstehenden Äusserungen klingt heraus, dass es nicht nur Mangel
an Musse war, der den Fortgang der theoretischen Forschungen hemmte, sondern
dass in der Gemütsverfassung von \textsc{Gauss} Hinderungen lagen. »Es ist
wahr«, schreibt er am 20. April 1848 an seinen Jugendfreund \textsc{Bolyai} (Br. G.-\textsc{Bolyai},
S.~132), »mein Leben ist mit Vielem geschmückt gewesen, was die
Welt für beneidenswert hält. Aber glaube mir, lieber \textsc{Bolyai}, die \textls[100]{herben}
Seiten des Lebens, wenigstens des meinigen, die sich wie der rote Faden dadurch
ziehen und denen man im höheren Alter immer wehrloser gegenübersteht,
werden nicht zum hundertsten Teil aufgewogen von dem Erfreulichen.
Ich will gern zugeben, dass dieselben Schicksale, die zu tragen mir so schwer
geworden ist und noch ist, manchem andern viel leichter gewesen wären, aber
die Gemütsverfassung gehört zu unserm Ich, der Schöpfer unserer Existenz
hat sie uns mitgegeben, und wir vermögen wenig daran zu ändern«. Es ist
hier nicht der Ort, von dem Leid zu sprechen, das \textsc{Gauss} mehr als einmal
in seinem Hause betroffen hat. Es hat »die Heiterkeit des Geistes«, die er
zur wissenschaftlichen Arbeit nötig hatte, »nur zu sehr und zu vielfach getrübt«
(Brief an \textsc{Bessel} vom 28. Februar 1839, Br. G.-\textsc{Bessel}, S.~524).
\par
Die Empfindlichkeit für unangenehme Eindrücke, von der \textsc{Gauss} in dem
Brief an \textsc{Bessel} vom 14. März 1824 spricht, hat sicherlich dazu beigetragen,
dass er es vermied, in seinen Veröffentlichungen Gegenstände zu berühren,
die zu Streitigkeiten Anlass geben konnten. Wie behutsam geht er in seiner
Dissertation mit den imaginären Grössen um, und gar ihre geometrische Deutung,
die er nach seinem Zeugnis schon vor 1799 besass, hat er damals unterdrückt
und erst 1831 bekannt gemacht. Ebenso hat er seine antieuklidische
Geometrie nicht zur Veröffentlichung ausgearbeitet. »Vielleicht wird dies auch
bei meinen Lebzeiten nie geschehen, da ich das Geschrei der Böoter scheue,
wenn ich meine Ansicht \textls[100]{ganz} aussprechen wollte« (Brief an \textsc{Bessel} vom
27. Januar 1829, W. VIII, S.~200).
\par
Diese Scheu war verstärkt worden durch böse Erfahrungen, die \textsc{Gauss}
machen musste, als er 1816 in der Besprechung der Parallelentheorien von
\textsc{Schwab} und \textsc{Metternich} (W. IV, S.~364, VIII, S.~170) Andeutungen über die
Unbeweisbarkeit des elften \textsc{Euklid}ischen Axioms gewagt hatte: »Es ist mit
\Xleaf{orig}{en}{346}{IV 15}\ArithmeticHead{15}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}Kot darnach geworfen«, schreibt er am 15. Januar 1827 an \textsc{Schumacher} (Br.
G.-\textsc{Sch.} II, S, 94)\begingroup\GPbothways{orig-89}\footnote{Von wem der bösartige Angriff ausgegangen ist, hat sich noch nicht ermitteln lassen.}\endgroup.
Solche Angriffe hatte \textsc{Gauss} wohl im Auge, wenn er
am 25. August 1818 an \textsc{Gerling} schrieb: »Ich freue mich, dass Sie den Mut
haben, sich [in Ihrem Lehrbuch] so auszudrücken, als wenn Sie die Möglichkeit,
dass unsere Parallelentheorie, mithin unsere ganze Geometrie, falsch
wäre, anerkennten. Aber die Wespen, deren Nest Sie aufstören, werden
Ihnen um den Kopf fliegen« (W. VIII, S.~179).
\par
Dazu kam die geringe Meinung, die \textsc{Gauss} von der grossen Mehrzahl der
Mathematiker hatte. Bereits am 16. Dezember 1799 schreibt er an \textsc{Wolfgang
Bolyai}, der ihm einen Versuch, das Parallelenaxiom zu beweisen, übersandt
hatte: »Mach’ doch ja Deine Arbeit bald bekannt; gewiss wirst Du dafür den
Dank zwar nicht des grossen Publikums (worunter auch mancher gehört, der
für einen geschickten Mathematiker gehalten wird) einernten, denn ich überzeuge
mich immer mehr, dass die Zahl der wahren Geometer äusserst gering
ist, und die meisten die Schwierigkeiten bei solchen Arbeiten weder beurteilen
noch selbst einmal sie verstehen können — aber gewiss den Dank aller derer,
deren Urteil Dir allein wirklich schätzbar sein kann« (W. VIII, S.~159). Als
\textsc{Wolfgang Bolyai} dann im Jahre 1832 seinem Jugendfreunde die \textit{Scientia
spatii absolute vera} seines Sohnes \textsc{Johann} übersandt hatte, in der das Rätsel
der Parallelenfrage gelöst war, antwortete dieser am 6 März 1832: »Die
meisten Menschen haben gar nicht den rechten Sinn für das, worauf es dabei
ankommt, und ieh habe nur wenige Menschen gefunden, die das, was ich
ihnen mitteilte, mit besonderem Interesse aufnahmen. Um das zu können,
muss man erst recht lebendig gefühlt haben, was eigentlich fehlt, und darüber
sind die meisten Menschen ganz unklar« (W. VIII, S.~221). Noch schärfer
äussert sich \textsc{Gauss} in einem Briefe an \textsc{Gerling} vom 25. Juni 1815: »Mir däucht,
es ist in mehr als einer Rücksicht wichtig, bei den Schülern den Sinn für
Rigor wach zu erhalten, da die meisten Menschen nur gar zu geneigt sind,
zu einer laxen Observanz überzugehen. Selbst unsere grössten Mathematiker
haben meistenteils in dieser Rücksicht etwas stumpfe Fühlhörner« (Brief im
\textsc{Gauss}-Archiv). Ein gut Teil Menschenverachtung aber steckt in dem Rat, den
\textsc{Gauss} am 29. September 1837 seinem jüngeren Freunde \textsc{Möbius} erteilt: »Man
\Xleaf{orig}{en}{347}{IV 16}\ArithmeticHead{16}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}muss immer bedenken, dass, wo die Leser, für welche man schreibt, keinen
Anstoss nehmen, es vielleicht gar nicht wohlgetan wäre, tiefer einzudringen,
als ihnen frommt« (W. XI\textsubscript{1}, S.~19).
\par
\textsc{Gauss} hat bei seinen Klagen über mangelndes Verständnis wohl auch an
die Briefe gedacht, die er im Jahre 1831 mit \textsc{Schumacher} gewechselt hatte,
als dieser glaubte, das Parallelenaxiom bewiesen zu haben (W. VIII, S.~210—219).
\textsc{Schumacher} liess sich von der Unzulänglichkeit seines Verfahrens nicht
überzeugen und sandte den ausführlichen Brief \textsc{Gauss}ens vom 12. Juli 1831
an \textsc{Bessel}. »Eine tolle Geschichte«, antwortete dieser am 1. Aug. 1831, »ist
doch die im \textsc{Gauss}schen (hier zurückfolgenden) Briefe vorkommende, dass die
Peripherien zweier Kreise von den Halbmessern \(r\) und \(r'\) nicht im Verhältnis
\(r:r'\) stehen sollen. Ich bezweifele dieses nicht, weil \textsc{Gauss} es sagt; allein
diese Ungleichheit ist mir so wenig anschaulich, dass ich mir, nach dem alten
\textsc{Kulenkamp}schen Ausdruck\begingroup\GPbothways{orig-90}\footnote{\textsc{Andreas Gottlieb Kulenkamp} hiess der Inhaber des Handelshauses in Bremen, bei dem \textsc{Bessel} von 1799 bis 1806 tätig gewesen war.}\endgroup{} kein Denkbild davon machen kann« (Abschrift
des Briefes im \textsc{Gauss}-Archiv).
\par
Die Zurückhaltung, die \textsc{Gauss} übte, brachte die Gefahr mit sich, dass
andere ihm zuvorkamen, und das ist auch wiederholt geschehen. Aber in
diesem Punkte war \textsc{Gauss} unempfindlich. Am 30. Januar 1812 schreibt er
an \textsc{Laplace}: »J’ai dans mes papiers beaucoup de choses dont peut-être je
pourrai perdre la priorité de la publication, mais soit, j’aime mieux, faire
\textls[100]{mûrir} les choses« (W. X\textsubscript{1}, S.~374), und als \textsc{Abel} seine \textit{Recherches} veröffentlicht
hatte, begnügt er sich damit festzustellen, dass der Norweger ihn in
Bezug auf etwa ein Drittel der Sachen der Mühe überhoben habe, sie auszuarbeiten,
»zumal da er alle Entwickelungen mit vieler Eleganz und Konzision
gemacht« habe (Brief an \textsc{Bessel} vom 30. März 1828, Br. G.-\textsc{Bessel},
S.~477). Bei \textsc{Johann Bolyais} \textit{Scientia spatii} fand er es sogar höchst erfreulich,
dass gerade der Sohn seines alten Freundes ihm auf eine so merkwürdige Art
zuvorgekommen sei (Brief vom 6. März 1832, W. VIII, S.~221).
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{348}{IV 17}\ArithmeticHead{17}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}
\begin{center}
\Xplace{orig-IV-h2}\textls[100]{A. Von den Anfängen der nichteuklidischen Geometrie bis zur}\\
\textls[100]{Entdeckung der transzendenten Trigonometrie (1792—1817).}\par\medskip
\Xplace{orig-IV-s3}\textbf{3.}\par\smallskip
\textls[100]{Einleitendes. Die Jugendzeit (1792—1795).}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Als \textsc{Jacobi} am 5. August 1827, auf Grund eines Briefes, den \textsc{Schumacher}
an ihn gerichtet hatte, \textsc{Legendre} mitteilte, \textsc{Gauss} habe schon 1808 einen Teil
der von \textsc{Jacobi} in den Astronomischen Nachrichten veröffentlichten Sätze besessen
(\textsc{Jacobi}, Werke I, S.~394), antwortete \textsc{Legendre} am 30. November:
»Comment se fait-il que M. \textsc{Gauss} ait osé vous faire dire que la plupart de
vos théorèmes lui étaient connus et qu’il en avait fait la découverte dès 1808?
Cet excès d’impudence n’est pas croyable de la part d’un homme qui a assez
de mérite personel pour n’avoir pas besoin de s’approprier les découvertes des
autres« (S.~398), und am 14. April 1828 setzt er hinzu: »Il y a des gens comme
M. \textsc{Gauss}, qui ne se feraient pas scrupule de vous ravir, s’ils le pouvaient,
le fruit de vos recherches, et de prétendre qu’elles sont depuis longtemps en
leur possession. Prétention bien absurde assurément: car si M. \textsc{Gauss} était
tombé sur de pareilles découvertes qui surpassent, à mes yeux, tout ce qui a
été fait jusqu’ici en analyse, bien sûrement il se serait empressé de les publier«
(S.~418).
\par
Der Nachlass von \textsc{Gauss} hat demgegenüber gezeigt, dass dieser bereits
im Jahre 1797 begonnen hatte, die lemniskatischen Funktionen zu untersuchen,
dass er bis zum Jahre 1800 die wesentlichen Eigenschaften der allgemeinen
elliptischen Funktionen erkannt hatte und dass er im Jahre 1808 diese Untersuchungen
wieder aufgenommen und sich dem Problem der Teilung zugewandt
hatte, auf das sich jene von \textsc{Jacobi} entdeckten Sätze beziehen.
\par
Ebenso sind in anderen Fällen die Angaben, die \textsc{Gauss} über seine mathematischen
Entdeckungen gemacht hat, durch Aufzeichnungen im Nachlass oder
durch Briefe bis in die Einzelheiten hinein bestätigt worden. Wie konnte es
auch anders sein bei einem Manne von so grosser Wahrheitsliebe und Gewissenhaftigkeit?
Dazu wurde \textsc{Gauss} durch ein ungewöhnlich treues Gedächtnis
unterstützt. Auch hat er häufig die Aufzeichnungen aus den Jahren 1796
bis 1815 benutzt, die er sich in einem Notizenjournal oder \textit{Tagebuch} gemacht
hatte (W. X\textsubscript{1}, S 488—572); in der späteren Zeit pflegte er umgekehrt in Handbücher
\Xleaf{orig}{en}{349}{IV 18}\ArithmeticHead{18}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\nobreak{}kurze Bemerkungen über mathematische Sätze einzutragen, die er in
Briefen erwähnt hatte. Gewiss kommen gelegentlich Angaben vor, die einander
zu widersprechen scheinen, allein in den allermeisten Fällen haben sie
sich bei sorgfältiger Deutung in Übereinstimmung bringen lassen, und so wird
man den Äusserungen von \textsc{Gauss} über die Entstehung seiner Gedanken volles
Vertrauen entgegenbringen dürfen.
\par
Hiernach sind auch die Äusserungen zu beurteilen, die \textsc{Gauss} über die
Anfänge seiner Beschäftigung mit den Grundlagen der Geometrie gemacht hat.
\par
Am 28. November 1846 schreibt \textsc{Gauss} an \textsc{Schumacher}, er habe schon
im Jahre 1792, also mit 15 Jahren, an eine Geometrie gedacht, »die stattfinden
müsste und strenge konsequent stattfinden könnte, wenn die \textsc{Euklid}ische
Geometrie nicht die wahre ist«, das heisst, wenn das elfte Axiom nicht gilt
(W. VIII, S.~238). Hiermit ist jedenfalls nur das erste Aufblitzen des Gedankens
gemeint. Denn unmittelbar vorher, am 2. Oktober 1846, hatte \textsc{Gauss}
zu \textsc{Gerling} geäussert, der Satz, dass in jeder vom Parallelenaxiom unabhängigen
Geometrie der Flächeninhalt eines Vielecks der Abweichung der
Summe der Aussenwinkel von \(360^0\) proportional ist, sei »der erste, gleichsam
an der Schwelle liegende Satz der Theorie, den ich schon im Jahr 1794 als
notwendig erkannte« (W. VIII, S.~266). Wir werden sehen, dass diese Beziehung
zwischen dem Inhalt und der Winkelsumme eines Vielecks einen
Angelpunkt der \textsc{Gauss}schen Theorie gebildet hat, und dürfen daher annehmen,
dass der Zeitpunkt, wo er zu einer solchen grundlegenden Einsicht gelangt
war, sich ihm fest eingeprägt hatte.
\par
Als \textsc{Wolfgang Bolyai} seinem Jugendfreunde die \textit{Scientia spatii absolute
vera} seines Sohnes \textsc{Johann} übersandt hatte, bemerkte \textsc{Gauss} am 6. März
1832, der ganze Inhalt der Schrift komme fast durchgehends überein »mit
seinen eigenen, zum Teile schon seit 30 bis 35 Jahren angestellten Meditationen«
(W. VIII, S.~221). Man wird damit bis auf die Jahre von 1797 bis
1802 zurückgeführt. Zu dieser Zeit hat \textsc{Gauss} also angefangen, in weiterem
Umfange die Folgen zu entwickeln, die sich ergeben, wenn man die Wahrheit
des elften \textsc{Euklid}ischen Axioms leugnet. In der Tat bringt das \textit{Tagebuch}
unter dem September 1799 (T. Nr. 99) die Eintragung: »In principiis geometriae
egregios progressus fecimus«. Worin diese ausgezeichneten Fortschritte
bestanden haben, wird noch zu erörtern sein.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{350}{IV 19}\ArithmeticHead{19}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}
\noindent\hspace*{\parindent}Gehen wir in der Reihe der Zeugnisse weiter. Kurz vorher, am 17. Mai
1831, hatte \textsc{Gauss} an \textsc{Schumacher} berichtet, er habe »angefangen, einiges von
seinen Meditationen über die Parallellinien aufzuschreiben, die zum Teil schon
gegen 40 Jahr alt sind« (W. VIII, S.~213). Er geht also hier bis auf die
keimhaften Ursprünge zurück, für die er die Jahre 1792 und 1794 genannt
hatte. Dieselbe Datierung findet sich in dem Briefe an \textsc{Taurinus} vom 8. November
1824: »Ich vermute, dass Sie sich noch nicht lange mit diesem Gegenstande
[der Parallelentheorie] beschäftigt haben. Bei mir ist es über 30 Jahr,
und ich glaube nicht, dass jemand sich eben mit diesem zweiten Teil [wo die
Winkelsumme des Dreiecks kleiner als zwei Rechte ist] mehr beschäftigt haben
könne als ich, obgleich ich niemals darüber etwas bekannt gemacht habe«
(W. VIII, S.~186).
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{350b}{IV 19b}\ArithmeticHead{19}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-IV-s4}\textbf{4.}\par\smallskip
\textls[100]{Fortschritte in den Grundlagen der Geometrie (1795—1799).}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Als \textsc{Gauss} im Oktober 1795 seine Studien in Göttingen begann, hatte
er bereits, wie wir bemerkten, die schwache Stelle des \textsc{Euklid}ischen Lehrgebäudes
erkannt und war wenigstens bei dem Inhalt der Vielecke den Folgerungen
nachgegangen, die sich aus der Verwerfung des Parallelenaxioms ergeben.
\par
Untersuchungen über die Grundlagen der Geometrie haben gegen das
Ende des achtzehnten Jahrhunderts die Mathematiker und darüber hinaus weite
Kreise der Gebildeten lebhaft beschäftigt. Von zwei Seiten waren Anregungen
dazu gekommen.
\par
Seit dem Ende des 17. Jahrhunderts hatten, um nur einige wichtige
Namen zu nennen, \textsc{Hume}, \textsc{Leibniz}, \textsc{d’Alembert} die Frage nach dem Wesen
der mathematischen Erkenntnis aufgeworfen, und durch \textsc{Kant}s \textit{Kritik der
reinen Vernunft} (1781, 1787) war diese Frage geradezu in den Mittelpunkt
der philosophischen Erörterungen gestellt worden. Dabei war es besonders
die Parallelentheorie, an der sich Berufene und Unberufene versuchten, denn
dem elften \textsc{Euklid}ischen Axiom fehlte jenes Merkmal der einleuchtenden Gewissheit,
die dem Apriorischen eigen sein sollte\begingroup\GPbothways{orig-91}\footnote{I. \textsc{Kant}, \textit{Kritik der reinen Vernunft}, 1. Aufl. 1781, S.~25, 2. Aufl. 1777, S.~39: »So werden auch alle geometrischen Grundsätze .\ .\ .\ niemals aus allgemeinen Begriffen .\ .\ ., sondern aus der Anschauung, und zwar \textls[100]{a priori} mit apodiktischer Gewissheit hergeleitet«.}\endgroup; es ist deutlich zu erkennen,
\Xleaf{orig}{en}{351}{IV 20}\ArithmeticHead{20}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}wie mit dem Jahre 1781 die Flut der Veröffentlichungen anschwillt, die sich
auf die Parallelenfrage beziehen\begingroup\GPbothways{orig-92}\footnote{Vgl. das Literaturverzeichnis bei P. \textsc{Stäckel} und F. \textsc{Engel}, \textit{die Theorie der Parallellinien von Euklid bis auf Gauss}, Leipzig 1895; im Folgenden angeführt mit P. Th.}\endgroup.
\par
Noch von einer anderen Seite kamen Einwirkungen. Der französische
Umsturz führte zur Gründung neuer Hochschulen in Paris, der École polytechnique
und der École normale, an die die bedeutendsten Mathematiker des
Landes berufen wurden. Dies veranlasste sie, zu den Elementen ihrer Wissenschaft
zurückzukehren. \textsc{Lagrange} verschmähte es nicht, Vorlesungen über
die Elemente der Arithmetik und Algebra zu halten\begingroup\GPbothways{orig-93}\footnote{J. L. \textsc{Lagrange}, \textit{Leçons élémentaires sur les mathématiques, données à l’École normale en 1795}, Oeuvres t. 7, S.~183.}\endgroup, und \textsc{Legendre} liess
1794 seine Elemente der Geometrie erscheinen, die einen ungewöhnlichen
Erfolg hatten und 1823 ihre zwölfte Auflage erlebten\begingroup\GPbothways{orig-94}\footnote{A. M. \textsc{Legendre}, \textit{Eléments de géométrie}, Paris 1794; 12. éd., Paris 1823.}\endgroup. In der Parallelentheorie
war \textsc{Legendre} bemüht gewesen, die bei \textsc{Euklid} vorhandenen Mängel
zu beseitigen, aber die beständigen Änderungen bei den auf einander folgenden
Auflagen zeigen, dass er auf schwankendem Boden stand; wie seine letzte,
zusammenfassende Veröffentlichung vom Jahre 1833 erkennen lässt\begingroup\GPbothways{orig-95}\footnote{A. M. \textsc{Legendre}, \textit{Réflexions sur les différentes manières de démontrer la théorie des parallèles}, Mém. de l’Acad., t. 12, année 1828, Paris 1833, S.~367.}\endgroup, hat er
sich niemals zu dem Gedanken der Unbeweisbarkeit des elften Axioms erheben
können\begingroup\GPbothways{orig-96}\footnote{In dem Briefe an \textsc{Olbers} vom 30. Juli 1806 (W. VIII, S.~139, 165) bemerkt \textsc{Gauss}, es scheine sein
Schicksal zu sein, in fast allen seinen theoretischen Arbeiten mit \textsc{Legendre} zu konkurrieren, und führt
dafür an: die höhere Arithmetik, die transzendenten Funktionen, welche mit der Rektifikation der Ellipse
zusammenhängen, die ersten Gründe der Geometrie und die Methode der kleinsten Quadrate.
\par
Für die höhere Arithmetik kommt in Betracht \textsc{Legendre}s \textit{Essay sur la théorie des nombres}, Paris
1798, dessen Verhältnis zu den \textit{Disquisitiones arithmeticae} \textsc{Tschebyscheff} in seiner \textit{Theorie der Kongruenzen}
(deutsch von \textsc{Schapira}, Berlin 1889) gut gekennzeichnet hat; im Besonderen ist noch das Reziprozitätsgesetz
der quadratischen Reste zu nennen; vgl. \textsc{Bachmann}, W. X\textsubscript{2}, Abh. I, S.~14. Die elliptischen Integrale hat
\textsc{Legendre} in dem grundlegenden \textit{Mémoire sur les transcendantes elliptiques}, Paris 1794 behandelt und ihnen
dann zwei umfangreiche Werke gewidmet: \textit{Exercices de calcul intégral}, 3 Bände, Paris 1811—1816; \textit{Traité
des fonctions elliptiques}, 3 Bände, Paris 1825—1832. Die Methode der kleinsten Quadrate entwickelt \textsc{Legendre}
in den \textit{Nouvelles méthodes pour la détermination des orbites des comètes}, Paris 1805, während die
\textit{Theoria motus corporum coelestium} von \textsc{Gauss} erst 1809 erschienen ist (vgl. auch W. VIII, S.~136—141
und X\textsubscript{1}, S.~373 und 380).
\par
Hinzuzufügen wäre noch, dass \textsc{Gauss} und \textsc{Legendre} sich mit der Theorie und Praxis der Geodäsie
beschäftigt haben und dass \textsc{Legendre}s Satz über die Zurückführung eines kleinen sphärischen Dreiecks
auf ein ebenes Dreieck mit ebenso langen Seiten auf die Untersuchungen von \textsc{Gauss} zur allgemeinen Lehre
von den krummen Flächen anregend gewirkt hat. Auch bei der Anziehung der homogenen Ellipsoide sind
beide zusammengetroffen; für \textsc{Legendre} sind hier zu nennen die Abhandlungen in den Mémoires des savants
étrangers, t. 10, Paris 1785 und in den Mémoires de l’Institut, année 1810, 2. partie, Paris 1814. Endlich
sind noch die Arbeiten über das von \textsc{Gauss} mit \(\Pi\), von \textsc{Legendre} mit \(\Gamma\) bezeichnete \textsc{Euler}sche Integral
zu erwähnen (\textit{Exercices}, t. I, S.~222—307).
\par
Die Vergleichung der Leistungen zeigt, dass \textsc{Legendre} mit scharfem Blick die Stellen erkannt hatte,
an denen die mathematische Forschung mit Erfolg einsetzen konnte. Seinem unermüdlichen Fleiss und
analytischen Geschick ist eine Reihe schöner Erfolge zu Teil geworden, jedoch blieb er überall auf einer
Stufe stehen, die zu überschreiten erst dem Genie von \textsc{Gauss} vergönnt war. Mit besonderer Deutlichkeit
tritt dies bei den Grundlagen der Geometrie hervor.}\endgroup.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{352}{IV 21}\ArithmeticHead{21}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Die Universität Göttingen nahm lebhaften Anteil an der Bewegung, deren
Hervortreten soeben geschildert wurde. Professor der Mathematik war damals
\textsc{Kaestner} (1719—1800). Er hat die Literatur über die Parallelentheorie eifrig
gesammelt und eine noch heute wertvolle Dissertation, \textsc{Klügel}s \textit{Recensio conatuum
praecipuorum theoriam parallelarum demonstrandi} vom Jahre 1763, veranlasst.
In dem Nachwort meint \textsc{Kaestner}, ein Beweis des Parallelenaxioms
sei nur zu erhoffen durch eine genauere Ausbildung der Geometrie der Lage,
die mit \textsc{Leibniz} untergegangen sei. Gegenwärtig bleibe nur übrig, offen die
Forderung \textsc{Euklid}s als solche auszusprechen; niemand, der bei gesunden Sinnen
sei, werde sie bestreiten wollen. In seinen späteren Vorlesungen hat \textsc{Kaestner}
»an der Möglichkeit der Lösung verzweifelnd mit unbegreiflicher Resignation,
anstatt nach der wahren Demonstration zu forschen, ein blindes Annehmen
angeraten« (P. Th. S.~139—141). Ähnlich wie \textsc{Kaestner} dachte auch
sein Kollege an der Nachbar-Universität Helmstedt, \textsc{Joh. Friedr. Pfaff} (1765—1825),
der meinte, alles was sich tun liesse sei, das Parallelenaxiom durch ein
einfacheres zu ersetzen, es zu simplifizieren (P. Th. S.~215).
\par
Als \textsc{Gauss} nach Göttingen kam, habilitierte sich gerade für Mathematik
J. \textsc{Wildt} (1770—1844) mit einer Probeschrift über die Parallelentheorie\begingroup\GPbothways{orig-97}\footnote{J. \textsc{Wildt}, \textit{Theses quae de lineis parallelis respondent}, Göttingen 1795. \textsc{Wildt} hat in den Göttinger Gelehrten Anzeigen, Jahrgang 1800, S.~1769—1772 drei »auf reiner Anschauung beruhende Beweise« des elften Axioms veröffentlicht.}\endgroup.
Ein Liebhaber auf diesem Gebiete war auch der ausserordentliche Professor
der Astronomie \textsc{Carl Felix Seyffer} (1762—1822). Im Jahre 1801 hat er
zwei Besprechungen von Versuchen, das Parallelenaxiom zu beweisen, in den
Göttinger Gelehrten Anzeigen veröffentlicht; sie zeigen, dass er die Schriften
mit Verständnis und Urteil gelesen hatte; ja \textsc{Seyffer} war zu der Einsicht
\Xleaf{orig}{en}{353}{IV 22}\ArithmeticHead{22}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}gekommen, dass »es mehr als zweifelhaft scheine, ob es überhaupt möglich
sei, das elfte Axiom zu beweisen, ohne ein neues Axiom zu Hilfe zu nehmen«
(P. Th. S.~214).
\par
Während \textsc{Gauss} zu \textsc{Kaestner} und \textsc{Wildt} in kein näheres Verhältnis getreten
ist, hat er mit \textsc{Seyffer} verkehrt und ist mit ihm bis zu dessen Tode
im Briefwechsel geblieben. Ihre Unterhaltungen haben auch die Parallelentheorie
betroffen, denn am 26. Juni 1801 schreibt \textsc{Seyffer} an \textsc{Gauss}: »Vielleicht
ist es Ihnen nicht uninteressant, dass die Rezension in der hiesigen
Zeitung [den Gött. Gel. Anzeigen] über die Theorie der Parallelen von \textsc{Schwab}
von mir war. Ich wünschte, dass Sie mir Ihre lehrreichen Ideen hierüber
gelegentlich sagten« (Brief im \textsc{Gauss}-Archiv).
\par
Im Hause \textsc{Seyffer}s hat \textsc{Gauss} seinen besten Jugendfreund, den Ungarn
\textsc{Wolfgang Bolyai} kennen gelernt. »Als \textsc{Wolfgang} nach Göttingen kam«,
erzählt sein Sohn \textsc{Johann}, »traf er mit \textsc{Gauss} zufällig bei dem Professor
[\textsc{Seyffer}] zusammen und äusserte sich da freimütig und entschieden über die
Leichtfertigkeit der Behandlung der Mathematik; kurz darauf begegnete er
\textsc{Gauss} am Walle beim Spazierengehen; sie näherten sich einander. Mein
Vater sprach unter anderem von seinen Gedanken behufs Erklärung der geraden
Linie und der etwaigen Wege zum Beweise des elften Axioms, und
der damals schon zum Koloss in den höheren Regionen der Wissenschaft,
besonders der Zahlenlehre, emporgewachsene \textsc{Gauss} brach ergötzt, überrascht
in die lakonischen Worte aus: Sie sind ein Genie; Sie sind mein Freund!,
worauf sogleich das Band der Brüderschaft erfolgte«\begingroup\GPbothways{orig-98}\footnote{\textsc{Wolfgang} und \textsc{Johann Bolyai}, \textit{Geometrische Untersuchungen}, herausgegeben von P. \textsc{Stäckel}, Leipzig 1913, 1. Teil: Leben und Schriften der beiden \textsc{Bolyai}, S.~8; im Folgenden angeführt mit \textsc{Bol.}}\endgroup. Über den Verkehr
zwischen den beiden Freunden berichtet \textsc{Wolfgang}: »Er war sehr bescheiden
und zeigte wenig; nicht drei Tage, wie mit Plato, jahrelang konnte man mit
ihm zusammen sein, ohne seine Grösse zu erkennen. Schade, dass ich dieses
titellose, schweigsame Buch nicht aufzumachen und zu lesen verstand. Ich
wusste nicht, wie viel er weiss, und er hielt, nachdem er meine Art sah, viel
von mir, ohne zu wissen, wie wenig ich bin. Uns verband die wahre (nicht
oberflächliche) Leidenschaft für die Mathematik und unsere sittliche Übereinstimmung,
so dass wir oft, mit einander wandernd, mit den eigenen Gedanken
beschäftigt stundenlang wortlos waren« (\textsc{Bol.} S.~9).
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{354}{IV 23}\ArithmeticHead{23}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Was \textsc{Bolyai} und \textsc{Gauss} über das Parallelenaxiom mit einander verhandelt
haben, wissen wir nicht. Wohl aber wissen wir, dass \textsc{Wolfgang}, nachdem
sein Freund im Herbst 1798 nach Braunschweig zurückgekehrt war, sich angestrengt
bemüht hat, das Axiom zu beweisen und dass er im Mai 1799 sein
Ziel erreicht zu haben glaubte. \textsc{Bolyai} ist nämlich, ehe er Deutschland verliess,
noch einmal mit \textsc{Gauss} zusammengetroffen. Am 24. Mai 1799 haben
die beiden zu Klausthal im Harz von einander Abschied genommen, und bei
dieser Zusammenkunft hat \textsc{Wolfgang} von seiner »Göttinger Parallelentheorie«
erzählt. Hierauf bezieht sich eine Stelle des Briefes von \textsc{Gauss} an \textsc{Wolfgang}
vom 16. Dezember 1799: »Es tut mir sehr leid, dass ich unsere ehemalige
grössere Nähe nicht benutzt habe, um mehr von Deinen Arbeiten über die
ersten Gründe der Geometrie zu erfahren; ich würde mir gewiss dadurch
manche vergebliche Mühe erspart haben und ruhiger geworden sein, als jemand
wie ich es sein kann, so lange bei einem solchen Gegenstande noch so viel
zu desiderieren ist. Ich selbst bin in meinen Arbeiten darüber weit vorgerückt
(wiewohl mir meine andern ganz heterogenen Geschäfte wenig Zeit dazu
lassen); allein der Weg, den ich eingeschlagen habe, führt nicht so wohl zu
dem Ziele, das man wünscht und welches Du erreicht zu haben versicherst,
als vielmehr dahin, die Wahrheit der Geometrie zweifelhaft zu machen« (W.
VIII, S.~159).
\par
Die Ergebnisse, zu denen \textsc{Gauss}, wie das \textit{Tagebuch} (T. Nr. 99) zeigt, im
September 1799 gelangt war, hat er in dem Briefe nur angedeutet. Er fährt
fort: »Zwar bin ich auf manches gekommen, was den meisten schon für einen
Beweis gelten würde, aber was in meinen Augen so gut wie \textls[100]{Nichts} beweist,
z. B. wenn man beweisen könnte, dass ein geradliniges Dreieck möglich sei,
dessen Inhalt grösser wäre als jede gegebene Fläche, so bin ich im Stande
die ganze Geometrie völlig strenge zu beweisen. Die meisten würden nun
wohl jenes als ein Axiom gelten lassen; ich nicht; es wäre ja wohl möglich,
dass, so entfernt man auch die drei Eckpunkte des Dreiecks im Raume von
einander annähme, doch der Inhalt immer unter (infra) einer gegebenen
Grenze wäre. Dergleichen Sätze habe ich mehrere, aber in keinem finde ich
etwas Befriedigendes« (W. VIII, S.~159).
\par
Aufzeichnungen über die Untersuchungen, von denen \textsc{Gauss} spricht, sind
uns nicht erhalten. Es ist jedoch sehr wahrscheinlich, dass der Brief an
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{355}{IV 24}\ArithmeticHead{24}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}
\noindent\textsc{Bolyai} vom 6. März 1832 (W. VIII, S.~220) einen Teil dieser Untersuchungen
wiedergibt. In diesem wiederholt angeführten Briefe sagt \textsc{Gauss}, dass er schon vor
30 bis 35 Jahren Meditationen über die Grundlagen der Geometrie angestellt habe
und dass zu seiner Überraschung die Ergebnisse der \textit{Scientia spatii} \textsc{Johann Bolyai}s
fast durchgehends damit übereinstimmten. In manchem Teile habe er etwas
andere Wege eingeschlagen und als ein Specimen füge er in den Hauptzügen
einen rein geometrischen Beweis des Lehrsatzes bei, dass in der antieuklidischen
Geometrie die Differenz der Winkelsumme eines Dreiecks von \(180^0\) dem
Flächeninhalte proportional sei. Der Beweis beginnt mit dem Satze, dass das
asymptotische Dreieck, bei dem die drei Ecken im Unendlichen liegen, eine
bestimmte endliche Area habe. Eine Herleitung wird nicht angegeben\begingroup\GPbothways{orig-99}\footnote{Man kann durch eine einfache, nur die allerersten Eigenschaften asymptotischer Geraden benutzende Zeichnung ein solches Dreieck in ein inhaltgleiches, ganz im Endlichen liegendes Viereck verwandeln. Vgl. H. \textsc{Liebmann}, \textit{Zur nichteuklidischen Geometrie}, Leipziger Berichte, Bd. 58, 1906, S.~560; \textit{Nichteuklidische Geometrie}, 2. Aufl., Leipzig 1912, S.~53.}\endgroup. Für
den Inhalt eines Dreiecks, bei dem eine Ecke im Endlichen liegt, während
die Gegenseite zu den beiden anderen Seiten asymptotisch ist, ergibt sich
dann eine Funktionalgleichung, die im Gebiete der stetigen Funktionen leicht
gelöst werden kann. Nun entsteht ein ganz im Endlichen liegendes Dreieck
aus einem asymptotischen Dreieck durch Wegnahme von solchen Dreiecken,
bei denen eine Ecke im Endlichen liegt, und so folgt schliesslich die zu beweisende
Behauptung.
\par
Wie immer auch \textsc{Gauss} im Jahre 1799 vorgegangen sein mag, so zeigt
sein Brief von 16. Dezember 1799 auf jeden Fall, dass er sich damals auf
dem Wege befand, den vor ihm \textsc{Saccheri} (1733) und \textsc{Lambert} (1766) eingeschlagen
hatten, nämlich planmässig die Folgerungen zu entwickeln, die sich
aus der Annahme ergeben, das \textsc{Euklid}ische Parallelenaxiom sei nicht erfüllt.
Da \textsc{Gauss} hierbei auf keinen Widerspruch kam, wurde ihm die Wahrheit der
\textsc{Euklid}ischen Geometrie zweifelhaft. Den Gedanken, dass die nichteuklidische
Geometrie »wahr« sein könne, hatte übrigens schon \textsc{Lambert} offen ausgesprochen
(P. Th. S.~200).
\par
Hierbei erheben sich die Fragen, ob \textsc{Gauss} jene Arbeiten gekannt und
wann er sie möglicher Weise kennen gelernt hat. Gewiss sind sie ihm in
der Göttinger Universitätsbibliothek, die er als Student fleissig benutzt hat,
\Xleaf{orig}{en}{356}{IV 25}\ArithmeticHead{25}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}zugänglich gewesen. Allein man muss bedenken, dass diese Schriften \textsc{Wolfgang
Bolyai} unbekannt geblieben sind; dies geht mit voller Sicherheit aus
den Äusserungen seines Sohnes hervor (\textsc{Bol.} S.~221—223).
\par
Dass andererseits später in den Kreisen der Schüler von \textsc{Gauss} von \textsc{Lambert}s
Theorie der Parallellinien gesprochen wurde, zeigen Briefe von \textsc{Bessel}
an \textsc{Encke} vom 9. Juli 1821 und von \textsc{Encke} an \textsc{Bessel} vom 13. Oktober 1821
(Abschriften im \textsc{Gauss}-Archiv). Auch wird \textsc{Lambert} in dem Briefe \textsc{Bessel}s
an \textsc{Gauss} vom 10. Februar 1829 erwähnt (W. VIII, S.~201). Endlich besass
\textsc{Gauss} die \textit{Mathematischen Abhandlungen} von J. W. H. \textsc{Lehmann}, Zerbst 1829,
in denen \textsc{Saccheri} und \textsc{Lambert} angeführt werden; Randbemerkungen und
Spuren des Gebrauches lassen darauf schliessen, dass \textsc{Gauss} darin gelesen und
die auf die Parallelentheorie bezüglichen Stellen beachtet hat\begingroup\GPbothways{orig-100}\footnote{Vgl. den Aufsatz von P. \textsc{Stäckel}: \textit{F. A. Taurinus}, Abhandlungen zur Geschichte der Mathematik, Heft 9, Leipzig 1899, S.~427.}\endgroup.
\par
Entscheidend für die Beurteilung der Leistung von \textsc{Gauss} ist der Umstand,
dass weder \textsc{Saccheri} noch \textsc{Lambert} bis zur nichteuklidischen ebenen Trigonometrie
vorgedrungen sind, wenn ihr auch \textsc{Lambert} durch den Gedanken, »die
dritte Hypothese komme bei einer imaginären Kugelfläche vor« (P. Th. S.~203)
nahe gekommen war; denn erst die Trigonometrie sichert für die Ebene die
Widerspruchslosigkeit der absoluten Geometrie und führt damit zu der Überzeugung,
dass alle Versuche, das Parallelenaxiom durch Konstruktionen in
der Ebene zu beweisen, vergeblich sein müssen.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{356b}{IV 25b}\ArithmeticHead{25}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-IV-s5}\textbf{5.}\par\smallskip
\textls[100]{Schwanken und Zweifel (1799—1805).}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Wir kehren zu den Beziehungen zwischen \textsc{Gauss} und \textsc{Bolyai} zurück. Im
Sommer 1799 nach Siebenbürgen zurückgekehrt, war \textsc{Wolfgang} zunächst
durch andere Geschäfte in Anspruch genommen worden und hatte die Mathematik
liegen lassen. Erst nachdem er im Frühjahr 1804 die Professur für
Mathematik und Physik am evangelisch-reformierten Kollegium zu Maros-Vásárhely
angetreten hatte, nahm er die »Göttingische Parallelentheorie« wieder
vor, feilte sie aus und sandte den Entwurf am 16. September 1804 an \textsc{Gauss}.
»Ich kann den Fehler nicht entdecken, prüfe Du der Wahrheit getreu und
\Xleaf{orig}{en}{357}{IV 26}\ArithmeticHead{26}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\nobreak{}schreibe mir so bald als nur möglich.\ .\ .\ .\ Wenn Du dieses Werkchen davor
wert hieltest (ich setze den Fall), so schicke es einer würdigen Akademie hin,
dass es beurteilt werde« (Br. G.-\textsc{Bolyai}, S.~65).
\par
Wie stellte sich \textsc{Gauss} zu den Bemühungen seines Freundes, das Parallelenaxiom
zu beweisen? Anders, als man es nach seinem Briefe vom 16. Dezember
1799 erwarten durfte. Er schreibt am 25. November 1804: »Ich habe
Deinen Aufsatz mit grossem Interesse und Aufmerksamkeit durchgelesen und
mich recht an dem echten gründlichen Scharfsinne ergötzt. Du willst aber
nicht mein leeres Lob, das auch gewissermassen schon darum parteiisch
scheinen könnte, weil Dein Ideengang sehr viel mit dem meinigen Ähnliches
hat, worauf ich ehemals die Lösung dieses Gordischen Knotens versuchte und
vergebens bis jetzt versuchte. Du willst nur mein aufrichtiges, unverhohlenes
Urteil. Und dies ist, dass Dein Verfahren mir noch \textls[100]{nicht} Genüge leistet.
Ich will versuchen, den Stein des Anstosses, den ich noch darin finde (und
der auch wieder zu derselben \textls[100]{Gruppe} von Klippen gehört, woran meine Versuche
bis jetzt scheiterten) mit so vieler Klarheit, als mir möglich ist, ans
Licht zu ziehen. Ich habe zwar noch immer die Hoffnung, dass jene Klippen
einst, und noch vor meinem Ende eine Durchfahrt erlauben werden. Indess
habe ich jetzt so manche andere Beschäftigungen vor der Hand, dass ich
gegenwärtig daran nicht denken kann, und glaube mir, es soll mich herzlich
freuen, wenn Du mir zuvorkommst und es Dir gelingt, alle Hindernisse zu
übersteigen. Ich würde dann mit der innigsten Freude alles tun, um Dein
Verdienst gelten zu machen und ins Licht zu stellen, so viel in meinen
Kräften steht« (W. VIII, S.~160).
\par
\textsc{Bolyai} hat diese Äusserungen als eine Ermunterung aufgefasst, sich weiter
um den Beweis zu bemühen, und mit Recht. »Meine Ideen gefielen ihm
überhaupt gar sehr, und er machte mich [in dem Brief vom 25. November
1804] darauf aufwerksam, welch hochwichtige Sache die Materie der Parallelen
sei, obwohl er davon [von der Göttingischen Parallelentheorie] doch keineswegs
befriedigt war« (\textsc{Bol.} S.~90). Am 27. Dezember 1808 sandte er an \textsc{Gauss}
einen Nachtrag (Br. G.-\textsc{Bolyai}, S.~96, vgl. \textsc{Bol.} S.~223). Als dieser keine
Antwort gab, ist der Briefwechsel bis zum Jahre 1816 unterbrochen worden.
Etwa bis zu diesem Jahre hat \textsc{Wolfgang} hart mit dem zweitausendjährigen
Problem gerungen, und hat schliesslich nichts davon getragen, als die Einsicht,
\Xleaf{orig}{en}{358}{IV 27}\ArithmeticHead{27}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\nobreak{}dass er alle seine Mühe verschwendet habe. »Schauderhafte, riesige
Arbeiten habe ich vollbracht, habe bei Weitem Besseres geleistet, als bisher
[geleistet wurde], aber keine vollkommene Befriedigung habe ich je gefunden;
hier aber gilt es: si paullum a summo discessit, vergit ad imum« (\textsc{Bol.} S.~77).
\par
Als \textsc{Johann Bolyai} von Wien aus, wo er seit 1818 Schüler der militärischen
Ingenieur-Akademie war, im Frühjahr 1820 dem Vater mitteilte, dass
er versuche, das elfte Axiom zu beweisen, war dieser aufs äusserste erschrocken
und beschwor ihn \textit{mit} den beweglichsten Worten, die Lehre von den Parallelen
in Frieden zu lassen. »Verliere keine Stunde damit. Keinen Lohn
bringt es, und es vergiftet das ganze Leben. Selbst durch das Jahrhunderte
dauernde Kopfzerbrechen von hundert grossen Geometern ist es schlechterdings
unmöglich, [das elfte] ohne ein neues Axiom zu beweisen. Ich glaube
doch alle erdenklichen Ideen diesfalls erschöpft zu haben. Hätte \textsc{Gauss} auch
fernerhin seine Zeit mit Grübeleien über dem elften Axiom zugebracht, so
wären seine Lehren von den Vielecken, seine \textit{Theoria motus corporum coelestium}
und alle seine sonstigen Arbeiten nicht zum Vorschein gekommen, und
er ganz zurückgeblieben. Ich kann es schriftlich nachweisen, dass er seinen
Kopf über die Parallelen zerbrach. Er äusserte mündlich und schriftlich, dass
er fruchtlos darüber nachgedacht habe« (\textsc{Bol.} S.~90).
\par
Durch die nachdrücklichen Warnungen seines Vaters wurde \textsc{Johann} nicht
abgeschreckt, im Gegenteil, seine Begierde, um jeden Preis durchzudringen,
wuchs auf das heftigste (\textsc{Bol.} S.~79). Gegen Ende des Jahres 1823 gelang es
ihm, den Gordischen Knoten zu durchhauen. Die unerwartete Lösung, die
er fand, war damals bereits im Besitz von \textsc{Gauss}, der, wie wir sehen werden,
nach langen Zweifeln um das Jahr 1816 zur Gewissheit gekommen war.
\par
Am Eingang des Briefes vom 25. November 1804 hatte \textsc{Gauss} angedeutet,
dass sein Ideengang Ähnlichkeit mit dem \textsc{Wolfgang}s habe. Dieser hatte die
Linie betrachtet, die entsteht, wenn man in gleichweit von einander abstehenden
Punkten einer Geraden nach derselben Seite Lote derselben Länge
errichtet und die auf einander folgenden Endpunkte durch Gerade verbindet.
Während man in der euklidischen Geometrie auf solche Art eine Parallele
zur Grundlinie erhält, ergibt sich in der nichteuklidischen Geometrie ein gebrochener
Linienzug, der aus gleich langen, unter gleichen Winkeln an einander
stossenden Strecken besteht. \textsc{Bolyai} hatte zu zeigen versucht, dass ein
\Xleaf{orig}{en}{359}{IV 28}\ArithmeticHead{28}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\nobreak{}Linienzug der angegebenen Art, wenn man weit genug auf ihm fortgehe, die
Grundlinie schneiden müsse; damit wäre nachgewiesen, dass die Annahme,
das elfte Axiom gelte nicht, auf einen Widerspruch führt. Dass \textsc{Gauss} sich
nach derselben Richtung hin versucht hat, wird durch eine Bemerkung bezeugt,
die sich auf der letzten Seite des Handbuches »\textit{Mathematische Brouillons}«
findet (W. VIII, S.~163); allerdings beginnen die Aufzeichnungen des Handbuches
erst mit dem Oktober 1805.
\par
In der Zeit zwischen 1799 und 1804 hatte \textsc{Gauss} aber noch auf einem
anderen Wege vorzudringen versucht. Notizen aus dem Jahre 1803 (W. X\textsubscript{1},
S.~451) geben mehrere Ansätze, mittels geometrischer Konstruktionen und
daraus abgeleiteter Funktionalgleichungen, also durch dasselbe Verfahren, das
\textsc{Gauss} auch bei dem Dreiecksinhalt angewandt hat (siehe S.~45), die zwischen
den Stücken eines Dreiecks geltenden Beziehungen herzuleiten. Damals sind
seine Anstrengungen vergeblich gewesen; vielleicht liegt hierin der Grund,
warum er gegenüber dem 1799 geäusserten Zweifel an der Wahrheit der Geometrie
im Jahre 1804 von der Hoffnung spricht, nach vor seinem Ende eine
Durchfahrt nach dem Hafen des Beweises für das Parallelenaxiom zu finden.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{359b}{IV 28b}\ArithmeticHead{28}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-IV-s6}\textbf{6.}\par\smallskip
\textls[100]{Die Entdeckung der transzendenten Trigonometrie (1805—1817).}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Schumacher} ist im Wintersemester 1808/9 in Göttingen gewesen, um sich
bei \textsc{Gauss} zum Astronomen auszubilden; während dieser Zeit hat er Aufzeichnungen
über seine Gespräche mit \textsc{Gauss} gemacht. Diese »\textit{Gaussiana}«
bringen unter dem November 1808 die Bemerkung: »\textsc{Gauss} hat die Theorie
der Parallellinien darauf zurückgebracht, dass wenn die angenommene Theorie
nicht wahr wäre, es eine konstante, a priori der Länge nach gegebene Linie
geben müsste, welches absurd ist. Doch hält er selbst diese Arbeit noch
nicht für hinreichend« (W. VIII, S.~165). Hieraus geht hervor, dass \textsc{Gauss}
auch im Jahre 1808 noch schwankte. »Auf die Worte: ‘welches absurd ist’
wollen wir dabei noch nicht einmal das geringste Gewicht legen, denn es ist
höchst wahrscheinlich, dass \textsc{Schumacher} sie aus seinem Eigenen hinzugefügt
hat, wohl aber legen wir Gewicht auf den nachfolgenden Satz. Wenn \textsc{Gauss}
selber seine Untersuchungen noch nicht für abgeschlossen hielt, so muss er
\Xleaf{orig}{en}{360}{IV 29}\ArithmeticHead{29}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}noch immer halb und halb an \textsc{Euklid} geglaubt haben; auf alle Fälle war er
auch damals noch nicht vollständig von der Unbeweisbarkeit des Parallelenaxioms
überzeugt«\begingroup\GPbothways{orig-101}\footnote{F. \textsc{Engel}, \textit{Lobatschefskijs Leben und Schriften}, in dem Werke: \textit{N. I. Lobatschefskij, zwei geometrische Abhandlungen}, herausgegeben von F. \textsc{Engel}, Leipzig 1898—99, S.~380; im Folgenden angeführt mit \textsc{Lob.}}\endgroup.
\par
Dass in der nichteuklidischen Geometrie, in der, ebenso wie in der
Sphärik, die Ähnlichkeit von Figuren aufhört, eine a priori gegebene Einheit
der Länge vorhanden ist, hatte schon 1766 \textsc{Lambert} erkannt (P. Th. S.~200),
und \textsc{Legendre} hatte 1794 auf die angebliche Widersinnigkeit eines solchen
absoluten Masses einen Beweis des Parallelenaxioms gegründet.
\par
Auch eine Bemerkung von \textsc{Gauss} aus dem Jahre 1813 ist wohl in demselben
Sinne aufzufassen: »In der Theorie der Parallellinien sind wir jetzt
noch nicht weiter als \textsc{Euklid} war. Dies ist die partie honteuse der Mathematik,
die früh oder spät eine ganz andere Gestalt bekommen muss« (W. VIII,
S.~166). Man wird dabei an den Ausspruch \textsc{d’Alemberts} vom Jahre 1759
erinnert: »Die Erklärung und die Eigenschaften der geraden Linie sowie der
parallelen Geraden sind die Klippe und sozusagen das Ärgernis (le scandale)
der Elementargeometrie«\begingroup\GPbothways{orig-102}\footnote{J. \textsc{d’Alembert}, \textit{Mélanges de littérature, d’histoire et de philosophie}, t. V., 4. éd. Amsterdam 1767, S.~200.}\endgroup.
\par
Ein anderer Ton wird in der Besprechung von zwei Beweisversuchen
angeschlagen, die \textsc{Gauss} in den Göttinger Gelehrten Anzeigen vom 20. April
1816 veröffentlicht hat (W. IV, S.~364, VIII, S.~170). Hier spricht er von
dem »eitelen Bemühen, die Lücke, die man nicht ausfüllen kann, durch ein
unhaltbares Gewebe von Scheinbeweisen zu verbergen«. Dass \textsc{Gauss} damit
auf seine Überzeugung von der Unbeweisbarkeit des elften Axioms hindeuten
wollte, wird durch den S.~8, 9 angeführten Brief an \textsc{Schumacher} vom 15. Januar
1827 bestätigt. Ein weiteres Zeugnis dafür, dass er jetzt zur Gewissheit durchgedrungen
war, ist der Brief an \textsc{Gerling} vom 11. April 1816, also gerade aus
der Zeit, in der er jene Besprechung verfasst hatte (W. VIII, S.~168) \textsc{Gauss}
äussert sich hier, auf \textsc{Gerlings} Wunsch, zu dem vorher erwähnten Beweisversuch
\textsc{Legendres} und sagt: »Es scheint etwas paradox, dass eine konstante
Linie gleichsam a priori möglich sein könne; ich finde aber darin nichts
Widersprechendes. Es wäre sogar wünschenswert, dass die Geometrie \textsc{Euklids}
\Xleaf{orig}{en}{361}{IV 30}\ArithmeticHead{30}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}nicht wahr wäre, weil wir dann ein allgemeines Mass a priori hätten, z. B.
könnte man als Raumeinheit die Seite desjenigen gleichseitigen Dreiecks
annehmen, dessen Winkel \(=59^0\,59'\,59''{,}99999\)«.
\par
\textsc{Gauss} durfte sich mit solcher Entschiedenheit äussern, denn er war jetzt
im Besitz der Trigonometrie, die in der nichteuklidischen Geometrie gilt.
Wir wissen dies nicht aus Aufzeichnungen oder Briefen von \textsc{Gauss}, sondern
durch einen glücklichen Zufall. Ebenfalls im April 1816 hatte \textsc{Gauss} den
Besuch seines Schülers \textsc{Wachter} erhalten, der auf der Reise nach Danzig,
wo er Professor am Gymnasium illustre geworden war, Göttingen berührte\begingroup\GPbothways{orig-103}\footnote{Vgl. hierfür wie für die folgenden Angaben den Aufsatz von P. \textsc{Stäckel}: \textit{F. L. Wachter}, Math. Annalen, Bd. 54, 1901, S.~49—85.}\endgroup.
\textsc{Wachter} hatte kurz vorher in der Zeitschrift für Astronomie und verwandte
Wissenschaften eine Besprechung derselben Parallelentheorie von \textsc{Metternich}
veröffentlicht, mit der \textsc{Gauss} sich in den Göttinger Nachrichten vom 20. April
1816 beschäftigt hat, und so ist es erklärlich, dass die Unterhaltung sich auch
den Grundlagen der Geometrie zuwandte. Hierauf bezieht sich ein Brief von
\textsc{Wachter} an \textsc{Gauss} vom 12. Dezember 1816, in dem jener über Untersuchungen
berichtet, die er, angeregt durch das Gespräch, über die »antieuklidische
Geometrie« angestellt hatte (W. VIII, S.~175). Wir erfahren
hieraus, dass \textsc{Gauss} ihm von seiner transzendenten Trigonometrie gesprochen
hatte; \textsc{Wachter} hatte sich vergeblich bemüht, einen Eingang in diese zu
finden. Man wird daher annehmen dürfen, dass \textsc{Gauss} damals, wie er in
einem bald darauf, am 16. März 1819, an \textsc{Gerling} geschriebenen Briefe sagt,
die nichteuklidische Geometrie »so weit ausgebildet hatte, dass er alle Aufgaben
vollständig lösen konnte, sobald die Konstante \(=C\) gegeben wird«
(W. VIII, S.~182).
\par
Die jetzt gewonnene feste Stellung gibt sich kund in dem Briefe an
\textsc{Olbers} vom 28. April 1817: »Ich komme immer mehr zu der Überzeugung,
dass die Notwendigkeit unserer Geometrie nicht bewiesen werden kann, wenigstens
nicht \textls[100]{vom menschlichen} Verstande noch für den menschlichen Verstand.
Vielleicht kommen wir in einem andern Leben zu andern Einsichten
in das Wesen des Raums, die uns jetzt unerreichbar sind. Bis dahin müsste
man die Geometrie nicht mit der Arithmetik, die rein a priori steht, sondern
etwa mit der Mechanik in gleichen Rang setzen« (W. VIII, S.~177).
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{362}{IV 31}\ArithmeticHead{31}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}
\noindent\hspace*{\parindent}Auf welchem Wege \textsc{Gauss} zur nichteuklidischen Trigonometrie gelangt
ist, lässt sich nicht mit Sicherheit sagen. Im Nachlass findet sich eine Herleitung
der Formeln, die wahrscheinlich im Jahre 1846 niedergeschrieben ist
(W. VIII, S.~255). In ihr wird das Verfahren der geometrischen Konstruktionen
und daraus hergeleiteten Funktionalgleichungen angewandt, das \textsc{Gauss},
wie wir gesehen haben, schon im Jahre 1803, freilich ohne Erfolg, benutzt
hatte, und es liegt daher nahe anzunehmen, dass er in der Zeit zwischen 1813
und 1816 auf diesem Wege vorgegangen ist; allein man darf hierin nicht
mehr als eine Vermutung erblicken.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{362b}{IV 31b}\ArithmeticHead{31}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{orig-IV-h3}\textls[100]{B. Der Ausbau der nichteuklidischen Geometrie (seit 1817).}\par\medskip
\Xplace{orig-IV-s7}\textbf{7.}\par\smallskip
\textls[100]{Die Zeit der Geodäsie und die Flächentheorie;}\\
\textls[100]{\textsc{Schweikart} und \textsc{Taurinus} (1817—1831).}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Die Andeutungen über die Unbeweisbarkeit des Parallelenaxioms in der
Anzeige vom Jahre 1816 hatten nicht den von \textsc{Gauss} erwarteten Erfolg gehabt,
und er hatte, das Geschrei der Böoter scheuend, sich entschlossen, bei
Lebzeiten nichts über seine Ansichten bekannt zu machen. Um so mehr
sehen wir ihn überrascht und erfreut, wenn er auf seinem einsamen Wege
Gleichstrebende antrifft. Das ereignete sich mit \textsc{Schweikart} und \textsc{Taurinus}.
\par
Der Rechtsgelehrte \textsc{Schweikart} (1780—1859) hatte 1807 eine Schrift zur
Parallelentheorie veröffentlicht\begingroup\GPbothways{orig-104}\footnote{F. C. \textsc{Schweikart}, \textit{Die Theorie der Parallellinien, nebst dem Vorschlage ihrer Verbannung aus der Geometrie}, Jena und Leipzig 1807. Vgl. P. Th. S.~243—246.}\endgroup, in der er beanstandete, dass man bei der
üblichen Erklärung der Parallelen als einander nicht schneidender Geraden
das Unendliche hereinziehe, und forderte, man solle beim Aufbau der Geometrie
von der Existenz der Quadrate ausgehen\begingroup\GPbothways{orig-105}\footnote{In ähnlicher Weise war \textsc{Clairaut}, \textit{Éléments de Géométrie}, Paris 1741, davon ausgegangen, dass das Vorhandensein von Rechtecken durch die Anschauung gegeben sei, und hatte daraus mit grosser Klarheit die Sätze des ersten Buches der \textsc{Euklid}ischen Element abgeleitet.}\endgroup. Später, zwischen 1812 und 1816,
hatte er »ohne Hilfe des elften \textsc{Euklid}ischen Axioms eine Geometrie, die er
\textls[100]{Astralgeometrie} nannte, entwickelt« (Brief von \textsc{Gerling} an W. \textsc{Bolyai} vom
31. Oktober 1854, P. Th. S.~243) und, nachdem er 1816 aus Charkow an die
\Xleaf{orig}{en}{363}{IV 32}\ArithmeticHead{32}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}Universität Marburg berufen worden war, 1818 mit seinem Kollegen \textsc{Gerling}
darüber gesprochen. »Ich erzählte ihm darauf, wie Sie vor einigen Jahren
[1816] öffentlich geäussert hätten, dass man seit \textsc{Euklids} Zeiten im Grunde
hiermit nicht weiter gekommen sei; ja dass Sie gegen mich mehrmals geäussert
hätten, wie Sie durch vielfältige Beschäftigung mit diesem Gegenstand
auch nicht zum Beweis von der Absurdität einer solchen Annahme [einer
nichteuklidischen Geometrie] gekommen seien« (Brief von \textsc{Gerling} an \textsc{Gauss}
vom 25. Januar 1819, W. VIII, S.~180). \textsc{Schweikart} bat darauf \textsc{Gerling}, er
möge eine kurze Aufzeichnung über seine »Astralische Grössenlehre« (W. VIII,
S.~180) an \textsc{Gauss} weitergeben und diesen ersuchen, ihn gelegentlich sein Urteil
wissen zu lassen. In seiner Antwort erklärt \textsc{Gauss}, es sei ihm fast alles
aus der Seele geschrieben (Brief vom 16. März 1819, W. VIII, S.~181). Er
fand hier die Auffassung wieder, die er in dem Brief an \textsc{Olbers} vom 28. April
1817 ausgesprochen hatte, und die er in dem Brief an \textsc{Bessel} vom 9. April
1830 (W. VIII, S.~201) noch stärker betont hat, dass der Raum eine ausserhalb
von uns vorhandene Wirklichkeit sei, der wir ihre Gesetze nicht \textls[100]{vollständig}
vorschreiben können, deren Eigenschaften vielmehr nur auf Grund
der Erfahrung vollständig festzustellen sind\begingroup\GPbothways{orig-106}\footnote{Vgl. auch die gegen \textsc{Kant} gerichteten Bemerkungen W. II, S.~177 und W. VIII, S.~224.}\endgroup.
\par
Das von \textsc{Schweikart} gewählte Beiwort »astralisch« sollte ausdrücken, dass
erst bei Abmessungen der Grössen, wie sie in der Sternenwelt vorkommen,
Abweichungen von der \textsc{Euklid}ischen Geometrie beobachtet werden könnten.
Es scheint \textsc{Gauss} gefallen zu haben, denn er hat es in späteren Aufzeichnungen
angewendet (W. VIII, S.~232).
\par
Ein Neffe von \textsc{Schweikart}, ebenfalls ein Rechtsgelehrter, \textsc{Taurinus} (1794
bis 1874) hatte sich als junger Mann, angeregt durch die Schrift seines Onkels,
mit der Parallelentheorie beschäftigt und im Oktober 1824 einen Beweisversuch
an \textsc{Gauss} gesandt\begingroup\GPbothways{orig-107}\footnote{Für die folgende Darstellung vgl. P. Th. S.~246—252 und den Aufsatz von P. \textsc{Stäckel}: \textit{F. A. Taurinus}, Abhandlungen zur Geschichte der Mathematik, Heft 9, Leipzig 1899, S.~397.}\endgroup; dass dieser sich mit den Grundlagen der Geometrie
beschäftige, wusste er seit 1821 durch seinen Onkel. \textsc{Gauss}, der in
\textsc{Taurinus} »einen denkenden mathematischen Kopf« erkannt hatte, antwortete
in einem längeren Schreiben vom 8. November 1824; er hat darin seine Ansichten
über das Parallelenaxiom ausführlich dargelegt, aber zugleich dem
\Xleaf{orig}{en}{364}{IV 33}\ArithmeticHead{33}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}Empfänger des Briefes zur Pflicht gemacht, von dieser »Privat-Mitteilung auf
keine Weise einen öffentlichen oder zur Öffentlichkeit führen könnenden Gebrauch
zu machen« (W. VIII, S.~186—188).
\par
Es muss hier genügen, aus dem Briefe die Hauptstellen anzuführen. »Die
Annahme, dass die Summe der drei Winkel [des Dreiecks] kleiner sei als
\(180^0\), führt auf eine eigene, von der unsrigen (euklidischen) ganz verschiedene
Geometrie, die in sich selbst durchaus konsequent ist und die ich für mich
selbst ganz befriedigend ausgebildet habe, so dass ich jede Aufgabe in derselben
auflösen kann mit Ausnahme der Bestimmung einer Konstante, die
sich a priori nicht ausmitteln lässt. Je grösser man diese Konstante annimmt,
desto mehr nähert man sich der euklidischen Geometrie und ein unendlich
grosser Wert macht beide zusammenfallen.\ .\ .\ .\ Wäre die nichteuklidische
Geometrie die wahre, und jene Konstante in einigem Verhältnisse zu solchen
Grössen, die im Bereich unserer Messungen auf der Erde oder am Himmel
liegen, so liesse sie sich a posteriori ausmitteln«.
\par
Die freundliche Antwort, die der erste Mathematiker der Zeit ihm zukommen
liess, hat \textsc{Taurinus} gewiss angespornt, seine Untersuchungen mit erhöhtem
Eifer fortzusetzen. In seiner 1825 veröffentlichten \textit{Theorie der Parallellinien}
ist er zwar von der unbedingten Giltigkeit des Parallelenaxioms überzeugt,
aber er beginnt die Folgen zu entwickeln, die sich aus dessen Verwerfung
ergeben, und gelangt so seinerseits zu jener Konstanten, die einer nichteuklidischen
Geometrie eigen sein müsste; in der gleichzeitigen Möglichkeit unendlich
vieler solcher Geometrien, die jede für sich genommen widerspruchslos sind,
sieht er jedoch einen ausreichenden Grund, sie alle abzuweisen.
\par
\textsc{Gauss}, dem die Schrift zugesandt wurde, hat sich eben so wenig dazu
geäussert wie zu einer zweiten, den 1826 veröffentlichten \textit{Geometriae prima
elementa}\begingroup\GPbothways{orig-108}\footnote{Dies geht aus dem Briefe von \textsc{Taurinus} an \textsc{Gauss} vom 29. Dezember 1829 hervor (Brief im \textsc{Gauss}-Archiv). Vermutlich hatte \textsc{Gauss} daran Anstoss genommen, dass er von \textsc{Taurinus} in der Vorrede zur \textit{Theorie der Parallellinien} (S. XIII) und in der Vorrede der \textit{Elementa} (S. V—VI) erwähnt worden war.}\endgroup. Hier ist \textsc{Taurinus} auf die »neue Geometrie« genauer eingegangen
und hat die Formeln der zugehörigen Trigonometrie sozusagen mit einem
Schlage gewonnen, indem er in den entsprechenden Formeln der sphärischen
Trigonometrie den Halbmesser der Kugel imaginär setzte. Aber noch mehr,
er hat diese Formeln sogleich zur Lösung einer Reihe von Aufgaben angewandt
\Xleaf{orig}{en}{365}{IV 34}\ArithmeticHead{34}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}und zum Beispiel den Umfang und den Inhalt des Kreises, die Oberfläche
und das Volumen der Kugel richtig berechnet.
\par
Die Gedanken von \textsc{Taurinus} sind unbeachtet geblieben. »Der Erfolg
bewies mir«, schreibt er am 29. Dezember 1829 an \textsc{Gauss}, »dass Ihre Autorität
dazu gehört, ihnen Anerkennung zu verschaffen, und dieser erste schriftstellerische
Versuch ist, anstatt, wie ich gehofft hatte, mich zu empfehlen, für
mich eine reiche Quelle von Unzufriedenheit geworden« (Brief im \textsc{Gauss}-Archiv).
\par
Im fünften Abschnitt dieses Aufsatzes wird ausführlich über die Untersuchungen
berichtet werden, die \textsc{Gauss} in der Zeit von 1816 bis 1827 über
die allgemeine Lehre von den krummen Flächen angestellt hat. Erst dort
soll auf die Zusammenhänge mit den Grundlagen der Geometrie eingegangen
und im Besonderen die Frage erörtert werden, ob \textsc{Gauss} die Beziehung zwischen
der absoluten Geometrie und der Geometrie auf den Flächen konstanten
Krümmungsmasses gekannt hat. Auch die Ansichten von \textsc{Gauss} über mehrdimensionale
Mannigfaltigkeiten werden dann zur Sprache kommen.
\par
Bald nach der Vollendung der \textit{Disquisitiones generales circa superficies curvas}
(Oktober 1827), die, wie \textsc{Gauss} am 11. Dezember 1825 an \textsc{Hansen} schrieb,
»tief in vieles Andere, ich möchte sogar sagen, in die Metaphysik der Raumlehre
eingreifen« (Brief im \textsc{Gauss}-Archiv), hat sich \textsc{Gauss} erneut den Grundlagen
der Geometrie zugewandt. Am 27. Januar 1829 berichtet er an \textsc{Bessel}:
»Auch über ein anderes Thema, das bei mir fast schon 40 Jahr alt ist, habe
ich zuweilen in einzelnen freien Stunden wieder nachgedacht, ich meine die
ersten Gründe der Geometrie.\ .\ .\ .\ Inzwischen werde ich wohl noch lange
nicht dazu kommen, meine \textls[100]{sehr ausgedehnten} Untersuchungen darüber
zur öffentlichen Bekanntmachung auszuarbeiten, und vielleicht wird dies auch
bei meinen Lebzeiten nie geschehen, da ich das Geschrei der Böoter scheue,
wenn ich meine Ansicht \textls[100]{ganz} aussprechen wollte« (W. VIII, S.~200).
\par
Von den Untersuchungen, auf die \textsc{Gauss} hindeutet, ist uns nur eine kurze
Notiz vom November 1828 erhalten, in der unabhängig vom elften Axiom
bewiesen wird, dass die Winkelsumme des Dreiecks nicht grösser sein kann,
als zwei Rechte (W. VIII, S.~190)\begingroup\GPbothways{orig-109}\footnote{Dasselbe Verfahren hatte schon \textsc{Legendre} in der zweiten Auflage der \textit{Éléments de géométrie} (1798) angewandt.}\endgroup. Aber im April 1831 hat er begonnen,
einiges von seinen Meditationen aufzuschreiben. »Ich wünschte doch, dass es
\Xleaf{orig}{en}{366}{IV 35}\ArithmeticHead{35}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}nicht mit mir unterginge« (Brief an \textsc{Schumacher} vom 17. Mai 1831, W. VIII,
S.~213).
\par
Als diese Niederschriften darf man drei Zettel ansprechen, die aus dem
Nachlass W. VIII, S.~202—209 abgedruckt sind. In der Notiz [3], die wohl
die früheste ist, und von der [1] und [2] nur genauere Ausführungen sind\begingroup\GPbothways{orig-110}\footnote{[\textit{Hinweis auf eine briefliche Mitteilung von H.\,S.~Carslaw ausgelassen, IV, S.~35, Anm.~1.}]}\endgroup,
werden die grundlegenden Eigenschaften der parallelen oder, nach \textsc{Johann
Bolyai}, asymptotischen Geraden hergeleitet, und in der letzten Nummer gelangt
\textsc{Gauss} zu dem Parazykel, der Kurve, in die der Kreis übergeht, wenn
der Halbmesser unendlich wird. Er nennt sie Trope, also Wendekreis (cercle
tropique), ein deutliches Zeichen, dass er den Parazykel als den Übergang
von den eigentlichen Kreisen zu den Hyperzykeln aufgefasst hat. Der Gang
der Entwicklung hat grosse Ähnlichkeit mit dem von \textsc{Johann Bolyai} in der
\textit{Scientia spatii}.
\par
Ein Ersatz für weitere Aufzeichnungen, freilich ein spärlicher, ist der
Brief an \textsc{Schumacher} vom 12. Juli 1831, in dem \textsc{Gauss} die Folgen bespricht,
die das Aufhören der Ähnlichkeit in der nichteuklidischen Geometrie nach
sich zieht, und die dort geltende Formel für den Umfang des Kreises angibt
(W. VIII, S.~215). Es ist leider nur wenig, was wir von jenen sehr ausgedehnten
Untersuchungen wissen, und auch aus den folgenden Jahren wird nur
wenig hinzukommen.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{366b}{IV 35b}\ArithmeticHead{35}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{orig-IV-s8}\textbf{8.}\par\smallskip
\textls[100]{Die weitere Entwicklung bei \textsc{Gauss};}\\
\textls[100]{\textsc{Johann Bolyai} und \textsc{Lobatschefskij} (1831—1846).}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Am 3. November 1823 hatte \textsc{Johann Bolyai} aus Temesvar, wo er als
Pionierleutnant stand, seinem Vater mitgeteilt, er habe »aus Nichts eine neue,
andere Welt geschaffen«. Im Februar 1825 konnte er ihm den ersten Entwurf
seiner absoluten Raumlehre vorlegen. \textsc{Wolfgang} war jedoch damit nicht
einverstanden; besonders nahm er Anstoss an dem Auftreten der an sich unbestimmten
Konstanten und der dadurch bedingten Vielheit der möglichen
hypothetischen Systeme (\textsc{Bol.} S.~87). Vater und Sohn konnten sich nicht
\Xleaf{orig}{en}{367}{IV 36}\ArithmeticHead{36}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}einigen, und schliesslich kam man überein, \textsc{Johann} möge das Wesen der Sache
in lateinischer Sprache darstellen, die kleine Abhandlung solle dem von \textsc{Wolfgang}
geplanten \textit{Tentamen}\begingroup\GPbothways{orig-111}\footnote{W. \textsc{Bolyai}, \textit{Tentamen iuventutem studiosam in elementa matheseos .\ .\ .\ introducendi}, t. I, Maros Vásárhely 1832, ed. secunda, Budapest 1897.}\endgroup{} beigegeben und einer der herzustellenden Abzüge
an \textsc{Gauss} gesandt werden; seinem Urteil über Wert oder Unwert wollten sich
beide unterwerfen.
\par
Im Juni 1831 wurden die Sonderabzüge des \textit{Appendix scientiam spatii absolute
veram exhibens} fertig, und am 20. Juni wurde einer davon an \textsc{Gauss}
abgesandt. Jedoch gelangte »der fatalen Choleraumstände wegen« nur der
gleichzeitig abgegangene Brief an \textsc{Gauss} in dessen Hände, an dessen Schluss
\textsc{Wolfgang}, wie er an \textsc{Johann} schrieb, »eine kleine, klare Idee der Arbeit gab,
damit er nicht im voraus sich grause vor der Materie«. Der Sonderabzug
selbst kam nach längerer Zeit an \textsc{Wolfgang} zurück und ist Anfang Februar
1832 durch einen Bekannten der \textsc{Bolyais}, den in Göttingen studierenden
Baron v. \textsc{Zeyk}, \textsc{Gauss} übergeben worden (\textsc{Bol.} S.~91—92).
\par
Unter dem ersten Eindruck, den die Schrift auf ihn machte, schrieb \textsc{Gauss}
am 14. Februar 1832 an \textsc{Gerling}: »Noch bemerke ich, dass ich dieser Tage
eine kleine Schrift aus \textls[100]{Ungarn} über die nichteuklidische Geometrie erhalten
habe, worin ich alle \textls[100]{meine eigenen Ideen und Resultate} wiederfinde,
mit grosser Eleganz entwickelt, obwohl in einer für jemand, dem die Sache
fremd ist, wegen der Konzentrierung etwas schwer zu folgenden Form. Der
Verfasser ist ein \textls[100]{sehr} junger österreichischer Offizier, Sohn eines Jugendfreundes
von mir, mit dem ich 1798 mich oft über die Sache unterhalten
hatte, wiewohl damals meine Ideen noch viel weiter von der Ausbildung und
Reife entfernt waren, die sie durch das eigene Nachdenken dieses jungen
Mannes erhalten haben. Ich halte diesen jungen Geometer v. \textsc{Bolyai} für ein
Genie erster Grösse« (W. VIII, S.~220).
\par
Am 6. März folgte der wiederholt angeführte Brief an \textsc{Wolfgang}, in dem
\textsc{Gauss} seine Überraschung über das Zusammentreffen mit \textsc{Johann} ausdrückt
und bittet, diesen herzlich von ihm zu grüssen und ihm seine besondere Hochachtung
zu versichern (W. VIII, S 220—224). »\textsc{Gaussens} Antwort hinsichtlich
Deines Werkes«, schrieb \textsc{Wolfgang} an den Sohn, »ist sehr schön und gereicht
unserem Vaterlande und unserer Nation zur Ehre. Ein guter Freund sagt,
\Xleaf{orig}{en}{368}{IV 37}\ArithmeticHead{37}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}es wäre eine grosse Satisfaktion« (\textsc{Bol.} S.~72). \textsc{Johann} selbst hat es als eine
grosse Enttäuschung und Kränkung empfunden, dass \textsc{Gauss} den \textit{Appendix}
keiner öffentlichen Anerkennung würdigte und das Vorrecht der ersten Entdeckung
für sich in Anspruch nahm (\textsc{Bol.} S.~95—97).
\par
Wie schon erwähnt wurde, gibt \textsc{Gauss} in dem Briefe als Probe ihm
eigentümlicher Untersuchungen einen einfachen Beweis für den Satz, dass in
der nichteuklidischen Geometrie der Inhalt des Dreiecks der Abweichung der
Winkelsumme von zwei Rechten proportional ist; der Umstand, dass damals
die Erinnerungen an den Verkehr mit \textsc{Wolfgang} in ihm wiederauftauchten,
macht es wahrscheinlich, dass er dabei an seine Untersuchungen vom September
1799 angeknüpft hatte. Er schliesst daran die Aufforderung, \textsc{Johann}
möge sich mit der entsprechenden Aufgabe für den Raum beschäftigen, nämlich
»den Kubikinhalt des Tetraeders (von vier Ebenen begrenzten Raumes)
zu bestimmen«. \textsc{Johann} hatte, wie sein Vater am 20. April 1835 an \textsc{Gauss}
schreibt (Br. G.-\textsc{Bolyai}, S.~115), die Auflösung der Aufgabe bereits ein Jahr
vor der Herausgabe des \textit{Appendix} gefunden. Der Nachlass \textsc{Johanns} enthält
in der Tat sogar mehrere Verfahren, die zur Lösung dienen können (\textsc{Bol.}
S.~109—118), darunter auch genau die Methode, die \textsc{Gauss} im Auge hatte
und die er, seiner oben (S.~17, 18) erwähnten Gewohnheit gemäss, bei der
Absendung des Briefes an \textsc{Wolfgang} vom 6. März 1832 in einem seiner Handbücher
angedeutet hat (W. VIII, S.~228).
\par
Auf das Volumen des Tetraeders bezieht sich noch eine zweite Aufzeichnung
von \textsc{Gauss}, die etwa aus dem Jahre 1841 stammt. Sie steht auf
einem Zettel, der sich in dem Sonderabdruck der Abhandlung \textsc{Lobatschefskijs}
vom Jahre 1836 über die Anwendung der imaginären Geometrie auf einige
Integrale gefunden hat; unter imaginärer Geometrie versteht der russische
Mathematiker die nichteuklidische Geometrie.
\par
\textsc{Lobatschefskij} (1793—1856) hatte in den Vorlesungen über Geometrie,
die er 1815/16 an der Universität Kasan hielt, noch ganz auf dem Boden der
euklidischen Geometrie gestanden und darin verschiedene Versuche zum Beweise
des Parallelenaxioms gemacht (\textsc{Lob.} S.~262, 378). Verraten schon diese
Vorlesungen eine eingehende Beschäftigung mit \textsc{Legendres} \textit{Elementen der Geometrie}
(\textsc{Lob.} S.~454), so lassen die späteren Schriften \textsc{Lobatschefskijs} erkennen,
dass er sich in den folgenden Jahren in tief eindringender Kritik mit \textsc{Legendre}
\Xleaf{orig}{en}{369}{IV 38}\ArithmeticHead{38}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}auseinandergesetzt und, indem er es wagte, Folgerungen aus der Annahme
des Nichtbestehens des Parallelenaxioms zu ziehen, sich allmählich mit dem
Gedanken von dessen Unbeweisbarkeit vertraut gemacht hat. Diesen Standpunkt
vertritt er in einem ungedruckt gebliebenen Lehrbuch der Geometrie vom
Jahre 1823 (\textsc{Lob.} S.~369). In den folgenden Jahren gelangte er zu der Erkenntnis,
dass es eine in sich widerspruchsfreie Geometrie gibt, die des Parallelenaxioms
nicht bedarf. Er entwickelte diese Geometrie soweit, dass er alle
ihre Aufgaben rein analytisch behandeln konnte; auch gab er allgemeine
Regeln zur Berechnung der Bogenlängen, Flächenräume und Rauminhalte.
Die Ergebnisse dieser Untersuchungen wurden am 12. Februar 1826 der Kasaner
Gelehrten Gesellschaft vorgelegt; veröffentlicht sind sie jedoch erst 1829
und 1830 im Kasaner Boten (\textsc{Lob.} S.~371). Ihnen folgte eine Reihe weiterer,
in russischer Sprache geschriebener Abhandlungen (1835—1838).
\par
Um seinen Gedanken Verbreitung im westlichen Europa zu verschaffen,
hatte \textsc{Lobatschefskij} 1837 in \textsc{Crelles} Journal eine kurze Darstellung seiner
imaginären Geometrie gegeben, die freilich zur Einführung in den Gegenstand
wenig geeignet war. \textsc{Gauss} scheint sie nicht beachtet zu haben, er ist vielmehr
wohl erst im Jahre 1840 auf \textsc{Lobatschefskij} aufmerksam geworden, als
dessen vortrefflich geschriebene deutsche Schrift: \textit{Geometrische Untersuchungen
zur Theorie der Parallellinien}, in \textsc{Gersdorfs} Repertorium abfällig besprochen
wurde (Brief an \textsc{Encke} vom 1. Febr. 1841, W. VIII, S.~232). Durch einen
merkwürdigen Zufall erhielt er um dieselbe Zeit durch den mit \textsc{Lobatschefskij}
befreundeten Physiker der Kasaner Universität \textsc{Knorr}, der ihn 1840 in Göttingen
besucht hatte, die schon erwähnte Abhandlung vom Jahre 1836. Später
hat ihm der Astronom W. \textsc{Struve} in Pulkowa die anderen, in den Kasaner
Gelehrten Schriften erschienenen Abhandlungen verschafft (W. VIII, S.~239);
woher \textsc{Gauss} die Abhandlung im Kasaner Boten vom Jahre 1829/30 bekommen
hat, ist unaufgeklärt (\textsc{Lob.} S.~435).
\par
Ein weiterer glücklicher Umstand war es, dass \textsc{Gauss} die in russischer
Sprache geschriebenen Schriften lesen konnte. »Die Aneignung irgend einer
neuen Fertigkeit als eine Art Verjüngung betrachtend« (Brief an \textsc{Schumacher}
vom 17. August 1839, Br. G.-\textsc{Sch.} III, S.~242) hatte er, nachdem er dem
Sanskrit keinen Geschmack abgewinnen konnte, im Frühjahr 1839 angefangen,
die russische Sprache zu erlernen. »Es dauerte kaum zwei Jahre, dass er ohne
\Xleaf{orig}{en}{370}{IV 39}\ArithmeticHead{39}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}alle fremde Hilfe dieselbe so vollständig in seine Gewalt bekam, dass er nicht
nur alle Bücher in Prosa und Poesie mit Geläufigkeit lesen konnte, sondern
dass er sogar seine Korrespondenzen nach St. Petersburg mitunter in russischer
Sprache besorgte« (\textsc{Sartorius}, S.~91).
\par
Über die russischen Abhandlungen urteilt \textsc{Gauss} in dem Brief an \textsc{Gerling}
vom 8. Februar 1844, dass sie »mehr einem verworrenen Walde gleichen,
durch den es, ohne alle Bäume erst einzeln kennen gelernt zu haben, schwer
ist, einen Durchgang und Übersicht zu finden« (W. VIII, S.~237). Dagegen
lobt er die Konzinnität und Präzision der \textit{Geometrischen Untersuchungen} und
wiederholt dieses Lob in dem Brief an \textsc{Schumacher} vom 28. November 1846:
»Materiell für mich Neues habe ich .\ .\ .\ .\ nicht gefunden, aber die Entwicklung
ist auf anderm Wege gemacht, als ich selbst eingeschlagen habe,
und zwar von \textsc{Lobatschefskij} auf eine meisterhafte Art in echt geometrischem
Geiste. Ich glaube Sie auf das Buch aufmerksam machen zu müssen, welches
Ihnen gewiss ganz exquisiten Genuss gewähren wird« (W. VIII, S.~238).
\par
Auf einem Zettel, der sich in einem der beiden \textsc{Gauss} gehörenden Abdrücke
der \textit{Geometrischen Untersuchungen} vorgefunden hat, ist in gedrängter
Darstellung die bereits erwähnte (S.~31) Herleitung der Formeln der nichteuklidischen
Trigonometrie enthalten (W. VIII, S.~255—257); vermutlich ist
sie verfasst worden, als \textsc{Gauss} im Jahre 1846 »Veranlassung hatte, das Werkchen
wieder durchzusehen« (W. VIII, S.~238). Wenn dort (S.~31) bemerkt
wurde, dass die Aufzeichnung wohl den Gedankengang wiedergebe, den \textsc{Gauss}
im Jahre 1816 eingeschlagen hat, so muss hier hervorgehoben werden, dass
darin auch eine Auffassung zu Tage tritt, die \textsc{Gauss} erst später gewonnen hat.
Als Endergebnis werden nämlich Formeln erhalten, die mit den Gleichungen
der sphärischen Trigonometrie, bezogen auf eine Kugel vom Halbmesser \(1/k\),
identisch sind; die entsprechenden Gleichungen der nichteuklidischen Trigonometrie
folgen daraus, wenn der Konstanten \(k\) ein rein imaginärer Wert erteilt
wird. Dass diese Beziehung stattfindet, hatte \textsc{Lobatschefskij} am Schluss der
geometrischen Untersuchungen (S.~60) angemerkt. Sie erscheint bei ihm als
ein sonderbarer Zufall. Hat \textsc{Gauss} tiefer geschaut? Hat er durch den Buchstaben
\(k\) andeuten wollen, dass die beiden Geometrien dem allgemeineren
Begriff der Geometrie einer Mannigfaltigkeit konstanten Krümmungsmasses
untergeordnet werden können? Wie im fünften Abschnitt dieses Aufsatzes
\Xleaf{orig}{en}{371}{IV 40}\ArithmeticHead{40}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}dargelegt werden wird, spricht vieles dafür, die Frage zu bejahen. Dann aber
würde ein Licht fallen auf eine dunkle Stelle in dem vorher angeführten Brief
an \textsc{Schumacher} vom 28. November 1846: »Sie wissen, dass ich schon seit 54
Jahren (seit 1792) dieselbe Überzeugung habe (mit einer gewissen spätern Erweiterung,
deren ich hier nicht erwähnen will)« (W. VIII, S.~238). Darf man
noch weiter gehen? Hat \textsc{Gauss} seine ursprüngliche Überzeugung später dahin
erweitert, dass er den Geometrien, die sich je nach dem Vorzeichen des
Krümmungsmasses ergeben, volle Gleichberechtigung zubilligte, hat er den
Gedanken \textsc{Riemanns} vorausgenommen, man brauche den Raum nur als unbegrenzte,
nicht als unendliche Mannigfaltigkeit aufzufassen? Die vorliegenden
Anhaltspunkte gestatten es nur, Vermutungen auszusprechen.
\par
Als \textsc{Johann Bolyai} am 3. November 1823 dem Vater von seinen neuen
Entdeckungen berichtet hatte (\textsc{Bol.} S.~85), ermahnte ihn dieser, sich mit der
Bekanntmachung zu beeilen, weil »manche Dinge gleichsam eine Epoche haben,
wo sie dann an mehreren Orten aufgefunden werden, gleichwie im Frühjahr
die Veilchen mehrwärts ans Licht kommen« (\textsc{Bol.} S.~86). Die Namen \textsc{Gauss},
\textsc{Schweikart}, \textsc{Taurinus}, \textsc{Lobatschefskij} sind ein Beweis dafür, wie richtig \textsc{Wolfgang}
geurteilt hatte.
\par
Man hat allerdings dieses Zusammentreffen dadurch seiner Merkwürdigkeit
zu entkleiden versucht, dass man vermutete, \textsc{Bolyai} und \textsc{Lobatschefskij}
verdankten \textsc{Gauss}, der ohne Zweifel als Erster sich von den Fesseln der Überlieferung
frei gemacht hat, die Fragestellung ihrer Untersuchungen (\textsc{Lob.} S.~428,
442). Dass \textsc{Schweikart} von \textsc{Gauss} unabhängig gewesen ist, unterliegt keinem
Zweifel; dagegen sind bei \textsc{Taurinus} Anregungen durch \textsc{Schweikart} und \textsc{Gauss}
wirksam gewesen, ohne dass ihm damit die Selbständigkeit in der Entdeckung
der nichteuklidischen Trigonometrie abgesprochen werden darf.
\par
Nachdem die hinterlassenen Schriften von \textsc{Gauss} und den beiden \textsc{Bolyai}
zugänglich geworden sind, können die Beziehungen zwischen ihnen als völlig
geklärt gelten; man beachte vor allem die beiden Tatsachen, dass \textsc{Wolfgang},
als \textsc{Gauss} im Herbst 1798 Göttingen verlassen hatte, das Parallelenaxiom zu
beweisen bemüht war, und dass, wie die S.~48 wiedergegebene Stelle aus einem
Briefe \textsc{Wolfgangs} beweist, \textsc{Johann} erst, nachdem er seine Untersuchungen
bereits begonnen hatte, von seinem Vater die Mitteilung erhielt, \textsc{Gauss} habe
\Xleaf{orig}{en}{372}{IV 41}\ArithmeticHead{41}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}fruchtlos über die Parallelen nachgedacht, eine Warnung eher, denn eine
Anregung.
\par
Bei \textsc{Lobatschefskij} hat man an eine Vermittlung durch \textsc{Bartels} (1769—
1836) gedacht, der 1807 bis 1821 an der Universität Kasan gelehrt hat.
\textsc{Bartels} ist nämlich Hilfslehrer an der Schule gewesen, an der \textsc{Gauss} seinen
ersten Unterricht empfing und hat sich des Knaben hilfreich angenommen;
später, 1805 bis 1807, wo er als ein Schützling des Herzogs, wie \textsc{Gauss}, in
Braunschweig lebte, hat er mit diesem freundschaftlich verkehrt. Wenn aber
schon die ganze Entwicklung der Gedanken, wie sie vorher dargestellt worden
ist, für die volle Selbständigkeit \textsc{Lobatschefskijs} spricht, so kommt noch dazu,
dass \textsc{Bartels}, nach dem Zeugnis seines Schwiegersohnes O. \textsc{Struve}, in der
imaginären Geometrie mehr eine geistreiche Spekulation als ein die Wissenschaft
förderndes Werk gesehen hat; auch erinnert sich \textsc{Struve} nicht, dass
\textsc{Bartels} jemals von anklingenden Ideen bei \textsc{Gauss} gesprochen habe (\textsc{Lob.}
S.~378—382).
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{372b}{IV 41b}\ArithmeticHead{41}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}
\begin{center}
\Xplace{orig-IV-s9}\textbf{9.}\par\smallskip
\textls[100]{Nachwirkung der \textsc{Gauss}schen Gedanken.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Bei der Zurückhaltung, die sich \textsc{Gauss} zur Regel gemacht hatte, haben
während seines Lebens nur wenige Bevorzugte etwas von seinen Ansichten
über die Grundlagen der Geometrie erfahren, und die Eingeweihten haben
ihr Wissen für sich behalten. Zum Beispiel hat \textsc{Dirichlet}, mit dem \textsc{Gauss}
bei dessen Besuch im März 1827 von der nichteuklidischen Geometrie gesprochen
hatte (W. VIII, S.~188), untersucht, wie sich die Potentialtheorie im
nichteuklidischen Raume gestalte, aber nichts darüber veröffentlicht (\textsc{Lob.} S.~444).
In weiteren Kreisen wurde erst etwas davon bekannt, als \textsc{Sartorius} 1856 in
seiner Schrift \textit{Gauss zum Gedächtniss} berichtete, \textsc{Gauss} habe eine selbständige
Geometrie ausgebildet, die gelte, wenn man das Parallelenaxiom nicht zugebe
(W. VIII, S.~267—268). Diese Andeutung wurde bald darauf bestätigt durch
den 1860 herausgekommenen zweiten Band des Briefwechsels zwischen \textsc{Gauss}
und \textsc{Schumacher} (Briefe vom Jahre 1831, W. VIII, S.~210—219), und 1865
erschien der fünfte Band mit dem Briefe vom 28. November 1846 (W. VIII,
S.~238), durch den die Aufmerksamkeit auf \textsc{Lobatschefskij} gelenkt wurde.
Nachdem jetzt, um mit \textsc{Hoüel} zu reden, die imposante Autorität \textsc{Gaussens}
\Xleaf{orig}{en}{373}{IV 42}\ArithmeticHead{42}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\nobreak{}gesprochen hatte, fand der Hinweis auf J. \textsc{Bolyai} und \textsc{Lobatschefskij} Beachtung,
den \textsc{Baltzer} 1867 in der zweiten Auflage seiner \textit{Elemente der
Mathematik} gab; durch ihn angeregt veröffentlichte \textsc{Hoüel} französische Übersetzungen
der \textit{Geometrischen Untersuchungen} und der \textit{Scientia spatii absolute vera}
und machte so diese verschollenen Schriften allgemein zugänglich. Damit
war der Boden vorbereitet für eine verständnisvolle Aufnahme der zu derselben
Zeit aus \textsc{Riemanns} Nachlass herausgegebenen Habilitationsrede vom
Jahre 1854: \textit{Über die Hypothesen, welche der Geometrie zu Grunde liegen};
dazu kamen 1868 die Aufsätze von \textsc{Helmholtz}. Während man bis dahin die
Beschäftigung mit dem elften Axiom als ein Vorrecht unklarer Köpfe angesehen
und mit den Bemühungen um die Quadratur des Kreises und das Perpetuum
mobile auf eine Stufe gestellt hatte, erregten jetzt die Untersuchungen
über die Grundlagen der Geometrie allgemeine Teilnahme, und als später
noch die Kritik der Arithmetik hinzukam, entstand ein neuer Zweig der
Mathematik, der als Axiomatik bezeichnet wird.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{373b}{IV 42b}\ArithmeticHead{42}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{orig-IV-h4}\textls[100]{C. Sonstige Beiträge zur Axiomatik.}\par\medskip
\Xplace{orig-IV-s10}\textbf{10.}\par\smallskip
\textls[100]{Weitere Untersuchungen über die Grundlagen der Geometrie.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Wenn von den Untersuchungen die Rede ist, die \textsc{Gauss} über die Grundlagen
der Geometrie angestellt hat, so denkt man dabei vor allem an die
Entdeckung der nichteuklidischen Geometrie. \textsc{Gauss} hat sich jedoch keineswegs
auf das Parallelenaxiom beschränkt, er hat sich vielmehr noch mit einer
Reihe anderer Fragen beschäftigt, die man heute ebenfalls der Axiomatik zuweisen
würde. Hierüber soll zum Schluss dieses Abschnittes berichtet werden.
\par
Es kann nicht Wunder nehmen, dass die üblichen Darstellungen der
euklidischen Geometrie einen Mann, der an die Schärfe der Begriffsbestimmungen
und die Strenge der Ableitungen hohe Forderungen stellte, in mehr als einem
Punkte nicht befriedigten. Sein tiefdringender Blick erkannte hier Lücken,
die zum Teil erst nach Jahrzehnten von anderen Geometern aufgedeckt worden
sind. Zum Beispiel spricht \textsc{Gauss} in dem Brief an \textsc{Bolyai} vom 6. März 1832
von dem »Teil des Planums, der zwischen drei Geraden liegt« und macht dazu
die Anmerkung: »Bei einer vollständigen Durchführung müssen solche Worte
\Xleaf{orig}{en}{374}{IV 43}\ArithmeticHead{43}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}wie \textls[100]{zwischen} auch erst auf klare Begriffe gebracht werden, was sehr gut
angeht, was ich aber nirgends geleistet finde« (W. VIII, S.~222).
\par
Die Erklärung der geraden Linie war Gegenstand des Gespräches gewesen,
das \textsc{Gauss} und \textsc{Wolfgang Bolyai} bei ihrem ersten gemeinsamen
Spaziergange im Herbst 1796 geführt hatten. Wie \textsc{Johann Bolyai} erzählt,
erwiderte \textsc{Gauss} auf die Äusserungen \textsc{Wolfgangs}: »Ja wahrlich, die Gerade
wird schändlich behandelt; sie ist in der Tat die Linie, welche sich in sich
selbst dreht« (\textsc{Bol.} S.~197). Dieselbe Erklärung hat \textsc{Gauss} in einer Vorlesung
über praktische Astronomie gegeben, die \textsc{Lübsen} im Jahre 1830 bei ihm gehört
hat (W. VIII, S.~196); auch die weitere Bemerkung bei \textsc{Lübsen}, das
angegebene Merkmal sei praktisch wichtig, z. B. bei der Justierung eines
Fernrohres, bei der richtigen Bohrung eines Zylinders usw., ist wohl \textsc{Gauss}schen
Ursprungs.
\par
Im \textit{Tagebuch} steht unter dem 28. Juli 1798 die Eintragung: »Plani possibilitatem
demonstravi« (T. Nr. 72). Was \textsc{Gauss} hiermit meinte, zeigt eine
Stelle in dem Briefe an \textsc{Bessel} vom 27. Januar 1829, die Erklärung der Ebene
als einer Fläche, in der die irgend zwei Punkte verbindende gerade Linie
ganz liegt, enthalte mehr, als zur Bestimmung der Fläche nötig ist, und involviere
tacite ein Theorem, das erst bewiesen werden müsse (W. VIII, S.~200);
in ähnlicher Weise äussert sich \textsc{Gauss} auch in einer wohl aus der gleichen
Zeit stammenden Aufzeichnung (W. VIII, S.~194). Auch in dem Brief an
W. \textsc{Bolyai} vom 6. März 1832 erklärt es \textsc{Gauss} für unerlässlich, »die Möglichkeit
eines Planums zu erweisen« (W. VIII, S.~224). Ein solcher Beweis steht
im Handbuch 19 Be, S.~153 (W. VIII, S.~194); durch die unmittelbar vorhergehenden
Notizen, die den Dreiecks-Inhalt und das Tetraeder-Volumen in der
nichteuklidischen Geometrie betreffen (W. VIII, S.~226—228), ist als Zeit der
Niederschrift der März 1832 gesichert. Die Ebene denkt sich \textsc{Gauss} erzeugt
durch die Drehung des einen Schenkels eines rechten Winkels um den anderen,
festgehaltenen Schenkel. Auf Anregungen von \textsc{Gauss} gehen wohl auch die
Abhandlungen von \textsc{Deahna} (1837) und \textsc{Gerling} (1840) über die Erklärung
der Ebene zurück\begingroup\GPbothways{orig-112}\footnote{\textsc{Deahna}, \textit{Demonstratio theorematis esse superficiem planam}, Marburg 1837; \textsc{Chr. L. Gerling}, \textit{Fragment über die Begründung des Begriffs der Ebene}, \textsc{Crelles} Journal, Bd. 20, 1840, S.~332. \textsc{Baltzer} bemerkt in der zweiten Auflage seiner \textit{Elemente}, Bd. II, 1867, § 4, \textsc{Gauss} sei der Meinung gewesen, \textsc{Deahnas} Darstellung lasse sich von einigen Mängeln, die in ihr anzutreffen seien, befreien; vgl. auch W. \textsc{Killing}, \textit{Einführung in die Grundlagen der Geometrie}, Bd. II, Paderborn 1898, S.~183.}\endgroup.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{375}{IV 44}\ArithmeticHead{44}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Bei der Lehre von den Vielecken pflegt man stillschweigend oder ausdrücklich
voraussetzen, dass der Umfang sich selbst nicht schneidet. \textsc{Gauss}
hat schon früh die Frage ins Auge gefasst, was man unter dem Inhalt eines
beliebigen Vielecks zu verstehen habe; in Nr. 24 dieses Aufsatzes wird man
hierüber Genaueres finden. Bei seinen Untersuchungen über die allgemeine
Lehre von den krummen Flächen ist er auf den Gegenstand zurückgekommen
und hat beliebige Figuren betrachtet, deren Umfang sich selbst schneidet
(Brief an \textsc{Olbers} vom 20. Oktober 1825, Br. G.-O. 2, S.~431, W. VIII, S.~399;
vgl. auch W. IV, S.~227). Auch die Zerlegung der Vielecke in Dreiecke hat
er untersucht (W. VIII, S.~280); sein Verfahren führt zu einer Herleitung der
Winkelsumme des \(n\)-Ecks, die dem üblichen, unzulänglichen Induktionsbeweise
vorzuziehen ist.
\par
Eine Anfrage \textsc{Gerlings} vom 20. Juni 1846 über die Unterscheidung rechts-
und linksgewundener Schrauben (W. VIII, S.~247) veranlasste \textsc{Gauss} zu Ausführungen
über die Begriffe rechts und links, die er »ein Kernstück eines viel
ausgedehntern Systems« nennt (Brief vom 23. Juni 1846, W. VIII, S 249).
Er war bereits in der Selbstanzeige der zweiten Abhandlung über die biquadratischen
Reste vom 15. April 1831 (W. II, S.~177), in der er seine geometrische
Versinnlichung der komplexen Grössen darlegt, auf den Unterschied
von rechts und links eingegangen und hatte bemerkt, dieser Unterschied sei
»sobald man vorwärts und rückwärts \textls[120]{in} der Ebene und oben und unten in
Beziehung auf die beiden Seiten der Ebene einmal (nach Gefallen) festgesetzt
hat, \textls[100]{in sich} völlig bestimmt, wenn wir gleich unsere Anschauung dieses
Unterschiedes andern \textls[100]{nur} durch Nachweisung an wirklich vorhandenen materiellen
Dingen mitteilen können«. In einer Fussnote hatte er hinzugefügt:
»Beide Bemerkungen hat schon \textsc{Kant} gemacht, aber man begreift nicht, wie
dieser scharfsinnige Philosoph in der ersteren einen Beweis für seine Meinung,
dass der Raum \textls[100]{nur} Form unserer äusseren Anschauung sei, zu finden glauben
konnte, da die zweite so klar das Gegenteil und dass der Raum unabhängig
von unserer Anschauungsart eine reelle Bedeutung haben muss, beweiset«
(vgl. auch W. X\textsubscript{1}, S.~409); eine ähnliche Bemerkung enthält der Brief an
\Xleaf{orig}{en}{376}{IV 45}\ArithmeticHead{45}{R}{DIE GRUNDLAGEN DER GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}\textsc{Schumacher} vom 8. Februar 1846 (W. VIII, S.~247)\begingroup\GPbothways{orig-113}\footnote{Vgl. noch E. \textsc{Study}, \textit{Die Begriffe Links, Rechts, Windungssinn und Drehungssinn}, Archiv der Mathematik und Physik, 3. Reihe, Bd. 21, 1913, S.~193; hier wird auf den Briefwechsel zwischen \textsc{Gauss} und \textsc{Gerling} ausführlich Bezug genommen.}\endgroup. Einen zweiten Grund
gegen \textsc{Kants} Meinung hat \textsc{Gauss} in dem Brief an W. \textsc{Bolyai} vom 6. März
1832 vorgebracht. »Gerade in der Unmöglichkeit zwischen \(\Sigma\) [Euklidischer
Geometrie] und \(S\) [nichteuklidischer Geometrie] a priori zu entscheiden, liegt
der klarste Beweis, dass \textsc{Kant} Unrecht hatte zu behaupten, der Raum sei nur
\textls[100]{Form} unserer Anschauung« (W. VIII, S.~224).
\par
In dasselbe Kapitel wie die Erörterungen über die Begriffe von Rechts
und Links gehören die Einführung der gerichteten geraden Linien (W. VIII,
S.~408), die Unterscheidung zwischen den beiden zu einem grössten Kreise
der Kugel gehörenden Polen (W. VII, S.~177, IV, S.~221) und die Sätze, dass
symmetrische sphärische Dreiecke flächengleich, symmetrische Raumstücke
volumengleich sind. \textsc{Gerling} hatte den ersten Satz durch Zerlegung in Teil-Dreiecke bewiesen, die paarweise kongruent sind (Brief an \textsc{Gauss} vom 25. März
1813, W. VIII, S.~240). Als er am 26. Februar 1844 darauf zurückkam,
forderte ihn \textsc{Gauss} auf, den zweiten zu beweisen (Brief vom 8. April 1844,
W. VIII, S.~241). \textsc{Gerling} konnte auch hier zeigen, dass die Gebilde sich
in Pyramiden zerlegen lassen, die paarweise kongruent sind (Brief vom 15. April
1844, W. VIII, S.~242)\begingroup\GPbothways{orig-114}\footnote{\textsc{Gerlings} Beweis ist von \textsc{Hessel} vereinfacht worden: \textit{Einige neue Beweise von Lehrsätzen aus der Elementar-Stereometrie}, Archiv der Mathematik und Physik, 1. Reihe, Bd. 7, 1846, S.~284; \textsc{Hessel} bemerkt, dass \textsc{Gerling} durch \textsc{Gauss} zu seinen Untersuchungen veranlasst worden sei.}\endgroup. Nunmehr warf \textsc{Gauss} die Frage auf, ob man in
ähnlicher Weise, unabhängig von der Exhaustionsmethode, zeigen könne, dass
Pyramiden von gleicher Grundfläche und gleicher Höhe gleichen Rauminhalt
haben (Brief vom 17. April 1844, W. VIII, S.~244)\begingroup\GPbothways{orig-115}\footnote{Es ist nicht ausgeschlossen, dass \textsc{Gauss} diese Fragestellung dem \textit{Tentamen} \textsc{Wolfgang Bolyais} verdankte; dieser hatte die Frage von der »endlichen Gleichheit« bei Flächenstücken ausführlich untersucht und dazu bemerkt, ob eine beliebige dreiseitige Pyramide durch endliche Gleichheit auf ein Prisma zurückgeführt werden könne oder nicht, sei noch nicht klargestellt (\textit{Tentamen}, t. II, S.~175, ed. secunda, Budapest 1904, S.~241; vgl. \textsc{Bol.} S.~40 und 188).}\endgroup, aber hier gelangte \textsc{Gerling}
nicht zum Ziele (Brief vom 7. Juli 1844, W. VIII, S.~245). Durch die
Herausgabe der bis dahin unbekannten Briefe von \textsc{Gauss} und \textsc{Gerling} im
achten Bande der Werke (1900) wurde die Aufmerksamkeit auf die Frage
der Volumengleichheit der Polyeder gelenkt, und so könnte man letzten Endes
\Xleaf{orig}{en}{377}{IV 46}\ArithmeticHead{46}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}den Beweis \textsc{Dehns}, dass die Exhaustionsmethode bei der Volumenbestimmung
unentbehrlich ist\begingroup\GPbothways{orig-116}\footnote{M. \textsc{Dehn}, \textit{Über raumgleiche Polyeder}, Göttinger Nachrichten 1900, S.~345; \textit{Über den Rauminhalt}, Math. Annalen, Bd. 55, 1901, S.~465; vgl. jedoch schon R. \textsc{Bricard}, \textit{Sur une question de géométrie rélative aux polyèdres}, Nouv. ann. de math., série 3, t. 15, 1896, S.~331 und G. \textsc{Sforza}, \textit{Un’ osservazione sull’ equivalenza dei poliedri per congruenza delle parti}, Periodico di mat., t. 12, 1897, S.~105.}\endgroup, auf eine Anregung von \textsc{Gauss} zurückführen.
\par\medskip\begin{center}\rule{0.18\textwidth}{0.3pt}\end{center}
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{377b}{IV 46b}\ArithmeticHead{46}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{orig-IV-h5}\textls[100]{Abschnitt II.}\par\medskip
\textbf{Geometria situs.}\par\medskip
\Xplace{orig-IV-s11}\textbf{11.}\par\smallskip
\textls[100]{Allgemeines über die Geometria situs bei \textsc{Gauss}.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Von den Schriften, die \textsc{Gauss} veröffentlicht hat, bezieht sich keine unmittelbar
auf die Geometria situs, und doch hat dieser Gegenstand ihn sein
ganzes Leben hindurch beschäftigt. Aus Gesprächen mit \textsc{Gauss}, die in dessen
letzte Lebensjahre, 1847 bis 1855, fallen, berichtet \textsc{Sartorius} v. \textsc{Waltershausen}:
»Eine ausserordentliche Hoffnung setzte er auf die Ausbildung der
Geometria situs, in der weite, gänzlich unangebaute Felder sich befänden, die
durch unseren gegenwärtigen Kalkül noch so gut wie garnicht beherrscht
werden könnten« (\textsc{Sartorius}, S.~88). Eine ganz ähnliche Äusserung hatte er
aber etwa 50 Jahre früher getan. Am 12. Oktober 1802 schrieb er an \textsc{Olbers}:
».\ .\ .\ auch werde nächstens ein Werk von \textsc{Carnot}, \textit{Géométrie de position}\begingroup\GPbothways{orig-117}\footnote{L. \textsc{Carnot}, \textit{Géométrie de position}, Paris 1803; ins Deutsche übersetzt von H. C. \textsc{Schumacher}, 2 Bände, Altona 1810. Unter Géométrie de position versteht jedoch \textsc{Carnot} etwas anderes als die Geometria situs, nämlich Untersuchungen, die sich auf die Anwendung negativer Zahlen in der Geometrie beziehen. Später hat man vielfach auch die projektive Geometrie als Geometrie der Lage bezeichnet und ihr die Geometrie des Masses gegenübergestellt, was ebenfalls mit der Geometria situs im Sinne von \textsc{Gauss} nichts zu tun hat.}\endgroup{}
herauskommen, worauf ich überaus begierig bin. Dieser bisher fast ganz
brachliegende Gegenstand, über den wir nur einige Fragmente von \textsc{Euler}
und einem von mir sehr hochgeschätzten Geometer \textsc{Vandermonde} haben, muss
ein ganz neues Feld eröffnen und einen ganz eigenen, höchst interessanten
Zweig der erhabenen Grössenlehre bilden« (Br. G.-O. 1, S.~103).
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{378}{IV 47}\ArithmeticHead{47}{R}{GEOMETRIA SITUS.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}In der Tat hatte \textsc{Euler} die Frage behandelt, ob es möglich sei, die
sieben Brücken, die in Königsberg i. Pr. über die Pregelarme führen, hinter
einander und jede nur einmal zu überschreiten\begingroup\GPbothways{orig-118}\footnote{L. \textsc{Euler}, \textit{Solutio problematis ad geometriam situs pertinentis}, Comment. acad. sc. Petrop. 8 (1736), 1741, S.~128 (vorgelegt den 26. August 1735); vgl. den Artikel \textit{Situation} von \textsc{D’Alembert}, \textit{Encyclopédie méthodique}, Abteilung Math., Bd. III, Paris 1789, S.~53.}\endgroup. Er hatte ferner die grundlegende
Beziehung zwischen den Anzahlen der Ecken, Kanten und Seitenflächen
eines konvexen Polyeders entdeckt und bewiesen\begingroup\GPbothways{orig-119}\footnote{L. \textsc{Euler}, \textit{Elementa doctrinae solidorum}, Novi Comment. acad. sc. Petrop. 4 (1752/3), 1758, S.~109 (gelesen Berlin, den 26. Nov. 1750); \textit{Demonstratio nonnullarum proprietatum, quibus solida hedris planis inclusa sunt praedita}, ebenda, S.~140 (vorgelegt den 6. April 1752); vgl. A. L. F. \textsc{Meister}, \textit{Commentatio de solidis geometricis}, Comment. Soc.-sc. Götting. Vol. 7 (1784/85) 1786, Comm. Math. S.~1.}\endgroup. Endlich hatte er
sich mit den Rösselsprüngen auf dem Schachbrett befasst\begingroup\GPbothways{orig-120}\footnote{L. \textsc{Euler}, \textit{Solution d’une question curieuse qui ne paroit soumise à aucune analyse}, Hist. de l’Acad., année 1759, Berlin 1766, Mémoires, S.~310.}\endgroup. An ihn anknüpfend
hatte \textsc{Vandermonde} die mathematische Behandlung des Rösselsprunges gefördert
und sein Verfahren auf die analytische Darstellung von Geweben ausgedehnt\begingroup\GPbothways{orig-121}\footnote{\textsc{Ch. A. Vandermonde}, \textit{Remarques sur les problèmes de situation}, Hist. de l’Acad. année 1771, Paris 1774, S.~566. V. sagt: »\textsc{Leibniz} promit un calcul de situation et mourut sans rien publier. C’est un sujet où tout reste à faire et qui mériterait bien qu’on s’en occupât«. — Zu nennen wären ferner noch die Abhandlungen: N. \textsc{Fergola}, \textit{Nuovo metodo da risolvere alcuni problemi di sito e posizione}, Atti dell’ Acad., Napoli 1787, S.~119; \textit{Nuove ricerche sulle risoluzioni dei problemi di sito}, ebenda, S.~157 und A. N. \textsc{Giordano}, \textit{Nuovo metodo da risolvere alcuni problemi di sito e posizione}, ebenda, S.~139.}\endgroup.
\par
Es seien noch zwei Äusserungen von \textsc{Gauss} angeführt, die aus der Mitte
seiner Lebensbahn überliefert sind.
\par
Am 30. Oktober 1825 berichtet \textsc{Gauss} seinem Freunde \textsc{Schumacher}, dass
er in den Untersuchungen über die allgemeine Lehre von den krummen
Flächen Fortschritte gemacht habe, und sagt: »Man muss den Baum zu allen
seinen Wurzelfäden verfolgen, und manches davon kostet mir wochenlanges
angestrengtes Nachdenken. Vieles davon gehört sogar in die Geometria situs,
ein fast noch ganz unbearbeitetes Feld« (W. VIII, S.~400).
\par
In einer Aufzeichnung im \textit{Handbuch} 19 Be, die vom 22. Januar 1833
datiert ist, heisst es: »Von der Geometria Situs, die \textsc{Leibniz} ahnte, und in
die nur einem paar Geometern (\textsc{Euler} und \textsc{Vandermonde}) einen schwachen
Blick zu tun vergönnt war, wissen und haben wir nach anderthalbhundert
Jahren noch nicht viel mehr wie nichts. Eine Hauptaufgabe aus dem
\Xleaf{orig}{en}{379}{IV 48}\ArithmeticHead{48}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}\textls[100]{Grenzgebiet der Geometria Situs und der Geometria Magnitudinis} wird
die sein, die Umschlingungen zweier geschlossener oder unendlicher Linien
zu zählen« (W. V., S.~605).
\par
Bei den vorstehenden Worten hat \textsc{Gauss} wohl an den Brief gedacht, den
\textsc{Leibniz} am 8. September 1679 an \textsc{Huygens} gerichtet hatte und der damals
von \textsc{Uylenbroek} veröffentlicht worden war\begingroup\GPbothways{orig-122}\footnote{J. \textsc{Uylenbroek}, \textit{Chr. Hugenii aliorumque seculi XVII. virorum celebrium exercitationes mathematicae et philosophicae}, Haag 1833, Heft 1, S.~9; im Heft 2, S.~6 ist der dem Briefe beigelegte Versuch einer geometrischen Charakteristik abgedruckt. Beides findet man wieder in \textsc{Leibniz}ens \textit{Mathematischen Schriften}, herausgegeben von C. J. \textsc{Gerhardt}, 1. Abt., Bd. 2, Berlin 1850, S.~19, 20, ferner in \textsc{Grassmanns} \textit{Gesammelten mathematischen und physikalischen Werken}, Bd. I, Teil 1, Leipzig 1894, S.~417, in den \textit{Oeuvres complètes} von \textsc{Chr. Huygens}, Bd. 8, Haag 1899, S.~216, 219 und endlich bei C. J. \textsc{Gerhardt}, \textit{Der Briefwechsel von Leibniz mit Mathematikern}, Bd. I, Berlin 1899, S.~568, 570.}\endgroup. \textsc{Leibniz} schreibt dort: »Je crois
qu’il nous faut encore une autre Analyse proprement géométrique ou linéaire
qui nous exprime directement \textls[100]{situm}, comme l’Algèbre exprime \textls[100]{magnitudinem}«.
\par
Die Göttinger Gelehrten Anzeigen vom Jahre 1834 enthalten eine ausführliche
Besprechung der \textsc{Uylenbroek}schen Veröffentlichung von M. \textsc{Stern}
(seit 1829 Privatdozent der Mathematik in Göttingen), den der Essay von
\textsc{Leibniz} um so mehr interessiert hatte, »als er sich erinnert, von dem grössten
Mathematiker unserer Zeit einige Ideen über Geometrie gehört zu haben, die
mit einigen hier vorkommenden durchaus übereinstimmen« (S.~1940). Hierzu
ist jedoch zu bemerken, dass \textsc{Leibniz} weniger an die Geometria situs im Sinne
von \textsc{Gauss} [\textit{Zitat von M.~Dehn und P.~Heegaard ausgelassen, IV, S.~48.}]\begingroup\GPbothways{orig-123}\footnote{M. \textsc{Dehn} und P. \textsc{Heegaard}, \textit{Analysis situs}, Encyklopädie der mathematischen Wissenschaften, Bd. III, Teil 1, S.~154.}\endgroup.
\par
Bei der Geometria situs besitzen wir in den wenigen uns erhaltenen Aufzeichnungen
und überlieferten gelegentlichen Äusserungen nur die Spuren
\textls[100]{ausgedehnter} Untersuchungen, die \textsc{Gauss} angestellt hatte. Dies geht auch
daraus hervor, dass er wiederholt geplant hat, darüber etwas durch den Druck
bekannt zu machen. So schreibt \textsc{Möbius} am 2. Februar 1847 an \textsc{Gauss}: »Wie
ich von W. \textsc{Weber} gehört habe, haben Sie schon vor einigen Jahren beabsichtigt,
als Einleitung oder Vorbereitung der Theorie der elektrischen oder
\Xleaf{orig}{en}{380}{IV 49}\ArithmeticHead{49}{R}{GEOMETRIA SITUS.}\setcounter{footnote}{0}\nobreak{}magnetischen Strömungen eine Abhandlung über alle möglichen Umschlingungen
eines Fadens zu schreiben. Steht es nicht zu hoffen, dass diese Abhandlung
bald erscheinen wird? Die Erfüllung dieser Hoffnung würde mir und gewiss
auch vielen Andern sehr erwünscht sein« (Brief im \textsc{Gauss}-Archiv). \textsc{Gauss}
scheint dem Gedanken einer solchen Veröffentlichung näher getreten zu sein,
hat jedoch schliesslich davon Abstand genommen. Dies ergibt sich aus einem
Briefe an \textsc{Möbius} vom 13. August 1849, in dem er diesem zunächst für die
Übersendung einer Abhandlung über die Gestalten der Kurven dritter Ordnung
dankt und ihn auffordert, in entsprechender Weise die gestaltlichen Verhältnisse
der algebraischen Kurven zu untersuchen, die in \textsc{Gaussens} Dissertation
(1799) auftreten, und dann fortfährt: »Anderes damit \textls[100]{Verwandtes} hat
mich vielfach beschäftigt, und ich wollte erst in meiner neulich [16. Juli 1849]
in der Sozietät gehaltenen Vorlesung [\textit{Beiträge zur Theorie der algebraischen
Gleichungen}] die Darstellung der Hauptmomente jener Untersuchung als dritten
Teil bestimmen; aber ich würde zur Ausarbeitung dieser Darstellung einer
viel grösseren Musse bedurft haben, als sie mir zu Gebote gestanden hat«
(W. X\textsubscript{1}, S.~109). Eine Andeutung dieser Absicht ist wohl die Stelle in Art. 3
der \textit{Beiträge}, wo \textsc{Gauss} bemerkt, die von ihm vorzutragende Beweisführung
für den Fnndamentalsatz der Algebra »gehöre im Grunde einem höhern, von
Räumlichem unabhängigen Gebiete der allgemeinen abstrakten Grössenlehre
an, deren Gegenstand die nach der Stetigkeit zusammenhängenden Grössenkombinationen
sind, einem Gebiete, welches zur Zeit noch wenig angebauet ist,
und in welchem man sich auch nicht bewegen kann ohne eine von räumlichen
Bildern entlehnte Sprache« (W. III, S.~79). Vielleicht enthält das Bruchstück
einer Abhandlung über die Konvergenz der Reihen (W. X\textsubscript{1}, S.~407—410)
einen Teil jener Untersuchungen (vgl. S.~55).
\par
Im Folgenden wird zunächst berichtet werden, was sich unmittelbar auf
Grund der nachgelassenen Aufzeichnungen und mittelbar an der Hand von
Veröffentlichungen über andere Gegenstände über die Geometria situs bei
\textsc{Gauss} sagen lässt. Alsdann soll versucht werden, dem Einfluss nachzugehen,
den mündliche Andeutungen von \textsc{Gauss} auf die Entwicklung dieses Zweiges
der Grössenlehre gehabt haben.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{381}{IV 50}\ArithmeticHead{50}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{orig-IV-s12}\textbf{12.}\par\smallskip
\textls[100]{Verknotungen und Verkettungen von Kurven.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Eine der ältesten Aufzeichnungen von \textsc{Gauss}, die uns überhaupt im Nachlass
erhalten sind, ist ein Blatt mit der Jahreszahl 1794. Es trägt die Überschrift:
\textls[100]{A collection of knots} und enthält 13 sauber gezeichnete Ansichten
von Knoten mit daneben geschriebenen englischen Namen; man darf wohl
annehmen, dass es sich um einen Auszug aus einem englischen Buche über
Knoten handelt. Dabei liegen zwei weitere Zettel mit Zeichnungen von
Knoten; der eine ist datiert 1819, der andere stammt wohl aus noch späterer
Zeit, denn \textsc{Gauss} hat darauf vermerkt: »\textsc{Riedl}, \textit{Beiträge zur Theorie des Sehnenwinkels},
Wien 1827«.
\par
Auf die Verknotungen geschlossener Kurven beziehen sich die Bemerkungen,
die aus dem Nachlass W. VIII, S.~271—285 abgedruckt sind. Im Besonderen
hat \textsc{Gauss} in einer aus dem Dezember 1844 stammenden Notiz die zahlreichen
Formen ermittelt, die geschlossene Kurven mit vier Knoten aufweisen können.
\par
Die Verkettung von zwei Kurven im Raume betrifft die schon erwähnte
Bemerkung vom 22. Januar 1833 (W. V, S.~605), in der am Schluss die bekannte
Integralformel für die Anzahl der Umschlingungen mitgeteilt wird.
[\textit{Zitat von M.~Dehn und P.~Heegaard ausgelassen, IV, S.~50.}]\begingroup\GPbothways{orig-124}\footnote{M. \textsc{Dehn} und P. \textsc{Heegaard}, a. a. O., S.~155. Man findet hier auch ausführliche Angaben über die anschliessenden Arbeiten. Hinzuzufügen ist, dass \textsc{Fr. Zöllner}, \textit{Naturwissenschaft und christliche Offenbarung}, Leipzig 1881, S.~100 berichtet, ein gewisser \textsc{Schürlein}, ein Schüler von \textsc{Gauss}, habe sich sehr eingehend und unter stetiger Teilnahme von \textsc{Gauss} mit diesem Gegenstande beschäftigt; leider ist es nicht möglich gewesen, Näheres hierüber zu ermitteln.}\endgroup.
\par
Die Bestimmung der gegenseitigen Lage von Kurven in der Ebene ist
das Mittel, dessen sich \textsc{Gauss} in seiner Dissertation (1799) bei der Herleitung
des Fundamentalsatzes der Algebra bedient hatte\begingroup\GPbothways{orig-125}\footnote{In der Fussnote zum art. 21 der Dissertation sagt \textsc{Gauss} ausdrücklich, Beweise, die sich auf die Geometria situs stützten, seien nicht weniger schlüssig als solche, bei denen man sich der Prinzipien der Geometria magnitudinis bediene.}\endgroup. Noch stärker tritt dieser
Gesichtspunkt bei der neuen Darstellung vom Jahre 1849 hervor: »Ich werde
die Beweisführung in einer der Geometrie der Lage entnommenen Einkleidung
darstellen, weil jene dadurch die grösste Anschaulichkeit und Einfachheit
\Xleaf{orig}{en}{382a}{IV 51a}\ArithmeticHead{51}{R}{GEOMETRIA SITUS.}\setcounter{footnote}{0}\nobreak{}gewinnt« (W. III, S.~79). Es folgt die vorher (S.~49) angeführte Bemerkung
über die nach der Stetigkeit zusammenhängenden Grössenkombinationen. Hierin
liegt jedoch keine Einschränkung, weil [\textit{Zitat von M.~Dehn und P.~Heegaard ausgelassen, IV, S.~51.}]\begingroup\GPbothways{orig-126}\footnote{M. \textsc{Dehn} und P. \textsc{Heegaard}, a. a. O., S.~170.}\endgroup.
\par
Endlich sind noch die Untersuchungen zu nennen, die \textsc{Gauss} über die
möglichen Verteilungsarten der geozentrischen Örter eines Planeten auf dem
Zodiakus angestellt hat (W. VI, S.~106), und die hierbei erwähnten Fälle eines
kettenartigen Ineinandergreifens zweier Planetenbahnen, wie es bei den Asteroiden
mehrfach verwirklicht ist.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{382b}{IV 51b}\ArithmeticHead{51}{R}{GEOMETRIA SITUS.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{orig-IV-s13}\textbf{13.}\par\smallskip
\textsc{Möbius, Listing, Riemann.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Mit der Frage, welchen Einfluss \textsc{Gauss} auf die weitere Entwicklung der
Geometria situs gehabt hat, kommen wir auf ein schwieriges Gebiet, denn
ein solcher Einfluss war im Wesentlichen nur möglich durch mündliche
Äusserungen, von denen manche, wie es scheint, gar erst durch Mittelsleute
an die Stelle gekommen sind, wo sie gewirkt haben; es waren Funken, die
nur da zündeten, wo schlummernde Energien zu wecken waren, und es heisst
daher nicht, hervorragende Männer wie \textsc{Möbius, Listing, Riemann} verkleinern,
wenn man glaubt, \textsc{Gauss} einen gewissen Einfluss auf ihre Entdeckungen zuschreiben
zu müssen.
\par\medskip
\textsc{Möbius} (1790—1868) ist nach Abschluss seiner Leipziger Studien im
Herbst 1813 als Dreiundzwanzigjähriger nach Göttingen gekommen und hat
dort etwa ein Semester lang unter Leitung von \textsc{Gauss} auf der Sternwarte gearbeitet
(Brief von \textsc{Gauss} an \textsc{Olbers} vom 23. April 1814, Br. G.-O. 1, S.~543).
Es war die Zeit, wo man in der Astronomie von einer \textsc{Gauss}schen Schule
sprechen konnte, aus der \textsc{Encke, Gerling, Nicolai, Schumacher, Seeber, Struve,
Wachter} hervorgegangen sind. Dass der junge Sachse damals in nähere Beziehungen
zu \textsc{Gauss} gekommen ist, zeigt der freundschaftliche Ton der Briefe,
\Xleaf{orig}{en}{383}{IV 52}\ArithmeticHead{52}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}die lange Jahre hindurch zwischen ihnen gewechselt worden sind. Es bestand
zwischen \textsc{Gauss} und \textsc{Möbius}, als dieser in Göttingen weilte, jenes Verhältnis,
das \textsc{Gauss} am förderlichsten schien. »Meiner Einsicht nach ist [ein förmlicher
Unterricht] bei solchen Köpfen, die nicht etwa nur eine Masse von Kenntnissen
einsammeln wollen, sondern denen es hauptsächlich daran liegt, ihre
eigenen Kräfte zu üben, sehr unzweckmässig; einen solchen muss man nicht
bei der Hand fassen und zum Ziele führen, sondern nur von Zeit zu Zeit
ihm Winke geben, um sich selbst auf dem kürzesten Wege hinzufinden« (Brief
an \textsc{Schumacher} vom 2. Oktober 1808, Br. G.-Sch. I, S.~6). Wie weit die zahlreichen
Berührungspunkte zwischen den Untersuchungen von \textsc{Möbius} und den
Gedanken von \textsc{Gauss} auf Gespräche oder auch, wie \textsc{Listing} einmal sagt, auf
»hingeworfene Äusserungen« zurückzuführen sind, vielleicht zum Teil in unbewusster
Nachwirkung, entzieht sich unserer Kenntnis. In einem Falle freilich
hat sich \textsc{Möbius} ausdrücklich auf eine mündliche Mitteilung von \textsc{Gauss} bezogen,
nämlich in Aufzeichnungen aus den Jahren 1858 und 1859 über die
Topologie der krummen Flächen und im Besonderen der Polyeder, Aufzeichnungen,
die erst 1886 durch \textsc{Reinhardt} aus dem Nachlass herausgegeben
worden sind\begingroup\GPbothways{orig-127}\footnote{A. F. \textsc{Möbius}, Gesammelte Werke II, Leipzig 1886, S.~518—559. Einen Teil der darin enthaltenen Ergebnisse hat \textsc{Möbius} veröffentlicht: \textit{Theorie der elementaren Verwandtschaft}, Leipziger Berichte 1863, S.~18, Werke II, S.~433; \textit{Über die Bestimmung des Inhalts eines Polyeders}, ebenda 1865, S.~31, Werke II, S.~473.}\endgroup. In dem Abschnitt über Flächen und Polyeder höherer Klasse
[mehrfachen Zusammenhanges] werden auch die Eigenschaften eines Doppelringes
betrachtet, und es heisst: »Man kann sich einen solchen Doppelring
leicht zur Anschauung bringen, wenn man ein Blatt Papier in Form eines
\par\nobreak\noindent
\begin{minipage}[t]{.33\linewidth}
\vspace{0pt}\centering
\begin{tikzpicture}[x=.84cm,y=.84cm,line width=.45pt,
every node/.style={font=\scriptsize,inner sep=1pt}]
\draw (-.35,2.4)--(.35,2.4)--(.37,.85)
 .. controls (.38,.48) and (.61,.30) .. (.95,.30)
 --(2.55,.33)--(2.55,-.35)--(.96,-.37)
 .. controls (.59,-.37) and (.40,-.61) .. (.39,-.97)
 --(.40,-2.45)--(-.31,-2.46)--(-.33,-.99)
 .. controls (-.34,-.61) and (-.54,-.40) .. (-.91,-.40)
 --(-2.35,-.43)--(-2.35,.24)--(-.91,.26)
 .. controls (-.55,.27) and (-.34,.51) .. (-.34,.89)--cycle;
\draw[densely dotted] (-1.08,.26)
 .. controls (-.89,.05) and (-.08,.07) .. (-.07,.87)
 --(-.08,2.4);
\draw[densely dotted] (-1.62,.25)
 .. controls (-1.45,-.13) and (-.05,-.04) .. (-.04,-1.05)
 --(-.03,-2.45);
\draw[densely dotted] (-1.35,.25)
 .. controls (-1.13,-.08) and (-.72,-.06) .. (-.30,-.04)
 --(2.55,.01);
\draw[densely dotted] (-1.90,.25)
 .. controls (-1.89,-.06) and (-2.08,-.05) .. (-2.35,-.04);
\node[anchor=east] at(-.39,2.35){D};
\node[anchor=south] at(-.08,2.43){T};
\node[anchor=west] at(.37,2.35){B};
\node[anchor=south east] at(-.45,.48){E};
\node[anchor=south west] at(.50,.48){A};
\node[anchor=east] at(-2.37,.26){F\('\)};
\node[anchor=east] at(-2.37,-.04){U\('\)};
\node[anchor=east] at(-2.37,-.41){H\('\)};
\node[anchor=south] at(-1.90,.27){S};
\node[anchor=south] at(-1.62,.27){R};
\node[anchor=south] at(-1.35,.27){Q};
\node[anchor=south] at(-1.08,.27){P};
\node[anchor=west] at(2.57,.34){F};
\node[anchor=west] at(2.57,.01){U};
\node[anchor=west] at(2.57,-.35){H};
\node[anchor=north east] at(-.47,-.52){G};
\node[anchor=north west] at(.51,-.52){I};
\node[anchor=east] at(-.34,-2.43){D\('\)};
\node[anchor=north] at(-.03,-2.47){T\('\)};
\node[anchor=west] at(.42,-2.43){B\('\)};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.65\linewidth}
\vspace{0pt}\setlength{\parindent}{1.2em}\noindent
Kreuzes ausschneidet und hierauf die Enden \(FH\)
und \(F'H'\) (siehe die Figur) des einen Paares einander
gegenüberliegender Arme etwa oberhalb der
anfänglichen Ebene des Kreuzes und die Enden
\(BD\) und \(B'D'\) des anderen Paares unterhalb dieser
Ebene mit einander vereinigt. Es besitzt diese
nur von einer Linie \(A\overline{BB'}I\overline{HH'}G\overline{D'D}E\overline{F'F}A\)
begrenzte Fläche noch die merkwürdige Eigenschaft
(nach einer mündlichen Mitteilung von \textsc{Gauss};
\end{minipage}
\Xleaf{orig}{en}{384}{IV 53}\ArithmeticHead{53}{R}{GEOMETRIA SITUS.}\setcounter{footnote}{0}\nobreak{}wodurch G. zur Betrachtung der Fläche geführt worden ist, ist mir unbekannt),
dass man von irgend vier auf ihrem Perimeter auf einander folgenden
Punkten \(P, Q, R, S\) den ersten mit dem dritten und den zweiten mit dem
vierten durch zwei Linien \(P\overline{TT'}R\) und \(Q\overline{UU'}S\) verbinden kann, welche in
der Fläche selbst liegen und dennoch einander nicht schneiden, — wie dies
doch immer geschehen würde, wenn die Fläche eine Grundform der ersten
Klasse [einfach zusammenhängend] wäre« (S.~541).
\par
Als die Fürstlich \textsc{Jablonowski}sche Gesellschaft der Wissenschaften zu
Leipzig im Jahre 1844 die Preisaufgabe gestellt und, nachdem keine Lösung
eingelaufen war, 1845 wiederholt hatte: »Es soll nach den vorhandenen Bruchstücken
die von \textsc{Leibniz} geplante geometrische Charakteristik wiederhergestellt
und weiter ausgebildet werden«, hat \textsc{Möbius Grassmann} darauf hingewiesen,
und dessen Abhandlung: \textit{Geometrische Analyse} hat am 1. Juli 1846 auf den
eingehend begründeten Antrag von \textsc{Drobisch} und \textsc{Möbius} den Preis erhalten\begingroup\GPbothways{orig-128}\footnote{Vgl. \textit{Grassmanns Leben} von F. \textsc{Engel}, \textsc{Grassmanns} Werke III, Teil 2, Leipzig 1911, S.~108—118. Die Abhandlung ist abgedruckt in den Werken Bd. I, Teil 1, S.~321—399.}\endgroup.
\textsc{Möbius} hat am 2. Februar 1847 einen Abdruck der Preisarbeit an \textsc{Gauss} gesandt\begingroup\GPbothways{orig-129}\footnote{\textsc{Grassmanns} Werke III, Teil 2, S.~117.}\endgroup,
sicherlich in der Annahme, dass dieser an dem Gegenstande Anteil
nehme.
\par
Weiteres über Beziehungen zwischen Gedanken von \textsc{Gauss} und von \textsc{Möbius}
findet man im vierten Abschnitt dieses Aufsatzes.
\par\medskip
\textsc{Listing} (1806—1882) hatte in Göttingen Mathematik und Naturwissenschaften
studiert und war dort 1834 unter dem Dekanat von \textsc{Gauss} mit einer
Abhandlung über die Flächen zweiter Ordnung promoviert worden. Noch in
demselben Jahre schloss er sich \textsc{Sartorius} v. \textsc{Waltershausen} auf einer Reise
nach Sizilien an und wurde sein Gehilfe bei den geologischen Untersuchungen
am Aetna. Nach Deutschland zurückgekehrt ist er seit 1837 als Lehrer der
Maschinenkunde am Polytechnikum zu Hannover und seit 1839 als Professor
der Physik an der Universität Göttingen tätig gewesen.
\par
Der Nachlass \textsc{Listings}\begingroup\GPbothways{orig-130}\footnote{Die betreffenden Aufzeichnungen besitzt teils die Universitätsbibliothek in Göttingen, teils der Verfasser dieses Aufsatzes.}\endgroup{} zeigt, dass er sich schon früh mit dem »Knotenwesen«
und seinen Beziehungen zur Praxis der Seeleute und der Pioniere
\Xleaf{orig}{en}{385}{IV 54}\ArithmeticHead{54}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}befasst hat. In einem Briefe an einen gewissen \textsc{Müller} in Göttingen, datiert
Catania, den 1. April 1836, schreibt er: »Die erste Idee, mich in der Sache
[der Geometria situs] zu versuchen, ist mir durch allerlei Vorkommnisse bei
den praktischen Arbeiten auf der Sternwarte in Göttingen und durch hingeworfene
Äusserungen von \textsc{Gauss} beigekommen«. Dass \textsc{Gauss} in den Vorlesungen
über praktische Astronomie die Geometria situs berührt hat, bezeugt
die \textit{Theorie des Vortrags von Lehren, die Raumverhältnisse betreffen}, W. VIII,
S.~196—199.
\par
In demselben Sinne schreibt \textsc{Listing} in einer 1856 verfassten kurzen
Lebensbeschreibung: »Einen andern Gegenstand meiner Beschäftigung bildet
seit langer Zeit die Untersuchung der modalen (nichtquantitativen) Raumverhältnisse,
zu der schon \textsc{Leibniz} die Idee gefasst hatte. Ich habe zu dieser
fast noch ganz unausgebauten quasi-mathematischen Disziplin, zum Teil durch
\textsc{Gauss} aufgemuntert, in den \textit{Vorstudien zur Topologie}, Göttingen 1847, einen
ersten Versuch veröffentlicht, dem ich künftig noch andere hoffe folgen lassen
zu können«.
\par
Nach seinen Aufzeichnungen hat \textsc{Listing} schon während des Aufenthalts
in Italien, seit 1835, begonnen, sich mit der \textls[100]{Topologie} zu beschäftigen; so
wollte er die Lehre von den »qualitativen Gesetzen der örtlichen Verhältnisse«
genannt wissen, weil der Name Geometrie der Lage schon in anderer Bedeutung
verwendet werde. Der lange Brief an \textsc{Müller} vom 1. April 1836
beweist, dass er bereits damals im Wesentlichen zu den Ergebnissen gelangt
war, die er 1847 in der Zeitschrift »Göttinger Studien« als Abhandlung und
dann 1848 als besondere Schrift veröffentlicht hat. Dass er im Jahre 1845
seine Beschäftigung mit der Topologie wieder aufnahm und nunmehr zu einem
ersten Abschluss kam, ist wohl auf eine Anregung von \textsc{Gauss} zurückzuführen,
denn in den tagebuchartigen Notizen, den »Diarien«, die \textsc{Listing} geführt hat,
ist unter dem 2. Januar 1845 verzeichnet; »Bei \textsc{Gauss}, Geometria situs«.
\par
Mit dem Jahre 1858 beginnt eine neue Reihe topologischer Untersuchungen,
die zu der grossen, 1862 erschienenen Abhandlung über den \textit{Census räumlicher
Complexe} geführt haben. Das Ziel \textsc{Listings} war, dem \textsc{Euler}schen Satze über
die Beziehung zwischen den Anzahlen der Ecken, Kanten und Flächen eines
Vielflachs, der nur unter einschränkenden Voraussetzungen richtig ist, eine
allgemein gültige Form zu geben. Merkwürdigerweise hat in demselben
\Xleaf{orig}{en}{386}{IV 55}\ArithmeticHead{55}{R}{GEOMETRIA SITUS.}\setcounter{footnote}{0}\nobreak{}Jahre 1858 auch \textsc{Möbius} begonnen, sich mit der Geometria situs der Polyeder
zu beschäftigen\begingroup\GPbothways{orig-131}\footnote{Vgl. die Bemerkung \textsc{Reinhardts}, \textsc{Möbius} Werke II, S.~519.}\endgroup, und beide, \textsc{Listing} und \textsc{Möbius}, sind fast gleichzeitig und
unabhängig von einander zur Entdeckung der einseitigen Flächen gelangt\begingroup\GPbothways{orig-132}\footnote{Vgl. P. \textsc{Stäckel}, \textit{Die Entdeckung der einseitigen Flächen}, Math. Annalen, Bd. 52, 1899, S.~598.}\endgroup.
\par
Den Schlüssel zur Verallgemeinerung des \textsc{Euler}schen Satzes bildet der
Begriff des \textls[100]{Zusammenhangs} oder, wie \textsc{Listing} mit einem nicht üblich gewordenen
Worte sagt, der Cyklose, die einem irgendwie berandeten Flächenstücke
zukommt. Dass \textsc{Gauss} den Begriff des Zusammenhanges und seine
Bedeutung für die Lehre von den Funktionen einer komplexen Veränderlichen
erkannt hat, zeigt das aus dem Nachlass herausgegebene Bruchstück über die
Konvergenz der Entwicklungen periodischer Funktionen (W. X\textsubscript{1}, S.~410—412),
das um das Jahr 1850 entstanden ist. Auch die bereits erwähnte mündliche
Mitteilung an \textsc{Möbius} über den Doppelring und die darauf liegenden Kurven
gehört hierher. Ob \textsc{Listing} durch Äusserungen von \textsc{Gauss} auch zur Fortsetzung
seiner Untersuchungen über die Topologie angeregt worden ist, muss
dahingestellt bleiben. Ebenso ist das Verhältnis, in dem die Arbeiten von
\textsc{Riemann} über die Analysis situs\begingroup\GPbothways{orig-133}\footnote{B. \textsc{Riemann}, \textit{Grundlagen für eine allgemeine Theorie der Functionen einer veränderlichen complexen Grösse}, Dissertation, Göttingen 1851, art. 6; Werke, 1. Aufl., S.~9—12; \textit{Theorie der Abelschen Functionen}, zweiter Abschnitt, \textsc{Crelles} Journal, Bd. 54, 1857, Werke, 1. Aufl., S.~84—89.}\endgroup{} zu den topologischen Untersuchungen von
\textsc{Listing} stehen, noch ungeklärt.
\par
Während bei \textsc{Möbius} und \textsc{Listing} eigene Zeugnisse vorliegen, dass sie
durch \textsc{Gauss} zur Beschäftigung mit der Geometria situs angeregt worden seien,
obwohl nicht festgestellt werden kann, in welchem Umfange das geschehen
sein mag, sind wir bei \textsc{Riemann} (1826—1866) lediglich auf Vermutungen angewiesen.
Ein unmittelbarer Verkehr mit \textsc{Gauss} kommt kaum in Betracht,
wohl aber darf man an eine Vermittlung \textsc{Gauss}scher Gedanken durch A. \textsc{Ritter}
(1826—1908) und W. \textsc{Weber} (1804—1891) denken. \textsc{Ritter} hat während
seiner Göttinger Studienzeit, 1850 bis 1853, in engen Beziehungen zu \textsc{Riemann}
gestanden, die sich später fortsetzten; es ist anzunehmen, dass \textsc{Riemann}
durch ihn Kenntnis erhalten hat zum Beispiel von den Ausführungen, die
\textsc{Gauss} in der Vorlesung über die Methode der kleinsten Quadrate im Wintersemester
1850/51 über \(n\)-dimensionale Mannigfaltigkeiten gemacht hat (W. X\textsubscript{1},
\Xleaf{orig}{en}{387a}{IV 56a}\ArithmeticHead{56}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}S.~473—482). Mit \textsc{Weber} aber stand \textsc{Riemann} seit 1850 als Teilnehmer, seit
1853 als Assistent an dessen mathematisch-physikalischem Seminar in engem
Verkehr\begingroup\GPbothways{orig-134}\footnote{Vgl. die Bemerkungen \textsc{Dedekinds} in \textsc{Riemanns} Lebenslauf, Werke, 1. Aufl., S.~512—515.}\endgroup, und wir haben aus dem Briefe von \textsc{Möbius} an \textsc{Gauss} vom 2. Februar
1847 erfahren, dass dieser mit \textsc{Weber} über die Umschlingungen zweier
Kurven im Raume gesprochen hatte. Wie dem aber auch sei, so gibt es
kein Anzeichen, dass \textsc{Gauss} den Begriff der mehrblättrigen Fläche, die zur
Darstellung des Verlaufs einer mehrdeutigen Funktion einer komplexen Veränderlichen
dient, gekannt habe, und hier liegt also sicher eine durchaus ursprüngliche
Schöpfung \textsc{Riemanns} vor.
\par\medskip\centerline{\rule{.2\linewidth}{.35pt}}
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{387b}{IV 56b}\ArithmeticHead{56}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{orig-IV-h6}\textls[100]{Abschnitt III.}\par\medskip
\textbf{Die komplexen Grössen in ihrer Beziehung zur Geometrie.}\par\medskip
\Xplace{orig-IV-s14}\textbf{14.}\par\smallskip
\textls[100]{Kreisteilung.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Die »Darstellung der imaginären Grössen in den Relationen der Punkte
in plano« (Brief an \textsc{Drobisch} vom 14. August 1834, W. X\textsubscript{1}, S.~106) hat nicht
nur für die arithmetischen und funktionentheoretischen, sondern auch für die
geometrischen Untersuchungen von \textsc{Gauss} eine so grosse Bedeutung, dass den
Beziehungen der komplexen Grössen zur Raumlehre ein besonderer Abschnitt
dieses Aufsatzes gewidmet werden soll; in ihm sollen die Ausführungen, die
in den Aufsätzen über \textsc{Gauss}’ Arbeiten zur Zahlentheorie, Funktionentheorie
und Algebra enthalten sind, wieder aufgenommen und ergänzt werden.
\par
Schon sehr früh hat \textsc{Gauss} versucht, um einen von ihm gern gebrauchten
Ausdruck anzuwenden, in die \textls[100]{Metaphysik} der imaginären Grössen einzudringen.
In der Selbstanzeige der zweiten Abhandlung \textit{über die biquadratischen Reste}
vom Jahre 1831 sagt er, dass er »diesen hochwichtigen Teil der Mathematik
seit vielen Jahren betrachtet habe« (W. II, S.~175), und in dem Briefe an
\textsc{Drobisch} vom 14. August 1834 freut er sich, dass dieser »auf seine schon fast
\Xleaf{orig}{en}{388}{IV 57}\ArithmeticHead{57}{R}{DIE KOMPLEXEN GRÖSSEN IN IHRER BEZIEHUNG ZUR GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}seit 40 Jahren gehegten Grundansichten über die imaginären Grössen eingegangen
sei« (W. X\textsubscript{1}, S.~106). Als solche Grundansichten wird man wohl
erstens die Erkenntnis zu bezeichnen haben, dass »den komplexen Grössen
das völlig gleiche Bürgerrecht mit den reellen Grössen eingeräumt werden
müsse« (W. II, S.~171), und zweitens, dass diese Grössen »ebenso gut wie die
negativen ihre reale gegenständliche Bedeutung haben« (W. X\textsubscript{1}, S.~405), die
sich in ihrer »Versinnlichung durch die Punkte einer unbegrenzten Ebene«
(W. X\textsubscript{1}, S.~407) kund gibt.
\par
Wird man durch die vorstehenden Angaben von \textsc{Gauss} etwa auf die
Jahre 1795 und 1796 zurückgeführt, so kann als Bestätigung eine Stelle der
\textit{Disquisitiones arithmeticae} dienen, und zwar aus dem dritten Abschnitt, der nach
\textsc{Bachmann} (W. X\textsubscript{2}, Abh. 1, S.~6) im Wesentlichen bereits 1796 entstanden und
1797 niedergeschrieben worden ist (der Druck der \textit{Disquisitiones} begann im
April 1798 und hat mit verschiedenen Unterbrechungen bis 1801 gedauert).
Dort sagt \textsc{Gauss}, er wolle auf die Lehre von den imaginären Indizes, zu denen
man bei Moduln ohne primitive Wurzeln seine Zuflucht nehmen muss, bei
einer anderen Gelegenheit eingehen, »wenn wir es vielleicht unternehmen
werden, die Lehre von den imaginären Grössen, die wenigstens nach unserem
Urteil bis jetzt von Niemandem auf klare Begriffe zurückgeführt ist, ausführlicher
zu behandeln« (W I, S.~71).
\par
Im \textit{Tagebuch}, das mit dem März 1796 beginnt, findet sich keine Aufzeichnung,
die man mit einer solchen Absicht in Verbindung bringen könnte.
Wohl aber zeigt gerade die erste Eintragung, dass \textsc{Gauss} in der vorhergehenden
Zeit mit imaginären Grössen zu tun gehabt hatte, denn er verkündet
hier, dass er die geometrische Siebzehnteilung des Kreisumfanges entdeckt
habe, das heisst, wie wir aus dem Briefe an \textsc{Gerling} vom 6. Januar
1819 (W. X\textsubscript{1}, S.~125) wissen, die Auflösung der zugehörigen Kreisteilungsgleichung
mittels wiederholter Ausziehung von Quadratwurzeln, und zwar hatte
\textsc{Gauss}, nach den Angaben in demselben Briefe, schon während seines ersten
Semesters in Göttingen, das Oktober 1795 begann, die Kreisteilungsgleichungen
für einen beliebigen Primzahlgrad untersucht.
\par
Dass die Teilung des Kreisumfanges in \(n\) gleiche Stücke mittels imaginärer
Grössen auf die Lösung der Gleichung \(x^n-1=0\) zurückgeführt werden
\Xleaf{orig}{en}{389}{IV 58}\ArithmeticHead{58}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}kann, ist eine Einsicht, die man \textsc{Cotes}\begingroup\GPbothways{orig-135}\footnote{R. \textsc{Cotes}, \textit{Harmonia mensurarum, sive analysis et synthesis per rationum et angulorum mensuras promota}, Cambridge 1722.}\endgroup{} und \textsc{Moivre}\begingroup\GPbothways{orig-136}\footnote{A. \textsc{de Moivre}, \textit{Miscellanea analytica}, London 1730.}\endgroup{} verdankt, die aber
erst durch \textsc{Euler} geklärt und sichergestellt worden ist\begingroup\GPbothways{orig-137}\footnote{L. \textsc{Euler}, \textit{Introductio in analysin}, Lausanne und Genf 1748, siehe besonders t. I, cap. 8: \textit{De quantitatibus transcendentibus ex circulo ortis}.}\endgroup. Später hat sich
\textsc{Vandermonde} mit der Auflösung solcher Gleichungen mittels Wurzelziehens
befasst. Es ist sehr wahrscheinlich, dass \textsc{Gauss} bei der Abfassung der \textit{Disquisitiones
arithmeticae} dessen Abhandlung gekannt hat, denn in dem Briefe an
\textsc{Olbers} vom 12. Oktober 1802 sagt er, dass wir über die Geometria situs »nur
einige Fragmente von \textsc{Euler} und einem von mir sehr hochgeschätzten Geometer
\textsc{Vandermonde} haben« (Br. G.-O., 1, S.~103). Die Abhandlung über
Geometria situs steht aber in demselben Bande der Pariser Denkschriften für
das Jahr 1771 wie die Abhandlung über die Auflösung der algebraischen
Gleichungen\begingroup\GPbothways{orig-138}\footnote{\textsc{Ch. A. Vandermonde}, \textit{Remarques sur les problèmes de situation}, Histoire de l’Acad., année 1771, Paris 1774, Mémoires, S.~566; \textit{Sur la résolution des équations}; ebenda, S.~365; die letztere Abhandlung ist in deutscher Sprache herausgegeben von C. \textsc{Itzigsohn}, \textsc{Vandermonde}, \textit{Abhandlungen aus der reinen Mathematik}, Berlin 1887. Auf S.~375 behauptet \textsc{Vandermonde}, die Gleichung \(x^n-1=0\) sei für jeden Grad \(n\) durch Wurzelziehen lösbar und führt die Rechnungen für einige Fälle durch, im Besonderen für \(n=11\). Für die Exponenten \(n\leqq10\) hatte schon \textsc{Euler}, \textit{De extractione radicum ex quantitatibus irrationalibus}, Comment. acad. sc. Petrop. 13 (1741/3) 1751, § 39 bis 48, Opera omnia, ser. I, vol. 6, S.~31, die Wurzeln mittels blosser Wurzelziehungen dargestellt; dagegen, meint er, führe der Fall \(n=11\) auf eine Gleichung fünften Grades, deren Lösung noch verborgen sei.}\endgroup.
\par
Nachdem \textsc{Gauss} im Art. 337 der \textit{Disquisitiones arithmeticae} (W. I, S.~414)
bemerkt hat, die trigonometrischen Funktionen der Bögen
\[
2k\pi/n\qquad(k=0,1,2,\mathord{.}\mathord{.}\mathord{.},n-1)
\]
\noindent seien die Wurzeln von Gleichungen \(n\)-ten Grades, fährt er fort: »Jedoch ist
keine dieser Gleichungen so leicht zu behandeln und für unseren Zweck so
geeignet, wie diese: \(x^n-1=0\), deren Wurzeln bekanntlich mit den Wurzeln
jener aufs engste verbunden sind. Wenn man nämlich der Kürze halber \(i\)
für die imaginäre Grösse \(\surd{-1}\) schreibt, so werden die Wurzeln der Gleichung
\(x^n-1=0\) durch
\[
\cos 2k\pi/n+i\sin 2k\pi/n
\]
\noindent dargestellt, wo für \(k\) alle Zahlen \(0,1,2,\mathord{.}\mathord{.}\mathord{.},n-1\) zu nehmen sind«.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{390}{IV 59}\ArithmeticHead{59}{R}{DIE KOMPLEXEN GRÖSSEN IN IHRER BEZIEHUNG ZUR GEOMETRIE.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Auf diese Art werden den Eckpunkten des regelmässigen \(n\)-Ecks, das
dem Kreise vom Halbmesser Eins eingeschrieben ist, die soeben angegebenen
komplexen Grössen zugeordnet. Die dabei auftretenden Grössen \(\cos 2k\pi/n\)
und \(\sin 2k\pi/n\) sind die rechtwinkligen kartesischen Koordinaten der betreffenden
Eckpunkte, wenn der Mittelpunkt des Kreises zum Anfangspunkt
gewählt und die Abszissenachse durch den Eckpunkt gelegt wird, für den
\(k=0\) ist. Mithin gelangt man in diesem Falle ganz unmittelbar zu der
\textsc{Gauss}schen Versinnlichung der komplexen Grössen durch die Punkte einer
Ebene.
\par
Dass die Betrachtung der Eckpunkte des \(n\)-Ecks \textsc{Gauss} geläufig war,
zeigt auch die Ausdrucksweise, ganze Zahlen seien »kongruent modulo \(n\)«,
wenn sie sich um Vielfache einer ganzen Zahl \(n\) unterscheiden: beim Durchlaufen
des Kreisumfangs entsprechen nämlich den Werten von \(k\), die mod. \(n\)
kongruent sind, dieselben Eckpunkte des \(n\)-Ecks, und so hat die Bezeichnung
»kongruent« ihre gute geometrische Bedeutung.
\par
Ob die geometrische Versinnlichung der komplexen Grössen den Untersuchungen
über die Kreisteilung entsprungen ist, lässt sich freilich nicht mit
Sicherheit entscheiden. Man könnte dagegen einwenden, dass auch bei \textsc{Euler}
Grössen der Form \(\cos\varphi+i\sin\varphi\) an mehr als einer Stelle in einer Weise auftreten,
die ihre geometrische Bedeutung nahe zu legen scheint, ohne dass es
dazu gekommen ist, und die Hauptsache liegt in dem Entschluss, die imaginären
Grössen als den reellen gleichberechtigt anzuerkennen. Vielleicht hat
\textsc{Gauss} diese Anerkennung durch die bereits erwähnte Einführung des Zeichens
\(i\) im art. 337 der \textit{Disq. arith.} andeuten wollen\begingroup\GPbothways{orig-139}\footnote{Das Zeichen \(i\) für \(\surd{-1}\) findet sich \textls[100]{gelegentlich} schon bei \textsc{Euler}, nämlich in der am 5. Mai 1777 der Petersburger Akademie vorgelegten Abhandlung: \textit{De formulis differentialibus angularibus maxime irrationalibus, quas tamen per logarithmos et arcus circulares integrare licet}, die 1794 aus dem Nachlass im vierten Bande der \textit{Institutiones calculi integralis} abgedruckt ist, ed. tertia, Petersburg 1845, S.~184. \textsc{Gauss} hat das Zeichen \(i\) seit dem Jahre 1801 beständig angewandt und seinem Beispiel sind die Mathematiker gefolgt.}\endgroup. Dass er sich in den Disquisitiones
wie in der Dissertation (1799) mit Andeutungen begnügte, ist wohl
teils aus seiner Scheu, strittige Dinge zu berühren, teils aus dem Umstande
zu erklären, dass er selbst, wenn auch seine »Grundansicht« feststand, die neue
Lehre noch nicht für reif hielt. In der Tat ist er erst nach einer langen
und harten Arbeit zu einer ihn befriedigenden Auffassung der imaginären
\Xleaf{orig}{en}{391a}{IV 60a}\ArithmeticHead{60}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}Grössen gelangt. So schreibt er am 11. Dezember 1825 an \textsc{Hansen}, seine
Untersuchungen über die allgemeine Lehre von den krummen Flächen griffen
tief ein in die Metaphysik der Raumlehre, »und nur mit Mühe kann ich mich
von solchen daraus entspringenden Folgen, wie z. B. die wahre Metaphysik
der imaginären Grössen ist, losreissen. Der wahre Sinn des \(\surd{-1}\) steht mir
dabei mit grosser Lebendigkeit vor der Seele, aber es wird schwer sein, ihn
in Worte zu fassen, die immer nur ein vages, in der Luft schwebendes Bild
geben können« (Brief im \textsc{Gauss}-Archiv). In einer wahrscheinlich im Anschluss
an diesen Brief niedergeschriebenen Aufzeichnung \textit{Fragen zur Metaphysik der
Mathematik} (W. X\textsubscript{1}, S.~396) hat er versucht, seine Gedanken auszugestalten,
und man erkennt hier die Anfänge der Darstellung, die er in der Selbstanzeige
vom Jahre 1831 gegeben hat.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{391b}{IV 60b}\ArithmeticHead{60}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{orig-IV-s15}\textbf{15.}\par\smallskip
\textls[100]{Elliptische, im besonderen lemniskatische Funktionen.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Ein zweiter Anlass, sich mit den imaginären Grössen zu beschäftigen,
eröffnete sich für \textsc{Gauss} in der doppelten Periodizität der lemniskatischen
Funktionen. Im Januar 1797 hat er diese Funktionen zu betrachten begonnen
(T. Nr. 51) und ist spätestens im März zur Entdeckung der zweiten,
imaginären Periode gelangt. Somit ergab sich »die Notwendigkeit, das Gebiet
einer veränderlichen Grösse dadurch zu erweitern, dass dieser Grösse auch
komplexe Werte beigelegt werden« (\textsc{Schlesinger}, S.~12). Die darin liegenden
Schwierigkeiten kamen sogleich zum Vorschein, als \textsc{Gauss}, die lemniskatischen
Funktionen mit dem arithmetisch-geometrischen Mittel verknüpfend, Ende
1797 zu dem allgemeinen elliptischen Integral erster Gattung überging. Die
Realitätsverhältnisse der Perioden sind ihm erst allmählich klar geworden.
Bezeichnend hierfür ist eine Aufzeichnung, die, wie es scheint, aus dem Anfang
des Jahres 1800 stammt: »Der Radikalfehler, woran meine bisherigen
Bestrebungen, den Geist der \raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{usage-391b}{}\zlabel{usage-391b}}\hyperlink{gl-term-3}{elliptischen Funktion} zu verkörpern, gescheitert
sind, scheint der zu sein, dass ich dem Integral
\[
\int\frac{d\varphi}{\surd(1-e^2\sin\varphi^2)}
\]
\noindent die Bedeutung als Ausdruck eines endlichen Teils der Kugelfläche habe unterlegen
wollen, während es wahrscheinlich nur einen unendlich schmalen
\Xleaf{orig}{en}{392}{IV 61}\ArithmeticHead{61}{R}{DIE KOMPLEXEN GRÖSSEN IN IHRER BEZIEHUNG ZUR GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}Kugelsektor ausdrückt« (W. X\textsubscript{1}, S.~546). Offenbar bedeutet, wie \textsc{Schlesinger} dazu
bemerkt, Kugelfläche den Ort der komplexen Veränderlichen, der endliche
Teil, dessen Ausdruck das Integral sein sollte, das Bild des Periodenparallelogramms,
während man zu einem unendlich schmalen Kugelsektor gelangen
würde, wenn das Verhältnis der Perioden reell ausfiele; vgl. Werke X\textsubscript{1}, S.~515.
\par
In das Jahr 1800 fallen auch Untersuchungen über das \raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{usage-392}{}\zlabel{usage-392}}\hyperlink{gl-term-2}{arithmetisch-geometrische
Mittel} (T. Nr. 109). \textsc{Gauss} hat damals die wesentlichen Eigenschaften
der elliptischen Modulfunktion aufgefunden; das aber war nur möglich,
wenn er den Bereich der Veränderlichen auf das komplexe Gebiet ausdehnte.
Man wird daher behaupten dürfen, dass die Auffassungen, die er in
dem Briefe an \textsc{Bessel} vom 18. Dezember 1811 (W. VIII, S.~90, X\textsubscript{1}, S.~366)
ausgesprochen hat, bis in die Zeit um 1800 zurückreichen. Er verlangt hier,
dass man bei der Einführung einer neuen Funktion in die Analysis erkläre,
ob man sich auf reelle Werte der Veränderlichen beschränke oder seinem
Grundsatze beitrete, »dass man in dem Reiche der Grössen die imaginären
\(a+ib\) als gleiche Rechte mit den reellen geniessend ansehen müsse«. Es
folgen Auseinandersetzungen über den Sinn des Integrals bei Funktionen
einer komplexen Veränderlichen, Dabei, sagt \textsc{Gauss}, man könne »das \textls[100]{ganze}
Reich \textls[100]{aller} Grössen, reeller und imaginärer Grössen, sich durch eine unendliche
Ebene sinnlich machen, worin jeder Punkt, durch Abszisse \(=a\), Ordinate
\(=b\) bestimmt, die Grösse \(a+ib\) gleichsam repräsentiert«. Dies ist die
erste uns bekannte Stelle, wo er die geometrische Versinnlichung der komplexen
Grössen schriftlich festgelegt hat.
\par
In dem Entwurf einer Abhandlung über die Konvergenz der Reihen, der
aus der Zeit um das Jahr 1851 stammt, hat \textsc{Gauss} seine Ansichten folgendermassen
zusammengefasst: »Die vollständige Erkenntnis der Natur einer analytischen
Funktion muss auch die Einsicht in ihr Verhalten bei den imaginären
Werten des Arguments in sich schliessen, und oft ist sogar letztere unentbehrlich
zu einer richtigen Beurteilung der Gebahrung der Funktionen im
Gebiete der reellen Argumente. Unerlässlich ist es daher auch, dass die ursprüngliche
Festsetzung des Begriffes der Funktion sich mit gleicher Bündigkeit
über das \textls[100]{ganze} Grössengebiet erstrecke, welches die reellen und die
imaginären Grössen unter dem gemeinschaftlichen Namen der komplexen
Grössen in sich begreift« (W. X\textsubscript{1}, S.~405).
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{393a}{IV 62a}\ArithmeticHead{62}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}In einem zweiten Entwurfe hat \textsc{Gauss} seine Ansichten genauer darzulegen
begonnen (W. X\textsubscript{1}, S.~407—416). Wir werden darauf in Nr. 19 eingehen und
fahren fort in der Schilderung der Frühzeit.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{393b}{IV 62b}\ArithmeticHead{62}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{orig-IV-s16}\textbf{16.}\par\smallskip
\textls[100]{Existenz der Wurzeln algebraischer Gleichungen.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Das Jahr 1797 brachte nicht nur die Entdeckungen über die lemniskatischen
Funktionen, damals ist auch der Beweis für die Existenz der Wurzeln
algebraischer Gleichungen entstanden, den \textsc{Gauss} in der Dissertation 1799
veröffentlicht hat (T. Nr. 80). Allerdings hat er es dort vermieden, imaginäre
Grössen zu benutzen. Schon im Titel hat er den zu beweisenden Satz in
der Form ausgesprochen, jede algebraische rationale ganze Funktion einer
Veränderlichen [mit reellen Koeffizienten] könne in reelle Faktoren ersten
oder zweiten Grades zerlegt werden, und im Art. 3 äussert er sich über die
imaginären Grössen in sehr vorsichtiger und zurückhaltender Weise. »Sollen
die imaginären Grössen überhaupt in der Analysis beibehalten werden, was
aus mehreren Gründen, die freilich hinreichend sichergestellt werden müssen,
richtiger scheint, als sie zu verwerfen, dann müssen sie notwendig für ebenso
möglich gelten wie die reellen . . . . Doch will ich mir die Rechtfertigung
der imaginären Grössen sowie eine eingehende Auseinandersetzung dieses ganzen
Gegenstandes für eine andere Gelegenheit vorbehalten« (W. III, S.~6).
\par
Dass \textsc{Gauss} damals schon im Besitze der geometrischen Versinnlichung
war, zeigt der Art. 16 (W. III, S.~22), denn die ganze Betrachtung läuft
darauf hinaus, dass die Funktion \(f(x+iy)\) in den reellen und den rein imaginären
Teil zerlegt wird und die Kurven in der \(xy\)-Ebene untersucht werden,
in denen je einer der beiden Teile verschwindet. Das sind die Spuren, die,
wie \textsc{Gauss} in der Selbstanzeige vom Jahre 1831 bemerkt hat, der aufmerksame
Leser in der Dissertation wiederfinden wird (W. II, S.~175). Hierzu ist freilich
zu bemerken, dass diese Andeutungen an und für sich nicht dazu ausreichen
würden, um den Schluss zu rechtfertigen, dass \textsc{Gauss} damals die geometrische
Versinnlichung der imaginären Grössen besessen habe, denn auch
\textsc{d’Alembert} hat in seinem Beweise für die Wurzelexistenz\begingroup\GPbothways{orig-140}\footnote{J. \textsc{d’Alembert}, \textit{Recherches sur le calcul intégral}, 1. partie, Histoire de l’Acad. Année 1746, Berlin 1748, Mémoires, S.~182—191; vgl. P. \textsc{Stäckel}, \textit{Integration durch imaginäres Gebiet}, Bibliotheca math. (3) 1 (1900), S.~124.}\endgroup, den \textsc{Gauss} im
\Xleaf{orig}{en}{394a}{IV 63a}\ArithmeticHead{63}{R}{DIE KOMPLEXEN GRÖSSEN IN IHRER BEZIEHUNG ZUR GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}Art. 5 wiedergibt und im Art. 6 beurteilt (W. III, S.~7—11), dasselbe Verfahren
benutzt, ohne dass ihm doch deshalb die geometrische Versinnlichung
der komplexen Grössen zuzuschreiben wäre.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{394b}{IV 63b}\ArithmeticHead{63}{R}{DIE KOMPLEXEN GRÖSSEN IN IHRER BEZIEHUNG ZUR GEOMETRIE.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{orig-IV-s17}\textbf{17.}\par\smallskip
\textls[100]{Biquadratische Reste.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Als \textsc{Gauss} im Jahre 1805 von den quadratischen Resten zu den kubischen
und biquadratischen fortschritt, fand er sogleich durch Induktion eine Reihe
einfacher Lehrsätze, die mit den für die quadratischen Reste gefundenen Ergebnissen
überraschende Ähnlichkeit hatten, jedoch ist es ihm erst nach vielen,
durch eine Reihe von Jahren fortgesetzten Versuchen gelungen, befriedigende
Beweise dafür aufzufinden. Zu diesem Zwecke musste er neue Wege einschlagen,
nämlich »das Feld der höhern Arithmetik, welches man sonst nur
auf die reellen ganzen Zahlen ausdehnte, auch über die imaginären erstrecken
und diesen das völlig gleiche Bürgerrecht mit jenen einräumen« (W. II, S.~171).
Wie es scheint ist diese »erlösende Eingebung« in das Jahr 1807 zu setzen
(\textsc{Bachmann}, W. X\textsubscript{2}, Abh. 1, S.~55). Vollständig durchgedrungen ist \textsc{Gauss} freilich
erst 1813 (T. Nr. 144) und veröffentlicht hat er seine Untersuchungen erst 1831
in der Abhandlung über die biquadratischen Reste (W. II, S.~93), die er durch
die wiederholt erwähnte Selbstanzeige noch ergänzte (W. II, S.~169). »Wie
einfach jetzt auch eine solche Einführung der komplexen Zahlen als Moduln
erscheinen mag«, hat \textsc{Jacobi}\begingroup\GPbothways{orig-141}\footnote{C. G. J. \textsc{Jacobi}, \textit{Über die complexen Primzahlen}, \textsc{Crelles} Journal, Bd. 19, 1839, S.~314, Werke VI, S.~275.}\endgroup{} geurteilt, »so gehört sie nichtsdestoweniger zu
den tiefsten Gedanken der Wissenschaft; ja ich glaube nicht, dass zu einem
so verborgenen Gedanken die Arithmetik allein geführt hat, sondern dass er
aus dem Studium der elliptischen Transzendenten geschöpft ist, und zwar aus
der besonderen Gattung derselben, welche die Rektifikation von Bogen der
Lemniscata gibt. In der Theorie der Vervielfachung und Teilung von Bogen
der Lemniscata spielen nämlich die komplexen Zahlen von der Form \(a+bi\)
genau die Rolle gewöhnlicher Zahlen. . . . So wie man einen Kreisbogen,
wenn man ihn in 15 Teile teilen soll, in 3 und in 5 Teile teilt und aus beiden
\Xleaf{orig}{en}{395a}{IV 64a}\ArithmeticHead{64}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}Teilungen die gesuchte findet, so hat man einen Bogen der Lemniscata, um
ihn in 17 Teile zu teilen, in \(1+4i\) und \(1-4i\) Teile zu teilen, und setzt die
Teilung in 17 Teile aus beiden zusammen«.
\par
Ebenso wichtig wie diese Erweiterung des Zahlengebietes, mit der die
Lehre von den algebraischen Zahlen ins Leben gerufen wurde, ist für die
Fortschritte der höheren Arithmetik die Darstellung der ganzen komplexen
Zahlen vermöge der Gitterpunkte der Ebene geworden. Hieran schliesst sich
bei der Untersuchung der ternären quadratischen Form die Heranziehung der
Gitterpunkte im Raume (W. II, S.~188). Es ist sogar wahrscheinlich, dass
\textsc{Gauss} bereits Zahlengitter im Raume von \(n\) Dimensionen betrachtet hat, denn
die Andeutung nach dieser Richtung, die \textsc{Eisenstein} 1844 gemacht hat, geht
wohl auf seinen Aufenthalt in Göttingen während des Sommers dieses Jahres
zurück\begingroup\GPbothways{orig-142}\footnote{\textsc{Eisenstein}, \textit{Geometrischer Beweis des Fundamentaltheorems für die quadratischen Reste}, \textsc{Crelles} Journal, Bd. 28, 1844, S.~248.}\endgroup. So muss \textsc{Gauss} auch als der Begründer der Geometrie der Zahlen
gelten.
\par
Die Bedeutung der beiden Veröffentlichungen vom Jahre 1831 geht jedoch
über die \textls[100]{Zahlentheorie} hinaus. Wenn \textsc{Gauss} in der neuen Darstellung des
Beweises für den Fundamentalsatz der Algebra, den er 1849 gab, sagt: »gegenwärtig,
wo der Begriff der \textls[100]{komplexen Grössen} jedermann geläufig ist« (W.
III, S.~74), so hat die Analysis ihm diesen Fortschritt zu verdanken. Gewiss
hatten schon \textsc{Wessel} (1799), \textsc{Argand} (1806) und andere nach ihnen die selbständige
Berechtigung und die geometrische Darstellung der komplexen Grössen
erkannt und wichtige Anwendungen davon zu machen gewusst, allein die
Kenntnis und Würdigung ihrer Untersuchungen ist auf enge Kreise beschränkt
geblieben. Es bedurfte eines \textsc{Gauss}, um die Hemmungen zu beseitigen und
die neuen Anschauungen zum Siege zu führen.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{395b}{IV 64b}\ArithmeticHead{64}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{orig-IV-s18}\textbf{18.}\par\smallskip
\textls[100]{Benutzung der komplexen Grössen für geometrische Untersuchungen.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Es ist eine merkwürdige Tatsache, dass \textsc{Gauss} fast überall, wo er mit
seinen Forschungen einsetzte, auf die komplexen Grössen stiess. Gilt das,
wie wir gesehen haben, für die Algebra, die Funktionentheorie und die Arithmetik,
so ist es nicht minder richtig für die Geometrie selbst.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{396a}{IV 65a}\ArithmeticHead{65}{R}{DIE KOMPLEXEN GRÖSSEN IN IHRER BEZIEHUNG ZUR GEOMETRIE.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Die unmittelbare Anwendung der geometrischen Versinnlichung der komplexen
Grössen auf das Dreieck, das Viereck, den Kreis, die Kegelschnitte,
die Kugel ist ein Gegenstand, mit dem sich \textsc{Gauss} sein ganzes Leben lang
immer wieder beschäftigt hat; ja er hat diese Art der Behandlung geometrischer
Probleme als »eine ihm eigentümliche Methode« bezeichnet (Brief an
\textsc{Schumacher} vom 12. Mai 1843, W. VIII, S.~295). Die betreffenden Untersuchungen
werden im vierten Abschnitt dieses Aufsatzes im Zusammenhang
mit den Arbeiten zur elementaren und analytischen Geometrie ausführlich
dargestellt werden.
\par
Ausserdem ist die konforme Abbildung krummer Flächen zu erwähnen.
Allerdings hat \textsc{Gauss} in der Kopenhagener Preisschrift vom Jahre 1822 sich
bezüglich der geometrischen Versinnlichung auf Andeutungen beschränkt, die
kaum über das hinausgehen, was man in seiner Dissertation lesen kann. Im
übrigen sei auf die Darstellung im fünften Abschnitt dieses Aufsatzes verwiesen.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{396b}{IV 65b}\ArithmeticHead{65}{R}{DIE KOMPLEXEN GRÖSSEN IN IHRER BEZIEHUNG ZUR GEOMETRIE.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{orig-IV-s19}\textbf{19.}\par\smallskip
\textls[100]{Weiterentwicklung der Lehre von den komplexen Grössen.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss} schliesst in der Selbstanzeige vom Jahre 1831 seine Auseinandersetzungen
über die imaginären Grössen mit den Worten: »Hier ist also die
Nachweisbarkeit einer anschaulichen Bedeutung von \(\surd{-1}\) vollkommen gerechtfertigt
und mehr bedarf es nicht, um diese Grösse in das Gebiet der
Gegenstände der Arithmetik zuzulassen« (W. II, S.~177). In ähnlicher Weise
hat er sich später (um 1850) in dem schon erwähnten Entwurf einer Abhandlung
über die Konvergenz der Reihen ausgesprochen: »Die imaginären Grössen
sind, solange ihre Grundlage immer nur in einer Fiktion bestand, in der
Mathematik nicht sowohl wie eingebürgert, als vielmehr nur wie geduldet
betrachtet, und weit davon entfernt geblieben, mit den reellen Grössen auf
gleiche Linie gestellt zu werden. Zu einer solchen Zurücksetzung ist aber
jetzt kein Grund mehr, nachdem die Metaphysik der imaginären Grössen in
ihr wahres Licht gesetzt und nachgewiesen ist, dass diese, ebenso gut wie die
negativen, ihre reale gegenständliche Bedeutung haben« (W. X\textsubscript{1}, S.~404).
\par
\textsc{Johann Bolyai} hat in einer 1837 verfassten, aber erst 1899 aus seinem
Nachlass veröffentlichten Schrift (Bol. II, S.~233) gegen die Ausführungen von
\textsc{Gauss} in der Selbstanzeige vom Jahre 1831 eine Reihe Einwendungen erhoben,
\Xleaf{orig}{en}{397}{IV 66}\ArithmeticHead{66}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\nobreak{}darunter auch die, dass \textsc{Gauss} »sich auf die Betrachtung des Raumes stütze,
die man in der Arithmetik vermeiden soll«, und er hatte selbst eine rein
arithmetische Einführung der komplexen Grössen gegeben, die im Wesentlichen
mit \textsc{Hamiltons}\begingroup\GPbothways{orig-143}\footnote{R. W. \textsc{Hamilton}, \textit{Theory of conjugate functions, or algebraic couples}, Transactions of the Royal Irish Academy, Vol. 17, Dublin 1837, S.~393.}\endgroup{} gleichzeitiger Begründung durch das Rechnen mit Grössenpaaren
übereinstimmt. Verschiedene Äusserungen von \textsc{Gauss} gestatten den
Schluss, dass auch er, eine 1831 im Keime vorhandene Auffassung weiter
entwickelnd, später zu einer von räumlichen Betrachtungen unabhängigen Auffassung
der komplexen Grössen übergegangen ist.
\par
In der Selbstanzeige vom Jahre 1831 wird ausgeführt, dass die komplexen
Grössen zur Darstellung der Relationen dienen können, die zwischen den Elementen
einer Mannigfaltigkeit von zwei Dimensionen stattfinden, und es heisst
dann, dass sich diese Verhältnisse nur durch eine Darstellung in der Ebene
zur Anschauung bringen liessen (W. II, S.~176). Noch entschiedener sagt
\textsc{Gauss} in dem zweiten Entwurf einer Abhandlung über die Konvergenz der
Reihen (um 1850): »Zuvörderst ist die bekannte Versinnlichung der komplexen
Grössen in Erinnerung zu bringen. . . . Es wird damit nur bezweckt, die
Bewegung in dem an sich vom Räumlichen unabhängigen Felde der abstrakten
komplexen Grössen zu erleichtern, und eine Sprache für dasselbe zu vermitteln«
(W. X\textsubscript{1}, S.~407).
\par
Diese Sprache für die Lehre von den »abstrakten« komplexen Grössen
hat \textsc{Gauss} in ihren Anfängen geformt. Eine nach der Stetigkeit fortschreitende
Reihe komplexer Grössen bildet einen \textls[100]{Zug}; jede der dem Zuge angehörigen
Grössen ist eine \textls[100]{Stelle} des Zuges. Ist der Zug geschlossen, so fügen sich
die nach der Stetigkeit zusammenhängenden komplexen Grössen, die in dem
Zuge ihre Begrenzung finden, zu einer \textls[100]{Schicht} zusammen. Man erkennt,
dass die geometrischen Namen Linie, Punkt, Fläche vermieden werden. In
einer Fussnote wird noch hervorgehoben, dass »die abstrakte allgemeine Lehre
von den komplexen Grössen mit der Wechselbeziehung zwischen vorwärts-rückwärts
und rechts-links nichts zu schaffen hat« (W. X\textsubscript{1}, S.~408).
\par
Was man vermisst, ist eine Erklärung, in welchem Sinne die formalen
Bildungen \(x+iy\) als \textls[100]{Grössen} bezeichnet werden dürfen. \textsc{Gauss} dürfte auch
hierüber seine Gedanken gehabt haben, denn in dem bereits angeführten Briefe
\Xleaf{orig}{en}{398a}{IV 67a}\ArithmeticHead{67}{R}{DIE KOMPLEXEN GRÖSSEN IN IHRER BEZIEHUNG ZUR GEOMETRIE.}\nobreak{}an \textsc{Bessel} vom 21. November 1811, in dem er von den Funktionen einer
komplexen Veränderlichen spricht, sagt er: »Man sollte überhaupt nie vergessen,
dass die Funktionen, wie alle mathematischen Begriffszusammensetzungen,
nur unsere eigenen Geschöpfe sind und dass, wo die Definition,
von der man ausging, aufhört, einen Sinn zu haben, man eigentlich nicht
fragen soll: \textls[100]{Was ist?} sondern \textls[100]{was konveniert anzunehmen?} damit ich
immer konsequent bleiben kann. So z. B. das Produkt aus \(-\, .\, -\)« (W. X\textsubscript{1},
S.~363). Wenn man die Äusserungen über die allgemeine Arithmetik in der
Selbstanzeige vom Jahre 1831 hinzunimmt, wo das Gebiet der Zahlen stufenweise
erweitert wird (W. II, S.~175), so ergibt sich, wie nahe \textsc{Gauss} dem
Prinzip der Permanenz gekommen ist.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{398b}{IV 67b}\ArithmeticHead{67}{R}{DIE KOMPLEXEN GRÖSSEN IN IHRER BEZIEHUNG ZUR GEOMETRIE.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{orig-IV-s20}\textbf{20.}\par\smallskip
\textls[100]{Komplexe Grössen mit mehr als zwei Einheiten.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In dem Brief an \textsc{Grassmann} vom 14. Dezember 1844 sagt \textsc{Gauss}, auf
dessen ihm übersandte Ausdehnungslehre Bezug nehmend, »dass die Tendenzen
derselben \textls[100]{teilweise} denjenigen Wegen begegnen, auf denen ich selbst nun
fast seit einem halben Jahrhundert gewandelt bin und wovon freilich nur ein
kleiner Teil 1831 in den Comment. der Göttingischen Societät und noch mehr
in den Göttingischen Gelehrten Anzeigen (1831, Stück 64) gleichsam im Vorbeigehen
erwähnt ist; nämlich die konzentrierte Metaphysik der komplexen Grössen,
während von der unendlichen Fruchtbarkeit dieses Prinzips für Untersuchungen
räumliche Verhältnisse betreffend zwar vielfältig in meinen Vorlesungen gehandelt[\begingroup\GPbothways{orig-144}\footnote{Zum Beispiel hat \textsc{Gauss} vom Dezember 1839 bis Ostern 1740 eine Vorlesung \textit{über die Theorie der imaginären Grössen} gehalten, von der zwei Stücke in den Werken abgedruckt sind (W. VIII, S.~331—334 und S.~346—347).}\endgroup],
aber Proben davon nur hin und wieder, und \textls[100]{als solche} nur dem
aufmerksamern Auge erkennbar, bei andern Veranlassungen mitgeteilt sind«
(W. X\textsubscript{1}, S.~436). Solche Proben finden sich in der Dissertation, in der Kopenhagener
Preisschrift und in verschiedenen kleineren Aufsätzen zur elementaren
Mathematik, über die im vierten Abschnitt berichtet werden wird.
\par
Von der Selbstanzeige in den Göttingischen Anzeigen kommt hier besonders
der Schluss in Betracht. »Der Verfasser hat sich vorbehalten, den
Gegenstand [der komplexen Grössen], welcher in der vorliegenden Abhandlung
\Xleaf{orig}{en}{399}{IV 68}\ArithmeticHead{68}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}eigentlich nur gelegentlich berührt ist, künftig vollständiger zu bearbeiten, wo
dann auch die Frage, warum die Relationen zwischen Dingen, die eine Mannigfaltigkeit
von mehr als zwei Dimensionen darbieten, nicht noch andere in
der allgemeinen Arithmetik zulässige Grössen liefern können, ihre Beantwortung
finden wird« (W. II, S.~178).
\par
Leider ist \textsc{Gauss} nicht dazu gekommen, das hier gegebene Versprechen
einzulösen, und auch die wenigen im Nachlass vorhandenen Aufzeichnungen,
die man damit in Beziehung bringen kann, reichen nicht aus, um festzustellen,
was er mit seinen Andeutungen gemeint hatte.
\par
Ebenso wie den Punkten der Ebene aus den Einheiten \(1\) und \(i\) gebildete
\textls[100]{bikomplexe} Grössen (W. VIII, S.~354) zugeordnet werden, kann man für
die Punkte des Raumes \textls[100]{trikomplexe} Grössen benutzen (W. VIII, S.~353,
354). Gelegentlich hat \textsc{Gauss} geradezu den drei kartesischen Koordinaten
\(x,y,z\) die drei Einheiten \(1,i,k\) zugesellt und zum Beispiel die Ecken eines
Ikosaeders und eines Dodekaeders durch trikomplexe Grössen \(x+iy+kz\) dargestellt
(Handbuch 16 Bb, S.~166). Es entsteht dann die Frage, wie man mit
solchen Grössen rechnen und im besonderen, wie man für sie das Produkt definieren
soll. \textsc{Gauss} hat, den Kern des Problems erfassend, schon 1819 viergliedrige
komplexe Grössen betrachtet, die er Mutationsskalen nennt (W. VIII,
S.~357—362). Ihre geometrische Bedeutung besteht darin, dass sie die Drehung
eines Raumes in einem andern Raume verbunden mit einer Vergrösserung
oder Verkleinerung ausdrücken, und \textsc{Gauss} ist dazu gelangt, die Multiplikation
zweier solcher Grössen so zu erklären, dass das Produkt das geometrische
Ergebnis zweier hintereinander ausgeführter Mutationen darstellt. Auf diese
Art ist er zu einem Multiplikationsgesetz gelangt, das mit dem der \textsc{Hamilton}schen
Quaternionen übereinstimmt.
\par
Weitere Ausführungen über die mehrdimensionalen Mannigfaltigkeiten
bei \textsc{Gauss} findet man in Nr. 33 dieses Aufsatzes.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{400}{IV 69}\ArithmeticHead{69}{R}{ELEMENTARE UND ANALYTISCHE GEOMETRIE.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{orig-IV-h7}\textls[100]{Abschnitt IV.}\par\smallskip
\textbf{Elementare und analytische Geometrie.}\par\medskip
\Xplace{orig-IV-s21}\textbf{21.}\par\smallskip
\textls[100]{Allgemeines.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Im ersten Abschnitt (Nr. 10) ist über verschiedene Untersuchungen von
\textsc{Gauss} berichtet worden, die entweder unmittelbar zur elementaren Geometrie
gehören oder doch eng damit zusammenhängen, bei denen aber das Axiomatische
überwiegt. Auf andere Untersuchungen wurde im dritten Abschnitt
hingewiesen, weil bei ihnen die Anwendung komplexer Grössen mitspielt.
Für deren Gebrauch hatte \textsc{Gauss} eine gewisse Vorliebe, und seine Ausdehnung
erstreckt sich weiter, als man zunächst glauben möchte; \textsc{Gauss} hat sich nämlich
lange Zeit gescheut, mit seiner geometrischen Versinnlichung des Imaginären
öffentlich hervorzutreten, und hat deshalb seine Lösungen in einer davon
befreiten Form dargestellt. Wie gern er mit dem »\(i\)« arbeitet, zeigt übrigens
auch sein Ansatz für das Problem der acht Königinnen, bei dem die Felder
des Schachbrettes mit den Zahlen \(a+ib\) \((a,b=1,2,\ldotp\,\ldotp\,\ldotp,8)\) bezeichnet werden
(Brief an \textsc{Schumacher} vom 27. September 1850, Br. G.-Sch. VI, S.~120).
\par
\textsc{Gauss} hat es erlebt, dass den ursprünglichen, rein geometrischen Überlegungen
und dem später hinzugekommenen Rechnen mit Koordinaten andere
Verfahren zur Lösung geometrischer Aufgaben an die Seite traten, wie der
\textit{Barycentrische Calcul} von \textsc{Möbius} und \textsc{Grassmanns} \textit{Ausdehnungslehre}. Über
den Wert und die Wirksamkeit solcher Methoden hat er sich in dem Brief
an \textsc{Schumacher} vom 15. Mai 1843 mit grosser Klarheit ausgesprochen. »Überhaupt
verhält es sich mit allen solchen Kalküls so, dass man durch sie nichts
leisten kann, was nicht auch ohne sie zu leisten wäre; der Vorteil ist aber
der, dass, wenn ein solcher Kalkül dem innersten Wesen vielfach vorkommender
Bedürfnisse korrespondiert, jeder, der sich ihn ganz angeeignet hat, auch ohne
die gleichsam unbewussten Inspirationen des Genies, die niemand \textls[100]{erzwingen}
kann, die dahin gehörigen Aufgaben lösen, ja selbst in so verwickelten Fällen
gleichsam mechanisch lösen kann, wo ohne eine solche Hilfe auch das Genie
ohnmächtig wird. So ist es mit der Erfindung der Buchstabenrechnung
\Xleaf{orig}{en}{401a}{IV 70a}\ArithmeticHead{70}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\nobreak{}überhaupt; so mit der Differentialrechnung gewesen: so ist es auch (wenn auch
in partielleren Sphären) mit \textsc{Lagranges} Variationsrechnung, mit meiner Kongruenzrechnung
und mit \textsc{Möbius}’ Kalkül. Es werden durch solche Konzeptionen
unzählige Aufgaben, die sonst vereinzelt stehen und jedesmal neue
Efforts (kleinere oder grössere) des Erfindungsgeistes erfordern, gleichsam zu
einem organischen Reiche« (W. VIII, S.~298).
\par
Die Arbeiten von \textsc{Gauss}, über die hier berichtet werden soll, betreffen
fast den ganzen Umkreis der elementaren Geometrie, die Anfänge der analytischen
Geometrie eingeschlossen. Eine erste Reihe bezieht sich auf die Eigenschaften
des Dreiecks, des Vierecks und der Vielecke, eine zweite auf den
Kreis und die Kugel, die Kegelschnitte und die Flächen zweiter Ordnung.
Dazu kommen endlich die Beiträge zur sphärischen Trigonometrie, die in
einer Schlussnummer zusammengefasst sind.
\par
Man könnte diesen Teil des Werkes von \textsc{Gauss} übergehen, ohne dass
sein Ruhm geschmälert würde. Allein es gilt dafür das Wort seines Schülers
und Freundes \textsc{Schumacher}: »Deutlich genug ist des Meisters Stempel auch
seinen Erholungen aufgedrückt«\begingroup\GPbothways{orig-145}\footnote{L. \textsc{Carnot}, \textit{Geometrie der Stellung}, übersetzt von H. C. \textsc{Schumacher}, 2. Teil, Altona 1810, Vorrede, S. II.}\endgroup.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{401b}{IV 70b}\ArithmeticHead{70}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{orig-IV-s22}\textbf{22.}\par\smallskip
\textls[100]{Das Dreieck.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Rein geometrisch ist der in die Lehrbücher der Elementargeometrie übergegangene
klassische Beweis für den Satz, dass die drei Höhen des Dreiecks
sich in einem Punkte schneiden (W. IV, S 396); er ist 1810 in den Zusätzen
veröffentlicht worden, die \textsc{Gauss} zu \textsc{Schumachers} Übersetzung der \textit{Géométrie de
position} von \textsc{Carnot} beigesteuert hat (Teil 2, Zusatz II, S.~363) Auf einem
verwandten Gedanken beruht der weniger bekannte Beweis von \textsc{Naudé}; dieser
zeigt, dass das Dreieck der Höhenfusspunkte die Höhen zu Winkelhalbierenden
hat\begingroup\GPbothways{orig-146}\footnote{\textsc{Ph. Naudé}, \textit{Trigonoscopiae cuiusdam novae conspectus}, Miscellanea Berolinensia, t. V, 1737, S.~10; siehe besonders S.~17.}\endgroup.
\par
In denselben Zusätzen (Zusatz I, S.~359) hat \textsc{Gauss} mittels der Methoden
der analytischen Geometrie einen merkwürdigen Punkt des Dreiecks
\Xleaf{orig}{en}{402a}{IV 71a}\ArithmeticHead{71}{R}{ELEMENTARE UND ANALYTISCHE GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}nachgewiesen, von dem die Durchschnittspunkte der Höhen, der Mittelsenkrechten
und der Schwerlinien besondere Fälle sind (W. IV, S.~393).
\par
Eine handschriftliche Bemerkung zum Zusatz II lehrt, wie die genannten
Durchschnittspunkte mit den komplexen Zahlen zusammenhängen, die den
Ecken des Dreiecks zugeordnet sind (W. IV, S.~396). Mittels komplexer
Grössen ist sicherlich auch die Lösung der Aufgabe gewonnen worden, die
Lage eines Punktes aus den Verhältnissen seiner Abstände von drei der Lage
nach bekannten Punkten zu finden (W. VIII, S.~303).
\par
Endlich ist noch ein Beweis des Pythagoreischen Lehrsatzes aus dem Jahre
1797 (T. Nr. 81) zu nennen, der auf der Ähnlichkeit von Dreiecken beruht\begingroup\GPbothways{orig-147}\footnote{Ber Beweis von \textsc{Gauss} ist den 96 Beweisen hinzuzufügen, die J. \textsc{Versluys} gesammelt hat: \textit{Zes en negentig bewijzen voor het theorema van Pythagoras}, Amsterdam 1914; von den dort mitgeteilten Beweisen kommt dem \textsc{Gauss}schen am nächsten der von \textsc{Brand}, \textit{Une nouvelle démonstration de Pythagore}, Journal de mathématiques élémentaires, série 5, t. 21, 1897, S.~36.}\endgroup.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{402b}{IV 71b}\ArithmeticHead{71}{R}{ELEMENTARE UND ANALYTISCHE GEOMETRIE.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{orig-IV-s23}\textbf{23.}\par\smallskip
\textls[100]{Das Viereck.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Als \textsc{Gauss} die Zusätze zu \textsc{Schumachers} Übersetzung des \textsc{Carnot}schen
Werkes verfasste, löste er auch eine Aufgabe, die \textsc{Schumacher} im Oktober
1809 gestellt hatte, als \textsc{Gauss}, \textsc{Bessel} und er selbst ihren gemeinsamen Freund
\textsc{Olbers} in Bremen besuchten, die Aufgabe nämlich, in einem Viereck diejenige
Ellipse zu beschreiben, die den grössten möglichen Flächenraum umfasst.
\textsc{Schumacher} hatte sie den durch \textsc{Montucla} erneuerten \textit{Récréations mathématiques
et physiques} von \textsc{Ozanam} (Paris 1778) entnommen. Im Dezember 1809 wurde
\textsc{Gauss} von \textsc{Bessel} an die Aufgabe erinnert (Br. G.-\textsc{Bessel} S.~104). »Es ist
ein merkwürdiges Beispiel«, antwortet dieser am 7. Januar 1810, »wieviel bisweilen
von der Wahl der unbekannten Grössen abhängt. Ich setzte mich
gleich daran und kam, da ich zufällig hierin eine glückliche Wahl getroffen
hatte, sofort darauf, dass das ganze Problem bloss auf eine Gleichung zweiten
Grades sich reduziert« (Br. G.-\textsc{Bessel} S.~107). Die »glückliche Wahl« kam
darauf hinaus, dass er komplexe Grössen verwandte; in der Darstellung der
Lösung, die \textsc{Gauss} \textsc{Schumacher} mitteilte, ist dieser Ursprung zwar verhüllt
worden, aber doch noch deutlich genug sichtbar geblieben.
\par
Nachdem \textsc{Gauss} am 10. Februar 1810 an \textsc{Schumacher} geschrieben hatte,
\Xleaf{orig}{en}{403}{IV 72}\ArithmeticHead{72}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\nobreak{}er habe eine sehr artige Auflösung gefunden und sei nicht abgeneigt, sie bekannt
zu machen (Br. G-\textsc{Sch.} I, S.~26), wurde die Aufgabe, wohl auf \textsc{Schumachers}
Veranlassung, im Maiheft der Monatlichen Correspondenz\begingroup\GPbothways{orig-148}\footnote{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde, herausgegeben von v. \textsc{Zach}, Bd. 21, 1810, S.~462.}\endgroup{} den Mathematikern
vorgelegt, und das Augustheft brachte (S.~112—121) die Lösung von
\textsc{Gauss} (W. IV, S.~385). Im Besonderen wird darin der Lehrsatz bewiesen,
dass der geometrische Ort der Mittelpunkte der Ellipsen, die die vier Seiten
des Vierecks berühren, eine Gerade ist; daraus folgt als Zusatz, dass die
Mitten der drei Diagonalen eines Vierseits auf einer Geraden liegen.
\par
Das Septemberheft der Correspondenz enthält zwei weitere Lösungen, die
von \textsc{J. Fr. Pfaff} und \textsc{Mollweide} herrühren\begingroup\GPbothways{orig-149}\footnote{Monatliche Correspondenz, Bd. 22, 1810, S.~223 und 227.}\endgroup; eine vierte, von \textsc{Buzengeiger}
eingesandte konnte wegen Mangel an Raum nicht abgedruckt werden\begingroup\GPbothways{orig-150}\footnote{A. a. O., S.~513.}\endgroup. \textsc{Pfaff}
bemerkt, dass jener geometrische Ort schon bei \textsc{Newton}\begingroup\GPbothways{orig-151}\footnote{I. \textsc{Newton}, \textit{Philosophiae naturalis principia mathematica}, London 1687, Liber I, Lemma 25; im Corollarium 3 wird auch der Satz ausgesprochen, dass die Mitten der Diagonalen eines Vierseits auf einer Geraden liegen.}\endgroup{} und \textsc{Euler}\begingroup\GPbothways{orig-152}\footnote{L. \textsc{Euler}, \textit{Introductio in analysin}, T. II, Lausanne 1748, § 123.}\endgroup{} zu
finden sei. Endlich gab \textsc{Schumacher} im Novemberheft\begingroup\GPbothways{orig-153}\footnote{Monatliche Correspondenz, Bd. 22, 1810, S.~505.}\endgroup{} eine Ergänzung,
indem er zeigte, dass unter Umständen eine innerhalb des Vierecks liegende
Ellipse, die nur drei Seiten berührt, den grössten Inhalt liefert. Die Aufgabe
ist später wiederholt bearbeitet worden; \textsc{Plücker}, \textsc{Schläfli} und \textsc{Steiner} haben
sich um sie bemüht\begingroup\GPbothways{orig-154}\footnote{J. \textsc{Plücker}, \textit{Analytisch-geometrische Entwicklungen}, Band II, Essen 1831, S.~208; L. \textsc{Schläfli}, \textit{Anwendungen des barycentrischen Calculs}, Archiv der Mathematik und Physik, Bd. 12, 1849, S.~99; J. \textsc{Steiner}, \textit{Teoremi relativi alle coniche inscritte e circoscritte}, Giornale arcadico, t. 99, S.~147, \textsc{Crelles} Journal, Bd. 30, 1845, S.~17, Gesammelte Werke, Bd. II, S.~334. \textsc{Euler} hat die duale Aufgabe behandelt, um ein gegebenes Viereck die kleinste Ellipse zu beschreiben, Nova acta acad. sc. Petrop. 9 (1791), 1795, S.~132; vorgelegt den 4. Sept. 1777.}\endgroup.
\par
In die Zeit um 1810 gehört auch wohl eine Aufzeichnung, die sich auf
der letzten Seite des \textsc{Gauss}schen Exemplares des ersten Teiles der \textsc{Schumacher}schen
Übersetzung befindet. \textsc{Carnot} hatte in einer 1806 erschienenen Abhandlung,
die \textsc{Schumacher} in seine Ausgabe aufgenommen hat, die zwischen
den Seiten und den Diagonalen eines Vierecks bestehende Gleichung
\Xleaf{orig}{en}{404}{IV 73}\ArithmeticHead{73}{R}{ELEMENTARE UND ANALYTISCHE GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}hergeleitet (2. Teil, S.~258). und \textsc{Gauss} gibt einen einfachen Beweis dieser für die
Ausgleichungsrechnungen der Geodäsie wichtigen Beziehung (W. IX, S.~248).
\par
Mit den geodätischen Messungen, die \textsc{Gauss} von 1821 bis 1825 anstellte,
hängt es auch zusammen, dass er sich eingehend mit einer Aufgabe beschäftigt
hat, die nach einem Mathematiker, der weder ihr Urheber noch ihr erster
Löser ist, der sich aber Verdienste um sie erworben hat, häufig als \textsc{Pothenot}sches
Problem bezeichnet wird\begingroup\GPbothways{orig-155}\footnote{L. \textsc{Pothenot}, \textit{Problème de Géométrie pratique}, Mém. de l’Acad. depuis 1666 jusqu’à 1699, t. 10, Paris 1730, S.~150 (vorgelegt 1692). Für das Geschichtliche vgl. die Dissertation von R. \textsc{Wagner}, \textit{Über das Pothenotsche Problem}, Göttingen 1852 und die Angaben in J. C. \textsc{Poggendorffs} Biographisch-literarischem Handwörterbuch, II, Leipzig 1863, Spalte 509.}\endgroup. Es handelt sich darum, bei einer trigonometrischen
Aufnahme die Lage eines Punktes dadurch festzulegen, dass die
Winkel gemessen werden, welche die von ihm nach drei bekannten Punkten
(Netzpunkten) gehenden Richtungen miteinander bilden (Rückwärtseinschneiden).
Die im Nachlass von \textsc{Gauss} befindlichen umfangreichen Aufzeichnungen über
das \textsc{Pothenot}sche Problem aus den Jahren 1832 bis 1852 werden ergänzt
durch Briefe an \textsc{Gerling} und \textsc{Schumacher} aus den Jahren 1830 bis 1842 und
durch die Ausarbeitung einer im Jahre 1840 gehaltenen Vorlesung \textit{über die
Theorie der imaginären Grössen} (W. VIII, S.~307—334).
\par
Die Heranziehung der komplexen Grössen erweist sich hier als besonders
nützlich. Indem \textsc{Gauss} den Ecken \(a_0,a_1,a_2,a_3\) des Vierecks, das aus dem
festzulegenden Punkt und den drei Netzpunkten besteht, das Dreieck zuordnet,
dessen Ecken durch die aus der Lehre von den biquadratischen Gleichungen
wohlbekannten Verbindungen
\[
a_0a_1+a_2a_3,\quad a_0a_2+a_3a_1,\quad a_0a_3+a_1a_2
\]
bestimmt werden, gelangt er zu seiner »zierlichen Auflösung«; zu demselben
Dreieck war übrigens schon \textsc{Collins} durch einen geometrischen Kunstgriff
gelangt\begingroup\GPbothways{orig-156}\footnote{J. \textsc{Collins}, \textit{A solution of a chorographical problem}, Philosophical transactions, Vol. 6, Nr. 69, London, März 1671.}\endgroup.
\par
\textsc{Gauss} eigentümlich ist die Frage nach der »physischen Möglichkeit der
Daten in \textsc{Pothenots} Aufgabe«. Wenn nämlich beim Rückwärtseinschneiden
der Punkt gesucht wird, von dem aus zwei gegebene, aneinander stossende
Strecken unter gemessenen Winkeln erscheinen, so ist man sicher, dass die
\Xleaf{orig}{en}{405a}{IV 74a}\ArithmeticHead{74}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}Aufgabe, sobald nur der gefährliche Kreis vermieden wird, eine bestimmte
Lösung hat. Anders steht es, wenn jene Winkel willkürlich angenommen
werden. Dann braucht es keine Lösung zu geben, und es entsteht die Frage
nach einem Kennzeichen für die Lösbarkeit; \textsc{Gauss} hat darauf eine überraschend
einfache Antwort gegeben.
\par
Warum, wird man fragen, hat \textsc{Gauss} auf einen so elementaren Gegenstand
so viel Zeit und Mühe verwendet? Aufschluss hierüber gibt der Brief
an \textsc{Gerling} vom 14. Januar 1842. Nachdem er diesem das Kennzeichen mitgeteilt
hat, bittet er ihn, es für sich zu behalten, »weil ich das Theorem,
womit es zusammenhängt, selbst einmal bei schicklicher Gelegenheit zu behandeln
mir vorbehalte, weniger wegen der Eleganz des Theorems an sich,
als wegen der Eleganz, welche die Anwendung der komplexen Grössen dabei
darbietet, also namentlich bei einer Gelegenheit, wo ich mehr von dem Gebrauch
der komplexen Grössen sagen kann« (W. VIII, S.~315)\begingroup\GPbothways{orig-157}\footnote{Für die Behandlung geometrischer Aufgaben mittels komplexer Grössen vgl. noch die Dissertation von H. \textsc{zur Nedden}, \textit{Applicatio numeri complexi ad demonstranda nonnulla geometriae theoremata}, Göttingen 1840.}\endgroup.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{405b}{IV 74b}\ArithmeticHead{74}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{orig-IV-s24}\textbf{24.}\par\smallskip
\textls[100]{Die Vielecke.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Durch eine Anfrage von \textsc{Schumacher} vom 19. März 1836 veranlasst
(W. X\textsubscript{1}, S.~459) hat sich \textsc{Gauss} mit der Frage nach dem »kürzesten Verbindungssystem«
von beliebig vielen, im Besonderen von vier Punkten beschäftigt
(W. X\textsubscript{1}, S.~461—467), einer glücklichen Verallgemeinerung der
Summe der Entfernungen eines Punktes von gewissen gegebenen Punkten,
die noch heute eingehendere Erforschung verdiente\begingroup\GPbothways{orig-158}\footnote{Vgl. auch die Dissertation von K. \textsc{Bopp}, \textit{Das kürzeste Verbindungssystem von vier Punkten}, Göttingen 1879.}\endgroup.
\par
Die Lösung der Aufgabe, in einen gegebenen Kreis ein Vieleck zu beschreiben,
dessen Seiten durch je einen gegebenen Punkt gehen, ist wieder
der Verwendung komplexer Grössen entsprungen (W. IV, S.~398, Zusatz V,
S.~369).
\par
Im ersten Abschnitt (Nr. 10) ist bemerkt worden, dass \textsc{Gauss} die Frage
aufgeworfen hat, was man unter dem Inhalt eines beliebigen Vielecks zu
\Xleaf{orig}{en}{406}{IV 75}\ArithmeticHead{75}{R}{ELEMENTARE UND ANALYTISCHE GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}verstehen habe. Auf den Inhalt eines Vielecks bezieht sich die folgende Stelle
in dem Zusatz I zu \textsc{Schumachers} Übersetzung der \textit{Géométrie de position} von
\textsc{Carnot}\begingroup\GPbothways{orig-159}\footnote{Werke XI\textsubscript{1}.}\endgroup{} (S.~362):
\par
\textls[100]{Anmerkung des Herausgebers} [\textsc{Schumacher}]. »Es ist, nach einem
schönen Theorem des Herrn Professor \textsc{Gauss}, der Inhalt eines Vielecks von
\(n\) Seiten, wenn die Koordinaten der Winkelpunkte nach der Reihe in einer
Richtung gezählt:
\[
x,y;\ x',y';\ \ldotp\,\ldotp\,\ldotp\ x^{(n-1)},y^{(n-1)}
\]
sind,
\[
=\tfrac12\{x(y'-y^{(n-1)})+x'(y''-y)+x''(y'''-y')+\ldotp\,\ldotp\,\ldotp+x^{(n-1)}(y-y^{(n-2)})\},
\]
worüber Er selbst vielleicht, bey einer andern Gelegenheit, uns eine vollständigere
Abhandlung schenken wird«.
\par
Die Ankündigung einer vollständigeren Abhandlung macht es wahrscheinlich,
dass \textsc{Gauss} schon damals die Verallgemeinerung auf beliebige Vielecke
im Auge hatte, bei denen also der Umfang sich selbst durchsetzen kann, wie
er sie in dem Brief an \textsc{Olbers} vom 30. Oktober 1825 andeutet (W. VIII,
S.~398)\begingroup\GPbothways{orig-160}\footnote{In dem Brief an \textsc{Olbers} vom 30. Oktober 1825 bemerkt \textsc{Gauss}, er habe »erst vor kurzem eine Abhandlung von \textsc{Meister} im ersten Bande der Novi Commentarii Gotting. kennen gelernt, worin die Sache fast ganz auf gleiche Art betrachtet und sehr schön entwickelt wird«; gemeint ist die Abhandlung von A. L. F. \textsc{Meister}, \textit{Generalia de genesi figurarum planarum et inde pendentibus earum affectionibus}, Novi Commentarii acad. Gotting., vol. I ad annos 1769/70, 1771, S.~144.}\endgroup. In einer aus dem Nachlass 1866 herausgegebenen Abhandlung hat
\textsc{Jacobi} eine Regel für die Bestimmung des Inhalts gegeben\begingroup\GPbothways{orig-161}\footnote{C. G. J. \textsc{Jacobi}, \textit{Regel zur Bestimmung des Inhalts der Sternpolygone}, Journal für die r. u. a. Mathematik Bd. 65, 1866, S.~173, Werke VII, S.~40; vgl. auch W. \textsc{Veltmann}, \textit{Berechnung des Inhalts eines Vielecks aus den Coordinaten der Eckpunkte}, Zeitschrift für Mathematik und Physik, Bd. 32, 1887, S.~339. Nach L. \textsc{Königsberger}, \textit{C. G. J. Jacobi}, Leipzig 1904, S.~155 hat \textsc{Jacobi} seine Regel im Sommer 1833 gefunden.}\endgroup.
\par
In der Behaftung von Inhalten mit Vorzeichen ist \textsc{Möbius} mit \textsc{Gauss}
zusammengetroffen, zuerst im \textit{Barycentrischen Calcul} (1827)\begingroup\GPbothways{orig-162}\footnote{A. F. \textsc{Möbius}, \textit{Der barycentrische Calcul}, Leipzig 1827, Kap. II, § 17 und 18; Werke I, S.~39—41.}\endgroup, dann in der Abhandlung
\textit{über den Inhalt der Polyeder} (1865)\begingroup\GPbothways{orig-163}\footnote{A. F. \textsc{Möbius}, \textit{Über die Bestimmung des Inhaltes eines Polyeders}, Leipziger Berichte, Bd. 17, 1865, S.~31, Werke II, S.~485—491.}\endgroup. Wenn die Mathematiker des
20. Jahrhunderts diese Dinge als selbstverständlich ansehen, so hat doch
\Xleaf{orig}{en}{407a}{IV 76a}\ArithmeticHead{76}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}\textsc{Baltzer}, in den Erinnerungen an die \textsc{Gauss}schen Zeiten wurzelnd, mit Recht
hervorgehoben, dass die Bestimmung des Zeichens einer Strecke nach der
voraus bestimmten positiven Richtung einer Geraden, einer Dreiecksfläche
nach dem voraus bestimmten positiven Sinn ihrer Ebene und eines Tetraederinhalts
nach einem voraus bestimmten Schraubungssinn beim Erscheinen des
\textit{Barycentrischen Calculs} »neu und fast befremdend« erschienen seien\begingroup\GPbothways{orig-164}\footnote{R. \textsc{Baltzer}, \textit{Vorrede über Möbius}, \textsc{Möbius}’ Werke I, S. VIII.}\endgroup.
\par
\textsc{Gauss} hat auch eine von \textsc{Möbius} gestellte Aufgabe\begingroup\GPbothways{orig-165}\footnote{A, F. \textsc{Möbius}, \textit{Beobachtungen auf der Sternwarte zu Leipzig usw.}, Leipzig 1823, S.~57; Werke I, S.~394.}\endgroup{} gelöst, die besagt,
man solle den Inhalt eines Fünfecks aus den Inhalten der fünf Dreiecke bestimmen,
die von den Verbindungsstrecken der fünf Eckpunkte gebildet werden
(W. IV, S.~406).
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{407b}{IV 76b}\ArithmeticHead{76}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{2}
\begin{center}
\Xplace{orig-IV-s25}\textbf{25.}\par\smallskip
\textls[100]{Der Kreis und die Kugel.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Das \textit{Tagebuch} von \textsc{Gauss} beginnt mit der Eintragung vom 30. März 1796:
»Principia quibus innititur sectio circuli, ac divisibilitas eiusdem geometrica
in septemdecim partes etc«. Nach dem Briefe an \textsc{Gerling} vom 6. Januar 1819
hatte er die Entdeckung am Morgen des 29. März 1796 gemacht (W. X\textsubscript{1},
S.~125). »Sie ist es vornehmlich gewesen, welche seinem Leben eine bestimmte
Richtung gab, denn von jenem Tage an war er fest entschlossen,
nur der Mathematik sein Leben zu widmen« (\textsc{Sartorius}, S.~16). Die Konstruktion
des regelmässigen Siebzehnecks ist geometrisch ausführbar, insofern
sie sich allein durch Lineal und Zirkel bewerkstelligen lässt, jedoch beruht
der Beweis bei all’ den verschiedenen Durchführungen auf der algebraischen
Grundlage der Kreisteilungsgleichung\begingroup\GPbothways{orig-166}\footnote{Vgl. R. \textsc{Goldenring}, \textit{Die elementargeometrischen Konstruktionen des regelmässigen Siebzehnecks}, Dissertation, Jena 1915. Die zeitlich älteste Konstruktion ist die dort noch nicht erwähnte von \textsc{Pfleiderer}, die erst 1917 (Werke X\textsubscript{1}, S.~120) veröffentlicht worden ist.}\endgroup. \textsc{Gauss} hat in den Göttinger Anzeigen
vom 19. Dezember 1825 eine Konstruktion von \textsc{Erchinger} mitgeteilt. Für
diese Konstruktion habe \textsc{Erchinger} eine rein geometrische Begründung gegeben,
»mit musterhafter, mühsamer Sorgfalt, alles nicht rein Elementarische
zu vermeiden« (W. II, S.~187). Sie ist uns leider verloren gegangen, da \textsc{Erchingers}
Abhandlung nicht gedruckt wurde\begingroup\GPbothways{orig-167}\footnote{Die Abhandlung \textsc{Erchingers} hatte \textsc{Gauss} von einem Braunschweiger Bekannten, dem Juristen
E. \textsc{Schrader} in Tübingen, am 1. Sept. 1825 zugesandt erhalten. Hiernach war \textsc{Erchinger}, der sonst ganz
unbekannt ist, ein mathematischer Autodidakt, der etwa seit 1813 in Tübingen lebte. Er hatte einen Beitrag
geliefert zu der Abhandlung \textsc{Schraders}: \textit{Commentatio de summatione seriei}
\[
\frac{a}{b(b+d)}+\frac{a}{(b+2d)(b+3d)}+\frac{a}{(b+4d)(b+5d)}+\cdotp\,\cdotp\,\cdotp,
\]
Weimar 1818, die einen Preis der Kopenhagener Gesellschaft der Wissenschaften erhalten hatte. Nach
\textsc{Schraders} Brief an \textsc{Gauss} vom 20. April 1831 war \textsc{Erchinger} inzwischen gestorben (Briefe im \textsc{Gauss}-Archiv).
Vgl. auch \textsc{Klügels} \textit{Mathematisches Wörterbuch}, IV. Teil, Leipzig 1823, S.~652 (Artikel Summierung
der Reihen).}\endgroup.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{408}{IV 77}\ArithmeticHead{77}{R}{ELEMENTARE UND ANALYTISCHE GEOMETRIE.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}In dem Zusatz VI zu \textsc{Carnots} \textit{Geometrie der Stellung} (2. Teil, S.~371,
W. IV, S.~399) wird eine analytische Lösung der Aufgabe gegeben, einen
Kreis zu beschreiben, der drei der Grösse und Lage nach gegebene Kreise
berührt, »vielleicht die einfachste Konstruktion des Apollonischen Problems«,
wie \textsc{Simon} sagt\begingroup\GPbothways{orig-168}\footnote{M. \textsc{Simon}, \textit{Über die Entwicklung der Elementargeometrie im XIX. Jahrhundert}, I. Ergänzungsband des Jahresberichtes der Deutschen Mathematiker-Vereinigung, Leipzig 1906, S.~98; man findet hier (S.~97—105) eine Zusammenstellung der umfangreichen Literatur über das Apollonische Taktionsproblem.}\endgroup; sie ist wiederum der Benutzung komplexer Grössen zu verdanken.
\par
Um das Jahr 1840 hat \textsc{Gauss} den Begriff der harmonischen Punktepaare
auf einer Geraden verallgemeinert, indem er die vier Abszissen als komplexe
Grössen auffasst, denen Punkte einer Ebene zugeordnet sind (W. VIII, S.~336—337).
Hierin liegt ein fruchtbares Übertragungsprinzip, das \textsc{Möbius}, hier
wiederum mit \textsc{Gauss} zusammentreffend, ausgebaut hat\begingroup\GPbothways{orig-169}\footnote{A. F. \textsc{Möbius}, \textit{Über eine Methode, um von Relationen, welche der Longimetrie angehören, zu den entsprechenden Sätzen der Planimetrie zu gelangen}, Leipziger Berichte, Bd. 4, 1852, S.~41, Werke II, S.~189.}\endgroup. Später ist \textsc{Möbius}
zum allgemeinen Doppelverhältnis übergegangen und zu seiner Lehre von der
Kreisverwandtschaft gelangt, bei der zwischen zwei Ebenen durch eine bilineare
Gleichung in den lagebestimmenden komplexen Grössen eine Beziehung hergestellt
wird\begingroup\GPbothways{orig-170}\footnote{A. F. \textsc{Möbius}, \textit{Über eine neue Verwandtschaft zwischen ebenen Figuren}, Leipziger Berichte, Bd. 5, 1853, S.~14, Werke II, S.~205; später hat \textsc{Möbius} die Kreisverwandtschaft rein geometrisch begründet: \textit{Die Theorie der Kreisverwandtschaft in rein geometrischer Darstellung}, Leipziger Abhandlungen, Bd. 4, 1855, S.~529; Werke II, S.~243.}\endgroup.
\par
Auch den Punkten einer Kugelfläche hat \textsc{Gauss} schon sehr früh komplexe
Grössen zugeordnet, vermutlich mittels der stereographischen Projektion; dies
zeigt die schon angeführte Bemerkung über das elliptische Integral erster
Gattung aus dem Jahre 1800 (W. X\textsubscript{1}, S.~546). In einer späteren
\Xleaf{orig}{en}{409a}{IV 78a}\ArithmeticHead{78}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}Aufzeichnung, die vor 1819 niedergeschrieben ist, hat er den durch die stereographische
Projektion vermittelten Zusammenhang zwischen Ebene und Kugel genauer
untersucht und dabei erkannt, dass die »Drehungen der Kugelfläche in sich
selbst« durch gewisse lineare, gebrochene Substitutionen der lagebestimmenden
komplexen Grösse dargestellt werden können (W. VIII, S.~854—356); man
kennt die Bedeutung, die diese Substitutionen später gewonnen haben\begingroup\GPbothways{orig-171}\footnote{Vgl. für die von \textsc{Riemann} benutzte Verwendung der Kugel zur Darstellung komplexer Grössen C. \textsc{Neumann}, \textit{Vorlesungen über Riemanns Theorie der Abelschen Integrale}, Leipzig 1865, für die linearen Substitutionen F. \textsc{Klein}, \textit{Vorlesungen über das Ikosaeder}, Leipzig 1884, erster Abschnitt, Kapitel II.}\endgroup.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{409b}{IV 78b}\ArithmeticHead{78}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{orig-IV-s26}\textbf{26.}\par\smallskip
\textls[100]{Kegelschnitte und Flächen zweiter Ordnung.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Auf die Lehre von den Kegelschnitten ist \textsc{Gauss} als Astronom immer
wieder geführt worden. Besonders eifrig hat er sich damit im Frühjahr 1843
beschäftigt. In dem Briefe an \textsc{Schumacher} vom 12. Mai 1843 erzählt er, dass
er »anfangs durch zufällige Umstände« seit vier bis sechs Wochen in einige
mathematische Spekulationen hineingezogen worden sei, »wo ich immer wieder
durch neue Aussichten in andere Richtungen gelenkt wurde und vieles erreicht,
vieles verfehlt habe. . . . Jene Spekulationen betrafen grossenteils weniger
neue Sachen als Durchführung mir eigentümlicher Methoden: zuletzt u. a.
mehreres sich auf die Kegelschnitte Beziehendes. Mir ist dabei wiederholt
in Erinnerung gekommen, wie ich vor einem halben Jahrhundert, als ich
zuerst \textsc{Newtons} \textit{Principia} las\begingroup\GPbothways{orig-172}\footnote{\textsc{Gauss} hat sein Exemplar der \textit{Principia} im Jahre 1794 erworben.}\endgroup, mehreres unbefriedigend fand, namentlich seine
an sich herrlichen Sätze die Kegelschnitte betreffend. Aber ich las immer
mit dem Gefühl, dass ich durch das Erlernte nicht \textls[100]{Herr} der Sache wurde;
besonders quälte mich die \textls[100]{gerade Linie}, mit deren Hilfe ein Kegelschnitt
beschrieben werden kann\begingroup\GPbothways{orig-173}\footnote{Es handelt sich um die Konstruktion eines Kegelschnitts mittels zweier um ihre Scheitelpunkte drehbarer Winkel, deren eines Schenkelpaar sich auf einer Geraden schneidet, während der Durchschnittspunkt des anderen Schenkelpaares den Kegelschnitt beschreibt, I. \textsc{Newton}, \textit{Philosophiae naturalis principia mathematica}, London 1687, Liber I, sectio 5, Lemma 21. Vgl. auch C. \textsc{Maclaurin}, \textit{Geometria organica, sive descriptio linearum curvarum universalis}, London 1720, erster Abschnitt.}\endgroup. . . . \textls[100]{Herr} des Gegenstandes ist man doch erst
dann, wenn man alle andern, diese magische gerade Linie betreffenden Fragen
beantworten kann; namentlich will man wissen, welche Relationen diese gerade
\Xleaf{orig}{en}{410}{IV 79}\ArithmeticHead{79}{R}{ELEMENTARE UND ANALYTISCHE GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}Linie zu den Elementen des Kegelschnittes habe, ob man diese Elemente selbst
mit Leichtigkeit aus der Lage jener geraden Linie und der [gegebenen Punkte
des Kegelschnittes] ableiten könne. Verschiedenes dieser Art kann ich jetzt
recht artig ausrichten, ich weiss aber nicht, ob ich selbst das Ganze durchführen
kann, da andere Geschäfte mich nötigen abzubrechen« (W. VIII, S.~295).
\par
Was \textsc{Gauss} damals über seine Spekulationen niedergeschrieben hat, ist
aus dem Nachlass W. VIII, S.~341—344 abgedruckt. Die ihm eigentümliche
Methode war wieder die Benutzung komplexer Grössen; mittels dieses Verfahrens
hatte er schon etwa seit 1831 begonnen, die Kegelschnitte zu behandeln
(W. VIII, S.~339—340).
\par
\textsc{Gauss} hat die abgebrochene Arbeit nicht wieder aufgenommen, nicht aus
Mangel an Zeit, sondern weil ihm zufällig ein Buch in die Hände fiel, worin,
wie er am 15. Mai 1843 an \textsc{Schumacher} schreibt, »die Quintessenz der Lehre
von den Kegelschnitten in nucem gebracht ist«. Es war der schon 1827 erschienene
\textit{Barycentrische Calcul} von \textsc{Möbius}, ein Buch, das er, als es ihm 1828
vom Verfasser zugegangen war, »ohne viele Erwartung davon zu haben, zunächst
auf die Seite gelegt und später völlig vergessen hatte«, das aber, wie er jetzt
»mit grossem Vergnügen« fand, »auf dem leichtesten Wege zur Auflösung aller
dahin gehörigen Aufgaben führt« (W. VIII, S.~297)\begingroup\GPbothways{orig-174}\footnote{Vgl. auch den Brief an \textsc{Schumacher} vom 19. Mai 1843, Br. G.-\textsc{Sch.} IV, S.~151.}\endgroup.
\par
Dass \textsc{Gauss} sich in das Buch von \textsc{Möbius} vertieft hat, bezeugen auch die
aus dem Nachlass abgedruckten Notizen über das Pentagramma mirificum
(Fragment [11], W. VIII, S.~109—111) und über den Resultantencalcul (W.
VIII, S.~298).
\par
Wenn \textsc{Gauss} im \textit{Barycentrischen Calcul} die Quintessenz der Lehre von
den Kegelschnitten erblickt hat, so wird man daraus schliessen dürfen, dass
ihm die Untersuchungen \textsc{Poncelets}, \textsc{Steiners} und \textsc{Plückers} fremd geblieben
waren. Um seine Stellung zur neueren Geometrie zu bezeichnen, genügt es
daher nicht zu sagen, er habe die analytischen Methoden bevorzugt, man muss
vielmehr hinzufügen, dass er kein inneres Verhältnis zu den Auffassungen
gewonnen hat, die der projektiven Geometrie eigentümlich sind.
\par
Ebenfalls in das Jahr 1843 sind Auszüge zu setzen, die sich \textsc{Gauss} aus
zwei in den Pariser Comptes rendus vom 24. April 1843 erschienenen Noten
\Xleaf{orig}{en}{411}{IV 80}\ArithmeticHead{80}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}\textsc{Cauchys} gemacht hat. Sie stehen teils auf einer Notiztafel, die \textsc{Gauss} im
April 1840 von \textsc{Schumacher} zum Geschenk erhalten hatte (Br. G.-\textsc{Sch.} III,
S.~369) und die sich gegenwärtig im Besitz seines Enkels, Herrn C. \textsc{Gauss} in
Hameln, befindet, teils in dem Handbuch 19 Be, S.~254—257; auch die Notiz
über die Kreisschnitte, ebenda S.~253, hängt damit zusammen. Diese Auszüge
verdienen um so mehr Beachtung, als die im Nachlass vorhandenen Notizen
über Abhandlungen, die \textsc{Gauss} gelesen hatte, lediglich aus der Göttinger
Studienzeit (1795—1798) stammen; aus der späteren Zeit sind uns jedenfalls
keine Aufzeichnungen dieser Art erhalten, und auch in den Handbüchern
fehlen sie, abgesehen von dem soeben erwähnten Ausnahmefall. \textsc{Gauss} muss
also in den Sätzen von \textsc{Cauchy} etwas Besonderes gefunden haben, vielleicht
Berührungspunkte mit eigenen Untersuchungen.
\par
In der ersten Note\begingroup\GPbothways{orig-175}\footnote{A. L. \textsc{Cauchy}, \textit{Mémoire sur la synthèse algébrique}, Comptes rendus, t. 16, Paris 1843, S.~867, Oeuvres, 1. série, t. 7, Paris 1892, S.~382.}\endgroup{} betrachtet \textsc{Cauchy} eine ganze rationale Funktion
der rechtwinkligen Koordinaten eines Punktes der Ebene und zeigt, dass man
ihren Werten eine einfache geometrische Bedeutung beilegen kann; hiervon
werden Anwendungen auf die Kegelschnitte gemacht.
\par
Die zweite Note\begingroup\GPbothways{orig-176}\footnote{A. L. \textsc{Cauchy}, \textit{Notes annexées au Rapport sur le Mémoire de M. Amyot}, Comptes rendus, ebenda, S.~885, Oeuvres, ebenda, S.~377.}\endgroup{} enthält eine analytische Lösung der Aufgabe von \textsc{Amyot},
eine Fläche zweiter Ordnung als geometrischen Ort der Punkte darzustellen,
bei denen das Produkt der Entfernungen von zwei festen Ebenen zu dem
Quadrat der Entfernung von einem festen Punkte in einem gegebenen Verhältnis
steht\begingroup\GPbothways{orig-177}\footnote{Ein ausführlicher Bericht über die der Pariser Akadsmie eingereichte Abhandlung \textsc{Amyots}: \textit{Nouvelle méthode de génération et de discussion des surfaces du second ordre} von \textsc{Cauchy} steht Comptes rendus ebenda, S.~783, Oeuvres, ebenda, S.~325; die Abhandlung \textsc{Amyots} ist abgedruckt in \textsc{Liouvilles} Journal, 2. série, t. 8, 1843, S.~163.}\endgroup. \textsc{Cauchy} zeigt, dass die Aufgabe, abgesehen von der Ausziehung
gewisser Quadratwurzeln, auf eine Gleichung dritten Grades führt,
die mit der bekannten Gleichung für die reziproken Quadrate der Hauptachsen
übereinstimmt, ein Ergebnis, das man bei Heranziehung der Kreisschnitte
leicht bestätigen wird.
\par
Zu der Gleichung dritten Grades bemerkt \textsc{Gauss}: »Dies Resultat ist ganz
identisch mit meinem eigenen, vor 24 Jahren publizierten, was auch auf einem
\Xleaf{orig}{en}{412a}{IV 81a}\ArithmeticHead{81}{R}{ELEMENTARE UND ANALYTISCHE GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}besonderen Blatte steht«, und fügt die Buchstabenvertauschung hinzu, die
\textsc{Cauchys} Gleichung in die seinige überführe. Die Abhandlung, auf die er
sich bezieht, ist die 1818 erschienene \textit{Determinatio attractionis, quam . . . exerceret
planeta . . .}, und zwar handelt es sich um die Formel [3] (W. III, S.~341).
Das besondere Blatt ist die Seite 114 des Handbuchs 19 Be; es enthält die
kubische Gleichung für die reziproken Quadrate der Hauptachsen genau in
der von \textsc{Gauss} angegebenen Bezeichnung. Damit stimmt, dass eine Notiz auf
S.~103 des Handbuchs das Datum des 20. Februar 1817 trägt. In anderer
Bezeichnungsweise findet sich die kubische Gleichung auf S.~166 desselben
Handbuches; diese etwa aus dem Jahre 1831 stammende Notiz ist W. II,
S.~307 abgedruckt. In geschichtlicher Beziehung sei noch bemerkt, dass die
kubische Gleichung schon 1812 von \textsc{Hachette} und \textsc{Petit}\begingroup\GPbothways{orig-178}\footnote{\textsc{Hachette} und \textsc{Petit}, \textit{De l’équation qui a pour racines les carrés des demiaxes principaux d’une surface du second ordre}, Correspondance sur l’école polytechnique, t. 2, 1812, S.~324, 327.}\endgroup{} angegeben war
und dass \textsc{Cauchy} sie 1826 abgeleitet hatte\begingroup\GPbothways{orig-179}\footnote{A. L. \textsc{Cauchy}, \textit{Leçons sur les applications du calcul infinitésimal à la géométrie}, t. I, Paris 1826, S.~240; Oeuvres, 2. série, t. 5, S.~250.}\endgroup.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{412b}{IV 81b}\ArithmeticHead{81}{R}{ELEMENTARE UND ANALYTISCHE GEOMETRIE.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{2}
\begin{center}
\Xplace{orig-IV-s27}\textbf{27.}\par\smallskip
\textls[100]{Sphärische Trigonometrie.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{De Gua}\begingroup\GPbothways{orig-180}\footnote{J. P. \textsc{de Gua}, \textit{Trigonométrie sphérique}, Mém. de l’Acad., année 1783, Paris 1786, S.~291.}\endgroup{} und \textsc{Lagrange}\begingroup\GPbothways{orig-181}\footnote{J. L. \textsc{Lagrange}, \textit{Solution de quelques problèmes relatifs aux triangles sphériques}, Journal de l’école polytechnique, cahier 6. 1798, S.~279, Oeuvres, t. 7, S.~329.}\endgroup{} hatten gezeigt, dass die Kosinusformel zum
Aufbau der ganzen sphärischen Trigonometrie ausreicht; ihre Ableitungen
gelten indessen nur für Bogen, die nicht grösser als \(90^0\) sind. In dem \textit{Zusatz}
VII (1810) zu \textsc{Carnots} \textit{Geometrie der Stellung} (2. Teil, S.~373, W. IV, S.~401)
hat \textsc{Gauss} diese Lücke ausgefüllt und Bogen bis zu \(180^0\) zugelassen, wie sie
in der Praxis tatsächlich vorkommen\begingroup\GPbothways{orig-182}\footnote{Für die rechtwinkligen Dreiecke hatte schon \textsc{Klügel} diese Erweiterung vorgenommen, \textit{Analytische Trigonometrie}, Braunschweig 1770.}\endgroup. Aber schon in der \textit{Theoria motus corporum coelestium}, die 1809 erschienen war, hatte er im Art. 54 auf die allgemeinste
Auffassung des sphärischen Dreiecks hingewiesen, bei der weder Seiten
noch Winkel irgend welchen Beschränkungen unterworfen seien; die ausführlichere
Darstellung, die er in Aussicht stellte, ist aber weder veröffentlicht
\Xleaf{orig}{en}{413}{IV 82}\ArithmeticHead{82}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}worden, noch hat sich im Nachlass etwas darüber gefunden. Später hat
\textsc{Möbius}, auch hier in den Spuren von \textsc{Gauss} wandelnd, die Untersuchung für
Bogen und Winkel durchgeführt, die bis \(360^0\) reichen\begingroup\GPbothways{orig-183}\footnote{A. F. \textsc{Möbius}, \textit{Über eine neue Behandlungsweise der analytischen Sphärik}, Abhandlungen bei Begründung der Königl. Sächs. Gesellschaft der Wissenschaften, herausgegeben von der \textsc{Jablonowski}schen Gesellschaft d. W., Leipzig 1846, S.~45, Werke II, S.~1.}\endgroup, zur vollen Allgemeinheit
ist aber erst \textsc{Study} (1893) gelangt\begingroup\GPbothways{orig-184}\footnote{E. \textsc{Study}, \textit{Sphärische Trigonometrie, orthogonale Substitutionen und elliptische Funktionen}, Leipziger Abhandlungen, Bd. 21, 1893.}\endgroup.
\par
Die vier Fundamentalformeln der sphärischen Trigonometrie lauten in
der Gestalt, die \textsc{Gauss} sich zu seinem Gebrauch aufgezeichnet hatte und die
er für die angemessenste hielt (Brief an \textsc{Schumacher} vom 26. September 1844,
Br. G.-Sch., IV, S.~310):
\[
\begin{gathered}
\cos a=\cos b\cos c+\sin b\sin c\cos A,\\
\sin a\sin B=\sin b\sin A,\\
\cos A\cos c=\operatorname{cotang}b\sin c-\operatorname{cotang}B\sin A,\\
\cos A=-\cos B\cos C+\sin B\sin C\cos a.
\end{gathered}
\]
\noindent Sie sind nebst den zugehörigen, ebenfalls von \textsc{Gauss} angegebenen Differentialformeln
in die Sammlung von Hülfstafeln aufgenommen worden, die \textsc{Warnstorff}
1845 als neue Ausgabe der von \textsc{Schumacher} 1822 veröffentlichten
Tafeln herausgegeben hat\begingroup\GPbothways{orig-185}\footnote{G. H. L. \textsc{Warnstorff}, \textit{Sammlung von Hülfstafeln}, Altona 1845, S.~132. Die Formeln werden dort nicht ausdrücklich als von \textsc{Gauss} herrührend bezeichnet, während das bei den anderen Beiträgen von \textsc{Gauss} geschehen ist, z. B. bei den Tafeln für barometrisches Höhenmessen; vgl. W. IX, S.~456.}\endgroup. Man findet hier auch eine Anweisung, die dritte
Formel dem Gedächtnis einzuprägen, die \textsc{Gauss}, wie \textsc{Wittstein} berichtet\begingroup\GPbothways{orig-186}\footnote{Th. \textsc{Wittstein}, \textit{Lehrbuch der Elementar-Mathematik}, 2. Band, 2. Abteilung, Hannover 1862, S.~146: die betreffende Stelle ist abgedruckt W. X\textsubscript{1}, S.~457.}\endgroup,
seinen Zuhörern mitzuteilen pflegte.
\par
Im Art. 54 der \textit{Theoria motus} (1809) hatte \textsc{Gauss} ohne Beweis vier Gleichungen
zwischen den sechs Stücken eines sphärischen Dreiecks angegeben,
die er als nützlich für die Auflösung eines solchen Dreiecks bezeichnete, wenn
eine Seite und die anliegenden Winkel gegeben sind. Gefunden hatte er
diese Gleichungen, wie es scheint, auf dem Umwege von Betrachtungen über
die Frage, wie man die Gleichungen zwischen den Stücken eines sphärischen
Dreiecks auf Gleichungen zwischen den Stücken eines ebenen Dreiecks
\Xleaf{orig}{en}{414}{IV 83}\ArithmeticHead{83}{R}{ELEMENTARE UND ANALYTISCHE GEOMETRIE.}\setcounter{footnote}{0}\nobreak{}zurückführen könne (W. IV, S.~404). Später hat er in dem Brief an \textsc{Gerling} vom
18. Februar 1815 eine einfache Herleitung gegeben (W. VIII, S.~289); dabei
findet man zugleich die richtigen Vorzeichen der linken Seiten, die, wie \textsc{Gauss}
bereits in der \textit{Theoria motus} bemerkt hatte, bei Ausdehnung der Stücke über
\(180^0\) besonders bestimmt werden müssen.
\par
\textsc{Delambre} hat in der ausführlichen Besprechung der \textit{Theoria motus}, die
er in der \textit{Connaissance des temps pour l’an} 1812, Paris, juillet 1810, veröffentlicht
hat, darauf hingewiesen (S.~451), dass er jene Formeln schon im
Jahre 1807 bekannt gemacht habe\begingroup\GPbothways{orig-187}\footnote{\textit{Connaissance des temps pour l’an} 1809, Paris avril 1807, S.~445. Auch \textsc{Delambre} hat die Formeln ohne Beweis mitgeteilt. Ein Beweis ist zuerst von K. B. \textsc{Mollweide} gegeben worden, der die Formeln selbständig gefunden hat, \textit{Zusätze zur ebenen und sphärischen Trigonometrie}, Monatliche Correspondenz, Bd. 18, 1808, S.~394.}\endgroup. Er fügt hinzu: »Quand j’eus trouvé ces
formules, j’en cherchai des applications qui pouvaient être vraiment utiles;
n’en voyant aucune je les donnai simplement comme curieuses«, und wiederholt
dreimal, dass er ihnen die \textsc{Neper}schen Analogien vorziehe (S.~364, 370,
385). Eine Erfahrung von mehr als hundert Jahren hat gezeigt, dass die
»\textsc{Delambre}schen Gleichungen« für die Auflösung der sphärischen Dreiecke
wahrhaft nützlich sind\begingroup\GPbothways{orig-188}\footnote{Vgl. E. \textsc{Hammer}, \textit{Lehr- und Handbuch der ebenen und sphärischen Trigonometrie}, 4. Aufl., Stuttgart 1916, S.~479, 481.}\endgroup; im Besonderen werden sie in der Geodäsie bei der
Berechnung der \textsc{Soldner}schen (rechtwinklig-sphärischen) Koordinaten angewandt\begingroup\GPbothways{orig-189}\footnote{Vgl. W. \textsc{Jordan}, \textit{Handbuch der Vermessungskunde}, Bd. III, 4. Aufl., Stuttgart 1896, S.~259.}\endgroup.
\par
Für den \textsc{Legendre}schen Satz von der Zurückführung eines kleinen sphärischen
Dreiecks auf ein ebenes Dreieck mit eben so langen Seiten sei auf
den fünften Abschnitt dieses Aufsatzes (Nr. 30) verwiesen. Hier möge nur
noch die zierliche Lösung der Aufgabe erwähnt werden, den Ort der Spitze
eines sphärischen Dreiecks auf gegebener Grundseite und mit gegebenem
Inhalt zu finden, die \textsc{Gauss} in dem Briefe an \textsc{Schumacher} vom 6. Januar 1842
entwickelt hat (W. VIII, S.~293). Sie gehört in die Zeit der »geometrischen
Nachblüte«, aus der die Mehrzahl der Untersuchungen herrührt, über die in
diesem Abschnitt berichtet worden ist.
\begin{center}\rule{0.24\textwidth}{0.3pt}\end{center}
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{415}{IV 84}\ArithmeticHead{84}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{orig-IV-h8}\textls[100]{Abschnitt V.}\par\smallskip
\textbf{Die allgemeine Lehre von den krummen Flächen.}\par\medskip
\Xplace{orig-IV-s28}\textbf{28.}\par\smallskip
\textls[100]{Entwicklung der Grundgedanken bis zum Jahre 1816.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Ähnlich wie im 17. Jahrhundert aus den Bedürfnissen der Mechanik die
Infinitesimalrechnung hervorgegangen ist, verdankt im 19. Jahrhundert die
allgemeine Lehre von den krummen Flächen ihre Entstehung der Geodäsie.
In beiden Fällen hat sich aus der angewandten Mathematik ein neuer, lebensfähiger
Zweig der reinen Mathematik losgelöst, hat ein selbständiges Dasein
gewonnen und sich zu einem ausgedehnten, reich gegliederten Inbegriff theoretischer
Untersuchungen ausgestaltet.
\par
Die Frage nach der Gestalt und der Grösse der Erde hatte die Astronomen,
Physiker und Mathematiker während des 18. Jahrhunderts lebhaft beschäftigt,
ja die grossen Gradmessungen in Lappland (1736—1737) und Peru
(1735—1741) hatten die Aufmerksamkeit aller Gebildeten erregt. Handelte
es sich hier um einen rein wissenschaftlichen Gegenstand, so gewann die
Geodäsie bald auch praktische Wichtigkeit. Die Einführung des metrischen
Systems veranlasste die Gradmessung von \textsc{Méchain} und \textsc{Delambre} zwischen
Dünkirchen und Barcelona (1792—1798). Dazu kamen die Anforderungen
der Heeresführung und der Steuerverwaltung, die eine planmässige Triangulierung
der Staaten nötig machten. Hand in Hand mit der Ausdehnung der
geodätischen Messungen ging die Ausbildung und Verfeinerung der mathematischen
Hilfsmittel.
\par
Im Jahre 1816 hatte \textsc{Schumacher}, seit 1815 Leiter der Sternwarte zu
Altona, vom König Friedrich VI. von Dänemark den Auftrag erhalten, Gradmessungen
im Meridian von Skagen bis Lauenburg und im Parallel von
Kopenhagen bis zur Westküste Jütlands als Grundlage für eine spätere Triangulierung
auszuführen. Als \textsc{Schumacher} sogleich bei \textsc{Gauss} anfragte, ob es
sich ermöglichen liesse, den Meridianbogen durch das Königreich Hannover
fortzusetzen und so den Anschluss an die Dreiecke des preussischen
\Xleaf{orig}{en}{416}{IV 85}\ArithmeticHead{85}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}Generalstabs zu gewinnen, antwortete dieser am 5. Juli 1816 mit einer bei ihm ungewöhnlichen
Wärme des Tones:
\par
»Vor allen Dingen meinen herzlichen Glückwunsch zu der herrlichen,
grossen Unternehmung, die Sie mir in Ihrem letzten Briefe ankündigen.
Diese Gradmessung in den k. dänischen Staaten wird uns, an sich schon,
über die Gestalt der Erde schöne Aufschlüsse geben. Ich zweifle indessen
gar nicht, dass es in Zukunft möglich zu machen sein wird, Ihre Messungen
durch das Königreich Hannover südlich fortzusetzen.\ .\ .\ .\quad Über die Art, die
gemessenen Dreiecke im Kalkül zu behandeln, habe ich mir eine Methode
entworfen, die aber für einen Brief viel zu weitläufig würde. In Zukunft
.\ .\ .\ werde ich mit Ihnen darüber ausführlich konferieren: ja ich erbiete
mich, die Berechnung der Hauptdreiecke selbst auf mich zu nehmen« (W. IX,
S.~345).
\par
Dass \textsc{Gauss} Freude an geodätischen Messungen und Rechnungen hatte,
lässt sich bis in die Frühzeit hinein verfolgen. Zum Beispiel beteiligte er
sich im August und September 1803 an den Beobachtungen der Pulversignale,
die v. \textsc{Zach} auf dem Brocken veranstaltete, und lieferte um dieselbe Zeit
Berechnungen für die von dem preussischen Generalmajor v. \textsc{Lecoq} vorgenommene
trigonometrische Aufnahme Westfalens\begingroup\GPbothways{orig-190}\footnote{Näheres hierüber findet man in dem Aufsatz von A. \textsc{Galle} über die geodätischen Arbeiten von \textsc{Gauss}, Werke XI\textsubscript{2}, Abh. 3.}\endgroup.
\par
Als \textsc{Gauss} im September 1812 v. \textsc{Zach} auf der Sternwarte Seeberg bei
Gotha besuchte, fand er (T. Nr. 142) seine Auflösung der Aufgabe, die Anziehung
eines elliptischen Sphäroids zu bestimmen, die er 1813 veröffentlicht
hat (W. V, S.~1). In der Selbstanzeige sagt er, die Auflösung sei so ausführlich
dargestellt, um sie »auch weniger geübten Lesern verständlich zu
machen, denen diese für die Gestalt der Erde so interessanten Untersuchungen
bisher ganz unzugänglich waren« (W V, S.~217).
\par
Dass \textsc{Gauss} sich in der Zeit zwischen 1812 und 1816 mit der Lehre von
den kürzesten Linien auf dem elliptischen Sphäroid beschäftigt hat, zeigt schon
der vorhin angeführte Brief an \textsc{Schumacher} vom 5. Juli 1816. Dazu kommen
die Briefe an \textsc{Olbers} vom 13. Januar 1821 (W. IX, S.~367) und an \textsc{Bessel}
vom 11. März 1821 und 15. November 1822 (Br. G.-\textsc{Bessel}, S.~380 und 410),
in denen er bemerkt, er habe seine Theorie der Behandlung der Messungen
\Xleaf{orig}{en}{417}{IV 86}\ArithmeticHead{86}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}auf der Oberfläche der Erde schon seit geraumer Zeit entwickelt; seine Andeutungen
lassen erkennen, dass er damit das in den artt. 11 und 16 der
\textit{Untersuchungen über Gegenstände der höheren Geodäsie} (W. IV, S.~274 und
286) dargelegte Verfahren meinte. Auch erklärt er in der Selbstanzeige der
zweiten Abhandlung über Gegenstände der höheren Geodäsie vom 28. September
1846: »Der Verfasser, welcher alle diese Untersuchungen schon vor
mehr als dreissig Jahren zu seinem Privatgebrauch durchgeführt und nur bisher
zur Veröffentlichung noch keine Veranlassung gefunden hatte .\ .\ .« (W. IV, S.~353).
\par
\textsc{Gauss} hat jedoch damals noch mehr besessen. Er kannte zunächst die
in dem Brief an \textsc{Schumacher} vom 21. November 1825 (W. VIII, S.~401) erwähnte
Verallgemeinerung des \textsc{Legendre}schen Lehrsatzes von der Zurückführung
eines kleinen sphärischen Dreiecks auf ein ebenes Dreieck mit eben
so langen Seiten. Ferner wird schon in § 10 der \textit{Theoria attractionis corporum
sphaeroidicorum ellipticorum} (1813) auf die Lehre von der Abbildung der krummen
Flächen hingewiesen (W. V, S.~14). Im Frühjahr 1816 hatte \textsc{Gauss} als
Preisaufgabe für die neue, von v. \textsc{Lindenau} und \textsc{Bohnenberger} begründete
»Zeitschrift für Astronomie und verwandte Wissenschaften« die Aufgabe vorgeschlagen,
zwei krumme Flächen mit Erhaltung der Ähnlichkeit in den kleinsten
Teilen auf einander abzubilden\begingroup\GPbothways{orig-191}\footnote{Hierauf beziehen sich die Briefe von v. \textsc{Lindenau} an \textsc{Gauss} vom 18. und 28. Juni 1816 (Briefe im \textsc{Gauss}-Archiv); die Briefe von \textsc{Gauss} an v. \textsc{Lindenau} scheinen vernichtet worden zu sein, vgl. Br. G.-\textsc{Bolyai}, S.~156 (Brief von \textsc{Sartorius} v. \textsc{Waltershausen} an W. \textsc{Bolyai} vom 12. August 1856).}\endgroup. Der Brief an \textsc{Schumacher} vom 5. Juli 1816
(W. VIII, S.~370) beweist, dass er ihre Lösung besass; übrigens hat er diese
in einer gleichzeitig niedergeschriebenen Aufzeichnung angegeben (W. VIII,
S.~371). Unmittelbar darauf folgt (Handbuch 16 Bb, S.~71) das »schöne Theorem«,
dass einander entsprechende Stücke von Biegungsflächen, wenn sie auf
die Himmelskugel mittels paralleler Normalen abgebildet werden, auf der
Kugel Flächenstücke gleichen Inhalts ergeben (W. VIII, S.~372). Hierin liegt
die Erhaltung der Gesamtkrümmung eines Flächenstückes gegenüber Biegungen.
Aber auch der Begriff, freilich nicht der Name, des Krümmungsmasses lässt
sich bis in die Zeit zwischen 1813 und 1816 zurückverfolgen, denn eine Notiz
aus dieser Zeit bringt den Satz, dass bei jener Abbildung auf die Kugel vom
Halbmesser Eins das Verhältnis des Bildes eines Flächenelementes zu diesem
selbst gleich dem Produkte der Hauptkrümmungen ist (W. VIII, S.~367).
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{418}{IV 87}\ArithmeticHead{87}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Zusammenfassend und in einigen Punkten ergänzend kann man die Ergebnisse
aus der allgemeinen Lehre von den krummen Flächen, zu denen \textsc{Gauss}
bis zum Jahre 1816 gelangt war, etwa folgendermassen darstellen:
\par
1. Auffassung der kartesischen Koordinaten eines Punktes einer krummen
Fläche als Funktionen von zwei Hilfsgrössen (\textit{Theoria attractionis}, § 10, W. V,
S.~14), Abbildung krummer Flächen (ebenda), Abbildung mittels paralleler Normalen
auf die Kugel vom Halbmesser Eins (W. VIII, S.~367)\begingroup\GPbothways{orig-192}\footnote{Die Beziehung der Richtungen im Raume auf die Punkte der Einheitskugel findet sich schon in der Scheda Ac, Varia, begonnen Nov. 1799, S.~3.}\endgroup, konforme Abbildung
zweier krummer Flächen auf einander (W. VIII, S.~370).
\par
2. Abwicklung oder Biegung krummer Flächen als besonderer Fall der
Abbildung; Begriff der Gesamtkrümmung eines Flächenstücks, Begriff des
einem Punkte der Fläche zugeordneten Krümmungsmasses, Erhaltung des
Krümmungsmasses gegenüber Biegungen (W. VIII, S.~376, 372).
\par
3. Die Haupteigenschaften der kürzesten Linien auf krummen Flächen,
genauere Untersuchung für das elliptische Sphäroid (W. IX, S.~72—77), Verallgemeinerung
des \textsc{Legendre}schen Theorems auf beliebige Flächen (W. VIII,
S.~401).
\par
Man erkennt, dass bereits in der Zeit zwischen 1812 und 1816 die Fundamente
für das Gebäude der \textit{Disquisitiones generales} gelegt worden sind. Diese
Leistung tritt jedoch erst in das rechte Licht, wenn man sich die gesamte
Tätigkeit von \textsc{Gauss} während jenes Zeitraumes vergegenwärtigt.
\par
In der reinen Mathematik hatte das Jahr 1812 mit der Veröffentlichung
des ersten Teiles der Untersuchungen über die hypergeometrische Reihe begonnen
(W. III, S.~123). Im Dezember 1815 und im Januar 1816 wurden
der Göttinger Gesellschaft die beiden neuen Beweise für den Fundamentalsatz
der Algebra vorgelegt (W. III, S.~31 und 57). Für die Zahlentheorie ist die
im Februar 1817 vorgelegte Abhandlung über die quadratischen Reste zu
nennen, die den fünften und den sechsten Beweis für das Reziprozitätsgesetz
enthält (W. II, S.~47); auch die Lehre von den biquadratischen Resten ist
damals gefördert worden, wie aus den Briefen an \textsc{Bessel} vom 23. Dezember
1816 (W. X\textsubscript{1}, S.~76) und an \textsc{Dirichlet} vom 30. Mai 1828 (W. II, S.~516)
hervorgeht. Aus der Geometrie sind die Untersuchungen zur Flächentheorie
bereits erwähnt worden. Dazu kommen aus dem Jahre 1816 zwei
\Xleaf{orig}{en}{419a}{IV 88a}\ArithmeticHead{88}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\nobreak{}Besprechungen von Versuchen, das Parallelenaxiom zu beweisen (W. IV, S.~363,
VIII, S.~170). Wie wir gesehen haben, wusste \textsc{Gauss} hier mehr, als er öffentlich
auszusprechen für gut fand; er war gerade damals zur nichteuklidischen
Trigonometrie durchgedrungen (W. VIII, S.~176).
\par
Die Abhandlung über die mechanische Quadratur vom 16. September
1814 bildet den Übergang zur angewandten Mathematik (W. III, S.~163). In
diese selbst gehört die Bestimmung der Anziehung der homogenen elliptischen
Sphäroide vom 18. März 1813 (W. V, S.~1). Im Anschluss an die Beobachtungen
des Kometen vom Jahre 1813 wurde die \textit{Theoria motus} nach der
Seite der parabolischen Bahnen ergänzt; die betreffende Abhandlung ist vorgelegt
am 10. September 1813 (W. VI, S.~25). Ferner sind anzuführen zahlreiche,
meistens in den Göttinger Anzeigen veröffentlichte astronomische Rechnungen
und Beobachtungen (W. VI, S.~354—392). Die Untersuchungen aber,
denen \textsc{Gauss} während der Zeit von 1810 bis 1818 wohl den grössten Teil
seiner Zeit und Kraft gewidmet hat, die Störungen der Pallas, sind nicht abgeschlossen
worden; erst im Jahre 1906 hat \textsc{Brendel} die Bruchstücke herausgegeben
(W. VII, S.~439—600).
\par
»In jener Zeit« schreibt \textsc{Sartorius von Waltershausen} (S.~50), »schien
ihm keine Anstrengung des Geistes und des Körpers zu gross, um eine Reihe
von Arbeiten durchzuführen, dazu bestimmt, die Wissenschaft des 19. Jahrhunderts
zu reformieren und ihr Fundamente zu unterbreiten, deren Festigkeit
erst von künftigen Geschlechtern anerkannt und gewürdigt werden wird«.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{419b}{IV 88b}\ArithmeticHead{88}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\begin{center}
\Xplace{orig-IV-s29}\textbf{29.}\par\smallskip
\textls[100]{Die Kopenhagener Preisschrift} (1822).
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}So lebhaft der Anteil war, den \textsc{Gauss} an den Gradmessungen nahm, so
warm er die Nachricht von \textsc{Schumachers} Unternehmen begrüsst hatte, so hat
er sich doch über den Vorschlag, den Meridian durch Hannover fortzusetzen,
zurückhaltend geäussert. »In diesem Augenblick«, schreibt er am 5. Juli 1816,
»kann ich zwar solchen Wunsch in Hannover noch nicht in Anregung bringen,
da erst die Astronomie selbst noch so grosser Unterstützung bedarf: allein ich
bin überzeugt, dass demnächst unsere Regierung, die auch die Wissenschaften
gern unterstützt, dem glorreichen Beispiel Ihres trefflichen Königs folgen
werde« (W. IX, S.~345). In der Tat näherte sich zu dieser Zeit der lange
\Xleaf{orig}{en}{420}{IV 89}\ArithmeticHead{89}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}hingezogene Neubau der Göttinger Sternwarte der Vollendung, und \textsc{Gauss} war
im April und Mai 1816 in München gewesen, um mit \textsc{Reichenbach} und \textsc{Steinheil}
wegen der neu zu beschaffenden Messwerkzeuge zu verhandeln. Im
Herbst des Jahres hat er dann seinen Einzug in die Räume gehalten, die er
fast 40 Jahre innehaben sollte.
\par
\textsc{Gaede} hat auf Grund der Akten dargelegt, wie der »welterfahrene und
geschäftsgewandte« \textsc{Schumacher} (Br. G.-Sch. I, S.~190) in jahrelangen Verhandlungen
die Schwierigkeiten überwand, die sich seinem zum »Sollizitieren«
wenig geneigten und geeigneten Freunde (Br. G.-Sch. I, S.~142) entgegenstellten,
bis dieser endlich durch die Kabinettsordre Georgs IV., Königs von
England und Hannover, vom 9. Mai 1820 den Auftrag zur Ausführung der
Gradmessung erhielt\begingroup\GPbothways{orig-193}\footnote{Vgl. \textsc{Gaede}, \textit{Beiträge zur Kenntnis von Gauss’ praktisch-geodätischen Arbeiten}, Zeitschrift für Vermessungswesen, Bd. 14, 1885; auch als besondere Schrift, Karlsruhe 1885 erschienen.}\endgroup. Die Messungen im Felde haben fünf Arbeitsjahre,
1821 bis 1825, erfordert, und im Frühjahr 1827 folgte noch die astronomische
Bestimmung des Breitenunterschiedes der Sternwarten zu Göttingen und zu
Altona. Nunmehr wurde durch die Kabinettsordre vom 25. März 1828 die
Triangulation des ganzen Königreichs Hannover befohlen, und \textsc{Gauss} am
14. April vom Ministerium mit der Leitung beauftragt. Wenn er auch an
den Aufnahmen im Feld nicht mehr teilnahm, so erwuchs ihm doch aus den
Messungsergebnissen eine grosse und öde Rechenarbeit, die erst mit dem
Jahre 1848 zum Abschluss gekommen ist. Wiederholt hat \textsc{Gauss} beklagt,
wie sehr er dadurch in seinen wissenschaftlichen Untersuchungen gehemmt
werde. »Gewiss ist, dass wenn meine Lage immer die nämliche bleibt, ich
den grössern Teil meiner früheren theoretischen Arbeiten, denen noch, der
einen mehr, der andern weniger an der Vollendung fehlt, und die von solcher
Art sind, dass Vollendung sich nicht erzwingen lässt, wenn man eben will,
mit ins Grab nehmen werde. Denn etwas Unvollendetes kann und mag ich
einmal nicht geben« (Brief an \textsc{Bessel} vom 15. November 1822, Br. G.-\textsc{Bessel}
S.~410). Nur wer sich in eine solche Lage und Stimmung zu versetzen vermag,
wird verstehen, wie es gekommen ist, dass \textsc{Gauss} nur einen Teil seiner
umfangreichen Untersuchungen über die allgemeine Lehre von den krummen
Flächen ausgearbeitet und bekanntgegeben hat.
\par
Wir verdanken es wiederum \textsc{Schumacher}, dass \textsc{Gauss} mit der Veröffentlichung
\Xleaf{orig}{en}{421}{IV 90}\ArithmeticHead{90}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}seiner Entdeckungen einen Anfang machte. Wie schon erwähnt
wurde, hatte \textsc{Gauss} in dem Briefe vom 5. Juli 1816 von einer Preisfrage erzählt,
die er für die neue astronomische Zeitschrift vorgeschlagen hatte, die
aber nicht gewählt worden war. »Mir war eine interessante Aufgabe eingefallen«,
schreibt er, »nämlich: \textls[100]{allgemein} eine gegebene Fläche so auf einer
andern (gegebenen) zu projizieren (abzubilden), dass das Bild dem Original in
den kleinsten Teilen ähnlich werde. Ein spezieller Fall ist, wenn die erste
Fläche eine Kugel, die zweite eine Ebene ist. Hier sind die stereographische
und die merkatorische Projektionen partikuläre Auflösungen. Man will aber
die \textls[100]{allgemeine} Auflösung, worunter alle partikulären begriffen sind, für
jede Arten von Flächen. Es soll darüber in dem Journal philomathique bereits
von \textsc{Monge} und \textsc{Poinsot} gearbeitet sein (wie \textsc{Burckhardt} an \textsc{Lindenau}
geschrieben hat), allein da ich nicht genau weiss wo, so habe ich noch nicht
nachsuchen können und weiss daher nicht, ob jener Herren Auflösungen ganz
meiner Idee entsprechen und die Sache erschöpfen« (W. VIII, S.~370)\begingroup\GPbothways{orig-194}\footnote{Weder in dem Bulletin de la société philomathique noch in den sonstigen Veröffentlichungen von \textsc{Monge} und \textsc{Poinsot} hat sich eine auf die konforme Abbildung bezügliche Stelle finden lassen. Vielleicht hat \textsc{Burckhardt} an \textsc{Poissons} Note: \textit{Sur les surfaces élastiques} gedacht, die im Bulletin, année 1814, S.~47 steht und in deren erstem Teil biegsame, unausdehnbare Flächen betrachtet werden. Die Note ist ein Auszug aus einer Abhandlung, die \textsc{Poisson} am 1. August 1814 gelesen hatte und die in dem zweiten Teil der Mémoires de l’Institut, année 1812, Paris 1816, S.~167 erschienen ist.}\endgroup.
\par
\textsc{Schumacher} benutzte die erste sich ihm darbietende Gelegenheit und
veranlasste, dass die Kopenhagener Sozietät der Wissenschaften im Jahre 1820
für 1821 die Preisaufgabe stellte, »generaliter superficiem datam in alia superficie
ita exprimere, ut partes minimae imaginis archetypo fiant similes«. Nachdem
keine Abhandlung eingelaufen war, wurde die Aufgabe für 1822 erneuert.
Als \textsc{Schumacher} am 4. Juni 1822 \textsc{Gauss} davon benachrichtigte (Br. G.-Sch. I,
S.~267), antwortete dieser am 10. Juni: »Es tut mir leid, die Wiederholung
Ihrer Preisfrage erst jetzt zu erfahren .\ .\ .\ aber so lange die praktischen
Messungsarbeiten dieses Jahres dauern, kann ich natürlich an eine subtile
theoretische Ausarbeitung gar nicht denken« (Br. G.-Sch. I, S.~270). Am
25. November d. J. fragte er bei seinem Freunde an, bis wann die Preisarbeit
eingesendet werden müsse (Br. G.-Sch. I, S.~293), und nachdem dieser erwiedert
hatte, bis Ende des Jahres, schickte ihm \textsc{Gauss} am 11. Dezember 1825 seine
Ausarbeitung (Br. G.-Sch. I, S.~297). Am 23. Juli 1823 konnte \textsc{Gauss} melden,
\Xleaf{orig}{en}{422}{IV 91}\ArithmeticHead{91}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}dass er den Preis erhalten habe (Br. G.-Sch. I, S.~317). Da die Kopenhagener
Gesellschaft sich mit dem Druck der gekrönten Arbeiten nicht befasste, ist
die Abhandlung erst 1825 im dritten und letzten Hefte der von \textsc{Schumacher}
herausgegebenen Astronomischen Abhandlungen erschienen (W. IV, S.~189;
vgl. auch Br. G.-Sch. II, S.~5—7, 17, 22).
\par
Der Begriff der Abbildung steht im Mittelpunkt der \textsc{Gauss}schen Lehre
von den krummen Flächen. »Sie haben ganz Recht«, schreibt \textsc{Gauss} am
11. Dezember 1825 an \textsc{Hansen}, »dass bei allen Kartenprojektionen die Ähnlichkeit
der kleinsten Teile die \textls[100]{wesentliche} Bedingung ist, die man nur in
ganz speziellen Fällen und Bedürfnissen hintansetzen darf. Es wäre wohl
zweckmässig, den Darstellungen, die jener Bedingung Genüge leisten, einen
eigenen Namen zu geben. Inzwischen, allgemein betrachtet, ist sie doch nur
eine Unterabteilung des Generalbegriffs von Darstellung einer Fläche auf einer
andern, die in der Tat \textls[100]{gar nichts weiter} enthält, als dass jedem Punkt der
einen nach irgend einem stetigen \textls[100]{Gesetz} ein Punkt der andern korrespondieren
soll. Es mag wohl etwas Anstrengung kosten, sich zu diesem allgemeinen
Begriff zu erheben; dann aber fühlt man sich auch wirklich auf einem
höhern Standpunkt, wo alles in vergrösserter Klarheit erscheint.\ .\ .\ .\quad Man
kann leicht zeigen, dass, wie allgemein dieser Begriff sei, doch allemal jeder
unendlich kleine Teil (mit Ausnahme der Stellen an singulären Punkten oder
Linien) wahrhaft perspektivisch dargestellt wird, entweder mit völliger Ähnlichkeit,
so wie perspektivische Darstellung auf paralleler Tafel, oder mit halber
Ähnlichkeit, in der in einem Sinn eine Verkürzung statt hat« (Brief im \textsc{Gauss}-Archiv).
\par
Für die Abbildungen, bei denen völlige Ähnlichkeit stattfindet, hat \textsc{Gauss}
im Jahre 1843 das Beiwort \textls[100]{konform} vorgeschlagen (W. IV, S.~262); für den
besonderen Fall der Abbildung des Erdsphäroids auf die Ebene hatte schon
\textsc{Schubert} (1789) von einer projectio conformis gesprochen\begingroup\GPbothways{orig-195}\footnote{F. Th. \textsc{Schubert}, \textit{De projectione sphaeroidis ellipticae geographica}, Nova acta acad. sc. Petrop., t. 5 ad annum 1787, Petersburg 1789, S.~130.}\endgroup. Den Satz, dass
eine beliebige stetige Abbildung, von singulären Stellen abgesehen, im Unendlichkleinen
projektiv ist, hat wohl \textsc{Tissot} (1859) zuerst bekannt gemacht\begingroup\GPbothways{orig-196}\footnote{A. \textsc{Tissot}, \textit{Sur les cartes géographiques}, C. R. t. 49, Paris 1859, S.~673.}\endgroup.
\par
Die konforme Abbildung hat eine Vorgeschichte. Schon die Griechen
\Xleaf{orig}{en}{423}{IV 92}\ArithmeticHead{92}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}kannten und benutzten die stereographische Projektion der Kugel auf die
Ebene, und \textsc{Gerhard Mercator} (1512—1594) hatte die nach ihm benannte
Abbildung hinzugefügt. \textsc{Lambert} (1772) war dann zu dem allgemeinen Begriff
solcher Abbildungen der Kugel auf eine Ebene gelangt, bei denen die Ähnlichkeit
in den kleinsten Teilen erhalten bleibt, und hatte verschiedene neue
Projektionen dieser Art angegeben, die noch heute bei der Herstellung geographischer
Karten verwendet werden\begingroup\GPbothways{orig-197}\footnote{J. H. \textsc{Lambert}, \textit{Anmerkungen und Zusätze zur Entwerfung der Land- und Himmelscharten}, erschienen in den \textit{Beyträgen zum Gebrauch der Mathematik}, 3. Teil, Berlin 1772, S.~195—199.}\endgroup.
\par
\textsc{Lambert} hat in seiner Abhandlung auch die Formeln für die allgemeine
konforme Abbildung einer Kugel auf eine Ebene mitgeteilt, die er \textsc{Lagrange}
verdankte. Dieser geht aus von der bekannten Form für das Quadrat des
Linienelementes der Kugel
\begin{equation}ds^2=dp^2+\cos^2 p\mathbin{.}d\lambda^2,\tag*{(1)}\end{equation}
\noindent die er durch die Substitution
\begin{equation}\mu=\log\operatorname{tang}(45^0+\tfrac12 p)\tag*{(2)}\end{equation}
\noindent auf die Form
\begin{equation}ds^2=\cos^2 p\,(d\lambda^2+d\mu^2)\tag*{(3)}\end{equation}
\noindent bringt. Die Forderung, dass die Kugel konform auf die \(xy\)-Ebene abgebildet
werden soll, führt nunmehr zu der Gleichung
\begin{equation}dx^2+dy^2=\varphi(\lambda,\mu)(d\lambda^2+d\mu^2),\tag*{(4)}\end{equation}
\noindent die, wie die von \textsc{Lagrange} bei Untersuchungen aus der Zahlentheorie häufig
benutzte Identität
\begin{equation}(A^2+B^2)(C^2+D^2)=(AD-BC)^2+(AC+BD)^2\tag*{(5)}\end{equation}
\noindent zeigt, erfüllt ist, wenn man
\begin{equation}dx=nd\lambda-md\mu,\quad dy=md\lambda+nd\mu\tag*{(6)}\end{equation}
\noindent setzt, und es ist daher, wie das \textsc{d’Alembert}sche Verfahren der linearen Verbindungen\begingroup\GPbothways{orig-198}\footnote{Vgl. P. \textsc{Stäckel}, \textit{Beiträge zur Geschichte der Funktionentheorie im 18. Jahrhundert}, Bibliotheca mathem. (3), 2, 1901, S.~113 und 119.}\endgroup{}
erkennen lässt, \(x+\sqrt{-1}\mathbin{.}y\) eine Funktion von \(\lambda+\sqrt{-1}\mathbin{.}\mu\) und
\Xleaf{orig}{en}{424}{IV 93}\ArithmeticHead{93}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}gleichzeitig \(x-\sqrt{-1}\mathbin{.}y\) eine Funktion von \(\lambda-\sqrt{-1}\mathbin{.}\mu\). Hieraus ergeben sich
endlich \(x\) und \(y\) als Funktionen von \(\lambda\) und \(\mu\), die der Gleichung (4) genügen.
\par
Bald darauf hat \textsc{Euler} in einer am 4. September 1775 der Petersburger
Akademie vorgelegten, 1778 veröffentlichten Abhandlung denselben Gegenstand
behandelt\begingroup\GPbothways{orig-199}\footnote{L. \textsc{Euler}, \textit{De repraesentatione superficiei sphaericae super plano}, Acta acad. sc. Petrop. t. 1 pro anno 1777; I, 1778, S.~107.}\endgroup. Er vermeidet den Kunstgriff, die Identität (5) heranzuziehen,
und gewinnt die Gleichungen (6) oder doch mit ihnen gleichbedeutende Gleichungen
unmittelbar aus der Forderung der Ähnlichkeit in den kleinsten
Teilen. Damit ist zugleich bewiesen, dass das Bestehen der Gleichungen (6)
nicht nur, wie bei \textsc{Lagrange}, hinreichend, sondern auch notwendig ist. Während
ferner \textsc{Lambert} aus den Formeln von \textsc{Lagrange} keinen Nutzen gezogen
hatte, gelingt es \textsc{Euler}, mit ihrer Hilfe besondere Lösungen der Aufgabe
herzuleiten.
\par
Ein Blick auf die vorstehenden Formeln lässt erkennen, dass das Verfahren
von \textsc{Lagrange} und \textsc{Euler} sich ohne weiteres auf den allgemeineren
Fall übertragen lässt, wo das Quadrat des Linienelementes der krummen Fläche,
die konform auf die Ebene abgebildet werden soll, auf die Gestalt
\begin{equation}ds^2=\psi(\lambda,\mu)(d\lambda^2+d\mu^2)\tag*{(7)}\end{equation}
\noindent gebracht werden kann. Für die Drehflächen, bei denen vermöge der Meridiane
und Parallelkreise
\begin{equation}ds^2=dp^2+G(p)d\lambda^2\tag*{(8)}\end{equation}
\noindent ist, gelingt das sofort durch die Substitution
\begin{equation}\mu=\int\frac{dp}{\sqrt{G(p)}}\mathpunct{\raisebox{.5ex}{.}}\tag*{(9)}\end{equation}
\noindent Auf diese Weise ist \textsc{Lagrange} 1781 zu den allgemeinen Formeln für die
konforme Abbildung einer Drehfläche auf eine Ebene gelangt; er hat davon
schöne Anwendungen gemacht\begingroup\GPbothways{orig-200}\footnote{J. L. \textsc{Lagrange}, \textit{Sur la construction des cartes géographiques}, Nouv. Mém. de l’Acad., année 1779, Berlin 1781, S.~161, 186; Oeuvres, t. 4, S.~635.}\endgroup.
\par
Der Fortschritt, den \textsc{Gauss} in der Preisschrift vom Jahre 1822 gemacht
hat, liegt darin, dass er zeigte, wie man bei einer \textls[100]{beliebigen} (reellen)
krummen Fläche, bei der das Quadrat des Linienelements in der allgemeinen
\Xleaf{orig}{en}{425a}{IV 94a}\ArithmeticHead{94}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}Form
\begin{equation}ds^2=E\,dp^2+2F\,dp\,dq+G\,dq^2\tag*{(10)}\end{equation}
\noindent gegeben ist, die besondere Form
\begin{equation}ds^2=\psi(\lambda,\mu)(d\lambda^2+d\mu^2)\tag*{(11)}\end{equation}
\noindent herstellen kann. Dies geschieht, indem die Gleichung
\begin{equation}ds^2=0\tag*{(12)}\end{equation}
\noindent integriert wird, oder was auf dasselbe hinauskommt, indem für zwei konjugiert
komplexe lineare Differentialformen, deren Produkt \(ds^2\) ist, die ebenfalls konjugiert
komplexen \textsc{Euler}schen Multiplikatoren ermittelt werden. Damit aber
erhält man zugleich die \textls[100]{allgemeine} konforme Abbildung der gegebenen
krummen Fläche auf die Ebene, sodass es des Verfahrens von \textsc{Lagrange} gar
nicht mehr bedarf, und während bei \textsc{Lagrange} das Imaginäre nur formal als
Mittel zur Integration der Gleichungen (6) auftrat, ist jetzt durch die Gleichung
\(ds^2=0\) der wahre Grund für das Auftreten von Funktionen komplexer Grössen
aufgedeckt.
\par
Wer sich der hier dargelegten Auffassung anschliesst, wird dem Urteil
\textsc{Jacobis} nicht beipflichten können, dass »der \textsc{Lagrange}schen Arbeit nur wenig
hinzuzusetzen war«\begingroup\GPbothways{orig-201}\footnote{C. G. \textsc{Jacobi}, \textit{Vorlesungen über Dynamik}, gehalten im W.-S.~1842/43, 2. Ausgabe, Berlin 1884, S.~215; vgl. auch Br. G.-Sch., III, S.~173, der beim Abdruck unterdrückte Name ist v. \textsc{Littrow}.}\endgroup. \textsc{Jacobi} hat auch beanstandet, dass \textsc{Gauss} diese Arbeit
nicht erwähnt habe; allein \textsc{Gauss} ist überhaupt nicht auf die Geschichte der
konformen Abbildung eingegangen, ebenso wie sich auch \textsc{Euler} aller Anführungen
enthalten hatte.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{425b}{IV 94b}\ArithmeticHead{94}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\begin{center}
\Xplace{orig-IV-s30}\textbf{30.}\par\smallskip
\textls[100]{Vorarbeiten zu den Allgemeinen Untersuchungen}\par
\textls[100]{über die krummen Flächen} (1822—1825).
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss} hatte der Kopenhagener Preisschrift als Kennwort den Ausspruch
\textsc{Newtons} mitgegeben: Ab his via sternitur ad maiora; diese Worte bilden
den Schluss der 1704 als Anhang zur Optik veröffentlichten Abhandlung \textit{De
quadratura curvarum}, in der \textsc{Newton} ältere Untersuchungen bekannt gab, die
ihn zur Fluxionsrechnung geführt hatten\begingroup\GPbothways{orig-202}\footnote{\textsc{J. Newton}, \textit{Opuscula mathematica}, rec. I. Castillioneus, vol. 1, Lausanne und Genf 1744, S.~244; es heisst wörtlich: »Et his principiis via ad maiora sternitur«.}\endgroup.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{426}{IV 95}\ArithmeticHead{95}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}
\indent Was waren die grösseren Dinge, zu denen die konforme Abbildung den
Weg bahnte? Eine Andeutung findet man im Art. 4 der Preisschrift: »Wenn
überdies [das Vergrösserungsverhältnis bei der Abbildung] \(m=1\) ist, wird eine
vollkommene Gleichheit [der einander entsprechenden Linienelemente] stattfinden,
und die eine Fläche sich auf die andere abwickeln lassen« (W. IV,
S.~195). Dass die Lehre von der Abwicklung oder Biegung der krummen
Flächen gemeint war, beweist eine Aufzeichnung, die \textsc{Gauss} am 13. Dezember
1822, zwei Tage, nachdem er die Beantwortung der Preisfrage an \textsc{Schumacher}
abgesandt hatte, begonnen und am 15. Dezember beendet hat (W. VIII,
S.~374—384). Sie führt den Titel: Stand meiner Untersuchung über die
Umformung der Flächen und zeigt, dass er damals für den besonderen Fall,
wo das Quadrat des Linienelementes vermöge der konformen Abbildung auf
die Form
\begin{equation}ds^2=m(dp^2+dq^2)\tag{1}\end{equation}
\noindent gebracht ist, die Rechnungen durchgeführt hat, die sich für den allgemeinen
Fall, wo
\begin{equation}ds^2=E\,dp^2+2F\,dp\,dq+G\,dq^2\tag{2}\end{equation}
\noindent ist, in den Artt. 9 und 10 der \textit{Disq. gen.} finden. Das Endergebnis besteht in
dem Lehrsatz, dass das Krümmungsmass der Fläche allein durch die Funktion
\(m(p,q)\) und deren erste und zweite partielle Ableitungen nach \(p\) und \(q\) ausgedrückt
werden kann. Hieraus folgt sogleich, dass das Krümmungsmass bei
den Biegungen einer Fläche erhalten bleibt.
\par
Wir haben gesehen, dass \textsc{Gauss} das »schöne Theorem« von der Erhaltung
des Krümmungsmasses oder genauer von der Erhaltung der Gesamtkrümmung
solcher Flächenstücke, die durch Biegung aus einander hervorgehen, bereits
im Jahre 1816 besass. Wenn man annimmt, dass er den vorstehenden aus
der \textls[100]{konformen Abbildung} fliessenden Beweis, der in der Aufzeichnung
vom Dezember 1822 als Ziel der Untersuchung erscheint, in der Zeit zwischen
1816 und 1822 gefunden hat, so entsteht die Frage, welches die ursprüngliche
Quelle für das Theorem gewesen ist. Aufzeichnungen aus der Zeit vor 1816,
die sich darauf beziehen, sind nicht vorhanden, es lässt sich jedoch sehr wahrscheinlich
machen, dass die Lehre von den \textls[100]{kürzesten Linien} auf krummen
Flächen den Zugang eröffnet hat.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{427}{IV 96}\ArithmeticHead{96}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}
\indent Die stärksten Gründe für diese Behauptung ergeben sich aus einem ersten
Entwurfe der \textit{Disq. gen.}, der den Titel führt: »\textit{Neue allgemeine Untersuchungen
über die krummen Flächen}« und der aus den letzten Monaten des Jahres 1825
stammt (W. VIII, S.~408—442). Es empfiehlt sich daher, zunächst die Entstehung
dieses Entwurfs zu schildern und jene Frage im Zusammenhang mit
dem Bericht über dessen Inhalt zu erörtern.
\par
Schon am 28. Juli 1823 hatte \textsc{Gauss}, an die kürzlich erfolgte Erteilung
des Kopenhagener Preises anknüpfend, zu \textsc{Olbers} bemerkt: »Sollte ich in
diesem Leben noch einmal in eine dem Arbeiten günstigere Lage kommen,
so werde ich diese Abhandlung [die Preisschrift] mit als Teil einer viel ausgedehnteren
Untersuchung verarbeiten« (Br. G.-O., 2, S.~252). Er meinte
damit ein grösseres, die Theorie und die Praxis der höheren Geodäsie behandelndes
Werk. Ein solcher Plan wird ausdrücklich in dem Brief an \textsc{Olbers}
vom 9. Oktober 1825 erwähnt. »Ich habe dieser Tage angefangen, in
Beziehung auf mein künftiges Werk über Höhere Geodäsie einen (sehr) kleinen
Teil dessen, was die krummen Flächen betrifft, in Gedanken etwas zu ordnen.
Allein ich überzeuge mich, dass ich bei der Eigentümlichkeit meiner ganzen
Behandlung des Zusammenhanges wegen gezwungen bin, \textls[100]{sehr weit auszuholen},
sodass ich sogar meine Ansicht über die Krümmungshalbmesser
bei \textls[100]{planen} Kurven vorausschicken muss. Ich bin darüber fast zweifelhaft
geworden, ob es nicht geratener sein wird, einen Teil dieser Lehren, der ganz
rein geometrisch (in analytischer Form) ist und Neues mit Bekanntem gemischt
in neuer Form enthält, erst besonders auszuarbeiten, es vielleicht von dem
Werke abzutrennen und als eine oder zwei Abhandlungen in unsere Commentationen
einzurücken. Indessen kann ich noch vorerst die Form der Bekanntmachung
auf sich beruhen lassen und werde einstweilen in dem zu Papier
bringen fortfahren« (W. VIII, S.~397, IX, S.~376)\begingroup\GPbothways{orig-203}\footnote{Vgl. auch den Brief an \textsc{Pfaff} vom 21. März 1825: »Nach Beendigung der Messungen werde ich darüber ein eigenes Werk, vermutlich von bedeutender Ausdehnung, ausarbeiten« (W. X 1, S.~250).}\endgroup.
\par
Die Briefe an \textsc{Schumacher} vom 21. November 1825 (W. VIII, S.~400) und
an \textsc{Hansen} vom 11. Dezember 1825 (Brief im \textsc{Gauss}-Archiv) zeigen, dass \textsc{Gauss}
bis gegen Ende des Jahres an dem Entwurf gearbeitet hat. Mit der Darstellung
des Krümmungsmasses bei geodätischen Polarkoordinaten, für die
\begin{equation}ds^2=dp^2+G\,dq^2\tag{3}\end{equation}
\Xleaf{orig}{en}{428}{IV 97}\ArithmeticHead{97}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}wird, hat er abgebrochen, augenscheinlich, weil er jetzt erkannte, dass es
möglich sei, eine entsprechende Formel für die allgemeine Form (2) des Quadrats
des Linienelementes aufzustellen. Bei der wirklichen Durchführung
dieses Gedankens, an die er sogleich ging, ist \textsc{Gauss} auf grosse Schwierigkeiten
gestossen. Er hat sie erst im Herbst 1826 überwunden. Hierüber
wird in der nächsten Nummer berichtet werden, in dieser Nummer wenden
wir uns zu den \textit{Neuen allgemeinen Untersuchungen}.
\par
Wie \textsc{Gauss} in dem Brief an \textsc{Olbers} vom 9. Oktober 1825 angekündigt
hatte, beginnen die \textit{Neuen allgemeinen Untersuchungen über die krummen Flächen}
mit den ihm eigentümlichen Ansichten über die Krümmung ebener Kurven
(artt. 1—6). Zwei Punkte sind dabei wesentlich, erstens dass er gerichtete
Gerade einführt und so die Frage der Vorzeichen klärt, zweitens, dass die
Krümmung der Kurven mittels derjenigen Abbildung auf den Kreis vom
Halbmesser Eins eingeführt wird, bei der Punkte mit parallelen Normalen
einander entsprechen.
\par
Zum Raume übergehend bringt \textsc{Gauss} zunächst (artt. 7—8) sieben einleitende
Sätze, die später in die artt. 1, 2 und 4 der \textit{Disq. gen.} aufgenommen
worden sind; sie dienen dazu, die Abbildung der krummen Fläche auf die
Kugel vom Halbmesser Eins mittels paralleler Normalen vorzubereiten. Das
vorletzte Theorem ist neu; es findet sich auch im Handbuch 19 Be, S.~78 und
stammt aus der Zeit um 1810.
\par
Es folgt (artt. 9—11) die Untersuchung des Verhaltens einer krummen
Fläche in der Umgebung eines regulären Punktes. \textsc{Gauss} benutzt hier nicht
wie in den \textit{Disq. gen.} (art. 8) das Verfahren der Reihenentwicklung, sondern
betrachtet die Schnittkurven der Fläche mit dem Büschel der durch den betrachteten
Punkt gehenden Ebenen; er gelangt daher hier auch zu dem Satze
von \textsc{Meusnier}, der in den \textit{Disq. gen.} nicht vorkommt.
\par
Am Schluss des art. 11 wird die Abbildung der krummen Fläche auf die
Einheitskugel mittels paralleler Normalen gelehrt. Von hier aus gelangt man,
in Verallgemeinerung der bei den ebenen Kurven angestellten Überlegungen,
zu den Begriffen der Gesamtkrümmung eines Flächenstückes und des Krümmungsmasses,
das einem Flächenpunkte zugeordnet ist. Die einem Flächenstück
entsprechende Area auf der Einheitskugel wird hier noch nicht als
deren Gesamtkrümmung bezeichnet. Dieser Name ist also wohl erst später
\Xleaf{orig}{en}{429}{IV 98}\ArithmeticHead{98}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}entstanden. In dem Brief an \textsc{Olbers} vom 20. Oktober 1825 sagt \textsc{Gauss},
seine Untersuchungen bezögen sich auf eine Menge von Gegenständen, die
er nicht anführen könne, »weil die Begriffe davon nicht gangbar sind und
selbst noch keine Namen dafür existieren« (Br. G.-O. 2, S.~431, W. VIII,
S.~398). Endlich wird der Zusammenhang zwischen dem Krümmungsmass und
den beiden Hauptkrümmungen entwickelt.
\par
Im Unterschied gegen die \textit{Disq. gen.} wendet sich \textsc{Gauss} nunmehr sogleich
zu den \textls[100]{kürzesten Linien}, die auf der betrachteten krummen Fläche liegen,
und geht hier auch auf ganz andere Art vor als dort.
\par
Die Aufgabe, zwei gegebene Punkte einer krummen Fläche durch die
kürzeste Linie zu verbinden, war 1697 von \textsc{Johann Bernoulli} den Geometern
gestellt worden\begingroup\GPbothways{orig-204}\footnote{\textsc{Joh. Bernoulli}, Journal des savants, année 1697, S.~394, Opera omnia, Lausanne 1742, t. I, S.~204.}\endgroup, aber erst 1732 hatte \textsc{Euler} eine Lösung veröffentlicht\begingroup\GPbothways{orig-205}\footnote{\textsc{L. Euler}, \textit{De linea brevissima in superficie quacunque duo quaelibet puncta iungente}, Comment. acad. sc. Petrop. t. 3 (1728), 1732, S.~110.}\endgroup;
\textsc{Bernoulli} gab sein Verfahren 1742 bekannt\begingroup\GPbothways{orig-206}\footnote{\textsc{Joh. Bernoulli}, \textit{In superficie quacunque curva ducere lineam inter duo puncta brevissimam}, Opera omnia, Lausanne 1742, t. IV, S.~108.}\endgroup. Im Laufe des 18. Jahrhunderts
wurden besonders die kürzesten Linien auf dem elliptischen Sphäroide untersucht,
weil sie für die Geodäsie wichtig waren. Diese Kurven wurden daher
als geodätische Linien bezeichnet; erst seit der Mitte des 19. Jahrhunderts ist
es üblich geworden, bei beliebigen krummen Flächen von geodätischen Linien
zu sprechen\begingroup\GPbothways{orig-207}\footnote{Vgl. \textsc{P. Stäckel}, \textit{Bemerkungen zur Geschichte der geodätischen Linien}, Leipziger Berichte, 1893, S.~444.}\endgroup.
\par
\textsc{Gauss} war, wie wir gesehen haben (S.~85), schon vor 1816 damit beschäftigt
gewesen, die Lehre von den kürzesten Linien des Sphäroides für die
Zwecke der Geodäsie auszubauen. Er hat sich aber damals auch schon mit
den kürzesten Linien auf beliebigen krummen Flächen beschäftigt, denn in
dem Briefe an \textsc{Schumacher} vom 21. November 1825 schreibt er, seine allgemeinen
Untersuchungen über die krummen Flächen seien durch manchen
glücklichen Fund belohnt worden. »So habe ich zum Beispiel die Generalisierung
des \textsc{Legendreschen} Theorems, dass auf der Kugel die Seiten [eines
kleinen sphärischen Dreiecks] proxime den Sinus der um \(\frac{1}{3}\) des sphärischen
Exzesses verminderten Winkel proportional sind, auf krumme Flächen \textls[100]{jeder}
\Xleaf{orig}{en}{430}{IV 99}\ArithmeticHead{99}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}Art (wo die Verteilung \textls[100]{ungleich} geschehen muss), welche ich der Materie
nach schon seit vielen Jahren besessen, aber noch nicht zu möglicher Mitteilung
an andere entwickelt hatte, jetzt auf eine überaus elegante Gestalt
gebracht« (W. VIII, S.~400; vgl. auch den Brief an \textsc{Olbers} vom 20. Oktober
1825, Br. G.-O. 2, S.~431, W. VIII, S.~399). In einer gleichzeitig niedergeschriebenen
Aufzeichnung hat \textsc{Gauss} sein Verfahren angedeutet (W. VIII,
S.~401—405); jene ungleiche Verteilung wird danach bedingt durch die Werte,
die dem Krümmungsmass der Fläche in den Eckpunkten des Dreiecks zukommen.
\par
\textsc{Legendre} hatte sein Theorem von der Zurückführung eines kleinen sphärischen
Dreiecks auf ein ebenes Dreieck mit Seiten derselben Länge 1789
ohne Beweis bekanntgemacht\begingroup\GPbothways{orig-208}\footnote{\textsc{A. M. Legendre}, \textit{Mémoire sur les opérations trigonométriques dont les résultats dépendent de la figure de la terre}, Histoire de l’Acad., année 1787, Paris 1789, Mémoires, S.~358.}\endgroup{} und den Beweis 1798 nachgeholt\begingroup\GPbothways{orig-209}\footnote{\textsc{A. M. Legendre}, \textit{Résolution des triangles sphériques dont les cotés sont très-petits, pour la détermination d’un arc de méridien}, Note III des Werkes von \textsc{Delambre}, \textit{Méthodes analytiques pour la détermination d’un arc de méridien}, Paris, an VIII; kurz darauf erschien im Journal de l’école polytechnique ein Beweis von \textsc{Lagrange}, \textit{Solutions de quelques problèmes relatifs aux triangles sphériques}, t. II, cah. 6, Paris 1798, S.~270; Oeuvres, t. 7, S.~329. Der Merkwürdigkeit wegen sei hier auf die anmassende Kritik hingewiesen, die \textsc{Kaestner} in seinen \textit{Geometrischen Abhandlungen}, 2. Sammlung, Göttingen 1791, S.~456—458 an dem \textsc{Legendreschen} Theorem geübt hat, vielleicht hat sie zu dem geringschätzigen Urteil beigetragen, das \textsc{Gauss} über \textsc{Kaestner} als Mathematiker gefällt hat.}\endgroup.
\par
Bei einer Verallgemeinerung auf geodätische Dreiecke beliebiger krummer
Flächen musste der erste Schritt sein, die Winkelsumme eines solchen Dreiecks
zu ermitteln, und nun sehen wir, dass \textsc{Gauss} in den \textit{Neuen allgemeinen
Untersuchungen}, zu denen wir hiermit zurückkehren, nachdem er bewiesen
hat, dass für jeden Punkt einer kürzesten Linie die Schmiegungsebene die
betreffende Flächennormale in sich enthält (art. 12), sogleich zu dem Satze
übergeht, dass die Summe der Winkel eines geodätischen Dreiecks von zwei
Rechten um einen Betrag abweicht, der durch den Inhalt des entsprechenden
Dreiecks auf der Einheitskugel gegeben wird, wenn man deren Oberfläche
gleich acht Rechten setzt.
\par
\textsc{Gauss} schreibt am 21. November 1825, er habe die Generalisierung des
\textsc{Legendreschen} Theorems schon seit vielen Jahren besessen. Man wird daher
annehmen dürfen, dass er die ersten Schritte dazu schon vor 1816 gemacht
hatte, dass er also schon damals den Satz von der Winkelsumme eines geodätischen
\Xleaf{orig}{en}{431}{IV 100}\ArithmeticHead{100}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}Dreiecks besass, zu dessen Herleitung die Kenntnis der einfachsten
Eigenschaften der kürzesten Linien genügt, sobald man den genialen Gedanken
der Abbildung mittels paralleler Normalen gefasst hat; die Beziehung
der Richtungen im Raume auf die Einheitskugel hat \textsc{Gauss} aber schon im
Jahre 1799 besessen, das zeigt die bereits S.~87 erwähnte Aufzeichnung vom
November 1799. Wir wissen ferner, dass er schon vor 1816 die Biegung
krummer Flächen betrachtet und nach Kennzeichen dafür gefragt hatte, dass
zwei gegebene Flächen durch Biegung aus einander hervorgehen (W. VIII,
S.~372). Bei der Biegung entsteht aber aus einem geodätischen Dreieck
wieder ein geodätisches Dreieck mit denselben Winkeln, es bleibt also die
Winkelsumme erhalten und damit auch die Grösse der Area, die dem geodätischen
Dreieck auf der Einheitskugel bei der Abbildung mittels paralleler
Normalen entspricht. Denkt man sich also ein beliebiges Flächenstück in
geodätische Elementardreiecke (Triangulation) zerlegt, so folgt, dass bei der
Biegung irgend welchen einander entsprechenden Flächenstücken gleich grosse
Flächenstücke auf der Einheitskugel zugeordnet werden, und das ist genau
das »schöne Theorem«. Wird schliesslich, damit man zu einer Funktion des
Ortes auf der Fläche gelangt, in naturgemässer Verallgemeinerung des Begriffes
der Krümmung bei Kurven das Krümmungsmass bei Flächen als der
Grenzwert erklärt, dem das Verhältnis der Area auf der Einheitskugel zu
dem entsprechenden Flächenstück zustrebt, wenn dieses auf den betrachteten
Punkt zusammenschrumpft, so ergibt sich »der wichtige Lehrsatz, dass bei der
Übertragung der Flächen durch Abwicklung das Krümmungsmass an jeder
Stelle unverändert bleibt«, und das ist das Endergebnis der Entwicklungen in
den artt. 13—16 der \textit{Neuen allgemeinen Untersuchungen}. Die hier gegebene
Herleitung wird man mithin als die ursprüngliche, vor 1816 gefundene, dagegen
die Herleitung aus der Form (1) des Quadrates des Linienelements als
die spätere, zwischen 1816 und 1825 entstandene anzusehen haben.
\par
Es folgt der Beweis des Satzes, dass der Ort der Punkte gleicher geodätischer
Entfernung von einem Punkte der Fläche eine Kurve ist, die alle
von dem Punkte ausgehenden geodätischen Linien unter rechtem Winkel
schneidet (art. 17), und den Schluss des Entwurfes bildet der Satz, dass bei
Einführung geodätischer Polarkoordinaten, die dem Quadrate des Linienelements
die Gestalt (3) verleihen, das Krümmungsmass allein durch die
\Xleaf{orig}{en}{432a}{IV 101a}\ArithmeticHead{101}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}Funktion \(G(p,q)\) und deren erste und zweite partielle Ableitungen nach \(p\)
und \(q\) ausgedrückt werden kann (art. 18).
\par
Damit war ein dritter Beweis für die Erhaltung des Krümmungsmasses
gegenüber Biegungen gefunden. Was aber bei den beiden besonderen Formen
(1) und (3) des Linienelementes gelungen war, musste auch für die allgemeine
Form (2) gelten, das heisst, es musste möglich sein, das Krümmungsmass
allein durch die Funktionen \(E(p,q),\ F(p,q),\ G(p,q)\) und deren erste und
zweite partielle Ableitungen auszudrücken. So lange das nicht geleistet war,
hatte die Lehre vom Krümmungsmass keine befriedigende Gestalt gewonnen,
und daher hat \textsc{Gauss} Ende 1825 den Entwurf beiseite gelegt, »nil fecisse
putans, si quid superesset agendum«.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{432b}{IV 101b}\ArithmeticHead{101}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{orig-IV-s31}\textbf{31.}\par\smallskip
\textls[100]{Die Entstehunng der Disquisitiones generales circa superficies}\par
\textls[100]{curvas} (1826—1827).
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Nur nach langem, hartem Ringen hat \textsc{Gauss} das Ziel erreicht, das er
sich Ende 1825 gestellt hatte, die Lehre von den krummen Flächen in voller
Allgemeinheit zu begründen. Am 19. Februar 1826 schreibt er an \textsc{Olbers}:
»Ich wüsste kaum eine Periode meines Lebens, wo ich bei so angestrengter
Arbeit wie in diesem Winter doch verhältnismässig so wenig reinen Gewinn
geerntet hätte. Ich habe \textls[100]{viel}, viel Schönes herausgebracht, aber dagegen
sind meine Bemühungen über anderes oft \textls[100]{Monate} lang fruchtlos gewesen
(Br. G.-O. 2, S.~438). Und am 2. April 1826: »Meine theoretischen Arbeiten
lassen bei ihrem so \textls[100]{sehr} grossen Umfange leider noch viele Lücken; am
leichtesten wäre mir geholfen, wenn ich mir erlaubte, mit der Bekanntmachung
meiner Messungen zwar alle meine Rechnungseinrichtungen zu verbinden, aber
deren \textls[100]{Ableitungen} aus ihren höhern Gründen für ein ganz getrenntes Werk
für glücklichere zukünftige Zeiten aufsparte. Dann wäre nirgends ein Anstoss.
Vors erste werde ich die scharfe Ausgleichung meiner 32 Punkte, die 51 Dreiecke
und 146 Richtungen liefern, vornehmen« (W. IX, S.~376). Es sei hierzu
bemerkt, dass die Arbeiten im Felde im August 1825 beendet waren, und es
sich lediglich um den Abschluss der Rechnungen handelte, sodass \textsc{Gauss} für
seine theoretischen Arbeiten Zeit gewann.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{433}{IV 102}\ArithmeticHead{102}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}
\indent Im Herbst 1826 scheint \textsc{Gauss} durchgedrungen zu sein. Er berichtet
am 20. November an \textsc{Bessel}: »Die Verarbeitung der Materialien zu dem beabsichtigten
Werke über meine Messungen kostet mich viele Zeit. Meine
Hauptdreiecke, 33 Punkte befassend, sind zwar längst fertig berechnet, aber
die Berechnung der vielen geschnittenen Nebenpunkte .\ .\ . macht viel Arbeit.
.\ .\ . Noch viel mehr Verlegenheit macht mir der weit ausgedehntere
theoretische Teil, der so vielfach in andere Teile der Mathematik eingreift.
Ich sehe hier kein anderes Mittel, als mehrere grosse Hauptpartien von dem
Werke abzutrennen, damit sie selbständig und in gehöriger Ausführlichkeit
entwickelt werden können. Gewissermassen habe ich damit schon in meiner
Schrift über die Abbildung der Flächen unter Erhaltung der Ähnlichkeit der
kleinsten Teile den Anfang gemacht; eine zweite Abhandlung, die ich vor
ein paar Monaten der Königlichen Sozietät übergeben habe und die hoffentlich
bald gedruckt werden wird, enthält die Grundsätze und Methoden zur
Ausgleichung der Messungen\begingroup\GPbothways{orig-210}\footnote{\textsc{C. F. Gauss}, \textit{Supplementum theoriae combinationis observationum erroribus minimis obnoxiae}, vorgelegt den 16. September 1826, W. IV, S.~55.}\endgroup. .\ .\ . Vielleicht werde ich zunächst erst noch
eine dritte Abhandlung ausarbeiten, die mancherlei neue Lehrsätze über
krumme Flächen, kürzeste Linien, Darstellung krummer Flächen in der Ebene
usw. entwickeln wird. Hätten alle diese Gegenstände in mein projektiertes
Werk aufgenommen werden sollen, so hätte ich entweder manches ungründlich
abfertigen oder dem Werk ein sehr buntscheckiges Ansehen geben müssen«
(W. IX, S.~362).
\par
Mit der Ausarbeitung der dritten Abhandlung hat \textsc{Gauss} bald darauf begonnen.
Nach dem Briefe an \textsc{Olbers} vom 14. Januar 1827 (Br. G.-O. 2,
S.~467) war er damals »schon ziemlich damit vorgerückt«, und am 1. März 1827
schreibt er jenem, die Abhandlung sei vollendet, er werde sie jedoch der
Sozietät noch nicht übergeben, da doch auf die Ostermesse kein Band der
Denkschriften herauskomme (W. IX, S.~377). In der Tat sind die \textit{Disquisitiones
generales circa superficies curvas} der Göttinger Gesellschaft der Wissenschaften
erst am 8. Oktober 1827 vorgelegt und in den Band VI der Commentationes
recentiores vom Jahre 1828 aufgenommen worden (W. IV, S.~217).
Vorher war in den Göttinger Gelehrten Anzeigen vom 5. November 1827 eine
ausführliche Selbstanzeige erschienen (W. IV, S.~341—347).
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{434}{IV 103}\ArithmeticHead{103}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}
\indent Von den Neuen allgemeinen Untersuchungen unterscheiden sich die \textit{Disquisitiones
generales} hauptsächlich in zwei Punkten: sie enthalten erstens den
Ausdruck für das Krümmungsmass bei beliebiger Wahl der bestimmenden
Veränderlichen \(p,q\) und zweitens die Verallgemeinerung des \textsc{Legendreschen}
Theorems von der Kugel auf beliebige Flächen.
\par
Die allgemeine Formel für das Krümmungsmass hat sich \textsc{Gauss}, wie
schon angedeutet wurde, im Laufe des Jahres 1826 erarbeitet. Die im Nachlass
befindlichen Aufzeichnungen gestatten es hier, einmal einen vollständigen
Einblick in die Entstehung seiner Gedanken zu gewinnen. Da \textsc{Gauss} dabei
an schon vorliegende Untersuchungen über die Abwicklung krummer Flächen
anknüpft, wird es angebracht sein, einen kurzen geschichtlichen Überblick
vorauszuschicken\begingroup\GPbothways{orig-211}\footnote{Ausführliche Angaben findet man bei \textsc{P. Stäckel}, \textit{Bemerkungen zur Geschichte der geodätischen Linien}, Leipziger Berichte, 1893, S.~452—455.}\endgroup.
\par
Die Abwicklung von Zylindern und Kegeln auf die Ebene war im 18.
Jahrhundert wiederholt betrachtet und zur Lösung von Aufgaben benutzt
worden. \textsc{Euler} hatte dann (1770) nach den krummen Flächen gefragt, die
sich überhaupt auf eine Ebene abwickeln lassen, und war, indem er der Anschauung
entnahm, dass die gesuchten Flächen gradlinig sein müssen, zu ihrer
allgemeinen Darstellung gelangt\begingroup\GPbothways{orig-212}\footnote{\textsc{L. Euler}, \textit{De solidis, quorum superficiem in planum explicare licet}, Novi Comment. Petrop. 16 (1771), 1772, S.~3; vorgelegt am 5. März 1770.}\endgroup. Wie eine erst im Jahre 1862, also nach dem
Tode von \textsc{Gauss} aus \textsc{Eulers} Nachlass abgedruckte Notiz\begingroup\GPbothways{orig-213}\footnote{\textsc{L. Euler}, \textit{Opera postuma}, St. Petersburg 1862, t. I, S.~494—496.}\endgroup{} zeigt, ist dieser um
dieselbe Zeit zu dem Problem gelangt, »invenire duas superficies, quarum
alteram in alteram transformare licet, ita ut in utraque singula puncta homologa
easdem inter se teneant distantias«, und er hat dafür genau die Gleichungen
angesetzt, die man im art. 12 der \textit{Disq. gen.} findet. Es ist ihm auch
gelungen, ihre Integration für die Biegung von Kegeln in Kegel durchzuführen,
und er hat zum Schluss die Frage nach den Biegungen von Stücken einer
Kugelfläche aufgeworfen.
\par
Unabhängig von \textsc{Euler} hatte \textsc{Monge} Untersuchungen über die auf die
Ebene abwickelbaren Flächen angestellt. Er hat sie, durch \textsc{Eulers} Abhandlung
vom Jahre 1771 veranlasst, in einer zweiten Arbeit weiter geführt; in
\Xleaf{orig}{en}{435}{IV 104}\ArithmeticHead{104}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}dieser findet sich auch die bekannte partielle Differentialgleichung zweiter
Ordnung für die auf die Ebene abwickelbaren Flächen\begingroup\GPbothways{orig-214}\footnote{\textsc{G. Monge}, \textit{Sur les développées, les rayons de courbure et les différents genres d’inflexions des courbes à double courbure}, Mém. sav. étr. t. 10, Paris 1785, S.~511 (eingereicht 1771); \textit{Sur les propriétés de plusieurs genres de surfaces courbes, particulièrement sur celles des surfaces développables, avec une application à la théorie des ombres et pénombres}, Mém. sav. étr. t. 9, Paris 1780, S.~382 (eingereicht 1775); vgl. auch \textsc{J. Meusnier}, \textit{Sur la courbure des surfaces}, Mém. sav. étr. t. 10, Paris 1785, S.~509 (vorgelegt 1776).}\endgroup.
\par
Wie \textsc{Gauss} zu dem allgemeinen Begriff der Biegung krummer Flächen
gelangt ist, wissen wir nicht. Es ist nicht wahrscheinlich, dass die bereits
erwähnten Arbeiten über die Gestalt elastischer Flächen, an denen sich ausser
\textsc{Poisson} (1814) auch \textsc{Lagrange} (1811) und \textsc{Sophie Germain} (1815) beteiligt
hatten\begingroup\GPbothways{orig-215}\footnote{\textsc{J. L. Lagrange}, \textit{Mécanique analytique}, 2. éd., t. I, Paris 1812, Statique, sect. V, Chap. 3, § II; \textit{De l’équilibre d’un fil ou d’une surface flexible et au même temps extensible et contractible}, Oeuves, t. 11, S.~156; \textsc{S. Germain}, \textit{Recherches sur la théorie des surfaces élastiques}, Paris 1820 (verfasst 1815). Diese Untersuchungen waren veranlasst durch \textsc{Chladnis} Entdeckungen über die Klangfiguren (\textit{Akustik} Leipzig 1802).}\endgroup, auf ihn Einfluss gehabt haben. Dagegen sind ihm die schon früher
veröffentlichten Abhandlungen von \textsc{Euler} und \textsc{Monge} bekannt gewesen. Die
auf die Ebene »abwicklungsfähigen Flächen« hat er bereits in der Aufzeichnung
vom Dezember 1822 (W. VIII, S.~382—384) nach der Seite des Krümmungsmasses
betrachtet, und in den \textit{Neuen allgemeinen Untersuchungen} (art. 16) bemerkt
er, aus dem Satze von der Erhaltung des Krümmungsmasses folge der
wichtige, aber bis jetzt nicht mit der wünschenswerten Evidenz abgeleitete
Lehrsatz, dass bei jenen Flächen das Krümmungsmass verschwindet, und damit
sei erst bewiesen, dass sie der bekannten Differentialgleichung genügen (vgl.
auch W. VIII, S.~437 und 444).
\par
Wie wir sahen, hatte \textsc{Gauss} bei zwei besonderen Formen des Linienelementes
das Krümmungsmass durch den darin auftretenden Koeffizienten
und dessen erste und zweite partielle Ableitungen ausdrücken können. Er
wusste, dass das Krümmungsmass bei den Biegungen erhalten bleibt, folglich
musste bei der allgemeinen Form des Linienelementes das Krümmungsmass
ebenfalls durch die darin auftretenden Koeffizienten und deren partielle Ableitungen
darstellbar sein. Allein die Rechnungen, die dort zum Ziel geführt
hatten, liessen sich nicht ohne Weiteres auf den Fall beliebiger bestimmender
Grössen übertragen; hierauf beziehen sich wohl die Klagen über die Unfruchtbarkeit
\Xleaf{orig}{en}{436}{IV 105}\ArithmeticHead{105}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}langer Bemühungen in dem schon angeführten Briefe an \textsc{Olbers}
vom 19. Februar 1826.
\par
Im Sommer oder Herbst des Jahres kam \textsc{Gauss} auf den Gedanken, die
auf die Ebene abwickelbaren Flächen heranzuziehen. Diese sind einerseits
dadurch gekennzeichnet, dass das Krümmungsmass verschwindet, andererseits
aber dadurch, dass für sie
\[
E\,dp^2+2F\,dp\,dq+G\,dq^2=dt^2+du^2,
\]
\noindent das heisst gleich dem Produkt der beiden vollständigen Differentiale \(d\lambda=dt+idu\)
und \(d\mu=dt+idu\) ist. \textsc{Gauss} verschaffte sich jetzt (W. VIII, S.~446,
Handbuch 16 Bb, S.~114) die Bedingungsgleichung dafür, dass
\[
E\,dp^2+2F\,dp\,dq+G\,dq^2=d\lambda\,d\mu
\]
\noindent wird. Es ergab sich als linke Seite ein Ausdruck, der aus den Koeffizienten
\(E,F,G\) und deren ersten und zweiten partiellen Ableitungen nach \(p\) und \(q\)
zusammengesetzt ist, und man durfte vermuten, dass er sich vom Krümmungsmass
nur um einen unwesentlichen Faktor unterscheidet.
\par
Damit war \textsc{Gauss} in den Besitz des Zählers gelangt, der bei dem allgemeinen
Ausdruck für das Krümmungsmass auftritt, und nachdem er so das
Ergebnis kannte, glückte es ihm auch, die unmittelbare Ableitung der Formel
zu finden, die im art. 11 der \textit{Disq. gen.} angegeben wird. In der Tat stehen
die Rechnungen über das »Krümmungsmass der Flächen bei allgemeinem Ausdruck
derselben« im Handbuch 16 Bb, S.~128—131, also einige Seiten hinter
der vorher erwähnten Aufzeichnung über die auf die Ebene abwickelbaren
Flächen.
\par
Von dem höheren Standpunkte aus betrachtet, den \textsc{Gauss} jetzt gewonnen
hatte, verlor der ursprüngliche Beweis für die Erhaltung des Krümmungsmasses
in seinen Augen an Wert, ja noch mehr, der Satz von der Winkelsumme
des geodätischen Dreiecks, der dafür den Ausgangspunkt gebildet hatte,
bekam jetzt seine Stelle als eine Folgerung aus dem Hauptsatze von dem
Krümmungsmass, wenn man ihn nämlich auf geodätische Polarkoordinaten
anwandte (\textit{Disq. gen.} art. 20).
\par
Die Verallgemeinerung des \textsc{Legendreschen} Theorems, zu der wir uns
nunmehr wenden, hätte \textsc{Gauss} schon in die \textit{Neuen allgemeinen Untersuchungen}
\Xleaf{orig}{en}{437a}{IV 106a}\ArithmeticHead{106}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}aufnehmen können, denn es war ihm im November 1825 gelungen, sie auf
die elegante Gestalt zu bringen, die er in den artt. 25 bis 28 der \textit{Disq. gen.}
mitteilt, und er würde es sicherlich getan haben, wenn er nicht Ende 1826
die Arbeit an dem Entwurf abgebrochen hätte. Bei jener Verallgemeinerung
wird die Lehre von den kürzesten Linien mit der Lehre vom Krümmungsmass
verbunden, auf die sich die beiden Hauptabschnitte jener Abhandlung beziehen,
und so erscheint der Satz von der Zurückführung kleiner geodätischer Dreiecke
auf ebene Dreiecke als die Krönung des Gebäudes der allgemeinen Lehre
von den krummen Flächen. Zugleich aber bildet er in echt \textsc{Gaussscher} Art
den Übergang zu den Anwendungen. \textsc{Gauss} hat sich hierüber in dem Briefe
an \textsc{Olbers} vom 1. März 1827 folgendermassen ausgesprochen: »Jene Abhandlung
enthält zur \textls[100]{unmittelbaren} Benutzung in meinem künftigen Werk über
die Messung eigentlich nur ein paar Sätze, nämlich:
\par
1) was zur Berechnung des Exzesses der Summe der 3 Winkel über \(180^0\)
in einem Dreiecke auf einer \textls[100]{nicht} sphärischen Fläche, wo die Seiten kürzeste
Linien sind, erforderlich ist,
\par
2) wie in diesem Fall der Exzess \textls[100]{ungleich} verteilt werden muss, damit
die Sinus den Seiten gegenüber proportional werden.
\par
In praktischer Rücksicht ist dies zwar ganz unwichtig, weil in der Tat
bei den grössten Dreiecken, die sich auf der Erde messen lassen, die Ungleichheit
in der Verteilung unmerklich wird; aber die Würde der Wissenschaft
erfordert doch, dass man die Natur dieser Ungleichheit klar begreife. Und
so kann man allerdings hier, wie öfters, ausrufen: Tantae molis erat! um
dahin zu gelangen. — Wichtiger aber als die Auflösung dieser 2 Aufgaben
ist es, dass die Abhandlung mehrere allgemeine Prinzipien begründet, aus
denen künftig, in einer speziellern Untersuchung, die Auflösung von einer
Menge wichtiger Aufgaben abgeleitet werden kann« (W. IX, S.~378).
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{437b}{IV 106b}\ArithmeticHead{106}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{orig-IV-s32}\textbf{32.}\par\smallskip
\textls[100]{Weitere Untersuchungen über krumme Flächen.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In der Selbstanzeige der \textit{Disq. gen.} sagt \textsc{Gauss}, der Zweck der Abhandlung
sei, neue Gesichtspunkte für die Lehre von den krummen Flächen zu
eröffnen und einen Teil der neuen Wahrheiten, die dadurch zugänglich werden,
\Xleaf{orig}{en}{438}{IV 107}\ArithmeticHead{107}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}zu entwickeln (W. IV, S.~341). Dass dort nur ein Teil der Ergebnisse, zu
denen er gelangt war, dargestellt ist, wird auch in den Briefen an \textsc{Bessel}, \textsc{Olbers}
und \textsc{Schumacher} ausgesprochen, die in der vorhergehenden Nummer angeführt
sind, ja es wird einmal geradezu eine zweite Abhandlung über die krummen
Flächen in Aussicht gestellt (Brief an \textsc{Olbers} vom 1. März 1827, W. IX, S.~377).
\par
Auch in den \textit{Disq. gen.} finden sich Andeutungen über weitergehende
Untersuchungen. So werden im art. 6 Erörterungen über die allgemeinste
Auffassung des Inhalts von Figuren auf eine andere Gelegenheit verschoben.
Ferner unterscheidet \textsc{Gauss} im art. 13 zwischen den Eigenschaften einer
krummen Fläche, die von ihrer gerade angenommenen Form abhängen, und
jenen, die erhalten bleiben, in welche Form die Fläche auch gebogen wird.
Hierfür nennt er das Krümmungsmass, die Lehre von den kürzesten Linien
und einiges andere, dessen Behandlung er sich vorbehalte.
\par
Zu den Gegenständen, die im art. 13 gemeint sind, gehört vor allem die
»Seitenkrümmung« von Kurven auf krummen Flächen, die \textsc{Gauss} schon in der
Zeit zwischen 1822 und 1825 eingehend untersucht hatte (W. VIII, S.~386—
395). Eine solche Kurve besitzt zunächst eine \textls[100]{absolute Krümmung}, die
durch den reziproken Wert des auf die übliche Art erklärten Krümmungshalbmessers
gegeben wird. Wenn man aber den Krümmungshalbmesser in
zwei Komponenten, nach der Flächennormale und senkrecht dazu, zerlegt, so
werden in deren reziproken Werten die Masse der \textls[100]{Normalkrümmung} und
der \textls[100]{Seitenkrümmung} gewonnen. Die kürzesten Linien auf der Fläche
haben die Eigenschaft, dass ihr Krümmungshalbmesser in die zugehörige
Flächennormale fällt, und ihnen kommt daher die Seitenkrümmung Null zu.
Sie entsprechen auch in dieser Hinsicht den geraden Linien der Ebene, und
in einer Geometrie der auf einer krummen Fläche liegenden Figuren, bei der
an die Stelle der Geraden die Kürzesten treten, ist bei einer Kurve die \textls[100]{relative Krümmung},
das heisst das Verhältnis des geodätischen Kontingenzwinkels
zum Linienelement der Kurve, gleich der Seitenkrümmung zu setzen.
Bald nach dem Erscheinen der \textit{Disq. gen.} hat übrigens \textsc{Minding} ähnliche Auffassungen
veröffentlicht\begingroup\GPbothways{orig-216}\footnote{\textsc{F. Minding}, \textit{Über die Kurven kürzesten Perimeters auf krummen Flächen}, \textsc{Crelles} Journal, Bd. 5, 1830, S.~297.}\endgroup.
\par
Im Laufe der Untersuchung überträgt \textsc{Gauss} den Namen der Seitenkrümmung
\Xleaf{orig}{en}{439}{IV 108}\ArithmeticHead{108}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}auf das über die Kurve erstreckte Integral der ursprünglichen
Seitenkrümmung. Er hatte dabei wohl die Verallgemeinerung des Satzes von
der Winkelsumme des geodätischen Dreiecks im Auge, die später von \textsc{Bonnet}
angegeben worden ist\begingroup\GPbothways{orig-217}\footnote{\textsc{O. Bonnet}, \textit{Mémoires sur la théorie générale des surfaces}, Journal de l’école polytechnique, t. 19, cah. 32, 1848, S.~131.}\endgroup. Hiernach ist die Gesamtkrümmung eines beliebigen
auf einer krummen Fläche liegenden Dreiecks gleich dem Unterschiede der
Winkelsumme gegen zwei Rechte, vermindert um das über die Begrenzung
erstreckte Integral der Seitenkrümmung (im ursprünglichen Sinne des Wortes).
\par
Die Erklärung der kürzesten Linien als der Kurven von der Seitenkrümmung
Null ist auch insofern wichtig, als die Rechnungen, die \textsc{Gauss}
daran anschliesst, einen Einblick in die Kunstgriffe gewähren, die ihn zu den
eleganten Formeln im art. 22 der \textit{Disq. gen.} geführt haben.
\par
Ob \textsc{Gauss} die Geometrie der Figuren auf einer krummen Fläche noch
weiter ausgebaut, ob er im besonderen den Zusammenhang zwischen der Geometrie
auf den Flächen konstanten Krümmungsmasses und der nichteuklidischen
Geometrie der Ebene erkannt hat, ist nicht mit Sicherheit zu entscheiden.
Nahe genug musste er für jemand liegen, der schon 1794 wusste, dass dort
das Verhältnis des Dreiecksinhaltes zu der Abweichung der Winkelsumme von
zwei Rechten eine Konstante ist (W. VIII, S.~266). Auch die Bemerkungen,
dass die Untersuchungen über die krummen Flächen so vielfach in andere Teile
der Mathematik eingriffen (Brief an \textsc{Bessel} vom 20. November 1826, W. IX,
S.~362), dass sie tief in die Metaphysik der Raumlehre eingriffen (Brief an \textsc{Hansen}
vom 11. Dezember 1825, Gauss-Archiv) in Verbindung mit der Tatsache, dass
\textsc{Gauss} bald nach Vollendung der \textit{Disq. gen.} die Untersuchungen über die
Grundlagen der Geometrie wieder aufgenommen hat (Brief an \textsc{Bessel} vom
27. Januar 1829, W. VIII, S.~200), lassen sich zu Gunsten einer solchen Annahme
geltend machen. Ferner wird in einer Aufzeichnung aus dem Jahre
1846 (W. VIII, S.~257) die einer nichteuklidischen Geometrie eigentümliche
absolute Konstante mit \(k\) bezeichnet, wo \(k\) die Quadratwurzel aus dem Krümmungsmass
bedeuten würde. Bemerkenswert ist auch eine Wendung in einem
aus demselben Jahre 1846 stammenden Briefe an \textsc{Gerling}: »Der Satz, den
Ihnen Herr \textsc{Schweikart} erwähnt hat, dass in \textls[100]{jeder} Geometrie die Summe
aller äussern Polygonwinkel von \(360^0\) um eine Grösse verschieden ist (nämlich
\Xleaf{orig}{en}{440}{IV 109}\ArithmeticHead{109}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}grösser als \(360^0\) in der Astralgeometrie, wie \textsc{Schweikart} sie aufgefasst hat),
welche dem Flächeninhalt proportional ist, ist der erste, gleichsam an der
Schwelle liegende Satz der Theorie, den ich schon im Jahr 1794 als notwendig
erkannte« (Brief vom 2. Oktober 1846, W. VIII, S.~266); \textsc{Gauss} unterscheidet
also die Auffassung \textsc{Schweikarts} von der seinigen, bei der in \textls[100]{jedem}
Falle die Winkelsumme des Dreiecks von \(180^0\) verschieden ist, sodass bei ihm
neben die Geometrie, bei der die Winkelsumme kleiner als \(180^0\) ist, noch
eine zweite tritt, bei der die Winkelsumme grösser als \(180^0\) wird. Wenn
man beachtet, wie vorsichtig \textsc{Gauss} bei solchen Andeutungen zu Werk ging
(vgl. S.~9), so wird man auch auf diese Stelle Gewicht zu legen haben.
\par
Schliesslich verdient erwähnt zu werden, dass in einer spätestens 1827
niedergeschriebenen Aufzeichnung die durch Drehung der Traktrix entstehende
krumme Fläche negativen konstanten Krümmungsmasses (Pseudosphäre) als
das »Gegenstück der Kugel« bezeichnet wird (W. VIII, S.~265). \textsc{Gauss} erwähnt
die Pseudosphäre im Zusammenhang mit der Verbiegung von Drehflächen
in Drehflächen. Aber noch mehr, die von ihm aufgestellten Formeln
führen zu dem Satz, dass bei der Pseudosphäre (und nur bei ihr) alle diese
Drehflächen einander kongruent sind, und hierin liegt, dass man ein geodätisches
Dreieck, unter Bewahrung dieser Eigenschaft, auf der Pseudosphäre
ebenso verschieben kann wie ein sphärisches Dreieck auf der Kugel. Hat
\textsc{Gauss} deshalb den Namen »Gegenstück der Kugel« gewählt? Jedenfalls hat
er den krummen Flächen von negativem konstanten Krümmungsmass seine
Aufmerksamkeit zugewendet. In den schönen Untersuchungen, die \textsc{Minding},
angeregt durch die \textit{Disq. gen.}, angestellt hat, sind auch diese Ergebnisse über
die Biegung der Drehflächen und über die Pseudosphäre enthalten\begingroup\GPbothways{orig-218}\footnote{\textsc{F. Minding}, \textit{Über die Biegung gewisser Flächen}, \textsc{Crelles} Journal, Bd. 18, 1838, S.~367; \textit{Wie sich entscheiden lässt, ob zwei gegebene krumme Flächen auf einander abwickelbar seien oder nicht}, ebenda, Bd. 19, 1839, S.~378; \textit{Über die kürzesten Linien krummer Flächen}, ebenda, Bd. 20, 1840, S.~324.}\endgroup.
\par
Auf die Biegung krummer Flächen bezieht sich auch eine wahrscheinlich
Ende 1826 niedergeschriebene kurze Bemerkung, in der \textsc{Gauss} die Beziehung,
die bei zwei Biegungsflächen zwischen den sphärischen Abbildungen mittels
paralleler Normalen besteht, zu einem Ansatz für die Lösung des allgemeinen
Problems der Abwicklung krummer Flächen auf einander benutzt, der erst
im Jahre 1900 aus dem Nachlass im achten Bande der Werke (S.~447—448)
\Xleaf{orig}{en}{441a}{IV 110a}\ArithmeticHead{110}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}veröffentlicht worden ist. Es wäre zu wünschen, dass dieser Gedanke, der
\textsc{Gauss} eigentümlich ist, vollständig durchgeführt würde.
\par
Zum Schluss sei noch berichtet, dass die philosophische Fakultät der
Universität Göttingen im Jahre 1830 auf Veranlassung von \textsc{Gauss} die Preisfrage
stellte: Determinetur inter lineas duo puncta jungentes ea, quae circa
datum axem revoluta gignat superficiem minimam. Sie wurde von seinem
Landsmann, Schüler und späteren Mitarbeiter auf der Sternwarte, \textsc{Goldschmidt},
beantwortet, dem auch der Preis zugefallen ist\begingroup\GPbothways{orig-219}\footnote{\textsc{B. Goldschmidt}, \textit{Determinatio superficiei minimae rotatione curvae data duo puncta jungentis circa datum axem ortae}, Göttingen 1831.}\endgroup.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{441b}{IV 110b}\ArithmeticHead{110}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{orig-IV-s33}\textbf{33.}\par\smallskip
\textls[100]{Bedeutung und Wirkung der Disquisitiones generales.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In den \textit{Disquisitiones generales} wird nur ein Geometer mit Namen erwähnt:
\textsc{Euler}. Fast alles, was dieser über die Krümmung der Oberflächen gelehrt
habe, sagt \textsc{Gauss} im art. 8 der \textit{Disq.}, sei in den von ihm gegebenen Sätzen
I bis IV enthalten; augenscheinlich sind \textsc{Eulers} 1763 verfasste \textit{Recherches
sur la courbure des surfaces}\begingroup\GPbothways{orig-220}\footnote{Histoire de l’Acad., année 1760, Berlin 1767, Mémoires S.~119.}\endgroup{} gemeint. Die Untersuchungen von \textsc{Gauss} berühren
sich aber noch in einer Reihe anderer Punkte mit denen \textsc{Eulers}, und
wenn es auch unentschieden bleiben muss, ob \textsc{Gauss} die betreffenden Abhandlungen
gekannt hat oder nicht, so scheint es doch um so mehr angebracht,
die Berührungspunkte festzustellen, als dadurch die Fortschritte, die wir \textsc{Gauss}
verdanken, in ein helleres Licht treten.
\par
Es möge zunächst an die in den vorangehenden Nummern erwähnten Arbeiten
\textsc{Eulers} zur konformen Abbildung, über die kürzesten Linien und über
die Abwicklung krummer Flächen auf die Ebene erinnert werden. Für die
kürzesten Linien kommen ausser der grundlegenden Abhandlung vom Jahre
1729 noch zwei Veröffentlichungen in Betracht. In der einen vom Jahre
1755 hatte \textsc{Euler} die Anfänge einer sphäroidischen Trigonometrie entwickelt,
einer Lehre von den Dreiecken, deren Seiten kürzeste Linien eines Drehellipsoides
sind; auch hatte er vorgeschlagen, dass man solche Dreiecke in
der Geodäsie benutzen solle\begingroup\GPbothways{orig-221}\footnote{\textsc{L. Euler}, \textit{Éléments de la trigonométrie sphéroïdique tirés de la méthode des plus grands et plus petits}, Histoire de l’Acad., année 1753, Berlin 1755, Mémoires S.~258.}\endgroup. In der zweiten, erst 1806 gedruckten \Xleaf{orig}{en}{442}{IV 111}\ArithmeticHead{111}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}Abhandlung, die am 25. Januar 1779 der Petersburger Akademie vorgelegt worden
war, kommt er auf die allgemeine Lehre von den kürzesten Linien zurück
und stellt deren Differentialgleichungen für den Fall auf, dass die krumme
Fläche durch irgend eine Gleichung zwischen den kartesischen Koordinaten
gegeben wird, während man früher immer vorausgesetzt hatte, dass die Gleichung
nach einer Koordinate aufgelöst sei.
\par
Die Einsicht, dass die drei kartesischen Koordinaten gleichberechtigt sind,
kommt bei \textsc{Euler} aber auch dadurch zum Ausdruck, dass er bei den Untersuchungen
über die Abwicklung krummer Flächen die drei Koordinaten sogleich
als Funktionen zweier Hilfsgrössen ansetzt. Wie \textsc{Kommerell} mit Recht
bemerkt\begingroup\GPbothways{orig-222}\footnote{\textsc{M. Cantor}, \textit{Vorlesungen über Geschichte der Mathematik}, Bd. IV, Leipzig 1908, Abschnitt XXIV: \textsc{Kommerell}, \textit{Analytische Geometrie des Raumes und der Ebene}, S.~529.}\endgroup, liegt hierin der erste Schritt zu der Auffassung der krummen
Flächen als selbständiger Gebilde, die erst \textsc{Gauss} mit vollem Bewusstsein
ihrer Bedeutung durchgeführt hat. Ebenso hat \textsc{Gauss}, geleitet von dem allgemeinen
Begriff der Abbildung, jene Parameterdarstellung zur Grundlage seiner
allgemeinen Untersuchungen über die krummen Flächen gemacht.
\par
Endlich ist eine 1775 verfasste, 1786 gedruckte Arbeit über Raumkurven\begingroup\GPbothways{orig-223}\footnote{\textsc{L. Euler}, \textit{Methodus facilis omnia symptomata linearum curvarum non in eodem plano sitarum investigandi}, Acta Petrop., t. 6 pro anno 1782: I, 1786, S.~19, 37.}\endgroup{}
zu erwähnen, in der \textsc{Euler} die Eigenschaften solcher Kurven in der Umgebung
eines Punktes untersucht, indem er durch den Mittelpunkt der Einheitskugel
Parallelen zu den Tangenten zieht, ganz ähnlich wie \textsc{Gauss} im art. 2 der
Neuen allgemeinen Untersuchungen bei ebenen Kurven den Einheitskreis verwendet.
Bei \textsc{Gauss} findet sich, wie schon erwähnt wurde, die Beziehung der
Richtungen im Raume auf die Punkte der Einheitskugel schon in einer auf
das Ende des Jahres 1799 zu setzenden Notiz (Scheda Ac, Varia, begonnen
Nov. 1799, S.~3). In der Selbstanzeige der \textit{Disq. gen.} sagt \textsc{Gauss}: »Dies Verfahren
kommt im Grunde mit demjenigen überein, welches in der Astronomie
in stetem Gebrauch ist, wo man alle Richtungen auf eine fingierte Himmelskugel
von unendlich grossem Halbmesser bezieht« (W. IV, S.~342); man darf
daher annehmen, dass der Gedanke der Abbildung auf die Einheitskugel
(Himmelskugel) der Astronomie seinen Ursprung verdankt.
\par
Die Abbildung einer krummen Fläche auf die Einheitskugel mittels
\Xleaf{orig}{en}{443}{IV 112}\ArithmeticHead{112}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}paralleler Normalen ist schon vor \textsc{Gauss} betrachtet und mit der Lehre von
den Doppelintegralen in Zusammenhang gebracht worden, und zwar von \textsc{O. Rodrigues}
in einer 1815 veröffentlichten Abhandlung\begingroup\GPbothways{orig-224}\footnote{\textsc{O. Rodrigues}, \textit{Sur quelques propriétés des intégrales doubles et des rayons de courbure des surfaces}, Correspondance sur l’école polytechnique, t. 2, 1815, S.~162; abgedruckt im Bulletin de la société philomatique, année 1815, S.~34; vgl. \textsc{P. Stäckel}, \textit{Bemerkungen zur Geschichte der geodätischen Linien}, Leipziger Berichte 1893, S.~456.}\endgroup, ganz ähnlich wie es \textsc{Gauss}
selbst in einer Notiz über die Oberfläche des dreiachsigen Ellipsoides tut,
die wohl bald nach 1813 verfasst ist (W. VIII, S.~367). \textsc{Rodrigues} hat auch
schon erkannt und genau auf dieselbe Weise wie \textsc{Gauss} im art. 7 der \textit{Disq.
gen.} bewiesen, dass das Verhältnis der Abbildung eines Flächenelementes auf
die Einheitskugel zu dem Flächenelement gleich dem Produkte der zugehörigen
Hauptkrümmungen ist. Er folgert daraus, dass das Doppelintegral, das \textsc{Gauss}
als Gesamtkrümmung eines Flächenstückes bezeichnet hat, den Inhalt der
Area auf der Kugelfläche angibt, die durch jene Abbildung erhalten wird, und
da einer geschlossenen Fläche die ganze, einfach oder mehrfach bedeckte
Oberfläche der Kugel entspricht, so ergibt sich der Wert des zugehörigen
Doppelintegrales gleich einem positiven oder negativen Vielfachen von \(2\pi\).
\par
Auf einen zweiten Geometer wird in den \textit{Neuen allgemeinen Untersuchungen}
und in den \textit{Disq. gen.} hingedeutet. Auf \textsc{Monge} bezieht sich nämlich
die Bemerkung, dass die partielle Differentialgleichung zweiter Ordnung
für die auf die Ebene abwickelbaren Flächen »bisher nicht mit der erforderlichen
Strenge bewiesen war« (W. IV, S.~344; vgl. W. IV, S.~237 und VIII,
S.~437). Dass es sich um \textsc{Monge} handelt, ergibt sich aus dem Briefe an
\textsc{Olbers} vom Juli 1828 (W. VIII, S.~444)\begingroup\GPbothways{orig-225}\footnote{Der darin erwähnte, »ungezogene Ausfall« von \textsc{Fayolle} steht im Philosophical Magazine, new series, vol. 4, London 1828, S.~436; er ist abgedruckt im Briefwechsel G.-O., 2, S.~508.}\endgroup; \textsc{Gauss} sagt hier mit Recht, dass
bei \textsc{Monge} das Vorhandensein gerader Linien, nach denen die Fläche gebrochen
wird, erschlichen sei. Im übrigen haben die Untersuchungen des französischen
Geometers, die mehr die Untersuchung besonderer Flächenklassen betreffen,
auf \textsc{Gauss} keinen Einfluss gehabt, und dasselbe gilt auch für dessen Darstellende
Geometrie, die \textsc{Gauss} 1813 mit anerkennenden Worten besprochen
hat (W. IV, S.~359).
\par
Wenn man noch die Anregung hinzunimmt, dass \textsc{Gauss} durch das \textsc{Legendresche}
Theorem über die Zurückführung der kleinen sphärischen Dreiecke
\Xleaf{orig}{en}{444}{IV 113}\ArithmeticHead{113}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}auf ebene Dreiecke erfahren hat, so ist alles erschöpft, was sich aus der Zeit
vor 1827 mit seinen Forschungen über die allgemeine Lehre von den krummen
Flächen in Zusammenhang bringen lässt, teils auf deren Gang einwirkend,
teils nur im Strom der Entwicklung auftauchend und wieder untergehend.
\par
Wie gross der Eindruck war, den die \textit{Disq. gen.} sogleich bei ihrem Erscheinen
machten, geht aus den Briefen von \textsc{Bessel} und \textsc{Schumacher} hervor.
Mit den daran anknüpfenden, bedeutenden Arbeiten \textsc{Mindings} beginnt eine
lange Reihe von Arbeiten, deren Ausgangspunkt die Untersuchungen von \textsc{Gauss}
bilden. Es muss jedoch hier genügen, einige noch nicht erwähnte Abhandlungen
herauszugreifen, die in besonders engen Beziehungen zu den \textit{Disq. gen.}
stehen, und die Wirkung der Grundgedanken auf die weitere Entwicklung in
aller Kürze zu schildern; dabei soll die Geodäsie ganz aus dem Spiele bleiben
und für sie auf den schon erwähnten Aufsatz von \textsc{Galle} verwiesen werden.
\par
Schon \textsc{Euler} hatte in seiner Abhandlung über die Krümmung der Flächen
nach einem passenden Masse (juste mesure) für die Krümmung solcher Gebilde
gefragt, einem Masse, das sich der Krümmung der Kurven an die Seite stellen
lasse, und unter Hinweis auf die Sattelflächen erklärt, dass es auf diese Frage
keine einfache Antwort gebe; man müsse vielmehr die Gesamtheit der Krümmungen
in Betracht ziehen, die den zu einem Punkte gehörigen Normalschnitten
zukommen\begingroup\GPbothways{orig-226}\footnote{Diese richtige Einsicht hat \textsc{Euler} nicht davor bewahrt, bald darauf, 1769, in der \textit{Dioptrica} (Lib. I, § 4, Opera omnia, ser. 3, vol. 3, S.~8) zu behaupten, ein Flächenelement lasse sich stets als sphärisch ansehen, und damit in einen Fehler zurückzufallen, den schon \textsc{Leibniz} begangen hatte (Brief an \textsc{Joh. Bernoulli} vom 29. Juli 1698, \textit{Commercium epistolicum}, Lausanne und Genf 1745, t. 1, S.~387, \textsc{Leibnizens} \textit{Mathematische Schriften}, herausgegeben von \textsc{C. J. Gerhardt}, 1. Abt., Bd. 3, Halle 1855, S.~526). Auch \textsc{D’Alembert} hat sich dieses Fehlers schuldig gemacht (Artikel \textit{Surfaces courbes} in der Encyclopédie méthodique, Abteilung Mathematik, Bd. II, Paris 1784, S.~464).}\endgroup. Später war bei Untersuchungen über biegsame Flächen,
besonders über die Gestalt von Flüssigkeitshäutchen, das arithmetische Mittel
der beiden Hauptkrümmungen aufgetreten, das schon in der von \textsc{Lagrange}
(1765) begründeten Lehre von den Minimalflächen eine Rolle spielte. \textsc{Sophie
Germain} hat dafür 1831 den Ausdruck mittlere Krümmung vorgeschlagen\begingroup\GPbothways{orig-227}\footnote{\textsc{S. Germain}, \textit{Mémoire sur la courbure des surfaces}, \textsc{Crelles} Journal, Bd. 7, 1831, S.~1.}\endgroup;
in einem Briefe an \textsc{Gauss} vom 28. März 1829 bemerkt sie, dieser verfahre
geometrisch, sie selbst mechanisch, denn die elastische Kraft, welche die Fläche
\Xleaf{orig}{en}{445}{IV 114}\ArithmeticHead{114}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}in ihre ursprüngliche Gestalt zurücktreibt, sei der mittleren Krümmung proportional
(Brief im Gauss-Archiv). Nach \textsc{Sturm}\begingroup\GPbothways{orig-228}\footnote{\textsc{R. Sturm}, \textit{Ein Analogon zu Gauss’ Satz von der Krümmung der Flächen}, Mathemat. Annalen, Bd. 21, 1883, S.~379.}\endgroup{} lässt sich die mittlere
Krümmung auf eine ähnliche Art wie das \textsc{Gauss}sche Krümmungsmass erklären;
beschreibt man nämlich um einen Flächenpunkt eine Kugel und bildet
die in die Fläche eingeschnittene Kurve mittels paralleler Normalen auf die
Einheitskugel ab, so ist der Grenzwert des Verhältsnisses der Umfänge beider
Kurven gleich der mittleren Krümmung. Später hat \textsc{Casorati}\begingroup\GPbothways{orig-229}\footnote{\textsc{F. Casorati}, \textit{Mesure de la courbure des surfaces suivant l’idée commune}, Acta math. 14, 1890, S.~95; vgl. auch \textsc{R. v. Lilienthal}, \textit{Zur Theorie des Krümmungsmasses der Flächen}, ebenda, 16, 1892, S.~143.}\endgroup{} das Wort
»Krümmung« beanstandet, weil man auch den Flächen vom \textsc{Gauss}schen Krümmungsmasse
Null eine gewisse Krummheit zuschreiben müsse, und als ein der
Anschauung besser entsprechendes Mass das arithmetische Mittel der Quadrate
der Hauptkrümmungen vorgeschlagen. »Demgegenüber ist zu bemerken, dass
es für eine Fläche überhaupt keinen Ausdruck geben kann, der dem für die
Krümmung einer Kurve völlig entsprechend und zugleich erschöpfend wäre.
Es lassen sich vielmehr von verschiedenen Gesichtspunkten aus für die Flächenkrümmung
mehr oder minder kennzeichnende Ausdrücke aufstellen, die ebenfalls
als Grenzwerte anzusehen sind«\begingroup\GPbothways{orig-230}\footnote{\textsc{R. v. Lilienthal}, \textit{Die auf einer Fläche gezogenen Kurven}, Encyklopädie der mathematischen Wissenschaften, Bd. III, Teil 3, S.~172 (1902).}\endgroup. Jedenfalls hat sich unter ihnen der
\textsc{Gauss}sche Ausdruck durch die Fruchtbarkeit seiner Anwendungen ausgezeichnet.
\par
Im Laufe der Zeit hat sich immer klarer die Wichtigkeit der Formeln
im art. 11 der \textit{Disq. gen.} herausgestellt, vermöge deren die zweiten Ableitungen
der kartesischen Koordinaten eines Punktes der Fläche als lineare homogene
Funktionen der ersten Ableitungen und der Richtungscosinus der Normalen
dargestellt werden. \textsc{Weingarten} hat gezeigt, wie man aus ihnen fast unmittelbar
die bei dem Biegungsproblem auftretende partielle Differentialgleichung
zweiter Ordnung für eine der kartesischen Koordinaten ableiten kann\begingroup\GPbothways{orig-231}\footnote{\textsc{J. Weingarten}, \textit{Über die Theorie der auf einander abwickelbaren Oberflächen}, Festschrift der Technischen Hochschule zu Berlin, 1884.}\endgroup. Auf
dem von \textsc{Gauss} gebahnten Wege weitergehend, haben \textsc{Mainardi}\begingroup\GPbothways{orig-232}\footnote{\textsc{Mainardi}, \textit{Su la teoria generale delle superficie}, Giornale dell’Istituto lombardo, t. 9, 1857, S.~394.}\endgroup{} und \textsc{Codazzi}\begingroup\GPbothways{orig-233}\footnote{\textsc{D. Codazzi}, \textit{Sulle coordinate curvilinee d’una superficie e dello spazio}, Ann. di mat. (2), 1, 1867, S.~293; 2, 1868, S.~101, 269; \textit{Mémoire relatif à l’application des surfaces les unes sur les autres}, Mém. prés. par divers sav., 2. série, t. 27, Paris 1883 (vorgelegt 1859).}\endgroup
\Xleaf{orig}{en}{446}{IV 115}\ArithmeticHead{115}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}der \textsc{Gauss}schen Gleichung zwischen den Fundamentalgrössen erster und zweiter
Ordnung zwei Gleichungen hinzugefügt, in denen auch noch die ersten partiellen
Ableitungen der Fundamentalgrössen zweiter Ordnung auftreten, und
\textsc{Bonnet}\begingroup\GPbothways{orig-234}\footnote{\textsc{O. Bonnet}, \textit{Mémoire sur la théorie des surfaces applicables sur une surface donnée}, Journal de l’école polytechnique, t. 25, cah. 42, 1867, S.~31.}\endgroup{} hat bewiesen, dass umgekehrt durch solche Fundamentalgrössen
erster und zweiter Ordnung, die den drei Fundamentalgleichungen genügen,
die Fläche, abgesehen von ihrer Lage im Raume und einer Spiegelung, vollständig
bestimmt wird.
\par
Schliesslich mögen noch Untersuchungen erwähnt werden, die bei Lebzeiten
von \textsc{Gauss} angestellt worden sind und eine Verallgemeinerung seines
Lehrsatzes über die Winkelsumme eines geodätischen Dreiecks bezweckten.
\textsc{Jacobi}\begingroup\GPbothways{orig-235}\footnote{\textsc{C. G. J. Jacobi}, \textit{Demonstratio et amplificatio nova theorematis Gaussiani de curvatura integra trianguli in data superficie e lineis brevissimis formati}, \textsc{Crelles} Journal, Bd. 16, 1837, S.~344; Werke, Bd. 7, S.~26.}\endgroup{} hat im Jahre 1836 den Satz auf Dreiecke ausgedehnt, die von beliebigen
Raumkurven gebildet werden, wobei nur vorausgesetzt werden muss,
dass in den Ecken die beiden sich schneidenden Kurven dieselbe Hauptnormale
haben; die Abbildung auf die Einheitskugel erfolgt mittels der Hauptnormalen
der Kurven, die ja bei den geodätischen Linien mit den Normalen der Fläche
zusammenfallen. Er hat dafür einen von dem \textsc{Gauss}schen Lehrsatze unabhängigen,
einwandfreien Beweis gegeben. Bedenklich war jedoch eine Bemerkung,
die er dem Beweis vorausschickte, dass nämlich die Verallgemeinerung
des \textsc{Gauss}schen Lehrsatzes sich ohne Mühe (sine negotio) ergebe, wenn man
beachte, dass jede Raumkurve als \raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{usage-446}{}\zlabel{usage-446}}\hyperlink{gl-term-4}{geodätische Linie} einer gewissen Fläche
angesehen werden dürfe. Dies stimmt zwar für eine einzelne Raumkurve,
allein es ist, wie \textsc{Clausen}\begingroup\GPbothways{orig-236}\footnote{\textsc{Th. Clausen}, \textit{Berichtigung eines von Jacobi aufgestellten Theorems}, Astron. Nachrichten, Bd. 20, Nr. 457 vom 29. Sept. 1842.}\endgroup{} zeigte, im Allgemeinen bereits unmöglich, eine
krumme Fläche zu bestimmen, die zwei sich in einem Punkte schneidende
und dort dieselbe Hauptnormale besitzende Raumkurven als geodätische Linien
in sich fasst\begingroup\GPbothways{orig-237}\footnote{Vgl. auch die Briefe von \textsc{Schumacher} an \textsc{Gauss} vom 1. Sept., 9. Nov. und 4. Dez. 1842 und dessen Antwort vom 3. Sept. 1842, Br. G.-Sch. IV, S.~82, 92, 101, 83.}\endgroup. In seiner Erwiderung\begingroup\GPbothways{orig-238}\footnote{\textsc{C. G. J. Jacobi}, \textit{Über einige merkwürdige Curventheoreme}, Astron. Nachrichten, Bd. 20, Nr. 463 vom 15. Dez. 1842; Werke, Bd. 7, S.~34.}\endgroup{} gibt \textsc{Jacobi}, »um einige unbegründeten
\Xleaf{orig}{en}{447}{IV 116}\ArithmeticHead{116}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}Zweifel über die Richtigkeit des Theorems zu beseitigen«, einen vereinfachten
Beweis und bemerkt nebenbei, aus den Darlegungen von \textsc{Clausen} folge, dass
sein Theorem allgemeiner als das \textsc{Gauss}sche sei, womit er stillschweigend jene
Bemerkung (sine negotio) preisgibt.
\par
Wir wenden uns nunmehr zu den Wirkungen, die die \textit{Disquisitiones
generales circa superficies curvas} vom Jahre 1828 im Lauf des neunzehnten
Jahrhunderts ausgeübt haben. Wenn man die gesamte Entwicklung der
mathematischen Wissenschaften während dieses Zeitraums ins Auge fasst, so
sind es zwei Punkte, in denen die Untersuchungen von \textsc{Gauss} zur Flächentheorie
entscheidend eingegriffen haben. Erstens ist \textsc{Gauss}, während man bis
dahin in der Geometrie nur endliche Gruppen von Transformationen betrachtet
hatte, dazu übergegangen, eine unendliche Gruppe (im Sinne von \textsc{S. Lie}) zu
Grunde zu legen, zweitens hat er die Lehre von den krummen Flächen als
die Geometrie einer zweifach ausgedehnten Mannigfaltigkeit in einer Weise
behandelt, die der allgemeinen Lehre von den mehrfach ausgedehnten Mannigfaltigkeiten
den Weg bahnte.
\par
\textsc{F. Klein}\begingroup\GPbothways{orig-239}\footnote{\textsc{F. Klein}, \textit{Vergleichende Betrachtungen über neuere geometrische Forschungen}, Programm, Erlangen 1872, Math. Annalen, Bd. 43, 1893, S.~67, Gesammelte Mathem. Abhandlungen I, 1921, S.~460.}\endgroup{} hat das allgemeine Problem der geometrischen Forschung mit
den Worten formuliert: »Es ist eine Mannigfaltigkeit und in ihr eine Transformationsgruppe
gegeben. Man entwickle die auf die Gruppe bezügliche
Invariantentheorie.« Nachdem die Gruppe der Bewegungen und Spiegelungen
den Ausgangspunkt der geometrischen Forschung gebildet hatte, war man zu
den Gruppen linearer Transformationen übergegangen, die der projektiven
Geometrie eigentümlich sind, und hatte auch andere endliche Gruppen, wie die
der Transformationen durch reziproke Radien, herangezogen. Ein Ansatz zur
Betrachtung unendlicher Gruppen war allerdings schon in der Geometria Situs
gemacht worden, aber die Fragestellung war hier zu allgemein, als dass man
Anhaltspunkte für weitere Untersuchungen hätte gewinnen können; ergeben
sich doch als Invarianten lediglich ganze Zahlen. Dagegen haben die Transformationen
der binären quadratischen Differentialformen zu einer reichgegliederten
Invariantentheorie geführt. Das \textsc{Gauss}sche Krümmungsmass ist
das erste Glied in der Kette solcher Invarianten. Ihm gesellt sich sogleich,
als Beispiel kovarianter Bildungen, die Seitenkrümmung hinzu. Auch findet
\Xleaf{orig}{en}{448}{IV 117}\ArithmeticHead{117}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}sich im art. 21 der \textit{Disq. gen.} bei der Lehre von den geodätischen Linien
schon der Differentialparameter erster Ordnung. Für die Weiterführung nach
der Seite der Flächentheorie ist besonders \textsc{Minding} zu nennen\begingroup\GPbothways{orig-240}\footnote{\textsc{F. Minding}, \textit{Wie sich entscheiden lässt, ob zwei gegebene krumme Flächen auf einander abwickelbar seien oder nicht}, \textsc{Crelles} Journal, Bd. 19, 1893, S.~370.}\endgroup. Untersuchungen
aus der theoretischen Physik veranlassten \textsc{Lamé}\begingroup\GPbothways{orig-241}\footnote{\textsc{G. Lamé}, \textit{Leçons sur les fonctions transcendantes et sur les surfaces isothermes}, Paris 1857.}\endgroup{} bei krummlinigen
Koordinaten für Punkte des \textsc{Euklidischen} Raumes die Differentialparameter
erster und zweiter Ordnung aufzustellen, und nachdem im Jahre 1867 \textsc{Riemanns}
Habilitationsvortrag vom 10. Juni 1854: \textit{Über die Hypothesen, welche
der Geometrie zu Grunde liegen}, veröffentlicht worden war, hat \textsc{Beltrami}\begingroup\GPbothways{orig-242}\footnote{\textsc{E. Beltrami}, \textit{Sulla teorica generale dei parametri differenziali}, Memorie dell’Acc. di Bologna, zweite Reihe, Bd. 8, 1869, S.~551, Opere matematiche II, S.~74.}\endgroup{} die
allgemeine Lehre von den Differentialparametern quadratischer Differentialformen
mit beliebig vielen Veränderlichen entwickelt. Gleichzeitig damit sind
die Untersuchungen von \textsc{Christoffel}\begingroup\GPbothways{orig-243}\footnote{\textsc{E. B. Christoffel}, \textit{Über die Transformation der homogenen Differentialausdrücke zweiten Grades}, Journal f. r. u. a. Math., Bd. 70, 1869, S.~46; Gesammelte mathematische Abhandlungen, Bd. I, S.~352.}\endgroup{} und \textsc{Lipschitz}\begingroup\GPbothways{orig-244}\footnote{\textsc{R. Lipschitz}, \textit{Untersuchungen in Betreff der ganzen homogenen Funktionen von \(n\) Differentialen}, Journal f. r. u. a. Mathematik, Bd. 70, 1869, S.~71, Bd. 71, 1870, S.~274, 288, Bd. 72, 1870, S.~1; \textit{Bemerkungen zu dem Prinzip des kleinsten Zwanges}, ebenda, Bd. 82, 1877, S.~316 (im Anschluss an \textsc{Riemanns} 1876 veröffentlichte Pariser Preisarbeit vom Jahre 1861).}\endgroup{} über die Transformation
solcher Differentialformen. Damit wurde der Forschung ein Feld erschlossen,
das noch heute nicht abgeerntet ist.
\par
Mit der Verallgemeinerung auf beliebig viele Veränderliche kommen wir
zu dem Gesichtspunkt der mehrfach ausgedehnten Mannigfaltigkeiten.
\par
Für \textsc{Gauss} hatten die mehrdimensionalen Räume eine metaphysische Bedeutung.
Es handelt sich hier um Spekulationen, die im 18. Jahrhundert
weit verbreitet waren und die auch ins 19. hinüberreichen\begingroup\GPbothways{orig-245}\footnote{Man vgl. etwa \textsc{F. Zöllner}, \textit{Naturwissenschaft und christliche Offenbarung}, Leipzig 1881, sowie die zahlreichen Veröffentlichungen von \textsc{H. Scheffler} in Braunschweig.}\endgroup. »\textsc{Gauss}, nach
seiner öfters ausgesprochenen innersten Ansicht, betrachtete die drei Dimensionen
des Raumes als eine spezifische Eigentümlichkeit der menschlichen
Seele; Leute, welche dieses nicht einsehen könnten, bezeichnete er einmal in
seiner humoristischen Laune mit dem Namen Böoter. Wir können uns, sagte
er, etwa in Wesen hineindenken, die sich nur zweier Dimensionen bewusst
\Xleaf{orig}{en}{449}{IV 118}\ArithmeticHead{118}{L}{STÄCKEL, GAUSS ALS GEOMETER.}\setcounter{footnote}{0}\nobreak{}sind; höher über uns stehende würden vielleicht in ähnlicher Weise auf uns
herabblicken, und er habe, fuhr er scherzend fort, gewisse Probleme hier bei
Seite gelegt, die er in einem höhern Zustande später geometrisch zu behandeln
gedächte« (\textsc{Sartorius}, S.~81). Solche Gedanken reichen wohl bis in die Jugend
zurück, denn in dem Briefe an \textsc{Grassmann} vom 14. Dezember 1844 (W. X\textsubscript{1},
S 436) sagt \textsc{Gauss}, dessen Tendenzen in der Ausdehnungslehre begegneten
teilweise den Wegen, auf denen er selbst nun seit fast einem halben Jahrhundert
gewandelt sei; dabei beruft er sich auf die Selbstanzeige vom Jahre
1831, an deren Schluss von »Mannigfaltigkeiten von mehr als zwei Dimensionen«
gesprochen wird (W. II, S.~178). Auch zeigt der Brief \textsc{Wachters} an \textsc{Gauss}
vom 12. Dezember 1816 (W. X\textsubscript{1}, S.~481), dass bei dessen Besuch im April
1816 von Räumen mit beliebig vielen Abmessungen die Rede gewesen war.
\par
Die Äusserung von \textsc{Gauss}, über die \textsc{Sartorius} berichtet hat, fällt in die
Zeit zwischen 1847 und 1855. Dass \textsc{Gauss} sich gerade in den letzten Jahren
seines Lebens eingehend mit mehrfach ausgedehnten Mannigfaltigkeiten beschäftigt
hat, lässt auch eine Stelle in den Beiträgen zur Theorie der algebraischen
Gleichungen vom Jahre 1849 erkennen: »Im Grunde gehört der
eigentliche Inhalt der ganzen Argumentation [beim Beweise der Wurzelexistenz]
einem höhern, von Räumlichem unabhängigen Gebiete der allgemeinen
abstrakten Grössenlehre an, dessen Gegenstand die nach der Stetigkeit
zusammenhängenden Grössenkombinationen sind, einem Gebiet, welches zur
Zeit noch wenig angebauet ist und in welchem man sich auch nicht bewegen
kann ohne eine von räumlichen Bildern entlehnte Sprache« (W. III, S.~79).
In einer bald darauf, im Wintersemester 1850/51, gehaltenen Vorlesung über
die Methode der kleinsten Quadrate hat \textsc{Gauss} Gelegenheit genommen, seinen
Zuhörern einige Gedanken über solche »Mannigfaltigkeiten von mehreren
Dimensionen«, allerdings unter Beschränkung auf die verallgemeinerte Massbestimmung
des \textsc{Euklidischen} Raumes, mitzuteilen (W. X\textsubscript{1}, S.~473—481)\begingroup\GPbothways{orig-246}\footnote{Vgl. \textsc{P. Stäckel}, \textit{Eine von Gauss gestellte Aufgabe des Minimums}, Heidelberger Berichte, Jahrgang 1917, 11. Abhandlung.}\endgroup.
\par
Die von \textsc{Gauss} begehrte Lehre von den nach der Stetigkeit zusammenhängenden
Grössenkombinationen hat bekanntlich \textsc{Riemann} in seinem Habilitationsvortrage
vom 10. Juni 1854 begründet; er hat sich dabei für die Konstruktion
des Begriffes einer \(n\)-fach ausgedehnten Mannigfaltigkeit ausdrücklich
\Xleaf{orig}{en}{450a}{IV 119a}\ArithmeticHead{119}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}\setcounter{footnote}{0}\nobreak{}auf die vorher genannten Veröffentlichungen von \textsc{Gauss} (\textit{Selbstanzeige} vom
Jahre 1831, \textit{Beiträge zur Theorie der algebraischen Gleichungen} vom Jahre
1849) berufen und bei der weiteren Untersuchung über die in den Mannigfaltigkeiten
waltenden Massverhältnisse als Grundlage die \textit{Disquisitiones generales
circa superficies curvas} bezeichnet. Durch \textsc{Riemann} haben also die Gedanken,
deren Keime sich in der \textsc{Gauss}schen Abhandlung finden, ihre volle
Entfaltung erfahren. In den folgenden Jahrzehnten hat sich die Bedeutung
dieser Gedanken in immer höherem Masse herausgestellt, nicht allein für die
Mathematik, sondern auch für die analytische Mechanik und schliesslich für
die Grundlagen der theoretischen Physik.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{450b}{IV 119b}\ArithmeticHead{119}{R}{DIE ALLGEMEINE LEHRE VON DEN KRUMMEN FLÄCHEN.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-IV-s34}\textbf{34.}\par\smallskip
\textls[100]{Bibliographischer Anhang.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Die von \textsc{Gauss} Ende 1822 an die Kopenhagener Societät der Wissenschaften eingesandte Abhandlung
über die Abbildung krummer Flächen hatte zwar den Preis erhalten, allein die Gesellschaft überliess es
den Preisträgern, für die Veröffentlichung zu sorgen, und so ist die Preisschrift erst 1825 im dritten und
letzten Heft der von \textsc{Schumacher} als Ergänzung der Astronomischen Nachrichten herausgegebenen Astronomischen
Abhandlungen erschienen. Sie ist abgedruckt in den Werken, Bd. IV, 1873, 2. Abdruck 1880,
S.~189—216. Eine Übersetzung ins Englische, wahrscheinlich von \textsc{Francis Baily} (1764—1844), ist 1828
erschienen:
\par
General solution of the problem: to represent the parts of a given surface on another given surface,
so that the smallest parts of the representation shall be similar to the corresponding parts of the surface
represented. By \textsc{C. F. Gauss}. Answer to the Prize Question proposed by the Royal Society of sciences
at Copenhagen. The philosophical magazine, new series, vol. 4, London 1828, S.~104—113, 206—215.
\par
Im Jahre 1894 ist die Abhandlung von \textsc{A. Wangerin} neu herausgegeben worden; sie findet sich im
Hefte 55 von \textsc{Ostwalds} Klassikern der exakten Wissenschaften: Über Kartenprojection, Abhandlungen von
\textsc{Lagrange} (1779) und \textsc{Gauss} (1822), Leipzig 1894, S.~57—81.
\par
Die Abhandlung über die allgemeine Lehre von den krummen Flächen hat \textsc{Gauss} am 8. Oktober
1827 der Göttinger Societät vorgelegt. Eine von \textsc{Gauss} selbst verfasste Anzeige erschien am 5. November
1827 in den Göttingischen Gelehrten Anzeigen, Stück 177, S.~1761—1768; sie ist abgedruckt in den Werken,
Bd. IV, S.~341—347. Eine Übersetzung der Selbstanzeige ist schon 1829 von \textsc{Francis Baily} herausgegeben
worden:
\par
Account of a paper by Prof. \textsc{Gauss}, intitled: Disquisitiones generales circa superficies curvas, communicated
to the Royal Society of Göttingen on the 8th of october 1827, The philosophical magazine, new
series, vol. 3, London 1828, S.~331—336.
\par
Man vgl. hierzu den Brief von \textsc{Olbers} an \textsc{Gauss} vom 2. Juli 1828 und dessen Antwort Ende Juli
1828 (Br. G.-O. 2, S.~508, 511, zum Teil abgedruckt W. VIII, S.~444—445).
\par
Die Abhandlung selbst ist 1828 in den Denkschriften der Göttinger Societät erschienen:
\par\noindent (1)\quad Disquisitiones generales circa superficies curvas, auctore \textsc{Carolo Friderico Gauss}, Societati regiae
oblatae d. 8. Octob. 1827. Commentationes societatis regiae scientiarum Gottingensis recentiores, Commentationes
classis mathematicae. T. VI (ad annos 1823—1827), Gottingae 1828, S.~99—146.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{451}{IV 120}\ArithmeticHead{120}{L}{STÄCKEL, GAUSS ALS GEOMETER.}
\noindent\hspace*{\parindent}Es gibt Sonderabzüge mit den Seitenzahlen 1 bis 50 und einer besonderen Titelseite, die den Vermerk:
Gottingae, Typis Dieterichianis, 1828 trägt.
\par
Der lateinische Text wurde in der fünften, von \textsc{Liouville} besorgten Ausgabe des Werkes: \textsc{G. Monge},
Application de l’analyse à la géométrie, Paris 1850, S.~505—546 abgedruckt unter dem Titel:
\par\noindent (2)\quad Recherches sur la théorie générale des surfaces courbes, par \textsc{M. C. F. Gauss}.
\par
Es folgen zwei Übersetzungen ins Französische:
\par\noindent (3)\quad Recherches générales sur les surfaces courbes par \textsc{M. Gauss}. Traduit du latin par \textsc{M. T[iburce]
A[badie]}, ancien élève de l’École polytechnique, Nouvelles annales de mathématiques, t. 11, Paris 1852,
S.~195—258.
\par\noindent (4)\quad Recherches générales sur les surfaces courbes, par \textsc{M. C. F. Gauss}, traduites en français, suivies de
notes et d’études sur divers points de la théorie des surfaces et sur certaines classes de courbes, par \textsc{M.
E. Roger}, Paris 1855.
\par
Nach \textsc{H. D. Thompson} (siehe Nr. 9) ist von (4) eine weitere Ausgabe Grenoble 1870, Paris 1871
erschienen.
\par\noindent (5)\quad Die Werke von \textsc{Carl Friedrich Gauss}, herausgegeben von der Königlichen Gesellschaft der Wissenschaften
in Göttingen bringen die Disq. gen. im vierten Bande, Göttingen 1873, S.~217—258; ein zweiter,
unveränderter Abdruck ist 1880 herausgekommen.
\par
Es gibt zwei Übersetzungen ins Deutsche. Die erste ist ein Teil des Werkes: \textsc{O Böklen}, Analytische
Geometrie des Raumes, zweite Auflage, Stuttgart 1884, dessen zweiter Teil den Doppeltitel führt:
\par\noindent (6)\quad Disquisitiones generales circa superficies curvas von \textsc{C. F. Gauss}, ins Deutsche übertragen, mit Anwendungen
und Zusätzen. Die \textsc{Fresnel}sche Wellenfläche.
\par
Die Übersetzung steht S.~197—232. Die erste Auflage, Stuttgart 1861, enthält die Übersetzung der
Disq. gen. noch nicht.
\par
Zweitens ist zu nennen:
\par\noindent (7)\quad Allgemeine Flächentheorie (Disquisitiones generales circa superficies curvas) von \textsc{Carl Friedrich
Gauss} (1827). Deutsch herausgegeben von \textsc{A. Wangerin}. Heft 5 von \textsc{Ostwalds} Klassikern der exakten
Wissenschaften, Leipzig 1889, 62 S.; zweite revidierte Auflage, Leipzig 1900, 64 S.
\par
In den Budapester Mathematisch-physikalischen Blättern hat \textsc{Nikolaus Szíjártó} eine Übersetzung
ins Magyarische veröffentlicht:
\par\noindent (8)\quad A felületek általános elmélete. Irta \textsc{Gauss Károly Frigyes}. Forditotta \textsc{Szíjártó Miklós}. Mathematikai
és physikai lapok, Band 6, Budapest 1897, S.~45—114.
\par
Eine Übersetzung ins Englische enthält das Buch:
\par\noindent (9)\quad \textsc{Karl Friedrich Gauss}, General investigations of curved surfaces of 1827 and 1825. Translated
with notes and a bibliography by \textsc{J. C. Morehead} and \textsc{A. M. Hiltebeitel}. The Princeton University
Library, 1902.
\par
Die Einleitung von \textsc{H. D. Thompson} gibt bibliographische Notizen. Es folgt S.~1—44 die Übersetzung
der Disq. gen. Beigegeben sind Übersetzungen der Selbstanzeige und der 1900 im achten Bande
der Werke aus dem Nachlass herausgegebenen Neuen allgemeinen Untersuchungen über die krummen
Flächen.
\par\bigskip\begin{center}\rule{.18\linewidth}{.3pt}\end{center}
\par
\Needspace{8\baselineskip}\endgroup
\Xleaf{orig}{en}{452}{IV 121}\ArithmeticHead{121}{R}{SCHLUSSBEMERKUNG.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-IV-s35}\textbf{SCHLUSSBEMERKUNG.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Kurze Zeit nach dem Abdruck der vorstehenden Abhandlung in den \textbf{\textit{Materialien für eine wissenschaftliche
Biographie von Gauss}}, wurde der Verfasser \textsc{Paul Stäckel} aus voller Schaffenskraft durch einen
jähen Tod der Wissenschaft entrissen. — Seine grossen Verdienste um die Weiterführung der \textsc{Gauss}ausgabe
vom VIII. Bande an und um die würdige Schilderung der Leistungen von \textsc{Gauss} auf den verschiedenen
Gebieten der Mathematik erfahren mit dem hier wiedergegebenen Aufsatz ihre Krönung. — Als es sich nun
darum handelte, \textsc{Stäckels} Abhandlung über \textit{Gauss als Geometer} in den Band X\textsubscript{2} der Werke einzufügen,
konnte nur ein in allem Wesentlichen unveränderter Wiederabdruck aus den \textit{Materialien} in Frage kommen.
Der Unterzeichnete hat im Vereine mit \textsc{Friedrich Engel} eine sorgfältige Durchsicht der Arbeit
des dahingegangenen Freundes vorgenommen, wobei sich nur an einigen Stellen geringfügige Änderungen
als erforderlich erwiesen haben. Es ist uns aber bekannt, dass \textsc{Stäckel} selbst die Absicht hatte, beim
Wiederabdruck seines Aufsatzes in den Werken einen Punkt näher zu erörtern, den völlig aufzuklären ihm
bei der Abfassung noch nicht gelungen war. Es handelt sich nämlich darum, welche Bedeutung \textsc{Gauss}
der Ausmessung des Dreiecks Brocken, Hohenhagen, Inselsberg in bezug auf die Frage beigelegt hat, ob
man die Euklidische oder eine nichteuklidische Geometrie als theoretische Grundlage für die Messungen
auf der Erde und am Himmel anzunehmen habe. — Da sich im Nachlasse \textsc{Stäckels} keine Aufzeichnung
über diese Frage gefunden hat, so müssen wir uns damit begnügen, diejenigen Stellen aus \textsc{Sartorius von
Waltershausens} Schrift \textit{Gauss zum Gedächtnis} hier wiederzugeben, die sich darauf beziehen.
\par\medskip\begin{center}\rule{.18\linewidth}{.3pt}\end{center}
\endgroup
\noindent\textsc{Sartorius}, S.~53.
\par
». . . Das Heliotrop fand sogleich bei der Hannöverschen Triangulation
seine volle Anwendung und das grosse Dreieck, vielleicht das grösste, welches
gemessen worden ist, nämlich zwischen dem Brocken, dem Inselsberg und dem
Hohenhagen, wurde mit Hilfe desselben so genau gemessen, dass die Summe
der drei Winkel nur um etwa zwei Zehnteile einer Sekunde sich von zwei
Rechten entfernt.«
\par\medskip\noindent\textsc{Sartorius}, S.~81.
\par
». . . Die Geometrie betrachtete \textsc{Gauss} nur als ein konsequentes Gebäude,
nachdem die Parallelentheorie als Axiom an der Spitze zugegeben sei; er sei
indes zur Überzeugung gelangt, dass dieser Satz nicht bewiesen werden könne,
doch wisse man aus der Erfahrung, z. B. aus den Winkeln des Dreiecks
Brocken, Hohenhagen, Inselsberg, dass er näherungsweise richtig sei. Wolle
man dagegen das genannte Axiom nicht zugeben, so folge daraus eine selbständige
Geometrie, die er gelegentlich ein Mal verfolgt und mit dem Namen
Antieuklidische Geometrie bezeichnet habe.«
\par\smallskip\begingroup\small
Hierzu ist noch die oben S.~33 abgedruckte Stelle aus \textsc{Gauss}’ Brief an \textsc{Taurinus} vom 8. November
1824 zu vergleichen.\hfill\textsc{Schlesinger}.
\par\medskip\begin{center}\rule{.23\linewidth}{.3pt}\end{center}
\endgroup
\par\bigskip\Needspace{20\baselineskip}\Xleaf{orig}{en}{453}{IV 122}\NoSourceHead
\Needspace{7\baselineskip}\begin{center}\textbf{Inhaltsverzeichnis.}\end{center}
\begingroup\small

\Xhist{orig-IV-s1}{1.}{Einleitung}{Seite 3}
\Xdivision{orig-IV-h1}{\textbf{I. Die Grundlagen der Geometrie.}}
\Xhist{orig-IV-s2}{2.}{Allgemeines über die Arbeitsweise von \textsc{Gauss}}{— 6}
\Xdivision{orig-IV-h2}{\textit{A. Von den Anfängen der nichteuklidischen Geometrie bis zur Entdeckung der transzendenten Trigonometrie (1792—1817).}}
\Xhist{orig-IV-s3}{3.}{Einleitendes. Die Jugendzeit (1792—1795)}{— 17}
\Xhist{orig-IV-s4}{4.}{Fortschritte in den Grundlagen der Geometrie (1795—1799)}{— 19}
\Xhist{orig-IV-s5}{5.}{Schwanken und Zweifel (1799—1805)}{— 25}
\Xhist{orig-IV-s6}{6.}{Die Entdeckung der transzendenten Trigonometrie (1805—1817)}{— 28}
\Xdivision{orig-IV-h3}{\textit{B. Der Ausbau der nichteuklidischen Geometrie (seit 1817).}}
\Xhist{orig-IV-s7}{7.}{Die Zeit der Geodäsie und der Flächentheorie; \textsc{Schweikart} und \textsc{Taurinus} (1817—1831)}{— 31}
\Xhist{orig-IV-s8}{8.}{Die weitere Entwicklung bei \textsc{Gauss}; \textsc{Johann Bolyai} und \textsc{Lobatschefskij} (1831—1846)}{— 35}
\Xhist{orig-IV-s9}{9.}{Nachwirkung der \textsc{Gauss}schen Gedanken}{— 41}
\Xdivision{orig-IV-h4}{\textit{C. Sonstige Beiträge zur Axiomatik.}}
\Xhist{orig-IV-s10}{10.}{Weitere Untersuchungen über die Grundlagen der Geometrie}{— 42}
\Xdivision{orig-IV-h5}{\textbf{II. Geometria situs.}}
\Xhist{orig-IV-s11}{11.}{Allgemeines über die Geometria situs bei \textsc{Gauss}}{— 49}
\Xhist{orig-IV-s12}{12.}{Verknotungen und Verkettungen von Kurven}{— 50}
\Xhist{orig-IV-s13}{13.}{\textsc{Möbius}, \textsc{Listing}, \textsc{Riemann}}{— 51}
\Xdivision{orig-IV-h6}{\textbf{III. Die komplexen Grössen in ihrer Beziehung zur Geometrie.}}
\Xhist{orig-IV-s14}{14.}{Kreisteilung}{— 56}
\Xhist{orig-IV-s15}{15.}{Elliptische, im besonderen lemniskatische Funktionen}{— 60}
\Xhist{orig-IV-s16}{16.}{Existenz der Wurzeln algebraischer Gleichungen}{— 62}
\Xhist{orig-IV-s17}{17.}{Biquadratische Reste}{— 63}
\Xhist{orig-IV-s18}{18.}{Benutzung der komplexen Grössen für geometrische Untersuchungen}{— 64}
\Xhist{orig-IV-s19}{19.}{Weiterentwicklung der Lehre von den komplexen Grössen}{— 65}
\Xhist{orig-IV-s20}{20.}{Komplexe Grössen mit mehr als zwei Einheiten}{— 67}
\Xdivision{orig-IV-h7}{\textbf{IV. Elementare und analytische Geometrie.}}
\Xhist{orig-IV-s21}{21.}{Allgemeines}{— 69}
\Xhist{orig-IV-s22}{22.}{Das Dreieck}{— 70}

\par\Needspace{3\baselineskip}\Xleaf{orig}{en}{454}{IV 123}\ArithmeticHead{123}{R}{INHALTSVERZEICHNIS.}

\Xhist{orig-IV-s23}{23.}{Das Viereck}{Seite 71}
\Xhist{orig-IV-s24}{24.}{Die Vielecke}{— 74}
\Xhist{orig-IV-s25}{25.}{Der Kreis und die Kugel}{— 76}
\Xhist{orig-IV-s26}{26.}{Kegelschnitte und Flächen zweiter Ordnung}{— 78}
\Xhist{orig-IV-s27}{27.}{Sphärische Trigonometrie}{— 81}
\Xdivision{orig-IV-h8}{\textbf{V. Die allgemine Lehre von den krummen Flächen.}}
\Xhist{orig-IV-s28}{28.}{Entwicklung der Grundgedanken bis zum Jahre 1816}{— 84}
\Xhist{orig-IV-s29}{29.}{Die Kopenhagener Preisschrift (1822).}{— 88}
\Xhist{orig-IV-s30}{30.}{Vorarbeiten zu den Allgemeinen Untersuchungen über die krummen Flächen (1822—1825)}{— 94}
\Xhist{orig-IV-s31}{31.}{Die Entstehung des Disquisitiones generales circa superficies curvas (1826—1827)}{— 101}
\Needspace{9\baselineskip}\Xhist{orig-IV-s32}{32.}{Weitere Untersuchungen über krumme Flächen}{— 106}
\Xhist{orig-IV-s33}{33.}{Bedeutung und Wirkung der Disquisitiones generales}{— 110}
\Xhist{orig-IV-s34}{34.}{Bibliographischer Anhang}{— 119}
\Xhist{orig-IV-s35}{}{\textls[100]{Schlussbemerkung}}{— 121}

\par\nobreak\smallskip\noindent\hfill\rule{.25\linewidth}{.3pt}\hfill\null\par\endgroup\endgroup

\par\smallskip \begingroup\NoSourceHead\Needspace{3\baselineskip}\Xleaf{orig}{en}{457}{s457}
\par\noindent[\textit{Verlagsverzeichnis von B.~G.~Teubner ausgelassen, Digitalisatblatt~457.}]\par
\clearpage\pdfbookmark[0]{GAUSS UND DIE VARIATIONSRECHNUNG VON OSKAR BOLZA}{orig-div-458-0}\hypertarget{orig-div-458-0}{}\zlabel{orig-div-458-0}\Xleaf{orig}{en}{458}{s458}\NoSourceHead
\begin{center}
\vspace*{.7in}
{\Large GAUSS UND DIE VARIATIONSRECHNUNG}\\[.8in]
VON\\[.8in]
{\large OSKAR BOLZA}
\end{center}
\vfill\noindent{\small X\textsubscript{2} Abh. 5.}\hfill{\small 1}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\Xleaf{orig}{en}{460}{V 3}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Die Beziehungen von \textsc{Gauss} zur Variationsrechnung finden sich im wesentlichen
in den beiden Arbeiten: »\textit{Principia generalia theoriae figurae fluidorum in
statu aequilibrii}«\begingroup\GPbothways{orig-247}\footnote{Werke, Bd. V, S.~29.}\endgroup{} und »\textit{Disquisitiones generales circa superficies curvas}«\begingroup\GPbothways{orig-248}\footnote{Werke, Bd. IV, S.~217.}\endgroup. In
der ersten Arbeit hat \textsc{Gauss} \textls[100]{unmittelbar} an einer wichtigen Stelle in die
Entwicklung der Variationsrechnung eingegriffen; in der zweiten spielt die
Variationsrechnung zwar unmittelbar nur eine untergeordnete Rolle, aber um
so grösser ist ihre \textls[100]{mittelbare} Wirkung auf die Variationsrechnung gewesen,
insofern die \textsc{Gauss}schen Untersuchungen über geodätische Linien aufs engste
mit den fundamentalsten Fragestellungen der neueren Variationsrechnung in
Zusammenhang stehen und dazu vielfach den Anstoss gegeben haben. Ferner
findet sich eine wichtige Anwendung der Variationsrechnung in der Arbeit:
»\textit{Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats
der Entfernung wirkenden Anziehungs- und Abstossungskräfte}«\begingroup\GPbothways{orig-249}\footnote{Werke, Bd. V, S.~195.}\endgroup, in der \textsc{Gauss}
ein Existenztheorem der Potentialtheorie nach einer Methode beweist, deren
Grundgedanke mit dem \textsc{Dirichlet}schen Prinzip identisch ist. Mit diesen drei
Arbeiten beschäftigen sich der Reihe nach die drei ersten Teile der folgenden
Darstellung. Daran schliesst sich dann noch ein vierter Teil, in dem verschiedene
vereinzelte kürzere Anwendungen besprochen werden, die \textsc{Gauss}
gelegentlich von der Variationsrechnung gemacht hat, und die sich in seinem
Nachlass gefunden haben.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup
\emergencystretch=4em\relax\NoSourceHead\Xleaf{orig}{en}{461}{V 4}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\ArithmeticHead{4}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\begin{center}\bfseries
\Xplace{orig-V-h1}I. Teil: Die Principia generalia theoriae figurae fluidorum in statu aequilibrii.
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In der Arbeit: \textit{Principia generalia theoriae figurae fluidorum in statu aequilibrii}
werden zum ersten Mal in der Geschichte der Variationsrechnung für
ein zweidimensionales Variationsproblem mit variablem Integrationsbereich die
aus dem Verschwinden der ersten Variation folgenden Bedingungen vollständig
aufgestellt, also nicht nur die partielle Differentialgleichung des Problems,
sondern insbesondere auch die auf die Begrenzung bezügliche \textls[100]{Randbedingung}.

Um daher die Bedeutung dieser Arbeit für die Variationsrechnung würdigen
zu können, wird es nötig sein, einen Überblick über die Geschichte der Extrema
von Doppelintegralen vor \textsc{Gauss} vorauszuschicken.

\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-h2}\textls[80]{I. Abschnitt: Überblick über die Geschichte der Extrema}\par
\textls[80]{von Doppelintegralen vor Gauss.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\Xplace{orig-V-s1}1. Schon in seiner ersten grundlegenden Arbeit vom Jahre 1760/1 hatte
\textsc{Lagrange}\begingroup\GPbothways{orig-250}\footnote{\textit{Essai d'une nouvelle méthode pour déterminer les maxima et les minima des formules intégrales indéfinies}, Miscell. Taurin., Bd. II, 1760—1761, und Oeuvres de \textsc{Lagrange}, Bd. I, S.~353—356.}\endgroup{}
seine neue Variationsmethode auf das Problem der Fläche kleinsten
Inhalts\linebreak \textls[100]{bei gegebener Begrenzung} angewandt und die Aufgabe bis zur
Aufstellung der partiellen Differentialgleichung der Minimalflächen geführt.

In Verallgemeinerung dieser \textsc{Lagrange}schen Untersuchungen hat dann
\textsc{Euler}\begingroup\GPbothways{orig-251}\footnote{Institutiones calculi integralis, Bd. III, Appendix de calculo variationum (1770), Art. 159—174, Opera, Ser. I, vol. 13 (1914), S.~458—469.}\endgroup{}
1770 den ersten Versuch einer allgemeinen Theorie der Extrema
von Doppelintegralen gemacht. Er betrachtet ein Doppelintegral von der Form
\begin{equation*}
J=\iint V(x,y,z,p,q,\ldots)\,dx\,dy\tag{1}
\end{equation*}
wo $z$ eine Funktion der unabhängigen Variabeln $x$, $y$ ist und
\[
p=\frac{\partial z}{\partial x},\quad q=\frac{\partial z}{\partial y},\quad\ldots,
\]
zwar nicht bei fester Begrenzung des gesuchten Flächenstücks, aber doch bei
\textls[100]{festem Integrationsbereich}.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{462}{V 5}
\ArithmeticHead{5}{R}{GESCHICHTE DER EXTREMA VON DOPPELINTEGRALEN VOR GAUSS.}
\noindent\hspace*{\parindent}Da hier nur die Funktion $z$ variiert zu werden braucht, während sowohl
die Grenzen wie die unabhängigen Variabeln unvariiert bleiben, so bietet die
\textls[100]{Aufstellung} der ersten Variation von $J$ keine Schwierigkeiten. Der in bekannter
Weise erhaltene Ausdruck für $\delta J$ wird dann nach dem Vorgang von
\textsc{Lagrange} mittels der der partiellen Integration zugrunde liegenden Formeln
\begin{equation*}
u\frac{\partial v}{\partial x}=\frac{\partial(uv)}{\partial x}-v\frac{\partial u}{\partial x},\quad
u\frac{\partial v}{\partial y}=\frac{\partial(uv)}{\partial y}-v\frac{\partial u}{\partial y}\tag{2}
\end{equation*}
auf die Form gebracht
\begin{equation*}
\delta J=\iint\Omega\omega\,dx\,dy+\iint\left(\frac{\partial A}{\partial x}+\frac{\partial B}{\partial y}\right)dx\,dy.\tag{3}
\end{equation*}
Darin ist $\omega$ der unendlichkleine Zuwachs von $z$ und
\begin{equation*}
\left\{\begin{aligned}
&\Omega=N-\frac{\partial P}{\partial x}-\frac{\partial Q}{\partial y}\ldots,\\
&A=P\omega+\ldots,\quad B=Q\omega+\ldots,
\end{aligned}\right.\tag{4}
\end{equation*}
wenn die partiellen Ableitungen von $V$ nach $z,p,q,\ldots$ beziehungsweise mit
$N,P,Q,\ldots$ bezeichnet werden.

Durch Ausführung je einer Integration in dem zweiten Doppelintegral
wird dann gefolgert
\begin{equation*}
\iint\left(\frac{\partial A}{\partial x}+\frac{\partial B}{\partial y}\right)dx\,dy=\int A\,dy+\int B\,dx.\tag{5}
\end{equation*}

Aus dem Verschwinden von $\delta J$ wird nun geschlossen, dass das in $\delta J$
übrig bleibende Doppelintegral bei beliebiger Wahl von $\omega$ verschwinden muss,
was zunächst auf die partielle Differentialgleichung des Problems
\begin{equation*}
\Omega=0\tag{6}
\end{equation*}
und weiterhin auf die \textls[100]{Grenzgleichung}
\begin{equation*}
\int A\,dy+\int B\,dx=0\tag{7}
\end{equation*}
führt.

Weitere Schlüsse aus dieser Gleichung (7) zu ziehen ist \textsc{Euler} nicht gelungen;
er sagt darüber\begingroup\GPbothways{orig-252}\footnote{\textit{Methodus nova et facilis calculum variationum tractandi}, Novi Comment. Petropol. Bd. XVI (1771, 1772, S.~53); abgedruckt in Institutiones calculi integralis, Bd. IV, 3. Aufl. (1845), S.~605.}\endgroup:
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{463}{V 6}
\ArithmeticHead{6}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\hspace*{\parindent}»Verum quid haec singula membra (nämlich der Gleichung (7)) proprie
significent et ad quemnam usum adhiberi queant, neutiquam adhuc perspicere
licet, unde hoc argumentum cujus prima fundamenta etiamnunc vix jacta sunt
censenda, omnem geometrarum attentionem atque multo accuratiorem investigationem
postulare videtur, quod negotium vix ante suscipere licet, quam
casus nonnulli particulares omni studio et diligentia fuerint evoluti«.

Und ein anderer guter Kenner der Variationsrechnung, \textsc{Brunacci}, bricht
noch vierzig Jahre später, nachdem er in seinem \textit{Corso di matematica sublime}\begingroup\GPbothways{orig-253}\footnote{Bd. IV, Florenz 1808, S.~248.}\endgroup{}
die \textsc{Euler}schen Untersuchungen reproduziert hat, an derselben Stelle in die
Klage aus:

»Siamo sopra una spiaggia da cui si scopre una mar senza fine, e non ci
è dato per anche d’inoltrarvisi, onde fare delle scoperte«.

In der Tat stehen wir hier vor einer der Hauptschwierigkeiten der Theorie
der Extrema von Doppelintegralen, die fast sechzig Jahre lang den Fortschritt
der Variationsrechnung nach dieser Richtung aufgehalten hat, und die erst
durch \textsc{Gauss} vollständig überwunden worden ist\begingroup\GPbothways{orig-254}\footnote{Auf eine zweite, mit der partiellen Integration verbundene Schwierigkeit, auf die ebenfalls bereits \textsc{Euler} gestossen ist, und die erst durch \textsc{Poisson} ihre Erledigung gefunden hat, gehen wir hier nicht ein, da sie erst eintritt, wenn unter dem Integral auch die zweiten Ableitungen von $z$ vorkommen, was bei dem \textsc{Gauss}schen Problem nicht der Fall ist. Vgl. hierüber \textsc{Todhunter}, \textit{A history of the progress of the calculus of variations during the nineteenth century}, Cambridge 1861, Art. 27—29.}\endgroup.

\Xplace{orig-V-s2}2. Während bei mehrdimensionalen Variationsproblemen mit festem Integrationsbereich
die \textls[100]{Aufstellung} der ersten Variation keinerlei Schwierigkeiten
bietet, diese sich vielmehr erst bei der \textls[100]{Umformung} der ersten
Variation durch partielle Integration einstellen, treten bei Problemen mit
\textls[100]{variablem Integrationsbereich},\linebreak oder, was dasselbe ist, bei variabeln
Grenzen, schon sofort bei der Aufstellung der ersten Variation erhebliche
Schwierigkeiten auf. Zu ihrer Überwindung sind von Anfang an zwei wesentlich
von einander verschiedene Methoden angewandt worden, die sich auch
in ihrer weiteren Entwicklung scharf von einander getrennt gehalten haben:
die Methode der Variation der Grenzen und die Methode der Variation der
unabhängigen Variabeln.

Die Methode der \textls[100]{Variation der Grenzen} ist dadurch charakterisiert,
dass bei ihr von vornherein das mehrfache Integral als Aufeinanderfolge
\Xleaf{orig}{en}{464}{V 7}
\ArithmeticHead{7}{R}{GESCHICHTE DER EXTREMA VON DOPPELINTEGRALEN VOR GAUSS.}\nobreak{}einfacher Integrale mit fester Integrationsordnung aufgefasst wird, und dass die
unbekannten Funktionen und die Grenzen, nicht aber die unabhängigen
Variabeln variiert werden. Demgegenüber liegt der Methode der \textls[100]{Variation
der unabhängigen Variabeln}\linebreak bewusst oder unbewusst die Auffassung des
mehrfachen Integrals als Grenze einer Summe zugrunde, und es werden die
unbekannten Funktionen und die unabhängigen Variabeln, nicht aber die
Grenzen variiert. Die Methode der Variation der Grenzen ist die nächstliegende,
begrifflich einfachere; sie hat rein analytischen Charakter und ist
schon frühzeitig mit Klarheit und Präzision und fehlerfrei durchgeführt worden.
Die Methode der Variation der unabhängigen Variabeln dagegen hat sich in
näherem Zusammenhang mit der Anschauung gehalten; sie ist jedoch von
ihrem ersten Auftreten bei \textsc{Lagrange} an mit Unklarheiten und Missverständnissen
belastet gewesen, die vielfach zu direkten Fehlern geführt haben.
Diesen Nachteilen stehen aber auch entscheidende Vorteile gegenüber: Die
Methode der Variation der unabhängigen Variabeln ist nicht nur für die Behandlung
geometrischer Aufgaben die geeignetere, sondern man kann geradezu
sagen, dass die Methode der Variation der Grenzen, wenigstens in der Form,
in der sie sich geschichtlich weiterentwickelt hat, für eine befriedigende Lösung
geometrischer Aufgaben untauglich ist (siehe unten Nr. 5).
\endgroup
\begingroup\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{5}
\ArithmeticHead{7}{R}{GESCHICHTE DER EXTREMA VON DOPPELINTEGRALEN VOR GAUSS.}
\par\Needspace{3\baselineskip}\noindent\hspace*{\parindent}\Xplace{orig-V-s3}3. Obwohl \textsc{Gauss} sich der Methode der Variation der unabhängigen
Variabeln bedient, so ist es der Vollständigkeit halber doch erforderlich,
einiges über die Methode der Variation der Grenzen vorauszuschicken.
Der Grundgedanke der Methode kommt schon bei \textsc{Lagrange}\begingroup\GPbothways{orig-255}\footnote{Oeuvres de \textsc{Lagrange}, Bd. XIV, S.~147—149.}\endgroup{} vor in
einem Brief an \textsc{Euler} vom 20. November 1755 und zwar bei der Lösung des
Problems der Brachistochrone von einem gegebenen Punkt nach einer gegebenen
Kurve.
Aber erst siebzig Jahre später (1825) ist die Methode von \textsc{Ohm}\begingroup\GPbothways{orig-256}\footnote{\textsc{Martin Ohm}, \textit{Die Lehre vom Grössten und Kleinsten}, Berlin 1825.}\endgroup{} systematisch
durchgeführt und auch auf Doppelintegrale angewandt worden. Dabei
ist zunächst die Sorgfalt hervorzuheben, die \textsc{Ohm} im Gegensatz zu seinen Vorgängern
auf die Bezeichnung verwendet. So hat er bereits — siebzehn Jahre
vor \textsc{Sarrus} — ein einfaches und ein doppeltes \textls[100]{Substitutionszeichen}, und
die Grenzen der bestimmten Integrale werden stets angegeben, ebenso die
\par\Xleaf{orig}{en}{465}{V 8}
\ArithmeticHead{8}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}Integrationsordnung bei Doppelintegralen. Dieser sorgfältigen Bezeichnung
ist es nun auch zum grossen Teil zuzuschreiben, dass \textsc{Ohm} bei der Variation
der Doppelintegrale ganz wesentlich über seine Vorgänger \textsc{Euler} und \textsc{Lagrange}
hinausgekommen ist.

\textsc{Ohm} legt seinen Untersuchungen die \textsc{Euler}sche Auffassung der Variation
als Differentiation nach einem Parameter zugrunde. Dem entsprechend werden
in dem zu variierenden Doppelintegral
\begin{equation*}
J=\int_{x_0}^{x_1}\left(\int_{y_0(x)}^{y_1(x)}V\left(x,y,z,\frac{\partial z}{\partial x},\frac{\partial z}{\partial y},\ldots\right)dy\right)dx\tag{8}
\end{equation*}
die Grössen:
\[
z(x,y),\quad y_0(x),\quad y_1(x),\quad x_0,\quad x_1
\]
durch Funktionen eines Parameters $\varkappa$:
\[
\bar z(x,y,\varkappa),\quad\bar y_0(x,\varkappa),\quad\bar y_1(x,\varkappa),\quad\bar x_0(\varkappa),\quad\bar x_1(\varkappa)
\]
ersetzt, die sich für $\varkappa=0$ auf die vorigen reduzieren. Das so entstehende
Integral $\bar J$ wird dann nach $\varkappa$ differentiiert und dann $\varkappa=0$ gesetzt. Durch
zweimalige Anwendung der Regel für die Differentiation eines bestimmten
Integrals nach einem Parameter ergibt sich die folgende \textls[100]{erste Fundamentalformel
von \textsc{Ohm}}\begingroup\GPbothways{orig-257}\footnote{\textsc{Ohm}, loc. cit. 7), S.~121, 122. \textsc{Ohm} selbst leitet die Formel (9) durch zweimalige Anwendung der von ihm vorher bewiesenen entsprechenden Formel für einfache Integrale ab.}\endgroup:
\begin{equation*}
\begin{aligned}
\delta J={}&\int_{x_0}^{x_1}\int_{y_0}^{y_1}\delta V\,dy\,dx
+\int_{x_0}^{x_1}\delta y_1\Big|^{y_1}V\,dx-\int_{x_0}^{x_1}\delta y_0\Big|^{y_0}V\,dx\\
&+\delta x_1\Big|^{x_1}\int_{y_0}^{y_1}V\,dy-\delta x_0\Big|^{x_0}\int_{y_0}^{y_1}V\,dy.
\end{aligned}\tag{9}
\end{equation*}

Dabei haben wir von dem einfachen Substitutionssymbol in der aus dem
\textsc{Lindelöf-Moigno}schen Lehrbuch\begingroup\GaussNewcommand{\thefootnote}{8a)}\begingroup\GPbothways{orig-258}\footnote{\textsc{F. Moigno, L. Lindelöf}, \textit{Leçons sur le calcul différentiel et intégral}, IV, Calcul des Variations, Paris 1861.}\endgroup\endgroup\setcounter{footnote}{8}\ 
bekannten Form Gebrauch gemacht, und
das Symbol $\delta$ bedeutet allgemein die Operation
\[
\delta\varphi=\left(\frac{\partial\bar\varphi}{\partial\varkappa}\right)_{\varkappa=0}.
\]
\Xleaf{orig}{en}{466}{V 9}
\ArithmeticHead{9}{R}{GESCHICHTE DER EXTREMA VON DOPPELINTEGRALEN VOR GAUSS.}\nobreak{}Mit der Formel (9) war die Aufgabe der \textls[100]{Aufstellung} der ersten Variation
für Doppelintegrale mit variablen Grenzen gelöst.

\Xplace{orig-V-s4}4. Von fast noch grösserer Wichtigkeit ist die \textls[100]{Umformung}, die nunmehr
\textsc{Ohm} mit dem in der Formel (9) auftretenden Doppelintegral vornimmt,
nachdem er dasselbe zunächst auf die Form (3) gebracht hat. — Die Schwierigkeit,
aus der Gleichung (7) weitere Folgerungen zu ziehen, hatte im wesentlichen
darin bestanden, dass in den beiden einfachen Integralen auf der linken
Seite nach verschiedenen Variabeln und zwischen verschiedenen Grenzen integriert
wird. Um diesem Übelstand abzuhelfen, macht \textsc{Ohm} von der folgenden
Formel Gebrauch, die sich unmittelbar aus der Regel für die Differentiation
eines bestimmten Integrals nach einem Parameter ergibt,
\begin{equation*}
\int_{y_0}^{y_1}\frac{\partial A(x,y)}{\partial x}\,dy
=\frac{d}{dx}\int_{y_0}^{y_1}A(x,y)\,dy-A(x,y_1)\frac{dy_1}{dx}+A(x,y_0)\frac{dy_0}{dx}.\tag{10}
\end{equation*}
Hiernach erhält man an Stelle der \textsc{Euler}schen Formel (5) die folgende
\begin{equation*}
\int_{x_0}^{x_1}\int_{y_0}^{y_1}\left(\frac{\partial A}{\partial x}+\frac{\partial B}{\partial y}\right)dy\,dx
=\Big|_{x_0}^{x_1}\int_{y_0}^{y_1}A\,dy+\int_{x_0}^{x_1}\Big|_{y_0}^{y_1}\left(B-A\frac{dy}{dx}\right)dx,\tag{11}
\end{equation*}
wobei wir zur Abkürzung ausser von dem \textsc{Cauchy}schen Doppel-Substitutionszeichen
noch von der \textsc{Lindelöf}schen Bezeichnung
\begin{equation*}
\Big|_{y_0}^{y_1}A\frac{dy}{dx}=\frac{dy_1}{dx}\Big|^{y_1}A-\frac{dy_0}{dx}\Big|^{y_0}A\tag{12}
\end{equation*}
Gebrauch gemacht haben.

Die Anwendung der Formel (11) auf das in (9) vorkommende Doppelintegral
liefert für den einfachsten Fall, wo in dem Integral $J$ keine höheren
als die ersten Ableitungen der Funktion $z$ vorkommen, die folgende \textls[100]{zweite
Fundamentalformel von \textsc{Ohm}}\begingroup\GPbothways{orig-259}\footnote{\textsc{Ohm}, loc. cit. 7), S.~306; bereits \textsc{Todhunter} hat auf die Formel (13) von \textsc{Ohm} aufmerksam gemacht, loc. cit. 5), S.~32.}\endgroup:
\begin{equation*}
\begin{aligned}
\int_{x_0}^{x_1}\int_{y_0}^{y_1}\delta V\,dy\,dx
={}&\int_{x_0}^{x_1}\int_{y_0}^{y_1}\left(N-\frac{\partial P}{\partial x}-\frac{\partial Q}{\partial y}\right)\omega\,dy\,dx\\
&+\Big|_{x_0}^{x_1}\int_{y_0}^{y_1}P\omega\,dy+\int_{x_0}^{x_1}\Big|_{y_0}^{y_1}\left(Q-P\frac{dy}{dx}\right)\omega\,dx.
\end{aligned}\tag{13}
\end{equation*}
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{467}{V 10}
\ArithmeticHead{10}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\hspace*{\parindent}Der Ausdruck, der sich nunmehr durch Kombination von (9) und (13)
für $\delta J$ ergibt, hat die folgenden beiden Eigenschaften:

1) Die Integrationen und Substitutionen werden in allen Gliedern von $\delta J$
in derselben festen Reihenfolge ausgeführt.

2) In keinem Glied kommt unter einem Integralzeichen eine nach der
Integrationsvariabeln genommene partielle Ableitung von $\omega$ vor.

Das sind aber gerade die beiden charakteristischen Eigenschaften der
Normalform, auf die \textsc{Sarrus} in seiner Preisarbeit\begingroup\GPbothways{orig-260}\footnote{\textit{Recherches sur le calcul des variations}, eingereicht 1842, jedoch erst 1848 veröffentlicht in den Mémoires présentés par divers savants à l’Académie des Sciences (Paris), Bd. X, S.~1—128.}\endgroup{} die erste Variation eines
beliebigen $n$-fachen Integrals gebracht hat. \textsc{Ohm} hat also mit den beiden
Formeln (9) und (13) für den einfachsten Typus von Doppelintegralen die
\textsc{Sarrus}schen Resultate bereits vorweggenommen.

Damit war \textsc{Ohm} sehr nahe an die Ableitung der »Randbedingungen«
herangekommen; den letzten Schritt jedoch, die Aufstellung eines »Fundamentallemmas«,
das ihm gestattet hätte, alle Folgerungen aus dem Verschwinden
der ersten Variation zu ziehen, hat er nicht gemacht. Er hat zwar auch nach
dieser Richtung Untersuchungen angestellt; dieselben haben aber zu keinem
befriedigenden Ergebnis geführt\begingroup\GPbothways{orig-261}\footnote{\textsc{Ohm}, loc. cit. 7), S.~75—80; der allgemeine Satz auf S.~79 ist unrichtig.}\endgroup. — In seiner grossen Preisarbeit (1842) hat
dann \textsc{Sarrus} dieselbe Methode der Variation der Grenzen systematisch und
mit grösster Konsequenz auf beliebige vielfache Integrale ausgedehnt und die
ganze Theorie durch sein »allgemeines Fundamentallemma«\begingroup\GPbothways{orig-262}\footnote{\textsc{Sarrus}, loc. cit. 10), S.~55—84.}\endgroup{} erst zum vollen
Abschluss gebracht. Auch die gleichzeitige Preisarbeit von \textsc{Delaunay}\begingroup\GPbothways{orig-263}\footnote{\textit{Mémoire sur le calcul des variations}, eingereicht 1842, veröffentlicht 1843 im Journal de l’École Polytechnique, Cahier 29, S.~37—120.}\endgroup{} bedient
sich der Methode der Variation der Grenzen und ebenso die beiden
wichtigsten Lehrbücher der Variationsrechnung des neunzehnten Jahrhunderts,
\textsc{Jellett}\begingroup\GaussNewcommand{\thefootnote}{13a)}\begingroup\GPbothways{orig-264}\footnote{\textsc{J. H. Jellett}, \textit{An elementary treatise on the calculus of variations}, Dublin 1850; deutsch von \textsc{C. H. Schnuse}, Braunschweig 1860.}\endgroup\endgroup\setcounter{footnote}{13}\ und \textsc{Lindelöf-Moigno}\GPalsoat{orig-258}{\textsuperscript{8a)}}, die sich bezw. an \textsc{Delaunay} und \textsc{Sarrus}
anlehnen.
\endgroup
\begingroup\NoSourceHead
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{13}
\ArithmeticHead{10}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\par\Needspace{3\baselineskip}\noindent\hspace*{\parindent}\Xplace{orig-V-s5}5. Die Methode der Variation der Grenzen, wie sie von \textsc{Ohm} und \textsc{Sarrus}
ausgebildet worden ist, lässt an Klarheit und Einfachheit nichts zu wünschen
\par\Xleaf{orig}{en}{468}{V 11}
\ArithmeticHead{11}{R}{GESCHICHTE DER EXTREMA VON DOPPELINTEGRALEN VOR GAUSS.}\nobreak{}übrig. Sie leidet aber an einer Schwäche, auf die wir schon oben angespielt
haben (Nr. 2), und die zu Tage tritt, sobald man die Methode auf geometrische
Aufgaben anwenden will. Man sehe sich z. B. die geradezu ungeheuerlichen
Formeln an, die \textsc{Sarrus}\begingroup\GPbothways{orig-265}\footnote{\textsc{Sarrus}, loc. cit. 10), S.~102—114.}\endgroup{} nötig hat, um das einfache Problem des Körpers
von grösstem Volumen bei gegebener Oberfläche zu behandeln.

Der Grund dieser Schwäche scheint mir darin zu liegen, dass die Aufgabe,
die durch die \textsc{Ohm-Sarrus}sche Methode gelöst wird, im allgemeinen für
die Geometrie kein Interesse hat, während umgekehrt die Aufgaben, die für
die Geometrie Interesse haben, nicht unter die \textsc{Ohm-Sarrus}sche Theorie fallen.
Denn der Integrationsbereich des Integrals (8) ist der durch die Geraden $AB$:
$x=x_0$, $CD$: $x=x_1$ einerseits und die beiden Kurven $AC$: $y=y_0(x)$, $BD$:
$y=y_1(x)$ andererseits eingeschlossene Bereich der $x,y$-Ebene, wobei $x_0<x_1$
und $y_0(x)\EqualAboveLess y_1(x)$ für $x_0\EqualAboveLess x\EqualAboveLess x_1$ vorausgesetzt wird. Einen solchen Bereich
wollen wir der Kürze halber einen »Elementarbereich« nennen.

Dann ist auch für das variierte Integral $\bar J$ der Integrationsbereich ein
Elementarbereich $\bar A\bar C\bar D\bar B$ und die Aufgabe, mit deren Lösung sich die Methode
der Variation der Grenzen beschäftigt, lautet in geometrischer Fassung
(für den Fall des Doppelintegrals):

Unter allen Flächenstücken: $z=z(x,y)$, deren Projektionen auf die $x,y$-Ebene
Elementarbereiche sind, dasjenige zu bestimmen, das ein Extremum für
das Doppelintegral $J$ liefert.

Diese Beschränkung auf Elementarbereiche erscheint aber vom geometrischen
Standpunkt aus durchaus unnatürlich und gekünstelt, und wird wohl
nur in den seltensten Fällen einmal bei einer aus der Geometrie selbst entsprungenen
Aufgabe auftauchen.

Man kann nun versuchen, diesem Mangel dadurch abzuhelfen, dass man
dem Elementarbereich die Bedingung auferlegt, dass die Punkte $A$ und $B$, $C$
und $D$ zusammenfallen sollen, und dass überdies die beiden Kurven $y=y_0(x)$
und $y=y_1(x)$ die Ordinaten $x=x_0$ und $x=x_1$ in den Punkten $A=B$, bezw.
$C=D$ berühren, und analog für die variierten Kurven.

Dann tritt aber der Übelstand ein, dass die Ableitungen $dy_0/dx$ und $dy_1/dx$
für die Werte $x=x_0$ und $x=x_1$ unendlich werden. Das macht sich zwar
\Xleaf{orig}{en}{469}{V 12}
\ArithmeticHead{12}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}bei der Ableitung der Formel (9) noch nicht geltend, macht aber die Umformung
der ersten Variation durch partielle Integration, — wenigstens in
der Form, wie sie von \textsc{Ohm}, \textsc{Sarrus} und \textsc{Delaunay} gehandhabt worden
ist —, hinfällig. Das ist ein Einwand, der auch die sonst so vortrefflichen
Lehrbücher von \textsc{Jellett} und \textsc{Lindelöf-Moigno} unbefriedigend erscheinen lässt,
soweit es sich um geometrische Anwendungen der Variationsrechnung handelt.

Die Lösung der hier vorliegenden Schwierigkeit wird einerseits durch
Einführung des Begriffs des Linienintegrals, andererseits durch die Methode
der Variation der unabhängigen Variabeln geliefert, zu deren Betrachtung
wir nunmehr übergehen.

\Xplace{orig-V-s6}6. Die Methode der \textls[100]{Variation der unabhängigen Variabeln} knüpft
unmittelbar an die Definition des $\delta$-Algorithmus an, die \textsc{Lagrange}\begingroup\GPbothways{orig-266}\footnote{\textsc{Lagrange}, loc. cit. 1), S.~336. Es verdient jedoch hervorgehoben zu werden, dass \textsc{Lagrange} in seinen ersten \textls[100]{brieflichen} Mitteilungen über seine Entdeckung an \textsc{Euler} vom Jahre 1755 die Variable $x$ noch nicht variiert, vgl. \textsc{Lagrange}, loc. cit. 6), S.~140, 148.}\endgroup{} in seiner
ersten Veröffentlichung (1760/1) über Variationsrechnung zunächst für einfache
Integrale gegeben hat:

Unter $Z$ wird eine beliebige Funktion der Variabeln $x,y,z$ und einer
Anzahl ihrer \textls[100]{Differentiale} verstanden und dann $\delta Z$ definiert als das Differential
dieser Funktion $Z$ in Bezug auf die als unabhängige Variable betrachteten
Grössen $x,y,z,dx,dy,dz,d^2x,d^2y,d^2z,\ldots$ Dazu kommen dann
die Gleichungen
\[
\begin{gathered}
\delta\!\int Z=\int\delta Z,\\
\delta dx=d\delta x,\quad\delta d^2x=d^2\delta x,\quad\ldots
\end{gathered}
\]

Es unterliegt keinem Zweifel, dass \textsc{Lagrange} sich dabei die Variabeln
$x,y,z$ als Funktionen einer unbestimmt gelassenen unabhängigen Hilfsvariabeln,
die wir $t$ nennen wollen, gedacht hat, obgleich er dies nirgends ausdrücklich
ausgesprochen hat. Daher kann man bei \textsc{Lagrange} streng genommen noch
nicht von einer Variation der \textls[100]{unabhängigen} Variabeln sprechen, insofern
bei ihm $x,y,z$ gleichberechtigt auftreten und die wahre unabhängige Variable
$t$ nicht variiert wird.

Etwas anders liegen die Dinge bereits bei \textsc{Euler}\begingroup\GPbothways{orig-267}\footnote{\textsc{Euler}, loc. cit. 2), Art. 1—174.}\endgroup, der in den \textit{Institutiones
calculi integralis} (1770) eine ausführliche und systematische Darstellung und
\Xleaf{orig}{en}{470}{V 13}
\ArithmeticHead{13}{R}{GESCHICHTE DER EXTREMA VON DOPPELINTEGRALEN VOR GAUSS.}\nobreak{}Weiterführung der \textsc{Lagrange}schen Variationsmethode gegeben hat. Da er im
Gegensatz zu \textsc{Lagrange} das zu variierende Integral im einfachsten Fall in
der Form
\[
\begin{gathered}
U=\int V(x,y,p,q,\ldots)\,dx,\\
p=\frac{dy}{dx},\quad q=\frac{dp}{dx},\quad\ldots
\end{gathered}
\]
annimmt, so erscheint die Variable $x$ so ausgesprochen in der Rolle der unabhängigen
Variabeln, dass man bei \textsc{Euler} füglich von einer Variation der
\textls[100]{unabhängigen} Variabeln reden kann, wenn er selbst sich auch $x$ und $y$
als Funktionen einer Hilfsvariabeln gedacht haben mag, wofür mancherlei
Anzeichen sprechen.

Nun hat zwar einerseits \textsc{Euler} durch geometrische Deutung des Variationsprozesses
dem \textsc{Lagrange}schen Algorithmus einen mehr konkreten Inhalt zu
geben gesucht, andererseits hat er aber doch auch zu einer rein mechanischen
Anwendung des $\delta$-Prozesses beigetragen; so, wenn er z. B. ohne jede weitere
Begründung schreibt
\[
\delta U=\int\delta(V\,dx)=\int(\delta V\,dx+V\delta dx),
\]
oder wenn er die Gleichung
\[
\delta\left(\frac{dy}{dx}\right)=\frac{dx\,\delta dy-dy\,\delta dx}{dx^2}
=\frac{d\delta y}{dx}-\frac{dy}{dx}\frac{d\delta x}{dx}
\]
mit den Worten begründet\begingroup\GPbothways{orig-268}\footnote{\textsc{Euler}, loc. cit. 2), Art. 45.}\endgroup: »Variatio quaesita $\delta p$ per notas differentiationis
regulas reperitur, dummodo loco signi differentiationis $\partial$ scribatur signum variationis
$\delta$«. Ganz unverhüllt ist dann später diese wörtliche, rein mechanische
Anwendung der \textsc{Lagrange}schen Definition des $\delta$-Algorithmus, — für die wir
in der Folge die Bezeichnung »\textit{formale Variation}« gebrauchen werden — bei
der die Bedeutung der Operation vollständig hinter dem Algorithmus zurückgetreten
ist, und bei der keinerlei Bezugnahme auf eine Hilfsvariable mehr
erkennbar ist, bei \textsc{Lacroix}\begingroup\GPbothways{orig-269}\footnote{\textit{Traité du calcul différentiel et du calcul intégral}, Bd. II, 2. Aufl., Paris 1814. Vgl. insbesondere Art. 845, 861, 862.}\endgroup{} aufgetreten und hat von da aus den unheilvollsten
Einfluss auf die Weiterentwicklung der Variationsrechnung ausgeübt. Denn
diese wörtliche Anwendung der \textsc{Lagrange}schen Definition des $\delta$-Algorithmus
\Xleaf{orig}{en}{471}{V 14}
\ArithmeticHead{14}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}bei gleichzeitiger Variation der unabhängigen Variabeln ist \textls[100]{falsch}, wie schon
die direkte Anwendung auf die zweite Ableitung $d^2y/dx^2$ zeigt, und sie musste,
konsequent durchgeführt, früher oder später zu falschen Resultaten führen,
wie dies denn auch bei der Variation der Doppelintegrale tatsächlich eingetreten
ist.
\endgroup
\begingroup\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{18}
\ArithmeticHead{14}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\par\Needspace{3\baselineskip}\noindent\hspace*{\parindent}\Xplace{orig-V-s7}7. Der erste Versuch, die Methode der Variation der unabhängigen Variabeln
auf zweidimensionale Probleme anzuwenden, rührt von \textsc{Euler}\begingroup\GPbothways{orig-270}\footnote{\textsc{Euler}, loc. cit. 2), Art. 141—149.}\endgroup{} (1770)
her. Er deutet den Variationsprozess geometrisch: den Variabeln $x,y,z$, die
als rechtwinklige Koordinaten eines Punktes einer Fläche $z=z(x,y)$ aufgefasst
werden, werden unendlich kleine Zuwächse $\delta x$, $\delta y$, $\delta z$ erteilt, die Funktionen
der beiden unabhängigen Variabeln $x,y$ sind. Dadurch entsteht eine der
ersten unendlich benachbarte Fläche, wobei zugleich dem Punkt $x,y,z$ der
ursprünglichen Fläche der Punkt $x+\delta x$, $y+\delta y$, $z+\delta z$ der zweiten Fläche
zugeordnet ist.
Es kommt nun zunächst auf die Berechnung der Variation der partiellen
Ableitungen
\[
p=\frac{\partial z}{\partial x},\quad q=\frac{\partial z}{\partial y}
\]
an. \textsc{Euler} schliesst aus der Bedeutung von $\delta p$, dass
\[
\delta p=\frac{\partial(z+\delta z)}{\partial(x+\delta x)}-\frac{\partial z}{\partial x}
=\frac{\partial z+\partial\delta z}{\partial x+\partial\delta x}-\frac{\partial z}{\partial x}
\]
und erhält daraus durch Vernachlässigung unendlich kleiner Grössen höherer
Ordnung
\begin{equation*}
\delta p=\frac{\partial\delta z}{\partial x}-p\frac{\partial\delta x}{\partial x}\tag{14}
\end{equation*}
und die analoge Formel für $\delta q$.
Das ist dasselbe Resultat, dass sich auch durch rein mechanische Anwendung
des $\delta$-Algorithmus nach der Formel
\[
\delta\left(\frac{\partial z}{\partial x}\right)
=\frac{\partial x\,\delta\partial z-\partial z\,\delta\partial x}{\partial x^2}
\]
unter Benutzung der Gleichungen $\delta\partial x=\partial\delta x$, $\delta\partial z=\partial\delta z$ ergeben haben würde,
\par\Xleaf{orig}{en}{472}{V 15}
\ArithmeticHead{15}{R}{GESCHICHTE DER EXTREMA VON DOPPELINTEGRALEN VOR GAUSS.}\nobreak{}und in der Tat haben später \textsc{Lagrange}\begingroup\GPbothways{orig-271}\footnote{Oeuvres de \textsc{Lagrange}, Bd. XI, S.~105: »On aura, en différentiant« (nämlich mit dem Symbol $\delta$).}\endgroup{} und \textsc{Lacroix}\begingroup\GPbothways{orig-272}\footnote{\textsc{Lacroix}, loc. cit. 18), Art. 861: »différentiant ces fractions à la manière ordinaire, et changeant un $d$ en $\delta$«.}\endgroup{} die Formel (14) auf
diese Weise abgeleitet.

Aus den Formeln für $\delta p$, $\delta q$ leitet dann \textsc{Euler} die Variationen der zweiten
partiellen Ableitungen her, indem er diese schreibt
\[
r=\frac{\partial p}{\partial x},\quad s=\frac{\partial p}{\partial y}=\frac{\partial q}{\partial x},\quad t=\frac{\partial q}{\partial y}.
\]

Die Variation von $\delta s$ kann man dabei auf zwei verschiedenen Wegen
erhalten, die jedoch zu verschiedenen Resultaten führen. Um den Widerspruch
aufzuklären, sucht nun \textsc{Euler} nachzuweisen, dass \textls[100]{$\delta x$ nur von $x$, $\delta y$ nur von
$y$ abhängen dürfen}. Bei dieser spezialisierenden Annahme fallen dann die
beiden verschiedenen Werte von $\delta s$ zusammen.

Aber \textsc{Euler} traut der Sache selbst nicht recht; er schreibt: »Omnibus
autem dubiis in hac investigatione felicissime occurremus, si soli quantitati $z$
variationes tribuamus, binis reliquis $x$ et $y$ plane invariatis relictis, ita ut sit
tam $\delta x=0$ quam $\delta y=0$«. Er gibt daher, um sicher zu gehen, bei der
weiteren Behandlung der Doppelintegrale, über die wir bereits in Nr. 1 berichtet
haben, die Variation der unabhängigen Variabeln $x,y$ auf und variiert
nur die Funktion $z$; und dabei ist er auch in seiner späteren Arbeit\begingroup\GPbothways{orig-273}\footnote{\textsc{Euler}, loc. cit. 3).}\endgroup{} vom
Jahr 1771 geblieben. Damit hat er sich freilich, da er auch die Grenzen
nicht variiert, den Zugang zu Problemen mit variablem Integrationsbereich
versperrt, für die übrigens die Zeit ohnehin nicht reif war. —

Die Überlegungen, durch die \textsc{Euler} zu beweisen sucht, dass man $\delta x$ als
nur von $x$, $\delta y$ nur von $y$ abhängig annehmen müsse, sind nicht stichhaltig,
und der wahre Grund des Widerspruchs der beiden Ausdrücke für $\delta s$ liegt
darin, dass schon die \textsc{Euler}schen Formeln für $\delta p$, $\delta q$ falsch sind. Den Fehler
in \textsc{Euler}s Schlussweise hat erst \textsc{M. Ostrogradsky}\begingroup\GPbothways{orig-274}\footnote{\textit{Mémoire sur le calcul des variations des intégrales multiples}, Journal für r. u. a. Math., Bd. 15 (1836), S.~334.}\endgroup{} (1834) aufgedeckt.

Zugleich bestätigt sich hier, dass die oben als »formale Variation« bezeichnete
rein mechanische Anwendung des $\delta$-Algorithmus bei gleichzeitiger
Variation der unabhängigen Variabeln, unter Umständen zu direkt falschen
\Xleaf{orig}{en}{473}{V 16}
\ArithmeticHead{16}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}Resultaten führen kann, und daher eine ohne genaue Feststellung der Grenzen
ihrer Anwendbarkeit unzulässige Operation ist.

\Xplace{orig-V-s8}8. Nach diesem ersten missglückten Versuch von \textsc{Euler} ist erst vierzig
Jahre später das Problem der Variation von Doppelintegralen bei variablem
Integrationsbereich wieder aufgenommen worden und zwar von \textsc{Lagrange}\begingroup\GPbothways{orig-275}\footnote{Oeuvres de \textsc{Lagrange}, Bd. XI, S.~103—110.}\endgroup{}
selbst in einem kurzen Exkurs über Variationsrechnung in der zweiten Auflage
der \textit{Mécanique analytique} (1811).

Es handelt sich darum, die erste Variation des Doppelintegrals
\[
J=\iint V(x,y,z,p,q,\ldots)\,dx\,dy
\]
bei gleichzeitiger Variation von $x,y,z$ zu berechnen. Dabei macht \textsc{Lagrange}
dieselbe spezialisierende Annahme wie \textsc{Euler}, dass $\delta x$ nur von $x$, $\delta y$ nur von
$y$ abhängt, dass somit
\begin{equation*}
\frac{\partial\delta x}{\partial y}=0,\quad\frac{\partial\delta y}{\partial x}=0,\tag{15}
\end{equation*}
ohne jedoch zu behaupten, dass diese Einschränkung notwendig sei, sondern
nur »um die Rechnung zu vereinfachen«. Es kommt nun vor allem wieder
auf die Berechnung von $\delta p$, $\delta q$ an. Nachdem \textsc{Lagrange}, wie bereits oben
erwähnt, die \textsc{Euler}sche Formel (14) für $\delta p$ durch »formale Variation« abgeleitet
hat, formt er dieselbe dadurch um, dass er das unter der speziellen Voraussetzung
(15) verschwindende Glied
\[
-q\frac{\partial\delta y}{\partial x}
\]
hinzufügt. So erhält er für $\delta p$, $\delta q$ die Ausdrücke
\begin{equation*}
\left\{\begin{aligned}
\delta p&=\frac{\partial\omega}{\partial x}+\frac{\partial p}{\partial x}\delta x+\frac{\partial q}{\partial x}\delta y,\\
\delta q&=\frac{\partial\omega}{\partial y}+\frac{\partial p}{\partial y}\delta x+\frac{\partial q}{\partial y}\delta y,
\end{aligned}\right.\tag{16}
\end{equation*}
wo nunmehr
\begin{equation*}
\omega=\delta z-p\delta x-q\delta y.\tag{17}
\end{equation*}

Aus den Formeln für $\delta p$, $\delta q$ leitet er dann sehr einfache und übersichtliche
Ausdrücke für die Variationen der höheren Ableitungen von $z$ her, mit deren
\Xleaf{orig}{en}{474}{V 17}
\ArithmeticHead{17}{R}{GESCHICHTE DER EXTREMA VON DOPPELINTEGRALEN VOR GAUSS.}\nobreak{}Hilfe er nunmehr $\delta V$ auf die einfache Form bringen kann
\begin{equation*}
\delta V=\frac{\partial V}{\partial x}\delta x+\frac{\partial V}{\partial y}\delta y+N\omega
+P\frac{\partial\omega}{\partial x}+Q\frac{\partial\omega}{\partial y}+\ldots.\tag{18}
\end{equation*}

Weiter gibt \textsc{Lagrange} ohne weitere Erläuterung, also doch wohl auf Grund
»formaler Variation«, für die Variation des Integrals $J$ den Ausdruck
\begin{equation*}
\delta J=\iint\delta(V\,dx\,dy)=\iint(dx\,dy\,\delta V+V\delta(dx\,dy)).\tag{19}
\end{equation*}

Die nächste Schwierigkeit ist die Berechnung von $\delta(dx\,dy)$. Hier geht
\textsc{Lagrange} auf die geometrische Bedeutung von $dx\,dy$ als Flächeninhalt des
Rechtecks mit den Eckenkoordinaten
\[
x,\ y;\quad x+dx,\ y;\quad x,\ y+dy;\quad x+dx,\ y+dy
\]
zurück und erhält
\begin{equation*}
\delta(dx\,dy)=\left(\frac{\partial\delta x}{\partial x}+\frac{\partial\delta y}{\partial y}\right)dx\,dy.\tag{20}
\end{equation*}

Die Formel (19) geht nunmehr über in
\begin{equation*}
\begin{aligned}
\delta J={}&\iint\left(\delta V-\frac{\partial V}{\partial x}\delta x-\frac{\partial V}{\partial y}\delta y\right)dx\,dy\\
&+\iint\left(\frac{\partial(V\delta x)}{\partial x}+\frac{\partial(V\delta y)}{\partial y}\right)dx\,dy;
\end{aligned}\tag{21}
\end{equation*}
dabei sind, — ebenso wie auch schon in (18) —, vor Ausführung der Differentiationen
nach $x$ und $y$ die Grössen $z,p,q,\ldots$ als Funktionen von $x,y$ in
$V$ eingesetzt zu denken.

Diese Formel ist für die Methode der Variation der unabhängigen Variabeln
das Gegenstück zu der Fundamentalformel (9) von \textsc{Ohm}; wir werden
sie die \textsc{Lagrange}sche \textls[100]{Fundamentalformel} nennen. Sie ist später von
\textsc{Ostrogradsky}\begingroup\GPbothways{orig-276}\footnote{\textsc{Ostrogradsky}, loc. cit. 23), S.~339, 340.}\endgroup{} (1834) und \textsc{G. M. Pagani}\begingroup\GPbothways{orig-277}\footnote{\textit{Résolution d'un problème relatif au calcul des variations}, Journal für r. u. a. Mathematik, Bd. 15 (1836), S.~84 ff., insbes. S.~92.}\endgroup{} (1834) auf $n$-fache Integrale
verallgemeinert worden.

Das Einsetzen des Wertes (18) von $\delta V$ liefert nun unter Benutzung der
Formeln (2) für $\delta J$ das \textls[100]{Schlussresultat}\begingroup\GPbothways{orig-278}\footnote{\textsc{Lagrange} schreibt übrigens dieses Schlussresultat gar nicht explizite hin, ebensowenig wie die explizite Formel (21); er begnügt sich, den Gang der dazu führenden Rechnung angegeben zu haben.}\endgroup:
\begin{equation*}
\delta J=\iint\Omega\omega\,dx\,dy+\iint\left(\frac{\partial(A+V\delta x)}{\partial x}+\frac{\partial(B+V\delta y)}{\partial y}\right)dx\,dy,\tag{22}
\end{equation*}
\Xleaf{orig}{en}{475}{V 18}
\ArithmeticHead{18}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}wobei die Grössen $\Omega,A,B,\omega$ durch die Gleichungen (4) und (17) definiert
sind.

Die Formel (22) ist das genaue Analogon einer entsprechenden, von \textsc{Euler}\begingroup\GPbothways{orig-279}\footnote{\textsc{Euler}, loc. cit. 2), Art. 86.}\endgroup{}
für einfache Integrale bewiesenen Formel, die vermutlich \textsc{Lagrange} bei seiner
Untersuchung, insbesondere bei seiner Ableitung der Formeln (16) als Wegweiser
gedient hat.

Auf die weitere Behandlung des zweiten Doppelintegrals in (22) ist \textsc{Lagrange}
nicht eingegangen; es genügt ihm, festzustellen, dass dieses bei fester
Begrenzung verschwindet, da es ihm bei der ganzen Ableitung lediglich darauf
ankommt zu beweisen, dass man bei gleichzeitiger Variation von $x,y,z$ zu
derselben partiellen Differentialgleichung kommt, wie bei alleiniger Variation
von $z$.
\endgroup
\begingroup\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{28}
\ArithmeticHead{18}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\par\Needspace{3\baselineskip}\noindent\hspace*{\parindent}\Xplace{orig-V-s9}9. \textsc{Lagrange} hatte die Formel (16) für $\delta p$, $\delta q$ und damit auch das Schlussresultat
(22) nur unter der dem Problem selbst durchaus fernliegenden beschränkenden
Voraussetzung (15) abgeleitet, und überdies hat er dabei die
fragwürdige Operation der »formalen Variation« angewandt.
Die hier noch vorliegende Lücke wurde bald darauf (1816) von \textsc{Poisson}\begingroup\GPbothways{orig-280}\footnote{\textit{Sur le calcul des variations, relativement aux intégrales multiples}, Bulletin des Sciences, par la Société Philomatique de Paris, Année 1816, S.~82—86; wiedergegeben in \textsc{Lacroix}, \textit{Traité etc.}, Bd. III (1819), S.~717—721.}\endgroup{}
ausgefüllt. Er leitet zunächst mit \textsc{Lagrange} die Formel (19) mittels »formaler
Variation« ab. Dann aber führt er an Stelle von $x,y$ zwei Hilfsvariable $u,v$
als unabhängige Variable ein. Dadurch gehen dann auch $z$ und die partiellen
Ableitungen
\[
p=\frac{\partial z}{\partial x},\quad q=\frac{\partial z}{\partial y}
\]
in Funktionen von $u,v$ über. Jetzt werden die Funktionen $x,y,z$ von $u,v$
variiert, während $u,v$ unvariiert bleiben. Dann ergeben sich die Variationen
von $\delta p$, $\delta q$ zunächst als Funktionen von $u,v$ und weiterhin, indem man von
den Variabeln $u,v$ zu den alten Variabeln $x,y$ zurückkehrt, als Funktionen
von $x,y$. Am einfachsten geschieht dies, indem man direkt $x=u$, $y=v$
setzt, was keine Beschränkung der Allgemeinheit ist.
Als Resultat erhält \textsc{Poisson} die \textsc{Lagrange}schen Ausdrücke (16) für $\delta p$, $\delta q$,
\par\Xleaf{orig}{en}{476}{V 19}
\ArithmeticHead{19}{R}{GESCHICHTE DER EXTREMA VON DOPPELINTEGRALEN VOR GAUSS.}\nobreak{}von denen nunmehr bewiesen ist, dass sie nicht nur unter der beschränkenden
Voraussetzung (15), sondern \textls[100]{ganz allgemein giltig} sind.

Zugleich ergab sich eine Bestätigung der von \textsc{Lagrange} durch eine geometrische
Infinitesimalbetrachtung erhaltenen Formel (20) für die Variation
des Flächenelementes, das jetzt die Form
\[
dx\,dy=\left(\frac{\partial x}{\partial u}\frac{\partial y}{\partial v}-\frac{\partial x}{\partial v}\frac{\partial y}{\partial u}\right)du\,dv
\]
annimmt.

Aber die grundsätzliche Bedeutung der Arbeit von \textsc{Poisson} reicht weit
über die angeführten Verbesserungen der Untersuchungen von \textsc{Lagrange} hinaus,
insofern sie die Mittel liefert, die Berechnung der Variation des Doppelintegrals
von der anfechtbaren Operation der »formalen Variation« ganz frei
zu machen. Zwar hat \textsc{Poisson} in dieser ersten Arbeit bei Ableitung der
Gleichung (19) noch keinen Gebrauch davon gemacht. Aber vorgreifend wollen
wir doch schon hier erwähnen, dass er in seiner spätern grossen Arbeit »\textit{Mémoire
sur le calcul des variations}«\begingroup\GPbothways{orig-281}\footnote{Mémoires de l'Académie royale des Sciences de l'Institut de France, Bd. XII (1833), S.~287—293. Datiert ist die Arbeit vom 10. November 1831.}\endgroup{} (1831) auch diesen letzten Rest der »formalen
Variation« beseitigt hat, indem er die unabhängigen Variabeln $u,v$
gleich in das Integral $J$ einführt. Dasselbe geht dann über in
\begin{equation*}
J=\iint V\left(\frac{\partial x}{\partial u}\frac{\partial y}{\partial v}-\frac{\partial x}{\partial v}\frac{\partial y}{\partial u}\right)du\,dv,\tag{24}
\end{equation*}
erstreckt über einen gewissen Bereich im Gebiet der Variabeln $u,v$. Nunmehr
werden $x,y,z$ durch $x+\delta x$, $y+\delta y$, $z+\delta z$ ersetzt, wobei $\delta x$, $\delta y$, $\delta z$ willkürliche
unendlich kleine Funktionen von $u,v$ sind, während $u,v$ auf denselben
Bereich beschränkt werden wie im Integral $J$. Auf diese Weise kann
man von einem gegebenen Flächenstück zu einem beliebigen benachbarten
übergehen, ohne den Integrationsbereich zu ändern. Bei der Variation von
$J$ hat man daher jetzt weder die Grenzen noch die unabhängigen Variabeln
zu variieren, sondern einzig die Funktionen $x,y,z$, was keinerlei begriffliche
Schwierigkeiten mehr bietet.

Damit waren endlich die mit der Variation der unabhängigen Variabeln
verbundenen Schwierigkeiten und Unklarheiten aus dem Wege geräumt, freilich
\Xleaf{orig}{en}{477}{V 20}
\ArithmeticHead{20}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}nur dadurch, dass überhaupt der ganze Begriff der Variation der unabhängigen
Variabeln beseitigt wurde.

Auf die mit der partiellen Integration verbundenen Schwierigkeiten ist
auch \textsc{Poisson} in seiner Arbeit von 1816 nicht eingegangen. Er begnügt sich
mit der \textsc{Euler}schen Gleichung (5) und das Problem der Randbedingung blieb
ungelöst.

Ein schlagendes Licht auf die hier noch vorliegende Lücke wirft die
Diskussion, die sich an die von \textsc{Gergonne} in demselben Jahr 1816 gestellte
Aufgabe geknüpft hat\begingroup\GPbothways{orig-282}\footnote{Annales de Mathématiques pures et appliquées, Bd. VII (1816/7), S.~99, 148—155, 283—287, 284/5 Fussnote.}\endgroup: Einen Würfel in der Art in zwei Teile zu schneiden,
dass die Schnittfläche durch zwei nicht parallele Diagonalen zweier gegenüberliegender
Würfelflächen geht und einen möglichst kleinen Flächeninhalt besitzt.
Als Lösung gab \textsc{Tédénat}\begingroup\GaussNewcommand{\thefootnote}{31a)}\begingroup\GPbothways{orig-283}\footnote{Ebenda, S.~283.}\endgroup\endgroup\setcounter{footnote}{31}\ eine Schraubenfläche an. \textsc{Gergonne} äussert
Bedenken gegen die Richtigkeit dieser Lösung. Aber zum direkten Nachweis
ihrer Unrichtigkeit fehlten ihm noch die Hilfsmittel, da ihm selbst für dieses
denkbar einfachste Beispiel, das sich ohne Variation der Grenzen erledigen
liess\begingroup\GPbothways{orig-284}\footnote{Vgl. die Bemerkungen von \textsc{H. A. Schwarz} zur \textsc{Gergonne}schen Aufgabe, Monatsberichte der Berliner Akademie, 1872, S.~3 ff., Gesammelte Abhandlungen, Bd. I, S.~126—129.}\endgroup, die Randbedingung unbekannt war, die hier darin besteht, dass die
gesuchte Fläche in den nicht vorgegebenen Teilen ihrer Begrenzung die Wände
des Würfels senkrecht schneiden muss.

\begin{center}
\Xplace{orig-V-h5}\textls[100]{II. Abschnitt: Die »Principia generalia theoriae figurae fluidorum}\par
\textls[100]{in statu aequilibrii«.}
\end{center}

\Xplace{orig-V-s10}10. Die beiden Fundamentalformeln (9) und (13) von \textsc{Ohm} einerseits und
die von \textsc{Poisson} bewiesene \textsc{Lagrange}sche Formel (22) andererseits bezeichnen
die äussersten Punkte, welche die Theorie der Variation mehrfacher Integrale
erreicht hatte, als \textsc{Gauss} mit seiner Arbeit \textit{Principia generalia theoriae figurae fluidorum
in statu aequilibrii}\begingroup\GPbothways{orig-285}\footnote{Der Göttinger Gesellschaft der Wissenschaften vorgelegt am 28. September 1829, veröffentlicht als Sonderausgabe 1830 und in den Commentationes societatis regiae scientiarum Gottingensis recentiores, Vol. VII (1832), Class. math. S.~39—88; Werke, Bd. V, S.~29—77.}\endgroup{} in die Variationsrechnung eingriff. In dieser Arbeit
leitet \textsc{Gauss} aus dem Prinzip der virtuellen Verrückungen für das Gleichgewicht
\Xleaf{orig}{en}{478}{V 21}
\ArithmeticHead{21}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}\nobreak{}einer homogenen, inkompressibeln Flüssigkeit, deren Bewegungsfreiheit
durch einen unbeweglichen starren Körper (Gefäss) beschränkt ist, und auf
deren Teilchen, ausser der Schwerkraft, einerseits die gegenseitige Anziehung
der Flüssigkeitsteilchen, andererseits die Anziehung der Teilchen des Gefässes
wirken, die folgende Bedingung ab:

Es bezeichne $s$ das Volumen der Flüssigkeit, $T$ den Inhalt desjenigen
Teiles der Oberfläche der Flüssigkeit, der das Gefäss berührt, $U$ den Inhalt
des andern (freien) Teiles der Oberfläche der Flüssigkeit, $z$ den vertikalen
Abstand eines Punktes der Flüssigkeit über einer festen horizontalen Ebene,
endlich $\alpha$, $\beta$ zwei positive physikalische Konstanten. Alsdann muss im Zustand
des Gleichgewichts der Ausdruck
\begin{equation*}
W=\int z\,ds+(\alpha^2-2\beta^2)T+\alpha^2U\tag{25}
\end{equation*}
ein Minimum sein in Beziehung auf die Gesamtheit aller mit der Gestalt des
Gefässes vereinbaren unendlich kleinen Formveränderungen der Flüssigkeit,
bei denen ihr Volumen unverändert bleibt.

Nimmt man mit \textsc{Gauss} an, dass die freie Oberfläche der Flüssigkeit, die
ebenso wie ihr Inhalt mit $U$ bezeichnet wird, sich in rechtwinkligen Koordinaten
in der Form $z=z(x,y)$ darstellen lässt, und macht man dieselbe Annahme
für die Gefässwand und schreibt ihre Gleichung: $z=g(x,y)$, so lässt
sich $W$ durch die folgende Summe von Doppelintegralen ausdrücken
\begin{equation*}
\begin{aligned}
W={}&\tfrac12\iint[z^2-g^2(x,y)]\,dx\,dy\\
&+(\alpha^2-2\beta^2)\iint\sqrt{1+g_x^2+g_y^2}\,dx\,dy\\
&+\alpha^2\iint\sqrt{1+p^2+q^2}\,dx\,dy,
\end{aligned}\tag{26}
\end{equation*}
während das vorgegebene Volumen ausgedrückt wird durch
\begin{equation*}
s=\iint[z-g(x,y)]\,dx\,dy.\tag{27}
\end{equation*}
Der Integrationsbereich ist dabei die Projektion $\mathfrak{A}$ der freien Oberfläche $U$
auf die $x,y$-Ebene.

Es handelt sich also um ein \textls[100]{zweidimensionales isoperimetrisches
Problem mit variablem Integrationsbereich}, und \textsc{Gauss} hätte, wenn
er von den Resultaten seiner Vorgänger hätte Gebrauch machen wollen, (vorausgesetzt
dass er dieselben gekannt hat), für die Berechnung von $\delta W$ und $\delta s$
\Xleaf{orig}{en}{479}{V 22}
\ArithmeticHead{22}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}von den fertig vorliegenden Formeln (9) und (13) von \textsc{Ohm} oder von der Formel
(22) von \textsc{Lagrange} ausgehen können.

\textsc{Gauss} hat diesen Weg jedoch nicht eingeschlagen. Die Untersuchungen
von \textsc{Ohm} scheinen ihm nicht bekannt gewesen zu sein, wie man wohl aus
dem folgenden Satz (Art. 20) schliessen kann: »Sed quum calculus variationum
integralium duplicium pro casu, ubi etiam limites tamquam variabiles spectari
debent, hactenus parum excultus sit, hanc disquisitionem subtilem paullo profundius
petere oportet«, sowie auch aus dem folgenden Passus, in dem \textsc{Gauss}
der Methode der Variation der unabhängigen Variabeln vor der Methode der
Variation der Grenzen den Vorzug gibt (Art. 21): »Si sufficeret, tales tantummodo
mutationes considerare, pro quibus limes $P$ semper invariatus, vel saltem
in eadem superficie verticali maneret, manifesto soli coordinatae tertiae $z$
variationem inducere oporteret, quo pacto problema longe facilius evaderet;
sed quum problema maxima generalitate nobis ventilandum sit, in tali investigationis
modo consideratio variabilitatis limitum in ambages incommodas concinnitatemque
turbantes perduceret; quamobrem praestabit, statim ab initio
omnes tres coordinatas variationi subiicere«.

Aber auch von den \textsc{Lagrange}schen Formeln (21) und (22) macht \textsc{Gauss}
keinen Gebrauch. Vielmehr hat er es vorgezogen, unabhängig von allen vorangegangenen
Untersuchungen über die Variation von Doppelintegralen und unter
Beiseitesetzung des ganzen Apparates des $\delta$-Algorithmus unmittelbar aus der
geometrischen Bedeutung der Integrale $U$, $T$, $s$, $\int z\,ds$ die Variation dieser
Grössen zu berechnen.

Sehen wir nun zu, wie \textsc{Gauss} im einzelnen das von ihm gestellte Variationsproblem
löst. Entsprechend den Hauptschwierigkeiten, denen wir in der Geschichte
der Extrema von Doppelintegralen vor \textsc{Gauss} begegnet sind, werden
wir dabei drei Etappen unterscheiden:
\par\noindent\hspace*{\parindent}A) Die Aufstellung der ersten Variation,
\par\noindent\hspace*{\parindent}B) Die Umformung der ersten Variation mittels partieller Integration,
\par\noindent\hspace*{\parindent}C) Die Ableitung der partiellen Differentialgleichung und der Randbedingung.
\par\noindent\hspace*{\parindent}Wir bemerken noch, dass \textsc{Gauss} auf eine Untersuchung der zweiten Variation
nicht eingegangen ist\begingroup\GPbothways{orig-286}\footnote{Mit einer einzigen Ausnahme: In Art. 19 behandelt \textsc{Gauss}, ehe er das allgemeine Problem in Angriff nimmt, den speziellen Fall von kommunizierenden Röhren mit vertikalen zylindrischen Schenkeln.
Durch Betrachtung einer speziellen Art von Variationen, bei denen die freien Oberflächenstücke der Flüssigkeit zu sich selbst parallel in vertikaler Richtung verschoben werden, leitet er in sehr einfacher Weise das Gesetz für die Steighöhen ab. Hierbei geht er auch auf die Glieder zweiter Ordnung ein.}\endgroup, dieselbe überhaupt nicht erwähnt.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup
\emergencystretch=4em\relax\NoSourceHead\Xleaf{orig}{en}{480}{V 23}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{34}
\ArithmeticHead{23}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-h6}\textls[100]{A) Aufstellung der ersten Variation.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\Xplace{orig-V-s11}11. Für die Variationsrechnung weitaus am wichtigsten ist derjenige Teil
der \textsc{Gauss}schen Untersuchung, der sich mit der Berechnung der Variation des
Flächeninhalts $U$ beschäftigt.

Die in der Form
\begin{equation*}
z=z(x,y)\tag{28}
\end{equation*}
angenommene freie Oberfläche $U$ wird in der Weise variiert, dass jeder Punkt
$x,y,z$ der Fläche durch einen benachbarten Punkt\begingroup\GPbothways{orig-287}\footnote{Die Bezeichnungen $\bar x$, $\bar y$, $\bar z$, $\bar U$, $\mathfrak{A}$ finden sich bei \textsc{Gauss} nicht; ebensowenig weiter unten die Bezeichnungen $M$, $M_1$, $M_2$, u. s. w.}\endgroup
\begin{equation*}
\bar x=x+\delta x,\quad\bar y=y+\delta y,\quad\bar z=z+\delta z\tag{29}
\end{equation*}
ersetzt wird, wobei $\delta x$, $\delta y$, $\delta z$ »unbestimmte, aber unendlich kleine Funktionen
von $x$ und $y$« sind, deren erste partielle Ableitungen stillschweigend ebenfalls
als unendlich klein vorausgesetzt werden.

Die so entstehende variierte Fläche, ebenso wie ihr Inhalt, möge mit
$\bar U$ bezeichnet werden. Beide Flächenstücke $U$ und $\bar U$ werden erhalten, wenn
die unabhängigen Variabeln $x,y$ ein und denselben Bereich der $x,y$-Ebene
überstreichen, nämlich die Projektion $\mathfrak{A}$ des Flächenstücks $U$ auf die $x,y$-Ebene.

Die Variation, — worunter immer die erste Variation verstanden wird —,
$\delta U$ ist dann der Zuwachs $\bar U-U$ bei Vernachlässigung unendlich kleiner Grössen
höherer Ordnung. Bei der Berechnung von $\delta U$ geht nun \textsc{Gauss} in dem Bestreben,
möglichst wenig bei seiner Ableitung vorauszusetzen und den Beweis
von den allereinfachsten Elementen aus aufzubauen, so weit, dass er nicht
einmal den allgemeinen Ausdruck für den Inhalt eines Flächenstücks als bekannt
voraussetzt. Vielmehr berechnet er direkt den Inhalt eines Elementes
der ursprünglichen Fläche $U$ und den des entsprechenden Elementes der
variierten Fläche $\bar U$. Daraus erhält er zunächst die Variation des Flächenelementes
und erst weiterhin durch Integration die Variation des Gesamtflächeninhaltes
$U$. Im einzelnen verfährt \textsc{Gauss} folgendermassen (Art. 21):
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{481}{V 24}
\ArithmeticHead{24}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\hspace*{\parindent}Sind $M$, $M_1$, $M_2$ die Punkte der Fläche $U$ bezw. mit den Abszissen
\[
(x,y),\quad (x+dx,\ y+dy),\quad (x+d'x,\ y+d'y)
\]
und $N_1$, $N_2$ diejenigen Punkte des Raumes, die aus $M_1$, $M_2$ hervorgehen, wenn
man in deren $z$-Koordinaten die vollständigen Inkremente von $z$ durch die
entsprechenden Differentiale ersetzt, also
\[
z(x+dx,\ y+dy)\quad\text{durch}\quad z(x,y)+p\,dx+q\,dy,
\]
bezw.
\[
z(x+d'x,\ y+d'y)\quad\text{durch}\quad z(x,y)+p\,d'x+q\,d'y,
\]
so nimmt \textsc{Gauss} das Dreieck $MN_1N_2$ als Element der ursprünglichen Fläche
und berechnet dessen Inhalt $dU$ nach der bekannten Formel für den Flächeninhalt
eines Dreiecks. Den drei Punkten $M$, $M_1$, $M_2$ der Fläche $U$ entsprechen
nun mittels der Zuordnung (29) auf der variierten Fläche $\bar U$ drei Punkte
$\bar M$, $\bar M_1$, $\bar M_2$; mit $\bar N_1$, $\bar N_2$ mögen diejenigen Punkte bezeichnet werden, die
aus $\bar M_1$, $\bar M_2$ hervorgehen, wenn man in den Ausdrücken der Koordinaten
wieder die vollständigen Inkremente von $z$, $\delta x$, $\delta y$, $\delta z$ durch die Differentiale
ersetzt. Dann betrachtet \textsc{Gauss} als Element der variierten Fläche das Dreieck
$\bar M\bar N_1\bar N_2$ und berechnet dessen Inhalt wieder nach der allgemeinen Formel
für den Inhalt eines Dreiecks. Nunmehr werden die höheren Potenzen von
$\delta x$, $\delta y$, $\delta z$ und ihren partiellen Ableitungen vernachlässigt; das so erhaltene
Resultat möge mit $d\bar U$ bezeichnet werden. Dann ist
\[
d\bar U-dU=\delta dU.
\]
Daraus ergibt sich schliesslich $\delta U$ durch Integration über die Fläche $U$.

Dabei führt \textsc{Gauss} an Stelle der partiellen Ableitungen $p,q$ die Richtungskosinus
$\xi$, $\eta$, $\zeta$ der in Beziehung auf die Flüssigkeit äusseren Normale der
Fläche $U$ im Punkt $x,y,z$ ein und erhält so schliesslich das Resultat in der
Form
\begin{equation*}
\begin{aligned}
\delta U={}&\int dU\left((\eta^2+\zeta^2)\frac{\partial\delta x}{\partial x}-\xi\eta\frac{\partial\delta y}{\partial x}-\xi\zeta\frac{\partial\delta z}{\partial x}\right)\\
&+\int dU\left(-\xi\eta\frac{\partial\delta x}{\partial y}+(\xi^2+\zeta^2)\frac{\partial\delta y}{\partial y}-\eta\zeta\frac{\partial\delta z}{\partial y}\right).
\end{aligned}\tag{30}
\end{equation*}

Wir bemerken, dass sich dasselbe Resultat ergibt, wenn man in der \textsc{Lagrange}schen
Fundamentalformel (21) $V=\sqrt{1+p^2+q^2}$ setzt.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{482}{V 25}
\ArithmeticHead{25}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}
\noindent\hspace*{\parindent}\Xplace{orig-V-s12}12. Um zu erkennen, was das eben geschilderte \textsc{Gauss}sche Verfahren,
bei dem die Schwierigkeiten der Berechnung des Inhalts einer krummen Fläche
in eigentümlicher Weise mit denjenigen der Variation der Doppelintegrale
verwoben sind, für die \textls[100]{allgemeine} Variationsrechnung bedeutet, hat man
zunächst die beiden Arten von Schwierigkeiten von einander zu trennen, indem
man die allgemeine Formel für den Inhalt einer in Parameterdarstellung gegebenen
Fläche, die \textsc{Gauss}\begingroup\GPbothways{orig-288}\footnote{\textit{Theoria attractionis corporum sphaeroidicorum etc.}, Comm. Soc. Reg. sc. Gotting. rec. vol. II, 1813, Art. 10; Werke, Bd. V, S.~15.}\endgroup{} schon im Jahr 1813 angegeben hatte, als bekannt
und für die beiden Flächenstücke $U$ und $\bar U$ als gültig voraussetzt. Berechnet
man nach dieser Formel den Inhalt einerseits der durch die Gleichung
(28) dargestellten Fläche $U$, andererseits der durch die Gleichungen (29) in
Parameterdarstellung mit $x,y$ als Parametern dargestellten Fläche $\bar U$, wobei
in beiden Integralen die unabhängigen Variabeln auf denselben Bereich $\mathfrak{A}$ zu
beschränken sind, und bildet die Differenz $\bar U-U$, so erhält man nach Vernachlässigung
der Glieder höherer Ordnung in $\delta x$, $\delta y$, $\delta z$ und ihren partiellen
Ableitungen den \textsc{Gauss}schen Ausdruck (30) für $\delta U$. Das ist sozusagen der
der Variationsrechnung angehörige Bestandteil des \textsc{Gauss}schen Gedankengangs.

Wir versuchen jetzt, denselben Gedankengang auf das allgemeine Integral
\[
J=\iint\limits_{\mathfrak{A}}V(x,y,z,p,q)\,dx\,dy
\]
mit variablem Integrationsbereich zu übertragen. Wir haben dann zunächst
dasselbe Integral $J$ für die Fläche $\bar U$ zu bilden, d. h. wenn wir alle auf die
Fläche $\bar U$ bezüglichen Grössen durch Überstreichen auszeichnen,
\[
\bar J=\iint\limits_{\bar{\mathfrak{A}}}V(\bar x,\bar y,\bar z,\bar p,\bar q)\,d\bar x\,d\bar y.
\]
Dabei ist die Fläche $\bar U$ in der aus den Gleichungen (29) durch Elimination
von $x,y$ sich ergebenden Form
\begin{equation*}
\bar z=\bar z(\bar x,\bar y)\tag{31}
\end{equation*}
gedacht, $\bar p$, $\bar q$ sind die Ableitungen von $\bar z$ nach $\bar x$ und $\bar y$, und $\bar{\mathfrak{A}}$ ist die Projektion
von $\bar U$ auf die $x,y$-Ebene.

Kehrt man jetzt von der Darstellung (31) der Fläche $\bar U$ zur Parameterdarstellung
\Xleaf{orig}{en}{483}{V 26}
\ArithmeticHead{26}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}(29) zurück, so bedeutet das, dass man in dem Doppelintegral $\bar J$
durch die Substitution
\[
\bar x=x+\delta x,\quad\bar y=y+\delta y
\]
$x,y$ als unabhängige Variable einführt. Das gibt aber
\[
\bar J=\iint\limits_{\mathfrak{A}}V(\bar x,\bar y,\bar z,\bar p,\bar q)
\left(\frac{\partial\bar x}{\partial x}\frac{\partial\bar y}{\partial y}-\frac{\partial\bar x}{\partial y}\frac{\partial\bar y}{\partial x}\right)dx\,dy,
\]
wobei nunmehr der Integrationsbereich für $\bar J$ derselbe ist wie für $J$.

Durch die Zurückführung des Integrationsbereichs des Integrals $\bar J$ auf
den Integrationsbereich von $J$ sind nun aber die mit der Variation des Integrationsbereichs
verbundenen grundsätzlichen Schwierigkeiten überwunden, und
die Berechnung von $\delta J$ bietet keine Schwierigkeiten mehr. Das Resultat ist
die \textsc{Lagrange}sche Formel (21) mit den früher angegebenen Werten (18), (16)
für $\delta V$, $\delta p$, $\delta q$. Diese Verallgemeinerung des \textsc{Gauss}schen Verfahrens ist zwar
im Grunde mit der \textsc{Poisson}schen Methode der Parameterdarstellung aufs engste
verwandt, verdient aber doch als besondere Methode der Behandlung der
Doppelintegrale aufgeführt zu werden; wir werden sie die \textls[100]{Substitutionsmethode}
nennen. Sie findet sich zuerst klar ausgesprochen und durchgeführt
in der (trotz einiger Fehler) vortrefflichen Darstellung der Variationsrechnung,
die \textsc{Bordoni}\begingroup\GPbothways{orig-289}\footnote{\textsc{A. M. Bordoni}, \textit{Lezioni di calcolo sublime}, Mailand 1831, Bd. II, Art. 398.}\endgroup{} im Anschluss an die Darstellung von \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{37a)}\begingroup\GPbothways{orig-290}\footnote{\textsc{J. L. Lagrange}, \textit{Leçons sur le calcul des fonctions}, Journal de l'École Polyt., cah. 12, 1804, nouvelle édition 1806, Oeuvres t. X.}\endgroup\endgroup\setcounter{footnote}{37}\ und diese
nach den verschiedensten Richtungen weiterführend gegeben hat, und die in
der Literatur der Variationsrechnung viel zu wenig Beachtung gefunden hat.

Die Entwicklungen von \textsc{Bordoni} sind allem Anschein nach unbeeinflusst
durch \textsc{Gauss} und vermutlich ohne Kenntnis der \textsc{Gauss}schen Arbeit geschrieben.

Später ist dieselbe Methode, verallgemeinert, von \textsc{Sabinine}\begingroup\GPbothways{orig-291}\footnote{\textit{Démonstration d'une formule de M. Ostrogradsky relative au calcul des variations des intégrales multiples}, Journal für r. u. a. Mathematik, Bd. 59 (1861), S.~185—189.}\endgroup{} zum Beweis
der beim $n$-fachen Integral der \textsc{Lagrange}schen Fundamentalformel entsprechenden
Formel von \textsc{Ostrogradsky} und \textsc{Pagani} benutzt worden. Auch
\textsc{C. Jordan} legt diese Methode seiner Darstellung der Variation mehrfacher
Integrale\begingroup\GPbothways{orig-292}\footnote{\textsc{C. Jordan}, \textit{Cours d'Analyse de l'École Polyt.}, Bd. III (1896), Nr. 396.}\endgroup{} zugrunde.
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{484}{V 27}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{39}
\ArithmeticHead{27}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}
\noindent\hspace*{\parindent}\Xplace{orig-V-s13}13. Indem wir die Besprechung der weiteren Umformung von $\delta U$ auf
später verschieben, gehen wir zur Berechnung der \textls[100]{Variationen der Integrale}
\begin{equation*}
s,\ \int z\,ds,\ T\tag{32}
\end{equation*}
über.

Hier ist die von \textsc{Gauss} benutzte Methode (Art. 27) in noch höherem
Grade als bei der Berechnung von $\delta U$ auf das spezielle vorliegende Problem
zugeschnitten. Der Zuwachs, den das Volumen $s$ beim Übergang von der
Fläche $U$ zur variierten Fläche $\bar U$ erfährt, ist das Volumen des zwischen den
beiden Flächen $U$, $\bar U$ einerseits und der Gefässwand andererseits eingeschlossenen
Raumes, vorausgesetzt, dass die verschiedenen Teile desselben mit geeignetem
Vorzeichen in die Rechnung eingestellt werden. Dieser Raum wird nun
folgendermassen in Elemente zerlegt: Entsprechende Punkte der Seiten der
beiden in Nr. 11 eingeführten Dreiecke $MN_1N_2$ und $\bar M\bar N_1\bar N_2$ werden durch
Gerade verbunden. Der so entstehende Körper kann dann angenähert durch
ein Prisma ersetzt werden, dessen mit richtigem Vorzeichen genommenes Volumen
durch das Produkt aus der Basis $dU$ und der Projektion des Variationsvektors
$M\bar M$ auf die äussere Normale der Fläche $U$ im Punkt $M$ ausgedrückt
wird. Dieses Prisma wird als Element des fraglichen Volumens gewählt,
woraus sich für $\delta s$ der Wert
\begin{equation*}
\delta s=\int dU\mathbin{.}\delta e\mathbin{.}\cos(4,5)\tag{33}
\end{equation*}
ergibt, wo
\[
\delta e=\sqrt{(\delta x)^2+(\delta y)^2+(\delta z)^2}=|M\bar M|,
\]
und in der \textsc{Gauss}schen Bezeichnung 4 die Richtung der äusseren Normale an
die Fläche $U$ im Punkt $M$, 5 die Richtung $M\bar M$ bedeutet.

Dieselbe Zerlegung liefert
\begin{equation*}
\delta\int z\,ds=\int z\,dU\mathbin{.}\delta e\mathbin{.}\cos(4,5).\tag{34}
\end{equation*}

In ähnlicher Weise wird die Variation der Fläche $T$ direkt berechnet.
Bezeichnet $P$ die gemeinsame Begrenzungskurve der beiden Flächen $T$ und
$U$, so muss nach der Natur der Aufgabe die Begrenzungskurve $\bar P$ der Fläche
$\bar U$ ebenfalls auf der Gefässwand liegen. Ein Element $dP$ der Kurve $P$, das
ihm mittels (29) zugeordnete Element $d\bar P$ der Kurve $\bar P$ und die beiden, entsprechende
\Xleaf{orig}{en}{485}{V 28}
\ArithmeticHead{28}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}Endpunkte der beiden Elemente verbindenden Geraden bilden
dann ein annähernd als Parallelogramm zu betrachtendes Element des Zuwachses,
den die Fläche $T$ bei der Variation erfährt. Bezeichnet daher 8 diejenige
vom Ausgangspunkt des Elementes $dP$ ausgehende Richtung, die auf
diesem Element senkrecht steht, in der Tangentialebene an die Gefässwand
gelegen und in Beziehung auf den Raum $s$ nach aussen gerichtet ist, so ergibt
sich für die Variation von $T$
\begin{equation*}
\delta T=\int dP\mathbin{.}\delta e\mathbin{.}\cos(5,8).\tag{35}
\end{equation*}

Diese \textsc{Gauss}sche Methode der Berechnung der Variationen der drei Integrale
(32) ist an Eleganz und Einfachheit wohl kaum zu übertreffen. Allein
die Schwierigkeiten der Integralrechnung einerseits und der Variationsrechnung
andererseits sind hier so unauflöslich verflochten, dass es schwer sein dürfte,
einen den heutigen Anforderungen an Strenge entsprechenden Beweis darauf
zu gründen, und die Methode ist so ausschliesslich dem speziellen Problem
angepasst, dass es nicht leicht scheint, daraus Folgerungen allgemeiner Natur
für die Variationsrechnung abzuleiten.

Abschliessend können wir die \textsc{Gauss}sche Methode der Berechnung der
ersten Variation eines Doppelintegrals als eine energische Reaktion gegen den
alles überwuchernden Formalismus des $\delta$-Algorithmus, als eine Rückkehr vom
»formalen« zum »gegenständlichen« Denken charakterisieren. Wohl hatte die
Einführung des Variationsprozesses durch \textsc{Lagrange} gegenüber den mühsamen
Infinitesimalbetrachtungen von \textsc{Euler} und seinen Vorgängern einen ganz ungeheuern
Fortschritt bedeutet; aber in der rein mechanischen Anwendung dieses
Prozesses bei gleichzeitiger Variation der unabhängigen Variabeln lag eine
Überschreitung der Grenzen seiner Gültigkeit, die zu Unklarheiten und Fehlern
geführt hatte. \textsc{Poisson} hatte zwar durch die Methode der Parameterdarstellung
die Schwierigkeiten beseitigt, aber nur indem er die Variation der unabhängigen
Variabeln überhaupt über Bord warf. Im Gegensatz dazu hat \textsc{Gauss}
die Methode der Variation der unabhängigen Variabeln wieder zu Ehren gebracht,
indem er die »formale Variation« durch eine sinngemässe, auf die Bedeutung
der dem Formalismus zugrunde liegenden Operation aufgebaute Methode
ersetzte\begingroup\GaussNewcommand{\thefootnote}{39a)}\begingroup\GPbothways{orig-293}\footnote{Vgl. hierzu die folgende Stelle aus einem Brief von \textsc{Gauss} an \textsc{Schumacher} vom 29. Januar 1829: »\textsc{Lagrange}, wie fast alle Analysten der neueren Zeit, trifft zuweilen der Vorwurf, beim Spiel der Zeichen nicht \textls[100]{immer} die Sache lebendig gegenwärtig zu haben«, \textit{Briefwechsel zwischen C. F. Gauss und H. C. Schumacher}, Bd. II, S.~200.}\endgroup\endgroup\setcounter{footnote}{39}.
\par
\Needspace{8\baselineskip}\Xleaf{orig}{en}{486}{V 29}
\ArithmeticHead{29}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-h7}\textls[100]{B) Umformung der ersten Variation durch partielle Integration.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\Xplace{orig-V-s14}14. Wir kehren jetzt zum Flächenintegral (30) zurück, durch das die
Variation $\delta U$ dargestellt worden war. Zum Zweck der Umformung desselben
mittels partieller Integration zerlegt \textsc{Gauss} (Art. 22, 23) die Fläche $U$, im
Gegensatz zu der in Nr. 11 benutzten Zerlegungsart, auf eine zweite Art in
Elemente, nämlich durch zwei Systeme von Ebenen, das erste senkrecht zur
$y$-Axe, das zweite senkrecht zur $x$-Axe. Dieser Zerlegung entsprechend wird
der Ausdruck für das Flächenelement
\begin{equation*}
dU=\frac{dx\,dy}{\zeta},\tag{36}
\end{equation*}
wenn $dx,dy$ als positiv angenommen werden und überdies vorausgesetzt wird,
dass auch $\zeta$ auf der ganzen Fläche positiv ist.

Das nach Einführung dieses Ausdrucks für $dU$ in (30) sich ergebende
Doppelintegral für $\delta U$ kann nunmehr mittels der der partiellen Integration
zugrunde liegenden Formeln (2) auf die Form gebracht werden\begingroup\GPbothways{orig-294}\footnote{Die Grössen $A,B$ entsprechen hier den Grössen $A+V\delta x$, $B+V\delta y$ von Gleichung (22).}\endgroup
\begin{equation*}
\delta U=\iint\left(\frac{\partial A}{\partial x}+\frac{\partial B}{\partial y}\right)dx\,dy+\iint C\,dx\,dy\tag{37}
\end{equation*}
worin $A,B,C$ gewisse homogene lineare Funktionen von $\delta x$, $\delta y$, $\delta z$ sind.

Hier nimmt nun vor allem die weitere Umformung des ersten Integrals
\begin{equation*}
\iint\left(\frac{\partial A}{\partial x}+\frac{\partial B}{\partial y}\right)dx\,dy\tag{38}
\end{equation*}
unser Interesse in Anspruch. Wir haben früher (Nr. 1) gesehen, wie schon
\textsc{Euler} (1770) an dieser Stelle stecken geblieben war, da aus der Form
\[
\int A\,dy+\int B\,dx,
\]
in die er das Doppelintegral brachte, für die Randbedingung nichts zu
schliessen war, und wie auch \textsc{Lagrange} (1811) und \textsc{Poisson} (1816) hierüber
nicht hinausgekommen waren.

Wir haben dann weiter gesehen (Nr. 4), wie \textsc{Ohm} (1825) eine erste Lösung
\Xleaf{orig}{en}{487}{V 30}
\ArithmeticHead{30}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}der hier vorliegenden Schwierigkeit in der Formel (11) gefunden hatte, sahen
aber gleichzeitig, dass diese Lösung gerade für die bei geometrischen Aufgaben
fast einzig in Betracht kommende Gestalt des Integrationsbereichs illusorisch
wird.

Nunmehr finden wir endlich bei \textsc{Gauss} die endgültige Lösung, die darin
besteht, dass er das Doppelintegral (38) in ein \textls[100]{Linienintegral} verwandelt,
zwar nicht in ein Linienintegral über die Begrenzung des Integrationsbereichs
$\mathfrak{A}$, wie wir es heutzutage mittels der \textsc{Green}schen Formel zu tun gewohnt
sind, vielmehr in ein Linienintegral, genommen über die Begrenzung $P$ des
Flächenstücks $U$. Im einzelnen verfährt dabei \textsc{Gauss} folgendermassen: In dem
Integral
\[
\iint\frac{\partial A}{\partial x}\,dx\,dy
\]
wird zuerst nach $x$ integriert, also die Summation über diejenigen Elemente
der Fläche vorgenommen, welche zwischen zwei Ebenen $y$ und $y+dy$ des
ersten der oben erwähnten Ebenensysteme enthalten sind. Die $x$-Koordinaten
der in gerader Anzahl vorhandenen Schnittpunkte der Kurve $P$ mit der Ebene
$y$ seien der Reihe nach $x^0,x',x'',\ldots$ Dann ist das Resultat dieser Summation
\[
[A(x',y)-A(x^0,y)+A(x''',y)-A(x'',y)\ldots]dy.
\]

Sind nun $dP^0$, $dP'$, $dP''$, $\ldots$ die Elemente der Kurve $P$, die zwischen den
beiden Ebenen $y$ und $y+dy$ gelegen sind, und sind $X,Y,Z$ die Richtungskosinus
der positiven Tangente an die Kurve $P$ in einem allgemeinen Punkte
derselben, so ist bei der von \textsc{Gauss} gewählten Festsetzung über die positive
Umlaufsrichtung der Kurve $P$
\begin{equation*}
dy=-Y^0dP^0=+Y'dP'=-Y''dP''\ldots\tag{39}
\end{equation*}

Die obige Summe lässt sich also schreiben
\[
A(x_0,y)Y^0dP^0+A(x',y)Y'dP'+A(x'',y)Y''dP''+\ldots,
\]
und wenn nunmehr auch nach $y$ summiert wird, so erhält man das Resultat
\[
\iint\frac{\partial A}{\partial x}\,dx\,dy=\int AY\,dP,
\]
wo das Linienintegral rechts über die ganze Begrenzungskurve $P$ in positivem
\Xleaf{orig}{en}{488}{V 31}
\ArithmeticHead{31}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}\nobreak{}Sinn zu erstrecken ist. Das analoge Verfahren, bei dem nunmehr zuerst nach
$y$ integriert wird, ergibt
\[
\iint\frac{\partial B}{\partial y}\,dx\,dy=-\int BX\,dP,
\]
da hier in entsprechender Bezeichnung
\begin{equation*}
dx=+X^0dP^0=-X'dP'=+X''dP''\ldots,\tag{40}
\end{equation*}
und die Verbindung beider Resultate liefert den \textls[100]{Satz}
\begin{equation*}
\iint\left(\frac{\partial A}{\partial x}+\frac{\partial B}{\partial y}\right)dx\,dy=\int(AY-BX)\,dP,\tag{41}
\end{equation*}
wenn $P$ irgend eine geschlossene Raumkurve ist, deren Projektion auf die
$x,y$-Ebene die einmal in positivem Sinn durchlaufene Begrenzungskurve des
Integrationsbereichs $\mathfrak{A}$ des Doppelintegrals ist.

\textsc{Gauss} spricht das zwar nicht als allgemeinen Satz aus mit beliebigen
Funktionen $A,B$, sondern nur für die speziellen Funktionen $A,B$, die bei
der Berechnung von $\delta U$ auftreten. Trotzdem können wir den Satz mit Fug
und Recht als die \textsc{Gauss}sche Form der \textsc{Green}schen Formel bezeichnen,
denn die \textsc{Green}sche Formel für die Ebene ist in (41) als spezieller Fall enthalten,
wenn nämlich die Kurve $P$ eben ist und in der $x,y$-Ebene liegt.
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{488b}{V 31b}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{40}
\ArithmeticHead{31}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}
\noindent\hspace*{\parindent}\Xplace{orig-V-s15}15. Es wirft sich hier die Frage auf, ob \textsc{Gauss} nur das Verdienst zukommt,
zum ersten Mal einen bereits bekannten Satz (die »\textsc{Green}sche Formel«)
in etwas modifizierter Form auf die Umformung der ersten Variation
des Doppelintegrals \textls[100]{angewandt} zu haben, oder ob man ihm auch die \textsc{Green}sche
Formel selbst zuschreiben darf.

Da ist denn zu sagen, dass — soweit ich habe in Erfahrung bringen
können —, die \textsc{Green}sche Formel für die Ebene hier überhaupt zum ersten
Mal vorkommt (als Spezialfall der Formel (41)), wenn man von der \textsc{Ohm}schen
Formel (11) absieht, die eben doch nur als Vorläufer zu betrachten ist, insofern
bei ihr gerade das Charakteristische, der Begriff des Linienintegrals, fehlt.
Dagegen war der analoge Satz, durch den ein Raumintegral in ein Oberflächenintegral
verwandelt wird, bereits in zwei\begingroup\GPbothways{orig-295}\footnote{In der \textit{Encyklopädie der Mathematischen Wissenschaften}, Bd. II$_1$, S.~477, Fussnote 78) wird in
diesem Zusammenhang auch auf eine Arbeit von \textsc{Lagrange} verwiesen. Dabei handelt es sich aber nur
um Formeln wie
\[
\iiint L\frac{\partial u}{\partial x}\,dx\,dy\,dz
=\iint Lu\,dy\,dz-\iiint u\frac{\partial L}{\partial x}\,dx\,dy\,dz,
\]
bei denen gerade das Charakteristische, die Umformung des Doppelintegrals in ein Oberflächenintegral, fehlt;
daher kommt diese Arbeit hier für uns ebensowenig in Betracht wie die Formel (5) von \textsc{Euler}. Aus demselben
Grund scheidet auch die ebendort, Fussnote 79) zitierte Arbeit von \textsc{Lamé} vom 8. 5. 1829 aus.}\endgroup{} vorausgegangenen Arbeiten vorgekommen:
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{489}{V 32}
\ArithmeticHead{32}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\textls[100]{Erstens} hatte \textsc{Gauss} selbst schon 1813 in der bereits oben zitierten
Arbeit \textit{Theoria attractionis etc.}\begingroup\GPbothways{orig-296}\footnote{\textsc{Gauss}, loc. cit. 36), Art. 3—5.}\endgroup{} den Satz
\begin{equation*}
\int\frac{\partial W(x,y,z)}{\partial x}\,d\tau
=\int W(x,y,z)\cos(n,x)\,d\sigma\tag{42}
\end{equation*}
und die beiden entsprechenden für $y$ und $z$ für die speziellen Fälle: $W=x$ und
\[
W=F(r),\quad r=\sqrt{(x-a)^2+(y-b)^2+(z-c)^2}
\]
bewiesen; dabei bedeutet $d\tau$ ein Volumenelement, $d\sigma$ ein Oberflächenelement
und $n$ die äussere Flächennormale. \textls[100]{Zweitens} hatte \textsc{Green} in einer vom
29. März 1828 datierten Arbeit\begingroup\GPbothways{orig-297}\footnote{\textit{An essay on the application of mathematical analysis to the theories of electricity and magnetism},
Nottingham 1828, abgedruckt im Journal für r. u. a. Mathematik, Bd. 39 (1850), 44 (1852), 47 (1854). Der uns
hier interessierende Satz findet sich in Bd. 44, S.~360—362.}\endgroup{} denselben Satz (42) und die beiden entsprechenden
mit $W=V\frac{\partial U}{\partial x}$ bewiesen und daraus den nach ihm benannten
Satz über die Umformung des Integrals
\[
\int\left(\frac{\partial U}{\partial x}\frac{\partial V}{\partial x}
+\frac{\partial U}{\partial y}\frac{\partial V}{\partial y}
+\frac{\partial U}{\partial z}\frac{\partial V}{\partial z}\right)d\tau
\]
abgeleitet. Der gewöhnlich als \textsc{Green}sche Formel bezeichnete Satz \textls[100]{in der
Ebene} kommt bei \textsc{Green} gar nicht vor.

Hiernach dürfte die oben aufgeworfene Frage wohl dahin zu beantworten
sein, dass man \textsc{Gauss} nicht nur die Anwendung der \textsc{Green}schen Formel,
sondern auch diese selbst zuschreiben darf.

\Xplace{orig-V-s16}16. Wir erwähnen gleich hier zwei weitere Autoren, die sich nur wenig
später als \textsc{Gauss} ebenfalls mit der \textsc{Green}schen Formel beschäftigt, und sie
zur Umformung der ersten Variation des allgemeinen Doppelintegrals (1)
benutzt haben, \textsc{Bordoni} und \textsc{Poisson}. — \textsc{Bordoni} hat (1831) in seinem bereits
früher erwähnten \textit{Calcolo sublime}\begingroup\GPbothways{orig-298}\footnote{\textsc{Bordoni}, loc. cit. 37), Bd. II, Art. 424.}\endgroup{} dieselbe Formel (41) wie \textsc{Gauss} abgeleitet,
\Xleaf{orig}{en}{490}{V 33}
\ArithmeticHead{33}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}\nobreak{}allerdings mit einem Zeichenfehler (rechts $+B$ statt $-B$). Er schreibt
zunächst in ungenauer Bezeichnung
\begin{equation*}
\begin{aligned}
\iint\frac{\partial A}{\partial x}\,dx\,dy&=\int[A(x_1,y)-A(x_0,y)]\,dy,\\
\iint\frac{\partial B}{\partial y}\,dx\,dy&=\int[B(x,y_1)-B(x,y_0)]\,dx
\end{aligned}\tag{43}
\end{equation*}
und fährt dann fort: Die beiden Integrale
\[
\int Ay'(t)\,dt,\quad\int Bx'(t)\,dt,
\]
erstreckt über die ganze Begrenzungslinie $P$ (auf der die Bogenlänge $t$ gemessen
ist), sind offenbar den beiden einfachen Integralen auf der rechten
Seite von (43) gleich. Über die Umlaufsrichtung wird nichts gesagt, und eine
Folge dieser Nichtbeachtung derselben ist das falsche Vorzeichen in einer der
beiden so erhaltenen Gleichungen. \textsc{Bordoni} erwähnt \textsc{Gauss} nicht, und in der
Tat ist gerade dieses falsche Vorzeichen wohl der beste Beweis dafür, dass
die \textsc{Bordoni}schen Entwicklungen ohne Kenntnis der \textsc{Gauss}schen Arbeit geschrieben
sind, wofür auch sonst alle Anzeichen sprechen.

Im Gegensatz zu \textsc{Gauss} und \textsc{Bordoni} hat \textsc{Poisson}\begingroup\GPbothways{orig-299}\footnote{\textsc{Poisson}, loc. cit. 30), S.~300.}\endgroup{} in seiner Arbeit vom
Jahre 1831 die \textsc{Green}sche Formel in der Ebene in der folgenden Form abgeleitet
\begin{equation*}
\iint\left(\frac{\partial A}{\partial x}+\frac{\partial B}{\partial y}\right)dx\,dy
=\int(A\cos\alpha+B\cos\beta)\,ds,\tag{44}
\end{equation*}
erstreckt über die Begrenzung des Integrationsbereichs des Doppelintegrals in
der $x,y$-Ebene, mit $ds$ als Bogenelement, während $\alpha,\beta$ die Winkel der
äusseren Normale an die Kurve mit der positiven $x$- bezw. $y$-Axe bedeuten.
\textsc{Poissons} Beweis beruht auf den den \textsc{Gauss}schen Formeln (39) und (40) analogen
Gleichungen
\[
\begin{aligned}
dx&=-\cos\beta^0\,ds^0=+\cos\beta'\,ds'\ldots\\
dy&=-\cos\alpha^0\,ds^0=+\cos\alpha'\,ds'\ldots
\end{aligned}
\]

Die Arbeit von \textsc{Poisson} scheint die früheste Stelle zu sein, an der die
\textsc{Green}sche Formel in der Ebene in der uns heute geläufigen Form auftritt.
Auf die Frage, ob \textsc{Poisson} bei Aufstellung der Formel (44) von der \textsc{Gauss}schen
Arbeit beeinflusst war, werden wir weiter unten (Nr. 23) eingehen.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{491}{V 34}
\ArithmeticHead{34}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\hspace*{\parindent}\Xplace{orig-V-s17}17. Nach dieser Abschweifung kehren wir zu dem Ausdruck (37) für
$\delta U$ zurück, in dem nunmehr das erste Doppelintegral durch das Linienintegral
der Gl. (41) zu ersetzen ist. Setzt man für $A,B,C$ ihre Werte ein und verwandelt
das in (37) übrig bleibende Doppelintegral mittels der Gleichung (36)
wieder rückwärts in ein über die Fläche $U$ genommenes Oberflächenintegral,
so ergibt sich schliesslich der folgende Ausdruck\begingroup\GPbothways{orig-300}\footnote{Vgl. auch unten Nr. 24 und 25, Eingang.}\endgroup{} für die \textls[100]{erste Variation
des Flächeninhalts} $U$
\begin{equation*}
\delta U=-\int\delta e\mathbin{.}\cos(5,7)\mathbin{.}dP
+\int\delta e\mathbin{.}\cos(4,5)\mathbin{.}\left(\frac{1}{R}+\frac{1}{R'}\right)dU;\tag{45}
\end{equation*}
darin bedeutet 7 eine Richtung, die senkrecht zum Element $dP$ ist, die Fläche
$U$ berührt und in der Richtung nach der Fläche $U$ zu gerichtet ist, während
$R,R'$ die beiden Hauptkrümmungsradien in dem betrachteten Punkt der Fläche
bedeuten mit einer der heute üblichen entgegengesetzten Vorzeichenbestimmung.

Aus den Gleichungen (34), (35) und (45) ergibt sich nunmehr nach (25)
der Wert von $\delta W$. Dabei tritt eine Vereinfachung ein, wenn man den »Randwinkel«
$(7,8)=i$ einführt und beachtet, dass
\begin{equation*}
\cos(5,7)=\cos(5,8)\cos i.\tag{46}
\end{equation*}

So erhält \textsc{Gauss} das Schlussresultat
\begin{equation*}
\begin{aligned}
\delta W={}&\int dU\mathbin{.}\delta e\mathbin{.}\cos(4,5)\mathbin{.}\left[z+\alpha^2\left(\frac{1}{R}+\frac{1}{R'}\right)\right]\\
&-\int dP\mathbin{.}\delta e\mathbin{.}\cos(5,8)\mathbin{.}(\alpha^2\cos i-\alpha^2+2\beta^2).
\end{aligned}\tag{47}
\end{equation*}

Wir heben daran besonders den invarianten Charakter der Formel hervor,
invariant in Beziehung auf Koordinatentransformation\begingroup\GPbothways{orig-301}\footnote{$z$ ist hier nicht als Koordinate aufzufassen, vielmehr als senkrechter Abstand über einer horizontalen
Ebene.}\endgroup{} sowohl, als auch in
Beziehung auf die Darstellungsform der Flächen $U$ und $T$. Alle in der Formel
vorkommenden Grössen haben eine unmittelbar mit dem vorgelegten
Problem zusammenhängende geometrische Bedeutung. Das wird erreicht durch
die auf den ersten Blick etwas überraschende Darstellung der Doppelintegrale
als Oberflächenintegrale über die Fläche $U$, der Linienintegrale als Linienintegrale
über die Begrenzung $P$ der Fläche $U$, nicht über deren Projektion
auf die $x,y$-Ebene. Der \textsc{Gauss}sche Beweis der Formeln für $\delta U$, $\delta s$ und $\delta W$
\Xleaf{orig}{en}{492}{V 35}
\ArithmeticHead{35}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}\nobreak{}ist zwar später nach der Richtung grösserer Einfachheit, Allgemeinheit und
Strenge mehrfach verbessert worden; aber die Resultate selbst sind an Einfachheit
und Eleganz unübertroffen geblieben: sie tragen den Stempel des absolut
vollendeten an sich.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup
\emergencystretch=4em\relax\NoSourceHead\Xleaf{orig}{en}{492b}{V 35b}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{47}
\GaussNewcommand{\BolzaVerticalNotEqual}{\mathrel{\vcenter{\hbox{\begin{tikzpicture}[x=1em,y=1ex,line width=.05em]
\draw(0,.18)--(.68,.18);\draw(0,-.18)--(.68,-.18);\draw(.34,-.6)--(.34,.6);
\end{tikzpicture}}}}}
\ArithmeticHead{35}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-h8}\textls[100]{C) Die partielle Differentialgleichung für die Flüssigkeitsoberfläche und die Randbedingung.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\Xplace{orig-V-s18}18. Nachdem so die erste Variation von $W$ und $s$ auf ihre einfachste
Form gebracht war, handelte es sich nunmehr darum, daraus die Bedingungen
erster Ordnung für ein Minimum des Ausdrucks $W$ bei gegebenem Werte von
$s$ abzuleiten. Hier hätte nun \textsc{Gauss} von der \textsc{Euler}schen Regel Gebrauch
machen können. Diese Regel war zwar von \textsc{Euler}\begingroup\GPbothways{orig-302}\footnote{\textsc{Euler}, Institutiones calculi integralis, Bd. III (1770), Appendix de calc. var., art. 90, Opera,
Ser. I, vol. 13, S.~409.}\endgroup{} und \textsc{Lagrange}\begingroup\GPbothways{orig-303}\footnote{\textsc{Lagrange}, Misc. Taurinensia 1760/61, III. Abteilung, S.~173ff., Oeuvres, Bd. I, S.~356.}\endgroup{} nur für
einfache Integrale abgeleitet, aber doch auch schon auf Doppelintegrale angewandt
worden, und zwar beim Problem des Körpers von kleinster Oberfläche
bei gegebenem Volumen. Aber \textsc{Gauss} hat es auch hier vorgezogen, ganz
unabhängig von seinen Vorgängern seinen eigenen Weg zu gehen. Bei der
prinzipiellen Bedeutung der hier vorliegenden Schlüsse verlohnt es sich, ihm
dabei ins einzelne zu folgen.

\textsc{Gauss} schliesst so (Art. 28): Soll die Fläche $U$ den Ausdruck $W$ bei gegebenem
Werte von $s$ zu einem Minimum machen, so darf $W$ für keine unendlich
kleine Formänderung der Fläche, bei der die Begrenzungskurve auf der
Gefässwand verbleibt, und bei der das Volumen $s$ ungeändert bleibt, »d. h.
für die $\delta s=0$«, einen negativen Zuwachs erfahren. Daher muss in jedem
Punkt der Fläche das Element des Doppelintegrals in dem Ausdruck für $W$,
nämlich
\[
dU\mathbin{.}\delta n\mathbin{.}\left[z+\alpha^2\left(\frac{1}{R}+\frac{1}{R'}\right)\right]
\]
— wo wir zur Abkürzung
\begin{equation*}
\delta e\mathbin{.}\cos(4,5)=\delta n\tag{48}
\end{equation*}
gesetzt haben —, dem entsprechenden Element von $\delta s$, nämlich $dU\mathbin{.}\delta n$ proportional
\Xleaf{orig}{en}{493}{V 36}
\ArithmeticHead{36}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}sein, d. h. \textls[100]{die freie Flüssigkeitsoberfläche muss der partiellen Differentialgleichung}
\begin{equation*}
z+\alpha^2\left(\frac{1}{R}+\frac{1}{R'}\right)=\text{Const.}\tag{49}
\end{equation*}
\textls[100]{genügen}. »Denn wenn diese Proportionalität nicht stattfände, so könnte man
offenbar den Wert von $W$ durch eine geeignete Veränderung der Form der
Oberfläche bei unverändert bleibender Begrenzung verkleinern«. Leider führt
\textsc{Gauss} diesen Schluss nicht näher aus. Gemeint ist wohl folgendes\begingroup\GPbothways{orig-304}\footnote{Fast genau in dieser Weise ist der Schluss durchgeführt in der Dissertation von R. \textsc{Reiff}, \textit{Über
den Einfluss der Capillarkräfte auf die Form der Oberfläche einer bewegten Flüssigkeit}, Tübingen 1879,
S.~8. Dass \textsc{Gauss} etwa diesen Gedankengang im Sinn hatte, wird auch durch den Beweis in Art. 31 der
Arbeit »\textit{Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung
wirkenden . . . Kräfte}« (1840), Werke, Bd. V, S.~233 wahrscheinlich gemacht; vgl. unten III. Teil, Nr. 2.}\endgroup: Angenommen,
die Funktion
\[
M=z+\alpha^2\left(\frac{1}{R}+\frac{1}{R'}\right),
\]
(die stillschweigend als stetig vorausgesetzt wird), wäre nicht konstant auf der
Fläche $U$, so seien 1 und 2 zwei nicht auf der Begrenzung $P$ liegende Punkte
von $U$, in denen $M$ verschiedene Werte $M_1$ und $M_2$ annimmt. Dann ersetze
man die bestimmten Integrale durch die endlichen Summen, deren Grenzen
sie sind, und variiere nun nur zwei Elemente $dU_1$ und $dU_2$ der Fläche $U$, die
die beiden Punkte 1 bezw. 2 enthalten, aber so, dass $\delta s=0$, und lasse die
ganze übrige Fläche, insbesondere auch die Begrenzung ungeändert. Für eine
solche Variation der Fläche ist dann
\[
\delta s=\delta n_1\mathbin{.}dU_1+\delta n_2\mathbin{.}dU_2=0,\quad
\delta W=M_1\delta n_1\mathbin{.}dU_1+M_2\delta n_2\mathbin{.}dU_2,
\]
wenn $\delta n_1$, $\delta n_2$ die Werte von $\delta n$ in den Punkten 1 und 2 bezeichnen. Hieraus
folgt
\[
\delta W=(M_1-M_2)\delta n_1\mathbin{.}dU_1,
\]
und diese Grösse kann durch passende Wahl des Vorzeichens der willkürlich
bleibenden Grösse $\delta n_1$ negativ gemacht werden. Es muss also die Annahme
$M_1\BolzaVerticalNotEqual M_2$ falsch sein, d. h. $M$ muss auf der ganzen Fläche $U$ konstant sein.

Verbindet man den Grundgedanken dieses Beweises mit dem Mittelwertsatz
für Doppelintegrale, so erhält man leicht einen auch heutigen Anforderungen
\Xleaf{orig}{en}{494}{V 37}
\ArithmeticHead{37}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}\nobreak{}an Strenge genügenden Beweis. Hiermit nahe verwandt ist der Beweis, den
H. \textsc{Weber}\begingroup\GPbothways{orig-305}\footnote{\textsc{Ostwalds} Klassiker der exakten Wissenschaften, Nr. 135, S.~70, 71.}\endgroup{} in den Anmerkungen zur deutschen Ausgabe der \textsc{Gauss}schen
Arbeit gegeben hat; dabei wird durch einen Kunstgriff die Anwendung des
Mittelwertsatzes umgangen.

Derselbe Gedanke liegt auch den beiden Beweisen für das Fundamentallemma
für isoperimetrische Probleme zugrunde, die J. \textsc{Bertrand} (1842) und
P. \textsc{du Bois Reymond} (1879) gegeben haben\begingroup\GPbothways{orig-306}\footnote{Vgl. \textit{Encyklopädie der mathematischen Wissenschaften}, Bd. II 1 (\textsc{Kneser}), S.~581. Es handelt
sich um den ersten Beweis von \textsc{du Bois Reymond}, dessen Grundgedanken \textsc{du Bois Reymond} selbst auf
die oben genannte Dissertation von \textsc{Reiff} zurückführt, sodass hier eine mittelbare Einwirkung von \textsc{Gauss}
festzustellen sein dürfte.}\endgroup, sowie dem Beweis der \textsc{Euler}schen
Regel bei Doppelintegralen, den A. \textsc{Kneser} in § 64 seines \textit{Lehrbuchs der Variationsrechnung}
(Braunschweig 1900) gegeben hat.

\Xplace{orig-V-s19}19. Es wird jetzt vorausgesetzt (Art. 29), dass die Fläche $U$ die als notwendig
nachgewiesene partielle Differentialgleichung (49) erfüllt. Dann reduziert
sich die Variation von $W$ auf
\begin{equation*}
\delta W=-\int dP\mathbin{.}\delta\nu\mathbin{.}(\alpha^2\cos i-\alpha^2+2\beta^2),\tag{50}
\end{equation*}
wo wir zur Abkürzung: $\delta e\mathbin{.}\cos(5,8)=\delta\nu$ gesetzt haben. Falls $\beta^2\EqualAboveLess \alpha^2$, geht
der Ausdruck für $\delta W$ durch Einführung des durch die Bedingungen.
\begin{equation*}
\sin\frac{A}{2}=\frac{\beta}{\alpha},\quad 0<A<\pi\tag{51}
\end{equation*}
definierten Winkels $A$ über in
\[
\delta W=\alpha^2\int dP\mathbin{.}\delta\nu\mathbin{.}(\cos A-\cos i).
\]

Nun ist nach der Bedeutung der Richtungen 5 und 8 die Funktion $\delta\nu$
an einer Stelle der Begrenzung $P$ positiv oder negativ, jenachdem bei der
betrachteten virtuellen Bewegung die Flüssigkeit an der betreffenden Stelle
über die Begrenzung $P$ hinaustritt oder von ihr zurückweicht. Hieraus schliesst
\textsc{Gauss}, dass entlang der ganzen Begrenzungskurve $P$ die Randbedingung
\begin{equation*}
i=A\tag{52}
\end{equation*}
erfüllt sein muss. Denn wäre in einem Stück $L$ der Begrenzung $i<A$
(bezw. $i>A$), so könnte man durch eine virtuelle Bewegung der Flüssigkeit,
\Xleaf{orig}{en}{495}{V 38}
\ArithmeticHead{38}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}welche die ganze Begrenzungskurve $P$ mit Ausnahme des Stückes $L$ ungeändert
lässt, für dieses Stück aber von der ersten (bezw. von der zweiten) Art
ist, $\delta W$ negativ machen.

Es ist interessant, dass \textsc{Gauss} auch hier sich nicht mit dem landläufigen
Schluss: $\delta W$ muss verschwinden, also muss wegen der Willkürlichkeit von $\delta\nu$
der Faktor von $\delta\nu$ identisch verschwinden, begnügt, sondern einen Beweis für
notwendig hält, und zwar ist der Grundgedanke dieses Beweises derselbe, der
dem \textsc{du Bois Reymond}schen Beweis\begingroup\GPbothways{orig-307}\footnote{Mathematische Annalen, Bd. XV (1879), S.~297, 300.}\endgroup{} des Fundamentallemmas für einfache
Integrale zugrunde liegt.

Wenn $\beta^2>\alpha^2$, so ist der Faktor von $\delta\nu$ unter dem Integral (50) stets
positiv und daher kann $\delta W$ stets durch eine virtuelle Bewegung erster Art
negativ gemacht werden. In diesem Fall kann also ein Minimum des Integrals
$W$ nicht stattfinden.

\textls[100]{Mit der Gleichung} $i=A$ \textls[100]{war zum ersten Mal in der Geschichte der Variationsrechnung für ein zweidimensionales Variationsproblem\linebreak die Randbedingung bewiesen.}
Zugleich dürfen wir
als ein Nebenresultat feststellen, dass \textsc{Gauss} die Beweise für das Fundamentallemma
der Variationsrechnung und für die \textsc{Euler}sche Regel auf eine höhere
Stufe der Strenge gebracht hat, als vor ihm erreicht worden war. —
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{495b}{V 38b}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{53}
\GaussNewcommand{\BolzaEqualAboveGreater}{\mathrel{\vcenter{\hbox{\begin{tikzpicture}[x=1em,y=1ex,line width=.04em]
\draw(0,.95)--(.65,.95);\draw(0,.70)--(.65,.70);\draw(0,.40)--(.65,.04)--(0,-.32);
\end{tikzpicture}}}}}
\ArithmeticHead{38}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\hspace*{\parindent}\Xplace{orig-V-s20}20. Mit der Herleitung der Randbedingung für das spezielle \textsc{Gauss}sche
Variationsproblem war im wesentlichen zugleich auch die allgemeine Aufgabe
gelöst, für das Extremum eines Doppelintegrals von der Form
\begin{equation*}
J=\iint V(x,y,z,p,q)\,dx\,dy\tag{53}
\end{equation*}
die Randbedingung aufzustellen, wenn die Begrenzungskurven der zulässigen
Flächen auf einer gegebenen Fläche
\begin{equation*}
z=g(x,y)\tag{54}
\end{equation*}
liegen sollen. Denn die Verbindung der \textsc{Lagrange}schen Formel (22) mit dem
\textsc{Gauss}schen Fundamentalsatz (41) liefert, wenn die \textsc{Lagrange}sche partielle
Differentialgleichung erfüllt ist, die »Grenzgleichung«
\begin{equation*}
\int[(Py'-Qx')(\delta z-p\delta x-q\delta y)+V(y'\delta x-x'\delta y)]\,dt=0,\tag{55}
\end{equation*}
\Xleaf{orig}{en}{496}{V 39}
\ArithmeticHead{39}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}\nobreak{}wobei das Linienintegral über die Begrenzungskurve $P$ des gesuchten Flächenstücks
zu erstrecken ist, und die Variable $t$ und die Ableitungen $x',y'$ dieselbe
Bedeutung haben wie in Nr. 16. Es blieb also nur noch übrig, aus der
Gleichung (55) die letzten Folgerungen zu ziehen. Hierüber soll noch kurz
berichtet werden.

Die Gleichung (55) findet sich zuerst (1831) bei \textsc{Bordoni}\begingroup\GPbothways{orig-308}\footnote{\textsc{Bordoni}, loc. cit. 37), Art. 424.}\endgroup, allerdings in
Folge des in Nr. 16 erwähnten Vorzeichenfehlers mit verkehrtem Vorzeichen
vor den mit $x'$ multiplizierten Gliedern. Um von hier aus zur Randbedingung
zu kommen, drückt \textsc{Bordoni} mittels der aus (54) durch Variation folgenden
Gleichung
\begin{equation*}
\delta z=g_x\delta x+g_y\delta y\tag{56}
\end{equation*}
$\delta z$ durch $\delta x$ und $\delta y$ aus und schliesst dann, dass die Koeffizienten der willkürlich
bleibenden Variationen $\delta x$ und $\delta y$ verschwinden müssen. Das ergibt
die beiden Gleichungen
\begin{equation*}
\left\{\begin{aligned}
\mp(g_x-p)Qx'+((g_x-p)P+V)y'&=0,\\
\mp((g_y-q)Q+V)x'+(g_y-q)Py'&=0.
\end{aligned}\right.\tag{57}
\end{equation*}
Darin ist das obere Zeichen das richtige, das untere das \textsc{Bordoni}sche. Hieraus
folgert \textsc{Bordoni} durch Elimination von $x',y'$ die Gleichung
\begin{equation*}
(g_x-p)P+(g_y-q)Q+V=0.\tag{58}
\end{equation*}

Dies ist in der Tat die richtige Randbedingung, und \textsc{Bordoni} gebührt
das Verdienst, sie zum ersten Mal aufgestellt zu haben; auch hat er sie
zuerst auf den speziellen Fall der Minimalflächen angewandt. Aber er hat
dieses Resultat nur dadurch erreicht, dass er zu dem ersten Fehler noch einen
zweiten hinzufügt: Die Eliminante zwischen den beiden Gleichungen (57) lautet
nämlich sowohl bei den richtigen wie bei den falschen Vorzeichen
\[
V[(g_x-p)P+(g_y-q)Q+V]=0,
\]
und \textsc{Bordoni} setzt ganz willkürlich den zweiten Faktor gleich null, während
er, wie wir sehen werden, den ersten hätte gleich null setzen müssen.

Zu den beiden Gleichungen (57) tritt nämlich noch eine dritte hinzu.
\Xleaf{orig}{en}{497}{V 40}
\ArithmeticHead{40}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}Denn aus der entlang der Begrenzung $P$ geltenden Gleichung $z(x,y)=g(x,y)$
folgt durch Differentiation nach $t$ die folgende zuerst von \textsc{Poisson}\begingroup\GPbothways{orig-309}\footnote{\textsc{Poisson}, loc. cit. 30), S.~314.}\endgroup{} herangezogene
Gleichung
\begin{equation*}
(g_x-p)x'+(g_y-q)y'=0.\tag{59}
\end{equation*}
Durch Elimination von $x',y'$ aus den drei Gleichungen (57) und (59) folgen
aber bei den \textsc{Bordoni}schen Vorzeichen im Allgemeinen zwei von einander
unabhängige Randbedingungen, nämlich
\[
V=0,\quad(g_x-p)P-(g_y-q)Q=0,
\]
also ein falsches Resultat, wie es bei dem falschen Ausgangspunkt zu erwarten
war. Dagegen ergibt dieselbe Elimination bei den richtigen Vorzeichen nur
die \textls[100]{eine} Bedingung (58). Es ist jedoch einfacher, wie dies \textsc{Poisson} tatsächlich
tut, die Gleichung (59) unmittelbar zur Umformung des Linienintegrals (55)
zu benützen, nachdem man darin $\delta z$ durch $\delta x$ und $\delta y$ ausgedrückt hat. Man
erhält so
\[
\int[P(g_x-p)+Q(g_y-q)+V](y'\delta x-x'\delta y)\,dt=0,
\]
woraus unmittelbar die Gleichung (58) folgt. In der Tat hat \textsc{Poisson} die allgemeine
Randbedingung (58) zuerst richtig \textls[100]{bewiesen}\begingroup\GPbothways{orig-310}\footnote{Allerdings steht die Randbedingung (58) in dieser Form nicht bei \textsc{Poisson}, vielmehr ist sie als
spezieller Fall in dem entsprechenden Resultat für den allgemeineren, von \textsc{Poisson} behandelten Fall enthalten,
wo unter dem Doppelintegral auch die zweiten Ableitungen $r,s,t$ von $z$ vorkommen, und die auf
diesen allgemeinen Fall bezüglichen Formeln von \textsc{Poisson} enthalten einen schon von E. G. \textsc{Björling} bemerkten
und verbesserten Rechenfehler (\textit{Calculi variationum integralium duplicium exercitationes}, Upsala 1842); die
richtigen Formeln gibt auch \textsc{Todhunter}, loc. cit. 5), S.~85, 86.}\endgroup.

\Xplace{orig-V-s21}21. Fragen wir schliesslich noch, welche \textls[100]{Einwände} sich etwa vom
Standpunkt der modernen kritischen Variationsrechnung aus gegen die \textsc{Gauss}sche
Schlussweise erheben lassen, so ist zunächst hervorzuheben, dass \textsc{Gauss}
von der \textsc{Euler}schen Auffassung des Variationsprozesses als Differentiation nach
einem Parameter keinen Gebrauch macht; und doch hat erst diese Auffassung
die Variationsrechnung auf eine feste Grundlage gestellt. Denn erst die Betrachtung
von ein- (oder mehr-) parametrigen Scharen von zulässigen Variationen
ermöglicht es, aus dem Vorzeichen der ersten Variation einen strengen
Schluss auf das Vorzeichen der vollständigen Variation zu machen und so die
\Xleaf{orig}{en}{498}{V 41}
\ArithmeticHead{41}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}\nobreak{}Notwendigkeit des Verschwindens der ersten Variation zu beweisen. In der
Tat hat denn auch \textsc{Lagrange} in seinen späteren didaktischen Schriften über
Variationsrechnung\begingroup\GPbothways{orig-311}\footnote{\textsc{Lagrange}, \textit{Théorie des fonctions analytiques}, Oeuvres, Bd. IX, S.~298; \textit{Leçons sur le calcul des
fonctions}, Oeuvres, Bd. X, S.~400.}\endgroup{} diese \textsc{Euler}sche Methode seinen Entwicklungen zugrunde
gelegt. Statt dessen geht \textsc{Gauss} auf den Standpunkt von \textsc{Lagrange} und \textsc{Euler}
vor der grundlegenden Arbeit von \textsc{Euler}\begingroup\GPbothways{orig-312}\footnote{\textsc{Euler}, loc. cit. 3).}\endgroup{} vom Jahr 1771 zurück.

Damit hängt auch die Tatsache zusammen, dass \textsc{Gauss} nicht ausdrücklich
zwischen \textls[100]{vollständiger} Variation und \textls[100]{erster} Variation unterscheidet. Die
Variationen $\delta x$, $\delta y$, $\delta z$ sind ihm willkürliche »unendlich kleine« Funktionen
von $x$, $y$, und die Grössen $\delta W$, $\delta s$, die tatsächlich erste Variationen sind,
werden so behandelt, als ob sie vollständige Variationen wären. So schliesst
er: Für ein Minimum muss $\delta W\BolzaEqualAboveGreater0$ sein für alle unendlichkleinen mit der
Gestalt des Gefässes vereinbaren Formveränderungen der Flüssigkeit, für
die $\delta s=0$. Das ist ohne weiteres klar für die \textls[100]{vollständigen} Variationen,
nicht aber für die \textls[100]{ersten} Variationen. Hier liegt in der Tat eine fundamentale
Lücke vor, die sich durch die ganze vor\textsc{weierstrass}sche Variationsrechnung
hindurchzieht. Geht man nämlich von der Betrachtung einer Schar
zulässiger Flächen
\begin{equation*}
\bar x=X(x,y,\varepsilon),\quad\bar y=Y(x,y,\varepsilon),\quad\bar z=Z(x,y,\varepsilon)\tag{60}
\end{equation*}
aus und definiert
\begin{equation*}
\delta x=\varepsilon X_{\varepsilon}(x,y,0),\quad
\delta y=\varepsilon Y_{\varepsilon}(x,y,0),\quad
\delta z=\varepsilon Z_{\varepsilon}(x,y,0),\tag{61}
\end{equation*}
so genügen die Funktionen $\delta x,\delta y,\delta z$ der Gleichung
\begin{equation*}
\left\{\begin{gathered}
\delta s=0\\
\text{und überdies entlang der Begrenzung der Gleichung}\\
\delta z=g_x\delta x+g_y\delta y.
\end{gathered}\right.\tag{62}
\end{equation*}

Der Schluss, dass
\[
\delta W\BolzaEqualAboveGreater0
\]
sein muss für alle Funktionen $\delta x,\delta y,\delta z$, die den Gleichungen (62) genügen,
\Xleaf{orig}{en}{499}{V 42}
\ArithmeticHead{42}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}ist aber erst berechtigt, nachdem gezeigt ist, dass man zu jedem Funktionensystem
$\delta x,\delta y,\delta z$, das den Gleichungen (62) genügt, eine Schar zulässiger
Flächen (60) konstruieren kann, für welche die Gleichungen (61) bestehen.

Die Erkenntnis, dass die Betrachtung der ersten Variationen nicht ausreicht,
dass es vielmehr nötig ist, von den ersten Variationen zu den vollständigen
Variationen aufzusteigen, verdankt man \textsc{Weierstrass}, und seitdem
bildet die Herstellung von Scharen zulässiger Variationen bei allen strengen
Beweisen, die sich auf Variationsprobleme mit Nebenbedingungen (Grenzbedingungen
einbegriffen) beziehen, einen wesentlichen Teil der Untersuchung.
Von alledem findet sich bei \textsc{Gauss} noch nichts.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{499b}{V 42b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{58}
\ArithmeticHead{42}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-h9}\textls[100]{III. Abschnitt: Wirkungen der \textsc{Gauss}schen Arbeit.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\Xplace{orig-V-s22}22. Bald nach der Veröffentlichung der \textsc{Gauss}schen Arbeit (1830)\begingroup\GPbothways{orig-313}\footnote{Am 18. April 1830 schreibt \textsc{Gauss} an \textsc{Schumacher}: »Hierneben erhalten Sie einen der soeben
mir zugegangenen Abdrücke meiner Principia generalia . . .«, \textit{Briefwechsel zwischen C. F. Gauss und H. C.
Schumacher}, Bd. II, S.~230.}\endgroup{}
setzten eine Reihe von umfangreichen und wichtigen Arbeiten über die allgemeine
Theorie der Extrema von Doppel- und mehrfachen Integralen ein,
die wir zum grössten Teil bereits im Vorhergehenden kurz erwähnt haben:
\textsc{Bordoni} (1831), \textsc{Poisson} (1833; datiert 10. November 1831), \textsc{Pagani} (1835;
datiert 15. Dezember 1834), \textsc{Ostrogradsky} (1836; datiert 24. Januar 1834),
\textsc{Delaunay} (1843; eingereicht vor 1. April 1842), \textsc{Cauchy}\begingroup\GPbothways{orig-314}\footnote{\textit{Mémoires sur le calcul des variations}, Exercices d’analyse et de physique mathématique, T. III
(1844), S.~50—130.}\endgroup{} (1844), \textsc{Sarrus}
(1848; eingereicht vor 1. April 1842), \textsc{Lindelöf}\begingroup\GPbothways{orig-315}\footnote{\textit{Variationskalkylens theori och dess användning}, Helsingfors 1856.}\endgroup{} (1856).

Da drängt sich von selbst die Vermutung auf, dass die \textsc{Gauss}sche Arbeit
den Anstoss zu dieser ganzen Entwicklungsreihe gegeben hat. Demgegenüber
ist jedoch zunächst festzustellen, dass keine dieser Arbeiten \textsc{Gauss} erwähnt,
mit Ausnahme derjenigen von \textsc{Pagani}. Bei der damals üblichen Laxheit im
Zitieren von Vorgängern beweist das allerdings nicht viel.

Im einzelnen ist zu sagen, dass bei \textsc{Bordoni} innere Gründe, die wir bereits
oben (Nr. 16) angeführt haben, gegen die Annahme sprechen, dass er die
\textsc{Gauss}sche Arbeit gekannt habe. Auch dürfte die Abfassungszeit seiner Arbeit
\Xleaf{orig}{en}{500}{V 43}
\ArithmeticHead{43}{R}{WIRKUNGEN DER GAUSSSCHEN ARBEIT.}\nobreak{}kaum viel später als die Veröffentlichung der \textsc{Gauss}schen Arbeit fallen.
Anders liegen die Dinge bei \textsc{Poisson}. Zwischen dem Erscheinen der \textsc{Gauss}schen
Arbeit und der Datierung der \textsc{Poisson}schen liegen mehr als anderthalb
Jahre. Da wäre es immerhin möglich, dass \textsc{Poisson}, der sich schon 1816
erfolgreich mit der Variation von Doppelintegralen beschäftigt hatte, ohne
jedoch über die Schwierigkeiten der partiellen Integration hinauszukommen,
bei \textsc{Gauss} die Lösung dieser Schwierigkeiten gefunden hätte und dadurch zur
erneuten Inangriffnahme der Theorie der Extrema von Doppelintegralen veranlasst
worden wäre. Eine gewisse Bestätigung erhält diese Vermutung dadurch,
dass \textsc{Poisson} in der Vorrede zu seinem im Jahr 1831 erschienenen Buch
\textit{Nouvelle théorie de l’action capillaire} die Arbeit von \textsc{Gauss} zitiert\begingroup\GPbothways{orig-316}\footnote{loc. cit. S.~7: »Depuis que cet ouvrage est écrit, j’ai eu connaissance d’un Mémoire de M. \textsc{Gauss},
qui paraît en ce moment sous le titre de Principia generalia theoriae figurae fluidorum in statu aequilibrii
(Gottingue 1830)«. \textsc{Poisson} gibt dann eine gedrängte Inhaltsangabe der \textsc{Gauss}schen Arbeit, die mit den
Worten schliesst: »Par les règles connues du calcul des variations, on détermine la surface inconnue du
liquide qui rend cette somme [nämlich die von \textsc{Gauss} mit $W$ bezeichnete Summe] un minimum, et, comme
on sait, on trouve à la fois l’équation générale de cette surface et l’équation particulière de son contour,
ce qui est l’avantage caractéristique de la méthode que M. \textsc{Gauss} a suivie«. Hier sind die Worte »comme
on sait« unverständlich, da man ja vor \textsc{Gauss} gerade \textls[100]{nicht} wusste, wie man die Randbedingungen erhalten
sollte. Schon \textsc{Todhunter} hat seine Verwunderung darüber ausgesprochen, dass \textsc{Poisson} in seiner Variationsarbeit
\textsc{Gauss} nicht erwähnt, wohl aber in der Kapillaritätsarbeit, vgl. \textsc{Todhunter}, loc. cit. 5), S.~54.}\endgroup. Aber so
lange das Datum dieser Vorrede und der Zeitpunkt, in dem \textsc{Poisson} seine
grosse Arbeit über Variationsrechnung begonnen hat, unbekannt sind (und
diese Daten werden jetzt wohl kaum mehr festzustellen sein), muss die Frage
nach der Richtigkeit der obigen Vermutung unentschieden bleiben.

\textsc{Pagani} knüpft direkt an die Arbeit von \textsc{Gauss} an. Er stellt sich die
Aufgabe, die \textsc{Gauss}schen Resultate aus der allgemeinen Theorie der Variation
der mehrfachen Integrale herzuleiten, eine Theorie, die er in mehreren Punkten
über \textsc{Poisson} hinaus weitergeführt hat. Er verallgemeinert zunächst die \textsc{Lagrange}sche
Fundamentalformel (21) auf mehrfache Integrale, gibt dann weiter
für zweifache und dreifache Integrale die Umformung der ersten Variation
mittels partieller Integration auf Grund der \textsc{Gauss}schen Formeln (41) und (42)
und wendet schliesslich seine allgemeinen Resultate auf das \textsc{Gauss}sche Problem
an, worüber wir noch weiter unten berichten werden. Hier liegt also eine
unzweifelhafte, direkte Einwirkung von \textsc{Gauss} vor. Leider ist aber die Arbeit
von \textsc{Pagani} in der Geschichte der Variationsrechnung kaum beachtet worden,
\Xleaf{orig}{en}{501}{V 44}
\ArithmeticHead{44}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}obgleich sie einen beträchtlichen Teil der Resultate von \textsc{Ostrogradsky} der
Zeit der Veröffentlichung nach antizipiert hat. Im Gegensatz dazu zeigen die
Arbeit von \textsc{Ostrogradsky} und die übrigen oben angeführten Arbeiten keine
direkte Einwirkung von \textsc{Gauss}; wohl aber sind sie ohne Zweifel direkt oder
indirekt durch die Arbeit von \textsc{Poisson} angeregt worden.

Nach alledem hängt die Frage nach dem Umfang der Wirkung der \textsc{Gauss}schen
Arbeit auf die allgemeine Theorie der Extrema von mehrfachen Integralen
ganz davon ab, ob die \textsc{Poisson}sche Arbeit durch \textsc{Gauss} beeinflusst
worden ist oder nicht. Im ersteren Fall hat \textsc{Gauss} tatsächlich einen nachhaltigen
Einfluss ausgeübt, indem er durch Vermittlung von \textsc{Poisson} den Anstoss
zu der ganzen Reihe der oben genannten Arbeiten über Extrema von
Doppelintegralen gegeben hat. Im entgegengesetzten Fall muss man aber
sagen, dass die \textsc{Gauss}sche Arbeit fast ohne allen Einfluss auf die Entwicklung
der allgemeinen Theorie geblieben ist. Das muss man dann wohl dem Umstand
zuschreiben, dass \textsc{Gauss} selbst die Arbeiten seiner Vorgänger ganz
unberücksichtigt gelassen hat, und dass seine Methoden allzusehr auf das
spezielle in der Kapillaritätstheorie auftretende Variationsproblem zugeschnitten
waren.

\Xplace{orig-V-s23}23. Die vorangegangenen Ausführungen bezogen sich auf die Wirkung
der \textsc{Gauss}schen Arbeit auf die \textls[100]{allgemeine} Theorie der Extrema von Doppelintegralen.
Es bleibt uns nun noch übrig, über diejenigen Arbeiten zu berichten,
die sich mit dem \textls[100]{speziellen} \textsc{Gauss}schen Variationsproblem beschäftigen.
Es handelt sich bei denselben im wesentlichen teils um Vereinfachungen,
teils um Verallgemeinerungen der \textsc{Gauss}schen Beweise.

Hier sind zunächst einige Arbeiten zu nennen, in denen die allgemeine
Theorie der Variation der Doppelintegrale auf das \textsc{Gauss}sche Variationsproblem
angewandt wird, so \textsc{Pagani}\begingroup\GPbothways{orig-317}\footnote{\textsc{Pagani}, loc. cit. 26), S.~96—99.}\endgroup{} in der schon mehrfach erwähnten Arbeit und \textsc{Mainardi}
(1851) in einem Abschnitt einer grösseren Arbeit \textit{Ricerche sul calcolo delle
variazioni}\begingroup\GPbothways{orig-318}\footnote{Annali di scienze matematiche e fisiche (\textsc{Tortolini}), Bd. III (1852), S.~187—190. \textsc{Mainardi}
macht dabei in der \textsc{Green}schen Formel denselben Vorzeichenfehler wie \textsc{Bordoni} (Nr. 16) und erhält das
richtige Endresultat nur dadurch, dass er diesen ersten Fehler durch einen zweiten in der Gleichung (59)
(oben, S.~40) kompensiert.}\endgroup. Beide machen dabei keinen Gebrauch von der fertigen Formel (58)
\Xleaf{orig}{en}{502}{V 45}
\ArithmeticHead{45}{R}{WIRKUNGEN DER GAUSSSCHEN ARBEIT.}\nobreak{}von \textsc{Bordoni} und \textsc{Poisson}, sondern leiten die Randbedingung durch besondere
Überlegungen her.

Demgegenüber erhält \textsc{Jellett}\begingroup\GPbothways{orig-319}\footnote{loc. cit. 13a), S.~280.}\endgroup{} (1850) die Randbedingung zwar nicht
für das \textsc{Gauss}sche Problem, das er merkwürdiger Weise nicht erwähnt, wohl
aber für das allgemeinere Problem des Extremums des Doppelintegrals
\[
\iint[\mu(x,y,z)\sqrt{1+p^2+q^2}+\mu'(x,y,z)]\,dx\,dy
\]
unmittelbar durch Anwendung der Formel (58), wobei sich die Randbedingung
mit einem Minimum von Rechnung in der Form
\[
\frac{1+pg_x+qg_y}{\sqrt{1+p^2+q^2}\sqrt{1+g_x^2+g_y^2}}=\text{Const.}
\]
ergibt.
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{502b}{V 45b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{65}
\ArithmeticHead{45}{R}{WIRKUNGEN DER GAUSSSCHEN ARBEIT.}
\noindent\hspace*{\parindent}\Xplace{orig-V-s24}24. Am Schluss seiner Berechnung von $\delta U$ (Art. 26) macht \textsc{Gauss} die
Bemerkung, dass der Wert von $\delta U$ leichter durch geometrische Betrachtungen
hätte erhalten werden können. Eine solche mehr geometrische Lösung des
\textsc{Gauss}schen Variationsproblems hat J. \textsc{Bertrand} (1848) geliefert\begingroup\GPbothways{orig-320}\footnote{\textit{Mémoire sur la théorie des phénomènes capillaires}, Journal de Mathématiques, Bd. 13 (1848),
S.~196—198; vgl. auch J. \textsc{Bertrand}, \textit{Sur les surfaces isothermes orthogonales}, ebenda Bd. 9 (1844), S.~119.}\endgroup. Er denkt
sich den Übergang von der Fläche $U$ zur variierten Fläche $\overline U$ dadurch bewerkstelligt,
dass jeder Punkt von $U$ auf der durch ihn gehenden Normale
um ein unendlich kleines Stück $\delta n$ verschoben wird. Dadurch erhält man
die Fläche $\overline U$ bis auf eine unendlich schmale Zone zwischen der Gefässwand
und der von den Normalen entlang der Begrenzungskurve $P$ gebildeten geradlinigen
Fläche. Der Inhalt dieser Zone sei $\delta_2 U$, der übrige Teil von $\overline U$ sei
$\overline U_1$. Um nun zunächst den Zuwachs $\delta_1 U=\overline U_1-U$ zu berechnen, zerlegt
\textsc{Bertrand} die Fläche $U$ durch die beiden Scharen ihrer Krümmungslinien in
Elemente, und folgert dann aus den Eigenschaften der Krümmungslinien die
Proportion
\begin{equation*}\tag{63}
\frac{d\overline U}{dU}=\frac{(R+\delta n)(R'+\delta n)}{RR'},
\end{equation*}
woraus sich
\begin{equation*}\tag{64}
\delta_1 U=\int dU\mathpunct{.}\delta n\mathpunct{.}\left(\frac{1}{R}+\frac{1}{R'}\right)
\end{equation*}
ergibt. Zur Berechnung von $\delta_2 U$ wird die oben näher definierte Zone der
\Xleaf{orig}{en}{503}{V 46}
\ArithmeticHead{46}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}Fläche $\overline U$ durch Ebenen senkrecht zur Begrenzungskurve $P$ in Elemente zerlegt.
Eine einfache geometrische Infinitesimalbetrachtung liefert dann
\[
\delta_2 U=-\int dP\mathpunct{.}\delta n\mathpunct{.}\operatorname{cotg} i.
\]

Man erhält so zugleich eine geometrische Deutung für jedes der beiden
Integrale, aus denen sich der \textsc{Gauss}sche Ausdruck (45) für $\delta U$ zusammensetzt.
Durch dieselben Zerlegungen werden auch die Variationen der übrigen Glieder
von $\delta W$ und $\delta s$ berechnet.

Eine etwas andere Ableitung der Gleichung (64) gibt E. \textsc{Lamarle}\begingroup\GPbothways{orig-321}\footnote{\textit{Exposé géométrique du calcul différentiel et intégral}, Mémoires couronnés et autres mémoires
publiés par l’Académie de Belgique, Bd. XV (1863), S.~572—573. \textsc{Lamarle} erwähnt die \textsc{Gauss}sche Formel (45) nicht.}\endgroup{} (1863).
Auch er verschiebt jeden Flächenpunkt entlang der Normale, aber er zerlegt
das Flächenstück nicht durch die beiden Scharen seiner Krümmungslinien,
sondern durch irgend zwei zu einander orthogonale Kurvenscharen in Elemente
und berechnet die Variation des Flächeninhalts eines Elementes mit den
Seiten $d\sigma$, $d\sigma'$ aus der Formel
\[
\delta dU=d\sigma\mathpunct{.}\delta d\sigma'+d\sigma'\mathpunct{.}\delta d\sigma,
\]
indem er auf $\delta d\sigma$ und $\delta d\sigma'$ die allgemeine Formel für die Variation eines
Kurvenelementes bei normaler Verschiebung anwendet. — Nahe verwandt mit
diesen Betrachtungen von \textsc{Bertrand} und \textsc{Lamarle} ist die Ableitung der \textsc{Gauss}schen
Formel für $\delta U$, die H. \textsc{Weber}\begingroup\GPbothways{orig-322}\footnote{\textsc{Weber}, loc. cit. 51), S.~69—70.}\endgroup{} (1903) in den Anmerkungen zur deutschen
Ausgabe der \textsc{Gauss}schen Arbeit gegeben hat. Er weicht von \textsc{Bertrand}
hauptsächlich darin ab, dass er die Fläche $U$ nicht durch die beiden Scharen
ihrer Krümmungslinien oder sonst auf eine spezielle Art zerlegt, sondern die
Proportion (63) aus der Beziehung zwischen einem Flächenelement $dU$ und
dessen sphärischem Bild $d\omega$ ableitet: $dU=RR'd\omega$.

\Xplace{orig-V-s25}25. Am Schluss seiner Berechnung von $\delta U$ (Art. 26) hebt \textsc{Gauss} ferner
hervor, dass bei der ganzen Ableitung stillschweigend vorausgesetzt worden
war, dass auf der ganzen Fläche $U$ die Ordinate $z$ eine eindeutige Funktion
von $x,y$ ist, und dass $\zeta$ beständig positiv ist. Er zeigt, wie man sich durch
geeignete Zerlegung der Fläche von dieser beschränkenden Annahme befreien
\Xleaf{orig}{en}{504}{V 47}
\ArithmeticHead{47}{R}{WIRKUNGEN DER GAUSSSCHEN ARBEIT.}\nobreak{}kann, und fügt hinzu, dass man denselben Grad der Allgemeinheit gleich von
vornherein hätte erreichen können, wenn man eine etwas andere Methode
angewandt hätte, womit er, wie schon H. \textsc{Weber} bemerkt, ohne Zweifel die
Behandlung des ganzen Problems in Parameterdarstellung gemeint hat. Für
diese Form der Darstellung hat H. \textsc{Weber} (1903) in den Anmerkungen zur
deutschen Ausgabe der \textsc{Gauss}schen Arbeit\begingroup\GPbothways{orig-323}\footnote{\textsc{Weber}, loc. cit. 51), S.~63—69.}\endgroup{} die Berechnung von $\delta U$ durchgeführt.
Aber schon vorher (1900) hatte \textsc{Kneser} in seinem \textit{Lehrbuch der
Variationsrechnung} (§§ 64, 65) die allgemeine Theorie der Extrema von Doppelintegralen
in Parameterdarstellung auf das \textsc{Gauss}sche Variationsproblem angewandt
und damit wohl die an Allgemeinheit, Eleganz und Strenge vollendetste
Lösung des Problems gegeben.

Bei dieser, wie es scheint, zuerst von \textsc{Weierstrass} in seinen Vorlesungen
angewandten Behandlungsweise werden die zulässigen Flächen in Parameterdarstellung
angenommen, wie dies schon \textsc{Poisson} getan hatte. Aber im Gegensatz
zu \textsc{Poisson}, dem die Parameterdarstellung nur ein vorübergehendes Hilfsmittel
gewesen war, dessen er sich so bald als möglich wieder entledigte, wird
hier an der Parameterdarstellung von Anfang bis zu Ende festgehalten. Dementsprechend
wird das zu untersuchende Doppelintegral von vornherein in
der Form
\[
J=\iint\Phi(x,y,z;\ x_u,y_u,z_u;\ x_v,y_v,z_v)\,du\,dv
\]
angenommen, wobei die Funktion $\Phi$ eine gewisse, zuerst von G. \textsc{Kobb}\begingroup\GPbothways{orig-324}\footnote{\textit{Sur les maxima et les minima des intégrales doubles}, Acta Mathematica, Bd. 16 (1892), S.~68.}\endgroup{} (1892)
aufgestellte Bedingung erfüllen muss, damit der Wert des Integrals nur von
der Fläche, nicht aber von der zufälligen Wahl des Parameters abhängt.
Variiert werden nur die Funktionen $x,y,z$, nicht aber die unabhängigen
Variabeln $u,v$.

Bei dem Integral $U$ ist dann $\Phi=\sqrt{EG-F^2}$ zu setzen, woraus sich ohne
Schwierigkeiten die \textsc{Gauss}sche Formel (45) für $\delta U$ ergibt. Dieselbe Formel
wendet \textsc{Kneser} dann mutatis mutandis auch zur Berechnung von $\delta T$ an, wie
dies auch schon \textsc{Pagani} getan hatte. Dabei ist nur zu beachten, dass hier
$\cos(4,5)=0$, und dass an Stelle der Richtung 7 jetzt die der Richtung 8
entgegengesetzte Richtung tritt. Die dreifachen Integrale $s$ und $\int z\,ds$ führt
\Xleaf{orig}{en}{505}{V 48}\ArithmeticHead{48}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}\textsc{Kneser} mittels der \textsc{Gauss}schen Formel (42) auf Oberflächenintegrale zurück,
die über die gesamte Oberfläche der Flüssigkeit, also über $U$ und $T$ zu erstrecken
sind. So erhält er, wenn $d\sigma$ ein Element dieser Gesamtoberfläche
ist, für $s$ die im wesentlichen schon von \textsc{Gauss} gegebene Formel
\[
s=\tfrac13\int[x\cos(n,x)+y\cos(n,y)+z\cos(n,z)]\,d\sigma
\]
und weiter
\[
\int z\,ds=\int\frac{z^2}{2}\cos(n,z)\,d\sigma.
\]

Für die schliessliche Ableitung der Randbedingung bedient sich \textsc{Kneser}
eines der \textsc{Lagrange}schen Multiplikatorenmethode nachgebildeten Verfahrens,
das auch schon \textsc{Pagani} zu demselben Zweck angewandt hatte.
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{505b}{V 48b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{70}
\ArithmeticHead{48}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\hspace*{\parindent}\Xplace{orig-V-s26}26. Wir haben in diesem Zusammenhang noch eine eigenartige und
elegante Methode zu erwähnen, die H. \textsc{Minkowski} (1907) in seinem Encyklopädieartikel\begingroup\GPbothways{orig-325}\footnote{\textit{Encyklopädie der Mathematischen Wissenschaften}, Bd. V 1, S.~561—563.}\endgroup{}
über Kapillarität zur Berechnung von $\delta U$ angewandt hat.

Der \textsc{Euler}schen Auffassung des Variationsprozesses entsprechend wird die
Fläche $U$ als Individuum einer Schar von Flächenstücken mit den Flächenparametern
$u,v$ und dem Scharparameter $\varepsilon$ aufgefasst, wobei alle Flächenstücke
demselben Bereich in der $u,v$-Ebene entsprechen. Als Parameterkurven werden
nun auf allen Flächen der Schar die beiden Scharen von Krümmungskurven
gewählt. Die Variabeln $u,v,\varepsilon$ lassen sich dann auch als krummlinige Raumkoordinaten
auffassen; für diese lässt sich das Quadrat des Linienelements
auf die Form bringen
\begin{equation*}\tag{65}
dx^2+dy^2+dz^2=L_1^2(du-l_1\,d\varepsilon)^2+L_2^2(dv-l_2\,d\varepsilon)^2+N^2\,d\varepsilon^2.
\end{equation*}

Für irgend eine Fläche der Schar lautet dann der Ausdruck für den
Flächeninhalt
\[
U(\varepsilon)=\iint L_1 L_2\,du\,dv,
\]
und daher ist
\begin{equation*}\tag{66}
\frac{dU(\varepsilon)}{d\varepsilon}=\iint\left(L_1\frac{\partial L_2}{\partial\varepsilon}+L_2\frac{\partial L_1}{\partial\varepsilon}\right)du\,dv.
\end{equation*}

Zur Umformung des Integranden wird nunmehr durch eine geometrische
Infinitesimalbetrachtung, bei der von der charakteristischen Eigenschaft der
Krümmungslinien Gebrauch gemacht wird, und in deren Mittelpunkt die
\Xleaf{orig}{en}{506}{V 49}
\ArithmeticHead{49}{R}{WIRKUNGEN DER GAUSSSCHEN ARBEIT.}\nobreak{}\textsc{Bertrand}sche Proportionalität (63) steht, für die Hauptkrümmungsradien die
Relation abgeleitet
\[
\frac{N}{R}=\frac{1}{L_1}\left(\frac{\partial L_1}{\partial u}l_1+\frac{\partial L_2}{\partial v}l_2+\frac{\partial L_1}{\partial\varepsilon}+L_1\frac{\partial l_1}{\partial\varepsilon}\right)
\]
und eine analoge für $R'$. Aus beiden zusammen ergibt sich dann der folgende
Ausdruck für die mittlere Krümmung
\begin{equation*}\tag{67}
L_1 L_2 N\left(\frac{1}{R}+\frac{1}{R'}\right)
=L_1\frac{\partial L_2}{\partial\varepsilon}+L_2\frac{\partial L_1}{\partial\varepsilon}
+\frac{\partial(L_1 L_2 l_1)}{\partial u}+\frac{\partial(L_1 L_2 l_2)}{\partial v}.
\end{equation*}

Setzt man jetzt in (66) für den Integranden den aus dieser Gleichung
sich ergebenden Wert ein und macht von der \textsc{Green}schen Formel Gebrauch,
so erhält man nach leichter Rechnung die \textsc{Gauss}sche Formel (45) für $\delta U$.

Übrigens hatte bereits H. A. \textsc{Schwarz}\begingroup\GPbothways{orig-326}\footnote{\textit{Ueber ein die Flächen kleinsten Flächeninhalts betreffendes Problem der Variationsrechnung} (1885),
Gesammelte mathematische Abhandlungen, Bd. I, S.~229—233; vgl. auch unten Nr. 27.}\endgroup{} unter etwas anderen spezialisierenden
Voraussetzungen über die krummlinigen Koordinaten $u,v,\varepsilon$ die der
\textsc{Minkowski}schen Formel (67) entsprechende Formel rein analytisch abgeleitet.
Er setzt allgemein
\begin{equation*}\tag{68}
dx^2+dy^2+dz^2=E\,du^2+2F\,du\,dv+G\,dv^2+2H\,du\,d\varepsilon+2I\,dv\,d\varepsilon+K\,d\varepsilon^2
\end{equation*}
und macht dann die spezialisierende Annahme, dass $H=0$, $I=0$. Unter
dieser Voraussetzung beweist er die Gleichung
\begin{equation*}\tag{69}
\sqrt{EG-F^2}\sqrt K\left(\frac{1}{R}+\frac{1}{R'}\right)
=\frac{\partial\sqrt{EG-F^2}}{\partial\varepsilon}.
\end{equation*}

Sowohl die \textsc{Minkowski}sche Formel (67) als die \textsc{Schwarz}sche Formel (69)
sind übrigens als spezielle Fälle in der folgenden allgemeinen Formel enthalten,
die für beliebige Flächenscharen ohne jede spezialisierende Voraussetzung
unter Annahme des Quadrats des Linienelementes in der Form (68)
gilt:
\begin{equation*}\tag{70}
J\left(\frac{1}{R}+\frac{1}{R'}\right)
=\frac{\partial}{\partial\varepsilon}\sqrt{EG-F^2}
-\frac{\partial}{\partial u}\left(\frac{GH-FI}{\sqrt{EG-F^2}}\right)
-\frac{\partial}{\partial v}\left(\frac{EI-FH}{\sqrt{EG-F^2}}\right).
\end{equation*}
Dabei bedeutet $J$ die Funktionaldeterminante
\[
J=\frac{\partial(x,y,z)}{\partial(u,v,\varepsilon)}.
\]
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{507}{V 50}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{72}
\ArithmeticHead{50}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\hspace*{\parindent}\Xplace{orig-V-s27}27. Während es sich bei den Untersuchungen, über die wir in den vorangehenden
Nummern berichtet haben, darum handelte, die \textsc{Gauss}schen Beweise
zu vereinfachen oder zu verallgemeinern, haben wir nun zum Schluss noch
einige \textls[100]{Anwendungen} zu besprechen, die von der \textsc{Gauss}schen Formel für
die Variation des Flächeninhalts \textls[100]{auf Scharen von Minimalflächen} gemacht
worden sind.

Da ist zunächst der folgende Satz zu erwähnen, den \textsc{Lamarle}\begingroup\GPbothways{orig-327}\footnote{\textsc{Lamarle}, loc. cit. 67), S.~576.}\endgroup{} (1863)
aus der Formel (64) abgeleitet hat: »Es sei eine einparametrige Schar $A$
von Minimalflächen gegeben; auf einer derselben ziehe man eine geschlossene
Kurve und lege durch sie eine Fläche $B$, die sämtliche Flächen der Schar
orthogonal schneidet. Alsdann haben die Flächenstücke, die durch die röhrenförmige
Fläche $B$ aus den verschiedenen Flächen der Schar $A$ ausgeschnitten
werden, alle denselben Flächeninhalt«.

Noch wichtiger für die Variationsrechnung ist ein hiermit nahe verwandter
Satz von H. A. \textsc{Schwarz}\begingroup\GPbothways{orig-328}\footnote{\textsc{Schwarz}, loc. cit. 72), S.~224—227. Wir haben uns in der Bezeichnung möglichst nahe an die
Bezeichnung von \textsc{Gauss} angeschlossen.}\endgroup{} (1885). \textsc{Schwarz} geht von der Bemerkung
aus, dass der Ausdruck (45) für $\delta U$ in dem besonderen Fall, wo $U$ eine Minimalfläche
ist, sich auf das Linienintegral reduziert und sich daher unter Benutzung
von (46) schreiben lässt
\begin{equation*}\tag{71}
\delta U=-\int\delta p\mathpunct{.}\cos i\mathpunct{.}dP,
\end{equation*}
wenn man mit $\delta p$ die Projektion des Variationsvektors auf die Richtung 8 bezeichnet.
\textsc{Schwarz} betrachtet nun eine einparametrige Schar von Minimalflächenstücken
$U(\varepsilon)$, deren Begrenzungskurven $P(\varepsilon)$ sämtlich auf der Gefässwand
liegen sollen. Ferner wird angenommen, dass keine zwei Minimalflächenstücke
einen gemeinsamen Punkt haben sollen, wenn $\varepsilon$ auf ein bestimmtes
Intervall, etwa $(0,1)$ beschränkt wird. Den Werten $\varepsilon=0$ und $\varepsilon=1$ mögen
die Flächen $U_0$ und $U$ entsprechen. Während $\varepsilon$ von 0 bis 1 wächst, überdeckt
die Schar der Begrenzungskurven $P(\varepsilon)$ einen gürtelförmigen Streifen $F$
der Gefässwand $T$. Es wird jetzt der aufsteigenden Reihe
\[
\varepsilon=0,\ \varepsilon',\ \varepsilon'',\ .\, .\, .,\ \varepsilon^{(n)},\ 1
\]
entsprechend eine Reihe von Minimalflächenstücken
\Xleaf{orig}{en}{508}{V 51}
\ArithmeticHead{51}{R}{WIRKUNGEN DER GAUSSSCHEN ARBEIT.}
\begin{equation*}\tag{72}
U_0,\ U',\ U'',\ .\, .\, .\ \ U^{(n)},\ U
\end{equation*}
aus der Schar herausgegriffen. Für die Differenz der Flächeninhalte zweier
aufeinanderfolgender Flächenstücke der Reihe gilt dann angenähert die Formel
(71). Gleichzeitig wird durch die Begrenzungskurven der Flächenstücke
(72) zusammen mit einer Anzahl von orthogonalen Trajektorien der Schar
$P(\varepsilon)$ der Flächenstreifen $F$ in Elemente geteilt; der Flächeninhalt $dF$ eines
solchen Elementes ist gegeben durch
\[
dF=\delta p\mathpunct{.}dP.
\]

Daraus folgt durch Summation und Grenzübergang
\begin{equation*}\tag{73}
U-U_0=-\int\cos i(\varepsilon)\,dF,
\end{equation*}
wobei das Oberflächenintegral über den Streifen $F$ zu erstrecken ist, und $i(\varepsilon)$
den »Randwinkel« für die durch den Ort des Elementes $dF$ gehenden Minimalfläche
$U(\varepsilon)$ bedeutet.

Wenn insbesondere die Fläche $U_0$ auf einen Punkt zusammenschrumpft
und dementsprechend der Streifen $F$ in die Fläche $T$ übergeht, so geht die
Gleichung (73) über in
\[
U=-\int\cos i(\varepsilon)\,dT,
\]
erstreckt über die Fläche $T$; daraus folgt aber, wenn man noch: $\omega=\pi-i(\varepsilon)$
setzt, der \textsc{Schwarz}sche Fundamentalsatz
\[
T-U=\int(1-\cos\omega)\,dT.
\]

Dieser Satz entspricht für das Problem der Minimalflächen dem \textsc{Weierstrass}schen
Fundamentalsatz über die Darstellung der vollständigen Variation
eines bestimmten Integrals durch die $E$-Funktion. \textsc{Schwarz} hat auch einen
rein analytischen Beweis seines Satzes gegeben, der auf der in der vorigen
Nummer erwähnten Formel (69) beruht.
\par\begin{center}\rule{24mm}{0.3pt}\end{center}
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{509}{V 52}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\ArithmeticHead{52}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\Needspace{7\baselineskip}\begin{center}\bfseries \Xplace{orig-V-h10}II. Teil: Die Disquisitiones generales circa superficies curvas.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}1. Die Beziehungen der \textit{Disquisitiones generales circa superficies curvas} zur
Variationsrechnung werden sämtlich durch die Theorie der geodätischen Linien
vermittelt. Es kommen dabei in Betracht
\begin{list}{}{\setlength{\leftmargin}{2.8em}\setlength{\labelwidth}{1.8em}\setlength{\labelsep}{.5em}\setlength{\topsep}{0pt}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item[1)] die Ableitung der Differentialgleichung der geodätischen Linien (Art. 14, 18),
\item[2)] die Sätze über geodätische Polar- und Parallelkoordinaten (Art. 15, 16, 19, 22),
\item[3)] der Satz über die Totalkrümmung eines geodätischen Dreiecks (Art. 20).
\end{list}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-h11}\textls[100]{A. Die Differentialgleichung der geodätischen Linien.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}2. Die Geschichte der geodätischen Linien vor \textsc{Gauss} ist von \textsc{Stäckel}\begingroup\GPbothways{orig-329}\footnote{P. \textsc{Stäckel}, \textit{Bemerkungen zur Geschichte der geodätischen Linien}, Leipziger Berichte, Bd. 45 (1893),
S.~444; vgl. auch G. \textsc{Eneström}, \textit{Sur la découverte de l’équation générale des lignes géodesiques}, Bibliotheca
mathematica (2), Bd. 13 (1899), S.~19 und P. \textsc{Stäckel}, \textit{Gauss als Geometer}, Materialien für eine wissenschaftl.
Biographie von Gauss, Heft 5, 1918 und Werke X 2, Abh. IV, Nr. 30; am Schluss der letztgenannten Arbeit
befindet sich auch eine Bibliographie der \textsc{Gauss}schen \textit{Disquisitiones}.}\endgroup,
ausführlich dargestellt worden; wir können uns daher darauf beschränken, diejenigen
Stellen hervorzuheben, an denen \textsc{Gauss} über seine Vorgänger hinausgegangen
ist.

\textsc{Gauss} hat die Differentialgleichung der geodätischen Linien auf zwei verschiedene
Arten abgeleitet, indem er die Fläche das eine Mal durch eine
Gleichung zwischen den Koordinaten gegeben sein lässt (Art. 14), das andere
Mal in Parameterdarstellung annimmt (Art. 19).
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-s28}\textls[100]{a) Die Fläche ist durch eine Gleichung gegeben.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}3. Hier schliesst sich \textsc{Gauss} an \textsc{Lagrange} an. \textsc{Lagrange} hatte in den
\textit{Leçons sur le calcul des fonctions} (Ausgabe von 1806)\begingroup\GPbothways{orig-330}\footnote{Oeuvres de \textsc{Lagrange}, Bd. X, S.~435.}\endgroup{} die Differentialgleichung
der geodätischen Linien aus dem Variationsproblem
\[
\int\sqrt{1+\left(\frac{dy}{dx}\right)^2+\left(\frac{dz}{dx}\right)^2}\,dx=\text{Minimum}
\]
\Xleaf{orig}{en}{510}{V 53}
\ArithmeticHead{53}{R}{DIE DIFFERENTIALGLEICHUNG DER GEODÄTISCHEN LINIEN.}\nobreak{}mit der Nebenbedingung
\begin{equation*}\tag{1}
F(x,y,z)=0
\end{equation*}
in der Form erhalten
\[
R\frac{d}{dx}\left(\frac{dy}{ds}\right)-Q\frac{d}{dx}\left(\frac{dz}{ds}\right)=0,
\]
wo
\[
P=\frac{\partial F}{\partial x},\quad Q=\frac{\partial F}{\partial y},\quad R=\frac{\partial F}{\partial z},
\]
und daraus dann die Fundamentaleigenschaft der geodätischen Linien abgeleitet,
dass die Schmiegungsebene der Kurve auf der Tangentialebene der
Fläche senkrecht steht.

\textsc{Gauss} weicht hiervon nur darin ab, dass er die zulässigen Kurven in
Parameterdarstellung annimmt und daher das Längenintegral in der Form
ansetzt
\[
\int\sqrt{\left(\frac{dx}{dw}\right)^2+\left(\frac{dy}{dw}\right)^2+\left(\frac{dz}{dw}\right)^2}\,dw.
\]
Das hat den Vorteil, dass er die Differentialgleichung der geodätischen Linien
in der \textls[100]{symmetrischen} Form
\begin{equation*}\tag{2}
\frac{d^2x}{ds^2}:\frac{d^2y}{ds^2}:\frac{d^2z}{ds^2}=P:Q:R
\end{equation*}
erhält, die unmittelbar die charakteristische Eigenschaft der geodätischen Linien
ausdrückt.

Was die Strenge des Variationsschlusses anbetrifft, so geht \textsc{Gauss} nicht
über \textsc{Lagrange} hinaus. Aus dem Verschwinden der ersten Variation in der
Form
\[
\int\left(\delta x\,d\left(\frac{dx}{ds}\right)+\delta y\,d\left(\frac{dy}{ds}\right)+\delta z\,d\left(\frac{dz}{ds}\right)\right)=0
\]
schliesst er mit einem »constat«, das sich offenbar auf \textsc{Lagrange} bezieht,
\[
\delta x\,d\left(\frac{dx}{ds}\right)+\delta y\,d\left(\frac{dy}{ds}\right)+\delta z\,d\left(\frac{dz}{ds}\right)=0.
\]
Diese Gleichung führt dann mit der aus (1) folgenden Gleichung
\[
P\delta x+Q\delta y+R\delta z=0
\]
auf die Proportion (2).
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{511}{V 54}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{2}
\ArithmeticHead{54}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-s29}\textls[100]{b) Die Fläche ist in Parameterdarstellung gegeben.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}4. Bei der zweiten Herleitung der Differentialgleichung der geodätischen
Linien, die \textsc{Gauss} in Art. 19 gibt, wird die Fläche in Parameterdarstellung vorausgesetzt,
und es handelt sich um ein Variationsproblem vom einfachsten
Typus ohne Nebenbedingungen
\begin{equation*}\tag{4}
\int\sqrt{E\,dp^2+2F\,dp\,dq+G\,dq^2}=\text{Minimum.}
\end{equation*}

\textsc{Gauss} wählt $q$ als unabhängige Variable und erhält so die folgende Differentialgleichung
für $p$ als Funktion von $q$
\begin{equation*}\tag{5}
\frac{\partial E}{\partial p}\,dp^2+2\frac{\partial F}{\partial p}\,dp\,dq+\frac{\partial G}{\partial p}\,dq^2
=2\,ds\mathpunct{.}d\frac{E\,dp+F\,dq}{ds},
\end{equation*}
die er nach Ausführung der Differentiation und Einführung des Winkels $\theta$,
den die geodätische Linie mit der $p$-Richtung bildet, auf die Form bringt
\begin{equation*}\tag{6}
\sqrt{EG-F^2}\,d\theta=\tfrac12\frac{F}{E}\,dE+\tfrac12\frac{\partial E}{\partial q}\,dp
-\frac{\partial F}{\partial p}\,dp-\tfrac12\frac{\partial G}{\partial p}\,dq.
\end{equation*}

Ganz ohne Vorgänger ist \textsc{Gauss} allerdings auch hier nicht gewesen. Vielmehr
hatte \textsc{Euler}\begingroup\GPbothways{orig-331}\footnote{L. \textsc{Euler}, \textit{Methodus inveniendi lineas curvas maximi minimive proprietate gaudentes}, Lausanne
1744, S.~138.}\endgroup{} nicht nur bereits 1744 für den speziellen Fall, dass die
Fläche in der Form
\[
z=f(x,y)
\]
gegeben ist, die der Gleichung (5) entsprechende Differentialgleichung aus
dem Variationsproblem
\[
\int\sqrt{dx^2+dy^2+(T\,dx+V\,dy)^2}=\text{Minimum},
\]
wo
\[
dz=T\,dx+V\,dy
\]
gesetzt ist, abgeleitet, sondern er hatte überdies in einer späteren Arbeit\begingroup\GPbothways{orig-332}\footnote{L. \textsc{Euler}, \textit{Accuratior evolutio problematis de linea brevissima in superficie quacunque ducenda},
Nova Acta Acad. Petropol., Bd. 15 (1799—1802), 1806, S.~46 (vorgelegt am 25. Jan. 1779).}\endgroup{}
(1779) die Differentialgleichung auf die merkwürdige Form gebracht
\begin{equation*}\tag{7}
\frac{ds}{1+s^2}=\frac{dk}{(1+k^2)\sqrt{1+h^2}},
\end{equation*}
\Xleaf{orig}{en}{512}{V 55}
\ArithmeticHead{55}{R}{GEODÄTISCHE POLAR- UND PARALLELKOORDINATEN.}\nobreak{}wo
\[
k=\frac{V}{T},\quad h^2=T^2+V^2,\quad s\sqrt{1+h^2}=\frac{V\,dx-T\,dy}{T\,dx+V\,dy}.
\]

Nun hat schon M. \textsc{Cantor}\begingroup\GPbothways{orig-333}\footnote{M. \textsc{Cantor}, \textit{Vorlesungen über Geschichte der Mathematik}, Bd. 4, Leipzig 1908, S.~539. \textsc{Cantor}
schreibt $\operatorname{tg} w$ statt $\operatorname{cotg} w$.}\endgroup{} darauf aufmerksam gemacht, dass $s=\operatorname{cotg} w$
ist, wenn $w$ den Winkel der geodätischen Linie mit der durch den betrachteten
Punkt gehenden Kurve der Schar $z=\text{const.}$ bedeutet. Und in der Tat wird
die \textsc{Gauss}sche Formel (6) für den speziellen Fall einer Parameterdarstellung,
bei der $z=q$ ist, mit der \textsc{Euler}schen Formel (7) identisch.
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-s30}\textls[100]{B. Die Sätze über geodätische Polar- und Parallelkoordinaten.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}5. Die angeführten Stellen sind die einzigen, an denen \textsc{Gauss} selbst
unmittelbar die Variationsrechnung anwendet. Damit ist aber nur der allerkleinste
Teil der Beziehungen zwischen den \textit{Disquisitiones} und der Variationsrechnung
angegeben.

Denn da das Problem der geodätischen Linien in der Form (4) als spezieller
Fall in dem allgemeineren Variationsproblem enthalten ist, das Integral
\begin{equation*}\tag{8}
J=\int F(x,y,x',y')\,dt,
\end{equation*}
\[
x'=\frac{dx}{dt},\quad y'=\frac{dy}{dt},
\]
(wo die Funktion $F$ in Bezug auf die Variabeln $x',y'$ positiv-homogen von
der ersten Dimension ist), durch eine Kurve
\[
x=x(t),\quad y=y(t)
\]
zu einem Extremum zu machen, so lassen sich alle Sätze über geodätische
Linien in zwei Klassen einteilen:
\par\noindent\hspace*{\parindent}1) solche, die spezielle Fälle von entsprechenden allgemeinen Sätzen über
das genannte Variationsproblem sind, und
\par\noindent\hspace*{\parindent}2) solche, bei denen dies nicht der Fall ist.

Nun gehören eine Reihe von \textsc{Gauss}schen Sätzen über geodätische Linien
in die erste Kategorie, und diese haben dann befruchtend auf die Variationsrechnung
eingewirkt, insofern sie von späteren Autoren als spezielle Fälle von
\Xleaf{orig}{en}{513}{V 56}
\ArithmeticHead{56}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}allgemeinen Variationssätzen erkannt worden sind. Daran schliessen sich dann
weiter solche Sätze, die, ohne direkt Verallgemeinerungen von \textsc{Gauss}schen
Sätzen zu sein, als »verwandte« Sätze zu bezeichnen sind, insofern sie mit
jenen zusammen als spezielle Fälle unter ein und demselben allgemeineren
Variationssatz enthalten sind.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{513b}{V 56b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{5}
\ArithmeticHead{56}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-h12}\textls[100]{1) Der Transversalensatz.}\end{center}\nopagebreak[4]
\par\Needspace{5\baselineskip}\noindent\hspace*{\parindent}\Xplace{orig-V-s31}a) Der \textsc{Gauss}sche Satz für geodätische Linien.
\par\noindent\hspace*{\parindent}6. In erster Linie haben wir hier den \textsc{Gauss}schen Satz über geodätische
Polarkoordinaten (Art. 15) anzuführen: »Zieht man auf einer Fläche von demselben
Ausgangspunkt aus nach allen Richtungen geodätische Linien von
gleicher Länge, so schneidet die Verbindungskurve ihrer Endpunkte die sämtlichen
geodätischen Linien senkrecht«, und den analogen Satz über geodätische
Parallelkoordinaten (Art. 16): »Zieht man von den Punkten einer auf einer
Fläche gegebenen Kurve unter rechtem Winkel und nach derselben Seite hin
geodätische Linien von gleicher Länge, so schneidet die Verbindungskurve
ihrer Endpunkte die sämtlichen geodätischen Linien senkrecht«. Wie schon
\textsc{Gauss} bemerkt hat, kann man den ersten Satz als Spezialfall des zweiten
auffassen, indem man die gegebene Kurve auf einen Punkt (unendlich kleinen
Kreis) zusammenschrumpfen lässt.

\textsc{Gauss}’ Beweis\begingroup\GPbothways{orig-334}\footnote{Dieser Beweis findet sich bereits in dem ersten Entwurf zu den \textit{Disquisitiones} von Jahre 1825,
\textit{Neue allgemeine Untersuchungen über die krummen Flächen}, Art. 17, \textsc{Gauss}’ Werke, Bd. VIII, S.~437.}\endgroup{} der beiden Sätze kommt darauf hinaus, dass er auf der
Fläche geodätische Polar-, bezw. Parallelkoordinaten, $r,\varphi$ einführt und dann
zeigt, dass für ein solches System von krummlinigen Koordinaten die (sonst
von \textsc{Gauss} mit $F$ bezeichnete) Grösse
\begin{equation*}\tag{9}
S(r,\varphi)=\frac{\partial x}{\partial r}\frac{\partial x}{\partial\varphi}
+\frac{\partial y}{\partial r}\frac{\partial y}{\partial\varphi}
+\frac{\partial z}{\partial r}\frac{\partial z}{\partial\varphi}
\end{equation*}
verschwindet. Denn die partielle Ableitung
\[
\begin{aligned}
\frac{\partial S}{\partial r}={}&\frac{\partial^2x}{\partial r^2}\frac{\partial x}{\partial\varphi}
+\frac{\partial^2y}{\partial r^2}\frac{\partial y}{\partial\varphi}
+\frac{\partial^2z}{\partial r^2}\frac{\partial z}{\partial\varphi}\\
&+\frac12\frac{\partial}{\partial\varphi}\left(\left(\frac{\partial x}{\partial r}\right)^2+\left(\frac{\partial y}{\partial r}\right)^2+\left(\frac{\partial z}{\partial r}\right)^2\right)
\end{aligned}
\]
verschwindet, weil nach der geometrischen Bedeutung von $r$ als Bogenlänge
einer geodätischen Linie einerseits
\Xleaf{orig}{en}{514}{V 57}
\ArithmeticHead{57}{R}{DER TRANSVERSALENSATZ.}
\begin{equation*}\tag{10}
\left(\frac{\partial x}{\partial r}\right)^2+\left(\frac{\partial y}{\partial r}\right)^2+\left(\frac{\partial z}{\partial r}\right)^2=1
\end{equation*}
und andererseits auf Grund der Fundamentaleigenschaft (2) der geodätischen
Linien auch die erste Summe verschwindet. Daher ist
\begin{equation*}\tag{11}
S(r,\varphi)=S(0,\varphi),
\end{equation*}
und die letztere Grösse ist null, wie sich für den zweiten Satz aus der Konstruktion,
für den ersten aus dem oben angedeuteten Grenzübergang ergibt.
\par\par\Needspace{5\baselineskip}\noindent\hspace*{\parindent}\Xplace{orig-V-s32}b) Der \textsc{Kneser}sche Transversalensatz.
\par\noindent\hspace*{\parindent}7. Bei dem Versuch, diese Sätze auf das allgemeine Integral (8) auszudehnen,
kommt nun alles darauf an, was man als Verallgemeinerung des
senkrechten Schnittes einer geodätischen Linie durch eine schneidende Kurve
aufzufassen hat. \textsc{Kneser}\begingroup\GPbothways{orig-335}\footnote{A. \textsc{Kneser}, \textit{Lehrbuch der Variationsrechnung}, Braunschweig 1900, § 15.}\endgroup{} hat als solche den \textls[100]{transversalen} Schnitt der
Extremale durch eine schneidende Kurve erkannt und dementsprechend als
Verallgemeinerung des zweiten \textsc{Gauss}schen Satzes den \textls[100]{Transversalensatz}
erhalten: »Schneidet man auf den verschiedenen Extremalen einer Extremalenschar
von ihren Schnittpunkten mit einer Transversale $\mathfrak C_0$ aus in positiver
Richtung Bogen ab, die für das Integral $J$ denselben konstanten Wert liefern,
so ist die Verbindungskurve der Endpunkte dieser Bogen wieder eine Transversale
der Schar«, und einen entsprechenden Satz für den speziellen Fall,
wo die Ausgangskurve $\mathfrak C_0$ auf einen Punkt zusammenschrumpft. \textsc{Kneser} geht
beim Beweis dieses Satzes von der Betrachtung eines Extremalenfeldes aus
und leitet den Satz aus den weiter unten zu besprechenden \textsc{Hamilton}schen
Formeln (24) für die partiellen Ableitungen des Feldintegrals ab. Der Satz
ist jedoch von der Voraussetzung, dass die betrachtete Extremalenschar ein
Feld bildet, unabhängig und lässt sich ohne Benutzung der Formeln (24) durch
eine unmittelbare Verallgemeinerung der \textsc{Gauss}schen Schlussweise beweisen.

Es sei in der Tat eine Extremalenschar mit dem Parameter $v$ gegeben und
eine Kurve $\mathfrak C_0$, die jede Extremale der Schar in einem Punkt schneidet. Wenn
dann die Funktion $F$ entlang den Extremalen der Schar positiv ist, so kann
man auf der Extremale $v$ von ihrem Schnittpunkt $Q$ mit der Kurve $\mathfrak C_0$ aus
nach der positiven Seite hin einen Bogen $QP$ abgrenzen, für den das Integral
$J$ einen vorgeschriebenen positiven Wert $u$ annimmt. Die Koordinaten $x,y$
\Xleaf{orig}{en}{515}{V 58}
\ArithmeticHead{58}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}des Punktes $P$ sind dann eindeutige Funktionen von $u$ und $v$
\begin{equation*}\tag{12}
x=X(u,v),\quad y=Y(u,v),
\end{equation*}
und nach der Bedeutung von $u$ ist, der Gleichung (10) entsprechend,
\begin{equation*}\tag{13}
F(X,Y,X_u,Y_u)=1.
\end{equation*}

Jetzt bilde man den Ausdruck
\begin{equation*}\tag{14}
S(u,v)=F_{x'}(X,Y,X_u,Y_u)X_v+F_{y'}(X,Y,X_u,Y_u)Y_v,
\end{equation*}
dessen Verschwinden ausdrückt, dass die durch den Punkt $P$ gehende Kurve
$u=\text{const.}$ im Punkte $P$ die Extremale $QP$ transversal schneidet. Dann ist
\begin{equation*}\tag{15}
\frac{\partial S}{\partial u}=\frac{\partial F}{\partial v}
-\left[X_v\left(F_x-\frac{\partial}{\partial u}F_{x'}\right)+Y_v\left(F_y-\frac{\partial}{\partial u}F_{y'}\right)\right].
\end{equation*}
Da die Kurve $QP$ Extremale ist, ist dann
\begin{equation*}\tag{16}
\frac{\partial S}{\partial u}=\frac{\partial F}{\partial v},
\end{equation*}
also wegen (13): $\frac{\partial S}{\partial u}=0$ und daher
\begin{equation*}\tag{17}
S(u,v)=S(0,v).
\end{equation*}

Wenn nun insbesondere die Kurve $\mathfrak C_0$ eine Transversale der Extremalenschar
ist, so ist $S(0,v)=0$ und daher allgemein $S(u,v)=0$, womit der Satz
bewiesen ist.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{515b}{V 58b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{7}
\GaussNewcommand{\BolzaEqualAboveLess}{\mathrel{\vcenter{\offinterlineskip\hbox{$\scriptstyle=$}\kern-.15ex\hbox{$<$}}}}
\ArithmeticHead{58}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\par\Needspace{5\baselineskip}\noindent\hspace*{\parindent}\Xplace{orig-V-s33}c) Verwandte Sätze und weitere Verallgemeinerungen.
\par\noindent\hspace*{\parindent}8. An den \textsc{Kneser}schen Transversalensatz, der als eine unmittelbare Verallgemeinerung
des \textsc{Gauss}schen Satzes erscheint, schliessen sich als »verwandte«
Sätze in dem oben definierten Sinn der Satz über \textls[100]{Parallelflächen} an, der
sich auf das Extremum des Integrals
\begin{equation*}\tag{18}
\int\sqrt{x'^2+y'^2+z'^2}\,dt
\end{equation*}
bezieht, sowie der Satz von \textsc{Thomson} und \textsc{Tait}\begingroup\GPbothways{orig-336}\footnote{W. \textsc{Thomson} und P. G. \textsc{Tait}, \textit{Treatise on Natural Philosophy}, Oxford 1867. Bd. 1, S.~244;
deutsche Übersetzung von \textsc{Helmholtz} und \textsc{Wertheim} unter dem Titel: \textit{Handbuch der theoretischen Physik},
Bd. I, Teil I, Braunschweig 1871, S.~272.}\endgroup{} über Oberflächen gleicher
\Xleaf{orig}{en}{516}{V 59}
\ArithmeticHead{59}{R}{DER TRANSVERSALENSATZ.}\nobreak{}Wirkung und der Satz von \textsc{Malus}\begingroup\GPbothways{orig-337}\footnote{Zuerst von W. R. \textsc{Hamilton} ausgesprochen, \textit{Theory of systems of rays}, Transactions of the Royal
Irish Academy, Bd. 15 (1828), Einleitung Nr. 106. Vgl. auch H. \textsc{Weber}, \textit{Ueber den Satz von Malus für
krummlinige Lichtstrahlen}, Rendiconti del Circolo Matematico di Palermo, Bd. 29 (1910), S.~404.}\endgroup{} für krummlinige Lichtstrahlen in einem
Medium von stetig veränderlichem Brechungsindex, bei denen das vorige Integral
durch das etwas allgemeinere
\[
\int n(x,y,z)\sqrt{x'^2+y'^2+z'^2}\,dt
\]
ersetzt ist.

Diese Sätze sind mit dem \textsc{Gauss}schen Satz zusammen als Spezialfälle in
dem Transversalensatz für das Integral
\begin{equation*}\tag{19}
J=\int F(x_1,x_2,\ldots,x_n,x'_1,x'_2,\ldots,x'_n)\,dt\equiv\int F(x,x')\,dt
\end{equation*}
enthalten, wo wieder $F$ positiv-homogen von der ersten Dimension in
$x'_1,x'_2,\ldots,x'_n$ ist. Hier handelt es sich dann im allgemeinsten Fall um eine
$m$-parametrige Extremalenschar dieses Integrals $(1\BolzaEqualAboveLess m\BolzaEqualAboveLess n-1)$ mit Parametern
$v_1,v_2,\ldots,v_m$ und um eine $m$-dimensionale Mannigfaltigkeit
\[
\mathfrak C_0:x_k=\xi_k(v_1,v_2,\ldots,v_m),\qquad k=1,2,\ldots,n,
\]
welche die Extremalenschar transversal schneidet, d. h. für die im Schnittpunkt
mit der Extremale $v_1,v_2,\ldots,v_m$ die $m$ Gleichungen erfüllt sind
\[
\sum_{i=1}^n F_{x'_i}(x,x')\frac{\partial\xi_i}{\partial v_h}=0,\qquad h=1,2,\ldots,m.
\]
Dementsprechend treten jetzt an Stelle der einen Funktion $S(u,v)$ die $m$
Funktionen
\begin{equation*}\tag{20}
S_h(u,v_1,v_2,\ldots,v_m)=\sum_{i=1}^n F_{x'_i}(X,X')\frac{\partial X_i}{\partial v_h},\qquad h=1,2,\ldots,m,
\end{equation*}
wenn die gegebene Extremalenschar durch die Gleichungen
\[
x_k=X_k(u,v_1,v_2,\ldots,v_m),\qquad k=1,2,\ldots,n
\]
dargestellt ist und $u$ die analoge Bedeutung hat wie oben, sodass also:
\[
F(X,X')=1.
\]

Auch hier gilt dann die \textsc{Gauss}sche Fundamentalgleichung
\begin{equation*}\tag{21}
\frac{\partial S_h}{\partial u}=0,\qquad h=1,2,\ldots,m,
\end{equation*}
woraus der Transversalensatz genau so folgt wie im Fall $n=2$.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{517}{V 60}
\ArithmeticHead{60}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\hspace*{\parindent}Ein weiterer »verwandter« Satz ist der Satz von \textsc{Malus} und \textsc{Dupin}\begingroup\GPbothways{orig-338}\footnote{Über die Geschichte des Satzes vergleiche G. \textsc{Darboux}, \textit{Leçons sur la théorie générale des surfaces},
Bd. II (Paris 1889), S.~280. Die erste Arbeit von \textsc{Malus} stammt darnach aus dem Jahr 1808.}\endgroup{} über
reflektierte und gebrochene geradlinige Strahlensysteme mit dem Zusatz von
\textsc{Hamilton}\begingroup\GPbothways{orig-339}\footnote{loc. cit. 9), Art. 13.}\endgroup, dass für den Fall von Reflexionen die Länge $\Sigma\rho$ des polygonalen
Weges eines Lichtstrahls zwischen irgend zwei Orthogonalflächen konstant ist,
während für den Fall von Brechungen $\Sigma\rho$ durch $\Sigma n\rho$ zu ersetzen ist, wenn $n$
den Brechungsindex des betreffenden Mediums bedeutet.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{517b}{V 60b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{11}
\ArithmeticHead{60}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-s34}\textls[100]{2) Beziehungen zum Unabhängigkeitssatz.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}9. Noch tiefer in den eigentlichen Kern der modernen Variationsrechnung
führen uns die \textsc{Gauss}schen Untersuchungen von Art. 21 und 22.

Ist ein Extremalenfeld für das Integral
\begin{equation*}\tag{8}
J=\int F(x,y,x',y')\,dt
\end{equation*}
gegeben und eine Transversale $\mathfrak C_0$ desselben, bezeichnen ferner $p(x,y),q(x,y)$
die Richtungskosinus der durch den Punkt $x,y$ gehenden Extremale des Feldes
im Punkt $x,y$ und $V(x,y)$ das \textls[100]{Feldintegral}\begingroup\GPbothways{orig-340}\footnote{d. h. den Wert des Integrals $J$ genommen entlang der durch den Punkt $x,y$ gehenden Feldextremale
von ihrem Schnittpunkt mit der Kurve $\mathfrak C_0$ aus bis zum Punkt $x,y$.}\endgroup{} bezogen auf die Ausgangskurve
$\mathfrak C_0$, so gelten für die partiellen Ableitungen der Funktion $V$ die »\textsc{Hamilton}schen Formeln«\begingroup\GPbothways{orig-341}\footnote{Als Spezialfall in den allgemeineren \textsc{Hamilton}schen Formeln (35) enthalten, siehe \textsc{Hamilton},
loc. cit. 9), First supplement, Bd. 16, Art. 3; vgl. auch \textsc{Kneser}, \textit{Lehrbuch} (1900), §§ 15, 19.}\endgroup
\begin{equation*}\tag{24}
\frac{\partial V}{\partial x}=F_{x'}(x,y,p,q),\quad\frac{\partial V}{\partial y}=F_{y'}(x,y,p,q),
\end{equation*}
woraus sich einerseits die Integrabilitätsbedingung
\begin{equation*}\tag{25}
\frac{\partial F_{x'}(x,y,p,q)}{\partial y}=\frac{\partial F_{y'}(x,y,p,q)}{\partial x},
\end{equation*}
andererseits durch Elimination von $p,q$ die »\textsc{Jacobi-Hamilton}sche partielle
Differentialgleichung«
\begin{equation*}\tag{26}
\Phi\left(x,y,\frac{\partial V}{\partial x},\frac{\partial V}{\partial y}\right)=0
\end{equation*}
für die Funktion $V$ ergibt. Von hier aus gelangt man dann unmittelbar zum
\Xleaf{orig}{en}{518}{V 61}\ArithmeticHead{61}{R}{BEZIEHUNGEN ZUM UNABHÄNGIGKEITSSATZ.}\nobreak{}Hinlänglichkeitsbeweis für ein Extremum des Integrals $J$, sei es mittels der
\textsc{Weierstrass}schen Konstruktion, sei es mittels des \textsc{Hilbert}schen invarianten
Integrals
\begin{equation*}\tag{27}
J^*=\int[F_{x'}(x,y,p,q)\,dx+F_{y'}(x,y,p,q)\,dy].
\end{equation*}

Die ersten Keime dieser Theorie finden sich bereits bei \textsc{Gauss} (Art. 22)
sowie in der schon oben genannten, fast gleichzeitig mit den \textit{Disquisitiones}
erschienenen Arbeit von \textsc{Hamilton}.
\par\par\Needspace{5\baselineskip}\noindent\hspace*{\parindent}\Xplace{orig-V-s35}a) Die \textsc{Gauss}schen Formeln.
\par\noindent\hspace*{\parindent}10. \textsc{Gauss} beweist in Art. 22 auf Grund seiner allgemeinen Resultate
über den Übergang von einem System krummliniger Koordinaten $p,q$ zu einem
zweiten System $p',q'$ für den speziellen Fall der geodätischen Parallelkoordinaten
$r,\varphi$ die Formeln
\begin{equation*}\tag{28}
\frac{\partial r}{\partial p}=\sqrt E\cos(\omega-\psi),\quad\frac{\partial r}{\partial q}=\sqrt G\cos\psi,
\end{equation*}
\begin{equation*}\tag{29}
E\left(\frac{\partial r}{\partial q}\right)^2-2F\frac{\partial r}{\partial p}\frac{\partial r}{\partial q}+G\left(\frac{\partial r}{\partial p}\right)^2=EG-F^2.
\end{equation*}

Dabei ist $r$ der senkrechte geodätische Abstand von einer festen Ausgangskurve
$\mathfrak C_0$, also mit dem Feldintegral für das geodätische Integral (4) identisch;
$\psi$ ist der Winkel, welchen die durch den Punkt $p,q$ gehende geodätische
Linie der zu $\mathfrak C_0$ orthogonalen Schar im Punkte $p,q$ mit der $q$-Richtung bildet,
während $\omega$ den Winkel zwischen der $p$-Richtung und der $q$-Richtung im Punkt
$p,q$ bedeutet. Daraus geht hervor, dass die \textsc{Gauss}sche Formel (29) mit der
\textsc{Jacobi-Hamilton}schen partiellen Differentialgleichung (26) für das Integral (4)
identisch ist, wie schon F. \textsc{Minding} erkannt hat\begingroup\GaussNewcommand{\thefootnote}{13a)}\begingroup\GPbothways{orig-342}\footnote{F. \textsc{Minding}, \textit{De formae, in quam geometra britannicus Hamilton integralia mechanices analyticae
redegit, origine genuina}, Dorpat 1864, wieder abgedruckt Mathematische Annalen, Bd. 55 (1902),
S.~119—135; vgl. insbesondere S.~122 und S.~131.}\endgroup\endgroup, während die Formeln (28)
die \textsc{Hamilton}schen Formeln (24) in unentwickelter Form darstellen. Um die
vollständige Übereinstimmung zwischen beiden herzustellen, braucht man nur
mit Hilfe der von \textsc{Gauss} in Art. 17 gegebenen Formeln in (28) die trigonometrischen
Funktionen von $\omega$ und $\psi$ durch die drei Fundamentalgrössen $E,F,G$
und die Differentiale $dp,dq$ entlang der geodätischen Linie durch den Punkt
$p,q$ auszudrücken. Man erhält so in Übereinstimmung mit (24)
\begin{equation*}\tag{30}
\frac{\partial r}{\partial p}=\frac{E\,dp+F\,dq}{ds},\quad\frac{\partial r}{\partial q}=\frac{F\,dp+G\,dq}{ds}.
\end{equation*}
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{519}{V 62}
\ArithmeticHead{62}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\hspace*{\parindent}Explizite findet sich diese Formel (30) übrigens bei \textsc{Gauss} nicht.

Bei der ganzen Untersuchung ist stillschweigend vorausgesetzt, dass man
sich auf ein solches Stück der Fläche beschränkt, dass durch jeden Punkt
dieses Stücks nur eine geodätische Linie senkrecht zur Ausgangskurve $\mathfrak C_0$ gezogen
werden kann, sodass also die betrachtete Schar von geodätischen Linien
ein Feld bildet.
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{519b}{V 62b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{13}
\ArithmeticHead{62}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\par\Needspace{5\baselineskip}\noindent\hspace*{\parindent}\Xplace{orig-V-s36}b) Die Untersuchungen von \textsc{Beltrami} und \textsc{Hilbert}.
\par\noindent\hspace*{\parindent}11. Die Formeln (30) wurden explizite zuerst von \textsc{Beltrami}\begingroup\GPbothways{orig-343}\footnote{E. \textsc{Beltrami}, \textit{Sulla teoria delle linee geodetiche}, Rendiconti del Reale Istituto Lombardo (II),
Bd. I (1868), S.~708; auch Opere matematiche, Bd. I, S.~366.}\endgroup{} in einer
Arbeit aus dem Jahr 1868 angegeben und zusammen mit der partiellen Differentialgleichung
(29) als spezielle Fälle allgemeiner Variationssätze erkannt
und aus letzteren abgeleitet. \textsc{Beltrami} beweist\begingroup\GPbothways{orig-344}\footnote{\textsc{Beltrami} und ebenso später \textsc{Hilbert} nehmen das Integral $J$ nicht in der Parameterform (8)
an, sondern mit $x$ als unabhängiger Variabeln
\[
J=\int f(x,y,y')\,dx,\quad y'=\frac{dy}{dx},
\]
wo dann in den Formeln (24) bis (27) die Funktionen $F_{x'},F_{y'}$ bezw. durch
\[
f(x,y,p)-pf_{y'}(x,y,p),\quad f_{y'}(x,y,p)
\]
zu ersetzen sind, wobei nunmehr $p$ die Gefällfunktion des Feldes bedeutet.}\endgroup{} zuerst die partielle Differentialgleichung
(25) und schliesst daraus auf die Existenz einer Funktion
$V(x,y)$, für welche die Gleichungen (24) und die partielle Differentialgleichung
(26) bestehen. Diese Funktion $V$ schreibt er in der Form des Linienintegrals
(27); ihre geometrische Bedeutung als Feldintegral bleibt ihm jedoch für den
allgemeinen Fall verborgen, da ihm der Begriff der Transversale noch fehlt.
Diese allgemeinen Resultate wendet er dann auf den Fall der geodätischen
Linien an. Er erhält so die Gleichungen (29) und (30) und zeigt nun für
diesen speziellen Fall, dass hier die der Funktion $V$ entsprechende Funktion
die Bedeutung des senkrechten geodätischen Abstandes von einer orthogonalen
Trajektorie der betrachteten Schar von geodätischen Linien besitzt.

Diese Arbeit von \textsc{Beltrami} scheint von Seiten der Variationsrechnung
gänzlich unbeachtet geblieben zu sein. Erst mehr als dreissig Jahre später
hat \textsc{Hilbert}\begingroup\GPbothways{orig-345}\footnote{D. \textsc{Hilbert}, \textit{Mathematische Probleme}, Göttinger Nachrichten 1900, S.~292 und Archiv der Mathematik
und Physik (3), Bd. 1 (1901), S.~231—236.}\endgroup{} dieselben Resultate aufs neue entdeckt und darauf seinen
\Xleaf{orig}{en}{520}{V 63}
\ArithmeticHead{63}{R}{BEZIEHUNGEN ZUM UNABHÄNGIGKEITSSATZ.}\nobreak{}bekannten Hinlänglichkeitsbeweis für ein Extremum des Integrals $J$ gegründet.
Aus der Darstellung von \textsc{Beltrami} geht nicht unzweideutig hervor, ob er den
Anstoss zu seiner Untersuchung von \textsc{Gauss} erhalten hat; doch darf man dies
wohl als wahrscheinlich annehmen, und in diesem Fall würde sich nicht nur
ein innerer logischer, sondern auch ein äusserer historischer Zusammenhang
zwischen den \textsc{Gauss}schen Untersuchungen und den Fundamentalsätzen der
modernen Variationsrechnung ergeben.
\par\par\Needspace{5\baselineskip}\noindent\hspace*{\parindent}\Xplace{orig-V-s37}c) Verwandte Untersuchungen von \textsc{Hamilton} und weitere Verallgemeinerungen.
\par\noindent\hspace*{\parindent}12. Mit den hier besprochenen Sätzen »verwandt« sind Untersuchungen
über \textls[100]{Strahlensysteme}, die \textsc{Hamilton}\begingroup\GPbothways{orig-346}\footnote{W. R. \textsc{Hamilton}, loc. cit. 9), Art. 8, 9, 19, 20.}\endgroup{} fast gleichzeitig mit den \textsc{Gauss}schen
\textit{Disquisitiones} veröffentlicht hat, und die sich auf das spezielle Variationsproblem
\[
\int\sqrt{x'^2+y'^2+z'^2}\,dt=\text{Minimum}
\]
beziehen. Eine gegenseitige Beeinflussung zwischen \textsc{Gauss} und \textsc{Hamilton} ist
dabei ausgeschlossen, da die Arbeit von \textsc{Hamilton} vom 3. Dezember 1824, die
\textsc{Gauss}sche vom 8. Oktober 1827 datiert ist und beide Arbeiten im Laufe des
Jahres 1828 erschienen sind.

\textsc{Hamilton} betrachtet ein Strahlensystem, von dem stillschweigend vorausgesetzt
wird, dass es ein Feld bildet, und bezeichnet mit $\alpha(x,y,z),\beta(x,y,z)$,
$\gamma(x,y,z)$ die Richtungskosinus des Feldes, d. h. die Richtungskosinus des durch
den Punkt $x,y,z$ gehenden Strahls. Er beweist dann den Fundamentalsatz:
»Soll das betrachtete Strahlensystem ein \textls[100]{Normalensystem} bilden, so muss
der Differentialausdruck $\alpha(x,y,z)\,dx+\beta(x,y,z)\,dy+\gamma(x,y,z)\,dz$ das vollständige
Differential einer Funktion $V(x,y,z)$ sein, die \textsc{Hamilton} die \textls[100]{charakteristische Funktion} des Normalensystems nennt, sodass also
\begin{equation*}\tag{31}
\alpha=\frac{\partial V}{\partial x},\quad\beta=\frac{\partial V}{\partial y},\quad\gamma=\frac{\partial V}{\partial z}.
\end{equation*}

Ist diese Bedingung erfüllt, so schneiden die Flächen $V=\text{const.}$ die
Strahlen des Systems senkrecht. Die Funktion $V$ ist nichts anderes als der
senkrechte Abstand $\rho$ des Punktes $x,y,z$ von der Fläche $V=0$ dieser Schar.
Endlich genügt die Funktion $V$ der partiellen Differentialgleichung
\Xleaf{orig}{en}{521}{V 64}
\ArithmeticHead{64}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\begin{equation*}\tag{32}
\left(\frac{\partial V}{\partial x}\right)^2+\left(\frac{\partial V}{\partial y}\right)^2+\left(\frac{\partial V}{\partial z}\right)^2=1.
\end{equation*}
Weiter beweist \textsc{Hamilton} folgende partielle Differentialgleichungen für die
Funktionen $\alpha,\beta,\gamma$
\begin{equation*}\tag{33}
\left\{\begin{array}{@{}r@{}l@{}l@{}l@{}}
&\beta\left(\frac{\partial\alpha}{\partial y}-\frac{\partial\beta}{\partial x}\right)&+\gamma\left(\frac{\partial\alpha}{\partial z}-\frac{\partial\gamma}{\partial x}\right)&=0,\\[1.1ex]
\alpha\left(\frac{\partial\beta}{\partial x}-\frac{\partial\alpha}{\partial y}\right)&&+\gamma\left(\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}\right)&=0,\\[1.1ex]
\alpha\left(\frac{\partial\gamma}{\partial x}-\frac{\partial\alpha}{\partial z}\right)&+\beta\left(\frac{\partial\gamma}{\partial y}-\frac{\partial\beta}{\partial z}\right)&&=0,
\end{array}\right.
\end{equation*}
aus denen sich ein zweiter Beweis des Fundamentalsatzes ergibt.

In den späteren Teilen seiner grossen Arbeit über Strahlensysteme hat
\textsc{Hamilton}\begingroup\GPbothways{orig-347}\footnote{loc. cit. 9), First supplement, Bd. 16, Part I (1830); Second supplement, Bd. 16, Part II (1831,
datiert 1830); Third supplement, Bd. 17 (1837, datiert 1832).}\endgroup{} seine Untersuchungen auf den weit allgemeineren Fall des Extremums
des Integrals
\[
\int n\left(x,y,z,\frac{dx}{ds},\frac{dy}{ds},\frac{dz}{ds}\right)\,ds
\]
ausgedehnt\begingroup\GPbothways{orig-348}\footnote{Hierauf macht G. \textsc{Prange} aufmerksam in seiner Habilitationsrede, W. R. \textsc{Hamilton}s \textit{Bedeutung
für die geometrische Optik}, Jahresbericht der Deutschen Mathematikervereinigung, Bd. 30 (1921), S.~72.
Vgl. dazu auch die Arbeit von G. \textsc{Prange}, \textit{W. R. Hamiltons Arbeiten zur Optik und Mechanik. Ihre
Bedeutung und ihr Einfluss auf die Entwicklung dieser Wissenschaften}, die demnächst in den Acta der
Leopoldinisch-Carolinischen Akademie der Naturforscher erscheinen wird.}\endgroup, d. h. des Integrals (19) für $n=3$.
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{521b}{V 64b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{19}
\ArithmeticHead{64}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\hspace*{\parindent}13. Diese Sätze von \textsc{Hamilton} sind mit den oben angeführten Sätzen
von \textsc{Gauss}, \textsc{Beltrami}, \textsc{Hilbert} und \textsc{Kneser} zusammen als Spezialfälle in den
folgenden allgemeinen Sätzen\begingroup\GPbothways{orig-349}\footnote{Für $n=3$ bereits bei \textsc{Hamilton}, loc. cit. 18); wegen der Verallgemeinerung der Theorie auf das
\textsc{Lagrange}sche Problem vgl.: A. \textsc{Mayer}, \textit{Ueber den Hilbertschen Unabhängigkeitssatz in der Theorie der
Maxima und Minima der einfachen Integrale}, Leipziger Berichte, Bd. 55 (1903), S.~131—145 und Bd. 57
(1905), S.~49—67, 313—314; D. \textsc{Hilbert}, \textit{Zur Variationsrechnung}, Göttinger Nachrichten 1905, S.~159—180;
H. \textsc{Hahn}, \textit{Ueber den Zusammenhang zwischen den Theorien der zweiten Variation und der Weierstrassschen
Theorie der Variationsrechnung}, Rendiconti del Circolo Matematico di Palermo, Bd. 29 (1910), S.~49—78;
O. \textsc{Bolza}, \textit{Ueber den Hilbertschen Unabhängigkeitssatz beim Lagrangeschen Variationsproblem}, Rendiconti
del Circolo Matematico di Palermo, Bd. 31 (1911), S.~257—272; J. \textsc{Radon}, \textit{Zur Theorie der Mayerschen
Felder beim Lagrangeschen Variationsproblem}, Wiener Berichte, Bd. 120 (1911), S.~1337—1360. Vergl. auch
die Darstellung im ersten Teil der Dissertation von G. \textsc{Prange}, \textit{Die Hamilton-Jacobische Theorie für Doppelintegrale
(mit einer Uebersicht der Theorie für einfache Integrale)}, Göttingen 1915.}\endgroup{} über die Extremalen des Integrals
\Xleaf{orig}{en}{522}{V 65}
\ArithmeticHead{65}{R}{BEZIEHUNGEN ZUM UNABHÄNGIGKEITSSATZ.}
\begin{equation*}\tag{19}
\int F(x_1,x_2,\ldots,x_n,x'_1,x'_2,\ldots,x'_n)\,dt\equiv\int F(x,x')\,dt
\end{equation*}
enthalten: Damit eine $(n-1)$-parametrige Extremalenschar des Integrals (19),
die ein Feld bildet, eine Transversalhyperfläche besitzt, muss der Differentialausdruck
\begin{equation*}\tag{34}
\sum_{i=1}^n F_{x'_i}(x,p)\,dx_i,
\end{equation*}
in dem $p_1,p_2,\ldots,p_n$ die »Richtungskosinus« der durch den Punkt $x_1,x_2,\ldots,x_n$
gehenden Feldextremale sind, das vollständige Differential einer Funktion
$V(x_1,x_2,\ldots,x_n)$ sein, sodass also
\begin{equation*}\tag{35}
F_{x'_k}(x,p)=\frac{\partial V}{\partial x_k},\qquad k=1,2,\ldots,n.
\end{equation*}

Ist diese Bedingung erfüllt, in welchem Fall das Feld ein \textsc{Mayer}sches genannt
wird, so schneiden die sämtlichen Hyperflächen $V(x_1,x_2,\ldots,x_n)=\text{const.}$
die Extremalenschar transversal. Die Funktion $V$ ist mit dem Feldintegral
gerechnet von der Hyperfläche $V=0$ identisch. Die Richtungskosinus des
Feldes $p_1,p_2,\ldots,p_n$ genügen den die Gleichungen (25) und (33) als Spezialfälle
enthaltenden partiellen Differentialgleichungen
\begin{equation*}\tag{36}
\sum_{i=1}^n p_i\left(\frac{\partial F_{x'_k}(x,p)}{\partial x_i}-\frac{\partial F_{x'_i}(x,p)}{\partial x_k}\right)=0.
\end{equation*}

Die den partiellen Differentialgleichungen (26), (29), (32) entsprechende
partielle Differentialgleichung ergibt sich durch Elimination von $p_1,p_2,\ldots,p_n$
aus den $n$ Gleichungen (35) zusammen mit der Relation: $p_1^2+p_2^2+\cdots+p_n^2=1$.

Die angeführten Sätze sind als Spezialfälle in entsprechenden allgemeineren
über das sogenannte \textsc{Lagrange}sche Problem enthalten, auf das sich die in
Fussnote 20) zitierten Arbeiten beziehen. Eine noch weitergehende Verallgemeinerung
auf das sogenannte \textsc{Mayer}sche Problem hat neuerdings \textsc{Kneser}\begingroup\GaussNewcommand{\thefootnote}{20a)}\begingroup\GPbothways{orig-350}\footnote{A. \textsc{Kneser}, \textit{Beiträge zur Theorie der Variationsrechnung: Die Methode von Weierstrass im
Zusammenhang mit der Jacobi-Hamiltonschen und einer Integrationstheorie von Cauchy}, Archiv der Mathematik
und Physik (3), Bd. 24 (1915), S.~26—57. Nach G. \textsc{Prange} (Habilitationsrede, loc. cit. 19), S.~72)
hat sogar schon \textsc{Hamilton} seine allgemeine Methode auf ein \textsc{Mayer}sches Variationsproblem angewandt in
der Arbeit \textit{Calculus of principal relations}, Reports of the British Association for the advanc. of science 5
(1836, pt. 2), S.~41—44.}\endgroup\endgroup\ gegeben.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup
\emergencystretch=4em\relax\NoSourceHead\Xleaf{orig}{en}{523}{V 66}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{20}
\GaussNewcommand{\BolzaEqualAboveLess}{\mathrel{\vcenter{\offinterlineskip\hbox{$\scriptstyle=$}\kern-.15ex\hbox{$<$}}}}
\ArithmeticHead{66}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-s38}\textls[100]{3) Der \textsc{Darboux-Kneser}sche Hinlänglichkeitsbeweis.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}14. Einen weiteren wichtigen Anstoss hat die Variationsrechnung von
der \textsc{Gauss}schen Normalform für das Linienelement (Art. 19, 22) bei Zugrundelegung
von geodätischen Polar- oder Parallelkoordinaten erhalten. Auf diese
Normalform hat nämlich \textsc{Darboux}\begingroup\GPbothways{orig-351}\footnote{G. \textsc{Darboux}, \textit{Leçons sur la théorie générale des surfaces}, Bd. 2, (Paris 1889), Nr. 521. Der Grundgedanke
der Methode findet sich übrigens schon bei F. \textsc{Minding} (1864) in der in Fussnote 13a) zitierten
Arbeit; vgl. darüber Fussnote 23b).}\endgroup{} einen einfachen Hinlänglichkeitsbeweis
für die geodätische Linie als kürzeste Linie zwischen zwei Punkten auf einer
Fläche gegründet: Ist $AB$ ein Bogen einer geodätischen Linie von der Länge
$r_1$, so mache man den Punkt $A$ zum Anfangspunkt eines Systems geodätischer
Polarkoordinaten $r,\varphi$. Zieht man dann auf der Fläche von $A$ nach $B$ irgend
eine zweite Kurve, so ist deren Länge nach \textsc{Gauss} gegeben durch das Integral
\[
\int_0^{r_1}\sqrt{dr^2+m^2d\varphi^2}
\]
und dieses Integral ist sicher grösser als die Länge
\[
r_1=\int_0^{r_1}dr
\]
des geodätischen Bogens $AB$. Der Beweis setzt voraus, dass die zu vergleichenden
Kurven im Innern eines Bereichs liegen, in dem keine zwei der
von $A$ ausgehenden geodätischen Linien sich zum zweiten Mal schneiden,
eine Voraussetzung, die mit der \textsc{Jacobi}schen Bedingung äquivalent ist. Denselben
Schluss hat \textsc{Darboux}\begingroup\GPbothways{orig-352}\footnote{G. \textsc{Darboux}, loc. cit. 21), Nr. 545.}\endgroup{} auch noch auf das Aktionsintegral
\[
\int\sqrt{2(U+h)}\,ds
\]
für die ebene Bewegung eines materiellen Punktes angewandt.
\par\noindent\hspace*{\parindent}15. Diesen \textsc{Darboux}schen Gedanken hat dann später \textsc{Kneser}\begingroup\GPbothways{orig-353}\footnote{\textsc{Kneser}, \textit{Lehrbuch}, § 16.}\endgroup{} zu einem
Hinlänglichkeitsbeweis für das Extremum des allgemeinen Integrals
\begin{equation*}\tag{8}
J=\int F(x,y,x',y')\,dt
\end{equation*}
weiter entwickelt und zwar nicht nur für den Fall fester Endpunkte, sondern
\Xleaf{orig}{en}{524}{V 67}
\ArithmeticHead{67}{R}{DER HINLÄNGLICHKEITSBEWEIS.}\nobreak{}auch für den Fall, wo einer der beiden Endpunkte fest, der andere auf einer
gegebenen Kurve beweglich ist. \textsc{Kneser} führt dazu in das Integral $J$ statt
der rechtwinkligen Koordinaten $x,y$ krummlinige Koordinaten $u,v$ ein durch
eine Transformation
\begin{equation*}\tag{12}
x=X(u,v),\quad y=Y(u,v),
\end{equation*}
bei der die Kurven $v=\text{const.}$ eine ein Feld bildende Extremalenschar des
Integrals $J$ sind, die Kurven $u=\text{const.}$ dagegen die Transversalen dieser
Schar. Dadurch geht das Integral $J$ in ein neues Integral
\[
J'=\int G(u,v,u',v')\,dt
\]
von demselben Typus über, wobei wegen des speziellen Charakters der Transformation
(12) die Funktion $G$ — entsprechend den Relationen $E=1$, $F=0$
im Fall der geodätischen Linien — den folgenden Relationen genügt
\begin{equation*}\tag{38}
G(u,v,u',0)=u',\quad G_{v'}(u,v,u',0)=0.
\end{equation*}

Betrachtet man jetzt in der $x,y$-Ebene einen Extremalenbogen $AB$, definiert
durch $u_0\BolzaEqualAboveLess u\BolzaEqualAboveLess u_1$, $v=v_0$, und eine beliebige zweite Kurve $CB$, die
von irgend einem Punkte $C$ der durch den Punkt $A$ gehenden Transversale
$u=u_0$ nach demselben Endpunkt $B$ führt und ganz im Felde verläuft, und
sind $A'B'$, bezw. $C'B'$ die Bilder der beiden Kurven in der $u,v$-Ebene, so
ist der Zuwachs $\Delta J$, den das Integral $J$ beim Übergang von $AB$ zu $CB$ erfährt,
gleich dem Zuwachs $\Delta J'$, den das Integral $J'$ beim Übergang von $A'B'$
zu $C'B'$ erfährt. Nun ist aber
\[
\Delta J'=\int_{t_0}^{t_1}G(u,v,u',v')\,dt-(u_1-u_0),
\]
das Integral genommen entlang der Kurve $C'B'$, und da wegen der Lage der
Endpunkte des Bogens $CB$: $u(t_0)=u_0$, $u(t_1)=u_1$ ist, kann man schreiben
\[
u_1-u_0=\int_{t_0}^{t_1}u'\,dt
\]
und so die totale Variation $\Delta J'$ in ein über die Kurve $C'B'$ genommenes
Integral verwandeln
\begin{equation*}\tag{39}
\Delta J'=\int_{t_0}^{t_1}[G(u,v,u',v')-u']\,dt.
\end{equation*}
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{525}{V 68}
\ArithmeticHead{68}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\hspace*{\parindent}Aus den Eigenschaften (38) der Funktion $G$ lassen sich nun aber Schlüsse
auf das Vorzeichen des Integranden ziehen, die zu hinreichenden Bedingungen
für ein Extremum des Integrals $J'$ und damit zugleich des Integrals $J$ führen.
Übrigens folgt aus den Relationen (38) zugleich, dass die Gleichung (39) nichts
anderes ist als der \textsc{Weierstrass}sche Ausdruck der vollständigen Variation durch
die $E$-Funktion, angewandt auf das Integral $J'$.

Neuerdings hat \textsc{Kneser} seine hier kurz skizzierte Verallgemeinerung der
\textsc{Gauss}schen Theorie der geodätischen Linien auf das sogenannte \textsc{Mayer}sche
Problem ausgedehnt\begingroup\GaussNewcommand{\thefootnote}{23a)}\begingroup\GPbothways{orig-354}\footnote{\textit{Die Gausssche Theorie der geodätischen Linie übertragen auf das Mayersche Problem der
Variationsrechnung}, Journal für r. u. a. Math., Bd. 146 (1915), S.~116.}\endgroup\endgroup. Da in dieser Arbeit eine unmittelbare und starke
Einwirkung von \textsc{Gauss} vorliegt, so mag hier noch kurz darüber berichtet
werden, jedoch unter Beschränkung auf den einfachsten Fall des \textsc{Mayer}schen
Problems mit zwei unbekannten Funktionen $y,z$ von $x$, zwischen denen eine
Differentialgleichung besteht. Die Anfangswerte $x_0,y_0,z_0$ sind gegeben, ebenso
die Endwerte $x_1,y_1$; der Endwert $z_1$ soll zu einem Extremum gemacht werden.

Indem $x,y,z$ als Funktionen eines Parameters $t$ gedacht werden, wird
die gegebene Differentialgleichung in der Form angenommen
\[
z'=F(x,y,z,x',y'),
\]
wobei $F$ homogen von der ersten Dimension in $x',y'$ ist.

\textsc{Kneser} betrachtet nun eine einparametrige Extremalenschar
\begin{equation*}\tag{$12'$}
x=X(t,a),\quad y=Y(t,a),\quad z=Z(t,a),
\end{equation*}
und bildet, der \textsc{Gaus}schen Funktion $S$ entsprechend, den Ausdruck
\begin{equation*}\tag{$14'$}
S(t,a)=\Omega_{x'}X_a+\Omega_{y'}Y_a+\Omega_{z'}Z_a,
\end{equation*}
wobei
\[
\Omega=\lambda\bigl(z'-F(x,y,z,x',y')\bigr)
\]
und die Argumente der Ableitungen von $\Omega$ sich auf die Extremalenschar $(12')$
beziehen. Er beweist dann, der Gleichung (15) entsprechend, die Gleichung
\begin{equation*}\tag{$15'$}
\frac{\partial S}{\partial t}=0
\end{equation*}
und daraus den Satz: Wenn die Extremalenschar $(12')$ von einer Kurve
\Xleaf{orig}{en}{526}{V 69}
\ArithmeticHead{69}{R}{DER HINLÄNGLICHKEITSBEWEIS.}\nobreak{}transversal geschnitten wird, so wird sie von jeder sie überhaupt schneidenden
Kurve transversal geschnitten. Dabei ist »transversal« so zu verstehen, dass
eine Kurve
\[
x=X(\tau(a),a)\equiv\tilde x(a),\quad y=Y(\tau(a),a)\equiv\tilde y(a),\quad Z(\tau(a),a)\equiv\tilde z(a)
\]
die Extremalenschar $(12')$ transversal schneidet, wenn
\[
\left.\Omega_{x'}\tilde x_a+\Omega_{y'}\tilde y_a+\Omega_{z'}\tilde z_a\right|^{t=\tau(a)}=0.
\]

Den \textsc{Gauss}schen geodätischen Parallelkoordinaten entsprechend führt nun
\textsc{Kneser} auf folgende Weise in der $x,y$-Ebene krummlinige Koordinaten $u,v$
ein: Er nimmt in der $x,y$-Ebene eine beliebige Kurve $\mathfrak K$ an und errichtet in
ihren Punkten Senkrechte $z=z_0$, deren Endpunkte eine Raumkurve $\mathfrak K'$ bilden.
Dann kann man stets eine einparametrige Extremalenschar $(12')$ bestimmen,
die von dieser Raumkurve transversal geschnitten wird. Alsdann schneiden
nach dem obigen Satz die sämtlichen Schnittkurven der Ebenenschar $z=\text{const.}$
mit der Extremalenschar die letztere ebenfalls transversal. Die Projektionen
einerseits der Extremalen, andererseits dieser Schnittkurven auf die $x,y$-Ebene
liefern dann das die krummlinigen Koordinaten $u,v$ bestimmende Kurvensystem
$u=\text{const.}$, $v=\text{const.}$ in der $x,y$-Ebene.

Nach Einführung von $u,v$ an Stelle von $x,y$ nimmt die Differentialgleichung
für $z$ die Form an:
\[
z'=G(u,v,z,u'\mathpunct{.}v'),
\]
wobei $G$ wieder homogen von der ersten Dimension in $u',v'$ ist und, den
Gleichungen (38) entsprechend, die beiden charakteristischen Eigenschaften
besitzt
\begin{equation*}\tag{$38'$}
G(u,v,u,1,0)=1,\quad G_{v'}(u,v,u,1,0)=0,
\end{equation*}
aus denen dann \textsc{Kneser} für die vollständige Variation des Endwertes $z_1$, der
Gleichung (39) entsprechend, einen Ausdruck herleitet, aus dem auf das Vorzeichen
dieser vollständigen Variation geschlossen werden kann, und zwar
nicht nur für den Fall gegebener Anfangswerte $x_0,y_0,z_0$, sondern auch für
den Fall, wo der Punkt $x_0,y_0$ sich frei auf der Kurve $\mathfrak K$ bewegen kann.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{527}{V 70}
\ArithmeticHead{70}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\hspace*{\parindent}In einer andern Richtung hat F. \textsc{Minding}\begingroup\GaussNewcommand{\thefootnote}{23b)}\begingroup\GPbothways{orig-355}\footnote{loc. cit. 13a); die auf das Minimum des Integrals $(19')$ bezügliche Stelle findet sich auf S.~131
und lautet mit einigen Auslassungen: »Verum fundamentum huius doctrinae manifesto positum est in
discreptione aggregati $\Omega\,dt^2$ in plura quadrata, quarum unum radicem habet per se integrabilem. Quae
discreptio non solum aequationes differentiales minimi, quae nostris in signis erunt $L_1=0$, $L_2=0$, $\ldots$,
$L_{p-1}=0$, ipsumque minimum $\int dV$, verum etiam terminos, ultra quos integrationem extendere, nisi cessante
minimo, non licet, non indicare nequit«.
\par In demselben Zusammenhang ist auch zu erwähnen R. \textsc{Lipschitz}, \textit{Untersuchung eines Problems der
Variationsrechnung, in welchem das Problem der Mechanik enthalten ist}, Journal für die r. u. a. Mathematik,
Bd. 74 (1872), S.~116—149, besonders S.~119 und 129.}\endgroup\endgroup\ die \textsc{Gauss}sche Normalform
für das Quadrat des Linienelementes verallgemeinert, indem er die Aufgabe
löst, eine positive quadratische Differentialform von $n$ Variabeln $p_1,p_2,\ldots,p_n$
in eine Summe von $n$ Quadraten von linearen Differentialformen zu verwandeln,
von denen eine ein vollständiges Differential ist:
\[
\Omega\,dt^2\equiv\sum_{i,k}E_{ik}\,dp_i\,dp_k=(dV)^2+(L_1^2+L_2^2+\cdots+L_{n-1}^2)\,dt^2,
\]
wobei
\[
L_i=C_{ii}\,dp_i+C_{i,i+1}\,dp_{i+1}+\cdots+C_{in}\,dp_n,
\]
während die Grössen $E_{ik}$ gegebene, die Grössen $V,C_{ik}$ gesuchte Funktionen
von $p_1,p_2,\ldots,p_n$ sind.

Von seinen Resultaten macht er dann eine Anwendung auf das Variationsproblem,
das Integral
\begin{equation*}\tag{$19'$}
\int\sqrt{\Omega}\,dt
\end{equation*}
zu einem Minimum zu machen. Er beschränkt sich zwar dabei auf eine
kurze Andeutung; aus derselben geht jedoch hervor, dass ihm bereits im
Jahre 1864 der Grundgedanke des späteren \textsc{Darboux-Kneser}schen Hinlänglichkeitsbeweises
geläufig war.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{527b}{V 70b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{23}
\ArithmeticHead{70}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-h13}\textls[100]{C. Die geodätische Krümmung und der Satz über die Total-}\\
\textls[100]{krümmung.}\end{center}\nopagebreak[4]
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-s39}\textls[100]{1. Die geodätische Krümmung und ihre Verallgemeinerung.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}16. Die geodätische Krümmung kommt zwar in den \textit{Disquisitiones generales circa superficies curvas} nicht vor, wohl aber in einer früheren, vermutlich
aus der Zeit zwischen 1822 und 1825 stammenden Arbeit, die als Vorarbeit
\Xleaf{orig}{en}{528}{V 71}
\ArithmeticHead{71}{R}{GEODÄTISCHE KRÜMMUNG.}\nobreak{}zu den \textit{Disquisitiones} zu betrachten ist, und die sich in \textsc{Gauss}' Nachlass gefunden hat\begingroup\GPbothways{orig-356}\footnote{C. F. \textsc{Gauss}, Werke, Bd. VIII, S.~386—395. Wegen der Datierung vergleiche die Bemerkung
von \textsc{Stäckel}, ebenda S.~395.}\endgroup. \textsc{Gauss} definiert darin die geodätische Krümmung — oder, wie
er sagt, die »Seitenkrümmung« — einer auf einer Fläche gelegenen Kurve als
das Produkt der absoluten Krümmung der Kurve in dem betrachteten Punkt
in den Sinus des Winkels $\psi$ zwischen der Richtung der Hauptnormale der
Kurve und der (negativen) Flächennormale
\[
K_g=\frac{\sin\psi}{r}.
\]
\par\noindent\hspace*{\parindent}Er berechnet ihren Wert für den Fall, dass die Fläche durch zwei Parameter $p$, $q$ dargestellt und die Kurve auf der Fläche dadurch gegeben ist, dass
$p$ und $q$ als Funktionen einer unabhängigen Variabeln $t$ angenommen werden\begingroup\GPbothways{orig-357}\footnote{\textsc{Gauss} schreibt $t$, $\theta$; $u$; $P$, $Q$, $R$; $\chi$ statt $p$, $q$; $t$; $E$, $F$, $G$; $\theta$.}\endgroup.
Als Resultat erhält er den bekannten, später zuerst von \textsc{Minding}\begingroup\GPbothways{orig-358}\footnote{F. \textsc{Minding}, \textit{Bemerkungen über die Abwickelung krummer Linien auf Flächen}, Journal für r. u. a.
Mathematik, Bd. 6 (1830), S.~160.}\endgroup{} veröffentlichten Ausdruck für die geodätische Krümmung, in dem ausser den ersten und
zweiten Ableitungen von $p$ und $q$ nach $t$ nur die Fundamentalgrössen erster
Ordnung $E$, $F$, $G$ und ihre ersten Ableitungen nach $p$ und $q$ vorkommen.
\par\noindent\hspace*{\parindent}Die Beziehungen zwischen der geodätischen Krümmung und der Variationsrechnung ergeben sich nun, wenn man die \textsc{Weierstrass}sche Formel für die
erste Variation des allgemeinen Integrals (8)
\begin{equation*}\tag{8}
J=\int_{t_0}^{t_1}F(x,y,x',y')\,dt,
\end{equation*}
nämlich
\[
\delta J=[F_{x'}\delta x+F_{y'}\delta y]_{t_0}^{t_1}+\int_{t_0}^{t_1}T(y'\delta x-x'\delta y)\,dt,
\]
worin
\[
\begin{aligned}
T&=F_{xy'}-F_{yx'}+F_1(x'y''-y'x''),\\
F_1&=\frac{F_{x'x'}}{y'^2}=-\frac{F_{x'y'}}{x'y'}=\frac{F_{y'y'}}{x'^2},
\end{aligned}
\]
auf das Längenintegral (4)
\begin{equation*}\tag{4}
s=\int_{t_0}^{t_1}\sqrt{Ep'^2+2Fp'q'+Gq'^2}\,dt
\end{equation*}
\Xleaf{orig}{en}{529}{V 72}
\ArithmeticHead{72}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}anwendet. Man erhält dann\begingroup\GPbothways{orig-359}\footnote{Vgl. O. \textsc{Bolza}, \textit{Lectures on the Calculus of Variations}, Chicago 1904, S.~129.}\endgroup
\[
T=\sqrt{EG-F^2}\,K_g
\]
und daraus für die erste Variation des Bogens\begingroup\GPbothways{orig-360}\footnote{T. J. I'A. \textsc{Bromwich}, Bulletin of the American Mathematical Society, Bd. 9 (1905), S.~547.}\endgroup:
\begin{equation*}\tag{41}
\delta s=[\cos\varphi\,\delta e]_0^1-\int_{s_0}^{s_1}K_g\sin\varphi\mathpunct{.}\,\delta e\mathpunct{.}\,ds,
\end{equation*}
wo $\varphi$ den Winkel zwischen der Kurventangente und dem Variationsvektor
$(\delta x,\delta y,\delta z)$ bedeutet und
\[
\delta e=\sqrt{(\delta x)^2+(\delta y)^2+(\delta z)^2}.
\]
\par\noindent\hspace*{\parindent}Für den speziellen Fall
\[
\varphi=-\frac{\pi}{2},\quad\delta e=1
\]
vereinfacht sich der Ausdruck (41) zu der Formel
\begin{equation*}\tag{42}
\delta s=\int_{s_0}^{s_1}K_g\,ds,
\end{equation*}
auf die \textsc{Landsberg}\begingroup\GPbothways{orig-361}\footnote{G. \textsc{Landsberg}, \textit{Ueber die Krümmung in der Variationsrechnung}, Mathematische Annalen, Bd. 65
(1908), S.~316.}\endgroup{} seine »innere« Definition der geodätischen Krümmung
gründet.
\par\noindent\hspace*{\parindent}Als Verallgemeinerung der geodätischen Krümmung beim Übergang von
dem Längenintegral (4) zu dem allgemeinen Integral (8) erscheint daher der
Ausdruck
\begin{equation*}\tag{43}
K_e=\frac{T}{F_1^{\frac12}F^{\frac32}},
\end{equation*}
den \textsc{Landsberg} deshalb die »extremale Krümmung« der betrachteten Kurve
im Punkt $x$, $y$ nennt. Sie ist eine absolute Invariante\begingroup\GPbothways{orig-362}\footnote{G. \textsc{Landsberg}, loc. cit. 29), S.~329 und A. L. \textsc{Underhill}, \textit{Invariants of the Function $F(x,y,x',y')$
in the Calculus of Variations}, Transactions of the American Mathematical Society, Bd. 9 (1908), S.~332, 337.
Vgl. ferner P. \textsc{Funk}, Mathematische Zeitschrift, Bd. 3 (1919), S.~87.}\endgroup{} sowohl gegenüber
allen Punkttransformationen der $x,y$-Ebene und ihren Erweiterungen als auch
gegenüber allen Parametertransformationen des Kurvenparameters $t$, worin die
\Xleaf{orig}{en}{530}{V 73}
\ArithmeticHead{73}{R}{DER SATZ ÜBER DIE TOTALKRÜMMUNG.}\nobreak{}entsprechenden Invarianteneigenschaften der geodätischen Krümmung als Spezialfall enthalten sind.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{530b}{V 73b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{30}
\ArithmeticHead{73}{R}{DER SATZ ÜBER DIE TOTALKRÜMMUNG.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-s40}\textls[100]{2. Der \textsc{Gauss}sche Satz über die Totalkrümmung}\\
\textls[100]{und seine von \textsc{Bonnet} gegebene Verallgemeinerung.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}17. Im letzten Abschnitt\begingroup\GPbothways{orig-363}\footnote{\textsc{Gauss}, loc. cit. 24), S.~394—395.}\endgroup{} der in der vorigen Nummer genannten nachgelassenen Arbeit gibt \textsc{Gauss} eine merkwürdige Umformung des von ihm für
die geodätische Krümmung gefundenen Ausdrucks, die den eigentlichen Kern
nicht nur des \textsc{Gauss}schen Satzes über die Totalkrümmung, sondern auch seiner
später von \textsc{Bonnet}\begingroup\GPbothways{orig-364}\footnote{O. \textsc{Bonnet}, \textit{Mémoire sur la théorie générale des surfaces}, Journal de l'École Polytechnique
Cahier 32 (1848), S.~131.}\endgroup{} gegebenen Verallgemeinerung enthält. Der ursprünglich
von \textsc{Gauss} für die geodätische Krümmung abgeleitete Ausdruck hat die folgende Gestalt
\begin{equation*}\tag{44}
\begin{aligned}
K_g\,ds&=\frac{\sqrt{EG-F^2}(p'\,dq'-q'\,dp')}{Ep'^2+2Fp'q'+Gq'^2}\\
&\quad+\frac{\Phi(p,q,p',q')\,dt}{(Ep'^2+2Fp'q'+Gq'^2)\sqrt{EG-F^2}},
\end{aligned}
\end{equation*}
wobei $\Phi$ eine kubische Form der Variabeln $p'$, $q'$ ist, deren Koeffizienten
rationale Funktionen von $E$, $F$, $G$ und ihren ersten Ableitungen nach $p$ und
$q$ sind. Nun macht \textsc{Gauss} die wichtige Bemerkung, dass für das Differential
des Winkels $\theta$ zwischen der positiven $p$-Richtung und der positiven Tangente
der Kurve in dem betrachteten Punkt ein genau analoger Ausdruck gilt, der
sich von dem obigen nur dadurch unterscheidet, dass darin die Funktion $\Phi$
durch eine andere kubische Form von $p'$, $q'$ ersetzt ist, sodass also bei Subtraktion beider Ausdrücke das erste, die zweiten Ableitungen von $p$ und $q$
enthaltende Glied herausfällt und man ein Resultat der folgenden Form erhält
\begin{equation*}\tag{45}
K_g\,ds-d\theta=\frac{\Psi(p,q,p',q')\,dt}{(Ep'^2+2Fp'q'+Gq'^2)\sqrt{EG-F^2}},
\end{equation*}
wo $\Psi$ eine neue kubische Form von $p'$, $q'$ bedeutet.
\par\noindent\hspace*{\parindent}Darüber hinaus konstatiert nun \textsc{Gauss} die überraschende Tatsache, dass
\textls[100]{die kubische Form} $\Psi$ \textls[100]{durch} $Ep'^2+2Fp'q'+Gq'^2$ \textls[100]{teilbar ist}, sodass das
Resultat schliesslich die Form annimmt
\begin{equation*}\tag{46}
K_g\,ds-d\theta=P\,dp+Q\,dq,
\end{equation*}
\Xleaf{orig}{en}{531}{V 74}
\ArithmeticHead{74}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}wo $P$, $Q$ die folgenden Funktionen von $p$, $q$ sind
\[
P=\frac{EF_p-\frac12EE_q-\frac12FE_p}{E\sqrt{EG-F^2}},\quad
Q=\frac{\frac12EG_p-\frac12FE_q}{E\sqrt{EG-F^2}}.
\]
\par\noindent\hspace*{\parindent}In dieser Formel (46) ist aber in der Tat der \textsc{Gauss}sche Satz über die
Totalkrümmung, und zwar gleich in der \textsc{Bonnet}schen Verallgemeinerung enthalten. Denn für den speziellen Fall eines Systems von geodätischen Parallel-
oder Polarkoordinaten, für das $ds^2=dp^2+m^2dq^2$ ist, nimmt (46) die einfache
Form an
\[
d\theta-K_g\,ds=-\frac{\partial m}{\partial p}\,dq.
\]
\par\noindent\hspace*{\parindent}Integriert man diese Gleichung in positivem Sinn um die Begrenzung $\mathfrak C$
eines einfach zusammenhängenden Stückes $\sigma$ der gegebenen Fläche herum, so
erhält man den Satz von der Totalkrümmung in der \textsc{Bonnet}schen Verallgemeinerung
\begin{equation*}\tag{47}
\int K\,d\sigma=\int\limits_{\mathfrak C}d\theta-\int\limits_{\mathfrak C}K_g\,ds,
\end{equation*}
unter $K$ das Krümmungsmass der Fläche verstanden\begingroup\GPbothways{orig-365}\footnote{Auch ohne Benutzung eines speziellen Koordinatensystems $p$, $q$ erhält man direkt aus (46) durch
den angegebenen Integrationsprozess die Gleichung (47), wenn man von dem bei L. \textsc{Bianchi}, \textit{Vorlesungen über
Differentialgeometrie} (2. Aufl. 1910), S.~67, Gleichung (17) gegebenen Ausdruck für das Krümmungsmass Gebrauch macht.}\endgroup. Es ist kaum anzunehmen, dass \textsc{Gauss} dieser naheliegende Zusammenhang entgangen sein sollte,
und so darf man wohl annehmen, dass \textsc{Gauss} die \textsc{Bonnet}sche Verallgemeinerung
seines Satzes bereits gekannt hat, wie dies auch schon R. v. \textsc{Lilienthal}\begingroup\GPbothways{orig-366}\footnote{\textit{Encyklopädie der Mathematischen Wissenschaften}, Bd. III, D 3, S.~134.}\endgroup{} und
P. \textsc{Stäckel}\begingroup\GPbothways{orig-367}\footnote{P. \textsc{Stäckel}, \textit{Gauss als Geometer} (1918), Werke X 2, Abh. IV, Nr. 32, Materialien für eine wiss.
Biogr. von Gauss, Heft V, S.~126.}\endgroup{} aus dem Umstand geschlossen haben, dass \textsc{Gauss} den Ausdruck
$K_g\,ds$ als Differential $df$ schreibt, und als »Differential der Seitenkrümmung«
bezeichnet.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{531b}{V 74b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{35}
\ArithmeticHead{74}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-s41}\textls[100]{3. Die \textsc{Landsberg}sche Verallgemeinerung des \textsc{Gauss-Bonnet}schen}\\
\textls[100]{Satzes.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}18. Der \textsc{Gauss-Bonnet}sche Satz über die Totalkrümmung ist nun selbst
wieder in einem allgemeineren Satz der Variationsrechnung enthalten, wie
\Xleaf{orig}{en}{532}{V 75}
\ArithmeticHead{75}{R}{DER SATZ ÜBER DIE TOTALKRÜMMUNG.}\nobreak{}zuerst \textsc{Landsberg}\begingroup\GPbothways{orig-368}\footnote{G. \textsc{Landsberg}, loc. cit. 29), S.~330—333. Vgl. dazu ferner P. \textsc{Funk} und L. \textsc{Berwald}, Lotos, Prag
67/68 (1920), S.~45.}\endgroup{} nachgewiesen hat. Freilich handelt es sich hier \textls[100]{nicht}
um eine Ausdehnung des Satzes auf das \textls[100]{allgemeine} Integral
\[
J=\int_{t_0}^{t_1}F(x,y,x',y')\,dt,
\]
wie bei den früher betrachteten Verallgemeinerungen von Sätzen über geodätische Linien, vielmehr muss die Funktion $F$ sehr starken Einschränkungen
unterworfen werden. Bei der gesuchten Verallgemeinerung entspricht zunächst,
wie bereits oben im Absatz 1, der geodätischen Krümmung die durch (43)
definierte »extremale Krümmung«, dem Längenintegral $s$ das Integral $J$ und
daher dem Differential $ds$ der Integrand $Fdt$, sodass an Stelle der Gleichung
(44) die folgende tritt
\[
K_eFdt=\sqrt{\frac{F_1}{F}}(x'\,dy'-y'\,dx')+\frac{(F_{xy'}-F_{yx'})\,dt}{F_1^{\frac12}F^{\frac12}}.
\]
\par\noindent\hspace*{\parindent}Die Verallgemeinerung des \textsc{Gauss}schen Winkels $\theta$ wird dann eine Funktion
$\Theta(x,y,x',y')$ sein, deren Differential in seinen auf $x'$, $y'$ bezüglichen Gliedern
mit dem ersten Glied des eben hingeschriebenen Ausdrucks übereinstimmt;
d. h. $\Theta$ muss den beiden Bedingungen genügen
\[
\frac{\partial\Theta}{\partial x'}=-y'\sqrt{\frac{F_1}{F}},\quad
\frac{\partial\Theta}{\partial y'}=x'\sqrt{\frac{F_1}{F}}.
\]
Da die Integrabilitätsbedingung erfüllt ist, so ist hierdurch $\Theta$ bis auf eine
additive, willkürlich bleibende Funktion von $x$, $y$ bestimmt. Man erhält jetzt
also als Verallgemeinerung der Gleichung (45)
\begin{equation*}\tag{48}
K_eFdt-d\Theta=S(x,y,x',y')\,dt,
\end{equation*}
wo
\[
S(x,y,x',y')=\frac{F_{xy'}-F_{yx'}}{F_1^{\frac12}F^{\frac12}}-\frac{\partial\Theta}{\partial x}x'-\frac{\partial\Theta}{\partial y}y'.
\]
Hier versagt nun aber der Versuch, die Analogie bei voller Allgemeinheit der
Funktion $F$ weiter zu treiben, da im allgemeinen die Funktion $S(x,y,x',y')$
\textls[100]{nicht} homogen und linear in $x'$, $y'$ ist, wie es bei dem speziellen Problem
der geodätischen Linien der Fall war.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{533}{V 76}
\ArithmeticHead{76}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\hspace*{\parindent}In dem speziellen Fall jedoch, wo $S(x,y,x',y')$ homogen und linear in
$x'$, $y'$ ist, gilt in der Tat eine Verallgemeinerung des Satzes (47), wie \textsc{Landsberg} im einzelnen nachweist. Integriert man nämlich die Gleichung (48) in
positivem Sinn um die Begrenzung $\mathfrak C$ eines einfach zusammenhängenden Bereiches $\mathfrak R$ der $x,y$-Ebene, so ergibt sich
\begin{equation*}\tag{49}
\iint\limits_{\mathfrak R}(P_y-Q_x)\,dx\,dy=\int\limits_{\mathfrak C}d\Theta-\int\limits_{\mathfrak C}K_eFdt.
\end{equation*}
\par\noindent\hspace*{\parindent}Die drei hier auftretenden Integrale sind, ebenso wie dies entsprechend
in der Formel (47) der Fall war, absolute Invarianten der Funktion $F$ in
Bezug auf die Gesamtheit aller Punkttransformationen der $x,y$-Ebene und
ihrer Erweiterungen. Ebenso ist das Krümmungsmass $K$ eine absolute Invariante; dagegen ist die Differenz $P_y-Q_x$ keine absolute, sondern nur eine
Invariante vom Index\begingroup\GPbothways{orig-369}\footnote{Wegen der Terminologie vergleiche A. L. \textsc{Underhill}, loc. cit. 30), S.~320.}\endgroup{} 1. Wenn daher eine zweite Invariante $\mathfrak I$ von $F$
vom Index 1 existiert, so lässt sich eine vollständige Analogie mit dem Fall
der geodätischen Linien herstellen, indem man den Quotienten
\begin{equation*}\tag{50}
K=\frac{P_y-Q_x}{\mathfrak I},
\end{equation*}
der nunmehr ebenfalls eine absolute Invariante ist, als Verallgemeinerung des
Krümmungsmasses und gleichzeitig das Produkt $\mathfrak I\,dx\,dy$ als Verallgemeinerung
des Flächenelementes $d\sigma$ auffasst. Die Gleichung (49) erscheint dann in der
Tat als eine naturgemässe Verallgemeinerung des \textsc{Gauss-Bonnet}schen Satzes (47).
\par\begin{center}\rule{.18\linewidth}{.3pt}\end{center}
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{534}{V 77}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\GaussNewcommand{\BolzaEqualAboveGreater}{\mathrel{\vcenter{\offinterlineskip\hbox{$\scriptstyle=$}\kern-.15ex\hbox{$>$}}}}
\ArithmeticHead{77}{R}{EIN EXISTENZTHEOREM DER POTENTIALTHEORIE.}
\Needspace{7\baselineskip}\begin{center}\bfseries \Xplace{orig-V-h14}III. Teil: Die Arbeit »Allgemeine Lehrsätze in Beziehung auf die im verkehrten\\
Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs-\\
und Abstossungskräfte«\GPmarkat{orig-370}{\footnotemark}.\end{center}
\begingroup\GPplainnote{orig-370}\footnotetext{\textsc{Gauss}' Werke, Bd. V, S.~197.}\endgroup
\noindent\hspace*{\parindent}\Xplace{orig-V-s42}1. In der in der Überschrift genannten, im Jahr 1840 erschienenen Arbeit beweist \textsc{Gauss} in Art. 29—34 ein fundamentales \textls[100]{Existenztheorem der
Potentialtheorie} nach einer eigenartigen Methode, die für die Variationsrechnung nach verschiedenen Richtungen hin von Bedeutung ist. Es handelt
sich um den Satz, dass die Dichtigkeit $m$ einer stetigen Massenbelegung einer
gegebenen Fläche $s$ stets und nur auf eine Weise so gewählt werden kann,
dass das Potential
\[
V=\int\frac{m\,ds}{r}
\]
derselben auf der Fläche einer vorgegebenen stetigen Funktion $U$ der Koordinaten eines Punktes der Fläche gleich wird, wobei $r$ den Abstand eines
Punktes des Flächenelementes $ds$ von dem angezogenen Punkt bedeutet und
das Integral über die ganze Fläche zu erstrecken ist.
\par\noindent\hspace*{\parindent}Zum Beweis dieses Satzes geht \textsc{Gauss} von dem folgenden Variationsproblem aus: Unter allen stetigen und gleichartigen Verteilungen (d. h. solchen,
für welche die Dichtigkeit $m$ ihr Vorzeichen auf der Fläche nicht wechselt)
einer gegebenen positiven Masse $M$, für die also
\begin{equation*}\tag{1}
m\BolzaEqualAboveGreater0,\quad\int m\,ds=M,
\end{equation*}
diejenige zu bestimmen, für die das Integral
\[
\Omega=\int(V-2U)m\,ds,
\]
erstreckt über die ganze Fläche $s$, seinen kleinsten Wert annimmt.
\par\noindent\hspace*{\parindent}\Xplace{orig-V-s43}2. Es wird nun zunächst in Art. 30, 31 gezeigt, dass infolge der Voraussetzung $m\BolzaEqualAboveGreater0$ der Wert des Integrals $\Omega$ für alle zulässigen Verteilungen eine
positive untere Grenze besitzt. Daraus wird dann als selbstverständlich geschlossen, dass das Integral für mindestens eine dieser Verteilungen einen
Minimumswert annehmen muss. Sodann werden mit Hilfe der \Xleaf{orig}{en}{535}{V 78}\ArithmeticHead{78}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}Variationsrechnung die Eigenschaften einer das Minimum liefernden Verteilung abgeleitet, und daraus wird schliesslich die Existenz einer diese Eigenschaften besitzenden Verteilung geschlossen.
\par\noindent\hspace*{\parindent}Wir finden also bei \textsc{Gauss} schon im Jahr 1840 dieselbe Schlussweise
ausgebildet, die später von W. \textsc{Thomson}\begingroup\GPbothways{orig-371}\footnote{\textit{Sur une équation aux différences partielles qui se présente dans plusieurs questions de physique
mathématique}, Journal de mathématique, Bd. 12 (1847), S.~496.}\endgroup{} (1847), \textsc{Dirichlet}\begingroup\GPbothways{orig-372}\footnote{In Vorlesungen; \textsc{Riemann} sagt darüber im Jahre 1857: »\textsc{Dirichlet} pflegt dieses Prinzip seit einer
Reihe von Jahren in seinen Vorlesungen zu geben«, \textsc{Riemanns} Werke, 2. Aufl., 1892, S.~97.}\endgroup{} und \textsc{Riemann}\begingroup\GPbothways{orig-373}\footnote{\textsc{Riemanns} Werke, 1892, S.~30 und 97 ff.}\endgroup{}
(1851) zum Beweis verwandter Existenztheoreme benutzt worden ist, und die
von \textsc{Riemann} als »\textsc{Dirichlet}sches Prinzip«, von den Engländern als »\textsc{Thomson}sches Prinzip« bezeichnet worden ist, aber richtiger den Namen »\textsc{Gauss}sches
Prinzip« führen würde, wie denn auch schon \textsc{Riemann}\GPalsoat{orig-372}{\footnotemark[3]} vermutet hat, dass
\textsc{Dirichlet} zu seinem Prinzip »durch einen ähnlichen Gedanken von \textsc{Gauss}
veranlasst worden ist«. Bekanntlich ist der Schluss von der Existenz einer
unteren Grenze auf die Existenz eines Minimums nicht statthaft, und zwar ist
ja merkwürdiger Weise \textsc{Gauss} selbst der erste gewesen, der bei einer andern
Gelegenheit Bedenken gegen diese Schlussweise ausgesprochen hat, nämlich
in seiner Dissertation\begingroup\GaussNewcommand{\thefootnote}{4a)}\begingroup\GPbothways{orig-374}\footnote{\textsc{Gauss}' Werke, Bd. III, S.~10. Die betreffende Stelle lautet: »Ex suppositione, $X$ obtinere posse
valorem $S$ neque vero valorem $U$, nondum sequitur, inter $S$ et $U$ necessario valorem $T$ jacere, quem $X$
attingere sed non superare possit. Superest adhuc alius casus: scilicet fieri posset, ut inter $S$ et $U$ limes
situs sit, ad quem accedere quidem quam prope velis possit $X$, ipsum vero nihilominus numquam attingere«.
Mit demselben Einwand beschäftigt sich auch der letzte Absatz von Art. 24 der Dissertation (a. a. O. S.~30)
und ein Brief an \textsc{Schumacher} vom 20. Juni 1840 (Werke, Bd. X 1, S.~108); vgl. die Anmerkung von L. \textsc{Schlesinger}, ebenda, S.~110 und A. \textsc{Fränkel}, \textit{Zahlbegriff und Algebra bei Gauss} (1920), Materialien für eine wiss.
Biogr. von \textsc{Gauss}, Heft VIII, S.~12.}\endgroup\endgroup\setcounter{footnote}{4}\ bei der Kritik des \textsc{D'Alembert}schen Existenzbeweises
für die Wurzeln einer algebraischen Gleichung. \textsc{Weierstrass}\begingroup\GPbothways{orig-375}\footnote{K. \textsc{Weierstrass}, »\textit{Ueber das sogenannte Dirichletsche Prinzip}«, Werke, Bd. II, S.~49. Vgl. zur
Geschichte des \textsc{Dirichlet}schen Prinzips auch \textit{Encyklopädie der Mathematischen Wissenschaften}, II A 7 b,
Nr. 17, 23—25.}\endgroup{} hat später
(1870) diese Lücke im \textsc{Dirichlet}schen Prinzip besonders nachdrücklich hervorgehoben und durch ein anschauliches Beispiel erläutert. Damit wird dem \textsc{Gauss}schen und den übrigen angeführten Existenzbeweisen die Grundlage entzogen.
\par\noindent\hspace*{\parindent}Ebenso bekannt ist, dass in neuerer Zeit \textsc{Hilbert}\begingroup\GPbothways{orig-376}\footnote{D. \textsc{Hilbert}, \textit{Über das Dirichletsche Prinzip}, Jahresbericht der Deutschen Mathematikervereinigung,
Bd. 8 (1899), S.~184.}\endgroup{} (1899) Methoden
\Xleaf{orig}{en}{536}{V 79}
\ArithmeticHead{79}{R}{EIN EXISTENZTHEOREM DER POTENTIALTHEORIE.}\nobreak{}angegeben hat, diese Lücke wieder auszufüllen, indem er gezeigt hat, wie
unter gewissen Voraussetzungen die Existenz einer Lösung eines Variationsproblems a priori bewiesen werden kann.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{536b}{V 79b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{6}
\GaussNewcommand{\BolzaEqualAboveGreater}{\mathrel{\vcenter{\offinterlineskip\hbox{$\scriptstyle=$}\kern-.15ex\hbox{$>$}}}}
\ArithmeticHead{79}{R}{EIN EXISTENZTHEOREM DER POTENTIALTHEORIE.}
\noindent\hspace*{\parindent}\Xplace{orig-V-s44}3. Um nun das eigentliche Variationsproblem zu lösen, ersetzt \textsc{Gauss}
die als gefunden angenommene, das Minimum liefernde Massenverteilung $m$
durch eine benachbarte $m+\mu$, wo $\mu$ eine auf der Fläche stetige Funktion ist,
die wegen (1) den Bedingungen
\begin{gather*}
m+\mu\BolzaEqualAboveGreater0,\tag{2}\\
\int\mu\,ds=0\tag{3}
\end{gather*}
unterworfen ist. Die entsprechende erste Variation von $V$ ist dann
\[
\delta V=\int\frac{\mu\,ds}{r}.
\]
Dieses Integral ist selbst wieder ein Potential, nämlich dasjenige der Massenverteilung $\mu$ auf der Fläche $s$, und daher gilt nach einem von \textsc{Gauss} in Art. 19
seiner Arbeit bewiesenen Satz der Potentialtheorie die Gleichung
\[
\int\delta V\mathpunct{.}\,m\,ds=\int V\mu\,ds,
\]
unter deren Berücksichtigung die erste Variation des Integrals $\Omega$ die Form
annimmt
\[
\delta\Omega=2\int W\mu\,ds,
\]
wenn zur Abkürzung: $W=V-U$ gesetzt wird. Für ein Minimum ist nun
erforderlich, dass $\delta\Omega\BolzaEqualAboveGreater0$ für alle dem absoluten Wert nach hinreichend
kleinen stetigen Funktionen $\mu$, die den beiden Bedingungen (2) und (3) genügen. Beschränken wir uns zunächst auf solche Teile der Fläche, in denen
$m>0$ ist, so kann $\mu$ sowohl positive wie negative Werte annehmen; daraus
folgt, dass $W=\mathrm{Const.}$ sein muss in allen Punkten der Fläche, in denen
$m>0$. \textsc{Gauss} leitet dieses Resultat durch folgende Überlegung her: Angenommen $W$ wäre nicht konstant in den mit Masse belegten Teilen der Fläche.
Dann sei $A$ eine zwischen dem grössten und kleinsten Wert von $W$ gelegene
Konstante; alsdann lassen sich stets zwei mit Masse belegte Stücke $p$ und $q$
der Fläche von gleichem Flächeninhalt angeben, so dass $W-A>0$ in $p$ und
$W-A<0$ in $q$. Nun wähle man, unter $\nu$ eine positive Konstante verstanden, $\mu=-\nu$ in $p$, dagegen $\mu=\nu$ in $q$ und $\mu=0$ in allen übrigen Teilen
\Xleaf{orig}{en}{537}{V 80}
\ArithmeticHead{80}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}der Fläche; für diese Wahl von $\mu$, die der Bedingung (3) genügt, würde
dann $\delta\Omega<0$ werden, da wegen (3) $\delta\Omega$ in der Form
\begin{equation*}\tag{4}
\delta\Omega=2\int(W-A)\mu\,ds
\end{equation*}
geschrieben werden kann.
\par\noindent\hspace*{\parindent}Damit ist implizite zugleich das folgende allgemeine Lemma der Variationsrechnung bewiesen: Wenn die Funktion $N(x)$ stetig ist im Intervall $(x_0x_1)$ und
\[
\int_{x_0}^{x_1}N(x)\zeta(x)\,dx=0
\]
für alle Funktionen $\zeta(x)$, die in $(x_0x_1)$ stetig sind und der Bedingung
\[
\int_{x_0}^{x_1}\zeta(x)\,dx=0
\]
genügen, so ist stets $N(x)=\mathrm{Const.}$ in $(x_0x_1)$. Dieser Satz, ein Spezialfall
des Fundamentallemmas für isoperimetrische Probleme, ist mit dem sogenannten \textsc{du Bois-Reymond}schen Lemma äquivalent; er ist auf anderem Wege
von P. \textsc{du Bois-Reymond}\begingroup\GPbothways{orig-377}\footnote{P. \textsc{du Bois-Reymond}, \textit{Erläuterungen zu den Anfangsgründen der Variationsrechnung}, Mathematische Annalen, Bd. 15 (1879), S.~313.}\endgroup{} bei Gelegenheit seiner Modifikation des Beweises
der \textsc{Euler}schen Differentialgleichung bewiesen worden und später von \textsc{Hilbert}\begingroup\GPbothways{orig-378}\footnote{In Vorlesungen, vgl. z. B. \textsc{Bolza}, \textit{Vorlesungen über Variationsrechnung}, S.~28. Vgl. auch die Verallgemeinerung des Satzes von E. \textsc{Zermelo}, \textit{Über die Herleitung der Differentialgleichung bei Variationsproblemen}, Mathematische Annalen, Bd. 58 (1904), S.~558.}\endgroup{}
nach einer Methode, deren Grundgedanke mit dem des \textsc{Gauss}schen Beweises
übereinstimmt.
\par\noindent\hspace*{\parindent}Freilich ist gegen den \textsc{Gauss}schen Beweis einzuwenden, dass die von
\textsc{Gauss} benutzte Funktion $\mu$ nicht stetig ist auf der Fläche. Der Beweis lässt
sich aber leicht so abändern, dass auch der Stetigkeitsbedingung genügt wird.
Man wähle die Flächenstücke $p$, $q$ so wie oben, nur dass sie nicht notwendig
von gleichem Flächeninhalt zu sein brauchen; dann setze man $\mu=-\varepsilon\varphi$ in
$p$, wo $\varepsilon$ eine kleine positive Konstante und $\varphi$ auf der Begrenzung von $p$ gleich
Null, sonst aber in $p$ positiv und stetig ist; ferner sei $\mu=\varepsilon'\psi$ in $q$, wo $\varepsilon'$
und $\psi$ für $q$ entsprechend definiert sind wie $\varepsilon$ und $\varphi$ für $p$; überall sonst sei
$\mu=0$. Dann drücke man $\varepsilon'$ mittels der Gleichung (3) durch $\varepsilon$ aus. Die so
\Xleaf{orig}{en}{538}{V 81}
\ArithmeticHead{81}{R}{EIN EXISTENZTHEOREM DER POTENTIALTHEORIE.}\nobreak{}definierte Funktion $\mu$ genügt dann bei hinreichend kleinem $\varepsilon$ allen Bedingungen und macht $\delta\Omega<0$.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{538b}{V 81b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{8}
\GaussNewcommand{\BolzaEqualAboveGreater}{\mathrel{\vcenter{\offinterlineskip\hbox{$\scriptstyle=$}\kern-.15ex\hbox{$>$}}}}
\ArithmeticHead{81}{R}{EIN EXISTENZTHEOREM DER POTENTIALTHEORIE.}
\noindent\hspace*{\parindent}\Xplace{orig-V-s45}4. Nachdem so gezeigt ist, dass in den belegten Teilen der Fläche die
Funktion $W$ konstant sein muss, etwa
\begin{equation*}\tag{5}
W=A,
\end{equation*}
bleiben noch die etwa vorhandenen unbelegten Teile der Fläche zu betrachten.
In diesen Teilen kommt wegen (2) zu den bisherigen Bedingungen für $\mu$ noch
die weitere hinzu, dass $\mu\BolzaEqualAboveGreater0$ sein muss. Hieraus erhält \textsc{Gauss} das Resultat,
dass in den nicht belegten Teilen der Fläche
\begin{equation*}\tag{6}
W\BolzaEqualAboveGreater A
\end{equation*}
sein muss. Den Beweis hierfür überlässt er dem Leser; ein solcher ergibt
sich in der Tat auch ohne weiteres durch eine leichte Modifikation der früheren
Schlussweise. Wäre nämlich in einem noch so kleinen nicht belegten Teil $q$
der Fläche $W<A$, so sei $p$ eines der sicher vorhandenen belegten Stücke;
alsdann wähle man mit dieser neuen Bedeutung von $p$ und $q$ die Funktion $\mu$
genau so wie im vorigen Fall. Dann führt die Formel (4) zusammen mit der
in den belegten Teilen geltenden Gleichung (5) zu einem negativen Wert von
$\delta\Omega$, womit die Behauptung (6) bewiesen ist.
\par\noindent\hspace*{\parindent}Für die Variationsrechnung ist gerade dieser zweite Teil des \textsc{Gauss}schen
Resultates besonders interessant, weil hier wohl das erste Beispiel eines \textls[100]{Variationsproblems mit einer Ungleichung als Nebenbedingung} vorliegt, eine Klasse von Aufgaben, die später von \textsc{Weierstrass}\begingroup\GPbothways{orig-379}\footnote{Vgl. \textsc{Kneser}, \textit{Lehrbuch der Variationsrechnung}, § 44; \textsc{Bolza}, \textit{Vorlesungen über Variationsrechnung},
§ 52 und \textsc{Hadamard}, \textit{Leçons sur le calcul des variations}, Nr. 161—164, 213 bis.}\endgroup{} in seinen Vorlesungen behandelt worden ist.
\par\noindent\hspace*{\parindent}\textsc{Weierstrass} hat auch, und zwar aus der Betrachtung der ersten Variation,
die Bedingungen abgeleitet, die an den Übergangsstellen, in denen das Gleichheitszeichen in das Ungleichheitszeichen übergeht, erfüllt sein müssen, und die
zur Bestimmung dieser Stellen dienen. Man könnte versucht sein, durch ein
dem \textsc{Weierstrass}schen analoges Verfahren die Ausdehnung des nicht belegten
Teiles der Fläche bestimmen zu wollen. Dass man aber auf diese Weise nicht
zum Ziele kommen würde, geht a priori daraus hervor, dass aus den 
\Xleaf{orig}{en}{539}{V 82}\ArithmeticHead{82}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}Bedingungen (5) und (6) auch umgekehrt folgt, dass $\delta\Omega\BolzaEqualAboveGreater0$ für alle zulässigen
Funktionen $\mu$, sodass also aus der ersten Variation keine weiteren Folgerungen
zu ziehen sind. Dagegen hat \textsc{Gauss} \textls[100]{für den speziellen Fall} $U=0$, der
für seine weiteren Schlüsse besonders wichtig ist, mit Hilfe eines in einem
vorangehenden Artikel (Art. 28) von ihm bewiesenen Satzes der Potentialtheorie
gezeigt, dass hier bei der das Minimum liefernden Verteilung \textls[100]{überhaupt
keine unbelegten Stücke der Fläche} vorkommen können, sodass also in
diesem Fall die Gleichung $V=A$ in der ganzen Fläche ohne Ausnahme gilt.
\par\noindent\hspace*{\parindent}\Xplace{orig-V-s46}5. Auf die sinnreichen Schlüsse, durch die \textsc{Gauss} von diesen Resultaten
aus zum Beweis des im Eingang genannten Existenztheorems der Potentialtheorie gelangt, wollen wir hier nicht eingehen, da sie nicht der Variationsrechnung, sondern ausschliesslich der Potentialtheorie angehören. Dagegen
wollen wir noch auf eine Seite des \textsc{Gauss}schen Variationsproblems hinweisen,
die für die Variationsrechnung von besonderer Bedeutung ist: Die sonst in der
Variationsrechnung behandelten Probleme pflegen auf Differentialgleichungen
als erste notwendige Bedingung des Extremums zu führen. Hier haben wir
es dagegen mit einem Variationsproblem zu tun, das auf eine \textls[100]{Integralgleichung} führt, nämlich auf die Gleichung (5), die ausgeschrieben lautet
\[
\int\frac{m\,ds}{r}=U+A.
\]
\par\noindent\hspace*{\parindent}In der Tat lässt sich das \textsc{Gauss}sche Variationsproblem keinem der üblichen Typen von Variationsproblemen unterordnen, sondern ist ein Beispiel
eines eigenartigen neuen Typus\begingroup\GPbothways{orig-380}\footnote{Ein ähnliches Problem behandelt D. \textsc{Hilbert} in seinen \textit{Grundzügen einer allgemeinen Theorie
der linearen Differentialgleichungen} (Göttinger Nachrichten 1904, S.~78, 232, 257; 1906, S.~460; 1910, S.~9,
22), und zwar unter dem Namen \textsc{Gauss}'sches Variationsproblem, nämlich die Aufgabe, das Integral
\[
\int_a^b\int_a^b K(s,t)u(s)u(t)\,ds\,dt
\]
zu einem Maximum zu machen mit der Nebenbedingung
\[
\int_a^b(u(s))^2\,ds=1.
\]
}\endgroup. Denkt man sich nämlich die Koordinaten
eines Punktes der Fläche durch zwei unabhängige Parameter $u$, $v$ ausgedrückt,
die einen bestimmten Bereich $\mathfrak A$ überstreichen, so sieht man, dass das \textsc{Gauss}sche Problem dem folgenden Typus angehört: Unter allen stetigen, nicht
\Xleaf{orig}{en}{540}{V 83}
\ArithmeticHead{83}{R}{EIN EXISTENZTHEOREM DER POTENTIALTHEORIE.}\nobreak{}negativen Funktionen $m(u,v)$, die einer isoperimetrischen Bedingung von der
Form
\[
\iint G(u,v)m(u,v)\,du\,dv=M
\]
genügen, diejenige zu bestimmen, die ein vierfaches Integral von der Form
\[
\Omega=\iiiint F(u,v;u',v')m(u,v)m(u',v')\,du\,dv\,du'\,dv'
\]
zu einem Minimum macht, wobei der Integrationsbereich für $u$, $v$ sowohl wie
für $u'$, $v'$ derselbe Bereich $\mathfrak A$ ist. Auch für dieses allgemeinere Problem lässt
sich das \textsc{Gauss}sche Verfahren durchführen. Für die erste Variation erhält man
\[
\begin{aligned}
\delta\Omega={}&\iiiint F(u,v;u',v')\bigl[m(u',v')\mu(u,v)\\
&\qquad+m(u,v)\mu(u',v')\bigr]\,du\,dv\,du'\,dv'.
\end{aligned}
\]
Durch Vertauschung der Bezeichnungen der beiden Reihen von Integrationsvariabeln und gleichzeitige Vertauschung der Integrationsordnungen im zweiten
Summanden rechts, — was der Anwendung des Satzes von Art. 19 beim
\textsc{Gauss}schen Problem entspricht —, lässt sich dieser Ausdruck auf die Form
bringen
\[
\delta\Omega=\iiiint K(u,v;u',v')m(u',v')\mu(u,v)\,du\,dv\,du'\,dv',
\]
wenn man zur Abkürzung
\[
F(u,v;u',v')+F(u',v';u,v)=K(u,v;u',v')
\]
setzt.
\par\noindent\hspace*{\parindent}Eine der \textsc{Gauss}schen Schlussweise ganz analoge Betrachtung führt dann
auf folgende \textls[100]{Integralgleichung erster Art} als erste notwendige Bedingung
des Minimums, wobei $\lambda$ die isoperimetrische Konstante bedeutet,
\[
\iint K(u,v;u',v')m(u',v')\,du'\,dv'=\lambda G(u,v),
\]
die in denjenigen Teilen der Fläche erfüllt sein muss, wo $m>0$, während
das Gleichheitszeichen durch $\BolzaEqualAboveGreater$ zu ersetzen ist in denjenigen Teilen, wo
$m=0$.
\par\noindent\hspace*{\parindent}\Xplace{orig-V-s47}6. Zusammenfassend können wir also sagen, dass in der \textsc{Gauss}schen
Arbeit die folgenden Punkte für die Variationsrechnung von besonderer
Wichtigkeit sind:
\par\noindent\hspace*{\parindent}1) dass hier bereits die später mit dem Namen \textsc{Dirichlet}sches Prinzip
bezeichnete Schlussweise angewandt wird;
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{541}{V 84}
\ArithmeticHead{84}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\noindent\hspace*{\parindent}2) dass hier ein eigenartiger Typus von Variationsproblemen behandelt
wird, der nicht auf eine Differentialgleichung, sondern auf eine Integralgleichung erster Art als erste notwendige Bedingung eines Extremums führt;
\par\noindent\hspace*{\parindent}3) dass hier wohl zum ersten Mal ein Variationsproblem mit einer Ungleichung als Nebenbedingung vorkommt;
\par\noindent\hspace*{\parindent}4) der Beweis des sogenannten \textsc{du Bois-Reymond}schen Lemmas.
\par\noindent\hspace*{\parindent}Es scheint jedoch nicht, dass die \textsc{Gauss}sche Arbeit, so nachhaltig auch
ihr Einfluss auf die Entwicklung der Potentialtheorie gewesen ist, eine nennenswerte Wirkung auf die Variationsrechnung ausgeübt hat.
\par\begin{center}\rule{.18\linewidth}{.3pt}\end{center}
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{541b}{V 84b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\ArithmeticHead{84}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\Needspace{7\baselineskip}\begin{center}\bfseries \Xplace{orig-V-h15}IV. Teil: Vereinzelte kürzere Anwendungen der Variationsrechnung.\end{center}\nopagebreak[4]
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-s48}\textls[100]{1. Fragment: Über das Extremum des Integrals} $\int n(x,y)\,ds$.\\
\small (Handbuch 21, S.~48. Werke, Bd. XI, 1.)\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss} leitet in diesem Fragment die \textsc{Euler}sche Differentialgleichung für
das ebene Variationsproblem
\[
\int n(x,y)\,ds=\mathrm{Min.},\quad ds=\sqrt{dx^2+dy^2}
\]
ab. Er betrachtet $x$ als die unabhängige Variable, sodass das Integral lautet
\[
\int n(x,y)\sqrt{1+p^2}\,dx,\quad p=\frac{dy}{dx}.
\]
\par\noindent\hspace*{\parindent}Als Resultat erhält er nach Einführung des Tangentenwinkels $\varphi$ die
Differentialgleichung in der Form
\begin{equation*}\tag{1}
\frac{\partial n}{\partial y}\cos\varphi-\frac{\partial n}{\partial x}\sin\varphi=n\frac{d\varphi}{ds},
\end{equation*}
d. h. also
\begin{equation*}\tag{2}
\frac{\partial n}{\partial y}\cos\varphi-\frac{\partial n}{\partial x}\sin\varphi=\frac{n}{r},
\end{equation*}
wo $\frac1r$ die Krümmung bedeutet.
\par\noindent\hspace*{\parindent}Eigentümlich ist bei der Ableitung einmal, dass \textsc{Gauss} nicht von der
fertig vorliegenden \textsc{Euler}schen Differentialgleichung für den allgemeinen Typus
\Xleaf{orig}{en}{542}{V 85}
\ArithmeticHead{85}{R}{VEREINZELTE ANWENDUNGEN DER VARIATIONSRECHNUNG.}\nobreak{}$\int f(x,y,p)\,dx$ Gebrauch macht, sondern sie für den besonderen Fall durch
Variation des Integrals und Anwendung der \textsc{Lagrange}schen partiellen Integration selbst ableitet, und andererseits die Einführung des Tangentenwinkels $\varphi$.
\par\noindent\hspace*{\parindent}Auf die Differentialgleichung (2) wird man auch unmittelbar geführt,
wenn man das Problem in Parameterdarstellung ansetzt und dafür die \textsc{Weierstrass}sche Form der \textsc{Euler}schen Differentialgleichung hinschreibt.
\par\noindent\hspace*{\parindent}Die Differentialgleichung (2) findet sich in etwas veränderter Form bei
\textsc{Jellett}\begingroup\GPbothways{orig-381}\footnote{\textit{An elementary Treatise on the Calculus of Variations}, Dublin 1850, S.~140.}\endgroup{} wieder, der statt des Tangentenwinkels die Winkel der Kurvennormale mit den beiden Koordinatenachsen einführt. Das Resultat von \textsc{Jellett} hat dann schliesslich W. \textsc{Thomson}\begingroup\GPbothways{orig-382}\footnote{\textit{Isoperimetrical Problems}, Nature 1894, S.~517; vgl. auch v. \textsc{Schrutka}, \textit{Die ökonomischste Trassenführung für den Fall, dass die Kosten für den laufenden Kilometer mit dem Orte wechseln}, Österreichische
Wochenschrift für den öffentlichen Baudienst, Heft 37 (1911), S.~1—8.}\endgroup{} in die einfache Form setzt:
\[
\frac1r=\frac{\partial\log n}{\partial\nu},
\]
wo $\nu$ diejenige Richtung der Kurvennormale bedeutet, die aus der positiven
Tangentenrichtung durch eine positive Drehung um $\frac\pi2$ hervorgeht.
\par\noindent\hspace*{\parindent}Wie aus der Wahl des Buchstabens $n$ hervorgeht, hat \textsc{Gauss} ohne Zweifel
die Anwendung des Problems auf die Bestimmung der Bahn des Lichtes in
einem durchsichtigen Medium mit stetig veränderlichem Brechungsindex $n$ im
Auge gehabt.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{542b}{V 85b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{2}
\ArithmeticHead{85}{R}{VEREINZELTE ANWENDUNGEN DER VARIATIONSRECHNUNG.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-s49}\textls[100]{2. Über die elastische Kurve.}\\
\small (Einzelner Zettel, Werke, Bd. XI 1.)\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Daniel Bernoulli} hatte zuerst das Prinzip aufgestellt und \textsc{Euler}\begingroup\GPbothways{orig-383}\footnote{\textsc{Euler}, \textit{Methodus inveniendi} etc., Lausanne 1744, S.~246: »Cum \textsc{Daniel Bernoulli} mihi indicasset
se universam vim, quae in lamina elastica incurvata insit, una quadam formula quam \textls[120]{vim potentialem}
appellat, complecti posse; hancque expressionem in curva elastica minimam esse oportere; .\ .\ .«.}\endgroup{} mitgeteilt, dass die elastische Kurve als Gleichgewichtslage einer elastischen Lamelle die potentielle Energie (»vis potentialis«) der Lamelle, d. h. das Integral
\begin{equation*}\tag{3}
\int\frac{ds}{\rho^2}
\end{equation*}
zu einem Minimum machen muss, wobei $\rho$ den Krümmungsradius, $ds$ das
\Xleaf{orig}{en}{543}{V 86}
\ArithmeticHead{86}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}Bogenelement der Kurve bedeutet. Hieran anknüpfend hatte dann \textsc{Euler} im
Anhang zu seiner \textit{Methodus inveniendi lineas curvas maximi minimive proprietate
gaudentes} (S.~245—310) seine allgemeinen Methoden auf das Variationsproblem
angewandt: Unter allen (ebenen) Kurven derselben Länge, die nicht nur durch
zwei gegebene Punkte $A$ und $B$ hindurchgehen, sondern auch in diesen
Punkten von gegebenen Geraden berührt werden, diejenige zu bestimmen, die
das Integral (3) zu einem Minimum macht. In rechtwinkligen Koordinaten
$x,y$ mit $x$ als unabhängiger Variabeln nimmt die Aufgabe die Form an: Das
Integral
\[
\int\frac{q^2\,dx}{(1+p^2)^{\frac52}},\quad p=\frac{dy}{dx},\quad q=\frac{d^2y}{dx^2},
\]
zu einem Minimum zu machen mit der isoperimetrischen Nebenbedingung
\[
\int\sqrt{1+p^2}\,dx=S.
\]
\par\noindent\hspace*{\parindent}Da $x$ und $y$ nicht unter dem Integralzeichen vorkommen, so lassen sich
zwei Integrale der \textsc{Euler}schen Differentialgleichung nach einer allgemeinen,
von \textsc{Euler} herrührenden Bemerkung unmittelbar angeben; eine weitere Integration führt \textsc{Euler} auf die Gleichung
\begin{equation*}\tag{4}
\frac{2\sqrt{\alpha\sqrt{1+p^2}+\beta p+\gamma}}{(1+p^2)^{\frac14}}=\beta x-\gamma y+\delta,
\end{equation*}
worin $\alpha$ die isoperimetrische Konstante, $\beta$, $\gamma$ und $\delta$ Integrationskonstanten sind.
Diese Gleichung vereinfacht er dadurch, dass er durch passende Wahl des
Koordinatensystems $\gamma$ und $\delta$ zum Verschwinden bringt. Die Auflösung der
so vereinfachten Gleichung (4) nach $p$ gibt dann das Resultat in der bekannten Form
\[
dy=\frac{(x^2+b)\,dx}{\sqrt{a^4-(x^2+b)^2}}.
\]
\par\noindent\hspace*{\parindent}Hieraus leitet \textsc{Euler} die Gestalt der elastischen Kurve ab, wobei er im
ganzen neun verschiedene Fälle unterscheidet. Lässt man die Grenzfälle bei
Seite, so subsummieren sich alle unter zwei Hauptfälle, die elastische Kurve
mit Wendepunkten und diejenige ohne Wendepunkte.
\par\noindent\hspace*{\parindent}In dem vorliegenden Fragment gibt nun \textsc{Gauss} eine Lösung desselben
Variationsproblems, die an Eleganz wohl nicht zu übertreffen ist. Indem er
\Xleaf{orig}{en}{544}{V 87}
\ArithmeticHead{87}{R}{VEREINZELTE ANWENDUNGEN DER VARIATIONSRECHNUNG.}\nobreak{}einerseits die Bogenlänge $s$ als unabhängige Variable und andererseits den
Tangentenwinkel $\varphi$ als unbekannte Funktion einführt\begingroup\GPbothways{orig-384}\footnote{Denselben Kunstgriff hat M. \textsc{Born} in seiner Dissertation »\textit{Untersuchungen über die Stabilität der
elastischen Linie in Ebene und Raum}« (Göttingen 1906) S.~15, angewandt. Vgl. auch die Behandlung des
Problems bei \textsc{Kneser}, \textit{Lehrbuch der Variationsrechnung} (1900), S.~223—226.}\endgroup, gelingt es ihm, das
Problem auf ein isoperimetrisches Problem vom einfachsten Typus mit zwei
isoperimetrischen Bedingungen zurückzuführen, bei denen unter dem Integralzeichen nur eine unbekannte Funktion und ihre erste Ableitung vorkommen.
Das gegebene Problem geht nämlich dadurch in die Aufgabe über, $\varphi$ als
Funktion von $s$ so zu bestimmen, dass das Integral
\[
\int_0^S\left(\frac{d\varphi}{ds}\right)^2ds
\]
ein Minimum wird mit den beiden isoperimetrischen Bedingungen
\[
\int_0^S\cos\varphi\,ds=x_1-x_0,\quad\int_0^S\sin\varphi\,ds=y_1-y_0.
\]
und der Anfangsbedingung:
\[
\varphi(0)=\varphi_0,\quad\varphi(S)=\varphi_1,
\]
wobei $x_0,y_0$ und $x_1,y_1$ die Koordinaten der gegebenen Punkte und $\varphi_0$ und $\varphi_1$
die gegebenen Anfangs-, bezw. Endrichtungen bedeuten. Hieraus folgt die
Differentialgleichung
\[
\frac{d^2\varphi}{ds^2}+A\cos\varphi+B\sin\varphi=0,
\]
wobei $A$ und $B$ die beiden isoperimetrischen Konstanten sind. Eine erste
Integration liefert die Gleichung
\[
\frac1\rho=-Ax-By-C,
\]
in der durch passende Wahl des Koordinatensystems bewirkt werden kann, dass
\[
A=0,\quad C=0,\quad B>0.
\]
Eine zweite Integration liefert dann die Gleichung
\begin{equation*}\tag{5}
\cos\varphi=\frac B2\,y^2+D,
\end{equation*}
\Xleaf{orig}{en}{545}{V 88}
\ArithmeticHead{88}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}die mit der in der oben angegebenen Weise vereinfachten \textsc{Euler}schen Gleichung (4) bei passendem Wechsel der Bezeichnung identisch wird.
\par\noindent\hspace*{\parindent}Hier wäre nun eine Fallunterscheidung nötig gewesen, je nachdem die
Integrationskonstante $D$, die stets $\EqualAboveLess1$ ist, grösser-gleich oder kleiner als $-1$
ist. Indem \textsc{Gauss} $D=\cos2\vartheta$ ansetzt, beschränkt er sich auf den ersten der
beiden Fälle, den er dann auf elliptische Integrale zurückführt. Setzt man
in den \textsc{Gauss}schen Formeln
\[
u=\frac\pi2-\psi,\quad\sin\vartheta=k,
\]
so gehen sie in die übliche Darstellung der Elastica mit Wendepunkten über.
\par\noindent\hspace*{\parindent}Für die Untersuchung des von \textsc{Gauss} bei Seite gelassenen zweiten Falles
$D<-1$ setze man in der Gleichung (5) $\frac\varphi2=\psi$, $\frac2{1-D}=k^2$; dann liefert ein
dem von \textsc{Gauss} für den ersten Fall angewandten analoges Verfahren die üblichen Formeln für die Elastica ohne Wendepunkte.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{orig}{en}{545b}{V 88b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{4}
\ArithmeticHead{88}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-V-s50}\textls[100]{3. Über den homogenen Körper grösster Attraktion}\\
\textls[100]{bei gegebener Masse.}\\
\small (Handbuch 16, Bb, S.~107, Werke, Bd. XI 1.)\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss} gibt hier in gedrängter Kürze mit nur wenig Beweisandeutungen
die Lösungen der folgenden \textls[120]{vier Aufgaben}:
\begin{list}{\arabic{enumi})}{\usecounter{enumi}\setlength{\leftmargin}{2.4em}\setlength{\itemsep}{0pt}\setlength{\topsep}{0pt}}
\item Bestimmung des homogenen Körpers von gegebener Masse und grösster
Anziehung auf einen gegebenen Punkt in gegebener Richtung unter
Voraussetzung des \textsc{Newton}schen Anziehungsgesetzes;
\item Vergleichung der Anziehung dieses Körpers mit derjenigen einer Kugel
von gleicher Masse;
\item Bestimmung des Sphäroids von gegebener Masse und grösster Anziehung auf einen seiner Pole;
\item Vergleichung der Anziehung dieses Sphäroids mit derjenigen einer
Kugel von der gleichen Masse.
\end{list}
\par\noindent\hspace*{\parindent}Am Schluss bemerkt \textsc{Gauss}: »Eine ähnliche Untersuchung soll von Herrn
\textsc{Playfair} im VI. Band der Transactions of the Royal Society of Edinburgh
angestellt sein (1812)«. Diese Bemerkung stützt sich auf einen ganz kurzen
Bericht über die Arbeit von J. \textsc{Playfair} in den Göttinger Gelehrten Anzeigen
\Xleaf{orig}{en}{546}{V 89}
\ArithmeticHead{89}{R}{VEREINZELTE ANWENDUNGEN DER VARIATIONSRECHNUNG.}\nobreak{}für 1818, S.~860, aus dem wenig mehr zu ersehen war, als was der Titel der
\textsc{Playfair}schen Arbeit, (die übrigens schon im Jahr 1807 vor der Gesellschaft
gelesen worden war), besagte: \textit{Of the Solids of Greatest Attraction, or those
which, among all the Solids that have certain Properties, attract with the greatest
Force in a given Direction.} \textsc{Gauss}’ Vermutung war richtig: \textsc{Playfair} beschäftigt
sich in der Tat in der angegebenen Arbeit unter anderem mit den drei ersten
der oben aufgeführten Aufgaben und löst sie, wie wir sehen werden, — mit
einer Ausnahme — richtig. —
\par\noindent\hspace*{\parindent}Die \textls[120]{erste Aufgabe} erledigt \textsc{Gauss} durch die lakonische Bemerkung:
»Man überzeugt sich leicht, dass jedes Teilchen an der Oberfläche des Körpers
grösster Anziehung gleich starke Anziehung beitragen muss. Daher entsteht
der Körper durch Umdrehung einer Kurve, deren Gleichung ist
\begin{equation*}\tag{6}
\frac{\cos u}{rr}=A\text{\GPmarkat{orig-385}{\textsuperscript{5)}}«}.
\end{equation*}
\setcounter{footnote}{5}\begingroup\GPplainnote{orig-385}\footnotetext{Um Übereinstimmung mit den bei \textsc{Gauss} weiter folgenden Formeln für die Masse und die Anziehung dieses Körpers herzustellen, müsste hier $\frac1{A^2}$ statt $A$ geschrieben werden.}\endgroup{}
Dabei sind $r,u$ Polarkoordinaten mit dem gegebenen Punkt als Pol und der
gegebenen Richtung als Achse.
\par\noindent\hspace*{\parindent}Gemeint ist hier ohne Zweifel dieselbe Überlegung, durch die bereits
R. J. \textsc{Boscovich}\begingroup\GPbothways{orig-386}\footnote{\textit{Problema mecanicum de solido maximae attractionis}, Memorie sopra la fisica e istoria naturale di
diversi valentuomini, T. I, Lucca 1743, S.~63—88 (auf der Landesbibliothek in Stuttgart vorhanden). Die
Aufgabe war \textsc{Boscovich} zwei Jahre vorher von \textsc{De Montigni} gestellt worden, und zwar in folgender
Fassung: »Data quantitate materiae punctum attrahentis, in quacunque lege distantiarum invenire solidum
ipsam continens, quod maxime omnium attrahat ipsum punctum positum in axe solidi producto ad datam
distantiam ab ipsius solidi vertice propiore«. \textsc{Boscovich} gibt an, dass er die im Text geschilderte »geometrische« Lösung ohne Mühe gefunden habe, dass ihm dagegen die Lösung derselben Aufgabe mittels
Integralrechnung grosse Schwierigkeiten bereitet habe. Auch diese zweite »analytische« Lösung, die auf
\textsc{Jakob Bernoulli}s Methode der Variation zweier benachbarter Ordinaten der Meridiankurve gegründet ist,
zeichnet sich durch grosse Einfachheit und Eleganz aus und zeigt deutlich den inneren Zusammenhang
zwischen der geometrischen und der analytischen Lösung. Am Schluss seiner Arbeit hebt \textsc{Boscovich} als
Vorzug der geometrischen Methode vor der analytischen hervor, dass die erstere auch auf den Fall anwendbar sei, wo die zur Vergleichung herangezogenen Körper nicht auf Rotationskörper beschränkt werden.}\endgroup{} (1743) die Aufgabe zunächst unter Beschränkung auf Rotationskörper in etwas modifizierter Formulierung und unter Annahme einer
beliebigen, nur von der Entfernung abhängigen Anziehungskraft gelöst hatte:
Angenommen die Anziehungskomponente in der Richtung der Achse wäre in
\Xleaf{orig}{en}{547}{V 90}
\ArithmeticHead{90}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}zwei Punkten der Oberfläche des Körpers grösster Anziehung verschieden, so
schneide man aus dem Körper ein kleines Stück in der Umgebung des Punktes
geringerer Anziehung heraus und lege es in der Umgebung des Punktes grösserer
Anziehung von aussen an den Körper an, so würde man einen Körper gleicher
Masse, aber grösserer Anziehung erhalten. \textsc{Boscovich} knüpft hieran zugleich
einen Hinlänglichkeitsbeweis, indem er bemerkt, dass im Falle, wo die Anziehungskraft mit abnehmender Entfernung zunimmt, die Anziehung auf den
gegebenen Punkt in der Richtung der Achse für Punkte im Innern des gefundenen Körpers grösser, für diejenigen ausserhalb kleiner ist als für Punkte
auf der Oberfläche, woraus folgt, dass jede Veränderung des Körpers bei gleich
bleibender Masse die Anziehung vermindert.
\par\noindent\hspace*{\parindent}Für den speziellen Fall des \textsc{Newton}schen Anziehungsgesetzes findet sich
der erste Teil dieses Schlusses wieder bei \textsc{Saint Jacques de Silvabelle}\begingroup\GPbothways{orig-387}\footnote{\textit{Problème: Supposant la loi d’attraction en raison inverse du carré de la distance, trouver la nature
du solide de la plus grande attraction}, Mémoires de Mathématiques et de Physiques, presentés à l’Académie
Royale des Sciences par divers Sçavans, Tome I, Paris 1750, S. XVII und 175/176. Die Arbeit ist datiert
7. Juli 1745.}\endgroup{} (1745),
die beiden Teile bei J. \textsc{Playfair} (1807), der zweite Teil bei K. H. \textsc{Schellbach}\begingroup\GPbothways{orig-388}\footnote{\textit{Probleme der Variationsrechnung}, Journal für die reine und angewandte Mathematik, Bd. 41 (1851),
S.~343—345.}\endgroup{} (1851). Alle diese Autoren, \textsc{Gauss} inbegriffen, scheinen unabhängig
von einander auf diese Lösung des Problems ohne Variationskalkül gekommen
zu sein.
\par\noindent\hspace*{\parindent}Schliesslich hat neuerdings \textsc{Spijker}\begingroup\GPbothways{orig-389}\footnote{\textit{Der Körper grösster Anziehung eines Ellipsoides}, Dissertation, Zürich 1904.}\endgroup{} denselben Gedanken verwertet, um
allgemeiner ohne Benutzung der Variationsrechnung zu beweisen, dass die
Begrenzung desjenigen Körpers, der, als Integrationsbereich genommen, das
Integral $\iiint F_1(x,y,z)\,dx\,dy\,dz$ zu einem Extremum macht, während gleichzeitig das Integral $\iiint F_2(x,y,z)\,dx\,dy\,dz$ einen gegebenen Wert haben soll,
der Gleichung genügen muss
\[
F_1(x,y,z)-kF_2(x,y,z)=0,
\]
wo $k$ eine Konstante ist.
\par\noindent\hspace*{\parindent}Nachdem die Meridiankurve des Körpers grösster Anziehung gefunden
ist, bietet die \textls[120]{zweite Aufgabe}, die Berechnung des Verhältnisses der \Xleaf{orig}{en}{548}{V 91}
\ArithmeticHead{91}{R}{VEREINZELTE ANWENDUNGEN DER VARIATIONSRECHNUNG.}\nobreak{}Anziehung dieses Körpers auf den gegebenen Punkt zur Anziehung einer Kugel
von gleicher Masse auf einen Punkt ihrer Oberfläche, keine Schwierigkeiten.
\textsc{Gauss} findet für das Verhältnis den Wert $3:\sqrt[3]{25}=1{,}025985$. Dasselbe Resultat gibt er auch in einer Fussnote zur Einleitung seiner \textit{Principia generalia
theoriae figurae fluidorum in statu aequilibrii}\begingroup\GPbothways{orig-390}\footnote{Werke, Bd. V, S.~31.}\endgroup{} (1829), und zwar ausdrücklich als
ein bekanntes Resultat, aber ohne Literaturnachweisung. Das bezieht sich
ohne Zweifel darauf, dass \textsc{Playfair}\begingroup\GPbothways{orig-391}\footnote{loc. cit., S.~198.}\endgroup{} in der oben zitierten Arbeit, die wohl
inzwischen \textsc{Gauss} zu Gesicht gekommen war, dasselbe Resultat abgeleitet
hatte. Später ist derselbe Satz nochmals von \textsc{Schellbach}\begingroup\GPbothways{orig-392}\footnote{loc. cit. 8), S.~345.}\endgroup{} bewiesen worden
und ist dann in die Lehrbücher übergegangen\begingroup\GPbothways{orig-393}\footnote{\textsc{Moigno-Lindelöf}, \textit{Calcul des variations}, Paris 1861, S.~247.}\endgroup. —
\par\noindent\hspace*{\parindent}Um die \textls[120]{dritte Aufgabe} zu lösen, die Bestimmung des Sphäroids von
gegebener Masse und grösster Anziehung im Pol, bezeichnet \textsc{Gauss} das Verhältnis der kleinen Achse des Sphäroids zur grossen Achse mit $\cos\varphi$ und berechnet dann das Verhältnis der Anziehung des Sphäroids im Pol zur Anziehung einer Kugel von gleicher Masse auf einen Punkt ihrer Oberfläche;
er findet dafür den Wert
\begin{equation*}\tag{7}
\frac{3\cos\varphi^{\frac53}}{\sin\varphi^3}(\operatorname{tg}\varphi-\varphi).
\end{equation*}
»Dieser Ausdruck wird ein Maximum für
\begin{equation*}\tag{8}
\varphi=\frac{9\operatorname{tg}\varphi+2\operatorname{tg}\varphi^3}{9+5\operatorname{tg}\varphi^2},
\end{equation*}
also für $\varphi=43^0\,59'\,2''$.« Hieraus berechnet dann \textsc{Gauss} noch das Verhältnis
der beiden Anziehungen zu $1{,}02204$ (\textls[120]{vierte Aufgabe}).
\par\noindent\hspace*{\parindent}Mit derselben Aufgabe hatte sich auch bereits \textsc{Playfair}\begingroup\GPbothways{orig-394}\footnote{loc. cit., S.~220—225.}\endgroup{} beschäftigt: Er
führt ebenfalls den Winkel $\varphi$ ein, berechnet dann die Anziehung des Sphäroids von der gegebenen Masse $\frac{4\pi n^3}3$ auf einen der Pole, die sich von dem
\textsc{Gauss}schen Ausdruck (7), wie a priori klar ist, nur um den konstanten Faktor
$\frac{4\pi n}3$ unterscheidet, und wird so zu derselben Gleichung (8) für $\varphi$ geführt wie
\Xleaf{orig}{en}{549}{V 92}
\ArithmeticHead{92}{L}{BOLZA, GAUSS UND DIE VARIATIONSRECHNUNG.}\nobreak{}\textsc{Gauss}. Hier begnügt er sich nun aber, ohne zu untersuchen, ob die Gleichung noch weitere Wurzeln besitzt, mit der auf der Hand liegenden Lösung
$\varphi=0$, von der er, ohne auf eine Untersuchung der zweiten Ableitung einzugehen, behauptet, dass sie das Maximum liefert. So gelangt er im Gegensatz zu \textsc{Gauss} zu dem Resultat, dass die Kugel unter allen Sphäroiden von
gleicher Masse die grösste Anziehung auf einen Punkt im Pol ausübt.
\par\noindent\hspace*{\parindent}Mit Rücksicht auf diesen Widerspruch mag hier eine Diskussion der
Maximalaufgabe Platz finden. Führt man mit \textsc{Playfair} statt des Winkels $\varphi$
die Grösse $t=\operatorname{tg}\varphi$ ein, so geht der Ausdruck für die Anziehung des Sphäroids von der Masse $\frac{4\pi n^3}3$ in einem seiner Pole über in
\[
F(t)=\frac{4\pi n(1+t^2)^{\frac23}(t-\operatorname{Arc\,tg}t)}{t^3}.
\]
Für die Ableitung ergibt sich hieraus
\[
F'(t)=\frac{4\pi n}3\,\frac{(9+5t^2)\operatorname{Arc\,tg}t-(9t+2t^3)}{t^4(1+t^2)^{\frac13}}
\]
und daraus als Bedingung für ein Extremum
\[
f(t)\equiv\operatorname{Arc\,tg}t-\frac{9t+2t^3}{9+5t^2}=0
\]
in Übereinstimmung mit der Gleichung (8) von \textsc{Gauss} und \textsc{Playfair}. Da nun
\[
f'(t)=\frac{2t^4(3-5t^2)}{(1+t^2)(9+5t^2)^2},
\]
so schliesst man, dass während $t$ von $0$ bis $\infty$ wächst, die Funktion $f(t)$ von
$0$ anfangend bis zu einem positiven, für $t=\sqrt{\frac35}$ erreichten Maximalwert zunimmt und von da an bis $-\infty$ beständig abnimmt, also noch einmal verschwinden muss für einen Wert $t_0$, der etwas kleiner als $1$ sein muss, da
$f(1)=-0{,}0003$. Hieraus folgt dann, dass die Funktion $F(t)$ für $t=0$ ein
(relatives) Minimum, für $t=t_0$ das (absolute) Maximum besitzt, in Übereinstimmung mit \textsc{Gauss}, während sich das Resultat von \textsc{Playfair} als unrichtig
erweist.
\par\noindent\hspace*{\parindent}Ganz analoge Formeln gelten für das verlängerte Rotationsellipsoid. Setzt
man hier das Verhältnis der Polarachse zur Äquatorialachse gleich $\cosh\varphi$, so
erhält man für die Anziehung des verlängerten Rotationsellipsoids von der
\Xleaf{orig}{en}{550}{V 93}
\ArithmeticHead{93}{R}{VEREINZELTE ANWENDUNGEN DER VARIATIONSRECHNUNG.}\nobreak{}Masse $\frac{4\pi n^3}3$ im Pol den Ausdruck
\[
F=\frac{4\pi n\cosh\varphi^{\frac53}(\varphi-\tanh\varphi)}{\sinh\varphi^3},
\]
aus dem bei ganz analoger Behandlung folgt, dass die Anziehung beständig
abnimmt, während $\varphi$ von $0$ bis $\infty$ wächst, ein Resultat, das \textsc{Playfair} am
Schluss seiner Untersuchung als Vermutung ausspricht.
\begin{center}\small SCHLUSSBEMERKUNG.\end{center}
{\small\noindent\hspace*{\parindent}Bei der Abfassung des vorstehenden Aufsatzes habe ich mich in weitgehendem Masse der Unterstützung von F. \textsc{Klein}, A. \textsc{Kneser}, G. \textsc{Prange}, L. \textsc{Schlesinger} und P. \textsc{Stäckel} ($\dagger$) zu erfreuen gehabt,
die teils durch Mitlesen der Korrekturen, teils durch wertvolle Literaturnachweise und kritische Bemerkungen
die Arbeit wesentlich gefördert haben. Allen diesen Herren sei auch an dieser Stelle mein herzlichster Dank
ausgesprochen.\hfill\textsc{Bolza}.\par}
\begin{center}\rule{3.5cm}{.25pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\Xleaf{orig}{en}{551}{V 94}

\begin{center}\bfseries Inhaltsangabe.\end{center}
\small
\Xdivision{orig-V-h1}{\textbf{I. Teil: Die Principia generalia theoriae figurae fluidorum in statu aequilibrii.}}
\Xdivision{orig-V-h2}{\textit{I. Abschnitt: Überblick über die Geschichte der Extrema von Doppelintegralen vor Gauss.}}
\Xhist{orig-V-s1}{1.}{Extrema von Doppelintegralen bei festem Integrationsbereich: \textsc{Lagrange} und \textsc{Euler}}{Seite 4}
\Xhist{orig-V-s2}{2.}{Allgemeine Charakterisierung der Methode der Variation der Grenzen und der Methode der Variation der unabhängigen Variabeln}{— 6}
\Xdivision{orig-V-s3}{A) Methode der Variation der Grenzen:}
\Xhist{orig-V-s3}{3.}{Die erste \textsc{Ohm}sche Fundamentalformel}{— 7}
\Xhist{orig-V-s4}{4.}{Die zweite \textsc{Ohm}sche Fundamentalformel}{— 9}
\Xhist{orig-V-s5}{5.}{Schwäche der Methode der Variation der Grenzen}{— 10}
\Xdivision{orig-V-s6}{B) Methode der Variation der unabhängigen Variabeln:}
\Xhist{orig-V-s6}{6.}{Methode der Variation der unabhängigen Variabeln bei einfachen Integralen}{— 12}
\Xhist{orig-V-s7}{7.}{\textsc{Euler}s erster Versuch der Ausdehnung auf Doppelintegrale}{— 14}
\Xhist{orig-V-s8}{8.}{Die \textsc{Lagrange}sche Fundamentalformel}{— 16}
\Xhist{orig-V-s9}{9.}{\textsc{Poisson}s Beweis derselben}{— 18}
\Xdivision{orig-V-h5}{\textit{II. Abschnitt: Die Gausssche Arbeit „Principia generalia theoriae figurae fluidorum in statu aequilibrii“.}}
\Xhist{orig-V-s10}{10.}{Das \textsc{Gauss}sche Variationsproblem. Vorbemerkungen}{— 20}
\Xdivision{orig-V-h6}{A) Aufstellung der ersten Variation.}
\Xhist{orig-V-s11}{11.}{Aufstellung der ersten Variation $\delta U$ des Flächeninhalts}{— 23}
\Xhist{orig-V-s12}{12.}{Bedeutung der \textsc{Gauss}schen Methode für die allgemeine Variationsrechnung}{— 25}
\Xhist{orig-V-s13}{13.}{Berechnung von $\delta s$, $\delta\int z\,ds$, $\delta T$}{— 27}
\Xdivision{orig-V-h7}{B) Umformung der ersten Variation durch partielle Integration.}
\Xhist{orig-V-s14}{14.}{Die \textsc{Gauss}sche Form der \textsc{Green}schen Formel}{— 29}
\Xhist{orig-V-s15}{15.}{Prioritätsfrage zwischen \textsc{Gauss} und \textsc{Green}}{— 31}
\Xhist{orig-V-s16}{16.}{Die \textsc{Green}sche Formel bei \textsc{Bordoni} und \textsc{Poisson}}{— 32}
\Xhist{orig-V-s17}{17.}{Die \textsc{Gauss}sche Formel für $\delta W$}{— 34}
\Xdivision{orig-V-h8}{C) Die partielle Differentialgleichung für die Flüssigkeitsoberfläche und die Randbedingung.}
\Xhist{orig-V-s18}{18.}{Ableitung der partiellen Differentialgleichung}{— 35}
\Xhist{orig-V-s19}{19.}{Ableitung der Randbedingung}{— 37}
\Xhist{orig-V-s20}{20.}{Bedeutung der \textsc{Gauss}schen Resultate für die allgemeine Theorie; die Randbedingung bei \textsc{Bordoni} und \textsc{Poisson}}{— 38}
\Xhist{orig-V-s21}{21.}{Mögliche Einwände gegen die \textsc{Gauss}sche Schlussweise}{— 40}
\Xdivision{orig-V-h9}{\textit{III. Abschnitt: Wirkungen der Gaussschen Arbeit:}}
\Xhist{orig-V-s22}{22.}{Wirkung der \textsc{Gauss}schen Arbeit auf die allgemeine Theorie der Extrema von Doppelintegralen}{— 42}
\par\Needspace{3\baselineskip}\Xleaf{orig}{en}{552}{V 95}
\ArithmeticHead{95}{R}{INHALTSANGABE.}
\Xhist{orig-V-s23}{23.}{Ableitung der \textsc{Gauss}schen Resultate aus der allgemeinen Theorie: \textsc{Pagani}, \textsc{Mainardi}, \textsc{Jellett}}{Seite 44}
\Xhist{orig-V-s24}{24.}{Geometrische Beweise der \textsc{Gauss}schen Resultate: \textsc{Bertrand}, \textsc{Lamarle}, \textsc{Weber}}{— 45}
\Xhist{orig-V-s25}{25.}{Lösung des \textsc{Gauss}schen Problems in Parameterdarstellung: \textsc{Weber}, \textsc{Kneser}}{— 46}
\Xhist{orig-V-s26}{26.}{Methode der Berechnung von $\delta U$ von \textsc{Minkowski}}{— 48}
\Xhist{orig-V-s27}{27.}{Anwendungen der \textsc{Gauss}schen Formel für $\delta U$ auf Scharen von Minimalflächen: \textsc{Lamarle}, \textsc{Schwarz}}{— 50}
\Xdivision{orig-V-h10}{\textbf{II. Teil: Die Disquisitiones generales circa superficies curvas.}}
\Xdivision{orig-V-h11}{\textit{A. Die Differentialgleichung der geodätischen Linien.}}
\Xhist{orig-V-s28}{a)}{Die Fläche ist durch eine Gleichung gegeben}{— 52}
\Xhist{orig-V-s29}{b)}{Die Fläche ist in Parameterdarstellung gegeben}{— 54}
\Xhist{orig-V-s30}{\textit{B.}}{\textit{Die Sätze über geodätische Polar- und Parallelkoordinaten}}{— 55}
\Xdivision{orig-V-h12}{\hspace*{1em}1) Der Transversalensatz.}
\Xhist{orig-V-s31}{\hspace*{1em}a)}{Der \textsc{Gauss}sche Satz für geodätische Linien}{— 56}
\Xhist{orig-V-s32}{\hspace*{1em}b)}{Der \textsc{Kneser}sche Transversalensatz}{— 57}
\Xhist{orig-V-s33}{\hspace*{1em}c)}{Verwandte Sätze und weitere Verallgemeinerungen}{— 58}
\Xhist{orig-V-s34}{2)}{Beziehungen zum Unabhängigkeitssatz}{— 60}
\Xhist{orig-V-s35}{\hspace*{1em}a)}{Die \textsc{Gauss}schen Formeln}{— 61}
\Xhist{orig-V-s36}{\hspace*{1em}b)}{Die Untersuchungen von \textsc{Beltrami} und \textsc{Hilbert}}{— 62}
\Xhist{orig-V-s37}{\hspace*{1em}c)}{Verwandte Untersuchungen von \textsc{Hamilton} und weitere Verallgemeinerungen}{— 63}
\Xhist{orig-V-s38}{3)}{Der \textsc{Darboux}–\textsc{Kneser}sche Hinlänglichkeitsbeweis}{— 66}
\Xdivision{orig-V-h13}{\textit{C. Die geodätische Krümmung und der Satz von der Totalkrümmung.}}
\Xhist{orig-V-s39}{1)}{Die geodätische Krümmung und ihre Verallgemeinerung}{— 70}
\Xhist{orig-V-s40}{2)}{Der \textsc{Gauss}sche Satz über die Totalkrümmung und seine \textsc{Bonnet}sche Verallgemeinerung}{— 73}
\Xhist{orig-V-s41}{3)}{Die \textsc{Landsberg}sche Verallgemeinerung des \textsc{Gauss}-\textsc{Bonnet}schen Satzes}{— 74}
\Xdivision{orig-V-h14}{\textbf{III. Teil: Die Arbeit »Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs- und Abstossungskräfte.}}
\Xhist{orig-V-s42}{1.}{Formulierung des \textsc{Gauss}schen Variationsproblems}{— 77}
\Xhist{orig-V-s43}{2.}{A priori Beweis der Existenz einer Lösung}{— 77}
\Xhist{orig-V-s44}{3.}{Die Minimumsbedingung für die belegten Flächenteile}{— 79}
\Xhist{orig-V-s45}{4.}{Die Minimumsbedingung für die nicht belegten Flächenteile}{— 81}
\Xhist{orig-V-s46}{5.}{Charakterisierung des allgemeinen Typus von Variationsproblemen, welchem das \textsc{Gauss}sche Problem angehört}{— 82}
\Needspace{9\baselineskip}\Xhist{orig-V-s47}{6.}{Zusammenfassung}{— 83}
\Xdivision{orig-V-h15}{\textbf{IV. Teil: Vereinzelte kürzere Anwendungen der Variationsrechnung.}}
\Xhist{orig-V-s48}{1.}{Über das Extremum des Integrals $\int n(x,y)\,ds$}{— 84}
\Xhist{orig-V-s49}{2.}{Über die elastische Kurve}{— 85}
\Xhist{orig-V-s50}{3.}{Über den homogenen Körper von gegebener Masse und grösster Anziehung}{— 88}
\begin{center}\rule{3.5cm}{.25pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\Xleaf{orig}{en}{554}{s554}
\begin{center}
\setlength{\fboxsep}{1em}
\fbox{\begin{minipage}[c][7.6in][s]{.88\textwidth}
\hrule\vspace{1.8em}\centering
{\Large CARL FRIEDRICH GAUSS\par}
\vspace{2em}{\Huge WERKE\par}
\vspace{2em}ZEHNTEN BANDES ZWEITE ABTEILUNG\par
\vspace{1em}ABHANDLUNG 6\par
\vspace{4em}HERAUSGEGEBEN\par
\vspace{.8em}VON DER\par
\vspace{.8em}GESELLSCHAFT DER WISSENSCHAFTEN\par
\vspace{.8em}ZU\par
\vspace{.8em}{\large GÖTTINGEN\par}
\vfill{\small IN KOMMISSION BEI JULIUS SPRINGER IN BERLIN\par}
\vspace{.8em}1930\par
\end{minipage}}
\end{center}
\clearpage\NoSourceHead\pdfbookmark[0]{GAUSS ALS ZAHLENRECHNER VON PHILIPP MAENNCHEN}{orig-div-556-0}\hypertarget{orig-div-556-0}{}\zlabel{orig-div-556-0}\Xleaf{orig}{en}{556}{s556}
\begin{center}
\vspace*{.7in}{\Large GAUSS ALS ZAHLENRECHNER}\\[.8in]
VON\\[.8in]
{\large PHILIPP MAENNCHEN}
\end{center}
\vfill
\noindent\rule{\textwidth}{.3pt}\par
\begin{center}\small
Umgearbeiteter Abdruck des Aufsatzes: \textit{Die Wechselwirkung zwischen Zahlenrechnen und Zahlentheorie bei C. F. Gauss, Materialien für eine wissenschaftliche Biographie von Gauss}, gesammelt von \textsc{F. Klein, M. Brendel} und \textsc{L. Schlesinger}, Heft VII, 1918; Nachrichten von der Königl. Gesellschaft der Wissenschaften zu Göttingen, Mathematisch-physikalische Klasse, 1918.\\
Vorgelegt in der Sitzung vom 8. Februar 1918.
\end{center}
\noindent\rule{\textwidth}{.3pt}\par
\vspace{.7in}\noindent{\small X\textsubscript{2} Abh. 6.}\hfill{\small 1}\par
\clearpage\NoSourceHead\Xleaf{orig}{en}{558}{VI 3}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s1}{\large\bfseries Einleitendes.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Wenn man die Lebensarbeit des princeps mathematicorum überblickt, so
fällt neben der ausserordentlichen Vielseitigkeit und Tiefe wohl am meisten
die Tatsache auf, dass sich sehr viele Ergebnisse vorfinden, die durch zahlenmässiges Rechnen — und dazu häufig durch peinlich genaues Rechnen —
gewonnen worden sind. Und zwar sind es nicht nur Beispiele, die gewissermassen als Erläuterungen zu den von \textsc{Gauss} entdeckten allgemeinen Sätzen
dienen, sondern wir finden ganze Tafeln, deren Herstellung allein die Lebensarbeit manches Rechners vom gewöhnlichen Schlage ausfüllen würde. Dazu
kommt, dass diese Rechnungen und Tafeln auf Stellenzahlen ausgeführt sind,
die das in der Praxis erforderliche Mass weit übersteigen. Wir erwähnen
vorerst nur die Herstellung von Logarithmentafeln, die vollständige Dezimalbruchentwicklung der reziproken Werte aller Primzahlen und Primzahlpotenzen
innerhalb des ersten Tausenders\begingroup\GPbothways{orig-395}\footnote{Werke II, S.~411—434.}\endgroup, die Tafel der arithmetisch-geometrischen
Mittel\begingroup\GPbothways{orig-396}\footnote{Werke III, S.~403.}\endgroup, die Tabellen zur Cyklotechnie\begingroup\GPbothways{orig-397}\footnote{Werke II, S.~477—495.}\endgroup{} und das Bruchstück: \textit{Quadratorum
Myrias prima}\begingroup\GPbothways{orig-398}\footnote{Werke II, S.~504—505.}\endgroup.

Wie kommt es nun, dass \textsc{Gauss} nicht nur alle diese anscheinend so mühseligen und geisttötenden Rechnungen auszuführen vermochte, sondern dass
er auch noch Zeit übrig behielt zu seinen tiefdringenden Untersuchungen, zu
seiner praktischen Betätigung als Astronom, Geodät und Physiker, ja, dass
er sich sogar noch mit dem Versicherungswesen beschäftigen konnte, alles
Gegenstände, die wiederum einen ungeheuern Aufwand von Zahlenrechnung
nötig machten? Die Erklärung kann nur die folgende sein: Die Rechnungen
\Xleaf{orig}{en}{559}{VI 4}\ArithmeticHead{4}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}\nobreak{}waren für ihn weder mühselig, noch geisttötend, sondern \textsc{Gauss} benutzte, wo
es irgend anging, Vorteile, »artificia«, die sich ihm namentlich bei der Aufstellung von Tafeln sehr bald darboten und ihm die Fortführung der betreffenden Tabelle bedeutend erleichterten. Diese Vorteile erwiesen sich sehr
bald selbst wieder als Sonderfälle neuer zahlentheoretischer Sätze, und so gewann er beständig neues Material zu seinen Forschungen in der niederen und
höheren Zahlentheorie und zugleich immer wieder neue Mittel, um Zahlenrechnungen einfach und eigenartig zu erledigen.

Der Zweck der vorliegenden Arbeit ist, den Gedankengängen nachzuspüren, die sich bei der Rechenarbeit des Zahlengewaltigen abspielten, die
Rechenvorteile aufzudecken und zu begründen, die ihm ermöglichten, das
spielend zu bewältigen, was anderen Rechnern nur Mühe und Arbeit, aber
gewiss keine Freude gemacht hätte. Da nun häufig die Spuren der ursprünglichen Gedankengänge umsomehr verschwinden, je druckreifer eine Arbeit
wird, so mussten die Belege an der Urquelle gesucht werden, im handschriftlichen Nachlass. Dabei bestand zugleich die Absicht, die Entwicklungsstufen
festzustellen, die \textsc{Gauss}’ Rechenfertigkeit nach und nach durchlaufen hat.
Allein dieser Plan konnte nicht streng durchgeführt werden und zwar aus
zwei Gründen. Einmal zeigt \textsc{Gauss} als echtes Genie vieles Sprunghafte in
seiner Entwicklung, und dann wird die Sichtung des handschriftlichen Nachlasses nach entwicklungsgeschichtlichen Gesichtspunkten dadurch erschwert,
dass viele Blätter zweifellos in verschiedenen Lebensabschnitten des Meisters
immer wieder von neuem beschrieben worden sind, so dass die zeitliche Einordnung in vielen Fällen nicht gelingt. Immerhin war es möglich, auch nach
dieser Richtung hin einige Klarheit zu schaffen.
\endgroup
\begingroup
\ArithmeticHead{4}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s2}I.\\[3pt]{\large\textls[100]{Stufe der Empirie.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Dass \textsc{Gauss} sich zu Beginn seiner Forschertätigkeit mit umfangreichen
Zahlenrechnungen beschäftigte, ist nicht verwunderlich. Die Mathematiker
der damaligen Zeit waren vielfach Empiriker; sie ermittelten neue Sätze und
Eigenschaften von Zahlen und Funktionen vorwiegend durch Induktion, und
in einem gewissen naiven Entwicklungszustand betrachtete man einen Satz
\par\Xleaf{orig}{en}{560}{VI 5}\ArithmeticHead{5}{R}{I. STUFE DER EMPIRIE.}\nobreak{}schon als sichergestellt, wenn die gewählten Beispiele auf eine grössere Anzahl von Dezimalstellen stimmten.

Dass auch \textsc{Gauss} diesen Weg beschritt, lehrt uns z. B. das Bruchstück
einer Jugendübung, die er auf dem Deckblatt seines Exemplars von \textsc{Leistes}\begingroup\GPbothways{orig-399}\footnote{\textsc{Chr. Leiste}, \textit{Die Arithmetik und Algebra}, Wolfenbüttel 1790; im folgenden kurz als \textsc{Leiste} zitiert. Dieses Buch sollte ihm wohl ursprünglich als Vademecum dienen; er hat es sich daher auch mit Schreibpapier durchschiessen lassen. Sein Geist eilte jedoch so rasch über den Horizont dieses Buches hinaus, dass auf den Schreibseiten zumeist Dinge stehen, die mit dem gedruckten Text daneben keinerlei Beziehung haben.}\endgroup{}
\textit{Algebra} aufgezeichnet hat:
\[
\GaussNewcommand{\arraystretch}{1.7}
\begin{array}{r@{\quad}l}
[1]&1+\frac{1}{4}+\frac{1}{9}+\frac{1}{16}+\ldots=\frac{\pi^2}{6}\text{\GPmarkat{orig-400}{\textsuperscript{2)}}}\\\cline{2-2}
{}[2]&1+\frac{1}{9}+\frac{1}{25}+\frac{1}{49}+\ldots=\frac{\pi^2}{8}\text{\GPmarkat{orig-401}{\textsuperscript{3)}}}\\
{}[3]&\frac{1}{4}+\frac{1}{16}+\frac{1}{36}+\frac{1}{64}+\ldots=\frac{\pi^2}{24}\\\cline{2-2}
{}[4]&1+\frac{1}{16}+\frac{1}{49}+\frac{1}{100}+\ldots\\
{}[5]&\frac{1}{4}+\frac{1}{25}+\frac{1}{64}+\frac{1}{121}+\ldots\\
{}[6]&\frac{1}{9}+\frac{1}{36}+\frac{1}{81}+\frac{1}{144}+\ldots=\frac{\pi^2}{54}\\\cline{2-2}
{}[7]&1+\frac{1}{25}+\frac{1}{81}+\frac{1}{169}+\ldots=1{,}074833\text{\GPmarkat{orig-402}{\textsuperscript{4)}}}\\
{}[8]&\frac{1}{8}+\frac{1}{36}+\frac{1}{100}+\frac{1}{196}+\ldots=\frac{1}{32}\pi^2\\
{}[9]&\frac{1}{9}+\frac{1}{49}+\frac{1}{121}+\frac{1}{225}+\ldots=0{,}15886\\
{}[10]&\frac{1}{16}+\frac{1}{64}+\frac{1}{144}+\frac{1}{256}+\ldots=\frac{1}{96}\pi^2.\\\cline{2-2}
\end{array}
\]
\setcounter{footnote}{2}\begingroup\GPplainnote{orig-400}\footnotetext{Vergl. \textsc{Euler}, \textit{Introductio in analysin infinitorum}, 1748, t. 1, Cap. 10; \textsc{Leonhardi Euleri}, Opera omnia, ser. I, vol. VIII, S.~181.}\endgroup
\setcounter{footnote}{3}\begingroup\GPplainnote{orig-401}\footnotetext{Bei \textsc{Euler} a. a. O. bewiesen.}\endgroup
\setcounter{footnote}{4}\begingroup\GPplainnote{orig-402}\footnotetext{Der Wert 1,074833 wurde von uns durch eine gut konvergierende Reihenentwicklung geprüft und hat sich als richtig erwiesen. \textsc{Gauss} hat also damals schon mit der Behandlung schwach konvergierender Reihen Bescheid gewusst.}\endgroup
\noindent Diese Jugendübung gehört noch der empirischen Epoche an; Formel [1]
nimmt \textsc{Gauss} zum Ausgangspunkt für die Herleitung neuer Formeln. Und
zwar gelingt dies bei den Formeln [2], [3], [6], [8] und [10] durch Vergleichung
\Xleaf{orig}{en}{561}{VI 6}\ArithmeticHead{6}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}\nobreak{}mit der Ausgangsformel; dagegen nicht bei den übrigen. Darum ermittelt er bei [7] und [9] die Zahlenwerte auf einige Dezimalstellen und wird
jetzt vermutlich probiert haben, ob ein solcher Wert mit einem aliquoten
Teil einer Potenz von $\pi$ in Übereinstimmung zu bringen ist. — Das Problem
ist unerledigt geblieben, obgleich die Reihe der reziproken Quadrate in der
Abhandlung von 1812\begingroup\GPbothways{orig-403}\footnote{Werke III, S.~153.}\endgroup{} in der Theorie der $\Pi$-Funktion auftaucht; aber man
erkennt hier schon deutlich \textsc{Gauss}’ Geschicklichkeit in der übersichtlichen
Anordnung, die alle seine Arbeiten kennzeichnet.

Diese Gabe der übersichtlichen Darstellung offenbart sich auch in einer
andern Jugendübung (\textsc{Leiste}, S.~47):
\[
\GaussNewcommand{\arraystretch}{1.25}
\begin{array}{l@{\qquad}l}
\sqrt[3]{1{,}024}= &\\
\begin{array}[t]{r}
+1{,}00000\,00000\phantom{000000}\\
80000000\phantom{000000}\\
853333\phantom{0000}\\
2402953\\\hline
1{,}008000853573\phantom{0000}\\
64013657\phantom{0000}\\\hline
1{,}00793683992\phantom{00000}
\end{array}
&\begin{array}[t]{r}
-0{,}0000640000\phantom{000}\\
13653\phantom{0}\\
44
\end{array}
\end{array}
\]
\begin{center}also\end{center}
\[
\sqrt[3]{2}=1{,}2599210499.
\]
\par\noindent\hspace*{\parindent}Die Erklärung ist einfach:
\[
\sqrt[3]{2}=\sqrt[3]{\frac{2\mathpunct{.}8^3}{8^3}}
=\sqrt[3]{\frac{1024}{8^3}}=\frac{10}{8}(1{,}024)^{\frac{1}{3}}.
\]
\noindent Die Rechenvorteile, um mit Hilfe der Binomialreihe Quadrat- und Kubikwurzeln aus ganzen Zahlen auszuziehen, sind wohl vor \textsc{Gauss} gang und gäbe
gewesen; namentlich hat ja in dieser Hinsicht \textsc{Euler}\GPmarkat{orig-404}{\textsuperscript{1)}} ein grosses Geschick
entfaltet. Aber die praktische Art der Darstellung verdient Bewunderung, da
alles so übersichtlich angeordnet ist und die Zahl der Dezimalstellen ohne
Mühe nach Belieben vermehrt werden kann.
\setcounter{footnote}{2}\begingroup\GPplainnote{orig-404}\footnotetext{\textsc{L. Euler}, \textit{De inventione quotcunque mediarum proportionalium citra radicum extractionem}, Novi Comment. acad. Petrop. 14 (1769): I, 1770, S.~188—214; \textit{Comment. arithm.} 1, 1849, S.~401—413; \textsc{Leonhardi Euleri}, Opera omnia, ser. I, vol. VI, S.~240.}\endgroup
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{562}{VI 7}\ArithmeticHead{7}{R}{I. STUFE DER EMPIRIE.}
\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Um andere uns erhaltene Jugendübungen richtig zu würdigen, sei noch
folgendes vorausgeschickt:

\textsc{Gauss} hat schon in früher Jugend mit zwei Problemen gleichsam gespielt,
die ihn sein ganzes Leben hindurch beschäftigt haben und für seine Entwicklung bedeutungsvoll geworden sind. Diese Probleme sind das arithmetisch-geometrische Mittel und das Fortschreitungs- bezw. Verteilungsgesetz der Primzahlen. Bei der rechnerischen Beschäftigung mit beiden Problemen spielten
die Logarithmen eine wichtige Rolle. Nun waren dem 14jährigen \textsc{Gauss}
1791 von Gönnern einige mathematische Bücher geschenkt worden, darunter
die Logarithmentafel von \textsc{Schulze}\begingroup\GPbothways{orig-405}\footnote{\textsc{J. C. Schulze}, \textit{Neue und erweiterte Sammlung logarithmischer .\, .\, .\enspace .\, .\, . Tafeln}, I, II, Berlin 1778.}\endgroup, in der die dekadischen Logarithmen auf
7 Stellen und die natürlichen (hyperbolischen) Logarithmen der Primzahlen
bis 10000 durch die unermüdliche Arbeit des Artillerieoffiziers \textsc{Wolfram} auf
48 Dezimalstellen berechnet waren. Dies war die erste Logarithmentafel, die
\textsc{Gauss} in die Hände bekam; vorher hat er sich vermutlich ohne Logarithmen
oder mit selbstentworfenen Tabellen beholfen. Entwürfe zu Logarithmentabellen beschäftigen ihn auch später, und es wurde ja schon in der Einleitung auf seine selbstbearbeiteten Logarithmentafeln hingewiesen. Bei der
Bearbeitung solcher Logarithmentabellen geht er auch äusserst praktische
Wege, wenn auch schon ganz ähnliche Überlegungen von \textsc{Huygens} vorausgingen, die \textsc{Gauss} aber damals noch unbekannt waren. Ein Stück der Tabelle, die sich Werke II, S.~502 findet, soll als Probe hier wiedergegeben
werden:
\[
\GaussNewcommand{\arraystretch}{1.65}
\begin{array}{l@{\quad}c@{\quad}l}
a,&\frac{81}{8}&\frac{81}{80}\left(\frac{3^4}{2^4\mathpunct{.}5}\right)\\
b,&\frac{41}{4}&\frac{6561}{6560}\left(\frac{3^8}{2^5\mathpunct{.}5\mathpunct{.}41}\right)\\
c,&2&\frac{1025}{1024}\left(\frac{5^2\mathpunct{.}41}{2^{10}}\right)\\
\multicolumn{3}{c}{.\quad .\quad .\quad .\quad .\quad .\quad .\quad .}
\end{array}
\]
\noindent Das Wesentliche ist, wie man sieht, dass Zähler und Nenner um 1 verschieden sind, so dass die Logarithmenreihe stark konvergiert. Dabei sind
solche Zahlen gewählt, dass jeder neue Bruch höchstens einen neuen Primfaktor liefert. In dem obigen Stück der Tabelle liefert $c$ sogar überhaupt
keinen neuen Primfaktor. Bildet man $\frac{a^2}{bc}$, so ergibt sich:
\Xleaf{orig}{en}{563}{VI 8}\ArithmeticHead{8}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\[
\frac{a^2}{bc}=\frac{3^8}{2^8\mathpunct{.}5^2}\mathpunct{.}
\frac{2^5\mathpunct{.}5\mathpunct{.}41}{3^8}\mathpunct{.}
\frac{2^{10}}{5^2\mathpunct{.}41}=\frac{2^{10}}{10^3}.
\]
\noindent Nun kann man bequem den dekadischen Logarithmus von 2 bestimmen:
\[
10\mathpunct{.}\log 2-3=2\log a-\log b-\log c,
\]
\noindent also
\[
\begin{aligned}
\log 2={}&\frac{1}{10}\Bigl\{3+M\Bigl[2\Bigl(\frac{1}{81}-\frac{1}{2\mathpunct{.}81^2}+\frac{1}{3\mathpunct{.}81^3}-\ldots\Bigr)-\\
&\qquad-\Bigl(\frac{1}{6560}-\frac{1}{2\mathpunct{.}6560^2}+\ldots\Bigr)
-\Bigl(\frac{1}{1024}-\frac{1}{2\mathpunct{.}1024^2}+\ldots\Bigr)\Bigr]\Bigr\},
\end{aligned}
\]
\noindent wo $M$ den Modul des dekadischen Logarithmensystems bedeutet.

Hat man erst einmal den Logarithmus von 2, so kann man der Reihe
nach alle folgenden berechnen.

Nachdem \textsc{Gauss} im Besitz der \textsc{Wolfram}schen Logarithmentabelle war,
konnte er sich an mancherlei weitere Aufgaben wagen, die übrigens auch
noch dem Geist seiner Zeit gemäss sind. Es handelt sich darum, die Logarithmen von Grössen zu bestimmen, die sich bei der zahlenmässigen Berechnung von Reihen ergeben haben. Da solche Grössen auf viele Dezimalstellen
ermittelt waren, so stand der Numerus natürlich nicht vollständig in der Tafel.

\textsc{Gauss} verfuhr nun in der ersten Zeit ganz nach der Anleitung, die er
in \textsc{Lamberts} \textit{Zusätzen zu den logarithmischen etc. Tabellen}, Berlin 1770, S.~53
bis 65 vorfand. Zur Erläuterung diene das Beispiel, das sich auf dem Deckblatt von \textsc{Gauss}’ Exemplar der \textsc{Lambert}schen \textit{Tabellen} von \textsc{Gauss}’ Hand aufgezeichnet findet:
\[
\pi=\frac{22}{7}\mathpunct{.}\frac{2484}{2485}\mathpunct{.}\frac{12983008}{12983009}.
\]
\noindent \textsc{Gauss} hat die Rechnung, an dieser Stelle wenigstens, nicht weiter geführt.
Die Fortsetzung hat man sich offenbar so zu denken, dass man setzt:
\[
\begin{aligned}
\ln\pi={}&\ln 22+\ln 2484-\ln 7-\ln 2485\\
&-\Bigl(\frac{1}{129830008}-\frac{1}{2\mathpunct{.}1298308^2}+{-}\ldots\Bigr),
\end{aligned}
\]
\noindent wobei man mit den zwei ersten Gliedern der eingeklammerten Reihe schon
einen hohen Grad von Genauigkeit erzielt.

\textsc{Gauss} ist zu diesem Ausdruck für $\pi$ in der Weise gekommen, dass er
von dem bekannten Näherungswert $\frac{22}{7}$ ausgeht und mit diesem zunächst in
$3{,}14159265\ldots$ dividiert. Den Quotienten subtrahiert er von 1 und
\Xleaf{orig}{en}{564}{VI 9}\ArithmeticHead{9}{R}{II. DAS GAUSSSCHE DIVISIONSVERFAHREN.}\nobreak{}verwandelt den Rest in einen Bruch mit dem Zähler 1. Der Nenner ist rund
2485. Nun verfährt er in gleicher Weise mit $\frac{22}{7}\mathpunct{.}\frac{2484}{2485}$.
\endgroup
\begingroup
\ArithmeticHead{9}{R}{II. DAS GAUSSSCHE DIVISIONSVERFAHREN.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\GaussNewcommand{\MLowComma}{\mathord{\raisebox{-.45ex}{,}}}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s3}II.\\[3pt]{\large\textls[100]{Das \textsc{Gauss}sche Divisionsverfahren.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Warum \textsc{Gauss} hier abgebrochen hat? Die Division durch 12983008
hat ihn vermutlich wenig gereizt. Damit kommen wir auf eine weitere Eigentümlichkeit des \textsc{Gauss}schen Zahlenrechnens. Das Rechnen mit Vorteil kann
man definieren als die Kunst, unangenehme Rechnungen nach Möglichkeit
zu vermeiden. Zu diesen unangenehmen Rechnungen gehört in erster Linie
das Dividieren durch grosse Zahlen. Dieser Unannehmlichkeit ist \textsc{Gauss} in
genialer Weise ausgewichen.
Hat \textsc{Gauss} einen Bruch $\frac{a}{p_1p_2}$, wo $p_1$ und $p_2$ verschiedene Primzahlen bedeuten, so weiss er diesen Bruch leicht in zwei Teilbrüche $\frac{u_1}{p_1}+\frac{u_2}{p_2}$ zu zerlegen. Das ist ja an sich nichts Ungewöhnliches, denn die Aufgabe gehört
zu den \textsc{Diophant}ischen Aufgaben und ihre Lösung ist schon sehr alt\begingroup\GPbothways{orig-406}\footnote{Vergl. \textsc{G. Loria}, \textit{Studî intorno alla logistica greco-egiziana.} Giornale di matematiche, \textbf{32} (1894), S.~28.}\endgroup. \textsc{Gauss}
kennt jedoch Verfahren, die äusserst rasch zum Ziele führen, so dass die
Rechnungen bei ein- und zweistelligen Werten sofort im Kopf ausführbar
werden. Er gibt zwar in seinen \textit{Disquisitiones}, Sectio Sexta\begingroup\GPbothways{orig-407}\footnote{Werke I, S.~381.}\endgroup, allgemeine Anleitungen dazu, allein in der Praxis hat er Kunstgriffe angewandt, die in
seinem Werke nicht verzeichnet sind. In dem schon oben erwähnten \textsc{Leiste}
findet sich bei S.~79 folgende Aufzeichnung:
\[
\begin{array}{c@{\quad}c}
\frac{2}{31831}=\frac{a}{139}+\frac{b}{229}&\frac{2}{90}=\frac{28}{9}=\frac{34}{1}\\[5pt]
&\frac{2}{-90}=\frac{46}{-9}=\frac{-56}{1}.
\end{array}
\]
\par\noindent\hspace*{\parindent}Die Deutung ergibt sich so:
\par\noindent\hspace*{\parindent}Aus der Gleichung
\[
229a+139b=2
\]
\Xleaf{orig}{en}{565}{VI 10}\ArithmeticHead{10}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}\nobreak{}folgt
\begingroup\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\begin{equation*}
a\equiv\frac{2}{229}\equiv\frac{2}{229-139}\; (\mathrm{mod}\;139)\text{\GPmarkat{orig-408}{\textsuperscript{1)}}}.\tag*{(1)}
\end{equation*}
\setcounter{footnote}{1}\begingroup\GPplainnote{orig-408}\footnotetext{$\frac{a}{b}\equiv\frac{c}{d}$ soll hier bedeuten $a\equiv\lambda c\;(\mathrm{mod}\,n)$ und $b\equiv\lambda d\;(\mathrm{mod}\,n)$.}\endgroup
\par\noindent\hspace*{\parindent}Aus derselben Gleichung folgt ebenso
\begin{equation*}
b\equiv\frac{2}{139}\equiv\frac{2}{139-229}\; (\mathrm{mod}\;229).\tag*{(2)}
\end{equation*}
\endgroup
\par\noindent\hspace*{\parindent}Aus (1) ergibt sich
\[
\frac{2}{90}\equiv\frac{280}{90}\equiv\frac{28}{9}\;(\mathrm{mod}\;139),
\]
\noindent und weiter
\[
\frac{28}{9}\equiv\frac{306}{9}\equiv\frac{34}{1}\;(\mathrm{mod}\;139).
\]
\par\noindent\hspace*{\parindent}In gleicher Weise ergibt sich aus (2)
\[
\frac{2}{-90}\equiv\frac{460}{-90}\equiv\frac{46}{-9}\;(\mathrm{mod}\;229),
\]
\noindent und weiter
\[
\frac{46}{-9}\equiv\frac{1557}{9}\equiv\frac{173}{1}\equiv\frac{-56}{1}\;(\mathrm{mod}\;229).
\]
\par\noindent\hspace*{\parindent}In diesem Beispiel treten bereits verhältnismässig grosse Nenner auf; und
doch scheint es, als ob \textsc{Gauss} mit diesem Algorithmus auch Beispiele mit
noch grösseren Zahlen spielend bewältigt habe.

Nun kommt die weitere Rechnung für $\frac{u_1}{p_1}+\frac{u_2}{p_2}$. Um sie auszuführen, hat
\textsc{Gauss} zunächst die \textit{Tafel zur Verwandlung gemeiner Brüche mit Nennern aus
dem ersten Tausend in Dezimalbrüche}\GPmarkat{orig-409}{\textsuperscript{1)}} angelegt. In dieser Tabelle findet sich
die Dezimalbruchperiode der reziproken Werte einer jeden Primzahl und
Primzahlpotenz zwischen 1 und 200; später hat er die Tabelle bis 1000 fortgeführt. $\frac{u_1}{p_1}$ braucht nun nicht durch Multiplikation mit $u_1$ ermittelt zu
werden; denn sobald man weiss, welche Potenz von 10 kongruent $u_1\;(\mathrm{mod}\,p_1)$
ist, so braucht man nur $\frac{1}{p_1}$ mit dieser Potenz von 10 zu multiplizieren, dann
folgt nach dem Komma die Dezimalbruchperiode von $\frac{u_1}{p_1}$. Zur Erleichterung
dieser Rechnung hat \textsc{Gauss} auch hierfür eine besondere Tabelle aufgestellt.
\setcounter{footnote}{2}\begingroup\GPplainnote{orig-409}\footnotetext{Werke II, S.~411ff.}\endgroup

Aber, so wird man fragen, wie hat er die Riesenarbeit bewältigt, die
\Xleaf{orig}{en}{566}{VI 11}\ArithmeticHead{11}{R}{II. DAS GAUSSSCHE DIVISIONSVERFAHREN.}
\setcounter{footnote}{0}\nobreak{}Tafel zur Verwandlung der gemeinen Brüche aufzustellen? Da muss doch
reichlich dividiert werden und zwar zum Teil auf Hunderte von Dezimalstellen, um die vollständige Periode zu erhalten. Dass er Kunstgriffe angewandt hat, um diese Tabelle »quam citissime« zu konstruieren, gibt er selbst
zu\begingroup\GPbothways{orig-410}\footnote{Werke I, S.~388.}\endgroup, die Kunstgriffe selbst verschweigt er und verweist auf \textsc{Robertson}\begingroup\GPbothways{orig-411}\footnote{\textsc{Robertson}, \textit{Theory of circulating fractions.} Philos. Transact. 1768, S.~207.}\endgroup{} und
\textsc{Bernoulli}, die vor ihm schon ähnliche Vorteile angewandt hätten. Bei \textsc{Bernoulli}\begingroup\GPbothways{orig-412}\footnote{\textsc{Johann III. Bernoulli}, \textit{Sur les fractions décimales périodiques.} Nouv. Mémoires de l’Acad., Berlin 1771 (1773), S.~273. Vergl. auch \textsc{Lambert}, Acta Eruditorum 1769, S.~107—128.}\endgroup{} wird auf folgende Vorteile hingewiesen:

1) Wenn für den reziproken Wert der Primzahl $p$ die Periode die grösste
Stellenzahl $p-1$ hat, so ergänzt jede Ziffer der 1. Hälfte der Periode die
entsprechende der 2. Hälfte zu 9. Demnach braucht man nur die eine Hälfte
zu berechnen.

2) Hat man für $\frac{10^m+1}{p}$ den Quotienten $q$, so ist für $\frac{10^{2m}-1}{p}$ der Quotient
$(10^m-1)q$, und folglich genügt es, $q$ von $10^m\mathpunct{.}q$ abzuziehen, um die Periode
von $\frac{1}{p}$ zu erhalten. Denn da $\frac{10^{2m}-1}{p}=10^m\mathpunct{.}q-q$ ist, so ist $\frac{1}{p}=\frac{10^m\mathpunct{.}q-q}{10^{2m}-1}$.
Beispiel:
\[
\frac{10^3+1}{13}=77;\quad 77000-77=76923;\quad \frac{1}{13}=0{,}\overline{076923}.
\]
\par\noindent\hspace*{\parindent}3) Sobald sich ein Rest ergibt, der $\frac{1}{2}$, $\frac{1}{3}$, $\frac{1}{4}$ usw. eines bereits aufgetretenen
Restes ist, so ist der nun folgende Teil der Periode $\frac{1}{2}$, $\frac{1}{3}$, $\frac{1}{4}$ usw. der Periode
vom ursprünglichen Rest ab. Z. B.
\[
\frac{1}{71}=0{,}0\MLowComma14^{\prime}0845\MLowComma07^{\prime}04225352112676056338028169\vert01408.
\]
\noindent Zu der ersten Stelle nach dem Komma gehört der Rest 10, zu der 7. Stelle
der Rest 5; also folgt von der 8. Stelle ab die Hälfte der Periode von der
2. Stelle ab. Nach der 9. Stelle folgt aus dem gleichen Grunde die Hälfte
der nach der 3. Stelle folgenden Periode. Nach der 4. Stelle ist der Rest
60, nach der 30. Stelle der Rest 20; also folgt von hier ab der 3. Teil der
Periode nach der 4. Stelle, usw. Auf diese Weise lässt sich die Arbeit auf
eine bequeme Division mit einstelligem Divisor zurückführen.

Es gibt noch weitere Vorteile ähnlicher Art, auf die wir aber hier nicht
\Xleaf{orig}{en}{567}{VI 12}\ArithmeticHead{12}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}\nobreak{}eingehen, zumal es sich kaum feststellen lässt, welche von diesen Kunstgriffen
\textsc{Gauss} angewandt haben mag. Jedenfalls geht der Arbeitsaufwand zur Herstellung einer Dezimalbruchperiodentabelle bei der Anwendung derartiger Verfahren auf ein bescheidenes Mass zurück.

Hatte nun \textsc{Gauss} eine Divisionsaufgabe $\frac{a}{p_1\mathpunct{.}p_2\mathpunct{.}p_3\mathpunct{.}p_4}$, so bildete er daraus
rasch die Aufgabe $\frac{\alpha_1}{p_1}+\frac{\alpha_2}{p_2}+\frac{\alpha_3}{p_3}+\frac{\alpha_4}{p_4}$, suchte in der Periodentafel die Dezimalbruchwerte dieser 4 Glieder, schrieb sie untereinander und addierte. Wir begreifen nun auch, dass es ihm da auf 10 Stellen mehr oder weniger nicht
anzukommen brauchte.

Dass die ganze Rechnung bei ihm mit grosser Schnelligkeit erledigt wurde,
geht daraus hervor, dass er in seinen \textit{Disquisitiones}\begingroup\GPbothways{orig-413}\footnote{Werke I, S.~387.}\endgroup{} darüber sagt: »Quando
enim paucae [figurae decimales] sufficiunt, divisio vulgaris sive logarithmi
\textls[100]{aeque expedite} plerumque adhiberi poterunt«.

Die Schnelligkeit, mit der er sein Verfahren handhabte, war wohl eine
Folge der grossen Übung, die er sich durch die beständige Anwendung erworben hat. Zu den Anfangsübungen darf man wohl auch die folgende
rechnen:
\par\smallskip\noindent\hspace*{3em}\textsc{Leiste}, S.~54.
\[
\GaussNewcommand{\arraystretch}{1.35}
\begin{array}{r@{\quad}l}
[0{,}]14159\MLowComma26535&[=a]\text{\GPmarkat{orig-414}{\textsuperscript{2)}}}\\
353981633&[\frac{1}{4}a]\\
2831853&[\frac{1}{500}a]\\
356813486&[0{,}252a]\\
35681348_{6}&[0{,}0252a]\\
392494835&[0{,}2772a]\\
{}[0{,}0]3925\;[\mathbin{:}5]\phantom{00000}&\\
{}[0{,}00]785\phantom{000000000}&[0{,}05544a]
\end{array}
\]
\setcounter{footnote}{2}\begingroup\GPplainnote{orig-414}\footnotetext{Die Bemerkungen in den eckigen Klammern sind von uns hinzugefügt.}\endgroup
\[
\pi=3\,\frac{785}{5544}=1+\frac{1}{7}+\frac{5}{8}+\frac{5}{9}+\frac{9}{11}.
\]
\par\noindent\hspace*{\parindent}Das Bemerkenswerteste an diesem Beispiel ist das eigenartige Rechenverfahren, um zu dem Näherungswert $\frac{785}{5544}$ zu gelangen. Er wendet hier die
beim kaufmännischen Rechnen übliche »welsche Praktik« an\begingroup\GPbothways{orig-415}\footnote{»Solche Zurückführungen gesuchter Ergebnisse auf schon Ermitteltes durch Addition oder Subtraktion einfacher Bruchteile des Ermittelten übten nach ursprünglich altägyptischem Muster vorzugsweise italienische Kaufleute, durch welche das Verfahren spätestens im 15. Jahrh. in ganz Europa bekannt wurde.« (\textsc{M. Cantor}, \textit{Politische Arithmetik}, 2. Aufl., Leipzig 1903, S.~7.)
\par Ein einfaches Beispiel aus der kaufmännischen Praxis möge hier angeführt werden: 200 Pfd. kosten 8,40 Mk., was kosten 162 Pfd.?
\begin{center}\begin{tabular}{r@{\enspace}c@{\quad}c@{\quad}r@{\enspace}l}
200&Pfd.&.\quad .\quad .&8,40&Mk.\\
20&»&.\quad .\quad .&0,84&»\\\hline
180&»&.\quad .\quad .&7,56&»\\
18&»&.\quad .\quad .&0,76&»\\\hline
162&»&.\quad .\quad .&6,80&» .
\end{tabular}\end{center}
\par Die Anregung zum Gebrauch der welschen Praktik erhielt \textsc{Gauss} jedenfalls aus \textsc{Remer}, \textit{Arithmetica Theoretico-Practica}, Braunschweig 1737. \textsc{Gauss} besass dieses Buch bereits im Alter von 8 Jahren und hat wohl schon frühzeitig die Anleitungen zum \textit{Rechnen mit Vorteil} durchstudiert. Besonders geschickt durchgeführte Multiplikationsbeispiele finden sich in Caput IV dieses Rechenbuchs, S.~120 u. ff.
\par Über »welsche Praktik« vergl. \textsc{J. Tropfke}, \textit{Geschichte der Elementarmathematik} I, 1921, S.~122 und 154 oder \textsc{M. Cantor}, \textit{Geschichte der Mathematik} II, 1900, S.~226.}\endgroup. Wir werden
\Xleaf{orig}{en}{568}{VI 13}\ArithmeticHead{13}{R}{III. ÜBUNG DES DIVISIONSVERFAHRENS AN KETTENBRÜCHEN.}\nobreak{}später noch an einem andern Beispiel sehen, mit welchem ungewöhnlichen
Geschick er diese Praktik handhabte. Die Aufzeichnung fällt möglicherweise
in eine Zeit, wo ihm die Kettenbrüche noch nicht geläufig waren, sonst hätte
er wohl $\frac{355}{113}$ vorgezogen. Noch wahrscheinlicher ist aber, dass die ganze
Notiz lediglich den Charakter einer Übungsaufgabe hat.
\endgroup
\begingroup
\ArithmeticHead{13}{R}{III. ÜBUNG DES DIVISIONSVERFAHRENS AN KETTENBRÜCHEN.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\GaussNewcommand{\MDown}[2]{\mathord{\raisebox{#1}{$\displaystyle #2$}}}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s4}III.\\[3pt]{\large\textls[100]{Übung des Divisionsverfahrens an Kettenbrüchen.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Eine andere Anfangsübung ist die Bestimmung von $\sqrt{5}$\begingroup\GPbothways{orig-416}\footnote{Nachlass, Kapsel 44.}\endgroup:
\[
\sqrt{5}=3-\frac{1}{4}-\frac{6}{13}+\frac{6}{29}+\frac{34}{211}-\frac{177}{421}=\frac{299537289}{133957148}.
\]
\noindent Hier benutzt er bereits die Kettenbruchentwicklung für $\sqrt{5}$, und zwar den
12. Näherungsbruch, zerlegt den Nenner in die Faktoren $4\mathord{.}13\mathord{.}29\mathord{.}211\mathord{.}421$,
macht dann in der oben geschilderten Weise die Partialbruchzerlegung und
erhält so das rechts von $\sqrt{5}$ stehende Aggregat. Auch den 8. Näherungswert
derselben Kettenbruchentwicklung gibt er darunter an:
\[
\sqrt{5}=\frac{930249}{416020}\qquad 416020=4\mathord{.}5\mathord{.}11\mathord{.}31\mathord{.}61.
\]
\Xleaf{orig}{en}{569}{VI 14}\ArithmeticHead{14}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}\nobreak{}Eine vollständig durchgeführte Übungsaufgabe dieser Art finden wir \textsc{Leiste},
S.~50. Es handelt sich um $\sqrt{17}=4+\frac{1}{8}\MDown{-.4ex}{+\frac{1}{8}}\MDown{-.8ex}{+\ldots\ \text{in inf.}}$
Man beachte wieder die praktische Anordnung.
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{ccccccccc}
\scriptstyle1&\scriptstyle2&\scriptstyle3&\scriptstyle4&\scriptstyle5&\scriptstyle6&\scriptstyle7&\scriptstyle8&\scriptstyle9\\
\frac{4}{1}&\frac{33}{8}&\frac{268}{65}&\frac{2177}{528}&\frac{17684}{4289}&\frac{143649}{34840}&\frac{1166876}{283009}&\frac{9478657}{2298912}&\frac{}{65\mathord{.}287297}\\
&&&&\text{pr.}&&\text{pr.}&&
\end{array}
\]
\endgroup
\[
\frac{9478657}{2298912}=\frac{5}{7}+\frac{2}{3}+\frac{4}{11}+\frac{1}{32}+\frac{730}{311}
\]
\begingroup\small
\[
\begin{array}{r@{\;}l}
\frac{730}{311}={}&2{,}347266881028938906752411575562\\[5pt]
\frac{1}{32}={}&\phantom{0{,}0}3125\\[5pt]
\text{Cetera}={}&1{,}744588744588744588744588744588\\\hline
&4{,}12310562561768349549
\end{array}\text{\GPmarkat{orig-417}{\textsuperscript{1)}}}.
\]
\endgroup
\setcounter{footnote}{1}\begingroup\GPplainnote{orig-417}\footnotetext{Er addiert zunächst $\frac{2}{3}+\frac{4}{11}=1+\frac{1}{33}=1{,}030303$, und dieses Ergebnis zählt er zu $\frac{5}{7}=0{,}714285714285$ in der Dezimalbruchtabelle.}\endgroup
\par\noindent\hspace*{\parindent}Man sieht, dass der 5. Näherungswert bereits auf seine Brauchbarkeit
untersucht worden ist; allein der Nenner erwies sich als Primzahl (pr.).
Ebenso war es mit dem Nenner des 7. Näherungswertes. Der 6. war zwar
brauchbar; denn der Nenner ist $40\mathord{.}13\mathord{.}67$; aber er wurde wohl einstweilen
zurückgestellt. Ein Näherungswert für eine Quadratwurzel scheint unbrauchbar zu sein, wenn der Nenner nicht in Primfaktoren unter 1000 zerlegbar ist,
da in diesem Falle die Dezimalbruchtabelle nicht benutzt werden kann. Man
kann aber, wenn der Zähler in dieser Weise zerlegbar ist,
\[
\frac{1}{N}\approx\frac{1}{\sqrt{17}}=\frac{1}{17}\sqrt{17}
\]
\noindent berechnen und dann mit 17, oder allgemein mit dem Radikanden multiplizieren. Solche Versuche, den Zähler zu zerlegen, finden sich gelegentlich
bei \textsc{Gauss}.

Über diese Stufe erhebt sich nun \textsc{Gauss} durch die Versuche, die \textls[100]{Genauigkeit zu verschärfen}. In Kapsel 44 des Nachlasses findet sich ein
Blatt mit dem folgenden Beispiel:
\[
\begin{aligned}
\sqrt{2}&=\frac{275807^2+2\mathord{.}195025^2}{2\mathord{.}195025\mathord{.}275807}=\frac{152139002499}{107578520350}\quad\text{quam proxime}\\
&=\frac{7}{50}+\frac{1}{7}+\frac{2}{29}+\frac{37}{41}+\frac{134}{269}+\frac{636}{961}-1.
\end{aligned}
\]
\Xleaf{orig}{en}{570}{VI 15}\ArithmeticHead{15}{R}{III. ÜBUNG DES DIVISIONSVERFAHRENS AN KETTENBRÜCHEN.}\nobreak{}Der Gedankengang ist vermutlich der folgende gewesen: Für
\[
\sqrt{2}=1+\frac{1}{2}\MDown{-.4ex}{+\frac{1}{2}}\MDown{-.8ex}{+\ldots\ \text{in inf.}}
\]
\noindent ist der 14. Näherungswert $\frac{275807}{195025}$. Nun sei $\frac{u}{v}$ ein Näherungswert für $\sqrt{n}$ und
zwar $\frac{u}{v}>\sqrt{n}$; dann ist $\frac{u}{v\sqrt{n}}>1$ und $\frac{v\sqrt{n}}{u}<1$. Alsdann ist mit noch viel
geringerer Abweichung die Gleichung erfüllt:
\[
\frac{u}{v\sqrt{n}}+\frac{v\sqrt{n}}{u}=2,
\]
\noindent woraus folgt:
\[
\frac{u}{v}+\frac{nv}{u}=2\sqrt{n},
\]
\noindent und hieraus:
\[
\frac{u^2+nv^2}{2uv}=\sqrt{n},
\]
\par\noindent\hspace*{\parindent}Noch wahrscheinlicher ist allerdings der folgende Gedankengang, der ein
besseres Urteil über den Grad der erreichten Genauigkeit ermöglicht:
\[
\begin{aligned}
&\sqrt{n}\approx\frac{u}{v};\quad v^2\mathord{.}n=u^2\pm\varepsilon\\
&\hspace{3em}n=\frac{u^2\pm\varepsilon}{v^2}=\frac{u^2}{v^2}\left(1\pm\frac{\varepsilon}{u^2}\right)\\
&\hspace{2em}\sqrt{n}=\frac{u}{v}\left(1\pm\frac{\varepsilon}{u^2}\right)^{\frac12}=\frac{u}{v}\left(1\pm\frac{\varepsilon}{2u^2}+\ldots\right)=\frac{u}{v}\pm\frac{\varepsilon}{2uv}\\
&\hspace{2em}\sqrt{n}=\frac{2u^2\pm\varepsilon}{2uv},
\end{aligned}
\]
\noindent und da $u^2\pm\varepsilon=v^2\mathord{.}n$ ist,
\[
\sqrt{n}=\frac{u^2+nv^2}{2uv}.
\]
\par\noindent\hspace*{\parindent}Auf der nächsten Stufe zeigt \textsc{Gauss} bereits eine Rechengewandtheit, der
nur schwer zu folgen ist. Die Kettenbruchentwicklung liefert ihm für $\sqrt{15}$:
\begingroup\small
\[
\begin{aligned}
\text{1)}\quad\sqrt{15}\ \text{quam proxime}&=\frac{457470751}{118118440}=4+\frac{3}{8}+\frac{2}{5}-\frac{2}{11}-\frac{9}{19}-\frac{20}{71}+\frac{7}{199}\\[4pt]
\text{2)}\quad\sqrt{15}\ \text{quam proxime}&=\frac{28355806081}{7321437648}=5+\frac{5}{16}-\frac{1}{7}+\frac{1}{9}-\frac{9}{23}-\frac{11}{31}-\frac{21}{61}-\frac{53}{167}.
\end{aligned}
\]
\endgroup
\noindent Nun schreibt er Ergebnis und Interpolationen:
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{r@{\;}r@{\;}l}
\text{zu 1)}&3{,}872983\,346207\,416894\,432401\,917939\,315825\,708500\,721817\,8635&\text{etc.}\\
&-\quad9\,253136\,518156\,916248\,036269\,795441\,7885&\text{etc.}\\
&416885\,179265\,399782\,399577\,672230\,926376\,0750&\text{etc.}\\
&+\qquad33\,160690\,778915\,5160&\text{etc.}\\[-2pt]
&\overline{399610\,832921\,705291\,5910}&
\end{array}
\]
\endgroup
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{571}{VI 16}\ArithmeticHead{16}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\begingroup
\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{r@{\;}r@{\;}l}
\text{zu 2)}&3{,}872983\,346207\,416885\,181673\,816530\,193032\,929862\,629624\,3505&\text{etc.}\\
&-\quad2408\,416747\,793422\,096943\,170845\,6075&\text{etc.}\\
&179265\,399782\,399610\,832919\,458778\,7430&\text{etc.}\\
&+\qquad2\,246512\,8480&\text{etc.}\\[-2pt]
&\overline{832921\,705291\,5910}&\text{etc.}
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}Man sieht: Der erste Näherungswert liefert $\sqrt{15}$ auf 16 Dezimalstellen;
der zweite auf 19 Stellen; die zweimalige Interpolation auf mehr als 50
Stellen! Eine Andeutung der Methode war nirgends zu finden, wir wollen
daher versuchen, den Weg aufzudecken, den \textsc{Gauss} gegangen sein könnte.

Bezeichnet man den von \textsc{Gauss} unter 1) angegebenen, aus der Kettenbruchentwicklung
\[
\sqrt{15}=4-\frac{1}{8}\MDown{-.4ex}{-\frac{1}{8}}\MDown{-.8ex}{-\ \text{in inf.}}
\]
\noindent gewonnenen Wert mit $\frac{Z}{N}$, so besteht auf Grund dieser Entwicklung die
Gleichung
\[
15N^2=Z^2-1,
\]
\noindent also
\[
\begin{aligned}
15&=\frac{Z^2-1}{N^2}=\frac{Z^2}{N^2}\left(1-\frac{1}{Z^2}\right);\\
\sqrt{15}&=\frac{Z}{N}\left(1-\frac{1}{Z^2}\right)^{\frac12}.
\end{aligned}
\]
\noindent Berücksichtigt man nur die drei ersten Glieder der Binomialreihe, so entsteht die Gleichung:
\[
\sqrt{15}=\frac{Z}{N}\left(1-\frac{1}{2}\mathord{.}\frac{1}{Z^2}-\frac{1}{8}\mathord{.}\frac{1}{Z^4}\right).
\]
\par\noindent\hspace*{\parindent}Diese Entwicklung war \textsc{Gauss} naturgemäss nicht »zierlich« genug. Denn
die Division durch $Z^2$, also hier durch $457470751^2$, war unvermeidlich, und
wir sehen ja, dass er bereits der Division durch $N$, also durch 118118440
aus dem Wege gegangen ist, indem er $\frac{Z}{N}$ in Teilbrüche zerlegt hat, die er
mit Hilfe seiner Tafel der reziproken Werte der Primzahlen leicht auf beliebig viele Stellen hinschreiben konnte. Zu diesem Zweck hatte er 118118440
in seine Primfaktoren zerlegt; und nun müsste er in gleicher Weise 457470751
zerlegen. Das wäre erstens umständlich, und zweitens wäre der Erfolg zweifelhaft.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{572}{VI 17}\ArithmeticHead{17}{R}{III. ÜBUNG DES DIVISIONSVERFAHRENS AN KETTENBRÜCHEN.}
\noindent\hspace*{\parindent}Dagegen ist die Division durch $Z^2-1$ aussichtsreich; denn diese Zahl
ist nach unserer ersten Formel gleich $15N^2$, und $N$ ist ja bereits in Faktoren
zerlegt. Statt der Division durch $457470751^2$ wird daher die durch
\[
457470751^2-1=15\mathord{.}(8\mathord{.}5\mathord{.}11\mathord{.}19\mathord{.}71\mathord{.}199)^2
\]
\noindent gewählt.
\par\noindent\hspace*{\parindent}Nun ist
\[
\begin{gathered}
\frac{1}{Z^2-1}=\frac{\frac{1}{Z^2}}{1-\frac{1}{Z^2}}=\frac{1}{Z^2}\left(1+\frac{1}{Z^2}+\frac{1}{Z^4}+\ldots\right);\quad\text{also}\quad\frac{1}{Z^2}=\frac{1}{Z^2-1}-\frac{1}{Z^4}-\ldots\\[6pt]
\begin{aligned}
\sqrt{15}&=\frac{Z}{N}-\frac{1}{2}\mathord{.}\frac{Z}{N}\left(\frac{1}{Z^2}+\frac{1}{4}\mathord{.}\frac{1}{Z^4}\right)=\frac{Z}{N}-\frac{1}{2}\mathord{.}\frac{Z}{N}\mathord{.}\frac{1}{Z^2}\left(1+\frac{1}{4}\mathord{.}\frac{1}{Z^2}\right)\\
&=\frac{Z}{N}-\frac{1}{2}\mathord{.}\frac{Z}{N}\mathord{.}\frac{1}{Z^2-1}\left(1-\frac{3}{4}\mathord{.}\frac{1}{Z^2}\right).
\end{aligned}
\end{gathered}
\]
\noindent In dem Klammerausdruck setzt man für $\frac{1}{Z^2}$ den Wert $\frac{1}{Z^2-1}$, ohne die oben
abgegrenzte Genauigkeit zu beeinträchtigen. Es ergibt sich also:
\[
\sqrt{15}=\frac{Z}{N}-\left(\frac{Z}{N}\right)\mathord{.}\frac{1}{2}\mathord{.}\frac{1}{Z^2-1}+\left(\frac{Z}{N}\mathord{.}\frac{1}{2}\mathord{.}\frac{1}{Z^2-1}\right)\mathord{.}\frac{3}{4}\mathord{.}\frac{1}{Z^2-1}.
\]
\par\noindent\hspace*{\parindent}Mit dem Einklammern soll angedeutet werden, dass etwas bereits Berechnetes zur weiteren Rechnung benutzt wird, also zuerst der Näherungswert $\frac{Z}{N}$, dann die erste Interpolationsgrösse.
\par\noindent\hspace*{\parindent}Nach dieser theoretischen Auseinandersetzung soll nun die ganze Rechnung durchgeführt werden.
\begingroup\small\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\[
\begin{array}{r@{\;}l}
\frac{Z}{N}={}&3{,}872983\,346207\,416894\,432401\,917939\,315825\,708500\,721817\,8635\\
{}[:\;40]&0{,}096824\,583655\,185422\,360810\,047948\,482895\,642712\,518045\,4465\\
{}[:\;40]&0{,}002420\,614591\,379635\,559020\,251198\,712072\,391067\,812951\,1361\\
{}[:\;11]&0{,}000220\,055871\,943603\,232638\,204654\,428370\,217369\,801177\,3760\\
{}[:\;11]&0{,}000020\,005079\,267600\,293876\,200423\,129851\,837942\,709197\,9432\\
{}[:\;19]&0{,}000001\,052898\,908821\,068098\,747390\,691044\,833575\,932063\,0496\\
{}[:\;19]&0{,}000000\,055415\,732043\,214110\,460388\,983739\,201767\,154319\,1078\\
{}[:\;71]&0{,}000000\,000780\,503268\,214283\,245920\,971601\,960588\,269779\,1423\\
{}[:\;71]&0{,}000000\,000010\,993003\,777665\,961210\,154529\,605078\,708025\,0583\\
{}[:\;199]&0{,}000000\,000000\,055241\,225013\,396790\,000776\,530678\,787477\,5128\\
{}[:\;199]&0{,}000000\,000000\,000277\,594095\,544707\,487441\,088093\,863253\,6558\\
{}[:\;30]&0{,}000000\,000000\,000009\,253136\,518156\,916248\,036269\,795441\,7885.
\end{array}
\]
\endgroup
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{573}{VI 18}\ArithmeticHead{18}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\noindent\hspace*{\parindent}Damit ist der erste Interpolationswert
\[
J_1=\frac{Z}{N}\mathord{.}\frac{1}{2}\mathord{.}\frac{1}{Z^2-1}=\frac{Z}{N}\mathord{.}\frac{1}{2}\mathord{.}\frac{1}{15}\mathord{.}\frac{1}{(8\mathord{.}5\mathord{.}11\mathord{.}19\mathord{.}71\mathord{.}199)^2}
\]
\noindent berechnet. Hieraus gewinnt man den zweiten, indem man den ersten mit\linebreak
$\frac{3}{4}\mathord{.}\frac{1}{15}\mathord{.}\frac{1}{(8\mathord{.}5\mathord{.}11\mathord{.}19\mathord{.}71\mathord{.}199)^2}$ multipliziert. Wir wollen auch diese Rechnung ausführen und dabei, wie es auch \textsc{Gauss} vielfach zu tun pflegte, auf die vorausgehenden Nullen keine Rücksicht nehmen.
\begingroup\small\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\[
\begin{array}{r@{\;}l}
J_1={}&.\quad.\quad.\quad9253136\,518156\,916248\,036269\,795441\,7885\\
{}[:\;40]&.\quad.\quad.\quad231328\,412953\,922906\,200906\,744886\,0447\\
{}[:\;40]&.\quad.\quad.\quad.\quad5783\,210323\,848072\,655022\,668622\,1511\\
{}[:\;11]&.\quad.\quad.\quad.\quad.\quad525\,746393\,077097\,514092\,969874\,7410\\
{}[:\;11]&.\quad.\quad.\quad.\quad.\quad47\,795126\,643372\,501281\,179079\,5219\\
{}[:\;19]&.\quad.\quad.\quad.\quad.\quad2\,515532\,981230\,131646\,377847\,3432\\
{}[:\;19]&.\quad.\quad.\quad.\quad.\quad.\quad132396\,472696\,322718\,440939\,3338\\
{}[:\;71]&.\quad.\quad.\quad.\quad.\quad.\quad.\quad1864\,739052\,060883\,358323\,0892\\
{}[:\;71]&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad26\,263930\,310716\,667018\,6350\\
{}[:\;199]&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad131979\,549300\,083753\,8624\\
{}[:\;199]&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad663\,213815\,578310\,3209\\
{}[:\;20]&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad33\,160690\,778915\,5160.
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}Damit haben wir den zweiten Interpolationswert $J_2$, der mit dem von
\textsc{Gauss} berechneten genau übereinstimmt. Wer ein besonders klares Bild von
der Gewandtheit, Sicherheit und Ausdauer des 16- bis 17jährigen \textsc{Gauss} erhalten will, der möge das obige Beispiel einmal selbst vollständig durchrechnen.
Bezüglich der rechnerischen Durchführung seien noch einige Bemerkungen
angebracht.

Die Darstellung ist auch hier wieder, wie bei anderen in dieser Arbeit
behandelten Beispielen, so, dass die Stellenzahl beliebig vergrössert werden
kann, ohne dass früher ausgeführte Rechnungen wiederholt werden müssen.
Denn wie man zu einer beliebigen Stelle eines Divisionsergebnisses unter Benutzung der vorhergehenden und der nachfolgenden den zu der betreffenden
Stelle gehörigen Rest ermittelt, das braucht wohl nicht besonders ausgeführt
zu werden. Der junge \textsc{Gauss} beherrschte dieses Verfahren sicherlich, und es
\Xleaf{orig}{en}{574}{VI 19}\ArithmeticHead{19}{R}{III. ÜBUNG DES DIVISIONSVERFAHRENS AN KETTENBRÜCHEN.}\setcounter{footnote}{0}\nobreak{}kam ihm zweifellos u. a. bei der Anwendung seiner Dezimalbruchtabelle\begingroup\GPbothways{orig-418}\footnote{Werke II, S.~411ff.}\endgroup{} sehr
zustatten. Die Reste der Divisionen durch 40, 11, 19, 71, 199 hat \textsc{Gauss}
höchst wahrscheinlich »im Sinne behalten«, wenn es auch nicht ausgeschlossen
ist, dass er hie und da, um eine Ruhepause zu machen, den einen oder den
andern Rest auf einem Täfelchen notierte. Nun sind allerdings die bei unserm
Beispiel auftretenden Primzahlen hierzu ganz gut geeignet. Für 11 und 19
braucht dies keinen besonderen Nachweis; die Vielfachen von 71 sind leicht
zu bilden, und $199=200-1$ gibt die Möglichkeit, die Divisionsreste leicht
im Kopf zu berechnen. Die Durchführung ist also im \textsc{Gauss}schen Sinne
»zierlich«, wenn auch die Rechenfreudigkeit eines \textsc{Gauss} dazu gehört, bis auf
52 Dezimalstellen zu gehen.

Bei dem von \textsc{Gauss} unter 2) angegebenen Näherungswert
\[
\frac{Z'}{N'}=\frac{28355806081}{7321437648}=5+\frac{5}{16}-\frac{1}{7}+\frac{1}{9}-\frac{9}{23}-\frac{11}{31}-\frac{21}{61}-\frac{53}{167}
\]
\noindent gelten für $Z'$, $N'$, $J'_1$ und $J'_2$ die gleichen Beziehungen wie für $Z$, $N$, $J_1$, $J_2$.
Die Durchführung gestaltet sich scheinbar weniger angenehm, da die Division
durch 23 und noch mehr die durch 167 abschrecken.

Wir dürfen jedoch sicher sein, dass \textsc{Gauss} auch dieser Unannehmlichkeit
ausgewichen ist. So kann man z. B. die Ergebnisse
\[
3\mathord{.}23=70-1
\]
\noindent und
\[
3\mathord{.}167=500+1
\]
\noindent benutzen, um weit bequemer zu dividieren. Ob \textsc{Gauss} gerade diese Beziehungen benutzte, oder ob er andere aufgespürt hat, das lässt sich freilich
nicht feststellen; jedenfalls gehen bei Benutzung der beiden erwähnten Beziehungen die Rechenschwierigkeiten wieder auf ein bescheidenes Mass zurück.

Warum hat \textsc{Gauss} die Aufgabe zweimal gelöst? War es die Freude am
Rechnen, war es die Absicht, die Rechenfertigkeit durch Übung zu steigern,
diente die eine Rechnung als Kontrolle der andern, wollte er den Grad der
Genauigkeit rechnerisch ergründen? Vermutlich haben damals noch alle diese
Gründe mitgespielt. Und dann ist möglicherweise noch eine andere Ursache
dazugekommen. Von den beiden Werten $\frac{Z}{N}$ und $\frac{Z'}{N'}$ ist der zweite als späterer
Näherungswert in der Kettenbruchentwicklung der genauere, und die Frage
\Xleaf{orig}{en}{575}{VI 20}\ArithmeticHead{20}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}\nobreak{}liegt nahe, wie man mit Hilfe dieser beiden Näherungswerte dem wahren
Werte möglichst nahe kommen kann. Diese Frage in allgemeinerer Fassung
hat ihn bekanntlich intensiv beschäftigt und in der berühmten Methode der
kleinsten Quadrate ihren Abschluss gefunden.
\endgroup
\begingroup
\ArithmeticHead{20}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s5}IV.\\[3pt]{\large\textls[100]{Rechnungen mit Logarithmen.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Wir kehren wieder zur ersten Stufe zurück, um \textsc{Gauss}’ Logarithmenberechnung noch etwas näher in Augenschein zu nehmen. Es wurde schon
erwähnt, dass \textsc{Wolfram} die natürlichen Logarithmen in \textsc{Schulze}s Tabellen
auf 48 Stellen berechnet hat und zwar bis 2200 für alle Zahlen und bis 10009
für die Prim- und einige ausgewählte zusammengesetzte Zahlen. \textsc{Gauss} scheint,
als er in den Besitz der schönen Logarithmentafel kam, versucht zu haben,
die Tabelle noch zu erweitern. Eine Rechnung ist zum grossen Teil durchgeführt und soll hier besprochen werden. Es handelt sich um $\ln10037$. Wir
finden (\textsc{Leiste}, S.~110 und 109):
\[
\begin{gathered}
10037\mathord{.}97\mathord{.}691+1=672750000=225\mathord{.}10000\mathord{.}299,\\
\ln10037=\ln10000+\ln225+\ln299-\ln97-\ln691\\
-\frac{1}{a}=\frac{1}{1000000}\left(\frac{2}{9}+\frac{9}{13}+\frac{2}{23}-1\right)\text{\GPmarkat{orig-419}{\textsuperscript{1)}}}.
\end{gathered}
\]
\setcounter{footnote}{1}\begingroup\GPplainnote{orig-419}\footnotetext{Das Ergebnis hat \textsc{Gauss} in sein Exemplar von \textsc{Lambert}s Logarithmentafel S.~258 unten eingetragen.}\endgroup
\noindent Dieses Beispiel erscheint ganz besonders lehrreich. \textsc{Gauss} hat die Absicht,
$\ln10037$ möglichst »zierlich« zu berechnen — diesen Ausdruck gebraucht er
mit Vorliebe — und sucht daher nach einem Faktor, der ein Produkt liefert,
das möglichst nahe bei einer Zahl mit mehreren Nullen am Ende liegt.
Zweifellos kommt ihm zunächst blitzschnell der Gedanke: $37\mathord{.}27=999$; der
Faktor muss also auf 027 endigen; er habe nun $a$ Tausender. Dann entstehen im Produkt $7a$ Tausender; das sollen wieder 9 sein; daher $a=7$.
Der gesuchte Faktor muss also auf 7027 endigen. Er wählt 67027; denn
das ist $(700-9)(100-3)=691\mathord{.}97$. Das Glück ist ihm nun noch besonders
günstig, da er in die Nähe von 672750000, d. i. $\frac14\mathord{\cdot}2691000000$, kommt.
Daher bei der Korrektion:
\[
-\frac{1}{a}=\frac{1}{1000000}\mathord{\cdot}\frac{4}{2692}=\frac{1}{1000000}\mathord{\cdot}\frac{4}{9\mathord{.}13\mathord{.}23}=\frac{1}{1000000}\left(\frac{2}{9}+\frac{9}{13}+\frac{2}{23}-1\right).
\]
\Xleaf{orig}{en}{576}{VI 21}\ArithmeticHead{21}{R}{IV. RECHNUNGEN MIT LOGARITHMEN.}\nobreak{}Dass er sich mit dieser Berechnung lediglich in ein neues Verfahren einarbeiten wollte, liegt auf der Hand; denn nur einem ganz unpraktischen
Rechner kann es entgehen, dass $10000\left(1+\frac{37}{10000}\right)$ viel bequemer und schneller
zum Ziele führt. Er wollte gerüstet sein für den Fall, dass eine Zahl, deren
Logarithmus er bestimmen wollte, nicht in der Nähe einer andern Zahl lag,
die in Primfaktoren unter 1000 zerlegbar war. Da sich sonst kein Beispiel
im Nachlass fand, so wollen wir selbst ein solches bilden, um noch einige
Erläuterungen daran knüpfen zu können.

Wir wählen die Zahl 13553, die bei einem weiter unten zu erörternden
\textsc{Gauss}schen Beispiel vorkommt. Die Überlegungen sind dieselben, wie vorhin, nur wird jetzt schriftlich gerechnet:
\[
\begin{array}{r}
13553\\
783\\\hline
40659\\
108424\phantom{0}\\
94871\phantom{00}\\\hline
10611999
\end{array}
\]
\par\noindent\hspace*{\parindent}Man sieht zunächst, dass der Multiplikator eine 3 am Ende haben muss.
Zu den 5 Zehnern von $13553\mathord{.}3$ müssen noch 4 Zehner kommen; also muss
der gesuchte Multiplikator 8 Zehner haben. $13553\mathord{.}83$ hat $6+2=8$ Hunderter, hierzu muss noch 1 Hunderter kommen; also muss der Multiplikator
7 Hunderter haben. Hier brechen wir ab; denn 783 ist $3\mathord{.}3\mathord{.}3\mathord{.}29$ und
\[
10611999=1000\mathord{.}4\mathord{.}7\mathord{.}379-1.
\]
\noindent Demnach ist
\begingroup\small
\[
\begin{aligned}
\ln13553&=\ln1000+\ln4+\ln7+\ln379-3\ln3-\ln29-\frac{1}{1000\mathord{.}4\mathord{.}7\mathord{.}379}-\ldots\\
&=\ln1000+\ln4+\ln7+\ln379-3\ln3-\ln29-\left(\frac{173}{379}-\frac{683}{4000}-\frac{2}{7}\right).
\end{aligned}
\]
\endgroup
\par\noindent\hspace*{\parindent}Es gilt hier, an geeigneter Stelle abzubrechen, derart, dass der Multiplikator in nicht allzu grosse Primfaktoren zerlegbar wird, und das um 1 vermehrte Resultat ebenfalls. Geht es nicht, so probiert man in gleicher Weise,
an eine auf $\ldots\,0001$ endigende Zahl heranzukommen. Zweifellos haben solche
Rechnungen einen gewissen Reiz, da sie durch den beständigen Anlass,
\Xleaf{orig}{en}{577}{VI 22}\ArithmeticHead{22}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}\nobreak{}Multiplikator und Ergebnis auf ihre Zerlegbarkeit zu prüfen, vor ödem Mechanismus bewahren\begingroup\GPbothways{orig-420}\footnote{Ein umfangreicheres Beispiel findet sich \textsc{Leiste}, S.~79:
\[
\begin{array}{r@{\;}l@{\qquad}l}
&\multicolumn{2}{l}{1585682973\mathord{.}10037=15915500000001}\\
81)&19576333&\\
49)&399517&31831=139\mathord{.}229.\\
17)&23501&\\
71)&331&
\end{array}
\]
\noindent Es handelt sich hier vermutlich, wie in dem auf Seite 20 und 21 erläuterten Beispiel, um die genauere Berechnung des Logarithmus von 10037. Der geeignete Faktor ergab die Zerlegung in $81\mathord{.}49\mathord{.}17\mathord{.}71\mathord{.}331$. Das Produkt ist um 1 grösser als $5\mathord{.}31831\mathord{.}10^8$. Daran schliesst sich nun die auf S.~9 und 10 erläuterte Zerlegung von $\frac{2}{31831}$.}\endgroup.

Die Zahl 13553 in unserm eben behandelten Beispiel tritt bei \textsc{Gauss} in
folgendem Beispiel auf\begingroup\GPbothways{orig-421}\footnote{Zettel in Abt. E, Kapsel 44.}\endgroup:
\par\noindent\hspace*{\parindent}Quaeritur logarithmus hyperbolicus ipsius
\[
\tfrac12+\tfrac12\sqrt{2}=1{,}207106781186547\ .\,.\,.\,.
\]
\noindent Nun hat wohl \textsc{Gauss} zunächst die aus den 6 ersten Ziffern dieser Zahl $A$ gebildete Zahl auf ihre Zerlegbarkeit geprüft. Da der Erfolg nicht befriedigend
ausfiel, probierte er das gleiche mit dem reziproken Wert, den er ohne weiteres hinschrieb:
\[
\frac{1}{A}=0{,}82842712474619\text{\GPmarkat{orig-422}{\textsuperscript{3)}}}
\]
\setcounter{footnote}{3}\begingroup\GPplainnote{orig-422}\footnotetext{Es ist nämlich
\[
\frac{1}{A}=\frac{1}{\frac12+\frac12\sqrt{2}}=2\sqrt{2}-2=4A-4.
\]}\endgroup
\[
6627417\quad\text{[Mult. mit 8]}
\]
\[
\left.\begin{aligned}
2209139&=3\mathord{.}1209^2+115\mathord{.}17^2\\
&=3\mathord{.}\phantom{1}401^2+115\mathord{.}185^2
\end{aligned}\right\}
\begin{array}{l}\text{[gibt das Doppelte der}\\\text{links stehenden Zahl].}\end{array}
\]
\[
\begin{array}{r@{\quad}l}
1209\phantom{00}&\\
9672\phantom{0}&[1209\mathord{.}185]\\
6045&\\\cline{1-1}
223665&\\
6817&[401\mathord{.}17]\\\cline{1-1}
216848&\text{[Div. durch 16]}\\
13553&
\end{array}
\]
\[
[2209139]=163\mathord{.}13553.
\]
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{578}{VI 23}\ArithmeticHead{23}{R}{IV. RECHNUNGEN MIT LOGARITHMEN.}
\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Hier bricht die Rechnung ab und unser vorhin durchgeführtes Beispiel
wäre als Fortsetzung denkbar. Freilich ist auch dann erst ein roher Näherungswert erreicht, und die weitere Interpolation ist jetzt noch zu besprechen.
Wir wählen aber zu diesem Zweck ein Beispiel, das \textsc{Gauss} auf einem im
Nachlass befindlichen Zettel\begingroup\GPbothways{orig-423}\footnote{Abt. E d, Kapsel 44.}\endgroup{} ausgerechnet hat. Dabei handelt es sich allerdings um die umgekehrte Aufgabe, zu einem vielstelligen Logarithmus den
Numerus zu ermitteln:
\[
\begin{aligned}
&\sqrt[4]{2}\ \text{obiter}\ 1{,}189207115\\
&\phantom{\sqrt[4]{2}}118920711=3\mathord{.}7\mathord{.}13\mathord{.}435607\\
&\phantom{\sqrt[4]{2}1189}435607=7+660^2\\
&\phantom{\sqrt[4]{2}1189435607}=7\mathord{.}249^2+40^2\\
&\phantom{\sqrt[4]{2}1189435607}=53\mathord{.}8219.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}Damit ist die Zerlegung in solche Faktoren erreicht, deren Logarithmen
in der \textsc{Wolfram}schen Tabelle stehen. Nun kommt die Interpolation zwischen
diesem Logarithmus und $\frac14\mathord{\cdot}\ln2$, und darauf gestützt die Bestimmung von $\sqrt[4]{2}$
selbst. Man beachte die äusserst geschickte Verwendung der welschen Praktik.
\begingroup\footnotesize\GaussNewcommand{\arraystretch}{1.4}
\begin{center}
\begin{tabular}{@{}r@{\quad}p{.37\linewidth}@{}}
$\log8219=9{,}0142038261485000124342426$&\\
$\log159=5{,}0689042022202315255397144$&\\
$\log91=4{,}5108595065168500411588402$&\\
$\text{Compl. }9\log10=1{,}5793192560476345278560684$&[d. h. $\log10-9\log\log10=-8\log10$]\\\cline{1-1}
$0{,}1732867909332161069888656$&$[\log A]$\\
$0{,}1732867951399863273543080$&[d. i. $\frac14\log2=\log(A+\varepsilon)$]\\\cline{1-1}
$42067702203654424$&$[=\delta,$ d. i. $\log(A+\varepsilon)-\log A=\frac{\varepsilon}{A}-\frac12\frac{\varepsilon^2}{A^2}]$\\
$88484582$&$[=\frac{\delta^2}{2},$ die letzte Ziffer um 3 Einh. zu gross]\\\cline{1-1}
$42067702292139006$&[d. i. $\delta+\frac{\delta^2}{2}=\frac{\varepsilon}{A}]$\\
$4206770229213900_{6}$&\\\cline{1-1}
$46274472521352906_{6}$&$[=\frac{\varepsilon}{A}\mathord{\cdot}1{,}1]$\\
$3701957801708232_{5}$&$[=\frac{\varepsilon}{A}\mathord{\cdot}1{,}1\mathord{\cdot}0{,}08]$\\
$50481242750566_{8}$&$[=\frac{\varepsilon}{A}\mathord{\cdot}0{,}0012]$\\\cline{1-1}
$50026911565811705_{9}$&$[=\frac{\varepsilon}{A}\mathord{\cdot}1{,}1892]$
\end{tabular}
\end{center}
\endgroup
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{579}{VI 24}\ArithmeticHead{24}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}
\begingroup
\small
\[
\begin{array}{r@{\quad}l}
294473916044_{9}&[=\frac{\varepsilon}{A}\mathord{\cdot}0{,}000007]\\
4627447252_{1}&[=\frac{\varepsilon}{A}\mathord{\cdot}0{,}00000011]\\\cline{1-1}
\sqrt[4]{2}=1{,}18920711500272106671\,(75002_{9})&[=A+\frac{\varepsilon}{A}\mathord{\cdot}A]\\
74999705685.&
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}Die Addition ist zwar richtig ausgeführt; dennoch hat \textsc{Gauss} die 6 letzten
(hier in Klammern gesetzten) Stellen durchgestrichen und eine auf 5 Stellen
weiter gehende Verbesserung angebracht. Diese Eigentümlichkeit wird später
besprochen werden. Solche geschickt ausgeführte Multiplikationen, wie hier
die mit 1,18920711 unter Anwendung der welschen Praktik, findet man noch
öfter im \textsc{Gauss}schen Nachlass; einige besonders glänzende Beispiele sind in
der \textit{Sammlung von Rechnungen}\begingroup\GPbothways{orig-424}\footnote{Werke III, S.~426ff.}\endgroup{} abgedruckt. Das erste a. a. O. behandelte
Beispiel hat überdies eine gewisse Ähnlicheit mit dem eben vorgeführten, nur
ist es sowohl inbezug auf den Aufbau als auch inbezug auf das gesteckte
Ziel noch weit grosszügiger als das von uns gebotene, das es ausserdem noch
um 25 Dezimalstellen übertrifft. Freilich liegt auch ein Zeitraum von mehr
als 10 Jahren zwischen der Bearbeitung der beiden Aufgaben.
\endgroup
\begingroup
\ArithmeticHead{24}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s6}V.\\[3pt]{\large\textls[100]{Berechnung von reziproken Werten.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In dem zuletzt vorgeführten Beispiel hat die Zahl selbst — oder vielmehr ein 6stelliges Stück derselben — sich zur Faktorenzerlegung geeignet;
beim vorhergehenden Beispiel musste \textsc{Gauss} den reziproken Wert nehmen,
der allerdings in diesem Falle leicht zu finden war. Ob er es andernfalls
auch getan hätte? Nun, wir finden Beispiele, wo er auch unter erschwerenden
Umständen reziproke Werte berechnete. Auch hierin hatte er sich eine bedeutende Gewandtheit erworben, und wiederum war es der Einfluss der Empirie, der eine solche Übung notwendig machte. Wenn eine wirklich oder
vermeintlich wichtige Konstante ermittelt war, so war es möglich, dass ihr
Quadrat, ihre Quadratwurzel, ihr Logarithmus, ihr reziproker Wert oder dergleichen mit andern bereits ermittelten Konstanten einen erkennbaren
\Xleaf{orig}{en}{580}{VI 25}\ArithmeticHead{25}{R}{V. BERECHNUNG VON REZIPROKEN WERTEN.}\nobreak{}Zusammenhang hatte. Das konnte dann zu neuen Sätzen und Untersuchungen
führen.

Bei \textsc{Gauss} kam nun noch eine ganz besondere Veranlassung hinzu. Seine
Studien über das arithmetisch-geometrische Mittel führten ihn u. a. auch zu
dem Versuch, das zu bestimmende Mittel durch eine Reihenentwicklung zu
gewinnen. Es gelang ihm auch, $M(1+x,\;1-x)$ als eine Potenzreihe von $x$
darzustellen, allein die Koeffizienten von $x$ in dieser Entwicklung befolgten
kein leicht erkennbares Gesetz. Erst als er auf den Gedanken kam, den reziproken Wert, also $\frac{1}{M(1+x,\;1-x)}$ in eine Reihe zu entwickeln, gelangte er zu
dem schönen Ergebnis:
\[
\frac{1}{M(1+x,\;1-x)}=1+\frac14x^2+\frac9{64}x^4+\frac{25}{256}x^6+\frac{1225}{16384}x^8+\cdots.
\]
\noindent Die Koeffizienten der aufeinanderfolgenden Glieder sind nun die Quadrate
von $\frac12$, $\frac12\mathord{\cdot}\frac34$, $\frac12\mathord{\cdot}\frac34\mathord{\cdot}\frac56$, $\frac12\mathord{\cdot}\frac34\mathord{\cdot}\frac56\mathord{\cdot}\frac78$ usw.\begingroup\GPbothways{orig-425}\footnote{Werke III, S.~366 u. ff.}\endgroup.

Dieses Bildungsgesetz hat er wieder zunächst induktiv erschlossen; aber
er bleibt nicht dabei stehen, sondern er führt sofort den strengen Beweis für
seine Gültigkeit. Andererseits macht er aber auch Übungen in der zahlenmässigen Bestimmung von arithmetisch-geometrischen Mitteln nach dem neugefundenen Verfahren, und, um sie mit dem entsprechenden, nach dem seitherigen Verfahren ermittelten Wert vergleichen zu können, muss er von einem
der beiden Ergebnisse den reziproken Wert bestimmen.

Auf einem Blatte des Nachlasses\begingroup\GPbothways{orig-426}\footnote{In Kapsel 50, Elliptische Funktionen, Fi, Nr. 5.}\endgroup{} findet sich ein vollständig durchgeführtes Beispiel:
\[
\begin{array}{rr}
\multicolumn{2}{c}{M\sqrt{0{,}96}\text{\GPmarkat{orig-427}{\textsuperscript{3)}}}}\\[3pt]
1{,}00000\,00000&0{,}00000\,00000\\
0{,}97979\,58971&9{,}99113\,56165\\
0{,}98984\,64001&9{,}99559\,04242\rlap{\text{\GPmarkat{orig-428}{\textsuperscript{4)}}}}\\
0{,}98989\,79485&9{,}99556\,78082\\
0{,}98987\,21743&9{,}99557\,91162.
\end{array}
\]
\setcounter{footnote}{3}\begingroup\GPplainnote{orig-427}\footnotetext{$M\sqrt{0{,}96}$ bedeutet $M(1,\;\sqrt{0{,}96})$, und dies ist entstanden aus $M(1+\frac15,\;1-\frac15)$; die Variable $x$ hat also hier den Wert $\frac15$.}\endgroup
\setcounter{footnote}{4}\begingroup\GPplainnote{orig-428}\footnotetext{In der Handschrift hatte \textsc{Gauss} die Logarithmen der zweiten und dritten Zahl mit einander vertauscht und das durch ein Zeichen angedeutet.}\endgroup
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{581}{VI 26}\ArithmeticHead{26}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\noindent\hspace*{\parindent}Calculus posterior confirmatur adjumento seriei
\[
M\cos\varphi=\frac{1}{1+\frac14xx+\frac{1\mathord{.}9}{4\mathord{.}16}\mathord{\cdot}x^4+\text{etc.}}
\]
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{rl}
1{,}00000\,00000\mathord{.}00&\\
0{,}01000\,00000\mathord{.}00&\\
\mathord{.}\;\mathord{.}\;\mathord{.}\;22\,50000\mathord{.}00&\\
\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;62500\mathord{.}00&\\
\mathord{.}\;\mathord{.}\;1914\mathord{.}06&\\
\mathord{.}\;\mathord{.}\;\mathord{.}\;62\mathord{.}02&\\
\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;2\mathord{.}08&\\
\mathord{.}7&\\\cline{1-1}
1{,}01023\,14478\mathord{.}23&\times0{,}99\\
1010\,23144\;78&\\\cline{1-1}
1{,}00012\,91333\;45&\times0{,}9999\\
10\,00129\;13&\\\cline{1-1}
1{,}00002\,91204\;32&\text{Rec.}\\[3pt]
0{,}99997\,08804\;16&\left[\frac{1}{1+\varepsilon}=1-\varepsilon+\varepsilon^2-+\cdots\right]\\[3pt]
9\,99970\;88&[\times\,0{,}99\ \text{wie oben}]\\\cline{1-1}
0{,}99987\,08833\;28&[\times\,0{,}9999\ \text{wie oben}]\\
999\,87088\;33&\\\cline{1-1}
0{,}98987\,21744\mathord{.}95.&
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}Dies ist nun der gesuchte reziproke Wert, der mit dem nach der ersten
Methode gefundenen auf 9 Stellen übereinstimmt. Man sieht, es wird zunächst durch geeignete Multiplikation, und zwar wieder unter geschickter Verwendung der welschen Praktik, eine Zahl hergestellt, die nur um einen sehr
kleinen Betrag $\varepsilon$ grösser ist als 1. Dann ist der reziproke Wert sehr nahe
gleich $1-\varepsilon+\varepsilon^2$, während die folgenden Glieder der unendlichen Reihe vernachlässigt werden können. Mit der sich ergebenden Zahl $1-\varepsilon+\varepsilon^2$ werden
nun die gleichen Multiplikationen vorgenommen wie mit der ursprünglichen
Zahl, und so erhält man alsdann den gesuchten reziproken Wert.

Eine andere Rechnung dieser Art, dazu mit grösserem Kraftaufwand,
aber ohne jede erläuternde Bemerkung, findet sich auf einem Zettel des
\Xleaf{orig}{en}{582}{VI 27}\ArithmeticHead{27}{R}{VI. GAUSS’ METHODEN, DIE FAKTOREN GROSSER ZAHLEN ZU FINDEN.}
\setcounter{footnote}{0}\nobreak{}Nachlasses\begingroup\GPbothways{orig-429}\footnote{Arithmetik a 5, Kapsel 40.}\endgroup. Die Bemerkungen zum vorigen Beispiel erleichtern das Verständnis
dieser Rechnung, die ein Torso geblieben ist.
\begingroup\footnotesize\setlength{\arraycolsep}{2pt}
\[
\begin{array}{rl}
603[{,}]5533905\,9327376220\,042218105&[=x]\\
1207\;1067811\,8654752440\,084436211&[=2x]\\
18\;1066017\,1779821286\,601266543&[=0{,}03x]\\
1189\;0001794\,6874931153\,483169668&[=1{,}97x=2x-0{,}03x]\\
41\;0000061\,8857756246\,671833436\;83&[:29]\\
1{,}\;0000001\,5094091615\,772483742\;3617&[:41]\\
1\,5000002264\,113742365\,8725&[\times15\mathord{.}10^{-8}]\\\cline{1-1}
1{,}\;0000000\,0094089351\,658741376\;4892.&
\end{array}
\]
\endgroup
\noindent Es würde zu sehr das Eingehen auf Einzelheiten erfordern, wenn wir bei den
interessanten Gedankengängen verweilen wollten, die dieser Rechnung zugrunde
liegen; es kann daher unter nochmaligem Hinweis auf das vorhergehende
Beispiel dem Leser überlassen werden\begingroup\GPbothways{orig-430}\footnote{Auf $29\mathord{.}41=1189$ kommen wir an einer späteren Stelle noch einmal zu sprechen. Man beachte, dass \textsc{Gauss} hier durch 29 und 41 dividiert, ohne Reste aufzuschreiben.}\endgroup. \textsc{Gauss} hat hier abgebrochen, wahrscheinlich, weil er sich bei der Multiplikation $15\mathord{.}10^{-8}$ verrechnet hat (statt
$1500000226\ldots$ steht nämlich in der Handschrift $150000225141137423658\ldots$).
Durch irgend eine Kontrollrechnung scheint er den Fehler bemerkt zu haben,
und so unterliess er es, den reziproken Wert zu ermitteln.
\par
\Needspace{3\baselineskip}\endgroup
\begingroup
\ArithmeticHead{27}{R}{VI. GAUSS’ METHODEN, DIE FAKTOREN GROSSER ZAHLEN ZU FINDEN.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s7}VI.\\[3pt]{\large\textls[80]{\textsc{Gauss}’ Methoden, die Faktoren grosser Zahlen zu finden.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In den meisten der bisher behandelten Beispiele beginnt die Rechnung
mit einer Faktorenzerlegung, und damit kommen wir an eine der bemerkenswertesten Stellen in \textsc{Gauss}’ rechnerischer Betätigung, an die Stelle, wo Zahlentheorie und Zahlenrechnen vielleicht am vollkommensten ineinandergreifen.
Die Hauptergebnisse auf diesem Gebiet sind in den \textit{Disquisitiones arithmeticae}
auseinandergesetzt und längst Gemeingut aller Zahlentheoretiker; wir können
uns daher, ohne auf allgemeine Entwicklungen einzugehen, auf die besonderen
Vorteile beschränken, die er von Fall zu Fall angewandt hat.
\Xleaf{orig}{en}{583}{VI 28}\ArithmeticHead{28}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\noindent\hspace*{\parindent}Bei der Berechnung von $\sqrt[4]{2}$ (S.~23) tritt die Zahl 435607 auf, und es
gilt zu untersuchen, ob sie in Faktoren zerlegbar ist. Zunächst findet \textsc{Gauss},
und das kostet ihn sicherlich nur wenige Sekunden,
\[
435607=7+660^2.
\]
\noindent Dann sucht er 435607 auf eine zweite Art in $7\alpha^2+1\mathord{.}\beta^2$ zu zerlegen. Die
Überlegung wird sich wohl nicht streng nach der in den \textit{Disquisitiones} gegebenen Methode der Exkludenten\begingroup\GPbothways{orig-431}\footnote{Werke I, S.~391 ff. Diese Methode hat \textsc{Gauss} anscheinend nur dann vorschriftsmässig angewandt, wenn es galt, nachzuweisen, dass die zu untersuchende Zahl Primzahl war.}\endgroup{} abgespielt haben, sondern vielleicht folgendermassen:
\[
\begin{gathered}
7\alpha^2+1\mathord{.}\beta^2=7\mathord{.}1^2+1\mathord{.}660^2\\
7(\alpha^2-1)=660^2-\beta^2=(660+\beta)(660-\beta).
\end{gathered}
\]
\noindent Einer der beiden Faktoren auf der rechten Seite muss nun durch 7 teilbar
sein. Man wähle den ersten. Der kleinste Wert für $\beta$ ist 5, allgemein $5+7k$;
denn es ist: $665=95\mathord{.}7$. Man führe die Division durch 7 aus und erhält:
\[
\alpha^2-1=\frac{660+\beta}{7}(660-\beta)
\]
\noindent oder
\[
\alpha^2=\frac{660+\beta}{7}(660-\beta)+1.
\]
\par\noindent\hspace*{\parindent}Für $\beta=5$ kommt $95\mathord{.}655+1$; diese Zahl kann keine Quadratzahl sein,
da sie den Viererrest 2, also einen quadratischen Nichtrest hat. Wir bleiben
zunächst bei Fünferzahlen, müssen also $k=5$ setzen. Dann erhalten wir
$660+40=700$. Also:
\[
\alpha^2=100\mathord{.}620+1=62001=\frac{1000}{4}\mathord{.}248+1=249^2.
\]
\noindent Somit ergibt sich:
\[
435607=7\mathord{.}249^2+1\mathord{.}40^2.
\]
\par\noindent\hspace*{\parindent}Aus dem Gleichungssystem
\[
\begin{aligned}
7\mathord{.}\phantom{249}1^2+1\mathord{.}660^2&=435607\\
7\mathord{.}249^2+1\mathord{.}\phantom{6}40^2&=435607
\end{aligned}
\]
\noindent folgt: Wenn 435607 in Primfaktoren zerlegt werden kann, so müssen diese
auch in $(249\mathord{.}660+40)(249\mathord{.}660-40)$ enthalten sein. Der erste Faktor ist
\[
\frac14\mathord{.}660000-660+40=164380=20\mathord{.}8219.
\]
\Xleaf{orig}{en}{584}{VI 29}\ArithmeticHead{29}{R}{VI. GAUSS’ METHODEN, DIE FAKTOREN GROSSER ZAHLEN ZU FINDEN.}
\setcounter{footnote}{0}\nobreak{}Die Faktoren 2 und 5 können nicht in Betracht kommen, also probieren wir
die Division durch 8219. Diese Division geht in der Tat auf, und damit
haben wir die Zerlegung auf S.~23\begingroup\GPbothways{orig-432}\footnote{Das Verfahren stammt von \textsc{Euler}, \textit{Quomodo numeri praemagni sint explorandi, utrum sint primi nec ne}, Novi Comment. Acad. Petropol. \textbf{13} (1768), 1769, S.~67, \textsc{Leonhardi Euleri}, Opera Omnia, ser. I, vol. III, S.~112; da jedoch die Mehrzahl der von uns hier wiedergegebenen Jugendübungen \textls[100]{vor 1795} datiert werden muss, also vor den bedeutsamen Zeitpunkt, wo \textsc{Gauss} in Göttingen \textsc{Euler}s Werke kennen lernte, so folgt mit grosser Wahrscheinlichkeit, dass \textsc{Gauss} sich auch diesen Weg selbständig erschlossen hat}\endgroup.

Die Begründung ist ja einfach:
\[
\begin{array}{c}
a\mathord{.}\alpha_1^2+b\mathord{.}\beta_1^2=n\\
a\mathord{.}\alpha_2^2+b\mathord{.}\beta_2^2=n\\\hline
a(\alpha_1^2\beta_2^2-\alpha_2^2\beta_1^2)=n(\beta_2^2-\beta_1^2).
\end{array}
\]
\par\noindent\hspace*{\parindent}Ist $a$ mit $n$ teilerfremd, so müssen alle Faktoren von $n$ in dem Klammerausdruck auf der linken Seite enthalten sein, w. z. b. w.

Aus der Beweisführung erkennt man sofort, dass man statt $n$ auch irgend
ein Vielfaches von $n$ in die Form $a\alpha_1^2+b\beta_1^2$ setzen kann. In dem andern
Beispiel auf S.~22 hat \textsc{Gauss} statt der Zahl 2209139 das Doppelte dieser
Zahl in $3\mathord{.}1209^2+115\mathord{.}17^2$ zerlegt. Nun erhalten wir wieder:
\[
\begin{gathered}
3(1209^2-\alpha^2)=115(\beta^2-17^2)\\
3\mathord{.}\frac{1209+\alpha}{115}(1209-\alpha)+17^2=\beta^2.
\end{gathered}
\]
\noindent $\alpha$ hat die Form $56+\varkappa\mathord{.}115$, und für $\varkappa=0,\;1,\;2,\;3$ hat man:
\[
\alpha=56,\;171,\;286,\;401\ \ldots\ \text{und}\ \frac{1209+\alpha}{15}=11,\;12,\;13,\;14\ \ldots
\]
\begingroup\footnotesize\setlength{\tabcolsep}{2.5pt}
\begin{center}
\begin{tabular}{rlllllllll}
1)&$\varkappa=0$&$3\mathord{.}11\mathord{.}(\ldots\ 3)+17^2$&endigt auf&8,&kann&also&kein&Quadrat&sein.\\
2)&$\varkappa=1$&$3\mathord{.}12\mathord{.}(\ldots\ 8)+17^2$&»\quad »&7,&»&»&»&»&»\\
3)&$\varkappa=2$&$3\mathord{.}13\mathord{.}(\ldots23)+17^2$&»\quad »&86,&»&»&»&»&»\\
\multicolumn{10}{l}{4)\quad $\varkappa=3\quad 3\mathord{.}14\mathord{.}808+17^2=202\mathord{.}168+17^2=(185+17)(185-17)+17^2=185^2.$}
\end{tabular}
\end{center}
\endgroup
\noindent Die übrige Rechnung ist auf S.~22 ausgeführt.

Diese Faktorenzerlegung spielt auch aus einem andern Grunde bei \textsc{Gauss}
eine wichtige Rolle. Es wurde schon darauf aufmerksam gemacht, dass \textsc{Gauss}
seit früher Jugend nach einem Verteilungsgesetz der Primzahlen geforscht
hat, und dass ihm daher die Primzahlen innerhalb eines möglichst grossen
Zahlengebiets bekannt sein mussten. Zu Beginn seiner Laufbahn war dieses
\Xleaf{orig}{en}{585}{VI 30}\ArithmeticHead{30}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}\nobreak{}Gebiet noch klein; später wurde es, namentlich durch den Einfluss von \textsc{Euler}s
Schriften, immer weiter erstreckt. Es galt also in seiner ersten Zeit, das
Gebiet zu erweitern, und später war es nützlich, Stichproben auf ausgearbeitete
Primzahltabellen zu machen. Dazu kam, dass er grosse Zahlen, die ihm bei
seinen Forschungen begegneten, auf ihre Zerlegbarkeit in Faktoren zu untersuchen pflegte, und so erklärt es sich wohl auch, dass die so vielseitig untersuchten Zahlen sich seinem von Natur schon gewaltigen Gedächtnis derart
einprägten, dass er stets darüber verfügen konnte. Daher ist auch das schriftliche Verzeichnis der von ihm untersuchten Zahlen nicht allzu reichhaltig.
Auf einem im Nachlass befindlichen Zettel\begingroup\GPbothways{orig-433}\footnote{Arithmetik a 5, Kapsel 40.}\endgroup{} findet sich ein solches, das hier
wiedergegeben werden soll:

Numeri quorum divisores per methodos nostras experti sumus\begingroup\GPbothways{orig-434}\footnote{Vergl. \textit{Calculus numerico-exponentialis}, Werke III, S.~426 ff. und X, 1, S.~551. Die Zahl 5), also 317827, geht, wie \textsc{Goldscheider} bemerkt hat, aus 12071067811865 durch Division mit $2\mathord{.}9\mathord{.}211$ hervor; dabei ist $1{,}2071067811865$ der um seine beiden letzten Dezimalstellen verkürzte Näherungswert von $\frac12+\frac12\sqrt2$, den wir auf S.~22 besprochen haben.}\endgroup.
\begingroup\footnotesize\setlength{\arraycolsep}{3pt}
\[
\begin{array}{rl}
1)&2969257\left(\text{pr. pr. }e^{\frac{-25\pi}{4}}:10\ldots\right)=1657^2+11^2\mathord{.}1848\ \text{adeoque primus.}\\
2)&\phantom{2}556027=33\mathord{.}87^2+10\mathord{.}175^2\ \text{primus.}\\
3)&\phantom{2}119443=11\mathord{.}29^2+35\mathord{.}81^2.\\
&\phantom{2119443}\left.\begin{aligned}
&=\left[\tfrac12\right]\mathord{.}11\mathord{.}29^2+35\mathord{.}81^2\\
&=\phantom{\left[\tfrac12\right]\mathord{.}}11\mathord{.}69^2+35\mathord{.}73^3
\end{aligned}\right\}\,31\mathord{.}3853.\\
4)&\phantom{2}274691=521^2+130\mathord{.}5^2=311^2+130\mathord{.}37^2=31\mathord{.}8861.\\
5)&\phantom{2}317827=3\mathord{.}81^2+22^2\mathord{.}616\ \text{primus.}\\
6)&\phantom{2}270071.\\
7)&\phantom{2}208321=\\
8)&\phantom{2}241403=\frac{29692569}{123}=491^2+322=475^2+322\mathord{.}49=163\mathord{.}1481.
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}Bei dieser Gelegenheit hat \textsc{Gauss} vermutlich Material zu seinen \textit{Disquisitiones} gesammelt. Denn das Charakteristische ist auch hier wieder, dass die
Sätze induktiv gefunden wurden, um dann von umfassenden Gesichtspunkten
aus deduktiv erschlossen zu werden.

Eine ältere Sammlung induktiv ermittelten Materials hat sich im Nachlass nicht vorgefunden; nur das folgende Beispiel ist vorhanden\GPalsoat{orig-433}{\textsuperscript{1)}}, vielleicht
\Xleaf{orig}{en}{586}{VI 31}\ArithmeticHead{31}{R}{VI. GAUSS’ METHODEN, DIE FAKTOREN GROSSER ZAHLEN ZU FINDEN.}\nobreak{}ein Überbleibsel einer ehemals reicheren Sammlung, die wohl nach ihrer deduktiven Erledigung vernichtet worden ist:

Propositio quae demonstrationem exspectat. Si datur Quadratum, quod
per $z$ divisum residuum $r$ efficit — datur item Quadratum, quod per $4r+z$
divisum dat idem residuum: siquidem $4r+z$ sit numerus primus.

Auf dem Zettel stand erst noch ein Zusatz, der anscheinend die Möglichkeit offen liess, dass die Zahl $4r+z$ auch Potenz einer Primzahl sein könne;
dieser Zusatz ist gestrichen.

In der Handschrift ist es ungewiss, ob es heisst »datur idem quadratum«
oder »item quadratum«. Wahrscheinlich schrieb \textsc{Gauss} erst idem und hat
dann das d in t verbessert. Bei dieser Annahme erhält man einen Satz, der
sich mit Hilfe des Reziprozitätsgesetzes leicht beweisen lässt. Er lautet: Wenn
$r$ quadratischer Rest mod $z$ ist, so ist $r$ auch quadratischer Rest mod $4r+z$, falls
$4r+z$ eine Primzahl ist. Zum Beweis haben wir vier Fälle zu unterscheiden:

a) $r$ ist von der Form $4n+1$, $z$ ebenfalls, und demnach auch $4r+z$.
Da nach Voraussetzung $r$ quadratischer Rest mod $z$ ist, so ist nach dem Reziprozitätsgesetz $z$ quadratischer Rest mod $r$, daher auch $4r+z$ quadratischer
Rest mod $r$, und daher auch wieder umgekehrt $r$ quadratischer Rest mod $4r+z$,
falls $4r+z$ Primzahl ist.

b) $r$ ist von der Form $4n+1$, $z$ von der Form $4n+3$, $4r+z$ von der
Form $4n+3$; $r$ qu. R. mod $z$, $z$ qu. R. mod $r$, $4r+z$ qu. R. mod $r$, $r$ qu. R.
mod $4r+z$.

c) $r$ ist von der Form $4n+3$, $z$ von der Form $4n+1$, $4r+z$ von der
Form $4n+1$; $r$ qu. R. mod $z$, $z$ qu. R. mod $r$, $4r+z$ qu. R. mod $r$, $r$ qu. R.
mod $4r+z$.

d) $r$ ist von der Form $4n+3$, $z$ ebenfalls; daher auch $4r+z$; $r$ qu. R.
mod $z$, $z$ Nichtrest mod $r$, $4r+z$ Nichtrest mod $r$, $r$ qu. R. mod $4r+z$, q. e. d.
Man erkennt leicht, dass sich der Beweis auch für jeden Primzahlmodul von
der Form $4k+z$ führen liesse.

Als \textsc{Gauss} die »propositio« aufschrieb, kannte er das Reziprozitätsgesetz
noch nicht; das beweist der Zusatz »quae demonstrationem exspectat«. Sie ist
also empirisch gefunden und diente ihm möglicherweise zur Kontrolle seiner
Tafel des quadratischen Charakters der Primzahlen, von der jetzt die Rede
sein wird.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{587}{VI 32}
\ArithmeticHead{32}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s8}VII.\\[3pt]{\large\textls[80]{Die Tafel des quadratischen Charakters der Primzahlen.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Bei dem Bestreben, grosse Zahlen in Faktoren zu zerlegen, ist der im
vorigen Abschnitt gekennzeichnete Weg nicht der erste und nicht der einzige
gewesen. Die frühesten Versuche bestanden wohl darin, dass er Zahlengruppen
von der Form $a^2+1$, $a^2+2$, $a^2+3$, $a^2+4$, $a^2+5$, $a^2+7$, $a^2+9$, $a^2+11$,
allgemein $a^2+p$ bezw. $a^2+p^2$ aufstellte und alle Zahlen dieser Gruppen in
ihre Primfaktoren zerlegte. Die Beobachtungen, die er bei dieser Gelegenheit machte, führten ihn sowohl zu der jetzt zu besprechenden Theorie der
quadratischen Reste, als auch zu der \textit{Tafel zur Cyklotechnie}, von der im
nächsten Abschnitt die Rede sein wird.

Die Beobachtungen über quadratische Reste und Nichtreste waren zwar
schon vor \textsc{Gauss} von \textsc{Fermat}, \textsc{Euler} und \textsc{Legendre} gemacht worden, aber
dem jugendlichen Forscher stand zu jener Zeit noch keine Literatur zur Verfügung\begingroup\GPbothways{orig-435}\footnote{\textsc{Euler}s wichtigste Arbeiten auf diesem Gebiet:
\begin{list}{\arabic{enumi}.}{\usecounter{enumi}\setlength{\leftmargin}{1.5em}\setlength{\itemsep}{0pt}\setlength{\topsep}{1pt}}
\item \textit{Theoremata circa divisores numerorum in hac forma $paa+qbb$ contentorum.} Comm. acad. Petrop. \textbf{14} (1744/6), 1757, S.~151—181; \textsc{Leonhardi Euleri}, Opera omnia, series I, vol. II, S.~194—222.
\item \textit{De numeris qui sunt aggregata duorum quadratorum.} Novi comm. acad. Petrop. \textbf{4} (1752/3), 1758, S.~3 bis 40; Opera, ibid., S.~295—327.
\item \textit{Specimen de usu observationum in mathesi pura.} Novi comm. acad. Petrop. \textbf{6} (1756/7), 1761, S.~185 bis 230; Opera, ibid., S.~459—492.
\item \textit{Observationes circa divisionem quadratorum per numeros primos.} Opuscula analytica I, 1783, S.~64—84; Opera, series I, vol. III, S.~497.
\end{list}}\endgroup.

\textsc{Gauss} bemerkte wohl bald, dass zu jeder Zahl bestimmte Reste und Nichtreste gehören, dass das Produkt zweier Reste, sowie auch das zweier Nichtreste ein Rest, dagegen das Produkt eines Restes und eines Nichtrestes ein
Nichtrest ist, dass ferner die Untersuchung für eine zusammengesetzte Zahl
als Modul dieselben Reste und Nichtreste liefert, wie die für ihren kleinsten
Primteiler. Um nun einerseits diese Beobachtungen praktisch zu verwerten
und andererseits möglicher Weise noch tiefer in das neue Gebiet hineinschauen
zu können, unternahm er eine Arbeit, die wieder höchst charakteristisch für
seine Gewandtheit und Ausdauer ist. Er stellte eine Tabelle auf, die die
Primzahlen von 2 bis 997 als Reste in bezug auf die Primzahlen von 3 bis
\Xleaf{orig}{en}{588}{VI 33}\ArithmeticHead{33}{R}{VII. DIE TAFEL DES QUADRATISCHEN CHARAKTERS DER PRIMZAHLEN.}\setcounter{footnote}{0}\nobreak{}503 als Teiler enthält. Um einen Begriff von der Grösse dieses Unternehmens
zu geben, wollen wir nur durch einfache Abzählung feststellen, dass \textls[120]{16320mal
untersucht werden musste, ob eine Zahl quadratischer Rest oder
Nichtrest} war.\linebreak Entspricht nun der erzielte Gewinn dieser gewaltigen Arbeit? Wir dürfen diese Frage wohl bejahen. Denn abgesehen von der erreichten Gewandtheit in der Gewinnung von quadratischen Resten war \textsc{Gauss}
nun in der Lage, seine Methode der Exkludenten sehr weittragend auszugestalten, und wir wollen nachher an einem Beispiel zeigen, wie eine Faktorenzerlegung mit Hülfe dieser Tafel vor sich geht. Ausserdem aber wurde seine
Mühe glänzend belohnt durch den erzielten zahlentheoretischen Gewinn, nämlich durch die Erkenntnis des berühmten Satzes, den er »Theorema fundamentale in doctrina de residuis quadraticis« nannte. Dieses Gesetz, das Reziprozitätsgesetz der quadratischen Reste nach \textsc{Legendre}, von diesem und vor
ihm auch von \textsc{Euler} durch Induktion gefunden, wurde nun von \textsc{Gauss} zum
ersten Male bewiesen. \textsc{Gauss} gibt im ganzen acht verschiedene Beweise für
diesen Satz, woraus wir schliessen dürfen, welche grosse Bedeutung er ihm
beimisst\begingroup\GPbothways{orig-436}\footnote{Vergl. P. \textsc{Bachmann}, \textit{Über Gauss’ zahlentheoretische Arbeiten}, Abhandlung 1 dieses Bandes, S.~14 ff. und 45 ff.}\endgroup.

Doch nun zu der praktischen Verwendung für die Zahlenzerlegung! Wir
wählen das Beispiel, das \textsc{Gauss} in seinen \textit{Disquisitiones} wiederholt benutzt,
997331, d. i. $314159265:(9\mathord{.}5\mathord{.}7)$. Für diese Zahl ermittelt er die quadratischen Reste $-6,\;+13,\;-14,\;+17,\;+37,\;-53$. Auf Grund der Tafel
findet er, dass von allen Primzahlen bis 997 nur 127 die für 997331 gefundenen quadratischen Reste hat, dass also keine andere dieser Primzahlen
als 127 in 997331 ohne Rest enthalten sein kann.

In einem Brief an \textsc{Zimmermann}\begingroup\GPbothways{orig-437}\footnote{Werke X, 1, S.~20.}\endgroup{} spricht \textsc{Gauss} über dieses Verfahren und
bemerkt dabei »dies ist nämlich nur Eine einzelne Anwendung der Tafel«. Er
hat also anscheinend noch mancherlei andere Anwendungen im Auge gehabt;
allein im Nachlass hat sich nichts darüber gefunden. Doch gehen wir wohl
nicht fehl, wenn wir annehmen, dass er mit Hilfe dieser Tafel seine Methode
der Exkludenten zu höchster Leistungsfähigkeit zu steigern vermochte, so dass
er sich dieses Hilfsmittels bedienen konnte bei der Lösung der Aufgabe
\Xleaf{orig}{en}{589}{VI 34}\ArithmeticHead{34}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}\nobreak{}$n=ax^2+by^2$, bei der \textsc{Pell}schen Gleichung, sowie bei einer Aufgabe, die
uns im nächsten Abschnitt entgegentreten wird. Die Tafel vermag auch oft
sehr einfach darüber Aufschluss zu geben, dass eine Zahl zusammengesetzt
ist. Z. B. 997331 hat den quadratischen Rest $-53$, also müsste nach dem
Reziprozitätsgesetz $-997331$ ein Rest mod 53 sein. $-997331$ hat mod 53 den
Rest $-30$, $-30$ müsste daher quadratischer Rest mod 53, also $53-30=23$
quadratischer Rest mod 53 sein. Die Tafel zeigt aber 23 als Nichtrest, folglich kann 997331 keine Primzahl sein.

In dem zitierten Briefe an \textsc{Zimmermann} spricht \textsc{Gauss} auch davon, dass
man die \textls[120]{quadratischen Reste auf Stäbchen anbringen} könne, wodurch
die praktische Verwendbarkeit noch erhöht würde. Auch in den \textit{Disquisitiones}\begingroup\GPbothways{orig-438}\footnote{Werke I, S.~404, 405.}\endgroup{}
äussert er sich darüber: »Ad summum autem commoditatis fastigium usus talis
tabulae evehetur, si singulae columellae verticales, e quibus constat, exsecantur
lamellisque aut baculis (\textsc{Neper}ianis similibus) agglutinantur, ita ut eae, quae
in quovis casu sunt necessariae, i. e. quae numeris $r,\;r',\;r''$ etc. residuis numeri propositi in factores resolvendi, respondent, separate examinari possint..«.
\textsc{Gauss} ist nun nicht bei der theoretischen Erörterung stehen geblieben, sondern er hat den Gedanken in die Tat umgesetzt und sich \textls[120]{einen solchen
Apparat selbst hergestellt}, der sich jetzt im \textsc{Gauss}archiv befindet. Wir
sind daher in der Lage, ihn auf Grund eigener Anschauung beschreiben zu
können.

Von den 13 gleichlangen, schmalen, mit Papier überklebten Holzstäbchen
ist das erste äusserst sorgfältig in gleiche Teile eingeteilt, so dass die Primzahlen von 7 bis 553 in gleichen Abständen darauf angebracht werden konnten.
Auf den übrigen 12 sind Streifen, wo ein quadratischer Rest ist, und leere
Stellen da, wo ein Nichtrest ist.

Merkwürdiger Weise sind es aber nicht Stäbchen für die aufeinanderfolgenden Primzahlen, sondern für $-1,\;2,\;-2,\;3,\;-3,\;5,\;-5,\;-6,\;7,\;11,$
$13,\;17$. Es scheint daraus hervorzugehen, dass \textsc{Gauss} einen Kunstgriff besass,
um einige von diesen Resten besonders bequem zu erhalten. Äusserungen
über einen derartigen Kunstgriff liessen sich nicht ermitteln, doch ist es höchst
wahrscheinlich, dass er die Fertigkeit besass, gegebene grosse Zahlen sehr
\Xleaf{orig}{en}{590}{VI 35}\ArithmeticHead{35}{R}{VII. DIE TAFEL DES QUADRATISCHEN CHARAKTERS DER PRIMZAHLEN.}
\setcounter{footnote}{0}\nobreak{}rasch in die Form $a^2+b^2$, sowie $a^2\pm xb^2\ (x=2,\;3,\;5,\;7,\;11,\;13,\;17)$ und endlich in die Form $2a^2+3b^2$ zu bringen. Fand er z. B. $n=a^2+5b^2$, so
multiplizierte er mit 5 und erhielt $5n=5a^2+25b^2$, $5n-5a^2=(5b)^2$, also
ist $-5a^2$, mithin auch $-5$ quadratischer Rest. Diese Vermutung gewinnt
dadurch an Wahrscheinlichkeit, dass \textsc{Gauss} dem allgemeinen Problem (\textit{Disqu.
Arithm.}, art. 146\GPmarkat{orig-439}{\textsuperscript{1}}\setcounter{footnote}{1}\begingroup\GPplainnote{orig-439}\footnotetext{Werke I, S.~111.}\endgroup): »Propositis duobus numeris quibuscunque $P,\;Q$, invenire,
utrum alter $Q$, alterius $P$ residuum sit an non residuum« die Betrachtung von
Einzelfällen vorausschickt, und zwar: Residuum $-1$ (S.~82), Residua $+2$ et
$-2$ (S.~84), Residua $+3$ et $-3$ (S.~88), Residua $+5$ et $-5$ (S.~90), De $\pm7$
(S.~93).

Die Anfertigung der Stäbchen ist mit der wunderbaren Sorgfalt ausgeführt, die auch \textsc{Gauss}’ übrige Arbeiten kennzeichnet; die Striche und Punktierungen sind mit solcher Genauigkeit gemalt, dass man sie auf den ersten
Anblick für gedruckt halten möchte.

Auch die ausführliche Tafel, die \textsc{Schering} unter dem Titel \textit{Tafel des
quadratischen Charakters der Primzahlen}\begingroup\GPbothways{orig-440}\footnote{Werke II, S.~399.}\endgroup{} veröffentlicht hat (in der Handschrift
lautet der Titel: \textit{Quadratorum numeris primis divisorum residua lateralia}), ist
peinlich sorgfältig ausgeführt. \textsc{Schering} hat in der \textsc{Gauss}schen Tafel 190
Fehler gefunden, die er bei der Drucklegung berichtigte. Unsere Hoffnung,
aus der Verteilung dieser Fehler einen Schluss auf die bei der Berechnung
der Tafel angewandten Methoden ziehen zu können, hat sich nicht erfüllt,
nur eine bemerkenswerte Tatsache hat sich ergeben, nämlich die, dass \textsc{Gauss}
das \textls[120]{Reziprozitätsgesetz nicht zur Kontrolle benutzt} hat.

Es ist daher nicht unwahrscheinlich, dass er dies Gesetz noch nicht
kannte, als er die Tabelle anfertigte, und dass er es erst während der Herstellung derselben induktiv fand. Allerdings ist auch die Möglichkeit nicht
abzuweisen, dass er hier überhaupt keine Kontrollrechnung vorgenommen hat.
Diese Frage wird uns noch in einem späteren Abschnitt beschäftigen.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{591}{VI 36}
\ArithmeticHead{36}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s9}VIII.\\[3pt]{\large\textls[80]{Zur Cyklotechnie.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Wir kommen nun zu den merkwürdigsten Tabellen, die \textsc{Gauss} aufgestellt
hat, und die sowohl in bezug auf ihren eigentlichen Zweck, als auch in bezug
auf die bei der Aufstellung angewandte Methode bisher ein Rätsel geblieben
sind. Es sind dies die \textit{Tafeln zur Cyklotechnie}\begingroup\GPbothways{orig-441}\footnote{Werke II, S.~477.}\endgroup.

Der ursprüngliche Zweck dieser Tafeln war wohl, wie schon der Name
andeutet, die Erleichterung, die sie für die genaue Berechnung der Bögen
gewähren, deren Cotangenten gegebene rationale Zahlen sind. Aber \textsc{Schering}
schreibt schon in seinen Bemerkungen zu diesen Tafeln\begingroup\GPbothways{orig-442}\footnote{Ebenda, S.~499 und 500.}\endgroup:

»Die hierauf hinzielenden Entwicklungen, die sich in dem handschriftlichen Nachlass finden, sind wenig ausgedehnt.«

Daraus lässt sich vermuten, dass sie \textsc{Gauss} zu dem erwähnten Zweck
wenig benutzt hat. Halten wir aber die Tatsache daneben, dass die ersten
Rechnungen für die Tafeln der Zeit der Ausarbeitung der \textit{Disquisitiones Arithmeticae} angehören, und dass in den Jahren 1846 und 1847 noch an der Sichtung, Ordnung und Vervollständigung derselben gearbeitet wurde, so ist der
Schluss wohl berechtigt, dass \textsc{Gauss} mit diesen Tafeln andere Pläne verfolgte.
Es wird jedoch zweckmässig sein, zunächst der Herstellung dieser Tafeln nachzugehen und erst dann Vermutungen über den Zweck zu äussern.

Bei der Herstellung der Tafeln hat \textsc{Gauss}, wie \textsc{Schering} bereits richtig
vermutet hat, besondere Kunstgriffe angewandt. \textsc{Schering} vermochte indessen
aus dem handschriftlichen Nachlass nur eine Regel aufzufinden, die aus drei
Zahlen der Tafel eine vierte zu finden lehrt, während es sich doch hauptsächlich darum handelt, aus zwei Zahlen eine dritte zu ermitteln. Wir wollen
nun versuchen, zu zeigen, in welcher Weise die Tafeln vermutlich entstanden
sind.

Die erste Tafel enthält die \textls[120]{zerlegbaren} $a^2+1$. Zerlegbar nennt \textsc{Gauss}
diejenigen Zahlen von der Form $a^2+1$, die nur Primteiler unter 200 haben.
Links stehen die Zahlen $a$, rechts die Primfaktoren von $a^2+1$, wobei noch
zu beachten ist, dass der Primfaktor 2 überall weggelassen wurde.
\par
\Needspace{8\baselineskip}\Xleaf{orig}{en}{592}{VI 37}\ArithmeticHead{37}{R}{VIII. ZUR CYKLOTECHNIE.}
\setcounter{footnote}{0}
\begin{center}\GaussNewcommand{\arraystretch}{1.13}\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|l@{\qquad}r|l@{\qquad}r|l@{\qquad}r|l}
2 & $5$ & 19 & $181$ & 46 & $29\mathord{.}73$ & 93 & $5\mathord{.}5\mathord{.}173$\\
3 & $5$ & 21 & $17\mathord{.}13$ & 47 & $5\mathord{.}3\mathord{.}17$ & 98 & $5\mathord{.}17\mathord{.}113$\\
4 & $17$ & 22 & $5\mathord{.}97$ & 50 & $41\mathord{.}61$ & 99 & $13\mathord{.}13\mathord{.}29$\\
5 & $13$ & 23 & $5\mathord{.}53$ & 55 & $17\mathord{.}89$ & 100 & $37\mathord{.}137$\\
6 & $37$ & 27 & $5\mathord{.}73$ & 57 & $5\mathord{.}5\mathord{.}5\mathord{.}13$ & 105 & $37\mathord{.}149$\\
7 & $5\mathord{.}5$ & 28 & $5\mathord{.}157$ & 68 & $5\mathord{.}5\mathord{.}5\mathord{.}37$ & 111 & $61\mathord{.}101$\\
8 & $5\mathord{.}13$ & 30 & $17\mathord{.}53$ & 70 & $13^2\mathord{.}29$ & 112 & $5\mathord{.}13\mathord{.}193$\\
9 & $41$ & 31 & $13\mathord{.}37$ & 72 & $5\mathord{.}17\mathord{.}61$ & 117 & $5\mathord{.}37\mathord{.}37$\\
10 & $101$ & 32 & $5\mathord{.}5\mathord{.}41$ & 73 & $5\mathord{.}13\mathord{.}41$ & 119 & $73\mathord{.}97$\\
11 & $61$ & 33 & $5\mathord{.}109$ & 75 & $29\mathord{.}97$ & 123 & $5\mathord{.}17\mathord{.}89$\\
12 & $5\mathord{.}29$ & 34 & $13\mathord{.}89$ & 76 & $53\mathord{.}109$ & 128 & $5\mathord{.}29\mathord{.}113$\\
13 & $5\mathord{.}17$ & 37 & $5\mathord{.}137$ & 80 & $37\mathord{.}173$ & 129 & $53\mathord{.}157$\\
14 & $197$ & 38 & $5\mathord{.}17\mathord{.}17$ & 81 & $17\mathord{.}193$ & 132 & $5\mathord{.}5\mathord{.}17\mathord{.}41$\\
15 & $113$ & 41 & $29\mathord{.}29$ & 83 & $5\mathord{.}13\mathord{.}53$ & 133 & $5\mathord{.}29\mathord{.}61$\\
17 & $5\mathord{.}29$ & 43 & $5\mathord{.}5\mathord{.}37$ & 91 & $41\mathord{.}101$ & 142 & $5\mathord{.}37\mathord{.}109$\\
18 & $5\mathord{.}5\mathord{.}13$ & 44 & $13\mathord{.}149$ & & & &
\end{tabular}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Die Zahlen $a$, für die $a^2+1$ nicht zerlegbar ist, hat \textsc{Gauss} weggelassen.
— Im ersten Hunderter für $a$ empfiehlt sich ein Verfahren, das sicherlich
\textsc{Gauss} nicht entgangen ist, und das er bei einer andern Gelegenheit\begingroup\GPbothways{orig-443}\footnote{Besprechung von \textsc{Burckhardt}, \textit{Tables des Diviseurs}, 1814, Werke II, S.~183.}\endgroup{} warm
empfohlen hat, nämlich die Anwendung eines \textls[120]{Zahlensiebs}. Man sieht
nämlich leicht, dass zu 2, 7, 12, 17, 22 usw., also zu allen Zahlen von der
Form $5n+2$ der Faktor 5 gehört; ebenso gehört er zu allen Zahlen von der
Form $5n-2$. Der Faktor 13 findet sich zuerst bei 5; man darf ihn mit
Sicherheit erwarten bei $13n+5$ und bei $13n-5$. Der Faktor 17 findet sich
zuerst bei 4, folglich bei allen Zahlen von der Form $17n+4$ und $17n-4$\begingroup\GPbothways{orig-444}\footnote{Nach diesem Verfahren hat \textsc{Euler} sämtliche $a^2+1$ bis $a=1500$ in Primfaktoren zerlegt: \textit{De numeris primis valde magnis.} Nov. Comm. \textbf{9} (1762/3), \textsc{Leonhardi Euleri}, Opera omnia, ser. I, vol. IV, S.~1—45. Es darf als sicher angenommen werden, dass \textsc{Gauss} diese Arbeit gekannt hat und durch sie beeinflusst worden ist.}\endgroup.

Der Beweis ist einfach. Wenn $a^2+1$ den Primteiler $p$ hat, so hat, da
$(a\pm p)^2+1-(a^2+1)$ zweifellos immer durch $p$ teilbar ist, der Minuend
$(a\pm p)^2+1$ auch den Primteiler $p$, also gehört zu allen $np+a$ und $np-a$
der Teiler $p$. Weitere interessante Eigenschaften offenbaren sich auch bereits
auf dem obigen kleinen Anfangsstückchen der ersten Tabelle.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{593}{VI 38}\ArithmeticHead{38}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\noindent\hspace*{\parindent}So wird man vor allen Dingen leicht entdecken, dass zu 7 dieselben Faktoren gehören, wie zu 2 und 3; zu 13 dieselben, wie zu 3 und 4; zu 21
dieselben, wie zu 4 und 5; \mbox{.\ .\ .} zu 111 dieselben, wie zu 10 und 11. Allgemein liefern $a^2+1$ und $(a+1)^2+1$ die Faktoren für $[a(a+1)+1]^2+1$.
Denn es ist
\[
\begin{aligned}
\relax[a(a+1)+1]^2+1&=a^2(a+1)^2+2a(a+1)+2,\\
(a^2+1)\mathord{.}[(a+1)^2+1]&=a^2(a+1)^2+a^2+a^2+2a+1+1\\
&=a^2(a+1)^2+2a(a+1)+2,
\end{aligned}
\]
\noindent also
\[
[a(a+1)+1]^2+1=(a^2+1)\mathord{.}[(a+1)^2+1].
\]

Ebenso wird man leicht finden:

$a=3$ und $a=5$ liefern die Faktoren für $a=8$; 5 und 7 für 18; 7
und 9 für 32; 9 und 11 für 50, usw. Allgemein: $a$ (ungerade) und $a+2$
für $\frac{a(a+2)+1}{2}$. Denn
\[
(a^2+1)[(a+2)^2+1]=4\left[\left(\frac{a(a+2)+1}{2}\right)^2+1\right].
\]

Eine Beobachtung ähnlicher Art ist die folgende:

7 und 12 liefern die Faktoren für $\frac{7\mathord{.}12+1}{5}=17$, nur muss der Faktor 5
zweimal unterdrückt werden. Ebenso 8 und 13 für 21 mit derselben Forderung für den Faktor 5; 12 und 17 für $\frac{12\mathord{.}17+1}{5}=41$; allgemein: $a$ (nicht
durch 5 teilbar) und $a+5$ für $\frac{a(a+5)+1}{5}$. Denn es ist:
\[
(a^2+1)[(a+5)^2+1]=25\left[\left(\frac{a(a+5)+1}{5}\right)^2+1\right].
\]
\noindent Alle diese Sätze sind Sonderfälle der folgenden umfassenderen Formel:
\[
(a^2+1)[(a+p)^2+1]=[a(a+p)+1]^2+p^2.
\]
\noindent Wenn $a(a+p)+1$ durch $p$ teilbar ist (und dies ist der Fall, sobald zu $a$ der
Faktor $p$ gehört), dann ist die rechte Seite durch $p^2$ teilbar, und man erhält:
\[
(a^2+1)[(a+p)^2+1]=p^2\left[\left(\frac{a(a+p)+1}{p}\right)^2+1\right],
\]
\noindent eine Formel, in der sämtliche bisher besprochene Eigenschaften enthalten
sind. Ist dagegen $a(a+p)+1$ nicht durch $p$ teilbar, dann gehören die zu $a$
und $a+p$ gehörigen Faktoren in der Tabelle für $a^2+1$ zu der Zahl $a(a+p)+1$
\Xleaf{orig}{en}{594}{VI 39}\ArithmeticHead{39}{R}{VIII. ZUR CYKLOTECHNIE.}
\setcounter{footnote}{0}\nobreak{}\textls[120]{in der Tafel der} $a^2+p^2$. Z. B. zu 9 gehört 41, zu 12 gehört $5\mathord{.}29$, zu
$9\mathord{.}12+1=109$ gehört $5\mathord{.}29\mathord{.}41$ in der Tafel der zerlegbaren $a^2+3^2$.

Die bis jetzt gewonnenen Ergebnisse kann man zu mancherlei Rechenvorteilen benutzen, von denen hier nur einer angegeben werden soll: Haben
zwei Zahlen, die zu $a_1$ und $a_2$ der zerlegbaren $a^2+1$ gehören, den Faktor $\rho$
gemeinsam, so lässt $a_1a_2+1$, durch $\rho$ geteilt, entweder den Rest 0 oder den
Rest 2, und zwar den Rest 0, wenn $a_1-a_2$, den Rest 2, wenn $a_1+a_2$ durch
$\rho$ teilbar ist. Z. B. $233\mathord{.}1568+1$ muss durch 89 teilbar sein; denn $1568-233=1335=15\mathord{.}89$.
$743\mathord{.}8307+1$ lässt, durch 181 geteilt, den Rest 2;
denn $8307+743=9050=50\mathord{.}181$. Dass dies auch mancherlei praktische
Verwendbarkeit haben kann, liegt auf der Hand\begingroup\GPbothways{orig-445}\footnote{Beweis: Haben $a_1^2+1$ und $a_2^2+1$ den Faktor $\rho$ gemeinsam, dann ist entweder $a_2=n\rho+a_1$ oder $a_2=n\rho-a_1$. Im ersten Fall ist $a_1a_2+1=a_1(n\rho+a_1)+1=a_1n\rho+(a_1^2+1)$; im zweiten Fall ist $a_1a_2-1=a_1(n\rho-a_1)-1=a_1n\rho-(a_1^2+1)$.}\endgroup.

Wir wollen aber den Aufbau der Tafeln weiter fortführen. Wir haben
gesehen, dass man je nach der Wahl des Abstandes sowie des gemeinschaftlichen Faktors entweder in Tafel I (zerlegbare $a^2+1$) bleiben oder zu einer
anderen Tafel gelangen kann. Demnach kann man mit Tafel I bestimmte
Teile der übrigen Tafeln zusammenstellen. Aber auch umgekehrt kann man
von einer der folgenden Tafeln zur Tafel I zurückkommen. Ich führe zunächst ein Beispiel an:

Zu 63 in Tafel II gehört $29\mathord{.}137$; $63:2=31$, Rest 1; zu 31 gehört
$13\mathord{.}37$ in Tafel I; nun berechne ich $63\mathord{.}31+2=1955$, und hierzu gehört in
Tafel I $13\mathord{.}29\mathord{.}37\mathord{.}137$.

Ein anderes Beispiel:

Zu 96 in Tafel VII gehört $5\mathord{.}17\mathord{.}109$; $96:7=13$, Rest 5; zu 13 gehört $5\mathord{.}17$ in Tafel I; $13\mathord{.}96=1248$; $1248+7=1255$; $1255:5=251$; zu
251 gehört $17\mathord{.}17\mathord{.}109$ in Tafel I.

Damit kommen wir nun zu Verfahren, die \textsc{Gauss} \textls[120]{sicher angewandt
hat}, während dies bei den oben genannten Vorteilen nur höchst wahrscheinlich ist. Im \textsc{Gauss}schen Nachlass befindet sich ein Blatt, das ganz mit flüchtigen Zahlenrechnungen bedeckt ist, die auf den ersten Anblick wie einfache
Divisionen aussehen. So kam es wohl, dass dieses Blatt bisher nicht genügend
beachtet worden ist.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{595}{VI 40}
\ArithmeticHead{40}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\GaussNewcommand{\MCurve}[1]{\underset{\smash{\scriptscriptstyle\smile}}{#1}}
\GaussNewcommand{\MCot}{\operatorname{arc\,cotg}}
\noindent\hspace*{\parindent}Wir wählen zunächst das Beispiel, das \textsc{Gauss} mit 5) bezeichnet hat.
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}p{.18\linewidth}p{.32\linewidth}X@{}}
5) $8273:9$ & $5\mathord{.}29\mathord{.}53\mathord{.}61\mathord{.}73$ & [d. h. $8273^2+9^2$ hat die Faktoren $5\mathord{.}29\mathord{.}53\mathord{.}61\mathord{.}73$]\\
\hspace*{1em}$919\frac{2}{9}$ & [$37\mathord{.}101\mathord{.}113$ in Tab. I]; & [$919\frac{2}{9}$ ist das Resultat von $8273:9$, daher sieht das ganze Blatt aus, wie ein Chaos von Divisionsaufgaben].
\end{tabularx}
\begin{tabularx}{\linewidth}{@{\hspace{1em}}p{5em}X@{}}
8273 &\\
\hspace*{.5em}919 &\\
74457 & [man beachte hier wieder die Anwendung der welschen Praktik]\\
\hspace*{.5em}148914 &\\
\hspace*{1.5em}8273 &\\\cline{1-1}
7602896 & $[:2]$\\
3801448 & $5\mathord{.}29\mathord{.}37\mathord{.}53\mathord{.}61\mathord{.}73\mathord{.}101\mathord{.}113$.
\end{tabularx}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Vor der Angabe weiterer Beispiele schicken wir den allgemeinen Satz
voraus, der sich aus der flüchtig hingeworfenen Darstellung dieser Hilfsrechnungen herauslesen lässt.

Zwei Zahlen $a$ und $b$ mögen die Eigenschaft haben, dass $b$ durch $a$ geteilt den Rest $r$ lässt; dann ist $b=an+r$. Ferner möge $b$ in der Tafel der
$a^2+n^2$ und $a$ in der Tafel der $a^2+1$ auftreten. Dann müssen, falls $r$ eine
Primzahl ist, entweder zu $ab+n$ in der Tafel für $a^2+r^2$ dieselben Faktoren
gehören, wie zu $a$ und $b$ in den oben angegebenen Tafeln, oder, wenn $ab+n$
durch $r$ teilbar ist, so müssen zu $\frac{ab+n}{r}$ in Tafel I dieselben Faktoren gehören, wobei $r^2$ allerdings zu streichen ist, falls der Faktor $r$ zu $a$ und $b$ gehört. Der Beweis steckt in der leicht beweisbaren Identität:
\[
(a^2+1)\mathord{.}[(na+r)^2+n^2]=[a(an+r)+n]^2+r^2.
\]

Nun noch einige Beispiele:
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}p{.57\linewidth}|X@{}}
{\begin{tabularx}{\linewidth}[t]{@{}Xr@{}}
$96:7=13$, Rest 5, zu 96 Taf. VII: & $5\mathord{.}17\mathord{.}109$\\
\hspace*{1em}zu 13 in Taf. I: & $5\mathord{.}17$\\
$13\mathord{.}96+7=1255$ &\\
\hspace*{2em}$1255:5=251$ &\\
\hspace*{1em}zu 251 in Taf. I: & $17\mathord{.}17\mathord{.}109$
\end{tabularx}}
& {\begin{tabularx}{\linewidth}[t]{@{}Xr@{}}
\multicolumn{2}{@{}l@{}}{Darstellung bei \textsc{Gauss}:}\\
\hspace*{.5em}$\MCurve{5}$ &\\
$96:7$ & $5\mathord{.}17\mathord{.}109$\\
$13:1$ & $5\mathord{.}17$\\
\multicolumn{2}{@{}l@{}}{$1248+7=1255$}\\
251 & $17\mathord{.}17\mathord{.}109$
\end{tabularx}}
\end{tabularx}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Wenn $r$ keine Primzahl ist, dann ist es auch noch möglich, dass zwar
$ab+n$ nicht durch $r$ teilbar ist, wohl aber durch einen Teiler $t$ von $r$. Sei
\Xleaf{orig}{en}{596}{VI 41}\ArithmeticHead{41}{R}{VIII. ZUR CYKLOTECHNIE.}\nobreak{}nun $r=t\mathord{.}r'$, so finden wir alsdann die Zahl $\frac{ab+n}{t}+r'$ in der Tafel der
$a^2+r^{\prime2}$, und zwar gehören wieder zu dieser Zahl dieselben Faktoren wie zu
$a$ und $b$ in ihren Tafeln, wobei wieder $t^2$ oder das Quadrat eines Faktors von
$t$ zu streichen ist, falls $t$ oder dieser Faktor zu $a$ und $b$ gehört.

Zur Erläuterung diene ein komplizierteres Beispiel, dessen einzelne Bruchstücke auf dem \textsc{Gauss}schen Zettel erst zusammengesucht werden müssen.
Zwischen diesen Bruchstücken stehen Ansätze zu Berechnungen, die anscheinend zu keinem brauchbaren Ergebnis geführt haben.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l l|l@{}}
229 & & \hspace*{7em}Erklärung:\\
\hspace*{.5em}34 & & $229:7=34$, Rest $-9$;\\
687 & & 229 in Taf. VII: $5\mathord{.}29\mathord{.}181$\\
\hspace*{.5em}916 & & \hspace*{.6em}34\quad »\quad »\qquad I:\quad $13\mathord{.}89$\\
$7793:9$ & $5\mathord{.}13\mathord{.}29\mathord{.}89\mathord{.}181$ & $229\mathord{.}34+7=7793$\\
\hspace*{1em}$\substack{\mathord{.}\\\mathord{.}\\\mathord{.}\\\mathord{.}}$ & & \hspace*{2em}7793 in Taf. IX: $5\mathord{.}13\mathord{.}29\mathord{.}89\mathord{.}181$\\
\hspace*{.8em}$\MCurve{58}$ & &\\
$7793:9$ & $5\mathord{.}13\mathord{.}[29]\mathord{.}89\mathord{.}181$ & $7793:9=853$, Rest $2\mathord{.}58$\\
\hspace*{.5em}853 & $5\mathord{.}13\mathord{.}[29]\mathord{.}193$ & \hspace*{.5em}853 in Taf. I: $5\mathord{.}13\mathord{.}29\mathord{.}193$\\
62344 & &\\
\hspace*{.5em}38965 & & $7793\mathord{.}853+9=6647438$\\
\hspace*{1em}23379 & & $6647438:(2\mathord{.}58)=6647438:(29\mathord{.}2\mathord{.}2)$\\
6647438 & & $6647438:29=229222$\\
\hspace*{1em}$\substack{\mathord{.}\\\mathord{.}\\\mathord{.}}$ & &\\
\hspace*{.5em}229222 & & \hspace*{1em}$229222:2=114611$\\
\multicolumn{2}{@{}l|}{\hspace*{1em}$114611:2$ iam adest} & \hspace*{1em}114611 in Taf. II: $5\mathord{.}5\mathord{.}13\mathord{.}13\mathord{.}89\mathord{.}181\mathord{.}193$.
\end{tabular}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Auf einem andern Blatt finden sich folgende Formeln:
\[
\begin{aligned}
(2n)-(3n)-(6n)&=(36n^3+7n)\\
\left(\frac{2n}{3}\right)-(n)-(2n)&=\frac{(4n^3+7)n}{3}\\
(n)-(3n)-\left(\frac{3n}{2}\right)&=\frac{9n^3+7n}{2},
\end{aligned}
\]
\noindent z. B. $n=33$
\[
\begin{gathered}
\frac{9808\mathord{.}33}{2}=161832=5^2\mathord{.}13^2\mathord{.}29\mathord{.}37\mathord{.}53\mathord{.}109\\
[9808=9\mathord{.}33^2+7].
\end{gathered}
\]
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{597}{VI 42}\ArithmeticHead{42}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\noindent\hspace*{\parindent}Die zu $\left(\frac{9n^3+7n}{2}\right)$ gehörigen Primfaktoren setzen sich also aus den zu $(33)$,
$(99)$ und $\left(\frac{99}{2}\right)$ gehörigen zusammen. Dieses Verfahren wird \textsc{Gauss} wohl auch,
wie die vorhin geschilderten, angewandt haben, um Lücken zu ermitteln und
auszufüllen.

Denn es war für \textsc{Gauss} von besonderer Wichtigkeit, die sämtlichen Tafeln
\textls[120]{lückenlos} herzustellen, d. h. es durfte keine zerlegbare Zahl $a^2+n^2$ ($a$ und
$n$ teilerfremd) fehlen. Und zwar aus zwei Gründen, die wir jetzt besprechen
wollen. Zunächst war die Lückenlosigkeit notwendig wegen der \textls[120]{praktischen
Verwendung}. Wir haben schon auf S.~36 die Vermutung ausgesprochen,
dass \textsc{Gauss} mit den \textit{Tafeln zur Cyklotechnie} andere Pläne verfolgte, als der
Name zunächst annehmen lässt. Wenn \textsc{Gauss} durch eine grosse Zahl dividieren oder den Logarithmus dieser Zahl ermitteln wollte, so musste er sie
doch, wie oben ausgeführt wurde, in Faktoren zerlegen. Zu diesem Zweck
wurde sie in die Form $a\alpha^2+b\beta^2$ gebracht, und zwar wurde wahrscheinlich
zuerst versucht, $a=b=1$ und $\beta\leqq9$ zu erhalten. Es handelte sich also um
die Lösung der Aufgabe:
\[
u\mathord{.}n=x^2+y^2\hspace{6em}(y\leqq9).
\]
\noindent Bei der Lösung dieser Aufgabe war jedenfalls die im vorigen Abschnitt beschriebene Tafel der quadratischen Reste vorzüglich geeignet zum Exkludieren.
Gelang nun dieser Versuch, so brauchte man nur in der Tafel $a^2+y^2$ die
Zahl $x$ zu suchen. Stand sie dort, so hatte man ohne weiteres ihre vollständige Faktorenzerlegung; stand sie nicht dort, so war dies ein Zeichen,
dass Primfaktoren über 200 darin steckten. Dieser Schluss wäre jedoch bei
einer lückenhaften Tafel nicht stichhaltig gewesen.

Der andere Grund hat im Gegensatz zum ersten ein durchaus \textls[120]{wissenschaftliches Gepräge}. Der Mann, der vom zarten Jünglingsalter bis zum
hohen Greisenalter immer und immer wieder über das Verteilungsgesetz der
Primzahlen nachgegrübelt hat, wird sich sicher auch bei der Herstellung der
\textit{Tafeln zur Cyklotechnie} gefragt haben: Wieviel zerlegbare $a^2+1$, $a^2+4$ usw.
gibt es von $a=1$ bis $a\leqq100$, oder wieviel im 1. Tausender, in der 1. Million?
Gibt es eine Formel, um diese Zahl zu berechnen? Gibt es ein Kennzeichen,
um eine Lücke zu entdecken?

Wir haben im Nachlass keine Aufzeichnung finden können, die mit \Xleaf{orig}{en}{598}{VI 43}\ArithmeticHead{43}{R}{VIII. ZUR CYKLOTECHNIE.}
\setcounter{footnote}{0}\nobreak{}Bestimmtheit auf eine derartige Formel oder ein derartiges Kennzeichen hinweist;
wohl aber finden sich an sehr vielen Stellen des Nachlasses Zusammenstellungen
von systematisch vorgenommenen Zählungen. Auch die Hilfstafeln, die \textsc{Schering}
abgedruckt hat, und von denen er vermutet\begingroup\GPbothways{orig-446}\footnote{Werke II, S.~499.}\endgroup, dass sie zur leichteren Übersicht beim Gebrauche dienen, sind von \textsc{Gauss} lediglich aufgestellt, um
Zählungen vorzunehmen. Und zwar treten hier noch speziellere Fragen auf:
Wieviel zerlegbare $a^2+1$ gibt es innerhalb der ersten Million, die 17 als
grössten Primteiler haben? und ähnliche\begingroup\GPbothways{orig-447}\footnote{Es hat den Anschein, dass \textsc{Gauss} gerade über diese Frage viel nachgedacht hat. Die zerlegbaren
$a^2+1$, die eine gegebene Primzahl als höchsten Primteiler haben, sind immer nur in \textls[120]{endlicher} Anzahl
vorhanden. Den Beweis hierfür hat \textsc{Störmer} geliefert: \textit{Quelques théorèmes sur l’équation de Pell}, Videnskabsselskabets Skrifter I. Mathem.-naturvid. Klasse 1897, Nr. 2. Für die übrigen $a^2+p^2$ beweist \textsc{Pólya},
Math. Zeitschr. \textbf{1}, 1918, S.~143, die gleiche Eigenschaft. Während aber diese Autoren nur zeigen, dass
für die Anzahl der zerlegbaren $a^2+1$ mit dem höchsten Primfaktor $n$ eine obere Grenze vorhanden ist,
suchte \textsc{Gauss} anscheinend diese Zahl als eine Funktion derjenigen Zahl darzustellen, die angibt, die wievielte Primzahl dieser höchste Primfaktor ist. Wenn man die vorhin geschilderten Rechnungsverfahren in
geeigneter Weise modifiziert, so kann man erreichen, dass man nur zu solchen $a^2+1$ kommt, die $n$
als höchsten Primteiler haben. Man bleibt also in einem \textls[120]{Cyklus}, und möglicherweise hat sich \textsc{Gauss}
gerade mit Rücksicht auf diese Cyklen entschlossen, den Namen Cyklotechnie beizubehalten, obgleich die
ursprüngliche Bedeutung (Verfahren zur Berechnung cyklometrischer Funktionen) längst in den Hintergrund
getreten war.}\endgroup.

Vielleicht sollte also wieder, wie in den Tagen seiner Jugend, das vermutete zahlentheoretische Gesetz auf induktivem Wege ermittelt werden. Wie
weit \textsc{Gauss} hier mit seinem empirischen Verfahren gekommen ist, das brauchen
wir nicht zu untersuchen; denn wir haben durch Zufall gefunden, dass die
Tafeln nicht lückenlos sind, trotzdem sie \textsc{Gauss} augenscheinlich dafür gehalten hat.

Um dies zu zeigen, führen wir folgende Rechnung aus:
\[
\begin{array}{r@{\;}l}
\MCurve{5}\hphantom{{}:9}&\\
98:9&[5\mathord{.}13\mathord{.}149]\\
31:3&[5\mathord{.}97]\\
98\hphantom{{}:3}&\\
294\hphantom{{}:3}&\\
3038\hphantom{{}:3}&\\
27\hphantom{{}:3}&\\
3065:5&\\
613:3&[13\mathord{.}97\mathord{.}149].
\end{array}
\]
\Xleaf{orig}{en}{599}{VI 44}\ArithmeticHead{44}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}\nobreak{}Diese Zahl 613 findet sich in der \textsc{Gauss}schen Tafel für $a^2+9$ \textls[120]{nicht}, gleichwohl gehört sie hinein; denn $613^2+9$ hat ausser dem Primfaktor 2 keine
anderen Faktoren als die oben angegebenen\begingroup\GPbothways{orig-448}\footnote{Ein anderes Beispiel ist 6853 in Tafel III $[13\mathord{.}53\mathord{.}173\mathord{.}197]$. Ein drittes: 160754 in Tafel III
$[5\mathord{.}5\mathord{.}29\mathord{.}29\mathord{.}73\mathord{.}113\mathord{.}149]$. Dagegen haben sich in Tafel I noch keine Lücken finden lassen. \textsc{Goldscheider} hat vor einigen Jahren noch folgende Lücken ergänzt: $46^2+9^2=13^2$; $524^2+7^2=65^3$;
$285^2+8^2=13^3\mathord{.}37$.}\endgroup.

Wir sehen also: \textsc{Gauss} hat seine \textit{Tafeln zur Cyklotechnie} zu praktischen,
wie zu wissenschaftlichen Zwecken benutzt. Wenn er auch das oben
(Seite 43) gekennzeichnete Ziel nicht, oder wenigstens nicht in allen Tabellen erreicht hat, so hat er doch ohne Zweifel eine Fülle von zahlentheoretischen und praktisch verwertbaren Ergebnissen mit Hülfe dieser Tafeln
gefunden; ja, es hat sogar den Anschein, als wären diese Tafeln für ihn ein
Riesenbassin gewesen, aus dem er von Zeit zu Zeit zahlentheoretische Sätze herausfischte. Und da $a^2+n^2$ auch den absoluten Betrag einer jeden komplexen
ganzen Zahl darstellt, so spielten wohl die Tafeln auch eine hervorragende
Rolle bei seinen Untersuchungen über komplexe ganze Zahlen und biquadratische Reste. So würde es sich denn auch ohne Schwierigkeit erklären, dass
\textsc{Gauss} mehr als vier Jahrzehnte hindurch an diesen Tabellen gearbeitet hat.

Die \textit{Tafeln zur Cyklotechnie} können auch als eine grosszügige Erweiterung
der S.~8 erwähnten Tabelle zur \textls[120]{Berechnung der Logarithmen} angesehen
werden. Zur Erläuterung brauchen wir nur eine Berechnung, mit der \textsc{Gauss}
ein anderes Ziel verfolgt hat, ein wenig umzuformen. Wir entnehmen aus
Tafel I:
\[
\begin{array}{r|l}
5257&2\mathord{.}5^2\mathord{.}13\mathord{.}17\mathord{.}41\mathord{.}61\\
9466&29\mathord{.}37^3\mathord{.}61\\
12943&2\mathord{.}5^4\mathord{.}13^3\mathord{.}61\\
34208&5\mathord{.}13^2\mathord{.}17\mathord{.}29\mathord{.}53^2\\
44179&2\mathord{.}13^3\mathord{.}17^2\mathord{.}29\mathord{.}53\\
85353&2\mathord{.}5\mathord{.}13\mathord{.}17\mathord{.}37\mathord{.}41^2\mathord{.}53\\
114669&2\mathord{.}17\mathord{.}37\mathord{.}53^2\mathord{.}61^2\\
330182&5^5\mathord{.}13\mathord{.}29\mathord{.}37\mathord{.}41\mathord{.}61\\
485298&5\mathord{.}13^4\mathord{.}29^2\mathord{.}37\mathord{.}53.
\end{array}
\]

Die 9 Zahlen $a$ haben die Eigenschaft, dass die zugehörigen $a^2+1$ nur
die 9 Primfaktoren 2, 5, 13, 17, 29, 37, 41, 53, 61 enthalten. Kennt man
\Xleaf{orig}{en}{600}{VI 45}\ArithmeticHead{45}{R}{VIII. ZUR CYKLOTECHNIE.}\nobreak{}also die Logarithmen dieser 9 Primzahlen, so kann man die der 9 Zahlen $a$
mit Hilfe von gut konvergierenden Reihen bestimmen.

Das gewählte Beispiel stammt aus einer Zusammenstellung, die \textsc{Gauss}
gemacht hat, um die Werte von $\MCot$ für die 9 Primfaktoren zu bestimmen.
Er bezeichnet $\MCot(a^2+\varepsilon^2)$ mit $(a^2+\varepsilon^2)$ oder auch mit $\left[\frac{a}{\varepsilon}\right]$. Aus
\[
\begin{aligned}
18^2+1&=5^2\mathord{.}13\\
57^2+1&=2\mathord{.}5^3\mathord{.}13\\
239^2+1&=2\mathord{.}13^4
\end{aligned}
\]
\noindent ermittelt er (durch Zerlegung von $18+i$, $57+i$, $239+i$ in ihre komplexen
Primfaktoren):
\[
\begin{array}{r@{\;}c@{\;}r@{\;}r@{\;}r}
(18)&=&2[2]&-2[5]&-[13]\\
(57)&=&-[2]&+3[5]&-[13]\\
(239)&=&3[2]&&-4[13].
\end{array}
\]
\noindent Hieraus ermittelt er $[2]$, $[5]$ und $[13]$ und erhält
\[
\begin{gathered}
\relax[2]=12(18)+8(57)-5(239)\\
\text{usw.}
\end{gathered}
\]
\noindent Da nun nach dem Obigen für $[2]$ auch $[1^2+1]$ oder $(1)$ gesetzt werden kann,
so ist
\[
(1)=\frac{\pi}{4}=12(18)+8(57)-5(239).
\]
\noindent Durch weitere Zerlegung und Elimination erhält er auch:
\[
(1)=\frac{\pi}{4}=12(38)+20(57)+7(239)+24(268).
\]
\noindent Damit hat \textsc{Gauss} zwei neue Reihenentwicklungen zur Berechnung von $\pi$ gewonnen, ein Ergebnis, das allerdings nur theoretische Bedeutung hat. Denn
praktisch wird es durch die Reihe von \textsc{Machin}:
\[
(1)=4(5)-(239)
\]
\noindent übertroffen, während die Reihen von \textsc{Euler}
\[
(1)=(2)+(3)
\]
\noindent und die von \textsc{Vega}
\[
(1)=2(3)+(7)
\]
\noindent zwar einfacher sind, aber schlecht konvergieren.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{601}{VI 46}\ArithmeticHead{46}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\noindent\hspace*{\parindent}Es hat auch nicht den Anschein, als ob \textsc{Gauss} nur die Absicht gehabt
habe, die Zahl der Reihen zur Berechnung von $\pi$ zu vergrössern, sondern es
ist viel wahrscheinlicher, dass auch hier wieder zahlentheoretische Sätze mit
im Spiel sind. So spielt z. B. die Zahlentheorie bereits eine Rolle bei der
Zerlegung von $\MCot\frac{a}{b}$ in eine algebraische Summe von $\MCot$.

Wenn nämlich
\[
\text{I)}\qquad a+bi=(\alpha_1\pm\beta_1i)(\alpha_2\pm\beta_2i)(\alpha_3\pm\beta_3i)\;\mathord{.}\;\mathord{.}\;\mathord{.}
\]
\noindent ist, so ist
\[
\text{II)}\qquad a^2+b^2=(\alpha_1^2+\beta_1^2)(\alpha_2^2+\beta_2^2)(\alpha_3^2+\beta_3^3)\;\mathord{.}\;\mathord{.}\;\mathord{.}
\]
\noindent und
\[
\text{III)}\quad \MCot\frac{a}{b}=\pm\MCot\frac{\alpha_1}{\beta_1}\pm\MCot\frac{\alpha_2}{\beta_2}\pm\MCot\frac{\alpha_3}{\beta_3}\mathord{\cdots}.
\]
\noindent Die S.~41 wiedergegebenen Notizen finden hierdurch ihre einfache Erklärung.

Inwieweit \textsc{Gauss} das Verfahren, nach dem \textsc{Euler}, \textsc{Vega} und \textsc{Machin} ihre
Reihen für $\pi$ gefunden haben, für seine Zwecke benutzt hat, das lässt sich
wohl schwerlich feststellen. Es handelt sich um die wiederholte Anwendung
der Formel
\[
\MCot u\pm\MCot v=\MCot\frac{uv\mp1}{v\pm u},
\]
\noindent die auch benutzt werden kann, um aus zwei Zahlen eine dritte zu ermitteln.
Z. B.
\[
\begin{gathered}
(v)=\left(\tfrac{6}{7}\right)\big|5\mathord{.}17;\qquad
(u)=\left(\tfrac{4}{5}\right)\big|41;\\
\frac{\frac{4}{5}\mathord{.}\frac{6}{7}+1}{\frac{6}{7}-\frac{4}{5}}=\left|\left(\frac{59}{2}\right)\right.;\qquad
\left(\frac{59}{2}\right)\big|\;5\mathord{.}17\mathord{.}41.
\end{gathered}
\]
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{601b}{VI 46b}
\ArithmeticHead{46}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\large \Xplace{orig-VI-s10}IX.\par\textls[120]{Wie \textsc{Gauss} die Zahlen individualisierte.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Was bei den zahlentheoretischen Untersuchungen fürs Zahlenrechnen
abfiel, ist für uns hier von besonderem Interesse. \textsc{Gauss} hat gelegentlich\begingroup\GPbothways{orig-449}\footnote{Brief an \textsc{Schumacher} vom 6. Januar 1842, Werke XII, S.~37.}\endgroup{}
geäussert, dass viele Zahlenrelationen ihm durch seine Beschäftigung mit der
Zahlentheorie so geläufig wären, dass sie ihm stets zur Verfügung stünden. Bei
dieser Gelegenheit führt er zwei Beispiele an: $13\mathord{.}29=377$ und $19\mathord{.}53=1007$,
\Xleaf{orig}{en}{602}{VI 47}\ArithmeticHead{47}{R}{IX. WIE GAUSS DIE ZAHLEN INDIVIDUALISIERTE.}\nobreak{}sowie die Relationen, die sich aus diesen wieder ableiten lassen. Das ist
wohl so zu verstehen, dass diese Ergebnisse durch die besondere Art, auf die
er zu ihnen gelangte, oder durch die Häufigkeit, mit der sie ihm entgegentraten, oder endlich durch den praktischen Nutzen, den sie ihm verschafften,
sich seinem Gedächtnis dauernd einprägten. Bei dem ersten Beispiel $13\mathord{.}29=377$
hat es sich vermutlich so verhalten: Diese Beziehung trat ihm wohl zum ersten
Male entgegen, als er Studien zur Berechnung der gemeinen Logarithmen
machte. Wir haben auf S.~7 schon von diesen Studien gesprochen und
brauchen daher jetzt nur auf den Bruch
\[
\frac{377}{376}=\frac{13\mathord{.}29}{2\mathord{.}2\mathord{.}2\mathord{.}47}
\]
\noindent aufmerksam zu machen. In den \textit{Tafeln zur Cyklotechnie} trat ihm dieselbe
Relation noch viel drastischer entgegen:
\[
13=3^2+4;\quad 29=5^2+4;
\]
\noindent also
\[
13\mathord{.}29=(3\mathord{.}5+4)^2+16=361+16=377.
\]
\noindent Vielleicht war es das erste Beispiel oder wenigstens eines der ersten, die er
induktiv fand, so dass es ihm besonders leicht vor Augen trat, vielleicht hat
er es auch bei der Abfassung des erwähnten Briefes aufs Geratewohl aus
seinem unerschöpflichen Vorrat herausgegriffen. Zur praktischen Verwendung
erscheint diese Relation weniger geeignet, immerhin kann man Aufgaben, wie
$77\mathord{.}377$ mit Vorteil lösen, wenn man sich der Faktorenzerlegung von 377
bedient. Denn $77\mathord{.}377=7\mathord{.}11\mathord{.}13\mathord{.}29=1001\mathord{.}29=29029$. Also kann man
man auch leicht $377^2$ bilden. Denn $377^2=300\mathord{.}377+77\mathord{.}377=111000$
$+2100+29029=142129$.

Das zweite Beispiel, $19\mathord{.}53=1007$, hat \textsc{Gauss} zweifellos wegen seines
praktischen Nutzens im Gedächtnis behalten, den es bei vielen Gelegenheiten
bringt. Denn nun kann man sofort Aufgaben lösen, wie $57\mathord{.}212=3\mathord{.}4\mathord{.}1007$
$=12084$ und andere. Auch diese Relation ist ihm vermutlich zuerst bei den
gemeinen Logarithmen entgegengetreten, nämlich bei der Betrachtung des
Bruches $\frac{1008}{1007}=\frac{2^4\mathord{.}3^2\mathord{.}7}{19\mathord{.}53}$. Ein anderer Ausgangspunkt für diese Relation mag
\Xleaf{orig}{en}{603}{VI 48}\ArithmeticHead{48}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}\nobreak{}die folgende Überlegung gewesen sein\begingroup\GPbothways{orig-450}\footnote{Wahrscheinlich ist ihm eine ganze Gruppe von Multiplikationsresultaten bekannt gewesen, die in
der Nähe von 1000 liegen. $42\mathord{.}48=2016$; also $21\mathord{.}48=42\mathord{.}24=12\mathord{.}84=36\mathord{.}28=1008$; $44\mathord{.}46$
$=2024$; also $22\mathord{.}46=44\mathord{.}23=1012$. Ferner $51\mathord{.}59=3009$; $17\mathord{.}59=1003$. Die übrigen zusammengesetzten Zahlen in der Nähe von 1000 müssen eben planmässig zerlegt werden, falls nicht wiederum besondere Kunstgriffe möglich sind. — Auch in der Nähe der Million hat \textsc{Gauss} solche Zerlegungen gesucht,
wie eine auf dem Deckblatt von \textsc{Lamberts} Tafeln befindliche Aufzeichnung: \textit{Analysis numerorum supra
millionem} zeigt.}\endgroup:
\[
57\mathord{.}53=50\mathord{.}60+21=3021,
\]
\noindent also
\[
19\mathord{.}53=1007.
\]
\noindent Wie wir auf S.~27 sahen, war ihm auch $29\mathord{.}41=1189$ geläufig. Auch diese
Relation trat ihm bei verschiedenen Gelegenheiten entgegen: $(30-1)(40+1)$
$=1200-20+9$ oder $29\mathord{.}41=35^2-6^2$, oder endlich in der Cyklotechnie als
Sonderfall der Formel
\[
(a^2+b^2)(c^2+d^2)=(ac+bd)^2+(ad-bc)^2.
\]
\noindent Danach ergibt sich
\[
29\mathord{.}41=(5^2+2^2)(5^2+4^2)=33^2+10^2=30^2+17^2=1189.
\]
\noindent Dieses Individualisieren, in Verbindung mit der welschen Praktik, kam ihm
auch bei vielen Aufgaben des schriftlichen Rechnens, namentlich bei Multiplikationsaufgaben, zustatten. Hätte er etwa die Aufgabe zu lösen gehabt
(vergl. \textsc{Remer}, a. a. O., S.~120 ff.):
\[
423219\mathord{.}272673,
\]
\noindent so würde er, sofort erkennend, dass $2673=2700-27=27\mathord{.}99$ ist, so gerechnet haben:
\[
\begin{array}{r@{\quad}l}
423219\mathord{.}27\hphantom{0}&(27=9\mathord{.}3)\\\cline{1-1}
3808971\hphantom{0000}&\\\cline{1-1}
114269130000&[x\mathord{.}270000]\\
1142691300&[x\mathord{.}2700]\\\cline{1-1}
115411821300&[x\mathord{.}272700]\\
11426913&[-x\mathord{.}27]\\\cline{1-1}
115400394387.&
\end{array}
\]
\Xleaf{orig}{en}{604}{VI 49}\ArithmeticHead{49}{R}{X. CHRONOLOGISCHE ARBEITEN.}
\setcounter{footnote}{0}\nobreak{}Man vergleiche damit die gewöhnliche Ausführung:
\[
\begin{array}{l}
\hphantom{0}423219\mathord{.}272673\\\hline
\hphantom{0}846438\\
\hphantom{0}2962533\\
\hphantom{000}846438\\
\hphantom{000}2539314\\
\hphantom{0000}2962533\\
\hphantom{00000}1269657\\\hline
115400394387.
\end{array}
\]
\noindent Dieses Beispiel wird uns später noch einmal beschäftigen.

Wie schon wiederholt bemerkt wurde, haben sich viele der von \textsc{Gauss}
untersuchten Zahlen (Summen von Reihen, Logarithmen, Wurzeln, reziproke
Werte, arithmetisch-geometrische Mittel) infolge der allseitigen Behandlung
vieler Zahlen, Zahlengruppen und Zahlenrelationen seinem schon von Natur
ungewöhnlichen Gedächtnis dauernd eingeprägt. Und wenn er bei der Auswertung einer Konstanten auf eine schon bekannte Zahl stiess, so bemerkte
er das wahrscheinlich schon, ohne eine Tabelle nachzusehen. Das berühmteste
Beispiel ist wohl das arithmetisch-geometrische Mittel von 1 und $\sqrt{2}$, dessen
Wert sich\begingroup\GPbothways{orig-451}\footnote{\textit{Tagebuch} Nr. 98, Werke X, 1, S.~542.}\endgroup{} als gleich erwies dem Wert $\frac{\pi}{\tilde{\omega}}$, wo $\tilde{\omega}$ die Konstante ist, die bei
den lemniskatischen Funktionen die entsprechende Rolle spielt, wie $\pi$ bei den
Kreisfunktionen.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{604b}{VI 49b}
\ArithmeticHead{49}{R}{X. CHRONOLOGISCHE ARBEITEN.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\Needspace{7\baselineskip}\begin{center}\large \Xplace{orig-VI-s11}X.\par\textls[120]{Chronologische Arbeiten.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In der Augustnummer 1800 der Monatlichen Correspondenz zur Beförderung der Erd- und Himmelskunde, herausgegeben vom Frhrn. v. \textsc{Zach},
findet sich eine Veröffentlichung von \textsc{Gauss} über eine Methode zur Berechnung des Osterfestes\begingroup\GPbothways{orig-452}\footnote{Werke VI, S.~73.}\endgroup. Die Entdeckung fand wenige Monate vorher statt;
dies zeigt die Notiz Nr. 107 im \textit{Tagebuch}\begingroup\GPbothways{orig-453}\footnote{Werke X, 1, S.~547.}\endgroup:

»Iisdem diebus circa (Mai. 16. [1800]) problema chronologicum de festo
paschali eleganter resolvimus.«
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{605}{VI 50}\ArithmeticHead{50}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Wie man aus der Einleitung zu dem genannten Aufsatz ersieht, handelt
es sich bei dem chronologischen Problem nicht um eine astronomische, sondern um eine zahlentheoretische Aufgabe. \textsc{Gauss} schreibt: »Die Absicht dieses
Aufsatzes ist nicht, das gewöhnliche Verfahren zur Bestimmung des Osterfestes zu erörtern, das man in jeder Anweisung zur mathematischen Chronologie findet, und das auch an sich leicht genug ist, wenn man einmal die
Bedeutung und den Gebrauch der dabei üblichen Kunstwörter, \textls[120]{güldene Zahl},
\textls[120]{Epakte}, \textls[120]{Ostergrenze}, \textls[120]{Sonnenzirkel} und \textls[120]{Sonntagsbuchstabe} weiss
und die nötigen Hilfstafeln vor sich hat: sondern von dieser Aufgabe eine
von jenen Hilfsbegriffen unabhängige und bloss auf den einfachsten Rechnungsoperationen beruhende rein analytische Auflösung zu geben.« Die Frage
liegt nahe, welche äussere Veranlassung ihn auf diese Aufgabe gebracht
haben mag.

Fand er das Problem in der Literatur? Die Möglichkeit liegt vor, da bereits
\textsc{Joh. H. Lambert} eine solche analytische Auflösung versucht hatte. Diese Lösung
findet sich im Astronomischen Jahrbuch für das Jahr 1778 unter dem Titel:
\textit{Einige Anmerkungen über die Kirchenrechnung}. \textsc{Lambert} berechnet der Reihe nach
die güldene Zahl, daraus die Epakte, daraus die Ostergrenze, ganz nach den
kirchlichen Vorschriften in voller Umständlichkeit. Daran schliesst sich eine
Rechenvorschrift, um von der Ostergrenze zum nächsten Sonntag zu gelangen.
Auch diese Vorschrift ist zwar, sobald sie erläutert ist, rein analytisch, aber
sie ist nicht praktisch, und vor allem führt von ihr aus kein gangbarer Weg
zur gregorianischen Reform. Das hat \textsc{Lambert} selbst eingesehen; denn er
sagt in der genannten Arbeit im Hinblick auf den gregorianischen Kalender
folgendes:

»Eine allgemeine Formel ist teils an sich zu weitläufig, teils hört sie insofern auf, allgemein zu sein, als \textsc{Clavius}, der den gregorianischen Kalender
eingerichtet hat, von den dabei zu Grunde gelegten allgemeinen Regeln selbst
einige Male abgewichen.«

Es ist nicht ausgeschlossen, dass \textsc{Gauss} diese Arbeit gelesen hat und dadurch angeregt wurde, etwas Besseres zu schaffen. Aber viel wahrscheinlicher ist eine Vermutung, die \textsc{Brendel}\begingroup\GPbothways{orig-454}\footnote{Mündliche Mitteilung.}\endgroup{} aufstellt: \textsc{Gauss} wünschte das genaue
\Xleaf{orig}{en}{606}{VI 51}\ArithmeticHead{51}{R}{X. CHRONOLOGISCHE ARBEITEN.}
\setcounter{footnote}{0}\nobreak{}Datum seiner Geburt zu ermitteln, über das wohl im Elternhause nichts Urkundliches vorhanden war\begingroup\GPbothways{orig-455}\footnote{Die auf die Geburt von \textsc{Gauss} bezügliche Eintragung in dem Kirchenbuch von St. Katharinen
zu Braunschweig ist in H. \textsc{Macks} Schrift \textit{C. F. Gauss und die Seinen} (Braunschweig 1927) im Faksimile
wiedergegeben; sie lautet:
\par\noindent\hspace*{\parindent}»Mstr. \textsc{Gebhard Diterich Gass}, Bürger und Gassenschlächter hat mit seiner Ehefrau \textsc{Dorothea} geb. \textsc{Benzen} einen Sohn gezeuget \{den 30 sten April\} dessen Gevattern sind 1) \textsc{Christine
Margaretha Friderica Sieversen} 2) H. \textsc{Johann Gottlieb Wagenknecht} 3) Mons. \textsc{Georg
Carl Ritter}. Das Kind heisst:
\par\centerline{\textsc{Johann Friderich Carl}«}
\par\noindent\hspace*{\parindent}Das hier in \{Klammern\} gesetzte Datum ist in der Handschrift mit kleinerer Schrift über den eigentlichen Text geschrieben; \textsc{Mack} sagt darüber (a. a. O. S. X), der damalige Kirchenbuchführer habe anfänglich den Geburtstag anzugeben vergessen und ihn, wenn auch noch selber, allem Anschein nach erst nach
einiger Zeit nachgetragen.}\endgroup, und seine Mutter konnte ihm nur angeben, er
sei 1777 am Mittwoch vor Rogate geboren. Es hat viel Wahrscheinlichkeit
für sich, dass \textsc{Gauss} die ihm zugänglichen Anweisungen und Hilfstafeln benutzte, und dass ihm bei dieser Gelegenheit der Gedanke kam, diese Hilfsmittel durch eine auf zahlentheoretischem Wege abzuleitende Formel entbehrlich zu machen.

Auf die Begründung seiner Osterformel hat \textsc{Gauss} verzichtet. Die Unterdrückung des Beweises entschuldigt er mit den Worten\begingroup\GPbothways{orig-456}\footnote{Werke VI, S.~75.}\endgroup: »Die Analyse, vermittelst welcher obige Formel gefunden wird, beruhet eigentlich auf Gründen
der höheren Arithmetik, in Rücksicht auf welche ich mich gegenwärtig noch
auf keine Schrift beziehen kann, und lässt sich daher freilich in ihrer ganzen
Einfachheit hier nicht darstellen .\ .\ ..«

Will man den Spuren seiner Gedankengänge nachgehen, so sind zwei
Wege denkbar: 1) Zahlentheoretischer Anschluss an die chronologischen Festsetzungen bei den Bestimmungen des Konzils von Nicäa, bezw. bei der gregorianischen Reform dieser Bestimmungen. 2) Aufstellung einer Formel durch
Beobachtung der vorliegenden Tabellen für die Osterdaten und Ostergrenzen\begingroup\GPbothways{orig-457}\footnote{Mit dem Ausdruck »Ostergrenze« bezeichnet man in der Chronologie das Datum des Frühlingsvollmonds.}\endgroup.

Es ist sehr wahrscheinlich, dass \textsc{Gauss} zunächst den zweiten Weg eingeschlagen hat, und dass er nur hie und da nachträglich den ersten wählte,
um seine Folgerungen beweiskräftig zu gestalten. Wir wollen jetzt versuchen,
einen solchen Weg zu rekonstruieren.

Zunächst soll eine Formel für den julianischen Kalender hergeleitet
\Xleaf{orig}{en}{607}{VI 52}\ArithmeticHead{52}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}\nobreak{}werden, die alsdann für den gregorianischen Kalender passend umgearbeitet
wird. Als Beobachtungsmaterial dienen Tabellen für Osterdaten und Ostergrenzen, die zweifellos \textsc{Gauss} zugänglich waren.

Ein flüchtiger Überblick über eine Ostertabelle liefert leicht die Beobachtung, dass alle Osterdaten des Julianischen Kalenders nach 532 Jahren in
der gleichen Reihenfolge wiederkehren. Daraus ergibt sich, dass das Osterdatum einzig und allein von den Resten der Jahreszahl $(\mathrm{mod}\ 19)$, $(\mathrm{mod}\ 4)$ und
$(\mathrm{mod}\ 7)$ abhängig ist.

Bezeichnet man diese Reste der Reihe nach mit $a$, $b$, $c$, so muss sich
das Osterdatum als eine Funktion von $a$, $b$ und $c$ ergeben.

Ganz besonders einfach ist die Tabelle der Ostergrenzen. Diese Daten
kehren bereits nach 19 Jahren in der gleichen Reihenfolge wieder und befolgen ein unmittelbar erkennbares Gesetz, nämlich:

Beginnen wir den 19jährigen Zyklus mit einem Jahr, das durch 19 geteilt den Rest Null lässt, so ist für dieses Jahr die Ostergrenze am 5. April,
den ich im folgenden als 36. März bezeichnen will. Für jedes folgende Jahr
sind entweder 19 Tage zu addieren, oder 11 Tage zu subtrahieren (da eine
obere und eine untere Grenze für den Frühlingsvollmond festgesetzt ist), um
die Ostergrenze für das betreffende folgende Jahr zu erhalten. Die Tabelle
für einen solchen Zyklus, den man als den \textls[120]{Metonischen Zyklus} bezeichnet,
lautet also:
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{c|c|c||c|c|c}
Rest $(\mathrm{mod}\ 19)$ & Ostergrenze & $d$ & Rest $(\mathrm{mod}\ 19)$ & Ostergrenze & $d$\\
0&36&15&10&46&25\\
1&25&4&11&35&14\\
2&44&23&12&24&3\\
3&33&12&13&43&22\\
4&22&1&14&32&11\\
5&41&20&15&21&0\\
6&30&9&16&40&19\\
7&49&28&17&29&8\\
8&38&17&18&48&27\\
9&27&6&&&
\end{tabular}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Beim Übergang zum neuen Zyklus werden 12 Tage subtrahiert (statt 11),
damit man wieder zum Anfangsdatum zurückkommt. Die Einrichtung beruht
\Xleaf{orig}{en}{608}{VI 53}\ArithmeticHead{53}{R}{X. CHRONOLOGISCHE ARBEITEN.}\nobreak{}darauf, dass 19 Jahre nahezu ein ganzzahliges Vielfaches des synodischen
Monats sind. Ostern fällt nach den Beschlüssen des Konzils von Nicäa auf
den ersten Sonntag nach dem Frühlingsvollmond. Demgemäss setzt \textsc{Gauss}
das Osterdatum $O$ zusammen aus der Ostergrenze, die er mit $d+21$ bezeichnet,
und der Anzahl der Tage bis zum nächsten Sonntag, $e+1$. Somit erhält er:
\[
O=22+d+e.
\]
\noindent Durch diese Bezeichnungsweise wird erreicht, dass $d<30$ und $e<7$ ist.
Für $d=0$ erhält man den 21. März als Ostergrenze, und diese findet man
in der obigen Tabelle bei $a=15$ als niedrigste. Für $d=29$ würde man
den 50. März erhalten; unsere Tabelle zeigt jedoch, dass der 49. März (für
$a=7$) die äusserste Ostergrenze ist. $e+1$ wurde gewählt, da man für den
Fall, dass die Ostergrenze auf einen Sonntag fällt, 7 Tage addieren muss,
während $e$ nur bis 6 anwachsen kann.

Wir haben in der Tabelle (S.~52) neben die Spalte für die Ostergrenzen
noch eine Spalte für die zugehörigen Werte von $d$ gesetzt. Man erkennt
leicht, dass diese Werte auch unabhängig von denen der Ostergrenze aus dem
ersten Wert $d=15$ abgeleitet werden können, indem man jedesmal 19 addiert und von dem Ergebnis den Rest $(\mathrm{mod}\ 30)$ nimmt. Daher ist
\[
d\equiv19a+k\; (\mathrm{mod}\ 30),
\]
\noindent und aus $d=15$ für $a=0$ erkennt man, dass $k\equiv15$ sein muss. Daher die
Formel:
\[
d\equiv19a+15\; (\mathrm{mod}\ 30).
\]

Wir untersuchen nun die Abhängigkeit der Grösse $e$ von den übrigen
eingeführten Grössen $a$, $b$, $c$, $d$. Von den Grössen $a$ und $d$ können wir eine
ausschalten, da durch die obige Formel die eine mit der anderen verknüpft
ist. Wir schalten $a$ aus; denn wir können die endgültige Osterformel:
\[
O=22+d+e
\]
\noindent dazu benutzen, um die Abhängigkeit von $d$ und $e$ zu ermitteln. Wir gehen
zu diesem Zweck von der Tatsache aus, dass in dem Jahre $J+28$ jedes Datum
wieder auf denselben Wochentag fällt, wie in dem Jahre $J$. Folglich muss
die Kongruenz bestehen:
\[
O_J\equiv O_{J+28}\; (\mathrm{mod}\ 7).
\]
\Xleaf{orig}{en}{609}{VI 54}\ArithmeticHead{54}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}\nobreak{}Da $28=4\mathord{.}7$ ist, so haben $b$ und $c$ für $J$ die gleichen Werte, wie für $J+28$
und natürlich auch für $J+\lambda\mathord{.}28$ $(\lambda=1,2,3,\mathord{.}\mathord{.}\mathord{.})$.

Für die Jahre $J+\lambda\mathord{.}28$ ist also der Siebenerrest von $O_{J+\lambda\mathord{.}28}$ eine von
$a$ und $d$ unabhängige Grösse, sobald man den Siebenerrest von $O_J$, den wir
mit $\nu$ bezeichnen wollen, festgestellt hat. Man hat also:
\[
22+d+e\equiv\nu\; (\mathrm{mod}\ 7),
\]
\noindent woraus sich ergibt:
\[
e\equiv\nu-22-d\qquad(\mathrm{mod}\ 7)
\]
\noindent oder
\[
e\equiv\nu+6+6d\; (\mathrm{mod}\ 7).
\]
\noindent Hierbei ist $e$ nur von den Werten von $b$ und $c$ für das Jahr $J$ abhängig und
sicher von $d$ unabhängig. Es zeigt sich also:
\begin{center}$e$ ist eine lineare Funktion von $d$.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Nun wollen wir eine Gruppe von 28 aufeinanderfolgenden Jahren zusammenstellen, einen sogenannten Sonnenzyklus. Und zwar beginnen wir mit
einem Jahre, für das $b=0$ ist. Neben jedes Jahr schreiben wir die Wochentagsnummer irgend eines Tages; die Wochentagsnummern der Tabelle beziehen
sich dann natürlich alle auf den nämlichen Tag.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}c||c||c||c@{}}
\begin{tabular}[t]{@{}c|c@{}}
&\shortstack{Wochentags-\\Nummer}\\
$J+0$&$n$\\
$J+1$&$n+1$\\
$J+2$&$n+2$\\
$J+3$&$n+3$\\
$J+4$&$n+5$\\
$J+5$&$n+6$\\
$J+6$&$n$\\
$J+7$&$n+1$
\end{tabular}&
\begin{tabular}[t]{@{}c|c@{}}
&\shortstack{Wochentags-\\Nummer}\\
$J+8$&$n+3$\\
$J+9$&$n+4$\\
$J+10$&$n+5$\\
$J+11$&$n+6$\\
$J+12$&$n+1$\\
$J+13$&$n+2$\\
$J+14$&$n+3$\\
$J+15$&$n+4$
\end{tabular}&
\begin{tabular}[t]{@{}c|c@{}}
&\shortstack{Wochentags-\\Nummer}\\
$J+16$&$n+6$\\
$J+17$&$n$\\
$J+18$&$n+1$\\
$J+19$&$n+2$\\
$J+20$&$n+4$\\
$J+21$&$n+5$\\
$J+22$&$n+6$
\end{tabular}&
\begin{tabular}[t]{@{}c|c@{}}
&\shortstack{Wochentags-\\Nummer}\\
$J+23$&$n$\\
$J+24$&$n+2$\\
$J+25$&$n+3$\\
$J+26$&$n+4$\\
$J+27$&$n+5$
\end{tabular}
\end{tabular}\end{center}\nopagebreak[4]
\noindent Man erkennt, dass die Wochentagsnummer um 1 wächst, wenn der ganzzahlige
Bestandteil des 4. Teils der neuen Jahreszahl unverändert bleibt, dagegen um
2, wenn dieser Bestandteil um 1 wächst. Die Wochentagsnummer des Jahres
$J+\lambda$ gestaltet sich daher für $\lambda=4k+\nu$ $(\nu=0,1,2,3)$ folgendermassen:
\[
n_{J+\lambda}\equiv n_J+\lambda+k\; (\mathrm{mod}\ 7).
\]
\noindent Wir stellen jetzt die folgende Gruppe auf:
\par
\Needspace{8\baselineskip}\Xleaf{orig}{en}{610}{VI 55}\ArithmeticHead{55}{R}{X. CHRONOLOGISCHE ARBEITEN.}
\begin{center}
$\left.\begin{array}{l}J\\J+133\\J+266\\J+399\end{array}\right\}$
\begin{minipage}{.39\linewidth}Für diese Jahre haben\newline
$a$ und $c$ die gleichen\newline Werte. Auch $d$ hat\newline den gleichen Wert.\end{minipage}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Da $133\equiv21\; (\mathrm{mod}\ 28)$ ist, so folgt:
\[
n_{J+133}\equiv n_{J+21}\equiv n_J+21+5\equiv n_J+5\; (\mathrm{mod}\ 7).
\]
\noindent Dabei ist allerdings noch vorausgesetzt, dass $b_J=0$ ist.

Da $d$ innerhalb der gewählten Gruppe konstant ist, so ist
\[
d_{J+133}=d_J.
\]
\noindent Nun ist
\[
n_{J+133}\equiv n_J+5,
\]
\noindent daher
\[
e_{J+133}\equiv e_J-5\equiv e_J+2\; (\mathrm{mod}\ 7).
\]
\noindent D. h.: Wächst $b$ von 0 auf 1 (da $133\equiv1\; (\mathrm{mod}\ 4)$ ist), während $a$, $c$, $d$ unverändert bleiben, so wächst $e$ um 2. Wir wollen die Gruppe weiter verfolgen:
\[
\begin{gathered}
n_{J+266}\equiv n_{J+42}\equiv n_{J+14}\equiv n_J+14+3\equiv n_J+3\; (\mathrm{mod}\ 7)\\
e_{J+266}\equiv e_J-3\equiv e_J+4\; (\mathrm{mod}\ 7)
\end{gathered}
\]
\noindent und
\[
\begin{gathered}
n_{J+399}\equiv n_{J+63}\equiv n_{J+7}\equiv n_J+7+1=n_J+1\; (\mathrm{mod}\ 7)\\
e_{J+399}\equiv e_J-1\equiv e_J+6\; (\mathrm{mod}\ 7).
\end{gathered}
\]
\noindent Ergebnis: $e$ ist eine lineare Funktion von $b$, und zwar ist
\[
e\equiv2b+\rho\; (\mathrm{mod}\ 7),
\]
\noindent wobei $\rho$ von $b$ unabhängig ist. Für $J+532$ treten bekanntlich die gleichen
Werte ein, wie für $J$, also ist auch $e_{J+532}=e_J$. $b$ ist um 3 zurückgegangen,
$e$ um 6, ganz im Sinne des eben aufgestellten Ergebnisses.

Endlich wählen wir die Gruppe:
\begin{center}
$\left.\begin{array}{l}J\\J+76\\J+152\\J+228\\J+304\\J+380\\J+456\end{array}\right\}$
\begin{minipage}{.81\linewidth}Auch hier hat $d$ für alle Jahreszahlen der Gruppe den gleichen
Wert. Der Siebenerrest $c$ nimmt jedesmal um 6 zu, oder, was
dasselbe heisst, um 1 ab. Nun ist
\[
n_{J+76}\equiv n_{J+20}\equiv n_J+20+5\equiv n_J+4\; (\mathrm{mod}\ 7),
\]
\noindent also
\[
e_{J+76}\equiv e_J-4\; (\mathrm{mod}\ 7).
\]
\end{minipage}
\end{center}
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{611}{VI 56}
\ArithmeticHead{56}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Nimmt also $c$ um 1 ab, so nimmt $e$ um 4 ab. Das gleiche zeigt sich
bei der weiteren Behandlung der Gruppe:
\[
\begin{gathered}
n_{J+152}\equiv n_{J+40}\equiv n_{J+12}\equiv n_J+12+3\equiv n_J+1\; (\mathrm{mod}\ 7)\\
e_{J+152}\equiv e_J-1\equiv e_J-8\; (\mathrm{mod}\ 7)\quad\text{usw.}
\end{gathered}
\]
\noindent Ergebnis: $e$ ist eine lineare Funktion von $c$, und zwar ist
\[
e\equiv4c+\sigma\; (\mathrm{mod}\ 7),
\]
\noindent wobei $\sigma$ von $c$ unabhängig ist.

Fassen wir die drei Ergebnisse zusammen, so folgt:
\par\noindent $e$ ist eine lineare Funktion von $b$, $c$, $d$, und zwar ist
\[
e\equiv2b+4c+6d+\tau\; (\mathrm{mod}\ 7),
\]
\noindent wo $\tau$ eine Konstante ist. Diese Konstante kann man nun leicht bestimmen,
indem man entweder für irgend ein Jahr den Wochentag des Frühlingsvollmonds berechnet, oder indem man in einer Ostertabelle für irgend ein Jahr
den Ostertermin abliest und in die obigen Formeln einsetzt. Für das Jahr
980 z. B. hat man $b=0$, $c=0$, $d=14$, $O=42$, also $e=6$, somit
\[
6\equiv0+0+84+\tau\; (\mathrm{mod}\ 7).
\]
\noindent Also ist $\tau\equiv6$, und die Formel lautet endgültig:
\[
e\equiv2b+4c+6d+6\; (\mathrm{mod}\ 7),
\]

Damit ist eine Berechnungsmethode für das julianische Osterfest gewonnen, genau in der Form, wie sie \textsc{Gauss} geprägt hat. Sie hat der \textsc{Lambert}schen Formel gegenüber den bedeutsamen Vorteil, dass sie geeignet ist,
sich sowohl den veränderten Verhältnissen des gregorianischen Kalenders, als
auch sogar den sonderbaren Ausnahmebestimmungen für das gregorianische
Osterfest anzupassen.

Bei dieser Anpassung werden nur die Formeln für $d$ und $e$ etwas abgeändert, alles übrige bleibt. Wir erhalten nach \textsc{Gauss}:
\[
d\equiv19a+M\; (\mathrm{mod}\ 30)
\]
\noindent und
\[
e\equiv2b+4c+6d+N\; (\mathrm{mod}\ 7).
\]
\noindent Die Werte $M$ und $N$ sind im Laufe eines Jahrhunderts konstant; sie sind
nur beim Übergang von einem Jahrhundert in das andere gewissen Veränderungen unterworfen. Die Veränderung von $N$ ist bedingt durch die bei der
\Xleaf{orig}{en}{612}{VI 57}\ArithmeticHead{57}{R}{X. CHRONOLOGISCHE ARBEITEN.}\nobreak{}gregorianischen Reform neu eingeführte sogenannte \textls[120]{Sonnengleichung der
Epakte}. Diese bewirkt, dass infolge des Ausfalls des Schalttags in den Jahren
1700, 1800, 1900, 2100, .\ .\ .\ . die Epakte um 1 kleiner wird (Epaktensprung),
und somit das Datum des Frühlingsvollmonds um einen Tag vorrückt. Die
Veränderung von $M$ ist ebenfalls durch diese Sonnengleichung beeinflusst, aber
ausserdem auch durch die \textls[120]{Mondgleichung}. Diese Grösse entsteht dadurch,
dass der 19jährige Metonische Zyklus nicht genau ein ganzzahliges Vielfaches
des synodischen Monats beträgt, sondern dass nach Ablauf eines solchen
Zyklus die Epakte um $0{,}0609$ Tage zu klein geworden ist, d. h. dass der wirkliche Neumond nun um $0{,}0609$ Tage früher eintritt, als der berechnete \textls[120]{ekklesiastische} Neumond. Nach Verlauf von $16{,}42$ solcher Zyklen würde
dieser Fehler zu einem vollen Tage angewachsen sein, und man hätte daher
nach $16{,}42\mathord{.}19=312$ Jahren die Epakte um 1 erhöhen müssen, um wieder
Übereinstimmung zu erhalten. Dies geschieht erst seit der gregorianischen
Reform, und zwar derart, dass man alle 300 Jahre die Epakte um 1 erhöht.
Man wählt diejenigen Jahrhundertanfänge, deren Hunderter durch 3 teilbar
sind, also 1800, 2100 usw. Diese Erhöhung der Epakte infolge der Mondgleichung bedingt einen Rückgang der Ostergrenze um einen Tag, während
der Rückgang der Epakte infolge der Sonnengleichung eine Erhöhung der
Ostergrenze um einen Tag zur Folge hat. Das sind die chronologischen
Daten, die der Bestimmung von $M$ und $N$ zugrunde liegen.

Wir wollen mit \textsc{Gauss} die Anzahl der Hunderter eines gegebenen Jahrhunderts mit $k$ bezeichnen und die in der Osterformel auftretende Zahl $M$ aus den Summanden $k$ und $\nu$ zusammensetzen. Ferner wollen
wir die Werte von $k$ von 15 bis 24 untereinanderschreiben und neben jedes $k$ den zugehörigen Wert von $M$ setzen unter Berücksichtigung von Sonnen- und Mondgleichung. In die
folgende Spalte schreiben wir die zugehörigen
Werte von $\nu$, und neben diese noch die Werte
$p$ und $q$, welche die ganzzahligen Bestandteile
von $\frac{k}{4}$ und $\frac{k}{3}$ darstellen. Denn diese ganzzahligen Bestandteile erfahren alle 4 bezw. 3 Jahre eine Veränderung; der
\begin{center}\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|l|c|c|c}\hline\hline
$k$&\multicolumn{1}{c|}{$M$}&$\nu$&$p$&$q$\\\hline\hline
15&$22\hphantom{{}+0-0}=22$&7&3&5\\
16&$22+0-0=22$&6&4&5\\
17&$22+1-0=23$&6&4&5\\
18&$23+1-1=23$&5&4&6\\
19&$23+1-0=24$&5&4&6\\
20&$24+0-0=24$&4&5&6\\
21&$24+1-1=24$&3&5&7\\
22&$24+1-0=25$&3&5&7\\
23&$25+1-0=26$&3&5&7\\
24&$26+0-1=25$&1&6&8
\end{tabular}\end{center}
\Xleaf{orig}{en}{613}{VI 58}\ArithmeticHead{58}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}\nobreak{}Einfluss der Sonnengleichung bedingt alle 4 Jahre \textls[120]{keine} Veränderung, der
der Mondgleichung alle 3 Jahre eine Veränderung. Man erkennt auf den
ersten Blick, dass $\nu+p+q=15$ ist, und somit die Richtigkeit der \textsc{Gauss}schen Formel
\[
M=k+15-p-q.
\]
\noindent Der Wert $M=22$ für $k=15$ ergibt sich leicht, wenn man für $k=15$ eine
Jahreszahl sucht, für die der früheste Ostertermin (22. März) eintrat. Das
war 1598. In diesem Fall musste $d=e=0$ sein, und so ergibt sich leicht
$M=22$ und $N=2$.

Für $N$ erhalten wir folgende Tabelle
\begin{center}\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|l|c}\hline\hline
$k$&\multicolumn{1}{c|}{$N$}&$p$\\\hline\hline
15&2&3\\
16&$2+0=2$&4\\
17&$2+1=3$&4\\
18&$3+1=4$&4\\
19&$4+1=5$&4\\
20&$5+0=5$&5\\
21&$5+1=6$&5\\
22&$6+1=7$&5\\
23&$7+1=8$&5\\
24&$8+0=8$&6
\end{tabular}\end{center}\nopagebreak[4]
\noindent Hier sieht man sofort:
\[
\begin{gathered}
k-N-p=10\\
N=k-p-10,
\end{gathered}
\]
\noindent oder, da wir nur den Rest von $N$ $(\mathrm{mod}\ 7)$ brauchen:
\[
N\equiv k-p+4\; (\mathrm{mod}\ 7).
\]

Damit ist nun die allgemeine Regel entwickelt, und
es wäre höchstens noch dazu zu bemerken, dass \textsc{Gauss}
sich dabei zunächst an eine genauere Festsetzung nicht
gekehrt hat. Da nämlich die Mondgleichung alle 300
Jahre berücksichtigt wird statt alle 312 Jahre, so würde
schon nach 2400 Jahren die Korrektur 8 mal angebracht sein, während diese
Korrektur nahezu für 2500 Jahre ausreicht. Von \textsc{Français} (1813) und von
\textsc{Tittel} (1816) darauf aufmerksam gemacht, berichtigte er die ursprüngliche
Fassung in der folgenden Weise:

»$p$ wird bestimmt als Quotient bei der Division von $8k+13$ mit 25«\begingroup\GPbothways{orig-458}\footnote{Werke VI, S.~73, am Schluss.}\endgroup.
\par\noindent Warum hat wohl \textsc{Gauss} nicht von vornherein die genauere Bestimmung von
$p$ gewählt? Es liegen zwei Möglichkeiten vor, dies zu erklären. Die eine
Möglichkeit ist die, dass er bei der Aufstellung seiner Formel sich gar nicht,
oder möglichst wenig, um die Regeln der Epaktenrechnung kümmerte, sondern dass er auch hier die Formel aus den Tabellen herauslas. Die andere,
wahrscheinlichere, ist wohl die, dass ihm die fernliegenden Jahrhunderte \Xleaf{orig}{en}{614}{VI 59}\ArithmeticHead{59}{R}{X. CHRONOLOGISCHE ARBEITEN.}
\setcounter{footnote}{0}\nobreak{}gleichgültig waren, da er überzeugt war, dass auch die gregorianische Reform nicht
für alle Zeiten bleiben würde. Diesem Gedanken gibt er auch Ausdruck am
Schluss des Aufsatzes: \textit{Noch etwas über die Bestimmung des Osterfestes} (Werke
VI, S.~82 ff., Braunschw. Magazin 1807, Sept. 12).

Jetzt muss noch den beiden eigentümlichen Ausnahmebestimmungen Rechnung getragen werden, und es mag für \textsc{Gauss} besonders reizvoll gewesen sein,
die beiden willkürlichen Festsetzungen über die Lage des Osterfestes zahlentheoretisch zu erfassen.

Die eine Bestimmung kann kurz so ausgesprochen werden: Der 25. April
ist der äusserte Ostertermin. Diese Bestimmung ist für das julianische Osterfest automatisch erfüllt, da der 49. März die äusserste Ostergrenze ist. Bei
der Formel für den gregorianischen Kalender ist sie dagegen nicht automatisch
erfüllt, da ja $M$ nicht mehr konstant ist. Man braucht aber nur folgende
Fassung zu wählen, die \textsc{Gauss}\begingroup\GPbothways{orig-459}\footnote{Werke VI, S.~79.}\endgroup{} vorgeschlagen hat: »Ergibt sich
nach der Rechnung der 26. April als Ostertermin, so fällt Ostern
tatsächlich auf den 19. April«, ein Fall, der im Jahre 1609 eintrat und 1981\begingroup\GPbothways{orig-460}\footnote{Werke VI, S.~79, Zeile 11 heisst es statt 1981 irrtümlich 1989; die richtige Zahl findet sich z. B.
ebenda S.~85, Zeile 15 v. u.}\endgroup{} wieder stattfinden wird.

Komplizierter ist die zweite willkürliche Bestimmung: Der
Frühlingsvollmond darf in einem Metonischen Zyklus nicht
zweimal auf denselben Tag fallen. Vielleicht geschah diese
Bestimmung auch in Anlehnung an die Tatsache, dass im
julianischen Kalender diese Eigenschaft automatisch erfüllt
war, während in den meisten Zyklen Doubletten von Osterterminen zu finden sind. Unter Metonischen Zyklen im gregorianischen Kalender muss man freilich nur solche verstehen, die
keinen Übergang in ein neues Jahrhundert enthalten, bei dem $\nu$
von Null verschieden ist; andernfalls wären nämlich Doubletten
nicht zu vermeiden. Wir wollen einen solchen Zyklus in allgemeiner Form hinschreiben. Zu jedem $a$ setzen wir den entsprechenden Wert von $d$, und da $d+21$ die Ostergrenze darstellt, so entspricht einer Doublette für die Ostergrenze auch
eine solche für $d$.
\begin{center}\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{c|l}\hline\hline
$a$&\multicolumn{1}{c}{$d$}\\\hline\hline
0&$d_0$\\
1&$d_0+19$\\
2&$d_0+8$\\
3&$d_0+27$\\
4&$d_0+16$\\
5&$d_0+5$\\
6&$d_0+24$\\
7&$d_0+13$\\
8&$d_0+2$\\
9&$d_0+21$\\
10&$d_0+10$\\
11&$d_0+29$\\
12&$d_0+18$\\
13&$d_0+7$\\
14&$d_0+26$\\
15&$d_0+15$\\
16&$d_0+4$\\
17&$d_0+23$\\
18&$d_0+12$
\end{tabular}\end{center}
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{615}{VI 60}
\ArithmeticHead{60}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Man erkennt, dass
\[
\begin{gathered}
d_{11}=d_0-1\\
d_{12}=d_1-1\\
\mathord{.}\quad\mathord{.}\quad\mathord{.}\quad\mathord{.}\quad\mathord{.}\quad\mathord{.}\quad\mathord{.}\\
d_{18}=d_7-1
\end{gathered}
\]
\noindent\hspace*{3em}allgemein\quad $d_{\nu+11}=d_\nu-1$ ist.

Daraus ergibt sich, dass $d=18$, der einzige Wert, der zweimal auftreten
kann (einmal normaler Weise, und das andere Mal durch den um 1 heruntergedrückten Wert 19), nur für $a>10$ auftreten darf, damit das um 11
Nummern zurückliegende $d$ den Wert 19 hat und somit auf 18 herabgedrückt
werden müsste\begingroup\GPbothways{orig-461}\footnote{Die erste Ausnahme heisst nämlich nach den gregorianischen Bestimmungen: Der Frühlingsvollmond darf höchstens auf den 18. April fallen. Führt daher die Rechnung auf den 19. April, so muss man
um einen Tag zurückdatieren.}\endgroup.

Wir kommen somit zu der arithmetischen Festsetzung: Ergibt die Rechnung den 25. April als Osterdatum, und ist dabei $a>10$ und $d=28$ (also
$e=6$), so wird der 18. April genommen.

\textsc{Gauss} gab dieser Festsetzung eine etwas andere Prägung. Wir finden
sie bereits in seiner ersten Veröffentlichung, und dort (Werke VI, S.~79)
lautet sie folgendermassen:

»Gibt die Rechnung $d=28$, $e=6$, und kommt noch die Bedingung
hinzu, dass $11M+11$ mit 30 dividiert einen Rest gibt, der kleiner als 19
ist, so fällt Ostern nicht, wie aus der Rechnung folgt, auf den 25., sondern
auf den 18. April.«

Warum wählt \textsc{Gauss} diese eigentümliche Fassung, während doch die
oben entwickelte erstens viel näher liegt und zweitens auch praktischer in
der Anwendung ist? Es scheint, dass \textsc{Gauss} damit beabsichtigte, die Jahrhunderte auszusieben, für die der zweite Ausnahmefall überhaupt nicht in
die Erscheinung tritt. An der vorhin zitierten Stelle heisst es nämlich weiter:
»Man überzeugt sich leicht, dass dieser Fall nur in denjenigen Jahrhunderten
eintreten könne, da $M$ einen von folgenden acht Werten hat:
\[
2,\ 5,\ 10,\ 13,\ 16,\ 21,\ 24,\ 29.\text{«}
\]

Wir wollen zunächst noch zeigen, dass $d=28$ und $a>10$ identisch ist
mit $d=28$ und $11M+11<19\; (\mathrm{mod}\ 30)$.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{616}{VI 61}\ArithmeticHead{61}{R}{X. CHRONOLOGISCHE ARBEITEN.}
\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Nach Definition ist
\[
d\equiv19a+M\; (\mathrm{mod}\ 30),
\]
\noindent und da $d=28$ sein soll, so ist
\[
28\equiv19a+M\; (\mathrm{mod}\ 30)
\]
\noindent oder
\[
M\equiv28-19a\equiv28+11a\; (\mathrm{mod}\ 30).
\]
\noindent Daraus folgt:
\[
11M+11\equiv19+a\; (\mathrm{mod}\ 30).
\]
\noindent Durchläuft nun $a$ die Werte von 0 bis 10, so durchläuft der 30er-Rest von
$11M+11$ die Werte von 19 bis 29. Für alle übrigen Werte von $a$ ist dieser
Rest also kleiner als 19, und damit ist der Zusammenhang bewiesen.

Die zu
\[
a=11,\ 12,\ 13,\ 14,\ 15,\ 16,\ 17,\ 18
\]
\noindent gehörigen Werte von $M$ sind
\[
M=29,\ 10,\ 21,\ 2,\ 13,\ 24,\ 5,\ 16,
\]
\noindent und diese hat \textsc{Gauss} in der obigen Darstellung nach der Grösse geordnet.
Mit Hilfe der Formel
\[
M\equiv15+k-p-q\; (\mathrm{mod}\ 30)
\]
\noindent kann man nun leicht das oben angedeutete Aussieben vornehmen. Es ergibt
sich, dass der zweite Ausnahmefall für $k=19,\ 20,\ 21$ eintreten kann, dann
erst wieder für $31,\ 32,\ 33$; dagegen nicht für $k=16,\ 17,\ 18$ und auch nicht
für $k=22,\ .\ .\ .,\ 30$.

Während \textsc{Gauss} bei seiner \textls[120]{ersten} Veröffentlichung die beiden Ausnahmefälle durchaus richtig darstellt, hat er merkwürdigerweise in einer späteren
Darstellung\begingroup\GPbothways{orig-462}\footnote{Astron. Jahrb. f. d. J. 1814, Berlin 1811, S.~273, Werke XI, 1, S.~199.}\endgroup{} den zweiten Fall zwar auf eine einfachere, aber nicht auf die
richtige Form gebracht. Er sagt:

Wenn im gregorianischen Kalender die Rechnung Ostern am 25. April
gibt, setzt man allemal den 18\begingroup\GPbothways{orig-463}\footnote{Denselben Fehler macht auch \textsc{Delambre}, vergl. die \textit{Bemerkung} von A. \textsc{Loewy} Werke XI, 1, S.~200.}\endgroup.

Der Fall, dass Ostern auf den 25. April fällt, ereignet sich im XIX. Jahrhundert nur einmal, im Jahre 1886, und im XX. auch nur einmal, 1943.
\Xleaf{orig}{en}{617}{VI 62}\ArithmeticHead{62}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}\nobreak{}Es ist möglich, dass \textsc{Gauss} eine flüchtige Rechnung anstellte und in diesen
beiden Jahrhunderten kein Jahr fand, in dem Ostern auf den 25. April fiel,
so dass er die einfachere Regel aufzustellen wagte, zumal er in dem erwähnten
Artikel »eine leichte Methode« geben wollte, »das Osterdatum zu bestimmen«.

Nachdem \textsc{Gauss} dieses chronologische Problem »elegant« gelöst hatte,
reizte ihn ein ganz ähnliches, nämlich die rein zahlentheoretische Bestimmung
des Datums für das jüdische Passahfest. Die Lösung gelang ihm etwa ein
Jahr später. Wir finden darüber die Tagebuchnotiz (No. 117) vom 1. April
1801\begingroup\GPbothways{orig-464}\footnote{Werke X, 1, S.~560.}\endgroup.

»Iisdem diebus Pascha Iudaeorum per methodum novam determinare docuimus.«

Diese \textls[120]{Passahformel} veröffentlichte er ebenfalls in der Monatlichen Correspondenz, und zwar in der Mainummer 1802\begingroup\GPbothways{orig-465}\footnote{Werke VI, S.~80.}\endgroup. Auch in bezug auf diese
bemerkt er ausdrücklich\begingroup\GPbothways{orig-466}\footnote{Werke VI, S.~86.}\endgroup, dass damit

»eine rein arithmetische Regel für die Berechnung des jüdischen Osterfestes gegeben ist, deren Anwendung von aller weiteren Bekanntschaft mit
der Einrichtung des jüdischen Kalenders unabhängig ist.«

Über die Berechnung des Passahdatums findet sich im Nachlass nichts,
wohl aber enthält dieser\begingroup\GPbothways{orig-467}\footnote{Werke XI, 1, S.~215.}\endgroup{} kurze Angaben über die chronologisch wichtigere
Berechnung des »Neumonds Tišri« für jedes jüdische Jahr $A$, und dieses
Datum ist zugleich die Grundlage für das vorausgehende Passahdatum.

Die erwähnten Angaben lassen erkennen, dass \textsc{Gauss} vom »Molad Tohu«,
d. h. vom Neumond Tišri des Jahres 1 der jüdischen Zeitrechnung ausging
und die Anzahl der seit diesem Zeitpunkt bis zum Neumond Tišri des Jahres
$A$ verflossenen Tage bestimmte. Dabei ist die einzige zahlentheoretisch interessante Frage die nach der Anzahl der in diesen $A$ Jahren enthaltenen Schaltmonate. Bei der Bestimmung dieser Anzahl geht \textsc{Gauss} von der Beobachtung
eines Verteilungsgesetzes der 7 Schaltmonate auf die 19 Jahre eines Metonischen
Zyklus aus. Er findet, dass in den 19 aufeinanderfolgenden Gruppen von je
8 Jahren (1 bis 8; 9 bis 16; 17 bis 5; 6 bis 13; 13 bis 1; 2 bis 9 u. s. f.)
\Xleaf{orig}{en}{618}{VI 63}\ArithmeticHead{63}{R}{XI. SCHLUSSBETRACHTUNG.}
\setcounter{footnote}{0}\nobreak{}nur eine Gruppe (9—16) 2 Schaltjahre enthält, alle übrigen aber 3 Schaltjahre. Wie er daraus vermutlich die gesuchte Anzahl hergeleitet hat, darüber
belehren uns die Bemerkungen von \textsc{Loewy} zu den nachgelassenen Bruchstücken
der Berechnung\begingroup\GPbothways{orig-468}\footnote{Werke XI, 1, S.~216 ff.}\endgroup.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{618b}{VI 63b}
\ArithmeticHead{63}{R}{XI. SCHLUSSBETRACHTUNG.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\GaussNewcommand{\MSecondsComma}{\mathord{\overset{\scriptscriptstyle\prime\prime}{,}}}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s12}XI.\\[3pt]\textls[120]{Schlussbetrachtung.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Bei den ausgedehnten Zahlenrechnungen, die \textsc{Gauss} von früher Jugend
an bis ins hohe Alter ausführte, und zwar meist ohne fremde Hülfe, konnte
es nicht ohne Fehler abgehen, und wir haben bereits an verschiedenen Stellen
angemerkt, dass \textsc{Gauss} sich verrechnet hat, oder dass er ein Ergebnis teilweise
durchgestrichen und umgeändert hat. Bei der Betrachtung, die wir über diese
Rechenfehler anstellen wollen, müssen wir zwei Abschnitte unterscheiden;
der eine umspannt \textsc{Gauss}’ Jugendzeit, der andere seine späteren Lebensjahre.

In seiner Jugendentwickelung, wo er, wie wir gesehen haben, den Problemen meist rechnerisch zu Leibe ging, wo er sich durch rechnerische Betätigung das Rüstzeug schuf für tiefere Studien sowohl, als auch für die Praxis,
fällt uns seine erstaunliche Sicherheit im Zahlenrechnen auf, die es bewirkt,
dass die Zahl der Fehler, gemessen an der Fülle des bewältigten Materials,
auffallend gering ist. Man könnte daher vermuten, dass er zu jener Zeit sich
durch \textls[120]{Kontrollrechnungen} gesichert habe.

Eine Rechnung aus der Zeit seiner Jugendentwickelung, die man als
Kontrollrechnung ansprechen könnte, haben wir auf S.~15 ff. vorgeführt; doch
bereits bei diesem Beispiel zeigt sich, dass die Kontrolle höchst wahrscheinlich nicht der Hauptzweck der Arbeit war. Wir sahen auch bereits, dass
er z. B. bei seinen Tafeln der quadratischen Reste keine Kontrollrechnungen
ausgeführt hat, auch keine, oder wenigstens keine ausreichenden, in den Tafeln
zur Cyklotechnie, und da er, wie wir noch sehen werden, auch in späteren
Jahren den Kontrollrechnungen aus dem Wege ging\begingroup\GPbothways{orig-469}\footnote{Es darf nicht unerwähnt bleiben, dass er sowohl die speziellen, als auch die allgemeinen Störungen
der Pallas doppelt gerechnet hat, wohl weniger, um die zweite Rechnung mit genaueren Elementen durchzuführen, als vielmehr, um die Richtigkeit zu prüfen. Es wäre offenbar einfacher gewesen, die Rechnung
einmal unter Prüfung auf Rechenfehler zu machen. Eine solche Prüfung hat er indessen nirgends angestellt.}\endgroup, so ist anzunehmen,
dass er sie auch in seiner Jugendzeit nicht besonders bevorzugte.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{619}{VI 64}\ArithmeticHead{64}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Dass er, wenn es darauf ankam, eine bewunderungswürdige Geschicklichkeit besass, Kontrollrechnungen im grössten Stil auszuführen, zeigt seine denkwürdige Kritik von \textsc{Vegas} \textit{Thesaurus Logarithmorum}, wo er in scharfsinniger
Weise feststellt, dass in diesem Werke unter den 68038 Logarithmen nicht
weniger als 47746 ungenaue zu erwarten sind\begingroup\GPbothways{orig-470}\footnote{Werke III, S.~257—264.}\endgroup. Auch bei dem schon erwähnten \textit{Calculus numerico-exponentialis}, sowie bei der Aufsuchung des arithmetisch-geometrischen Mittels treten vereinzelt Kontrollrechnungen auf, die
aber gewöhnlich den Hauptzweck haben, verschiedene Methoden bezüglich
ihrer Tragweite und praktischen Brauchbarkeit gegen einander abzuwägen.
Dass er sie im allgemeinen \textls[120]{nicht} anwandte, zeigt sich deutlich darin, dass
gerade hier von F. \textsc{Goldscheider} eine Reihe von fehlerhaften Ergebnissen nachgewiesen worden ist\begingroup\GPbothways{orig-471}\footnote{\textsc{Goldscheider} hat zur Kontrolle jede Rechnung nach mehreren Methoden ausgeführt.}\endgroup.

Im grossen und ganzen hat er auch schon in seiner Jugend auf \textls[120]{genaue}
Kontrollen verzichtet, dagegen meistert er die Überschlagsrechnung in ungeahnter Vollendung, wobei ihm ein angeborenes Gefühl für die Wahl der Abrundung der auftretenden Zahlen und seine hochgesteigerte Fähigkeit, die
Zahlen zu individualisieren, in gleicher Weise zu Hilfe kommen.

Es darf auch nicht unerwähnt bleiben, dass er durch gewisse Eigenarten
weit mehr vor Fehlern geschützt war als einer, der nach dem Schema rechnet.
Sehr viele Rechenfehler werden beim Addieren einer grösseren Anzahl von
Summanden gemacht, und zwar wohl deshalb, weil während des Addierens
einer Stellenkolonne keine Ruhepause möglich ist. \textsc{Gauss} verstand es, durch
geeignete Zerlegung und Anordnung die Durchführung so zu gestalten, dass
er nur selten mehr als zwei Zahlen zu addieren hatte. Das zeigen viele der
von uns aus dem Nachlass wiedergegebenen Rechenbeispiele; man vergleiche
auch das oben S.~48 durchgeführte Multiplikationsbeispiel.

Dass er eine derartige Addition, sowie auch alle Subtraktionen, von links
nach rechts ausführt, ist eine Eigentümlichkeit, über die er sich gelegentlich
\Xleaf{orig}{en}{620}{VI 65}\ArithmeticHead{65}{R}{XI. SCHLUSSBETRACHTUNG.}
\setcounter{footnote}{0}\nobreak{}in einem Brief an \textsc{Schumacher}\begingroup\GPbothways{orig-472}\footnote{Vom 3. Oktober 1844, Werke XII, S.~38; vergl. den Aufsatz von A. \textsc{Galle}, \textit{Gauss als Zahlenrechner}, Materialien für eine wissenschaftliche Biographie von \textsc{Gauss}, Heft IV, 1918, S.~10, 11.}\endgroup{} ausführlich äussert, und die ihn durch die
grössere Bequemlichkeit beim Anschreiben auch vor Rechenfehlern schützt.

Dass ihm endlich seine riesigen Tafeln mancherlei Möglichkeiten an die
Hand gaben, um Rechenergebnisse rasch zu kontrollieren, darf wohl als sicher
angenommen werden.

Dagegen haben sich in seinen späteren Arbeiten, besonders in den geodätischen und ganz besonders in den astronomischen, \textls[120]{sehr viele Rechenfehler} eingeschlichen.

Man findet\begingroup\GPbothways{orig-473}\footnote{Vergl. \textsc{Galle}, a. a. O., S.~13.}\endgroup{} die Abweichungen in den Zahlenrechnungen der \textit{Theoria motus},
Werke VII, S.~281 ff. ausführlich von \textsc{Brendel} angegeben, ebenso sind Werke
IX von \textsc{Krüger} überall in den Bemerkungen die Abweichungen aufgeführt
und in den Rentenrechnungen Werke IV, S.~188 sind Unrichtigkeiten von
\textsc{Schering} bemerkt worden. Auch in der \textit{Bestimmung des Breitenunterschiedes}
(Werke IX, S.~1 ff.) sind bereits zu \textsc{Gauss}’ Lebzeiten einige Versehen entdeckt
worden\begingroup\GPbothways{orig-474}\footnote{Vergl. dazu die folgenden Briefstellen: \textsc{Gauss} an \textsc{Schumacher}, 4. Mai 1829. ».\ .\ . Er [Dr. \textsc{Schmidt}]
brachte mir darauf Zahlen, die anders waren, wie die meinigen, setzte aber zur Erläuterung hinzu, die
Zahlen, die in der \textit{Best. des Br. Untersch.} gedruckt sind, seien durch einen kleinen Rechnungsfehler etwas
entstellt.\ .\ .\ .«
\par\hspace*{1em}\textsc{Gauss} an \textsc{Schumacher}, 30. April 1830. ».\ .\ . Um Ihr Vertrauen zu \textsc{Schmidts} Rechnung zu vergrössern, bemerke ich, dass er die zwei Hauptelemente der Erddimensionen viermal berechnet hat; aber nur
Einmal hat er wegen Rechnungsfehler von neuem gerechnet. Nämlich
\par\hspace*{2em}1. Zahlen in meiner \textit{Breitenbestimmung etc.}
\par\hspace*{3em}Diese hatten einen Rechnungsfehler enthalten, den er später verbesserte, .\ .\ .«}\endgroup.

Zur Erklärung möge zunächst der Umstand herangezogen werden, dass
\textsc{Gauss} \textls[120]{ungewöhnlich rasch rechnete}. Dies erhellt\begingroup\GPbothways{orig-475}\footnote{Vergl. \textsc{Galle}, a. a. O., S.~9.}\endgroup{} am besten aus seinem
\textit{Journal über die Rechnungen an den Pallasstörungen} (Werke VII, S.~605 ff.). Die
ersten Elemente der Vesta erhielt er, nach der Entdeckung dieses Planeten,
durch nur 10stündige Arbeit (Werke VI, S.~288).

Ein weiterer Grund ist seine Überhäufung mit Berufsgeschäften und der
Umstand, dass er die Untersuchungen so gross anlegte, dass sie die Leistungsfähigkeit eines Einzelnen, selbst eines \textsc{Gauss}, bei weitem überstiegen. In den
\Xleaf{orig}{en}{621}{VI 66}\ArithmeticHead{66}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}\nobreak{}weiter unten, im Anhang wiedergegebenen Auszügen aus seinem Briefwechsel
finden wir charakteristische Belege dazu\begingroup\GPbothways{orig-476}\footnote{Briefe \textsc{Bessel} an \textsc{Gauss} vom 8. u. 19. September 1805 und \textsc{Gauss} an \textsc{Bessel} vom 7. Oktober 1805,
\textit{Briefwechsel Gauss-Bessel}, 1880, S.~17—21.}\endgroup.

Neben diesen bisher besprochenen Fehlern fällt eine Eigentümlichkeit
auf, die man bei einem theoretisch und praktisch so überragenden Manne,
der noch dazu mit Arbeit überhäuft ist, für unmöglich halten sollte.

Er rechnet nämlich mit überflüssigen Dezimalen. Insbesondere gibt er
bei kleinen Zahlen im Logarithmus ebenso viele Stellen hinter dem Komma
an wie bei grossen Zahlen, wobei dann allerdings die Fehler in den letzten
Dezimalen nichts ausmachen. Freilich sind hier die Dezimalen nicht immer
bloss in den letzten, sondern auch manchmal in den wichtigen vorderen Stellen
falsch.

Die Werte für die Pallasstörungen (Werke VII, S.~543 und sonst\begingroup\GPbothways{orig-477}\footnote{Vergl. die Briefe von \textsc{Nicolai} an \textsc{Gauss}, Werke VII, S.~579—586.}\endgroup) hat
\textsc{Gauss} bis zum Betrage von $0\MSecondsComma1$ berücksichtigt und auf $0\MSecondsComma01$ angegeben. Diese
Genauigkeit ist auch illusorisch, weil die nicht berücksichtigten Störungen
höherer Ordnung wohl bis an die Bogenminute heranreichen können.

Die \textit{Tabulae novae motus parabolici} (Werke VII, S.~357 ff.\begingroup\GPbothways{orig-478}\footnote{Vergl. die Bemerkungen von \textsc{Brendel} ebenda, S.~374.}\endgroup) hat \textsc{Gauss} auf
5 Dezimalstellen der Bogensekunde berechnet, obwohl 3 genügt hätten, damit
die Interpolation auf 2 Dezimalstellen richtig wird. Hierbei ist allerdings zu
berücksichtigen, dass, wenn die 3. Dezimale eine 5 ist, zur Entscheidung für
die Abrundung eine weitere Rechnung nötig sein kann. Überhaupt aber
hätte es genügt, die Tafel auf ganze Bogensekunden zu geben.

Auffallend ist auch, dass \textsc{Gauss} die genannte Tafel, ebenso wie eine Reihe
anderer Tafeln, in verhältnismässig weitem Intervall berechnet hat, so dass
dann die Interpolation eigentlich die Hauptarbeit ist. Die eben besprochene
Tafel (Werke VII, S.~357) hat er im Intervall des Arguments von 200 berechnet
und wollte sie bis auf $\relax{}^{1}\!/\!_{1000}$\begingroup\GPbothways{orig-479}\footnote{Vergl. die Bemerkungen a. a. O.}\endgroup{} abdrucken. Welch fürchterliche Interpolation!

In seinen geodätischen Arbeiten sind ähnliche Beobachtungen gemacht
worden. \textsc{Frischauf} äussert sich in einem Briefe an \textsc{Brendel} folgendermassen:
[\textit{Briefauszug ausgelassen, VI, S.~66--67.}]
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{622}{VI 67}\ArithmeticHead{67}{R}{XI. SCHLUSSBETRACHTUNG.}
\setcounter{footnote}{0}
\noindent[\textit{Nachweise zum ausgelassenen Briefauszug, VI, S.~67.}]\begingroup\GPbothways{orig-480}\footnote{Werke IV, S.~330, Ostw. Klass. 177, S.~67.}\endgroup\,\begingroup\GPbothways{orig-481}\footnote{Werke IV, S.~272, Ostw. Klass. 177, S.~15.}\endgroup\par

In den \textit{Elementen der Theorie des Erdmagnetismus} (Werke V, S.~150 ff.)
äussert sich\begingroup\GPbothways{orig-482}\footnote{Vergl. \textsc{Galle}, a. a. O., S.~13.}\endgroup{} \textsc{Gauss} zu der gerade bei dieser Arbeit angewandten übertriebenen
Schärfe: »Für jeden Rechnungskundigen ist die Bemerkung überflüssig, dass
diese Bruchteile an sich keinen Wert haben, da wir noch weit davon entfernt
sind, nur die ganzen Einer mit Zuverlässigkeit ausmitteln zu können: allein
es ist von Wichtigkeit, dass die Beobachtungen mit einem und demselben
bestimmten System von Elementen scharf verglichen werden, und da war kein
Grund vorhanden, an dem, was die Rechnung ergeben hatte, etwas zu verändern, weil durch Weglassung der Dezimalbrüche für die Bequemlichkeit
der Vergleichsrechnungen garnichts gewonnen sein würde.«

Es ist klar, dass durch solche Umständlichkeit seine ohnehin knapp bemessene Zeit noch mehr in Anspruch genommen wurde, wenn er dies auch
gelegentlich bestreitet\begingroup\GPbothways{orig-483}\footnote{Er behauptet, bei seiner Art, zu rechnen, mache es wenig aus, eine Reihe von Stellen mehr auszuführen. Er spielt dabei vermutlich auf seine Divisionsmethode an, die wir oben S.~9 f. auseinandergesetzt
haben.}\endgroup.

Wir haben noch\begingroup\GPbothways{orig-484}\footnote{Vergl. A. \textsc{Galle}, a. a. O., S.~4, 7.}\endgroup{} der Hülfen zu gedenken, die ihm bei seiner umfangreichen Rechenarbeit zu teil geworden sind. Bei den Störungsrechnungen (zu
Störungstafeln der Pallas hielt \textsc{Gauss} 6 bis 8 Rechner für nötig) und bei den
Hülfstafeln zur Berechnung der magnetischen Kräfte hat er die Mitarbeit
verschiedener Astronomen (\textsc{Westphal}, \textsc{Encke}, \textsc{Nicolai}, \textsc{Goldschmidt}) in Anspruch genommen\begingroup\GPbothways{orig-485}\footnote{Vergl. Werke VII, S.~602 und V, S.~152, 177.}\endgroup. Auch die Hülfe, die \textsc{Bessel}\begingroup\GPbothways{orig-486}\footnote{Vergl. die Briefe vom 21. und 29. Dezember 1804, \textit{Briefwechsel Gauss-Bessel}, 1880, S.~1—3.}\endgroup{} durch Berechnung von
Sonnenörtern und der Koeffizienten in der Entwickelung des reziproken Wertes
der Entfernung zweier Himmelskörper lieh, kann hier erwähnt werden.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{623}{VI 68}\ArithmeticHead{68}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Wie \textsc{Gauss} sich zu dem Gebrauch \textls[120]{mechanischer} Hilfsmittel gestellt
haben würde, lässt sich aus dem wohlwollenden Zeugnis, das er dem Erfinder
des Modells einer Rechenmaschine, Professor \textsc{Schiereck}, ausgestellt hat (Werke
X, 1, S.~6), nicht mit Deutlichkeit entnehmen.

Als ihm die Hülfe des Rechenkünstlers \textsc{Dase} angeboten wurde, lehnte
er entschieden ab: er könne sich bei den vielen und grossen Rechnungen,
die er in seinem Leben ausgeführt habe, kaum eines Falles erinnern, wo die
Hülfe von jemand, der bloss mechanische Rechnungsfertigkeit gehabt hätte,
ihm von irgend einem Nutzen hätte sein können. Auf weiteres Drängen hin
verwies er \textsc{Dase} auf ein Gebiet, wo ausdauernde rechnerische Betätigung noch
eine bemerkenswerte Lücke ausfüllen konnte, nämlich die damals noch nicht
geleistete Feststellung der Primzahlen in der \textls[120]{7., 8. und 9. Million}\begingroup\GPbothways{orig-487}\footnote{Vergl. die Werke XII, S.~39—48 abgedruckten Briefe sowie den weiter unten im Anhang [4.]
wiedergegebenen Brief von \textsc{Gauss} an \textsc{Encke}.}\endgroup.

Auch an den \textls[120]{graphischen Methoden} ist er nicht achtlos vorbeigegangen. In einem Brief an \textsc{Gerling}, vom 29. Mai 1851, erwähnt er bei
der Beurteilung des bei ihm als Assistenten eingetretenen \textsc{Klinkerfues} eine
elegante graphische Konstruktion der Lösung der Hauptgleichung bei der Berechnung einer Planetenbahn, die die Form hat
\[
a\mathord{.}\sin^4 z=\sin(z+b).
\]

Zusammenfassend können wir sagen, dass \textsc{Gauss} vermutlich, überhaupt
durch Arbeiten als beobachtender Astronom und als messender Geodät, Arbeiten, die ihm leider nicht von geschulten Hilfskräften abgenommen wurden,
verhindert war, seine gross angelegten Rechnungen mit der nötigen Ruhe
durchzuführen und zu prüfen. \textsc{Gauss} klagt auch öfter darüber, und noch
mehr über den Umstand, dass ihm diese Dinge, sowie auch seine Lehrtätigkeit die beste Zeit und Stimmung zu zusammenhängenden Arbeiten rauben\begingroup\GPbothways{orig-488}\footnote{\textsc{Gauss} an \textsc{Olbers}, 13. Februar 1821, Auszug im Anhang [5.].}\endgroup.
— Denn gerade in dem Gebiet, in dem er durch seine \textit{Disquisitiones arithmeticae} neue Bahnen eröffnet hat, trug er sich mit gewaltigen Plänen, über
die er in seinem Briefwechsel hie und da Andeutungen machte. So äusserte
er\begingroup\GPbothways{orig-489}\footnote{Siehe Werke X, 1, S.~75.}\endgroup{} gelegentlich der Aufforderung von \textsc{Olbers}, sich an die Lösung des grossen
\textsc{Fermat}schen Problems zu machen, er hoffe, eine Theorie zu entwickeln, aus
\Xleaf{orig}{en}{624}{VI 69}\ArithmeticHead{69}{R}{XI. SCHLUSSBETRACHTUNG.}
\setcounter{footnote}{0}\nobreak{}der der \textsc{Fermat}sche Satz als ein höchst unwesentliches Korollar hervorgehen
würde. Aber, wie er selbst in dem erwähnten Briefe an \textsc{Olbers} (Anhang [5.])
ahnungsvoll prophezeit, so ist es gekommen: Manche seiner zahlentheoretischen
Arbeiten sind für uns verloren, und damit ist uns auch die Möglichkeit genommen, zu untersuchen, inwieweit ihre Ergebnisse seine Methoden beim Zahlenrechnen beeinflusst haben.

Nach dem bisher Dargestellten dürfen wir, um noch einmal kurz zusammenzufassen, folgenden Entwickelungsgang des Zahlenrechners \textsc{Gauss} vermuten:

In früher Jugend das Spiel mit dem arithmetisch-geometrischen Mittel,
sowie die Versuche, das Verteilungsgesetz der Primzahlen zu ermitteln. Erfolg: Bedeutende Fertigkeit im Addieren\begingroup\GPbothways{orig-490}\footnote{Er kann nach seiner eigenen Aussage (Brief an \textsc{Olbers} vom 7. Januar 1815, zitiert bei \textsc{Galle},
a. a. O. S.~12) mit der Summe zweier gegebener Zahlen, ohne diese Summe selbst vor sich zu haben, sogleich in eine Tafel eingehen. Ein einfaches Beispiel haben wir auf S.~14, in der Fussnote angegeben.}\endgroup, Multiplizieren, Wurzelziehen, Zerlegen grosser Zahlen in Summen von Quadraten und damit auch in Primfaktoren.

Dann folgt die Verwertung der gewonnenen Gewandtheit zur Aufstellung
von Tabellen: Quadratzahlen, Dezimalbruchtabelle, Logarithmen, Anfänge der
Cyklotechnie u. a. m. Erfolg: Noch viel mehr gesteigerte Fertigkeit im Zahlenrechnen, in der Auswertung unendlicher Reihen (Wurzeln, Logarithmen u. a. m.),
Faktorenzerlegung grosser Zahlen, bezw. deren Erkennung als Primzahl; eine
Fülle von zahlentheoretischen Eigenschaften, die Grundlage der \textit{Disquisitiones}.

Die unvergleichliche Fülle von Anregungen, die ihm seit 1795 das Studium
von \textsc{Lagrange}, \textsc{Legendre} und vor allem von \textsc{Euler} bietet, erhöht seine zahlentheoretische Einsicht und seine Rechenfertigkeit in gleicher Weise.

Die hoch gesteigerte Fertigkeit im numerischen Rechnen wird nun auf
die empirische Ermittelung von mathematischen Gesetzen auf den verschiedensten Gebieten mit wunderbarem Erfolg angewandt, daneben aber auch auf
die Praxis als Astronom, Physiker, Geodät.

Die induktiv gefundenen rein mathematischen Ergebnisse werden in harter
Arbeit bewiesen, aber zu dieser Arbeit gehört Zeit, die ihm nach der Übernahme der allzuviel Zeit absorbierenden Ämter nur in beschränktem Masse
zur Verfügung steht.
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{625}{VI 70}\ArithmeticHead{70}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Die Spuren des Gewaltigen im Reiche der Zahlen verlieren sich darum
von hier an immer mehr, und es wird schwer halten, sie weiter zu verfolgen.
Soviel aber darf sicher behauptet werden: Die Wechselwirkung, die seine
Jugendentwickelung bereits kennzeichnet (Beobachtungen beim Zahlenrechnen,
Erforschung der Gründe für die beobachteten Erscheinungen, Gewinnung
zahlentheoretischer Sätze, Anwendung dieser Sätze zur Vereinfachung des Zahlenrechnens, darauf gestützt wieder neue Beobachtungen u. s. f.), bestand auch
weiter bis in sein hohes Alter\begingroup\GPbothways{orig-491}\footnote{Dass \textsc{Gauss} auch noch im hohen Alter die Rechenfreudigkeit besass, die schon den Knaben und
Jüngling auszeichnete, erkennen wir aus einem erst vor kurzem aufgefundenen Stück aus seinem Nachlass
(Werke XII, S.~10). \textsc{Gauss} hatte sich 1852 gelegentlich einmal mit einem Rätsel beschäftigt, dessen Lösung
zu einer Gleichung 5. Grades führte; doch waren nur die positiven ganzzahligen Lösungen brauchbar. Zwei
Lösungen waren leicht erkennbar, und nach Beseitigung der entsprechenden Wurzelfaktoren blieb die folgende kubische Gleichung
\[
x^3+180x^2+366x+182=0.
\]
\noindent Obwohl diese Gleichung augenscheinlich keine positiven Wurzeln mehr haben kann, hat sie \textsc{Gauss} dennoch — und zwar auf ungemein geschickte Art — gelöst und die Wurzeln auf 7 Dezimalstellen bestimmt.}\endgroup; nicht nur der Beruf, sondern auch die angeborene Neigung haben ihn stets wieder zum reinen Zahlenrechnen zurückgeführt, von dem er einst ausgegangen war, und dem er so viele seiner schönsten
Entdeckungen verdankte. So hat er immer wieder den Boden berührt und
durch diese Berührung immer wieder neue Kräfte gewonnen.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{orig}{en}{625b}{VI 70b}
\ArithmeticHead{70}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s13}\hypertarget{orig-letters}{}\zlabel{orig-letters}\textls[120]{Anhang.}\end{center}\nopagebreak[4]
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s14}[1.]\\[3pt]
\textsc{Bessel} an \textsc{Gauss}. Bremen, 8. Sept. 1805.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . »Ich habe schon einen kleinen Anfang bei den Rechnungen gemacht.
Die Logarithmen der Brüche, die Sie mir mitteilen, sind einige Mal fehlerhaft:
\[
\begin{array}{rclcl}
\log\dfrac{1}{528}&\text{muss sein}&7{,}2773661&\text{statt}&7{,}3151546\\[5pt]
\log\dfrac{121}{120}&\text{muss sein}&0{,}0036041&\text{statt}&0{,}0036042\\[5pt]
\log\dfrac{49}{48}&\text{muss sein}&0{,}0089548&\text{statt}&0{,}0089549\\[5pt]
\log\dfrac{9}{8}&\text{muss sein}&0{,}0511525&\text{statt}&0{,}0511225.
\end{array}
\]
\par
\Needspace{3\baselineskip}\Xleaf{orig}{en}{626}{VI 71}\ArithmeticHead{71}{R}{ANHANG.}
\noindent\hspace*{\parindent}Der letzte Logarithmus ist nur verschrieben; das mir mitgeteilte Exempel
enthält ihn schon richtig. Ich zeige Ihnen diese Differenzen an, weil sie auf
die Rechnungen, die Sie sich selbst vorbehalten, vielleicht Einfluss haben
könnten; augenscheinlich haben Sie statt $\log 528$ $\log 484$ angenommen.« . . .
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s15}[2.]\\[3pt]
\textsc{Bessel} an \textsc{Gauss}. Bremen, 19. September 1805.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Einliegend erhalten Sie, mein hochgeschätztester Freund, eine Tafel, die
die Koeffizienten enthält, deren Berechnung Sie mir übertrugen. Ich füge
nur die Bemerkung hinzu, dass die zweite Columne ganz nach Ihrer Rechnung
beibehalten wurde, und dass die rot geschriebenen Zahlen nach der meinigen
angesetzt sind; nur einmal (bei $30^0\,12'$) nahm ich das Mittel aus Ihrer und
meiner Rechnung, denn nur da zeigte sich ein Unterschied in der letzten
Dezimalstelle von 2 oder fast $2\frac{1}{2}$; wenn es Ihnen auf eine oder zwei Einheiten
der letzten Ziffer ankommt, so schlage ich Ihnen die Revision Ihrer
Rechnung für diesen Wert von $W$ vor. Ich halte übrigens die Koeffizienten
für richtig, welches jedoch nur in so fern wahr sein kann, in so fern man
die Anhäufung kleiner Fehler in den Logarithmen von $\frac{1}{1+f^2}$ oder $2\log\cos W$,
welche sich auf die höheren Koeffizienten äussern muss, vernachlässigt. Wenn
Sie, verehrungswürdiger Freund, nun einmal wieder eine Rechnung auszuführen
haben, der Sie gern überhoben wären, so sprechen Sie nur immer
damit bei mir vor; für die kleine Mühe finde ich reichlichen Ersatz in dem
Gedanken, für Sie zu arbeiten, und dann auch in dem Briefe, den Sie mir
dabei schreiben werden, wäre er auch nur halb so lehrreich als der letzte. . . .

[Eine Anlage enthält die Tafel der Koeffizienten zur Entwickelung von
$(a^2+a'^2-2aa'\cos\varphi)^{-\frac{1}{2}}$ in eine unendliche Reihe.]
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s16}[3.]\\[3pt]
\textsc{Gauss} an \textsc{Bessel}. Braunschweig, den 7. Oktober 1805.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Ich bin Ihnen, mein teuerer Freund, noch den allerverbindlichsten Dank
schuldig für die gütige Übernehmung der beschwerlichen Rechnung. Ich würde
\Xleaf{orig}{en}{627}{VI 72}\ArithmeticHead{72}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}\nobreak{}Ihnen diesen schon weit früher dargebracht haben, wenn nicht eine jetzt vorgehende
Veränderung meiner häuslichen Lage\begingroup[\GPmarkat{orig-492}{\footnotemark}]\GaussNewcommand{\thefootnote}{[\arabic{footnote})}\begingroup\GPplainnote{orig-492}\footnotetext{Am 9. Oktober 1805 fand \textsc{Gauss}’ Vermählung mit \textsc{Johanna Osthoff} statt.]}\endgroup\endgroup\ mich in so mancherlei Zerstreuungen
verwickelt hätte, dass ich an das Ordnen verschiedener Bemerkungen,
womit ich meinen Dank gern begleiten wollte, nicht habe denken können.
Auch jetzt kann ich dies noch nicht; um aber doch nicht gar zu lange zu
schweigen, will ich mit Vorbehalt einer künftigen ausführlicheren Unterhaltung,
namentlich über die Art, wie ich die beiden ersten Koeffizienten berechne,
nur ein Paar Anmerkungen hinzusetzen.

Zuerst danke ich Ihnen verbindlichst dafür, dass Sie mich auf die fehlerhaften
Logarithmen aufmerksam gemacht haben. Bei $\log\frac{1}{528}$ war wirklich
ein Versehen begangen, das wahrscheinlich mir einige unnütze Arbeit verursacht
hätte, wenn ich nicht glücklicherweise bei Empfang Ihrer Warnung
mit jener Rechnung noch keinen Anfang gemacht hätte. Bei $\frac{121}{120}$ und $\frac{49}{48}$
wird aber der Unterschied wohl nur daher rühren, dass ich diese Logarithmen
aus grösseren Tafeln genommen habe (gewiss kann ich’s nicht sagen, weil in
diesem Augenblicke der \textit{Thesaurus} von \textsc{Vega} noch eingepackt liegt), dieser
Unterschied ist übrigens von gar keiner Bedeutung. Ebenso würde auch der
Unterschied bei $30^0\,12'$, wo ich in meiner wieder nachgesehenen Rechnung
keinen Fehler finde, gleich um eine Einheit kleiner werden, wenn der doppelte
Logarithmus des Cosinus aus grösseren Tafeln abgeleitet wäre.

Ich bin übrigens in meinem Anteile an der Arbeit nun auch so weit
gekommen, dass ich sowohl die Rechnung für $\log B'',\,B'''$ etc. für die übrigen
Werte von $W$ ganz vollendet habe, als auch schon das ganze Interpolationsgeschäft
für $\log B^0,\,B',\,B''$ und $B'''$. Bei dieser freilich auch beschwerlichen
Arbeit kann ich indess um so weniger von fremder Hilfe Gebrauch machen,
da nicht viel mehr dabei zu tun ist, als das blosse Schreiben. Ich bediene
mich dabei der Formel
\[
\varphi(x)=\frac{9}{16}\{\varphi(x+\Delta)+\varphi(x-\Delta\}
-\frac{1}{16}\{\varphi(x+3\Delta)+\varphi(x-3\Delta)\}
\]
\noindent der ich folgende Form gebe, die ohne weitere Erklärung verständlich sein
wird:
\par
\Needspace{8\baselineskip}\Xleaf{orig}{en}{628}{VI 73}\ArithmeticHead{73}{R}{ANHANG.}
\begin{center}
\begin{tabular}{c@{\qquad}l}
zu interpolierende Reihe&\\
$*$&\\
$a$&\\
$*$&$b+c=A$\\
$b$&\\
$*$&$a+d=A\mp B$\\
$c$&\\
$*$&Glied zwischen $b$ und $c=\dfrac{A\pm\frac{1}{8}B}{2}$\\
$d$&\\
$*$&\\
etc.&
\end{tabular}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Hierbei werden nur die vierten Differenzen vernachlässigt, welches hier
völlig erlaubt ist.

Bei diesem Interpolationsgeschäfte müssen dann auch etwaige Fehler,
wenn sie anders mehr als ein Paar Einheiten betragen, sich von selbst zeigen.
Auf diese Art fand ich, dass bei Ihrer Rechnung für $22^0\,12'$ ein Versehen
vorgefallen sein müsse, und indem ich für diesen Winkel die Rechnung selbst
wiederholte, erhielt ich die Logarithmen von $B'''$ an um 21 Unitäten grösser.
Gelegentlich sehen Sie wohl Ihre Rechnung dafür einmal nach. . . .
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s17}[4.]\\[3pt]
\textsc{Gauss} an \textsc{Encke}. Göttingen, den 11. März 1851.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . Der junge \textsc{Dase}, dessen ich in dem andern Brief erwähne, war im
vorigen Herbst hier, hat aber meiner Erwartung keineswegs entsprochen. Seine
Fertigkeit des schnellen Zählens, z. B. von Linsen u. dgl. ist ein sehr merkwürdiges
Talent, aber in keiner seiner das Rechnen betreffenden Leistungen
finde ich etwas wunderbar. Sein Bravourstück, das Multiplizieren zweier vielzifferiger
Zahlen \textls[120]{im Kopfe} ist gar nicht wunderbar, weil es in der Tat gar
\textls[120]{kein Rechnen im Kopfe ist}. Er muss notwendig fortwährend die beiden
Faktoren vor sich stehen haben. Allerdings wenn man hört, er multipliziere
eine 100ziffrige Zahl mit einer eben so langen andern \textls[120]{im Kopfe} (in $8^{\mathrm h}\,45'$
in München, wie er jedem erzählt) und meint, er habe sämtliche Operationen
bloss in seiner Phantasie vor sich, ohne die Faktoren länger als ein paar
\Xleaf{orig}{en}{629}{VI 74}\ArithmeticHead{74}{L}{PHILIPP MAENNCHEN, GAUSS ALS ZAHLENRECHNER.}
\setcounter{footnote}{0}\nobreak{}Sekunden gesehen zu haben, so erscheint dies miraculös. Aber die Sache ist
ja gar nicht so. Da die Faktoren ihm fortwährend vor Augen stehen, z. B.
\[
\begin{array}{ccccccccc}
. & . & . & . & . & . & c & b & a\\
. & . & . & . & . & . & \gamma & \beta & \alpha
\end{array}
\]
\noindent so rechnet er $a\alpha$, schreibt die letzte Ziffer hin und addiert die erste mit $a\beta$
und $b\alpha$ zusammen, schreibt von der Summe wieder nur die letzte Ziffer hin
und addiert die erste successive mit $a\gamma,\,b\beta,\,c\alpha$ zusammen u. s. w.\begingroup[\GPmarkat{orig-493}{\footnotemark}]\GaussNewcommand{\thefootnote}{[\arabic{footnote})}\begingroup\GPplainnote{orig-493}\footnotetext{Man erkennt hier, dass \textsc{Gauss} auch die sogenannte symmetrische Multiplikation bekannt und
geläufig war. Den \textls[120]{praktischen} Wert dieses Verfahrens scheint er nicht hoch eingeschätzt zu haben.]}\endgroup\endgroup. Man
braucht also jedesmal nur sehr wenige Ziffern auf ganz kurze Zeit im Gedächtnis
zu behalten und jedes Kind, welches das Einmaleins kann, lernt es
bald ebenso gut, wenn auch nicht ebenso schnell ausführen. Seine Rechenfertigkeit
beschränkt sich auf die mechanische Ausübung der vier Spezies. Bei
einer (an sich ganz leichten) Aufgabe, wo wiederholt Rechnung mit anderweitiger
Überlegung abwechselt, wird er leicht konfus und gibt wohl ganz
unrichtige Resultate.

Übrigens dies Urteil nur unter uns. Ich fürchte, dass die vielen ungeschickten
Lobhudler in seinem Album ihm nur einen schlechten Dienst geleistet
haben, indem sie ihm eine ganz törichte Meinung von der Bedeutung
seiner Fertigkeiten beigebracht und befestigt haben. . . .
\Needspace{7\baselineskip}\begin{center}\Xplace{orig-VI-s18}[5.]\\[3pt]
\textsc{Gauss} an \textsc{Olbers}. 13. Februar 1821.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . Aber auch nachher habe ich mich nur auf die Kometenbeobachtungen
und die Durchgänge von ein paar Sternen beschränkt, indem ich die
zufällige Unterbrechung einer meiner Vorlesungen benutzt habe, wieder eine
theoretische Arbeit vorzunehmen, die ich schon 1818 angefangen, aber bei
meiner zerstückelten Zeit und so mannigfaltigen zum Teil widerwärtigen und
nicht immer die zu \textls[120]{solchen} Arbeiten nötige freie Heiterkeit des Geistes
lassenden Beschäftigungen oft auf lange Zeit wieder weggelegt hatte. Es ist
die neue Begründung der sogenannten Methode der kleinsten Quadrate oder
vielmehr eine ziemlich ausgedehnte allgemeinere Untersuchung, wovon diese
\Xleaf{orig}{en}{630}{VI 75}\ArithmeticHead{75}{R}{ANHANG.}\nobreak{}nur Ein Teil ist. Jetzt ist die erste Hälfte ganz vollendet, die ich in kurzem
der Sozietät zu übergeben denke; die zweite, welche auch bis auf einiges
noch zu überarbeitende fertig ist, wird vermutlich auch noch vor Ostern mitgedruckt
werden können. Sie werden manche artige Sachen darin finden.
Mit Betrübnis fühle ich, wie wenig ich in meiner Lage mit \textls[120]{allen} ihren Missverhältnissen
von dem leisten kann, was ich vielleicht unter glücklicheren Umständen
hätte leisten können, und dass wohl selbst der grössere Teil meiner
früheren Lukubrationen mit mir untergehen wird. — Verzeihen Sie, teuerster
\textsc{Olbers}, den Ausdruck eines Gefühls, welches gerade jetzt beim Empfang
eines mit jugendlichem Feuer geschriebenen Briefes von einem 18jährigen
Florentiner, namens \textsc{Libri}, der mir eine kleine vielversprechende Abhandlung
über höhere Arithmetik zuschickte, wieder recht lebendig bei mir geworden
ist. . . .
\begin{center}\rule{.24\linewidth}{.35pt}\end{center}
\par\endgroup

\par\bigskip\Needspace{32\baselineskip}\begingroup\NoSourceHead\Xleaf{orig}{en}{631}{VI 76}

\begin{center}\bfseries Inhaltsübersicht.\end{center}
\small
\noindent\hfill Seite.\par
\Xhist{orig-VI-s1}{}{Einleitendes}{3}
\Xhist{orig-VI-s2}{I.}{Stufe der Empirie}{4}
\Xhist{orig-VI-s3}{II.}{Das \textsc{Gauss}sche Divisionsverfahren}{9}
\Xhist{orig-VI-s4}{III.}{Übung des Divisionsverfahrens an Kettenbrüchen}{13}
\Xhist{orig-VI-s5}{IV.}{Rechnungen mit Logarithmen}{20}
\Xhist{orig-VI-s6}{V.}{Berechnung von reziproken Werten}{24}
\Xhist{orig-VI-s7}{VI.}{\textsc{Gauss}’ Methoden, die Faktoren grosser Zahlen zu finden}{27}
\Xhist{orig-VI-s8}{VII.}{Die Tafel des quadratischen Charakters der Primzahlen}{32}
\Xhist{orig-VI-s9}{VIII.}{Zur Cyklotechnie}{36}
\Xhist{orig-VI-s10}{IX.}{Wie \textsc{Gauss} die Zahlen individualisierte}{46}
\Xhist{orig-VI-s11}{X.}{Chronologische Arbeiten}{49}
\Xhist{orig-VI-s12}{XI.}{Schlussbetrachtung}{63}
\Xhist{orig-VI-s13}{}{Anhang}{70}
\Xhist{orig-VI-s14}{1.}{\textsc{Bessel} an \textsc{Gauss}, 1805, Sept. 8}{70}
\Xhist{orig-VI-s15}{2.}{\textsc{Bessel} an \textsc{Gauss}, 1808, Sept. 19}{71}
\Xhist{orig-VI-s16}{3.}{\textsc{Gauss} an \textsc{Bessel}, 1805, Okt. 7}{71}
\Xhist{orig-VI-s17}{4.}{\textsc{Gauss} an \textsc{Encke}, 1851, März 11}{73}
\Xhist{orig-VI-s18}{5.}{\textsc{Gauss} an \textsc{Olbers}, 1821, Febr. 13}{74}
\par\smallskip \endgroup

\par\smallskip \begingroup\NoSourceHead\Needspace{3\baselineskip}\Xleaf{orig}{en}{633}{s633}
\par\noindent[\textit{Verlagsverzeichnis von Julius Springer ausgelassen, Digitalisatblatt~633.}]\par
\par\endgroup

\par\medskip\Needspace{3\baselineskip}\NoSourceHead\noindent[\textit{Die Abhandlung von Harald Geppert in der Fassung von 1933 ist hier ausgelassen.}]\par

\par\medskip\Needspace{3\baselineskip}
\NoSourceHead\par\noindent[\textit{Die von M.~Brendel und L.~Schlesinger unterzeichneten Schlussbemerkungen der Herausgeber aus der Lieferung von 1933 sind hier ausgelassen.}]\par

\clearpage\NoSourceHead
\pdfbookmark[0]{Zur digitalen Ausgabe}{orig-notice}\hypertarget{orig-notice}{}\zlabel{orig-notice}\begin{center}\large Zur digitalen Ausgabe\end{center}
Diese Ausgabe enthält Paul Bachmanns \textit{Über Gauss’ zahlentheoretische Arbeiten} mit dem Anhang von M.\,A. Stern und den Bemerkungen von Bachmann und L. Schlesinger, Paul Stäckels \textit{Gauss als Geometer} mit Schlesingers Schlussbemerkung, Oskar Bolzas \textit{Gauss und die Variationsrechnung} und Philipp Maennchens \textit{Gauss als Zahlenrechner} mit den Briefauszügen im Anhang. Die Vorlage ist \textit{Carl Friedrich Gauss, Werke}, Band X, zweite Abteilung, herausgegeben von der Gesellschaft der Wissenschaften zu Göttingen. Die Verweise im Quelltext beziehen sich auf die Digitalisatblätter \SourceScope. Für Blatt 333 steht nur ein Anker im Quelltext. Die Verlagsverzeichnisse auf den Blättern 83, 457 und 633 sind ausgelassen. Bei den Blättern 457 und 633 steht ein Hinweis an ihrer Stelle. Kürzere Auslassungen sind bei Stäckel auf S.~12, 35, 48, 50 und 51 und bei Maennchen auf S.~66--67 gekennzeichnet. Die Abhandlungen von Ludwig Schlesinger, Alexander Ostrowski und Harald Geppert in der Fassung von 1933 und die abschliessenden Bemerkungen der Herausgeber sind ausgelassen. Ebenso fehlen das Vorblatt, der Gesamttitel mit dem Bildnis, die Umschläge zu den Abhandlungen 2 und 3 sowie 7, das Gesamtinhaltsverzeichnis und die Verlagsverzeichnisse auf den Blättern 329 und 701.

Die Titelnotizen verweisen auf die \textit{Materialien für eine wissenschaftliche Biographie von Gauss}. Bachmanns Abhandlung ist ein durchgesehener Abdruck aus Heft~I (1911), Stäckels Abhandlung ein Abdruck aus Heft~5 (1917). Maennchens Abhandlung ist eine Umarbeitung seines Aufsatzes \textit{Die Wechselwirkung zwischen Zahlenrechnen und Zahlentheorie bei C. F. Gauss} aus Heft~VII (1918). Heft~I haben F.~Klein und M.~Brendel gesammelt, die Hefte~5 und VII F.~Klein, M.~Brendel und L.~Schlesinger.

Text, Formeln und Figuren wurden von einer KI in bearbeitbares LaTeX transkribiert und gesetzt. Grundlage ist das \href{https://gdz.sub.uni-goettingen.de/id/PPN236019856}{Göttinger Digitalisat PPN236019856}; hinzugezogen wurde das \href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v10,2/pg00009.jpg}{Digitalisat der HKUST Library}. Die moderne Schrift und der neue Seitenumbruch bilden keine historische Typenidentität ab. Am Rand stehen die Nummer der Abhandlung und die Druckseite. Unten in der Mitte steht die Seitenzahl der PDF-Datei.

Die historische Schreibweise und die Formeln folgen der Vorlage. Das Zeichen in der Beschreibung von \(\varphi(m)\) auf Druckseite~9 der Abhandlung Bachmanns und in den beiden Ungleichungen auf Druckseite~24 wird mit zwei waagerechten Strichen über einem Kleinerzeichen wiedergegeben. Diese Ausgabe nimmt keine mathematischen oder sachlichen Berichtigungen des historischen Textes vor. Die Ausgangsausgabe verzeichnet für die Quellblätter 4 und 333 eine KI-Transkription durch Claude Opus~5.5 mit Aufwandsstufe xhigh (Message Batches API, 8.~Dezember 2026) und den Vergleich mit dem Göttinger Digitalisat und den Satz durch Claude Opus~5.5 mit Aufwandsstufe max (9.~Dezember 2026). Blatt~4 ist hier ausgelassen.

\clearpage
\endgroup
\clearpage
\markboth{}{}
\renewcommand{\EdPrefix}{en-}
\pdfbookmark[-1]{Part II. English translation}{en-edition}
\hypertarget{part-en}{}\zlabel{part-en}
\begingroup
\selectlanguage{english}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{0pt plus .3pt}
\setlength{\emergencystretch}{1.4em}
\widowpenalty=10000\clubpenalty=10000\displaywidowpenalty=10000
\pagestyle{fancy}\fancyhf{}\fancyfoot[C]{\thepage}
\GaussNewcommand{\headrulewidth}{0pt}\raggedbottom
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}\label{\EdPrefix native-#1}}
\GaussNewcommand{\NoSourceHead}{}
\fancyfoot[L]{\small\hyperlink{x2-guide}{Contents}}
\fancyfoot[R]{\small\hyperlink{x2-terms}{Glossary}}
\GaussNewcommand{\ArithmeticHead}[3]{}
\GaussNewcommand{\HistoricalFoot}[2]{}
\GaussNewcommand{\EqualAboveLess}{\mathrel{\vcenter{\hbox{\begin{tikzpicture}[x=1em,y=1ex,line width=.04em]
\draw(0,.95)--(.65,.95);\draw(0,.70)--(.65,.70);\draw(.65,.40)--(0,.04)--(.65,-.32);
\end{tikzpicture}}}}}
\GaussNewcommand{\thefootnote}{*)}
\GaussNewcommand{\SourceScope}{6, 8, 10--81, 330, 332--454, 457, 458, 460--552, 554, 556, 558--631, 633}
\GaussNewcommand{\SourceLeaf}[1]{\hypertarget{\EdPrefix native-#1}{}}


\clearpage\begingroup\NoSourceHead
\clearpage\Xleaf{en}{orig}{6}{s6}\NoSourceHead
\setlength{\fboxsep}{10pt}
\setlength{\fboxrule}{.4pt}
\noindent\fbox{\fbox{\begin{minipage}[t][.91\textheight][t]{\dimexpr\textwidth-4\fboxsep-4\fboxrule\relax}
\begin{center}
\vspace*{.62in}
{\Large CARL FRIEDRICH GAUSS}\\[.40in]
{\Huge WORKS}\\[.48in]
TENTH VOLUME, SECOND PART\\[.10in]
ESSAYS I AND V\\[.50in]
{\small PUBLISHED}\\[.32in]
{\small BY THE}\\[.30in]
SOCIETY OF SCIENCES\\[.30in]
{\small IN}\\[.30in]
{\Large\textls[120]{GÖTTINGEN}}
\vfill
{\small ON COMMISSION WITH B. G. TEUBNER IN LEIPZIG}\\[.12in]
1922.
\end{center}
\end{minipage}}}
\clearpage\endgroup

\clearpage\NoSourceHead\pdfbookmark[0]{ON GAUSS’S NUMBER-THEORETIC WORKS BY PAUL BACHMANN}{en-div-8-0}\hypertarget{en-div-8-0}{}\zlabel{en-div-8-0}\Xleaf{en}{orig}{8}{s8}
\begin{center}
\vspace*{2em}
{\Large ON\par}
\vspace{1em}
{\Large GAUSS’S NUMBER-THEORETIC WORKS\par}
\vspace{3em}
BY\par
\vspace{2em}
{\Large PAUL BACHMANN\par}
\end{center}
\vfill
\hrule\smallskip
\begin{center}\small
Revised reprint from Part I of \textit{Materialien für eine wissenschaftliche Biographie von Gauss}\par
collected by F. \textsc{Klein} and M. \textsc{Brendel}.\par
Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen. Mathem.-physik. Klasse. 1911.\par
Presented at the meeting of 29 July 1911.
\end{center}
\smallskip\hrule
\vspace{2em}
\HistoricalFoot{X\textsubscript{2}.}{1}
\clearpage

\clearpage\NoSourceHead\Xleaf{en}{orig}{10}{I 3}
\begin{center}\large\bfseries Introduction.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Anyone who undertakes to give an account of all that the mathematical sciences owe to \textsc{Gauss} must naturally give first place to his work in number theory. This is not so much because the Disquisitiones arithmeticae, his greatest work and his first in order of composition, though not of publication, are devoted to number theory, as because, in the garland of \textsc{Gauss}'s epoch-making scientific achievements, his discoveries in number theory were in fact the grandest and, in their effect on the further development of mathematics, the most significant. It is only from that monumental work of his youth that we date, in the stricter sense, the \textls[100]{science of higher arithmetic}.

In what follows we shall try to draw a systematic sketch of these results of \textsc{Gauss}'s in number theory, as concise as possible without leaving out anything essential. We shall begin by analyzing the principal parts of the D. A.\begingroup\GPbothways{en-1}\footnote{The following abbreviations are used:\par
 D. A. for Disquisitiones arithmeticae, A. R. for Analysis Residuorum, T. for \textsc{Gauss}'s diary, W. for \textsc{Gauss}'s Werke.}\endgroup{} and then show how the theories founded there developed and bore new fruit in \textsc{Gauss}'s later work. At the same time, we shall try, as far as possible, to satisfy the interest in how these works or particular theorems came about, taking \textsc{Gauss}'s own notes on the subject as our guide.
\HistoricalFoot{}{1*}
\par
\Needspace{8\baselineskip}
\Xleaf{en}{orig}{11}{I 4}\ArithmeticHead{4}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}
\begin{center}\large\bfseries I. The Disquisitiones arithmeticae.\end{center}\nopagebreak[4]
\Needspace{7\baselineskip}\begin{center}\textls[100]{a. The origin of the D. A. The Analysis Residuorum.}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 1.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The D. A. appeared in the summer of 1801. In the preface to his work, \textsc{Gauss} dates the beginning of his engagement with its subject to the beginning of 1795. This, to be sure, is not to be taken quite literally. Before then \textsc{Gauss} had already done a great deal of experimental calculation, chiefly on the divisibility of integers, in particular on the properties of primes, on the remainders left when powers of other numbers are divided by primes, and the like. \textsc{Gauss} himself mentions in a letter to \textsc{Encke} (W. II, p.~444) that already at fifteen (in 1792 or 1793), when he acquired \textsc{Lambert}'s supplements to the logarithm tables, he was investigating by calculation one of the knottiest problems of number theory, the frequency of the primes. According to this letter, \textsc{Gauss} began the table of this frequency printed in W. II, p.~435 soon afterward, though he did not finish calculating it until later. The table of the quadratic character of primes (W. II, p.~399) probably already dates from that time, and the table for converting common fractions into decimal fractions (W. II, p.~411) certainly does. Only part of each table is appended to the D. A., the former to art. 99 and the latter to art. 316. Of the latter \textsc{Gauss} says, loc. cit.: we shall publish it in full, or even carry it further, when the opportunity arises. It consists of two parts. In the manuscript among his posthumous papers the second bears the note: completed 11 October 1795. Now whether or not this second part is the further continuation he had planned, the table in any case dates from that year; but if it is, we may conclude that the corresponding part of the D. A. must have been written before that day. This view would be supported by another table entitled ``I. Exclusion of Certain Numbers in the Search for Factors'', found among the posthumous papers in a notebook bearing the inscription ``New Contributions to Mathematical Tables, Especially to \Xleaf{en}{orig}{12}{I 5}\ArithmeticHead{5}{R}{THE ORIGIN OF THE D. A. THE ANALYSIS RESIDUORUM.}\nobreak{}Facilitate Numerical Calculations'' and the date March 1795. It relates to the method in arts. 319–322 of the sixth section of the D. A. We may therefore take \textsc{Gauss} to have discovered the contents of those articles as early as 1795, so far as they do not presuppose the theory of quadratic forms. The ``Auxiliary Table for Solving the Indeterminate Equation \(A=fx^2+gy^2\) by the Method of Exclusion'' (W. II, p.~509), which already mentions the sixth section of the D. A., to which it relates, dates from a later time.

\par\bigskip\Needspace{5\baselineskip}
\Needspace{6\baselineskip}\begin{center}\bfseries 2.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Then as later, tables of numbers like those just mentioned gave \textsc{Gauss} numerical observations from which to discern arithmetical laws by induction. Indeed, in a letter to Court Councillor \textsc{Zimmermann} dated 12 March 1797\begingroup\GPbothways{en-2}\footnote{This letter is printed in W. X\textsubscript{1}, pp.~19–21.}\endgroup{} he calls them ``perhaps useful'' for ``making further discoveries in this field''. And so it happened, as \textsc{Gauss} recounts in the preface to the D. A., that early in 1795, while working on something else, he chanced on a remarkable arithmetical theorem (he means the theorem of art. 108 on the quadratic character of \(-1\)). It made him want to find the deeper reasons for it and to draw its proof from them, and from this \textsc{Gauss}'s theoretical investigations and results in this area quickly sprang. That same year (1795), in March to be precise (W. I, p.~476, note to art. 131), \textsc{Gauss} discovered by induction the famous fundamental theorem of quadratic residues. That fall he moved to Göttingen, and there, as early as 8 April 1796 (No. 2 T.), he found his first proof of the fundamental theorem. No doubt it was at Göttingen that \textsc{Gauss} soon became acquainted with the work of his predecessors \textsc{Euler}, \textsc{Lagrange}, and \textsc{Legendre}, previously unknown to him (see W. I, p.~6), as his citations in the D. A. attest. But by his own account in the preface to the D. A., he had already ``completed'' most of their first four sections before this. From this and from the dates \textsc{Gauss} gives in his \textit{diary} for the discoveries relating to those sections, almost all of which fall in \Xleaf{en}{orig}{13}{I 6}\ArithmeticHead{6}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}1796, we may assume that he already had the contents of the first four sections in 1796. The proof of the fundamental theorem just mentioned, with which he reached the high point of these parts of the D. A., falls in that year as well. But had he already written them down by then?

Among his posthumous papers is a manuscript entitled \textit{Analysis Residuorum}, which must be taken as an earlier version of the last sections of the D. A. It consists of three chapters, the 6th, 7th, and 8th. The last cannot have been written before September 1797, since, according to \textsc{Gauss}'s \textit{diary}, most of its theorems or proofs were found after 1796, as late as 9 September 1797. Yet in art. 367 of that chapter (W. II, p.~235) we read of the cubic equation for the three periods of \(\frac{\nu-1}{3}\) terms formed from \(\nu^{\mathrm{th}}\) roots of unity: which we showed how to determine a priori in Chapter VI. \textsc{Gauss} found this equation by induction on 1 October 1796 (No. 39 T.), but did not actually derive it until 20 July 1797 (No. 67 T.). Now since Chapter 6 of the A. R. breaks off precisely with an unfinished attempt to do this, and does not yet contain the equation itself, we may suppose that this chapter was written before the latter date. What else it contains on cyclotomy goes no further than 1796. Chapter 7, moreover, bears the date ``January 1796'' next to a drawing in the margin unrelated to the text. It contains essentially just what makes up the sixth section of the D. A. up to the point where the theory of quadratic forms comes into play, so, from what has been said about the corresponding tables, one would be inclined to suppose that it was written down by 1796 at the latest. The same would then hold for Chapter 6. But if the entry No. 68 T. had to be taken as referring to the difficulty mentioned in the Note to art. 251 (W. II, p.~209), which would then have been resolved only on 21 July 1797, Chapter 6 could not have been written before that day. The same would hold if the words \textsc{Lagrange}'s error, placed at the head of Chapter 7 in the manuscript, had to be taken as referring to the opinion of \textsc{Lagrange}'s that \textsc{Gauss} criticizes (W. II, p.~249). In any case, we should be right in dating the writing of the A. R. to 1796–1797.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{14}{I 7}\ArithmeticHead{7}{R}{THE GENESIS OF THE D. A. THE ANALYSIS RESIDUORUM.}
\noindent\hspace*{\parindent}The first four sections of the D. A. will have been written down before that, and for the most part before 1797. But they cannot have been given their final form in the D. A. before that year, since even into 1797 \textsc{Gauss}'s \textit{diary} still records proofs he had found for theorems in the first four sections. In fact, in his letter to Court Councillor \textsc{Zimmermann} of 12 March 1797\begingroup\GPbothways{en-3}\footnote{See W. X\textsubscript{1}, p.~19.}\endgroup{}, \textsc{Gauss} still speaks of his work as no more than a draft, and his letters to him of 20 November and 24 December 1797 show that he was only then preparing the first sheets of his work for the press\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-4}\footnote{Extracts from the latter two letters are printed in \textit{Karl Friedrich Gauss. Zwölf Kapitel aus seinem Leben} by L. \textsc{Hänselmann}. Leipzig 1878, pp.~34–37. The passages mentioned in the letter of 22 November (see loc. cit., p.~35)—may be added on p.~5 and another on p.~7—are in W. I, the first on p.~11, line 9 from the bottom, and the other on p.~13, lines 7–8.}\endgroup\endgroup. The fifth section can hardly have been begun before 22 June 1796 (according to No. 15 T.), but in the summer of 1798 it was already in its third version (letter from \textsc{Gauss} to \textsc{Bolyai} of 29 November 1798\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{en-5}\footnote{\textit{Briefwechsel zwischen C. F. Gauss und W. Bolyai}, edited by F. \textsc{Schmidt} and P. \textsc{Stäckel}. Leipzig 1899, p.~11.}\endgroup\endgroup). From this letter and the entries in \textsc{Gauss}'s \textit{diary} we can date the fourth version with certainty to the winter of 1798/9. \textsc{Gauss} writes, among other things, that with each successive revision he had managed to carry it through in a way that exceeded the boldest hopes he had entertained during the previous one, and that in a couple of days he would have completed for the fourth time what he had spent the whole previous summer working out for the third. This time his success was evidently due to the theory of ternary quadratic forms, which he began to study in those days (see Nos. 95 and 96 T.). The fourth revision of the fifth section must have been substantially its final form, although \textsc{Gauss} did not settle a very important point of that theory until February 1800 (No. 103 T.). The letter goes on: ``the sixth [section] is not very long; the seventh (which contains the theory of polygons) a little longer but essentially finished already, and only the last will occupy me for a considerable time yet, since it contains the hardest material''. This part was left out when the D. A. were published \Xleaf{en}{orig}{15}{I 8}\ArithmeticHead{8}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}because the work would have been too long—and certainly also because \textsc{Gauss} did not yet think the contents sufficiently mature.

The fragment published under the title Sectio octava in W. II, p.~510 must be a new version of the A. R. undertaken as a continuation of the D. A., and must be dated after their completion, since its article numbers follow directly on those of the D. A. \textsc{Gauss} put this version aside for the time being too, and did not take up his plan again until 1808, in the other fragment (W. II, p.~243). But amid his other investigations at the time, he soon dropped work on it again.

\par\bigskip\Needspace{6\baselineskip}
\Needspace{7\baselineskip}\begin{center}\textls[100]{b. Contents of Sections I–IV of the D. A.}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 3.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Let us turn now to the contents of the D. A. themselves. Their first four sections give the elements of present-day number theory, or, more precisely, of the part of it called multiplicative number theory, because it is based essentially on the expression of numbers as products of the simplest factors, the primes, and is concerned with dividing numbers by one another, with the properties of the remainders thus left, and the like. Here \textsc{Gauss} found that many important things he had worked out independently had already been noticed, or in some cases even proved, by earlier mathematicians such as \textsc{Fermat}, \textsc{Euler}, \textsc{Lagrange}, and \textsc{Legendre}. But he developed it all anew for us and set it out methodically as a coherent body of science.

The very introduction of the notion of congruence at the start of \textls[100]{the first section} was an achievement in its own right: the notion had already been used tacitly elsewhere, to be sure, but until then no one had formulated it or put it to systematic use. Two numbers \(a,\,b\) are called congruent modulo \(m\), in symbols
\[
a\equiv b\ (\mathrm{mod.}\ m),
\]
if they leave the same remainder on division by \(m\). And the sign chosen for this relation is an exceptionally happy one: it brings \Xleaf{en}{orig}{16}{I 9}\ArithmeticHead{9}{R}{CONTENTS OF SECTIONS I–IV OF THE D. A.}\nobreak{}into clear view the far-reaching analogy that soon emerges between congruences and equations. Thus the problem of solving an algebraic \textls[100]{equation} of the \(n^{\mathrm{th}}\) degree
\[
ax^n+a_1x^{n-1}+\cdots+a_n=0
\]
has its counterpart, if the coefficients are taken to be integers, in the problem of finding the roots of the \textls[100]{congruence}
\[
ax^n+a_1x^{n-1}+\cdots+a_n\equiv0\ (\mathrm{mod.}\ m),
\]
that is, the mutually incongruent integer values of \(x\) that satisfy it. \textls[100]{The second section} gives, along with fundamental theorems on the divisibility of numbers, the solution of this problem for congruences of the first degree, which in essence amounts to solving the indeterminate equation
\[
ax+by=c,
\]
a problem that \textsc{Euler} and \textsc{Lagrange} had already treated by different methods. While \textsc{Gauss} treats the analogous problem for several linear congruences in more than one unknown only in passing, he uses the solution to the problem of finding a number that leaves given remainders modulo several given moduli to derive anew the expression already found by \textsc{Euler}\begingroup\GPbothways{en-6}\footnote{Novi Comm. Acad. Petrop. \textbf{8} (1760/61) 1763, p.~74, Opera Omnia, Ser. I, vol. 2, p.~531.}\endgroup{} for the function \(\varphi(m)\), which denotes the number of numbers relatively prime to \(m\) that are \(\EqualAboveLess m\). The section closes with a proof, not substantially different from \textsc{Lagrange}'s\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-7}\footnote{Mémoires de l’Acad. Berlin (1768) 1770 \textbf{24}, p.~192, Oeuvres II, p.~667.}\endgroup\endgroup, that a congruence modulo a prime cannot have more roots than its degree.

Rather abruptly, that fundamental theorem of \textsc{Gauss}'s appears in art. 42: if a polynomial in \(x\) with integer coefficients can be factored into two polynomials with rational coefficients, these coefficients must also be integers. This theorem is the foundation of the arithmetic of polynomials, developed especially by \textsc{Kronecker}, and has proved fundamental in other branches as well, for example as the basis of one of the most important theorems on ideals of an algebraic number field. In \textsc{Gauss}'s \textit{diary} (No. 69) the discovery of this theorem is dated \HistoricalFoot{X\textsubscript{2}.}{2}\Xleaf{en}{orig}{17}{I 10}\ArithmeticHead{10}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}comparatively late, to 23 July 1797; it presumably grew out of his studies in the theory of higher congruences, which the eighth section treats, and was inserted here.

\par\bigskip\Needspace{5\baselineskip}
\Needspace{6\baselineskip}\begin{center}\bfseries 4.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Passing from congruences of the first degree to those of higher degree leads naturally to the theory of power residues, that is, to the study of the remainders that powers of different numbers leave when divided by a given modulus, of the conditions under which a given number can be such a residue of a power of prescribed degree, and of related questions. The case of an odd prime modulus \(p\) is of particular interest here, and so \textsc{Gauss} deals chiefly with it \textls[100]{in the third section}. For every number \(a\) not divisible by \(p\) there is a least power \(a^d\) that leaves remainder 1; this exponent \(d\), to which ``\(a\ (\mathrm{mod.}\ p)\) belongs'', is always a divisor of \(p-1\), and from this follows at once the famous theorem, already stated by \textsc{Fermat}\begingroup\GPbothways{en-8}\footnote{\textsc{Fermatii} Opera mathem., Toulouse 1679, p.~163, Oeuvres II, p.~209.}\endgroup, that \(a^{p-1}\) is always congruent to 1 \((\mathrm{mod.}\ p)\). The proof \textsc{Gauss} gives of these theorems by the method of exhaustion had already been found by \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-9}\footnote{Novi Comment. Acad. Petropol. \textbf{7} (1758/59) 1761, p.~49, Opera Omnia, Ser. I, vol. 2, p.~493.}\endgroup\endgroup{} through essentially the same argument, and earlier still\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{en-10}\footnote{Comment. Acad. Petropol. \textbf{8} (1736) 1741, p.~141, Opera Omnia, Ser. I, vol. 2, p.~33 and Novi Comment. Acad. Petropol. \textbf{1} (1747/8) 1750, p.~20, Opera Omnia, Ser. I, vol. 2, p.~62.}\endgroup\endgroup{} \textsc{Euler} had established \textsc{Fermat}'s theorem using the binomial theorem. \textsc{Gauss} added a new proof using the multinomial theorem.

What was substantially new, however, was to determine how many mutually incongruent numbers belong to a given divisor \(d\) of \(p-1\) as exponent. From this it followed at once that there exists a primitive root \((\mathrm{mod.}\ p)\), that is, a number \(g\) belonging to the exponent \(p-1\), something that \textsc{Euler} had mistakenly thought he had already established\begingroup\GaussNewcommand{\thefootnote}{†)}\begingroup\GPbothways{en-11}\footnote{Novi Comment. Acad. Petropol. \textbf{18} (1773) 1774, p.~85.}\endgroup\endgroup. The powers
\[
1,g,g^2,\ldots,g^{p-2}
\] \Xleaf{en}{orig}{18}{I 11}\ArithmeticHead{11}{R}{CONTENTS OF SECTIONS I–IV OF THE D. A.}\nobreak{}of such a root have the property that every number not divisible by \(p\) is congruent to a single one of them \((\mathrm{mod.}\ p)\). The even powers in this series give the quadratic residues \((\mathrm{mod.}\ p)\), that is, the numbers that can be congruent \((\mathrm{mod.}\ p)\) to a square. From this observation \textsc{Euler}\begingroup\GPbothways{en-12}\footnote{Opuscula analytica I (1783), pp.~242, 268, but cf. Novi Comment. Acad. Petropol. \textbf{1} (1747/8) 1750, p.~20 and \textbf{7} (1758/9) 1761, p.~49, Opera Omnia, Ser. I, vol. 2, pp.~62 and 493, where \textsc{Euler}'s criterion is established with complete rigor, without the aid of a primitive root, in Theorem 11 of the first paper and Theorem 19 of the second.}\endgroup{} deduced—though in view of what has just been said, without adequate grounds—his familiar criterion for the quadratic character of a number \(a\), according to which
\[
a^{\frac{p-1}{2}}\equiv\pm1\ (\mathrm{mod.}\ p)
\]
holds according as \(a\) is a quadratic residue \((\mathrm{mod.}\ p)\) or not. He was also able to establish the theorem that for a prime \(p=4n+1\) one can always find integers \(x,\,y\), neither divisible by \(p\), for which \(x^2+y^2\) is divisible by \(p\)\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-13}\footnote{Novi Comment. Acad. Petropol. \textbf{5} (1754/56) 1760, p.~3, Opera Omnia, Ser. I, vol. 2, p.~328.}\endgroup\endgroup.

\textsc{Gauss} built these theorems on a firmer and broader foundation. As we have seen, in the above series of powers of \(g\) there is a power \(g^\alpha\) such that \(a\equiv g^\alpha\ (\mathrm{mod.}\ p)\); \textsc{Gauss} calls the exponent \(\alpha\) the index of \(a\). From the laws that these indices obey one can easily derive a criterion for the solvability of the general binomial congruence
\[
x^n\equiv a\ (\mathrm{mod.}\ p):
\]
if \(\delta\) denotes the greatest common divisor of \(n\) and \(p-1\), then we must have
\[
a^{\frac{p-1}{\delta}}\equiv1\ (\mathrm{mod.}\ p).
\]
For \(n=2\) this gives \textsc{Euler}'s criterion at once. Furthermore, if a number \(a\) belongs to the exponent \(d\), then the powers \(1,\,a,\,a^2,\ldots,a^{d-1}\), the only ones that are mutually incongruent, make up what is called the period of the number \(a\ (\mathrm{mod.}\ p)\), and their product is \(\equiv-(-1)^d\). If we choose a primitive \HistoricalFoot{}{2*}\Xleaf{en}{orig}{19}{I 12}\ArithmeticHead{12}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}root \(g\) for \(a\), this gives at once the theorem that \textsc{Waring}\begingroup\GPbothways{en-14}\footnote{\textit{Meditationes algebraicae}, Cambridge 1770, p.~218.}\endgroup{} had already reported and ascribed to \textsc{Wilson}, which gives for the product of all the residues relatively prime to \(p\) the congruence
\[
1\,.\,2\,.\,3\,.\,.\,.(p-1)\equiv-1\ (\mathrm{mod.}\ p).
\]
Before \textsc{Gauss}, \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-15}\footnote{Opuscula analytica I (St. Petersburg 1783), p.~329.}\endgroup\endgroup{} had already proved this theorem by the method just described (assuming the existence of a primitive root), and \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{en-16}\footnote{Nouv. Mémoires de l’Acad. Berlin (1771) 1773, \textbf{2}, p.~125, Oeuvres III, p.~425.}\endgroup\endgroup{} had proved it from substantially different principles. But \textsc{Gauss} gave a further proof, a new one based on what are called associated numbers modulo \(p\), with the advantage that it can be carried over to the more general case of a composite modulus. The generalization of \textsc{Wilson}'s theorem that holds in this case, and that \textsc{Gauss} only stated, was later proved along these lines by \textsc{Brennecke}\begingroup\GaussNewcommand{\thefootnote}{†)}\begingroup\GPbothways{en-17}\footnote{\textsc{Crelle}'s Journal für Mathematik \textbf{19} (1839), p.~319.}\endgroup\endgroup{} and then by \textsc{Schering}\begingroup\GaussNewcommand{\thefootnote}{††)}\begingroup\GPbothways{en-18}\footnote{Acta Mathematica \textbf{1} (1883), p.~153.}\endgroup\endgroup.

\par\bigskip\Needspace{5\baselineskip}
\Needspace{6\baselineskip}\begin{center}\bfseries 5.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Passing over a few other theorems, we turn now to the theory of quadratic residues, to which \textls[100]{the fourth section} is devoted.

The question of the quadratic residues of a modulus \(m\) is exactly the question of when the binomial congruence of the second degree
\[
x^2\equiv a\ (\mathrm{mod.}\ m)
\]
is solvable.

But this question has two sides, depending on whether we take the modulus \(m\) or the residue \(a\) as given. In the first case there is no great difficulty in answering it. It is easy to reduce the question to the case of a prime-power modulus. And since the question is easily settled for the modulus \(2^n\), and for the modulus \(p^n\), where \(p\) denotes an odd prime, can be decided from the case of the modulus \(p\) itself, in the end all that remains is the congruence \Xleaf{en}{orig}{20}{I 13}\ArithmeticHead{13}{R}{CONTENTS OF SECTIONS I–IV OF THE D. A.}\nobreak{}\(x^2\equiv a\ (\mathrm{mod.}\ p)\), where we may take \(a\) not to be divisible by \(p\). According as the congruence is solvable or not, \(a\) is called, following \textsc{Euler}\begingroup\GPbothways{en-19}\footnote{See Novi Comment. Acad. Petropol. \textbf{5} (1754/55) 1760, p.~13, Opera Omnia, Ser. I, vol. 2, p.~338.}\endgroup, a quadratic residue or nonresidue (\textit{residuum} or \textit{nonresiduum}) of \(p\); in \textsc{Gauss}'s notation this is \(aRp\) or \(aNp\). Following \textsc{Legendre}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-20}\footnote{Théorie des Nombres, 3\textsuperscript{rd} ed. (1830) I, p.~197.}\endgroup\endgroup, we distinguish the two cases by assigning the symbol \(\left(\frac{a}{p}\right)\) the corresponding value \(+1\) or \(-1\). There are just as many mutually incongruent numbers \(a\) of one kind as of the other.

By far the harder question to answer turned out to be the one posed by the second of the two assumptions just mentioned: for which odd primes \(p\) is a given number \(a\) a quadratic residue, and for which a nonresidue? Before \textsc{Gauss}, \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{en-21}\footnote{Opuscula Analytica I (1783), p.~135; Novi Comment. Acad. Petrop. \textbf{8} (1760/61) 1763, p.~105, Opera Omnia, Ser. I, vol. 2, p.~556.}\endgroup\endgroup{} had already found the answer for the values \(a=-1\) and 3, and \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{†)}\begingroup\GPbothways{en-22}\footnote{Nouv. Mém. de l’Acad. Berlin (1775) 1777, pp.~351, 352, Oeuvres III, p.~791.}\endgroup\endgroup{} for \(a=2,\,5,\,7\); \textsc{Gauss}, for his part, begins by proving the theorems thus found. The famous theorem of \textsc{Euler}'s that, by \textsc{Gauss}'s account mentioned above, became the starting point of his deeper arithmetical investigations—the theorem that \(-1\) is a quadratic residue of every prime of the form \(4n+1\) and a nonresidue of every prime of the form \(4n+3\), expressed simply by the equation
\[
\left(\frac{-1}{p}\right)=(-1)^{\frac{p-1}{2}}
\]
—follows immediately from \textsc{Euler}'s criterion, or can be established with the aid of associated numbers, or again from \textsc{Wilson}'s theorem. At this point in his D. A., \textsc{Gauss} gave two simple proofs, differing in part, of the equally beautiful theorem that 2 is a quadratic residue of every prime of one of the forms \(8n+1,\,8n+7\) and a nonresidue of every prime of one of the two forms \(8n+3,\,8n+5\), so that in \textsc{Legendre}'s notation we have
\[
\left(\frac{2}{p}\right)=(-1)^{\frac{p^2-1}{8}}.
\]
But now it turned out that no comparable direct statement could be made about the \Xleaf{en}{orig}{21}{I 14}\ArithmeticHead{14}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETICAL WORKS.}\nobreak{}quadratic character of an odd prime \(q\) modulo another such prime \(p\); it could be determined only the other way around, from the quadratic character of \(p\) modulo \(q\). The peculiar law that holds here, which \textsc{Gauss} found by induction, had already been found in the same way by \textsc{Legendre}\begingroup\GPbothways{en-23}\footnote{Histoire de l’Acad. des Sciences, Paris 1785, p.~465.}\endgroup, though he had not succeeded in proving it rigorously. \textsc{Kronecker}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-24}\footnote{Berliner Monatsberichte 1875, p.~267.}\endgroup\endgroup{} was the first to observe, however, that \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{en-25}\footnote{Opuscula Analytica I (1783), p.~64.}\endgroup\endgroup{} may be credited with discovering the law, since he had stated it before \textsc{Legendre} in a formulation essentially identical to the one given by \textsc{Gauss}. \textsc{Gauss}'s formulation reads:

If \(p\) is a prime of the form \(4n+1\), then \(+p\), and if it is a prime of the form \(4n+3\), then \(-p\), is a residue or a nonresidue of every prime according as that prime, taken as positive, is a residue or a nonresidue of \(p\).

\textsc{Gauss} rightly called this theorem the fundamental theorem of quadratic residues: not only does it form the very core of their theory, but it is also fundamental to other parts of higher arithmetic. But he can hardly have foreseen how great its importance for the whole development of number theory would become; how his own further proofs of the theorem, of which we shall have more to say, and then the roughly 40 other proofs we owe to later investigators, would bring with their ever new points of view new directions for research as well; how, finally, the need to establish the analogous theorem for power residues of higher degree—a task to which \textsc{Gauss} himself, later especially \textsc{Kummer}\begingroup\GaussNewcommand{\thefootnote}{†)}\begingroup\GPbothways{en-26}\footnote{Cf. \textit{Über die allgemeinen Reziprozitätsgesetze u. s. w.} Abhandl. der Berliner Akademie 1859.}\endgroup\endgroup, and in our own time \textsc{Hilbert}\begingroup\GaussNewcommand{\thefootnote}{††)}\begingroup\GPbothways{en-27}\footnote{Math. Annalen (1899) \textbf{51}, pp.~1–127.}\endgroup\endgroup{} devoted their efforts with success—would open whole new worlds of mathematical ideas to us and let us make them our own!

\par
\Needspace{8\baselineskip}\Xleaf{en}{orig}{22}{I 15}\ArithmeticHead{15}{R}{CONTENTS OF SECTIONS I–IV OF THE D. A.}
\Needspace{6\baselineskip}\begin{center}\bfseries 6.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss}, then, gave the first rigorous proof of the law. It rests on the method of mathematical induction and is distinguished by the fact that it never leaves the proper domain of the theory of quadratic residues: the only notion it works with is that of a quadratic residue. But it is quite cumbersome, since it forces one to deal with eight different cases one by one. By using \textsc{Legendre}'s symbol, \textsc{Dirichlet} later succeeded in simplifying it considerably and reducing the eight cases to just two distinct ones. When \textsc{Gauss} once\begingroup\GPbothways{en-28}\footnote{\textit{Disq. Arithm.} art. 76, W. I, p.~60.}\endgroup{} took issue with a remark of \textsc{Waring}'s, he argued that proofs ought to be drawn more from \textls[100]{notions} than from \textls[100]{notations}, a maxim that more recent mathematics has widely heeded. He certainly achieved this aim as well as one could wish in his first proof of the fundamental theorem; yet \textsc{Dirichlet}'s lucid presentation\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-29}\footnote{\textsc{Crelle}'s Journal für Mathematik \textbf{47} (1853), p.~139; Werke II, p. 121.}\endgroup\endgroup{} shows that the importance of a suitable \textls[100]{notation} should not be underestimated either. This is plain enough in the form that \textsc{Legendre} first gave the law in the equation
\[
\left(\frac{p}{q}\right)\cdot\left(\frac{q}{p}\right)=(-1)^{\frac{p-1}{2}\cdot\frac{q-1}{2}}:
\]
it is because of this form that we now call it the law of reciprocity of quadratic residues, and only in this form does its great elegance come fully into view. In both presentations, however, one case caused a particular difficulty: the proof requires that every prime \(p>5\) of the form \(4n+1\), taken with one sign or the other, be a nonresidue of a smaller prime. This is very easy to show in the case \(p\equiv5\ (\mathrm{mod.}\ 8)\), but not so in the other case, \(p\equiv1\ (\mathrm{mod.}\ 8)\). By \textsc{Gauss}'s own account he wrestled with this difficulty for a whole year (W. II, p.~4: for a whole year it tormented me and eluded my most strenuous efforts) until at last, by a simple yet profound argument that \textsc{Kronecker} rightly called a \Xleaf{en}{orig}{23}{I 16}\ArithmeticHead{16}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETICAL WORKS.}\nobreak{}test of the strength of \textsc{Gauss}'s genius, he mastered it on 8 April 1796 (No. 2 T.).

Having thus proved the law for two primes \(p,\,q\), \textsc{Gauss} already gave it in art. 133 (on 29 April 1796, No. 4 T.) the degree of generality expressed, using \textsc{Legendre}'s symbol as generalized by \textsc{Jacobi}\begingroup\GaussNewcommand{\thefootnote}{*)}\GPmarkat{en-30}{\footnotemark}\GaussNewcommand{\thefootnote}{***)}\begingroup\GPplainnote{en-30}\footnotetext{Berliner Monatsberichte 1837, p.~127; Werke VI, p.~254.}\endgroup\endgroup, in the equation
\[
\left(\frac{P}{Q}\right)\cdot\left(\frac{Q}{P}\right)=(-1)^{\frac{P-1}{2}\cdot\frac{Q-1}{2}+\frac{\delta-1}{2}\cdot\frac{\varepsilon-1}{2}},
\]
where \(P,\,Q\) are two relatively prime odd numbers and \(\delta,\,\varepsilon\) are the respective signs of \(P,\,Q\), given by \(\pm1\). He likewise extended the so-called supplementary theorems, that is, the theorems above for \(-1\) and 2, which could now be proved anew from the fundamental theorem (art. 145, on 4 February 1797 according to No. 56 T.), to the case in which \(p\) is a composite positive odd number. It then also became possible to determine the quadratic character of an arbitrary number modulo an arbitrary odd modulus relatively prime to it, and to give the linear forms of the so-called divisors and nondivisors of \(x^2-a\), that is, the primes of which the number \(a\) is a quadratic residue in the one case and a nonresidue in the other.

\Needspace{7\baselineskip}\begin{center}\textls[100]{c) Binary quadratic forms.}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 7.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}For the most part, \textsc{Gauss} had already found the results we have described before he became acquainted with the earlier literature. Reading the work of \textsc{Lagrange} and \textsc{Legendre}, however, introduced him to an area of number theory that until then seems to have lain outside his interests: the theory of quadratic forms. The beginnings of this theory took the form of problems in additive number theory, such as whether a number \(n\) can be split into the sum of two squares or into the sum of a square and a multiple of another square, that is, the problem of the solutions of the Diophantine equation \Xleaf{en}{orig}{24}{I 17}\ArithmeticHead{17}{R}{BINARY QUADRATIC FORMS.}\HistoricalFoot{X 2.}{3}
\[
n=x^2+my^2,
\]
and other problems of this kind. They can already be found in \textsc{Fermat}\begingroup\GPbothways{en-31}\footnote{Oeuvres II, p.~403 (letter to \textsc{Kenelm Digby}).}\endgroup, but especially in \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-32}\footnote{Comm. Acad. Petrop. \textbf{14} (1744/6) 1751, p.~151; Opera Omnia, Ser. I, vol. 2, p.~194; Novi Comm. Acad. Petrop. \textbf{18} (1773) 1774, p.~218.}\endgroup\endgroup, who had also undertaken to solve the closely related general equation of the second degree in two unknowns for integer or rational values of those unknowns\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{en-33}\footnote{Comm. Acad. Petrop. \textbf{6} (1732/33) 1738, p.~175, Opera Omnia, Ser. I, vol. 2, p.~6, Novi Comm. Acad. Petrop. \textbf{9} (1762/63) 1764, p.~3, Opera Omnia, Ser. I, vol. 2, p.~576 and \textbf{18} (1773) 1774, p.~185.}\endgroup\endgroup. Taking up where they left off, \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\begingroup\GPbothways{en-34}\footnote{Mém. de l’Acad. Berlin (1767) 1769, \textbf{23}, p.~165 and (1768) 1770, \textbf{24}, p.~181, Oeuvres II, p.~375 and p.~655; \textit{Additions aux Élémens d’Algèbre d’Euler}, 1774, \S~II, VII, VIII, Oeuvres VII, pp.~45, 118, 157.}\endgroup\endgroup{} and \textsc{Legendre}\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger\dagger})}\begingroup\GPbothways{en-35}\footnote{Mém. de l’Acad. Paris (1785) 1788, p.~465.}\endgroup\endgroup{} had treated the more general problem of representing a number by an expression of the form
\[
ax^2+bxy+cy^2
\]
and had already found a wealth of beautiful and important results by the time \textsc{Gauss} turned to these questions, beginning on 22 June 1796 (see No. 15 T.).

Compared with his work, that of his predecessors, however deep it already went, may be described much as \textsc{Gauss}\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger\dagger\dagger})}\begingroup\GPbothways{en-36}\footnote{\textit{Disqu. Arithm.}, preface, W. I, p.~6.}\endgroup\endgroup{} describes the arithmetical work of \textsc{Diophantus}: it showed a certain dexterity and skillful handling rather than deeper principles and, being too specialized, seldom led to more general conclusions. They had not yet managed to force the gold into a ring. \textsc{Gauss} was the first, in the \textls[100]{fifth section} of his D. A., to develop the theory of quadratic forms methodically from a secure foundation and to take it to heights and vantage points no one had imagined before. Even the consistent use of the name ``quadratic form'' (\textls[100]{form of the second degree}) for a homogeneous polynomial of the second degree in two or more indeterminates goes back to \textsc{Gauss}. For \textsc{Lagrange} and \textsc{Legendre} these are expressions or formulas, and only in passing do they speak of the divisors of an expression \(x^2\pm my^2\) as a linear or quadratic form; \textsc{Euler} does much the same. \textsc{Gauss}, incidentally, unlike \textsc{Legendre}, takes the quadratic form in \Xleaf{en}{orig}{25}{I 18}\ArithmeticHead{18}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}the shape
\[
f(x,y)=ax^2+2bxy+cy^2,
\]
which, when the indeterminates are not at issue, he writes for short as \(f=(a,b,c)\). Thus the middle coefficient is even. The reason is that \textsc{Gauss} builds his theory on a formal algebraic foundation, and this restriction lets him keep fractions out. But it also forces him to draw various distinctions, among them the distinction between properly and improperly primitive forms. These in turn weigh down the theory and cost some of its results a measure of their simplicity. When it later became possible to extract the truly arithmetical kernel of the theory from its algebraic shell by seeing it as the theory of the quadratic number field, the original problem in additive number theory of representing a number by a quadratic form led back to multiplicative number theory, to which \textsc{Legendre}, with his notion of the quadratic divisor, had stayed closer than \textsc{Gauss}. That restriction then had to be given up again\begingroup\GPbothways{en-37}\footnote{The relation between the investigations of \textsc{Gauss} and \textsc{Legendre}, which touch at many points, is surveyed in P. \textsc{Stäckel}'s paper ``Gauss als Geometer'' below; for this reason \textsc{Legendre}'s work in number theory has not been discussed in greater detail in the present paper.}\endgroup.

\Needspace{6\baselineskip}\begin{center}\bfseries 8.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss} now builds the edifice of his theory on two fundamental algebraic properties of quadratic forms.

One of them is the identity
\[
f(x,y)\mathbin{.}f(x',y')=[(ax+by)x'+(bx+cy)y']^2-D(xy'-x'y)^2,
\]
in which \(D\), the combination of the coefficients
\[
D=b^2-ac,
\]
is a number that governs the entire theory, and was named by \textsc{Gauss} the determinant of the form. According to its sign, the forms fall into two kinds that in many respects behave very differently. \Xleaf{en}{orig}{26}{I 19}\ArithmeticHead{19}{R}{BINARY QUADRATIC FORMS.}\HistoricalFoot{}{3*}\nobreak{}The identity above gives at once the condition necessary for a proper representation of \(n\) by \((a,b,c)\), that is, a representation with relatively prime values \(x,\,y\): \(D\) must be a quadratic residue of \(n\). It also shows that the proper representations that exist are closely connected with the roots of the congruence
\[
z^2\equiv D\ (\mathrm{mod.}\ n),
\]
so that each such representation may be said to ``belong'' to one particular root of the congruence.

The second fundamental property is the transformation of a quadratic form
\[
ax^2+2bxy+cy^2
\]
by an integer linear substitution
\[
x=\alpha x'+\beta y',\ y=\gamma x'+\delta y'
\]
into another form
\[
a'x'^2+2b'x'y'+c'y'^2,
\]
whose determinant is
\[
D'=D\mathbin{.}(\alpha\delta-\beta\gamma)^2
\]
and which is said to be contained in the former and, in particular, to be equivalent to it if the modulus of the substitution satisfies \(\alpha\delta-\beta\gamma=\pm1\). \textsc{Gauss} was the first to distinguish between proper and improper equivalence according to the sign in \(\pm1\), a distinction that lends considerable clarity and simplicity to what follows.

The problem of representing a number \(n\) by a given form \(f\) now reduces to asking whether this form is equivalent to certain other forms \(F\) with the same determinant, one corresponding to each root to which a representation is taken to belong. Two investigations settle the new question. The first shows that a given form can be taken through a chain of what are called neighboring forms, each properly equivalent to the preceding one, to a properly equivalent form whose coefficients are bounded by certain inequalities and which is called reduced. \Xleaf{en}{orig}{27}{I 20}\ArithmeticHead{20}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}This also gives a transformation of the given form into the reduced form. \textsc{Gauss} found that \textsc{Lagrange}\begingroup\GPbothways{en-38}\footnote{Nouv. Mém. de l’Acad. Berlin (1773) 1775, p.~265; Oeuvres III, p.~695.}\endgroup{} had already proved this and the fact that there are only finitely many reduced forms. The other investigation determines whether two such reduced forms are themselves equivalent and, if so, gives a transformation of one into the other. We can thus not only decide the question for each of the forms \(F\) under consideration, but also, for every one that is equivalent to the given form, give a transformation of the latter into it.

But reduced forms are determined in quite different ways according as the determinant \(D\) is positive (and not a square) or negative. Whereas in the latter case the second investigation is very simple, in the former it presents greater difficulty. In that case the reduced forms fall into finitely many periods of neighboring forms, so the forms in each period are equivalent to one another. But to show that forms from different periods are not equivalent requires a more involved proof, which at bottom rests on expanding the so-called ``roots'' of a reduced form in a continued fraction, as \textsc{Dirichlet}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-39}\footnote{Cf. \textit{Vorlesungen über Zahlentheorie}, edited by \textsc{Dedekind}, 4th ed. 1894 \S~79–82.}\endgroup\endgroup{} later explained very beautifully and simply. Now once we have found in this way one transformation of the form \(f\) into one of the forms \(F\), we can write down \textls[100]{all} such transformations as soon as we know how to give all the solutions of the equation that \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{en-40}\footnote{Comment. Acad. Petrop. \textbf{6} (1732/3) 1738, p.~175, Opera Omnia, Ser. I, vol. 2, p.~6; Novi comment. Acad. Petrop. \textbf{11} (1765) 1767, p.~28; \textit{Vollständige Anleitung zur Algebra} (1770), Part II, Section II, Chapter 7; Opuscula analytica I (1783), p.~310.}\endgroup\endgroup{} called \textsc{Pell}'s,
\[
t^2-Du^2=1.
\]
This part of the problem is settled at once for a negative determinant; for a positive determinant \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\begingroup\GPbothways{en-41}\footnote{Miscell. Taur. \textbf{4} (1766/9), p.~19; Oeuvres I, p.~669; Mém. de l’Acad. Berlin (1767) 1769, \textbf{23}, p.~165, Oeuvres II, p.~375; \textit{Additions aux Elémens d’Algèbre par L. Euler}, \S~II, VIII, Oeuvres VII, pp.~45, 157.}\endgroup\endgroup{} had already solved it using the continued fraction expansion of the square root of \(D\), and was also the first to prove that a solution exists. The analysis \textsc{Gauss} gives for the \Xleaf{en}{orig}{28}{I 21}\ArithmeticHead{21}{R}{BINARY QUADRATIC FORMS.}\nobreak{}same purpose, which he says is drawn from entirely different principles, reaches its goal by taking the transformation of a reduced form into the first form equal to it in its period and combining it with the identity transformation. Yet in essence it agrees with \textsc{Lagrange}'s: the equivalence of successive reduced forms is the same as the equivalence of their roots, and that in turn is closely bound up with the continued fraction expansion.

We have now outlined the results of the elementary theory, which \textsc{Gauss} developed in strict logical sequence and with the utmost completeness, taking account of all the incidental cases, such as forms whose determinant is a square or zero, etc. The elementary theory may be said to culminate in the division of all forms with a given determinant into finitely many classes of mutually equivalent forms, a division that, incidentally, goes back to \textsc{Lagrange}\begingroup\GPbothways{en-42}\footnote{Nouv. Mém. de l’Acad. Berlin (1773) 1775, p.~265; Oeuvres III, p.~695.}\endgroup. But from the general theory there now flow, as from their true scientific source, the theorems already recognized by \textsc{Fermat}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-43}\footnote{Oeuvres II, pp.~403~ff.}\endgroup\endgroup{} on the representation of a prime of the form \(4n+1\), of one of the forms \(8n+1\) or \(8n+3\), and of the form \(6n+1\) in the respective forms \(x^2+y^2,\ x^2+2y^2,\ x^2+3y^2\). The first proofs were given by \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{en-44}\footnote{Novi Comment. Acad. Petrop. \textbf{1} (1747/8) 1750, p.~20; \textbf{4} (1752/3) 1758, p.~3; \textbf{5} (1754/5) 1760, p.~3, Opera Omnia, Ser. I, vol. 2, pp.~62; 295; 328.}\endgroup\endgroup{} for the first theorem, by \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger})}\begingroup\GPbothways{en-45}\footnote{Nouv. Mém. de l’Acad. Berlin (1775) 1777, p.~323, Oeuvres III, p.~759. Cf. also \textsc{Euler}, Novi Comment. Acad. Petrop. \textbf{6} (1756/7) 1761, p.~185, Opera Omnia, Ser. I, vol. 2, p.~459.}\endgroup\endgroup{} for the second, and by \textsc{Euler}\begingroup\GaussNewcommand{\thefootnote}{\ensuremath{\dagger\dagger})}\begingroup\GPbothways{en-46}\footnote{Novi Comment. Acad. Petrop. \textbf{8} (1760/1) 1763, p.~105, Opera Omnia, Ser. I, vol. 2, p.~556.}\endgroup\endgroup{} again for the third. At a later point in the D. A. (art. 265), \textsc{Gauss} derived the first of these once more from deeper principles.

\Needspace{6\baselineskip}\begin{center}\bfseries 9.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}But now we come to the richly fertile new ground that \textsc{Gauss}'s own research opened up for the theory of quadratic forms. Alongside the division of forms of a given determinant \(D\) into classes comes \Xleaf{en}{orig}{29}{I 22}\ArithmeticHead{22}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}a further division of these classes into orders, according to the greatest common divisor \(m\) of the coefficients \(a,\,2b,\,c\) of their forms \((a,b,c)\), which is the same for all forms in a class. Here we should single out the properly primitive order, with \(m=1\), and, where it occurs, the improperly primitive order, with \(m=2\). The classes of a primitive order are in turn divided into several genera. The reason is that all the numbers \(n\) relatively prime to \(2D\) that can be represented by a given primitive form have the same quadratic characters modulo the individual prime factors of the determinant and, in special cases, also modulo 4 or 8. These individual characters, whose number we shall call \(\lambda\), together make up the total character of the form and of the class to which it belongs, and all classes with the same total character form a genus. The number of all conceivable total characters is \(\chi=2^\lambda\), and the question arises whether there actually is a genus corresponding to each of them.

To answer it we use an unusual kind of calculation, in which the elements are not numbers but classes of forms. It is based on what is called composition of quadratic forms, the simplest example of which is \textsc{Gauss}'s basic formula introduced above (p.~18): a form
\[
AX^2+2BXY+CY^2
\]
is said to be composed of the two other forms
\[
ax^2+2bxy+cy^2,\ a'x'^2+2b'x'y'+c'y'^2
\]
if a bilinear substitution whose coefficients satisfy certain conditions turns it into their product. From \textsc{Gauss}'s detailed general theory of such composition, again clothed in algebraic relations, we take here only the most essential corollaries. If \(F\) is a form composed of the forms \(f,f'\) and \(F_1\) a form composed of the forms \(f_1,f'_1\), then \(F,\ F_1\) belong to the same class if this is true both of \(f,f_1\) and of \(f',f'_1\). Thus the class of \(F\) may be said to be composed of the classes of \(f,f'\).

\textsc{Gauss} treats the composition of two classes \(C,\ C'\) as an additive operation \(C+C'\); it is more convenient to treat it as \Xleaf{en}{orig}{30}{I 23}\ArithmeticHead{23}{R}{BINARY QUADRATIC FORMS.}\nobreak{}multiplication and to denote the composed class, as the product of the other two, by \(C\mathbin{.}C'\). With this definition, the set of all the primitive classes of forms—apart, perhaps, from the powers of a primitive root (\(\mathrm{mod.}\ p\)), whose analogy \textsc{Gauss} himself pointed out (art. 306, VI)—gives the first example of a concept that soon after \textsc{Gauss} came to hold wide sway throughout mathematics: the concept of a group, in particular an \textsc{Abel}ian group. The composition of classes of forms is commutative and associative; if we call the form \(x^2-Dy^2\) the principal form, the class to which it belongs the principal class, and the genus containing that class the principal genus, then the principal class plays the role of the unit in composition, since composing any class with it leaves that class unchanged. Two opposite classes, that is, classes containing opposite forms \((a,b,c),\ (a,-b,c)\), are reciprocal to one another: they compose to give the principal class.

By a general theorem on \textsc{Abel}ian groups proved by \textsc{Kronecker}\begingroup\GPbothways{en-47}\footnote{Berliner Monatsberichte 1870, p.~881, Werke I, p.~271.}\endgroup, the theorems \textsc{Gauss} derived now imply what \textsc{Schering}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-48}\footnote{\textit{Die Fundamental-Classen der zusammensetzbaren arithmetischen Formen}, Göttinger Abhandlungen \textbf{14} (1869), Werke I, p.~135.}\endgroup\endgroup{} had already shown specifically for the group of classes of forms: all classes can be composed uniquely from a smallest possible number of fundamental classes. But \textsc{Gauss} had not yet come that far; at least his notes contain nothing on it. At a later point in the D. A. (in arts. 305 and 306) and in a fragment among his posthumous papers dating from 1801 (see W. II, p.~268) (W. II, p.~266), he only made a start on such a representation by fundamental classes, and only for the classes of the subgroup that makes up the principal genus. If they can all be represented by the cycle \(C,\ C^2,\ C^3,\ .\,.\,.,\ C^k\) of the distinct powers of a single class, he calls the determinant \(D\) regular, and otherwise irregular. In the latter case, if this cycle is the largest of those that occur, he calls the quotient \(\frac{g}{k}\), where \(g\) denotes the number of all classes in the principal genus, the exponent of irregularity. Art. 306, VIII (W. I, p.~374) contains various other statements on the subject, \Xleaf{en}{orig}{31}{I 24}\ArithmeticHead{24}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}among them that the determinant is always regular if \(g\) has no square divisor, and that in the growing series of negative determinants the number of irregular ones seems to go on increasing, etc.

\Needspace{6\baselineskip}\begin{center}\bfseries 10.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Returning to the earlier considerations, we come to the question of the ratio of the number of classes in an arbitrary order \(O\) to the number of properly primitive classes. This ratio is found to be equal to the number of the latter forms that reproduce a particular form of that order when composed with it. If that form is \((A,B,C)\), these are the properly primitive forms by which \(A^2\) can be represented. \textsc{Gauss} calculated their number for negative determinants; for positive ones he only recognized a connection between it and the fundamental solution of \textsc{Pell}'s equation, a connection that only after him did \textsc{Dirichlet} make clear and precise\begingroup\GPbothways{en-49}\footnote{\textit{Recherches sur diverses applications de l’Analyse infinitésimale à la théorie des nombres} \S~8, \textsc{Crelle}'s Journal für Mathematik \textbf{21}, 1840, p.~10, Werke I, p.~470.}\endgroup.

We also single out the theorem that the genera of any one order all contain the same number of classes. From now on we restrict our attention to the properly primitive order, and must give special attention to the so-called ambiguous classes, which have the property that by duplication, that is, by composition with themselves, they produce the principal class. \textsc{Gauss} calculates their number \(\alpha\), a result of the greatest importance: it is half the number of all possible total characters, \(\alpha=\frac12\chi\). On the other hand, the total number of properly primitive classes is \(h=g\mathbin{.}\gamma\), where \(\gamma\) is the number of their genera, while one can also show that \(h=\alpha\mathbin{.}\delta\) if \(\delta\) denotes the number of those classes that can arise by duplication. But since all these classes must belong to the principal genus, we must have \(\delta\EqualAboveLess g\), and it follows that \(\gamma\EqualAboveLess\alpha\). In other words, the number of genera is at most half the number of all possible total characters, so for half of the latter there is certainly no corresponding genus.

Almost in passing, and yet as a high point in this series of \Xleaf{en}{orig}{32}{I 25}\ArithmeticHead{25}{R}{TERNARY QUADRATIC FORMS.\quad SECTION VI OF THE D. A.}\HistoricalFoot{X 2.}{4}\nobreak{}investigations, the last result yields, when applied to a determinant that is a positive or negative prime or a product of two such primes, \textsc{Gauss}'s second proof of the law of reciprocity and its two supplementary theorems, found on 27 June 1796 (No. 16 T.). The basis of this proof seems so utterly foreign to the question it addresses, yet precisely because of the connection it makes between quite different lines of thought, it may be called the deepest of all his proofs of the law.

\Needspace{7\baselineskip}\begin{center}\textls[100]{d. Ternary quadratic forms.\\Section VI of the D. A.}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 11.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}But the means \textsc{Gauss} found to determine exactly the number \(\gamma\) of genera, which the preceding theorem only bounds, goes deeper still. It is the theory of ternary quadratic forms
\[
f=ax^2+a'x'^2+a''x''^2+2bx'x''+2b'x''x+2b''xx',
\]
for which the expression
\[
\Delta=ab^2+a'b'^2+a''b''^2-aa'a''-2bb'b''
\]
is called the determinant of the form. In itself, to be sure, the step of generalizing from binary quadratic forms to quadratic forms in more indeterminates, or even to forms of higher degree, was natural enough. Even so, by following this course successfully, beginning on 14 February 1799 (No. 96 T.), \textsc{Gauss} pointed further research toward an almost boundless field, in which the efforts of \textsc{Eisenstein}\begingroup\GPbothways{en-50}\footnote{\textsc{Crelle}'s Journal für Mathematik \textbf{35} (1847), p.~117, Gesammelte Abhandlungen, p.~177; Berliner Monatsberichte 1852, p.~356.}\endgroup, H. St. \textsc{Smith}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-51}\footnote{London Transactions \textbf{157} (1867), p.~255, Papers I, p.~455. Mém. Sav. Étrang. Paris \textsuperscript{(2)} \textbf{29} (1887) No. 1, p.~55, Papers II, p.~677.}\endgroup\endgroup, \textsc{Minkowski}\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{en-52}\footnote{Mém. Sav. Étrang. Paris \textsuperscript{(2)} \textbf{29} (1887) No. 2, pp.~159, 164.}\endgroup\endgroup, and others were later to yield the richest harvest. For his purpose \textsc{Gauss} needed only the first elements of the theory. Although they present more varied \Xleaf{en}{orig}{33}{I 26}\ArithmeticHead{26}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}relations and new problems, they run quite parallel to those of binary forms.

Alongside a form \(f\) one must always consider a second form \(F\), its adjoint. Its coefficients are determined by those of the form \(f\), its determinant is equal to \(\Delta^2\), and its own adjoint is essentially identical with \(f\) itself. Here too, every form is equivalent to a reduced form whose coefficients, like those of its adjoint, are bounded by certain inequalities; the number of reduced forms is finite. But ternary forms represent binary forms as well as numbers. A representation of the binary form \(\varphi=(p,q,r)\) by a ternary form \(f\) corresponds to a representation of the determinant \(D\) of the binary form by the adjoint \(F\) of the ternary form, and conversely; thus the latter representations can be reduced to the former. These in turn belong to certain pairs \(g,\,h\ (\mathrm{mod.}\ D)\) of roots of congruences, namely to a solution of the congruences
\[
g^2\equiv\Delta p,\ gh\equiv-\Delta q,\ h^2\equiv\Delta r\ (\mathrm{mod.}\ D)
\]
or, as \textsc{Gauss} puts it for short, to the root \(\sqrt{\Delta(p,-q,r)}\ (\mathrm{mod.}\ D)\). The problem of finding all these representations comes down to finding the integer transformations of the given form \(f\) into certain other forms of the same determinant associated with those solutions, and into itself.

\textsc{Gauss}, however, did not go on to give a general solution of the latter problem. It is given in the D. A. only for the form
\[
ax^2+a'x'^2+a''x''^2
\]
with positive \(a,\,a',\,a''\); for the form \(x^2+x'^2-x''^2\) it occurs in a short note (W. II, p. 311) in a notebook among his posthumous papers (Scheda Ac, p.~22), begun on 22 November 1799. For forms that can represent only positive numbers, the problem was later taken up again by a pupil of \textsc{Gauss}'s, L. A. \textsc{Seeber}, who started from questions in crystallography\begingroup\GPbothways{en-53}\footnote{See \textsc{Seeber}'s works: \textit{Versuch einer Erklärung des innern Baues der festen Körper}, \textsc{Gilbert}'s Annalen der Physik \textbf{76}, 1824, p.~229 and p.~349; \textit{Untersuchung über die Eigenschaften der positiven ternären quadratischen Formen}, Freiburg im Breisgau 1831. In the first work, when all of space is divided ``into small parallelepipeds that are equal to one another as well as to the parallelepipedal molecules'', he represents the square of the distance between two vertices by a positive ternary form (loc. cit., p.~353), thus giving a geometric interpretation of these forms. In the preface to the work of 1831 he then says (p. II), on the problem of finding the criteria for equivalence: ``An attempt to explain from the laws of mechanics how solid bodies are formed from the smallest particles of matter led me to the solution of this problem''; and later (p. VIII), ``Thus the theory of positive ternary quadratic forms is at least a useful, or even a necessary, aid to crystallography''.}\endgroup. But his work of 1831 also marked \Xleaf{en}{orig}{34}{I 27}\ArithmeticHead{27}{R}{TERNARY QUADRATIC FORMS.\quad SECTION VI OF THE D. A.}\HistoricalFoot{}{4*}\nobreak{}an advance over \textsc{Gauss}'s account of the theory in that he managed to frame the conditions for reduced forms in such a way that each class contains only one of them. The difficult question of whether reduced forms are equivalent thus drops out altogether. Reviewing \textsc{Seeber}'s work (Gött. gel. Anz. of 9 July 1831, W. II, p.~188) prompted \textsc{Gauss} to return to ternary quadratic forms. To begin with, he proved what \textsc{Seeber} had observed only by induction: that reduced forms always satisfy \(aa'a''<2\Delta\).

On this occasion, however, \textsc{Gauss} also took up the geometric interpretation of the theory of quadratic forms, both binary and ternary. He made clear its connection with what are called lattices in the plane and in space, and the geometric meaning of both proper and improper equivalence as well as of \textsc{Seeber}'s inequality given above. Following \textsc{Seeber}, he also emphasized the value of the theory of ternary forms as an aid to crystallography. In a short fragment (W. II, p.~305) dating from July 1831 (W. II, p.~311), \textsc{Gauss} developed those suggestions further through a series of theorems in solid geometry and put them to use in crystallography. As it happens, the idea of plane lattices, at least of particular kinds, was already familiar to him long before that late publication. The double periodicity of lemniscatic functions, or more generally of elliptic functions—the study of which already occupied him at the time of the D. A.—could itself have suggested the idea to him. When the idea then came to him, partly under the influence of these investigations, of basing the theory of biquadratic residues on the complex integers \(a+bi\), the square lattices suggested themselves, as did the parallelogram lattices in the case of cubic residues. He made use of them in various places, both \Xleaf{en}{orig}{35}{I 28}\ArithmeticHead{28}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}in his memoirs in W. II, pp.~65 and 93, and in the posthumous papers in W. II, pp.~313–374 and VIII, p.~18; he used them too in the geometric lemma in W. II, pp.~271, 277, on which he relies to determine the number of classes of quadratic forms. But nowhere in the theory of quadratic forms as it appears in the D. A. does this geometric idea come to light, any more than the related possibility of factoring the forms into irrational linear factors, for which the theory of composition of forms in particular offered the best opportunity\begingroup\GPbothways{en-54}\footnote{We might also point out here that \textsc{Euler} (\textit{Vollständige Anleitung zur Algebra} II, 1770, Section 2, Chapters 11 and 12, Opera omnia, Ser. I, vol. 1, pp.~414~ff.) and \textsc{Lagrange} (see his \textit{Additions aux Élémens d’Algèbre d’Euler}, 1774, \S~IX, Oeuvres VII, p.~164) made use of the irrational linear factors of a binary quadratic form to find cases in which such a form represents a square or some other power. \textsc{Lagrange}, loc. cit., also managed to compose binary quadratic forms with themselves, and more generally to do the same for forms that can be factored into linear factors, starting from this factorization and then multiplying the linear factors together in a different order.}\endgroup. \textsc{Dirichlet}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-55}\footnote{\textsc{Crelle}'s Journal f. Mathem. \textbf{19} (1839), p.~324 and \textbf{24} (1842) p.~291, Werke I, p.~411 and p.~533.}\endgroup\endgroup{} was the first to make more extensive use of that factorization, and more recently F. \textsc{Klein}\begingroup\GaussNewcommand{\thefootnote}{***)}\begingroup\GPbothways{en-56}\footnote{Göttinger Nachrichten 1893, p.~106, in more detail in the lithographed lecture notes: \textit{Ausgewählte Kapitel der Zahlentheorie} (1895/6) II 1897, p.~118.}\endgroup\endgroup{} has shown how beautifully lattices can be used to illustrate the theory of composition. As for the entirely new arithmetical problems that spring from the idea of a lattice, \textsc{Minkowski} went on to develop them extensively in his \textit{Geometrie der Zahlen} (Leipzig, 1896) and in his later work on the subject.

\GaussNewcommand{\ThreeHollowSquares}{\tikz[baseline=-.3ex,x=1ex,y=1ex,line width=.09ex]{\draw(0,0)rectangle(.65,.65);\draw(1.3,0)rectangle(1.95,.65);\draw(.65,1)rectangle(1.3,1.65);}}
\Needspace{6\baselineskip}\begin{center}\bfseries 12.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In the D. A., however, the theory of ternary quadratic forms serves an equally important purpose. Applied to the representation of a binary form by the particular ternary form \(x^2-2x'x''\), it shows that every class in the principal genus of binary forms arises by duplication. Thus \(\delta=g\), hence also \(\gamma=\alpha=\frac12\chi\), and so for one half of all total characters there is always a genus corresponding to the character in question. The law of reciprocity also makes it possible to identify this half of the total characters more precisely: it comprises those for which \Xleaf{en}{orig}{36}{I 29}\ArithmeticHead{29}{R}{TERNARY QUADRATIC FORMS.\quad THE VI. SECTION OF THE D. A.}\nobreak{}\(\left(\frac{D}{n}\right)=1\), where \(n\) denotes a number relatively prime to \(2D\) that can be represented by a form of the corresponding genus.

\textsc{Gauss} was not mistaken in thinking (art. 287, at the end) that he could count these theorems, so simple to state and yet so deeply rooted, among the most beautiful in all of arithmetic.

Once \textsc{Gauss} had established this highly significant point, the theory of ternary forms led him to other beautiful results as well. He determined the number of proper representations, both of a number and of a binary form, as a sum of three squares. While no such representation is possible for numbers of the forms \(8\kappa,\ 8\kappa+4,\ 8\kappa+7\), every other number \(n\) admits a number of representations that, remarkably, depends on the number of classes in the principal genus of the binary forms whose determinant is \(-n\). Thus \textsc{Gauss} had already given an excellent example of the much more general results reached after him by H. St. \textsc{Smith} and \textsc{Minkowski} in particular, in which the concept of the mass of forms or representations, newly introduced by \textsc{Eisenstein}\begingroup\GPbothways{en-57}\footnote{\textsc{Crelle}'s Journal f. Mathematik \textbf{35} (1847), p.~120; \textbf{41} (1850), p.~151.}\endgroup, comes to the fore as the determining factor.

In Ea5 of the posthumous papers (W. X 1, p.~80) there is a theorem, with fragments of its proof, that may be seen as a forerunner of the famous theorem in art. 291 of the D. A. From the representation as a sum of three squares, \textsc{Gauss} then readily deduced \textsc{Fermat}'s previously unproved theorem that every number can be represented as a sum of three triangular numbers. The {EUREKA} with which \textsc{Gauss} marks his discovery about this theorem in No. 18 T., under 10 July 1796, gives some idea of the value he attached to it and allows us to infer that what he found was new to him. If it was the inductive fact expressed in \textsc{Fermat}'s assertion, then the assertion itself must still have been unknown to him at the time. It certainly was not a direct proof independent of the theory of ternary quadratic forms: \textsc{Gauss} would surely have given such a proof in his D. A. On the other hand, No. 17 T., dated 3 July 1796, does show that by then he had at least worked on the particular ternary form \(x^2+x'^2+x''^2\) and found for it what he later established in general in art. 280, when he \Xleaf{en}{orig}{37}{I 30}\ArithmeticHead{30}{L}{BACHMANN, ON GAUSS’ NUMBER-THEORETIC WORKS.}\nobreak{}developed the theory of ternary quadratic forms systematically. But since it was not until much later (April 1798, No. 84 T.) that he found firm ground for the theorems in arts. 288, 289 on the representation of numbers by that form (the result in question is needed for art. 288), an inference by induction remains the likely explanation, unless \textsc{Gauss} had somehow already satisfied himself specifically that numbers \(8n+3\) were representable and had deduced \textsc{Fermat}'s theorem from this, as in the D. A. Perhaps the latter view finds some support in the remark ``Ch. 5. In our proof of the connection between decompositions into \ThreeHollowSquares and forms [linear forms?], look to the forms where \(\alpha=8n+3\)'', which appears along with several others under the heading ``To be inserted in my work on residues'' (probably an early draft of his D. A., or one he was only planning) in \textsc{Gauss}'s excerpts from Miscell. Taurin. vol. I–IV. And already in \textsc{Gauss}'s interleaved copy of \textsc{Leiste}'s \textit{Arithmetik und Algebra}, at p.~68 (W. X 1, p.~78), we find the theorem ``Every number is made up of three triangular numbers'', followed by the statement that every number of the forms \(8n+1,\ 8n+3,\ 8n+5\) can be represented as a sum of three squares, and every number of the form \(8n+7\) as a sum of four, with their evenness or oddness also specified.

The general theory of ternary forms also made it possible to derive the conditions under which the equation
\[
ax^2+a'x'^2+a''x''^2=0
\]
is solvable, conditions also stated in \textsc{Leiste} at p.~111 (W. X 1, p.~86)\begingroup\GPbothways{en-58}\footnote{These conditions had already been given by \textsc{Legendre}; see his \textit{Recherches d’Analyse indéterminée}, 3rd article, Histoire de l’Académie de Paris (1785) 1788, Mémoires, p.~507.}\endgroup, and furnished a method for solving the general equation of the second degree in two indeterminates for rational values of those indeterminates. It had already been solved in integers earlier in the D. A. (art. 216 sqq.) by reducing it to the representation of an integer by a binary form. The problem of solving the general equation
\[
ax^2+a'x'^2+a''x''^2+2bx'x''+2b'x''x+2b''xx'=0
\] \Xleaf{en}{orig}{38}{I 31}\ArithmeticHead{31}{R}{TERNARY QUADRATIC FORMS.\quad THE VI. SECTION OF THE D. A.}\nobreak{}in integers is also treated in brief outline in a small notebook among the posthumous papers, begun in July 1800 (Scheda Ae, pp.~4, 5, printed in W. X 1, p.~88), and is reduced to the same principles that \textsc{Gauss} used to solve the simpler equation just mentioned. What is remarkable is that his statement, loc. cit., of the conditions for its solvability—which can be deduced from those for the simpler equation and were first made known by H. St. \textsc{Smith}\begingroup\GPbothways{en-59}\footnote{Proceed. of the R. Soc. London \textbf{13}, p.~110, Papers I, p.~410.}\endgroup—agrees completely with Smith's.

Let us add that a short note among the posthumous papers (Ed 3, printed in W. X 1, p.~92) shows that \textsc{Gauss} had already considered quadratic forms of the kind named for \textsc{Hermite} (see loc. cit., p.~94). There he gives the transformation of a form
\[
axx'+bx'y+b'xy'+cyy',
\]
with \(a,c\) real and \(b,b'\) complex conjugates, for which he calls \(\Delta=bb'-ac\) the determinant, using the substitution
\[
\begin{aligned}
x&=-u,\ y=t+mu\\
x'&=-u',\ y'=t'+m'u',
\end{aligned}
\]
the primed quantities being the complex conjugates of the unprimed ones. Another note on ``duplicated quadratic forms'', in which the cubic form
\[
x^3+ny^3+n^2z^3-3nxyz
\]
already appears as well (in Notebook 18, Bd, from October 1805, p.~151), suggests, through the expression
\[
a+b\sqrt{-3}\mathbin{.}x+c\sqrt{-7}\mathbin{.}y+d\sqrt{21}\mathbin{.}xy
\]
that occurs there, that he had been studying quartic forms that are norms of complex numbers formed from two square roots. This is confirmed by a note in one of \textsc{Gauss}'s own copies of the D. A., according to which every prime of the form \(8n+1\) can be represented as the norm of the complex number \Xleaf{en}{orig}{39}{I 32}\ArithmeticHead{32}{L}{BACHMANN, ON GAUSS’ NUMBER-THEORETIC WORKS.}
\[
\alpha+\beta\sqrt{-1}+\gamma\sqrt{-2}+\delta\sqrt{-1}\sqrt{-2}
\]
in the form
\[
p=(\alpha^2+\beta^2-2\gamma^2-2\delta^2)^2+8(\alpha\gamma+\beta\delta)^2.
\]

\textls[100]{The sixth section} of the D. A. contains only a few applications of what precedes, some to the decomposition of a fraction \(\frac{m}{n}\) into so-called partial fractions whose denominators are the prime powers contained in \(n\), others to its expansion as a repeating decimal and to finding the length of its period from the exponents to which the number 10 belongs when those powers are taken as moduli. It also gives methods for distinguishing primes from composite numbers and, in connection with this, for solving the congruence \(x^2\equiv A\ (\mathrm{mod.}\ M)\), the equation \(mx^2+ny^2=A\), etc. All this is of more practical than theoretical interest.

\begin{center}\bfseries e.\quad\textls[100]{Cyclotomy}\begingroup\GPbothways{en-60}\footnote{Cf. the relevant sections of the essays “Über Gauss’ algebraische Arbeiten” by K. \textsc{Hensel} and “Gauss als Geometer” by P. \textsc{Stäckel}, which follow further below.}\endgroup.\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 13.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}As we \textls[100]{move on to the seventh section} of the D. A., we come to results that perhaps hold the widest range of interest of all \textsc{Gauss}'s discoveries in arithmetic. At bottom no more than a very simple application of an elementary theorem in arithmetic, they nevertheless became the source of the most beautiful insights in number theory, and in the end even laid the foundations for the proudest structures that modern number theory has built in its theory of number fields and their ideals. On the other hand, that very application brought higher arithmetic on the one side and the theory of algebraic equations on the other into the closest connection; and in turn, through the nature of the equations in question, it showed higher arithmetic to be a source of deep truths in geometry, a field that in itself seemed to lie entirely \Xleaf{en}{orig}{40}{I 33}\ArithmeticHead{33}{R}{CYCLOTOMY.}\HistoricalFoot{X\textsubscript{2}.}{5}\nobreak{}apart from it. The solution to the problem of dividing the circumference of a circle into a given number of equal parts had remained exactly where it had stood 2000 years earlier, and where it seemed to have gone as far as it could. That application of arithmetic revealed, besides the divisions already known, several other numbers of parts for which the problem can likewise be solved with compass and straightedge, in particular giving the construction of the regular seventeen-gon. Like a bright new star in the firmament, this discovery was bound to attract attention, and \textsc{Gauss} himself valued it as highly as it deserved. He began his \textit{diary} with it and, before publishing his still only partly finished theory, made known the result he had found on 30 March 1796 (No. 1 T.) in a notice dated 18 April in No. 66 of the Intelligenzblatt der allgemeinen Litteraturzeitung for 1 June 1796 (W. X 1, p.~3).

How might \textsc{Gauss} have been led to his theory? Hardly by geometry, which attracted less of his interest in his youth, if we are to believe \textsc{Sartorius von Waltershausen}\begingroup\GPbothways{en-61}\footnote{\textit{Gauss zum Gedächtniss}, Leipzig 1856, pp.~80, 81.}\endgroup. More likely it was through his studies in algebra, which he had undoubtedly pursued from an early age alongside his studies in arithmetic and which later gave rise to his doctoral dissertation (1799, W. III, p.~1). What equation of higher degree could have lain closer to hand than the equation \(x^p=1\), whose roots brought the problem of cyclotomy into view of their own accord! How significant it seems, too, that \textsc{Gauss} preferred this simpler equation to the others that determine the trigonometric functions of \(\frac{2\pi}{p}\) themselves, even though its roots are among the imaginary quantities, whose right of citizenship in science was still so much in dispute at the time that he deliberately avoided them in his doctoral dissertation.

But if we consider that in Ch. 6 of the A. R. the theory of the \textls[100]{equation} \(x^p=1\) comes only after that of the \textls[100]{congruence} \(x^p\equiv1\), and that the method of solving this congruence provides the exact model for solving the cyclotomic equation, we may well infer that \textsc{Gauss}'s work on the latter had a purely \textls[100]{arithmetical} origin. After all, the very principle of his method is of that kind. The roots of that equation, or \Xleaf{en}{orig}{41}{I 34}\ArithmeticHead{34}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}more precisely of the equation
\[
X=\frac{x^p-1}{x-1}=0,
\]
are given by the powers \(r,r^2,r^3,\ldots,r^{p-1}\) if we set
\[
r=\cos\frac{2\pi}{p}+\sqrt{-1}\sin\frac{2\pi}{p}.
\]
Now if \(p\) is assumed to be an odd prime, the arithmetic theorem that the powers \(1,g,g^2,\ldots g^{p-2}\) of a primitive root \(g\ (\mathrm{mod.}\ p)\) are congruent, apart from their order, to the residues \(1,2,3,\ldots,p-1\) gives those roots a peculiar property: in the cyclic ordering \(r,r^g,r^{g^2},\ldots,r^{g^{p-2}}\), each is the same rational function (namely the \(g^{\mathrm{th}}\) power) of the one before it. \textls[100]{With this insight came the creative idea from which the whole of \textsc{Gauss}'s theory of the cyclotomic equation sprang.}

The generalization of \textsc{Gauss}'s line of thought that we owe to \textsc{Abel}\begingroup\GPbothways{en-62}\footnote{See \textsc{Crelle}'s Journal für Mathematik \textbf{4} (1829), p.~131, Oeuvres, new edition I, p.~478.}\endgroup{} later showed that all equations whose roots have an analogous property can be solved algebraically, and opened the way to the pioneering results of \textsc{Galois} and \textsc{Kronecker} on the algebraic solution of equations that are ours to enjoy today. For that matter, \textsc{Gauss} himself was already aware at the time of the D. A. that his method of solving the cyclotomic equation reached much further. In art. 335 he points in this connection to the functions that arise from the integral
\[
\int\frac{dx}{\sqrt{1-x^4}}
\]
and are to the lemniscate what the trigonometric functions are to the circle. His diary shows that as early as 19 March 1797 (No. 60 T.) he investigated the equation for the division of the lemniscate, and that on the 21st of the same month (No. 62 T.) he established that this curve, too, could be divided into five equal parts geometrically with compass and straightedge.

\par
\Needspace{8\baselineskip}\Xleaf{en}{orig}{42}{I 35}\ArithmeticHead{35}{R}{CYCLOTOMY.}\HistoricalFoot{}{5*}
\Needspace{6\baselineskip}\begin{center}\bfseries 14.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss}'s method rests on the one hand on the irreducibility of the equation \(X=0\), for which, in art. 341 of the D. A., he gave the first of the many proofs now known. According to No. 40 of the \textit{diary}, however, it was not until 9 October 1796 that he had this proof, and then on 12 June 1808 (No. 136 T.) he also had a proof of the irreducibility of the equation that determines the primitive \(p^{\mathrm{th}}\) roots of unity when \(p\) is a composite number. That equation itself and some of the main ideas of the proof appear among \textsc{Gauss}'s posthumous papers in Notebook 18, Bd, which he began in October 1805 and continued beyond 1808 (see W. X 1, p.~116); we may therefore reasonably assign that same date in the diary to the note in question.

The other pillar of his theory is the division of the roots into so-called periods. If \(p-1=e\mathbin{.}f\), we get \(e\) periods of \(f\) terms each:
\[
\begin{gathered}
\eta_i=r^{g^i}+r^{g^{i+e}}+r^{g^{i+2e}}+\ldots+r^{g^{i+(f-1)e}}\\
(i=0,1,2,\ldots,e-1).
\end{gathered}
\]
They are the roots of an equation \(X_e=0\) of the \(e^{\mathrm{th}}\) degree whose coefficients are rational integers. This equation shares the characteristic property of the equation \(X=0\): in the cyclic ordering \(\eta_0,\eta_1,\eta_2,\ldots,\eta_{e-1}\) of its roots, each is the same rational function of the one before it. The equation can accordingly be treated in much the same way. If we set \(e=e'\mathbin{.}f'\) and split each of the \(f\)-term periods into \(e'\) periods of \(f'\) terms, then the \(e'\) periods
\[
\begin{gathered}
\eta'_i=r^{g^i}+r^{g^{i+ee'}}+\ldots+r^{g^{i+(f'-1)ee'}},\\
(i=0,1,2,\ldots,e'-1)
\end{gathered}
\]
that make up the period \(\eta_0\) are the roots of an equation \(X'_{e'}=0\) of degree \(e'\), whose coefficients are expressible rationally (more precisely, linearly) in terms of the \(f\)-term periods and so are known once the equation \(X_e=0\) has been solved. This equation, too, is of the same character as the \Xleaf{en}{orig}{43}{I 36}\ArithmeticHead{36}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}preceding ones and can therefore be treated in the same way, etc. Thus, however we choose to write
\[
p-1=ee'e''\ldots e^{(\nu-1)},
\]
solving the cyclotomic equation comes down to solving, in succession, the auxiliary equations
\[
X_e=0,\ X'_{e'}=0,\ldots,X^{(\nu-1)}_{e^{(\nu-1)}}=0
\]
of degrees \(e,e',\ldots,e^{(\nu-1)}\). We get the auxiliary equations of lowest degree if we write \(p-1\) as a product of prime powers,
\[
p-1=a^\alpha b^\beta\ldots c^\gamma,
\]
and then have to solve \(\alpha\) equations of degree \(a\), \(\beta\) equations of degree \(b,\ldots,\gamma\) equations of degree \(c\). Only when \(p=2^{2^k}+1\) are all the auxiliary equations quadratic and thus the circumference divisible into \(p\) equal parts with compass and straightedge. In every other case, at least one auxiliary equation of higher degree occurs, and \textsc{Gauss} remarks in spaced type in art. 365 that it can then in no way be avoided or reduced in degree (we can prove with complete rigor that these higher equations can in no way be avoided or reduced to equations of lower degree). This passage was evidently inserted into the work at the last moment, while it was being printed, since (according to No. 116 T.) \textsc{Gauss} reached that certainty only on 6 April 1801 and the D. A. appeared in the summer of that year. It shows how deeply \textsc{Gauss} must already have looked into the algebraic solution of equations. The proof itself, however, is to be found neither in \textsc{Gauss}'s writings nor in his posthumous papers. The seventeen-gon belongs to the former cases and can therefore be constructed with compass and straightedge; in keeping with \textsc{Gauss}'s theory it was constructed purely geometrically, first by \textsc{Paucker}, then by \textsc{Erchinger}\begingroup\GPbothways{en-63}\footnote{\textsc{Magnus Georg von Paucker}, \textit{Geometrische Verzeichnung des regelmässigen 17-Ecks und 257-Ecks in den Kreis}, Jahresverhandlungen der Kurländischen Gesellschaft für Litteratur und Kunst \textbf{2}, 1822, pp.~160–219; \textit{Die ebene Geometrie der geraden Linie und des Kreises} I, Königsberg 1823, p.~187. The paper by \textsc{Johannes Erchinger}, on which \textsc{Gauss} reported in 1825 in the Göttingische gelehrte Anzeigen (see W. II, p.~186), seems never to have been printed at all. This supposition rests on a remark by \textsc{Heinrich Schrader}, professor of law at Tübingen, in a letter to \textsc{Gauss} dated 1 September 1825. The letter goes into considerable detail about \textsc{Erchinger}'s life and fortunes and about the paper in question, of which it says ``that in point of outward form it could scarcely be fit for print without being worked over anew''. The earliest construction of the regular seventeen-gon would seem to be that of \textsc{Christoph Friedrich von Pfleiderer}, professor of mathematics at Tübingen, which dates from 1802 and was published for the first time in W. X 1, p.~120.}\endgroup.

\par
\Needspace{8\baselineskip}\Xleaf{en}{orig}{44}{I 37}\ArithmeticHead{37}{R}{CYCLOTOMY.}
\Needspace{6\baselineskip}\begin{center}\bfseries 15.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss} went on, however, to show how to reduce each of the auxiliary equations to a pure equation, using \textsc{Lagrange}'s resolvent. The use of the resolvent is dated 17 July 1797 in \textsc{Gauss}'s \textit{diary} (Nos. 65, 66 T.), for the second derivation mentioned there is nothing other than the method taught in art. 360 of the D. A., as is clear from the passage ``which shed further light on the second theory of pure equations begun in art. 360 D. A.'' (W. II, p.~263, end of No. 18), whereas the entry No. 55 T., dated 19 January 1797, probably refers to the \textls[100]{first} method, that of successive auxiliary equations.

The idea of using a resolvent, incidentally, occurs in \textsc{Gauss}'s work earlier still (17 September 1796, No. 37 T.), apparently independently. In developing his theory of cyclotomy, he likewise seems first to have worked out for himself other, more elementary parts of the theory of equations, such as \textsc{Newton}'s formulas (No. 6 T., 23 May 1796; No. 28 T., 21 August 1796), which are noted along with their converse in \textsc{Leiste}, \textit{Arithm. u. Algebra}, at pp.~6 and 7 (see W. X 1, p.~127), and other matters besides. Now let \(R\) be a primitive \(e^{\mathrm{th}}\) root of unity and set
\[
\begin{gathered}
\relax[r,R^i]=r+R^i r^g+R^{2i}r^{g^2}+\ldots+R^{(p-2)i}r^{g^{p-2}},\\
(i=1,2,\ldots,e-1),
\end{gathered}
\]
which can also be written
\[
\begin{gathered}
\relax[r,R^i]=\eta_0+R^i\eta_1+R^{2i}\eta_2+\ldots+R^{(e-1)i}\eta_{e-1}\\
(i=1,2,\ldots,e-1).
\end{gathered}
\]
We then find
\[
[r,R^i]^e=T_i,
\] \Xleaf{en}{orig}{45}{I 38}\ArithmeticHead{38}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}where \(T_i\) can be taken as known as soon as the root \(R\) is known. By solving these \(e-1\) pure equations of the \(e^{\mathrm{th}}\) degree and making use of the equation \([r,1]=-1\), we get at once
\[
\eta_0=\frac1e\bigl(-1+\sqrt[e]{T_1}+\sqrt[e]{T_2}+\ldots+\sqrt[e]{T_{e-1}}\bigr),
\]
that is, the solution of the equation \(X_e=0\), and the remaining auxiliary equations are solved in a similar way. We can bring the number of possible values of this formula down to just the right number by noting that in general the expression
\[
[r,R^i]\mathbin{.}[r,R]^{e-i}=T^{(i)}
\]
is also a known quantity, so that the preceding formula can also be put in the form
\[
\eta_0=\frac1e\biggl(-1+\sqrt[e]{T_1}+\frac{T^{(2)}}{T_1}\mathbin{.}(\sqrt[e]{T_1})^2+\ldots+\frac{T^{(e-1)}}{T_1}\mathbin{.}(\sqrt[e]{T_1})^{e-1}\biggr),
\]
from which the remaining periods \(\eta_1,\eta_2,\ldots,\eta_{e-1}\) then follow if we give the one root that still appears all its values. It could only have been by mistake, as \textsc{Gauss} pointed out (W. II, p.~249), that \textsc{Lagrange}\begingroup\GPbothways{en-64}\footnote{\textit{Traité de la résolution des équations numériques}, 2nd ed., 1808, Note XIV, art. 41, Oeuvres VIII, p.~367.}\endgroup{} called the former formula the better one. The doubt that arises here, whether \(T_1=[r,R]\) is indeed nonzero, can be dispelled, as \textsc{Gauss} already remarked, though he gave no proof. In a memoir dating from 1808 (W. II, p.~265, Remarks), \textsc{Gauss} (W. II, p.~252) also gave the expression as a sum, later derived by \textsc{Jacobi} and others, for the quotient
\[
\frac{[r,R^i]\mathbin{.}[r,R^k]}{[r,R^{i+k}]},
\]
and in particular the formula
\[
[r,R^i]\mathbin{.}[r,R^{-i}]=(-1)^i\mathbin{.}p.
\]
He showed (W. II, p.~250) that to determine \(\sqrt[e]{T_1}\), once the \(e^{\mathrm{th}}\) roots of unity are brought in—that is, besides dividing the whole circumference into \(e\) equal parts—it suffices to divide a given angle into just as many equal parts \Xleaf{en}{orig}{46}{I 39}\ArithmeticHead{39}{R}{CYCLOTOMY.}\nobreak{}and to extract the square root of a known quantity. In particular, solving the cyclotomic equation \(X=0\) itself, that is, dividing the circle into \(p\) equal parts, requires only dividing the circle and an angle that is then given into \(p-1\) equal parts and extracting the square root of a known quantity, namely \(p\).

The roots of \(X=0\) that belong to one of the \(f\)-term periods \(\eta_i\) are roots of another equation of degree \(f\), whose coefficients can be expressed linearly in terms of the periods \(\eta_i\). Thus, once the latter are known, the expression \(X\) splits into \(e\) factors of the \(f^{\mathrm{th}}\) degree with coefficients that can be found by rational operations. For the two \(\frac{p-1}{2}\)-term periods \textsc{Gauss} found the equation
\[
x^2+x+\tfrac12\bigl(1-(-1)^{\frac{p-1}{2}}p\bigr)=0
\]
and the corresponding factorization
\[
4X=Y^2-(-1)^{\frac{p-1}{2}}pZ^2,
\]
where \(Y,Z\) are polynomials in \(x\) with integer coefficients. On that equation rest both proofs of the law of reciprocity in the A. R. (W. II, p.~234); according to \textsc{Gauss}'s diary entries (see No. 30 T.), he must therefore have known it before 2 September 1796. But from the derivation of this equation he also drew (D. A. art. 356) a new proof of the value of the quadratic character \(\left(\frac{-1}{p}\right)\), and here he was already led to the so-called \textsc{Gauss} sums, which will concern us later. Similarly, on 1 October 1796 he found the equation for the three \(\frac{p-1}{3}\)-term periods\begingroup\GPbothways{en-65}\footnote{This equation, the search for which is already indicated by other notes, such as those in \textsc{Leiste}, \textit{Arithm. u. Algebra}, at p.~8 and in \textsc{Hellwig}, \textit{Anfangsgründe der Mathematik} (see W. X 1, p.~111), is given by \textsc{Gauss} in a note in \textsc{Lambert}'s \textit{Tabellen} at p.~223 in the form
\[
z^3-3pz-p(9a-p-1)=0,
\]
where
\[
4p=3N^2+(9a-p-1)^2.
\]
}\endgroup, at first by induction (No. 39 T.), and then on 20 July 1797 (No. 67 T.) gave the proof of it that appears in art. 358 of the D. A., in the course of which the decomposition \Xleaf{en}{orig}{47}{I 40}\ArithmeticHead{40}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}\(4p=x^2+27y^2\) for primes of the form \(p=6n+1\) is found as a by-product. According to No. 135 of the \textit{diary}, on 10 May 1808 he reduced this proof to substantially simpler principles, without specifying those principles any further. Nor do his writings contain the factorization of \(X\) into four factors corresponding to the roots belonging to the \(\frac{p-1}{4}\)-term periods, which he went on to carry out in 1806 (according to No. 128 T.). All we have are the means for forming the auxiliary equation of the fourth degree needed for this, ready to hand in the discussion in arts. 15–20 of the first memoir on biquadratic residues, with which that equation is very closely connected, as \textsc{Gauss} himself remarked there in art. 22.

The dates given in this sketch make it clear that when \textsc{Gauss} announced his discovery about the seventeen-gon, in June 1796, he still lacked, as he himself said at the time, a whole series of essential theorems needed for a complete, logically sound theory of cyclotomy. We are hardly likely to go wrong, then, if we see that discovery as a lucky stroke, less the outcome of the general method than its source. Indeed, on 6 January 1819 \textsc{Gauss} writes to \textsc{Gerling} (see W. X 1, p.~125) that he had known in his first semester everything to do with dividing the roots into two periods, but that only early in the morning of 29 March 1796 did he succeed in seeing the connection of the roots with one another, i.e. the arithmetical principle of their cyclic ordering. And now, in the division into seventeen parts, repeatedly dividing the periods in two led him not only to a happy outcome but also to an understanding of the general method, whose success he could foresee with enough confidence to venture the notice mentioned above despite the gaps that remained.
\begin{center}\rule{.18\textwidth}{.3pt}\end{center}

\par
\Needspace{8\baselineskip}\Xleaf{en}{orig}{48}{I 41}\ArithmeticHead{41}{R}{THE ANALYSIS RESIDUORUM.}\HistoricalFoot{X\textsubscript{2}.}{6}
\begin{center}\bfseries II.\quad Gauss’s arithmetical treatises and posthumous papers.\end{center}
\begin{center}\bfseries a.\quad\textls[100]{The Analysis Residuorum.}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 16.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}We naturally follow the D. A. with the investigations of the A. R., which \textsc{Gauss} had planned to develop further as a continuation of the D. A. The first part of the A. R. (W. II, pp.~199–211) shows how to solve the binomial congruence \(x^n\equiv1\) for a prime modulus \(p\). We may assume that \(n\) is a divisor of \(p-1\) and is a prime power; if \(\varphi(n)=a^\alpha b^\beta\ldots\), then solving the congruence reduces to solving \(\alpha\) congruences of degree \(a\), \(\beta\) congruences of degree \(b,\ldots\). For prime \(n\) this can be shown just as for the equation \(x^n=1\). Let \(r\) be a primitive root of
\[
x^n\equiv1\ (\mathrm{mod.}\ p),
\]
\(\rho\) a primitive root of
\[
x^{\varphi(n)}\equiv1\ (\mathrm{mod.}\ n),
\]
and let \(\varphi(n)=e\mathbin{.}f\). If we form the periods
\[
\begin{gathered}
\eta_i=r^\rho+r^{\rho^{e+i}}+r^{\rho^{2e+i}}+\ldots+r^{\rho^{(f-1)e+i}},\\
(i=0,1,2,\ldots,e-1),
\end{gathered}
\]
then
\[
\eta_i\eta_k\equiv C+m_0\eta_0+\ldots+m_{e-1}\eta_{e-1}\ (\mathrm{mod.}\ p),
\]
where \(C\) and the \(m\) denote integers. If we then set \(e=e'f'\) and split \(\eta_i\) into smaller periods
\[
\eta_i=\eta'_{0i}+\eta'_{1i}+\ldots+\eta'_{e'-1,i},
\]
the sum
\[
\eta'_{0h}\mathbin{.}\eta'_{0k}+\eta'_{1h}\mathbin{.}\eta'_{1k}+\ldots+\eta'_{e'-1,h}\mathbin{.}\eta'_{e'-1,k}
\]
is a linear function of the \(\eta_i\). Thus, once the latter are known, we can form the power sums \Xleaf{en}{orig}{49}{I 42}\ArithmeticHead{42}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}
\[
\eta_{0i}'{}^m+\eta_{1i}'{}^m+\ldots\eta_{e-1,i}'{}^m
\]
and use them to form a congruence whose roots are the smaller periods. Continuing this procedure gives the result mentioned above. Here we must bear in mind that the other periods can be found from a single period \(\eta_0\) by means of linear congruences of the form
\[
\begin{gathered}
\eta_0^h\equiv C_h+m_0^{(h)}\eta_0+m_1^{(h)}\eta_1+\ldots+m_{e-1}^{(h)}\eta_{e-1}\\
(h=0,1,2,\ldots,e-1),
\end{gathered}
\]
provided that the determinant of these congruences is not divisible by \(p\). If his diary entry of 21 July 1797 (No. 68 T.) refers to this point, \textsc{Gauss} found a way to fill the gap that remains here by drawing on the theory of congruences taken with respect to a prime power modulus; how he did it, however, does not come to light.

From the particular congruence \(x^n\equiv1\), \textsc{Gauss} turns (W. II, pp.~212–242) to congruences of higher degree in general,
\[
F(x)\equiv0\ (\mathrm{mod.}\ p).
\]
Since finding a root of one of these is only a special case of the general problem of breaking the function \(F(x)\ (\mathrm{mod.}\ p)\) down into its simplest factors, we are led to investigations entirely analogous to those of the theory of rational integers, with the polynomials \(F(x)\) taking the place of those integers. \textsc{Dedekind}\begingroup\GPbothways{en-66}\footnote{\textsc{Crelle}'s Journal für Mathematik \textbf{54} (1857), p.~1.}\endgroup{} later developed the theory systematically along these lines, after \textsc{Schönemann}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-67}\footnote{\textsc{Crelle}'s Journal für Mathematik \textbf{31} (1846), p.~269; \textbf{32} (1846), p.~93.}\endgroup\endgroup{} had already built it on different foundations.

\textsc{Gauss}'s presentation follows more nearly \textsc{Dedekind}'s path and already gives most of the general theorems that Dedekind reached. Once divisibility has been defined for a function \(F(x)\ (\mathrm{mod.}\ p)\), the  \Xplace{en-bachmann-term}\hyperlink{bachmann-terms}{prime functions} emerge as the basic elements into which every other function factors uniquely. For relatively prime functions \(A(x),B(x)\), other \Xleaf{en}{orig}{50}{I 43}\ArithmeticHead{43}{R}{THE ANALYSIS RESIDUORUM.}\nobreak{}functions \(C(x),D(x)\) can be found such that
\[
A(x)\mathbin{.}C(x)+B(x)\mathbin{.}D(x)\equiv1\ (\mathrm{mod.}\ p)
\]
(see the entry of 19 August 1796, No. 27 T.). The number of incongruent functions of the \(m^{\mathrm{th}}\) degree \((\mathrm{mod.}\ p)\) is \(p^m\). On 26 August 1797 (No. 75 T.) \textsc{Gauss} found a very simple analytical way to determine the number \((m)\) of incongruent prime functions of the \(m^{\mathrm{th}}\) degree, using a generating function, after finding it previously in two more roundabout ways, one of which is given in the manuscript of the A. R. He thus found the formula
\[
p^m=\textstyle\sum d\mathbin{.}(d),
\]
in which the sum runs over all divisors \(d\) of \(m\) and from whose inversion \((m)\) follows. When \(m\) is taken to be prime, this formula yields a new proof of \textsc{Fermat}'s theorem.

\HistoricalFoot{}{6*}
\Needspace{6\baselineskip}\begin{center}\bfseries 17.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}For \textsc{Gauss}, the answer to the question of the divisors of a function \((\mathrm{mod.}\ p)\)—the basic problem of the theory of congruences taken with respect to a double modulus or, in \textsc{Kronecker}'s terminology, a modular system of the second stage—rests on a series of lemmas. On the one hand, he shows how, for an equation \(P(x)=0\), to form the other equation \(P_p(x)=0\), whose roots are the \(p^{\mathrm{th}}\) powers of the roots of the first; and he gives the theorem, which he found on 18 August 1796 (No. 26 T.), that \(P_p(x)\equiv P(x)\ (\mathrm{mod.}\ p)\) when \(p\) is a prime. On the other hand, he shows that for every function \(P(x)\) other than \(x\) there is a least exponent \(\nu\) for which \(x^\nu-1\ (\mathrm{mod.}\ p)\) is divisible by \(P(x)\); and \(\nu\) is a divisor of \(p^m-1\) if \(P(x)\) is a prime function of degree \(m\). Every such prime function thus divides the function \(x^{p^m-1}-1\) \((\mathrm{mod.}\ p)\); for example, every first-degree prime function other than \(x\) divides the expression \(x^{p-1}-1\), and with that \textsc{Fermat}'s theorem is proved once more.

It follows from these results, on the one hand, that \(x^{p^m-1}-1\ (\mathrm{mod.}\ p)\) is congruent to the product of all the incongruent prime functions other than \(x\) \Xleaf{en}{orig}{51}{I 44}\ArithmeticHead{44}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}whose degrees divide \(m\); on the other hand, \(x^\nu-1\) can have only such primitive prime divisors \((\mathrm{mod.}\ p)\)—that is, prime divisors that do not divide any similar expression of smaller degree—as have degree \(m\) equal to the exponent to which \(p\ (\mathrm{mod.}\ \nu)\) belongs, so that \(p^m\equiv1\ (\mathrm{mod.}\ \nu)\) (No. 30 T.). On this basis, for any function \(x^\nu-1\) we can not only find the number of its prime divisors of a given degree (art. 360, W. II, p.~230) but also give a method for finding the (primitive) prime divisors themselves. For this we use, on the one hand, the theorem \textsc{Gauss} reached on 30/31 August 1797 (Nos. 76, 77 T.): every symmetric polynomial in the quantities
\[
x,x^p,x^{p^2},\ldots,x^{p^{m-1}}
\]
is congruent to an integer with respect to the double modulus \(p,P(x)\), where \(P(x)\) denotes a prime function of the \(m^{\mathrm{th}}\) degree, and the coefficients of \(P(x)\) are congruent to the elementary symmetric functions of those powers. On the other hand, we use the division of the powers \(x^\alpha,x^\beta,\ldots\), where \(\alpha,\beta,\ldots\) denote the numbers \(<\nu\) relatively prime to \(\nu\), into periods like those of the cyclotomic equation. These periods are determined by congruences that can be solved \((\mathrm{mod.}\ p)\) as long as the periods are still made up of periods of the form
\[
x^k+x^{kp}+x^{kp^2}+\ldots+x^{kp^{m-1}}.
\]

Much earlier, \textsc{Gauss} had recognized the connection between these investigations and the fundamental theorem (13 August 1796, No. 23 T.); in fact, on 2 September 1796 (No. 30 T.), applying his methods to the case where \(\nu\) is an odd prime led him to two new proofs of that law, the second of which in a sense reverses the course taken by the first. A note in \textsc{Gauss}'s posthumous papers (Ea 5, printed in W. X 1, p.~114) undoubtedly dates from before the latter day. In it, concerning the equation whose roots are the \(e\) periods of \(f\) terms of \(p^{\mathrm{th}}\) roots of unity, he underlines, under the heading ``the golden theorem'', the theorem: ``this equation is possible for every prime modulus \(=\sqrt[f]{1}\ (\mathrm{Mod.}\ p)\)'', i.e. one that belongs to the exponent \(f\ (\mathrm{mod.}\ p)\). The theorem is already recorded in \textsc{Leiste} at page 108 (W. X 1, p.~115) as a general theorem to be proved. The source from which the two proofs just mentioned of the \Xleaf{en}{orig}{52}{I 45}\ArithmeticHead{45}{R}{THE LATER PROOFS OF THE FUNDAMENTAL THEOREM.}\nobreak{}law of reciprocity spring is only a special case of this general theorem; that explains why \textsc{Gauss}, in his \textit{diary} on 27 June 1796 (No. 16 T.), also uses the expression golden theorem for the fundamental theorem.

The A. R. ends with a few theorems with which \textsc{Gauss} began extending the theory of factoring functions to the case where the modulus is a prime power or, more generally, an arbitrary composite number (Nos. 77, 78 T., end of August 1797), and reducing those cases to the simpler case of a prime modulus (9 September 1797, No. 79 T.). Here he seems to have found the means to overcome certain difficulties that the simpler case still presented (see art. 251, W. II, p.~209; art. 363, at the end, W. II, p.~232).

\Needspace{13\baselineskip}\begin{center}\textls[100]{b. The later proofs of the fundamental theorem (1808–1818).}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 18.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}After the D. A., \textsc{Gauss} first published the three memoirs: \textit{Theorematis arithmetici demonstratio nova} (Comm. Gotting. \textbf{16}, 1808, presented on 15 January); \textit{Summatio quarundam serierum singularium} (Comm. Gotting. rec. \textbf{1}, 1811, presented on 24 August 1808); \textit{Theorematis fundamentalis in doctrina de residuis quadraticis demonstrationes et ampliationes novae} (ibid. \textbf{4}, 1818, presented on 10 February 1817). They contain four new proofs of the fundamental theorem. The second memoir grew directly out of cyclotomy, as did the \textit{Disquisitionum circa aequationes puras ulterior evolutio}, which it was originally meant to continue (see W. II, p.~265, remarks). There, in art. 356 of the D. A., we already find the so-called \textsc{Gauss} sums, which can be written in the general form
\[
W_q=\sum_{i=0}^{n-1}r^{qi^2},
\]
where we set
\[
r=\cos\frac{2\pi}{n}+\sqrt{-1}\sin\frac{2\pi}{n},
\]
and whose value in the case of an odd prime \(n\) is given there up to the sign of a square root. Even \Xleaf{en}{orig}{53}{I 46}\ArithmeticHead{46}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}without settling that sign, \textsc{Gauss} saw here, as early as mid-May 1801 (No. 118 T.), a new route to a proof of the law of reciprocity. But finding the sign itself turned out to be as fascinating a problem as it was difficult, and it took four years to solve. In several places (W. II, pp.~16, 156; No. 123 T.), but with particular vividness in a letter to \textsc{Olbers} from September 1805 (W. X 1, p.~25), \textsc{Gauss} described the struggles the problem cost him, until at last—like a bolt of lightning, and without his being able to say what had brought it on—the liberating idea came to him (30 August 1805, No. 123 T.). The solution rests on the one hand on rewriting the sum \(W_q\) as a product, and on the other on the properties of the two curiously constructed series
\[
f(x,m)=\sum_{i=0}^{\infty}(-1)^i\mathbin{.}(m,i),\quad F(x,m)=\sum_{i=0}^{\infty}x^{\frac{i}{2}}\mathbin{.}(m,i),
\]
where
\[
(m,i)=\frac{(1-x^m)(1-x^{m-1})\ldots(1-x^{m-+1})}{(1-x)(1-x^2)\ldots(1-x^i)},
\]
each of which can be used to make that transformation. Among other things their properties yield the formula important in additive number theory
\[
\prod_{i=1}^{\infty}\frac{1-x^{2i}}{1-x^{2i-1}}=1+\sum_{i=1}^{\infty}x^{\frac{i(i-1)}{2}},
\]
as well as, for odd \(n\), the equation
\[
W_q=(r^q-r^{-q})(r^{2q}-r^{-2q})\ldots(r^{(n-2)q}-r^{-(n-2)q}),
\]
and from this, for odd \(n\),
\[
W_1=+\sqrt{(-1)^{\frac{n-1}{2}}\mathbin{.}n},
\]
whereas \(W_1=+(1+i)\sqrt{n}\) or is zero according as \(n\equiv0\) or \(n\equiv2\) (mod. 4). Furthermore, when \(n\) is an odd prime, one has in general
\[
W_q=\left(\frac{q}{n}\right)\mathbin{.}\sqrt{(-1)^{\frac{n-1}{2}}\mathbin{.}n}.
\] \Xleaf{en}{orig}{54}{I 47}\ArithmeticHead{47}{R}{THE LATER PROOFS OF THE FUNDAMENTAL THEOREM.}\nobreak{}But if \(n=abc\ldots\) is a product of distinct odd primes, the relation
\[
W_1=\prod_{a,b,c,\ldots}\biggl(1+r^{\frac{n^2}{a^2}}+r^{4\frac{n^2}{a^2}}+\ldots+r^{(a-1)^2\frac{n^2}{a^2}}\biggr)
\]
holds. From it we get the following theorem: the number of the \(a,b,c,\ldots\) for which the corresponding \(\frac{n}{a},\frac{n}{b},\frac{n}{c},\ldots\) are nonresidues is even or odd according as the number \(\nu\) of the numbers \(a,b,c,\ldots\) that have the form \(4\mu+3\) is congruent to \(0,1\) or \(2,3\) (mod. 4). If \(n\) is taken to be the product of just two such primes, the law of reciprocity follows from this. Similar considerations also yield the two supplementary theorems.

At the beginning of his memoir, \textsc{Gauss} describes the sums \(W_q\) as a rich source of investigations, which he promises to present elsewhere. We may leave open whether \textsc{Gauss} meant here the relations of these sums to the \(\theta\)-series, which, judging by passages found among the posthumous papers\begingroup\GPbothways{en-68}\footnote{See in particular W. III, pp.~433~ff. and the supplements to analysis in W. X 1, pp.~145~ff.; cf. also L. \textsc{Schlesinger}'s paper ``Über Gauss’ Arbeiten zur Funktionentheorie'' further below.}\endgroup, were not unknown to him. More likely he meant the continuation of the \textit{Disquisitionum circa aequationes puras ulterior evolutio} that begins with art. 19 and soon breaks off (W. II, pp.~263–65), though he may also have meant the second of the two proofs of the fundamental theorem in the third of the memoirs mentioned above. It too comes from cyclotomy, but \textsc{Gauss} presents it in a form that brings it closer to the theory of higher congruences. If \(g\) denotes a primitive root for the odd prime \(p\) and \(\xi\) the expression
\[
x-x^g+x^{g^2}-\ldots-x^{g^{p-2}},
\]
it can be shown that \(\xi^2-(-1)^{\frac{p-1}{2}}\mathbin{.}p\), and hence also, if \(q\) denotes another odd prime,
\[
\xi^{q-1}-(-1)^{\frac{p-1}{2}\mathbin{.}\frac{q-1}{2}}\mathbin{.}p^{\frac{q-1}{2}},
\]
is divisible by \(\frac{1-x^p}{1-x}\), as is \Xleaf{en}{orig}{55}{I 48}\ArithmeticHead{48}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}
\[
x^q-x^{qg}+x^{qg^2}-\ldots-x^{qg^{p-2}}-\left(\frac{q}{p}\right)\mathbin{.}\xi.
\]
Combining these facts with the congruence
\[
x^q-x^{qg}+x^{qg^2}-\ldots-x^{qg^{p-2}}\equiv\xi^q\ (\mathrm{mod.}\ q)
\]
leads us directly to the law of reciprocity.

\Needspace{6\baselineskip}\begin{center}\bfseries 19.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The other two proofs of the law of reciprocity rest on a substantially different, entirely elementary foundation. As \textsc{Gauss} says (W. II, pp.~50, 161), we owe them to his efforts to come to grips with the analogous theorems in the theory of cubic and biquadratic residues. Presumably the division he encountered in this work, of the residues for a given modulus into thirds or quarters of their total number, led him to split the least absolute residues (mod. \(p\)) into the two halves, positive and negative. By combining this with \textsc{Euler}'s criterion he reached the important theorem known as \textsc{Gauss}'s lemma, which reads as follows: if \((q,p)\) counts the numbers
\[
q,2q,3q,\ldots,\frac{p-1}{2}q
\]
whose least absolute residues (mod. \(p\)) are negative, then
\[
q^{\frac{p-1}{2}}\equiv(-1)^{(q,p)}\ (\mathrm{mod.}\ p).
\]
In the first of those proofs (in the memoir of January 1808), the number \((q,p)\), which \textsc{Gauss} called the ``decident'', is found using the function \([x]\), which \textsc{Gauss} introduces at this point and which denotes the greatest integer no greater than \(x\). Since then this function has given rise to all manner of investigations in the work of \textsc{Kronecker} and younger mathematicians. \textsc{Gauss}'s argument rests essentially on finding the ``decident'' by means of the relation
\[
(q,p)=\sum_i\left[\frac{2iq}{p}\right]-2\mathbin{.}\sum_i\left[\frac{iq}{p}\right],
\] \Xleaf{en}{orig}{56}{I 49}\ArithmeticHead{49}{R}{THE LATER PROOFS OF THE FUNDAMENTAL THEOREM.}\HistoricalFoot{X\textsubscript{2}.}{7}\nobreak{}where \(i=1,2,\ldots,\frac{p-1}{2}\), and on the property of the function in question expressed by the equation
\[
\sum_{i=1}^n[ix]+\sum_{k=1}^{[nx]}\left[\frac{k}{x}\right]=n\mathbin{.}[nx].
\]
With its help one can show that each of the expressions
\[
L=(q,p)+\sum_{i=1}^{\frac{p-1}{2}}\left[\frac{iq}{p}\right],\quad M=(p,q)+\sum_{k=1}^{\frac{q-1}{2}}\left[\frac{kp}{q}\right]
\]
is an even number and that
\[
L+M=(q,p)+(p,q)+\frac{(p-1)(q-1)}4,
\]
from which the law of reciprocity follows at once.

The second of those proofs (in the memoir of 1818) starts from the same lemma of \textsc{Gauss}. It finds the relation that the law requires between the two decidents \((p,q),\ (q,p)\) by sorting the numbers \(\gamma=1,2,3,\ldots,\frac{pq-1}{2}\) into eight groups according to the signs of \(\mathfrak{R}\left(\frac{\gamma}{p}\right),\ \mathfrak{R}\left(\frac{\gamma}{q}\right)\), where \(\mathfrak{R}(x)\) is \textsc{Kronecker}'s symbol for the difference between \(x\) and the nearest integer. It then uses the relations between the numbers of entries in the individual groups, from which we can conclude that, of the three numbers \((p,q),\ (q,p),\ \frac{(p-1)(q-1)}4\), either just one or all three are even.

These proofs are followed, finally, by a simple algorithm for finding the quadratic character of one number relative to another. It rests on \textsc{Euclid}'s algorithm and on the equation
\[
\varphi(a,b)+\varphi(b,a)=a'\mathbin{.}b',
\]
in which \(a'=\left[\frac{a}{2}\right],\ b'=\left[\frac{b}{2}\right]\) and
\[
\varphi(a,b)=\sum_{i=1}^{a'}\left[\frac{ib}{a}\right].
\]

\par
\Needspace{8\baselineskip}\Xleaf{en}{orig}{57}{I 50}\ArithmeticHead{50}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETICAL WORKS.}
\Needspace{6\baselineskip}\begin{center}\bfseries 20.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Let us take one more look at the chronology of \textsc{Gauss}'s eight proofs of the fundamental theorem. If we date them by the time of their publication and number them accordingly, as \textsc{Gauss} does in his publications, we have
\begin{center}\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rllccr@{}}
Proof & I & (D. A. art. 135 sqq, W. I, p.~104) & of & the year & 1801\\
„ & II & (ibid. art. 262, W. I, p.~292) & „ & „ & 1801\\
„ & III & (Comm. Gotting. \textbf{16}, W. II, p.~1) & „ & „ & 1808\\
„ & IV & (Comm. Gott. rec. \textbf{1}, W. II, p.~9) & „ & „ & 1811\\
„ & V and VI & (Comm. Gott. rec. \textbf{4}, W. II, p.~47) & „ & „ & 1818\\
„ & VII and VIII & (Posthumous papers, W. II, p.~234) & „ & „ & 1863.
\end{tabular}\end{center}\nopagebreak[4]
\noindent 
Of these proofs, I is the \textls[100]{first} in time and was found by \textsc{Gauss} on 8 April 1796 (No. 2 T.); proof II is the \textls[100]{second}, found on 27 June 1796 (No. 16 T.); proofs VII and VIII, which really make up only one complete proof, were found by \textsc{Gauss} no later than 2 September 1796 (No. 30 T.) and are explicitly designated the \textls[100]{third and fourth} in his posthumous papers (W. II, p.~234). Proof IV was found by \textsc{Gauss} as early as the middle of May 1801 (No. 118 T.) and counted there as the \textls[100]{fifth}. The remaining proofs, as noted, grew by his own account out of his efforts on cubic and biquadratic residues, which did not begin until 1805. The ``proof resting on wholly elementary principles'' dated 6 May 1807 in No. 134 T. is certainly proof III. A beginning of it, including in particular the formula given above for the decident \((q,p)\), already appears on p.~164 of Notebook 18, Bd, from October 1805, among \textsc{Gauss}'s posthumous papers (printed in W. X1, p.~26), before the note on the proof of the irreducibility of the general cyclotomic equation, hence before 12 June 1808.

In another notebook begun in September 1813 (21, Bg), pp.~6–8 contain a paper titled ``\textit{Dritter Beweis des Fundamentaltheorems bei den quadratischen Resten in einer neuen Einkleidung}'', dated 12 November, in any event in 1813 (printed in W. X1, p.~33), which ends with the words: ``In this guise the true nerve of the proof stands out more plainly than in the one in which it appears in the Göttingen Commentationes, vol. XVI''. Since in principle this paper is \Xleaf{en}{orig}{58}{I 51}\ArithmeticHead{51}{R}{THE LATER PROOFS OF THE FUNDAMENTAL THEOREM.}\HistoricalFoot{}{7*}\nobreak{}identical with proof V, and merely modifies it, differing only in the development of the argument, proof V too plainly arose from proof III only through a simplifying revision, and is therefore later. But since proofs V and VI are described (W. II, p.~50) as the ones promised nine years earlier, namely (W. II, p.~43) as the proofs already at hand when proof IV was made public (24 August 1808), proof V must date from between 6 May 1807 and 24 August 1808. The \textit{diary} makes no mention of it, nor of proof VI, whose date remains the least certain.

In proof III (W. II, p.~4) and in the notice of it (W. II, p.~153), \textsc{Gauss} mentions three proofs that he found after proof I and that ``presuppose very deep investigations, wholly different in their subject matter''; one of them, he says, is proof II. One of the other two is undoubtedly proof IV; the other cannot be proof V, which, as we said, is later than proof III and to which the description does not apply. The choice, then, is only between the double proof of the A. R. (the third and fourth proofs, which really make up a single ``complete proof'' only when taken together) and the closely related proof VI. One is inclined, contrary to \textsc{Kronecker}, to decide for the former, since surely it would seem strange for \textsc{Gauss} to have passed over it in silence. Depending on whether we take his reference to mean proof VI or not, that proof would be dated either before proof III, i.e. before 6 May 1807, or, like proof V, between then and 24 August 1808; in the latter case, whether it came before or after proof V must remain an open question.

In Notebook 21, Bg, from September 1813, the German version of proof V is also preceded, on pp.~4, 5, by a German version of proof VI (substantially in agreement with the Latin one), printed in W. X1, p.~28. This version is numbered as the \textls[100]{fifth} proof, the reverse of the order in the Commentationes, where it follows proof V and is designated the sixth proof. Since it was only in 1817 that \textsc{Gauss} made the Latin versions of these proofs in Comm. Gott. rec. \textbf{4} public, \Xleaf{en}{orig}{59}{I 52}\ArithmeticHead{52}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETICAL WORKS.}\nobreak{}one is inclined to suppose that the German versions give the original form of the proofs already at hand in 1808. The algorithm for finding the quadratic character of a number \(B\) relative to another, \(A\), with which the third memoir ends, is unlikely, on the other hand, to have been found before August 1808, since in the notebook from October 1805 it appears only on p.~213, after astronomical observations of that date.

\Needspace{7\baselineskip}\begin{center}\textls[100]{c. Cubic and Biquadratic Residues. Complex Integers.}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 21.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}As we have said, the last proofs of the law of reciprocity were prompted for the most part by the investigations that \textsc{Gauss} undertook into cubic and biquadratic residues, a natural direction for him to take once he had settled the theory of quadratic residues. In a letter to \textsc{Dirichlet} dated 30 May 1828 (W. II, p.~516), he has this to say about it: ``The whole investigation, whose material I have had in full for 23 years already, but the proofs of the main theorems (among which the one in the first memoir is not yet to be counted) for about 14 years'' etc.—If this puts the beginning of his investigations on the subject no later than 1805, that is precisely the year \textsc{Gauss} had repeatedly given for their beginning at an earlier time, when his memory was surely reliable (see W. II, pp.~50 and 161, \textit{Comm. prima}, W. II, p.~67 and p.~165 in the notice of it, \textit{Comm. secunda} W. II, p.~102). This need not conflict with diary entry No. 130 of 15 February 1807, ``theory of cubic and biquadratic residues begun'', for we may see in it the beginning of a systematic development or presentation of his results, which, to judge by Nos. 132, 133 T. and \textsc{Gauss}'s letter of 30 April 1807 to \textsc{Sophie Germain} (printed in W. X1, p.~70), had already reached a certain level. These results are finally found in two memoirs, the \textit{Theoria residuorum biquadraticorum, Comm. I u. II.} (Comm. Gotting. rec. \textbf{6}, 1828, presented on 5 April 1825 and \textbf{7}, 1832, presented on 15 April 1831). \textsc{Gauss} preferred this account to one of cubic \Xleaf{en}{orig}{60}{I 53}\ArithmeticHead{53}{R}{CUBIC AND BIQUADRATIC RESIDUES. COMPLEX INTEGERS.}\nobreak{}residues because the theory is more closely related to that of quadratic residues, though unfortunately the account was only published in part. The results must at first have come in quick succession, as the entries Nos. 131–133 T. of 17, 22, and 24 February show. No doubt these entries mark the discovery of the most important theorems of the \textit{Comm. prima}. These, in the main, are as follows.

If we restrict ourselves to the case of the primes \(p=4n+1\), the only case that presents difficulties, the numbers \(z\) incongruent modulo \(p\), which up to now were distinguished only as quadratic residues and nonresidues according as \(z^{\frac{p-1}{2}}\equiv+1\) or \(-1\) (mod. \(p\)), split in the theory of biquadratic residues into four classes \(A,B,C,D\) of \(\frac{p-1}{4}\) numbers each. They satisfy, in order, the congruences
\[
z^{\frac{p-1}{4}}\equiv1,f,f^2,f^3\ (\mathrm{mod.}\ p),
\]
in which \(f^2\equiv-1\) (mod. \(p\)); the classes \(A,C\) together are the quadratic residues, and \(B,D\) together are the quadratic nonresidues.

The \textit{Comm. prima} now shows which of these classes the numbers \(-1\) and \(2\) belong to. The former belongs to \(A\) or \(C\) according as \(p\equiv1\) or \(5\) (mod. 8). The number \(2\) is a quadratic nonresidue for moduli \(p\equiv5\) (mod. 8). But if \(p\equiv1\) (mod. 8), induction led \textsc{Gauss} to see a connection between the question and the decomposition \(p=\alpha^2+2\beta^2\): \(2\) belongs to \(A\) or \(C\) according as \(\alpha\equiv\pm1\) or \(\pm3\) (mod 8), a theorem that was not hard to prove.

This led \textsc{Gauss} to investigate whether a similar connection exists with the decomposition \(p=a^2+b^2\), possible for every prime \(p=4n+1\). It does indeed, but it lies deeper. To begin with, this decomposition is closely tied to the numbers \(m_k^{(h)}\) that arise in forming the quartic equation for the four \(\frac{p-1}{4}\)-term periods of \(p^{\mathrm{th}}\) roots of unity and that count the solutions \(t,u\) of the congruence
\[
1+g^{4t+h}\equiv g^{4u+k}\ (\mathrm{mod.}\ p),
\]
where \(g\) is a primitive root (mod. \(p\)). The relations among these numbers, together with the values of \(a,b\) in the decomposition \Xleaf{en}{orig}{61}{I 54}\ArithmeticHead{54}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}\(p=a^2+b^2\) they give, yield the theorem that \(2\) belongs to \(A,B,C,D\) according as
\[
\frac{b}{2}\equiv0,1,2,3\ (\mathrm{mod.}\ 4).
\]
The sign of \(b\), incidentally, and hence whether \(2\) belongs to one or the other of the classes \(B,D\), depends on the choice of \(f\) between the two roots of the congruence \(f^2\equiv-1\), i.e. on the choice of the primitive root \(g\). The congruence \(b\equiv af\) (mod. \(p\)) holds between \(a,b\) and \(f\), a fact that \textsc{Gauss} seems to have found (No. 133 T.) on 24 February 1807, and that allows the biquadratic character of the number \(2\) to be expressed also by the congruence
\[
b'^{\frac{a'b'}{2}}\equiv a'^{\frac{a'b'}{2}}\mathbin{.}2^{\frac{p-1}{4}}\ (\mathrm{mod.}\ p),
\]
where \(a',b'\) in the formula \(p=a'^2+b'^2\) are taken positive, with \(a'\) odd (W. II, p.~96). As a by-product, expanding
\[
(x^4+1)^{\frac{p-1}{4}}\ (\mathrm{mod.}\ p)
\]
gives \(a,b\) as the least absolute residues modulo \(p\) satisfying the congruences
\[
2a\equiv\frac{r}{s},\quad 2b\equiv\pm r^2\ (\mathrm{mod.}\ p),
\]
with
\[
s=1\mathbin{.}2\mathbin{.}3\ldots\frac{p-1}{4},\quad r=\frac{p+3}{4}\mathbin{.}\frac{p+7}{4}\ldots\frac{p-1}{2}.
\]
These give \(a\equiv1\) (mod. 4), which determines the sign of \(a\), whereas the sign of \(b\) cannot be decided straightaway (see below, p.~69). \textsc{Gauss} gave several more such theorems in a note among the posthumous papers printed in W. X1, p.~39.

\Needspace{6\baselineskip}\begin{center}\bfseries 22.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In his attempts to determine the biquadratic character of other numbers as well, \textsc{Gauss} was indeed led by induction to various individual results; but when it came to proving them and finding more general theorems, he was checked by difficulties that he had no way to overcome with \Xleaf{en}{orig}{62}{I 55}\ArithmeticHead{55}{R}{CUBIC AND BIQUADRATIC RESIDUES. COMPLEX INTEGERS.}\nobreak{}the resources of rational number theory. Then came the insight that set him free and at the same time laid the foundation for the most important field in all of modern number theory, the arithmetic of number fields: ``But we soon found that the principles of arithmetic used up to then by no means suffice for a general theory; on the contrary, that theory necessarily demands that the field of higher arithmetic be extended, as it were, infinitely far'' (W. II, p.~67). He invented the theory of complex integers.

\textsc{Gauss} had already formed views of his own on the legitimacy of complex quantities at the time of the D. A., and in art. 91 he held out the prospect of setting them out on another occasion—a promise he fulfilled in 1831 in the notice of the \textit{Comm. secunda} (W. II, pp.~174–178). Cyclotomy, and even more his investigations of lemniscatic functions, had pressed those quantities upon him ever more insistently; perhaps what he meant by the new field in analysis in entry No. 95 T. of October 1798 was the theory of functions of a complex variable.

It was thus natural for him to consider complex integers as well. But we are probably not mistaken in seeing the source of the idea of making them the basis of the theory of cubic and biquadratic residues in the connection \textsc{Gauss} had recognized between the biquadratic character of the number 2 and the representation \(p=a^2+b^2\), and likewise between its cubic character and the representation \(4p=a^2+27b^2\) (No. 133 T.), i.e. representations of \(p\) as the norm of complex integers. The use of these complex factors of \(p\) also emerges as fundamental in the manuscript fragments on cubic and biquadratic residues printed in W. VIII, pp.~5–14, with explanations by \textsc{Fricke}. They date from about the same time as diary entries Nos. 130–133, i.e. from February 1807.

\textsc{Gauss}'s attempts to find new proofs of the quadratic fundamental theorem also fall in this period. He hoped that these proofs might be extended to the higher domain, and the hope did not deceive him, for the attempts led him to \textsc{Gauss}'s lemma, whose extension to the domain of complex numbers \(a+bi\) forms the basis of his proofs on the subject.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{63}{I 56}\ArithmeticHead{56}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}
\noindent\hspace*{\parindent}Alongside his inductive studies, \textsc{Gauss} was now occupied by a variety of attempts to compute the so-called decident of a number for a given modulus, or to divide the whole system of residues for a modulus into suitable quarters, and so on. We can see this from the fragments explained by \textsc{Schering} and dated to the period after 1811 (W. II, pp.~313–85), and from other handwritten notes among the posthumous papers that probably precede them (in Ec 3, printed in W. X1, p.~56, and in Notebook 18, Bd, from October 1805, pp.~248–256). It was probably in the course of such attempts that \textsc{Gauss} was also led to the theorem printed from his posthumous papers in W. X1, p.~51, which is closely related to another theorem of \textsc{Gauss}'s reported by M. A. \textsc{Stern}\begingroup\GPbothways{en-69}\footnote{Göttinger Nachrichten 1869, p.~330. \textsc{Stern}'s note is printed further below as an appendix to the present paper.}\endgroup.

It is surprising that nowhere in his \textit{diary} does \textsc{Gauss} mention the introduction of complex numbers, a step in arithmetic that he himself recognized as so important. We might be inclined to interpret Nos. 144, 145 T. of 23 October 1813 in that sense; but they could not possibly refer to his first use of complex numbers, which, as noted, dates much further back. At most they might refer to his making those numbers the systematic foundation of the general theory of biquadratic residues, as set out in the \textit{Comm. secunda}. It seems more likely to us, however, that \textsc{Gauss} had now found in this theory the means to prove the main theorems (as distinct from the theorem on the biquadratic character of the number 2), whose proofs, as he writes in the letter to \textsc{Dirichlet} mentioned above, he found at just about this time. To be sure, according to his notice of the \textit{Comm. secunda} of 23 April 1831 (see W. II, p.~173), he had already known those proofs ``for 20 years'', but we should probably take that as a rounded figure. Perhaps, though, Nos. 144, 145 of the \textit{diary} can also be read as saying that \textsc{Gauss} found the means for those proofs in cyclotomy, if not actually, like \textsc{Eisenstein}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-70}\footnote{\textsc{Crelle}'s Journal für Mathematik \textbf{30} (1846), p.~185.}\endgroup\endgroup, in the division of the lemniscate. The final diary entry that follows, No. 146, the only one that mentions the complex numbers \(a+bi\), might lend the latter view some support.

\par
\Needspace{8\baselineskip}\Xleaf{en}{orig}{64}{I 57}\ArithmeticHead{57}{R}{CUBIC AND BIQUADRATIC RESIDUES. COMPLEX INTEGERS.}\HistoricalFoot{X\textsubscript{2}.}{8}
\Needspace{6\baselineskip}\begin{center}\bfseries 23.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss} had reserved the presentation of his proofs of the principal theorems on biquadratic residues for a third memoir, which, however, was never written. The second merely states the general quadratic law of reciprocity (W. II, p.~130) and the general biquadratic law of reciprocity (W. II, p.~138), which holds between two (primary) complex primes, and proves the so-called supplementary theorem, which determines the biquadratic character of \(1+i\) and its so-called associates. This is preceded by an arithmetic of the complex numbers \(a+bi\) that runs entirely parallel to the arithmetic of rational numbers, only it is correspondingly richer. It is based on \textsc{Euclid}'s procedure for finding the greatest common divisor of two such numbers; from this follows the unique factorization of every complex number into what are called primary prime factors. Apart from \(1+i\), there are two kinds: the real primes \(q\equiv3\) (mod. 4) and the conjugate complex factors of the real primes \(p\equiv1\) (mod. 4).

From the generalized form of \textsc{Fermat}'s theorem, according to which, if \(\pi\) is a complex prime and \(n\) denotes its norm, every complex number \(\kappa\) not divisible by \(\pi\) satisfies the congruence
\[
\kappa^{n-1}\equiv1\ (\mathrm{mod.}\ \pi),
\]
comes a division of all the residues modulo \(\pi\) into four classes of the same size, according as
\[
\kappa^{\frac{n-1}{4}}\equiv1,i,-1,-i\ (\mathrm{mod.}\ \pi);
\]
asking which of these classes a given number belongs to is asking what its biquadratic character is. If, however, we divide all the residues into four groups \(C,C',C'',C'''\) so that the numbers in the other groups are formed from the numbers \(r\) in group \(C\) by multiplying by \(i,-1,-i\), in that order, and if further \(\kappa\) is a complex number not divisible by \(\pi\) and \(c,c',c'',c'''\) denote, in order, the numbers of residues of the products \(\kappa r\) that belong to the groups \(C,C',C'',C'''\), then we have the congruence \Xleaf{en}{orig}{65}{I 58}\ArithmeticHead{58}{L}{BACHMANN, ON GAUSS'S NUMBER-THEORETIC WORKS.}
\[
\kappa^{\frac{n-1}{4}}\equiv i^{c'+2c''+3c'''}\ (\mathrm{mod.}\ \pi),
\]
which is plainly the analog of \textsc{Gauss}'s lemma. Together with the properties of the expression \(\varphi(a,b)\), which already occurs in Comm. Gotting. rec. \textbf{4} (W. II, p.~61), it suffices to deduce the biquadratic character of \(1+i\).

As we have noted, \textsc{Gauss} did not publish a proof of the fundamental theorem on biquadratic residues. All the more interesting, then, is the discovery among his posthumous papers (in Ec 3, printed in W. X1, p.~65) of a hasty sketch, written on four octavo pages, of a complete proof based on cyclotomy and corresponding to proof VI of the quadratic law of reciprocity. The sketch seems to date from a later period, perhaps prompted by \textsc{Eisenstein}'s work on the subject\begingroup\GPbothways{en-71}\footnote{\textsc{Crelle}'s Journal für Mathematik \textbf{28}, 1844, pp.~53 and 223.}\endgroup; here \textsc{Gauss} too uses \textsc{Eisenstein}'s symbol \(\left[\frac{\kappa}{m}\right]\) for the biquadratic character of \(\kappa\) modulo \(m\) when \(m\) is a complex prime, whereas in the more general case of a composite number \(m\) he uses the symbol \(\left(\frac{\kappa}{m}\right)\). It almost certainly contains what, according to a statement \textsc{Eisenstein} made to \textsc{Riemann} and \textsc{Riemann} passed on to \textsc{Schering}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-72}\footnote{See \textsc{Schering}, Göttinger Nachrichten 1879, p.~384.}\endgroup\endgroup, \textsc{Gauss} told \textsc{Eisenstein} by letter. Here the law is stated in a slightly different form from that in the \textit{Comm. secunda}: if \(m=a+bi,\ M=A+Bi\) are two odd complex numbers with no common divisor and \(a,A\) are odd, then
\[
\left(\frac{m}{M}\right)=i^{\frac12 bB}\mathbin{.}\left(\frac{M}{m}\right).
\]
Elsewhere in the posthumous papers (in Ec 2) there are several other formulations of the law, of which one may be given here. If \(m=a+bi,\ m'=a'+b'i\) denote two distinct odd complex primes, with \(a,a'\) odd, and we set
\[
m'^{\frac14(a^2+b^2-1)}\equiv i^\mu\ (\mathrm{mod.}\ m),\quad m^{\frac14(a'^2+b'^2-1)}\equiv i^{\mu'}\ (\mathrm{mod.}\ m'),
\]
then
\[
\mu-\mu'-\tfrac12\bigl((a'-1)b+(a-1)b'+bb'\bigr)\equiv0\ (\mathrm{mod.}\ 4).
\]
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{66}{I 59}\ArithmeticHead{59}{R}{CUBIC AND BIQUADRATIC RESIDUES. COMPLEX INTEGERS.}\HistoricalFoot{}{8*}
\noindent\hspace*{\parindent} An essentially identical formulation also appears on p.~24 of Notebook 21, Bg, begun in September 1813 (printed in W. X1, p.~55), that is, after proofs V and VI of the quadratic law of reciprocity, which are also written down there (W. X1, pp.~33 and 28). It thus presumably dates from after 12 November 1813 as well, which agrees well enough with what \textsc{Gauss} says in the letter to \textsc{Dirichlet} mentioned earlier.

\Needspace{6\baselineskip}\begin{center}\bfseries 24.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The fragments mentioned earlier (W. VIII, pp.~5–14) give us our only inkling of what \textsc{Gauss} worked out in the theory of cubic residues, which from the outset he pursued alongside that of biquadratic residues. Those printed on pp.~5–8 are found in a notebook (Al) among the posthumous papers, headed \textit{Sacred to Urania} and begun in November 1802, immediately after astronomical and magnetic calculations that use observations extending into 1805; so they were probably written down not much later. In these fragments \textsc{Gauss} both connected the cubic character of a number (mod. \(p\)) with the possibility of representing \(p\) by certain binary quadratic forms and showed how to determine that character by cyclotomy. Thus, besides a similar theorem on biquadratic residues, he gives the following statement (W. VIII, p.~7): Let \(p\equiv1,\ q\equiv\pm1\) (mod. 3) be two distinct primes, and with the paired signs taken correspondingly, set
\[
(a+3b\sqrt{-3})^{\frac{q\mp1}{3}}\equiv A\pm B\sqrt{-3}\ (\mathrm{mod.}\ q);
\]
according to which of the three possible cases
\[
B\equiv0,\ B\equiv A,\ B\equiv-A\ (\mathrm{mod.}\ q)
\]
holds, we then have
\[
q^{\frac{p-1}{3}}\equiv1,\ -\frac12-\frac12\mathbin{.}\frac{a}{3b},\ -\frac12+\frac12\mathbin{.}\frac{a}{3b}\ (\mathrm{mod.}\ p).
\]

If we think of \(p\) as decomposed into its complex factors, this statement immediately yields the fundamental theorem on cubic residues for the case \Xleaf{en}{orig}{67}{I 60}\ArithmeticHead{60}{L}{BACHMANN, ON GAUSS'S NUMBER-THEORETIC WORKS.}\nobreak{}\(q\equiv-1\) (mod. 3). \textsc{Gauss}'s proof of it, however, found in Ec 1 of the posthumous papers and printed in W. VIII, p.~9, probably came later than the investigations just mentioned. It springs from the same circle of ideas as his proof VI of the quadratic law and the proof of the biquadratic law already mentioned, namely from the properties of the expression
\[
r+\rho r^g+\rho^2r^{g^2}+\ldots+\rho^{p-2}r^{g^{p-2}},
\]
where \(g\) is a primitive root (mod. \(p\)) and \(\rho\) denotes a cube root of unity. Since, according to \textsc{Fricke}'s explanations (W. VIII, p.~11), the cubic law of reciprocity as later proved by \textsc{Jacobi}\begingroup\GPbothways{en-73}\footnote{\textsc{Crelle}'s Journal für Mathematik \textbf{2} (1827), p.~66, Werke VI, p.~233.}\endgroup{} and \textsc{Eisenstein}\begingroup\GaussNewcommand{\thefootnote}{**)}\begingroup\GPbothways{en-74}\footnote{\textsc{Crelle}'s Journal für Mathematik \textbf{27}, p.~289; \textbf{28}, p.~28 (1844).}\endgroup\endgroup{} can be inferred from that statement for the case \(q\equiv+1\) (mod. 3) as well, \textsc{Gauss}'s method had already established the law indirectly in its full generality.

A further fragment (printed in W. VIII, p.~15) shows \textsc{Gauss} trying to extend the method of his proofs III and V to cubic residues by suitably dividing a complete residue system for a modulus into thirds, with the aid of a lattice. His diary entry of 6 January 1809 (No. 138 T.) shows that he must have succeeded along similar lines with a proof for the number three and a modulus \(p=3n+1\), and suggests that this last fragment was written before that date. On the other hand, it cannot have been written before August 1808, since in \textsc{Gauss}'s Notebook 18, Bd, of October 1805, it comes only on pp.~205–213, after astronomical observations from that month.

\Needspace{6\baselineskip}\begin{center}\bfseries 25.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Other manuscript notes, dating from about the same time, that is, from the last third of 1808 (see W. II, p.~398), deal more generally with the theory of the complex integers formed from a cube root of unity \(\rho\) (W. II, pp.~387–398).

If \(a+b\rho+c\rho^2\), where \(\rho\) denotes a cube root of unity, is a complex number with rational \(a,b,c\), we can find a nearest complex \Xleaf{en}{orig}{68}{I 61}\ArithmeticHead{61}{R}{CUBIC AND BIQUADRATIC RESIDUES. COMPLEX INTEGERS.}\nobreak{}integer such that the ``determinant'' (i.e., the norm) of the difference is less than 1. This makes \textsc{Euclid}'s algorithm applicable, so unique factorization holds among these complex integers as well. This gave \textsc{Gauss} the basis for proving ``\textsc{Fermat}'s last theorem'' for the third degree, namely that the cubic equation
\[
x^3+y^3+z^3=0
\]
has no solution in rational numbers or, more generally, in complex integers of the kind in question. Using the same identities as \textsc{Legendre} and later researchers, \textsc{Gauss} first shows that if the cubic equation is to hold, one of the three numbers \(x,y,z\) must be divisible by \(1-\rho\). He then derives, in two different ways, a second (and a third) solution of the same kind from an assumed solution in relatively prime numbers. In the new solution found in the second way, the number divisible by \(1-\rho\) is divisible by it fewer times than before, and this completes the proof. Here, too, we already find the theorem later established by \textsc{Kummer}\begingroup\GPbothways{en-75}\footnote{\textit{De numeris complexis, qui radicibus unitatis et numeris integris realibus constant}, Breslau, University Press, 1844; cf. \textsc{Crelle}'s Journal für Mathematik \textbf{35} (1847), p.~362.}\endgroup, that a complex integer \(f(\rho)\) whose analytic modulus is 1 must be \(\pm\rho^n\).

Finally, as for the fragments in W. VIII, p.~21, the first two are found in \textsc{Gauss}'s Notebook 18, Bd, of October 1805, pp.~201–204, thus after the observations of August 1808 already mentioned in connection with the fragment in W. VIII, p.~15, but before that fragment itself, and were therefore written between the same dates. The cubic form
\[
x^3+ny^3+n^2z^3-3nxyz
\]
treated in the second of these fragments already appears on p.~151 of that notebook, that is, before the proof of the irreducibility of the general cyclotomic equation, which can be dated to 12 June 1808. It also occurs elsewhere in the posthumous papers, for example on an unfortunately undated calculation for the observatory in Göttingen, in Ec 1, from which the third of the fragments (W. VIII, p.~23) \Xleaf{en}{orig}{69}{I 62}\ArithmeticHead{62}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}was also taken. All these notes probably date from much the same time. The fragments in question show that \textsc{Gauss} also brought within the scope of his investigations the complex integers formed from an arbitrary cube root \(r=\sqrt[3]{n}\) for an integer \(n\). If \(a+b\nu+c\nu^2\) is such an integer, its norm is
\[
N=a^3+nb^3+n^2c^3-3nabc
\]
and \(n\) is a cubic residue with respect to every divisor of \(N\). Under the substitution
\[
\begin{aligned}
x&=ax'+ncy'+nbz'\\
y&=bx'+ay'+ncz'\\
z&=cx'+by'+az'
\end{aligned}
\]
the form \(x^3+ny^3+n^2z^3-3nxyz\) becomes
\[
N\mathbin{.}(x'^3+ny'^3+n^2z'^3-3nx'y'z'),
\]
a theorem that states that the form reproduces itself by composition with itself and provides a basis for solving the equation
\[
x^3+ny^3+n^2z^3-3nxyz=1,
\]
which \textsc{Gauss} (No. 137 T.) also worked on from 23 December 1808 onward.

\Needspace{7\baselineskip}\begin{center}\textls[100]{d. Transcendental numbers. Asymptotic laws and mean values.}\\\textls[100]{Determination of the class number.}\end{center}
\Needspace{6\baselineskip}\begin{center}\bfseries 26.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}For completeness, we must also mention that \textsc{Gauss} took up the question of the arithmetical nature of the number \(\pi\) and gave a proof of his own of the irrationality of the tangents of rational arcs (W. VIII, p.~27), along with critical remarks on the earlier work on the subject by \textsc{Lambert} and \textsc{Legendre}\begingroup\GPbothways{en-76}\footnote{R. \textsc{Fricke} mentions the critical remarks referred to in the text in his note in W. VIII, p.~29, but they are not printed. They are on several small octavo leaves and were evidently written earlier than the ``proof'' on a large quarto leaf, printed in W. VIII, pp.~27, 28 (both in Ee, box 45). There is also, incidentally, a copy of this ``proof'' in another hand, with the note ``\textsc{Gauss} 20 August 1850'' at the end. The critical remarks concern the memoir by \textsc{Lambert} that \textsc{Legendre} mentions in his \textit{Élémens de Géométrie} (p.~295 in the 7th edition of 1808), ``in the Mem. de l’Ac. de Berlin 1761''. The memoir meant is evidently \textit{Mémoire sur quelques propriétés remarquables des quantités transcendantes circulaires et logarithmiques}, read in 1767, Histoire de l’Académie, Berlin (1761) 1768, p.~265. \textsc{Gauss} says of the proof \textsc{Lambert} gives there for the irrationality of \(\pi\): ``This proof is presented in a rather cumbersome and confused way, and one might say that the memoir contains not so much a clearly developed proof as merely the material for a proof. The following explanations may make it easier to understand''. On this memoir of \textsc{Lambert}'s, cf. A. \textsc{Pringsheim}'s paper ``\textit{Über die ersten Beweise der Irrationalität von \(e\) und \(\pi\)}'', Münchener Sitzungsberichte \textbf{28}, 1898, p.~325, where \textsc{Euler} too is given his due as a predecessor of \textsc{Lambert}.}\endgroup. We should also \Xleaf{en}{orig}{70}{I 63}\ArithmeticHead{63}{R}{TRANSCENDENTAL NUMBERS.}\nobreak{}mention here the extensive calculations and tables in cyclotechnics (W. II, pp.~477–495) that \textsc{Gauss} worked out in order to compute accurately the arcs whose cotangents are given rational numbers. Using the formula
\[
\operatorname{arc\,cotg}\frac{y}{a}=\operatorname{arc\,cotg}\frac{y+x}{a}+\operatorname{arc\,cotg}\frac{y+z}{a}
\]
for
\[
y^2+a^2=xz,
\]
we can find the arcs for small cotangents from those for large cotangents, for which the familiar series converge faster. Thus, for example, \textsc{Gauss} gave the two expressions for \(\frac\pi4\) (see W. II, p.~501)
\[
\begin{aligned}
\frac\pi4&=12(18)+8(57)-5(239)\\
&=12(38)+20(57)+7(239)+24(268),
\end{aligned}
\]
in which \((18)=\operatorname{arc\,cotg}18\), etc., and which reach the desired result substantially faster than similar formulas given earlier by \textsc{Machin}, \textsc{Euler}, \textsc{Vega}, and others.

\textsc{Gauss} published no further work on number theory, though he undoubtedly knew a good deal more that it would have been valuable for us to know. But we must now go back to the time of the D. A. and, taking up its arts. 301 and 302, deal with another field, one whose opening up we are accustomed to credit to \textsc{Dirichlet} \Xleaf{en}{orig}{71}{I 64}\ArithmeticHead{64}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}when we speak of his ``analytic methods of number theory''. It takes nothing away from what this researcher achieved in his own right to acknowledge, on the evidence of the manuscripts among \textsc{Gauss}'s posthumous papers, that here too \textsc{Gauss} was a pioneer before \textsc{Dirichlet}.

To begin with, there are the asymptotic laws of number theory\begingroup\GPbothways{en-77}\footnote{For what follows, cf. W. X1, pp.~11~ff., where the items from the posthumous papers discussed in the text are printed; the remarks on pp.~16~ff. also give references to more recent literature.}\endgroup. Here, as we have mentioned, \textsc{Gauss} had begun counting the primes early, had continued the count from time to time after 1811, and later had \textsc{Goldschmidt} extend it to the range covered by the table in W. II, p.~435; he had also recognized early on that the logarithmic integral was a suitable asymptotic expression for the number of primes below a given bound. In fact, in \textsc{Gauss}'s copy of \textsc{Schulze}'s \textit{logarithmic tables} there are notes from May 1796 (cf. No. 9 T. of 31 May 1796) according to which the number of primes below \(a\) is given asymptotically by \(\frac{a}{\log a}\), the number of integers composed of two prime factors by \(\log\log a\mathbin{.}\frac{a}{\log a}\), and ``probably'' the number composed of three prime factors by \(\frac12(\log\log a)^2\mathbin{.}\frac{a}{\log a}\), and so on without end. In the same place \textsc{Gauss} also gives, for the number of integers below \(a\) without repeated factors, the asymptotic expression
\[
\frac{a}{\displaystyle\sum_n\frac1{n^2}},
\]
and more generally, for the number having at most \(\kappa=2,3,\ldots\) equal factors, the expression
\[
\frac{a}{\displaystyle\sum_n\frac1{n^{\kappa+1}}}.
\]
Likewise, for the sum of the reciprocals of the primes below \(x\) he finds the equation
\[
\sum\frac1p=\log\log x+V,
\] \Xleaf{en}{orig}{72}{I 65}\ArithmeticHead{65}{R}{ASYMPTOTIC LAWS.}\HistoricalFoot{X\textsubscript{2}.}{9}\nobreak{}where \(V\) is probably a constant close to \(1{,}266\), and for the corresponding product
\[
\prod\frac1{1-\frac1p}
\]
the expression \(a\mathbin{.}\log x\), where \(a\) is a constant close to \(1{,}874\). There is also the statement: number of factors up to \(n\)
\[
(\log\log n+1)n.
\]

In \textsc{Gauss}'s copy of \textsc{Lambert}'s \textit{tables}, the number of integers below \(n\) made up only of the factors \(2,3,5,7\) is given by the (incorrect) asymptotic expression
\[
\frac{\frac18(\log n)^4}{\log2\mathbin{.}\log3\mathbin{.}\log4\mathbin{.}\log5}.
\]
Likewise, on p.~19 of a notebook (Ac) among the posthumous papers, begun in November 1799, we find the theorem that the sum
\[
\sum_1^n\frac{\varphi(n)}{n^2},
\]
where \(\varphi(n)\) is \textsc{Euler}'s function, is given very nearly by \(\frac6{\pi^2}\log n+\mathrm{const.}\), with the constant about \(0{,}697413\); and another notebook (Ae), begun in July 1800, gives on p.~39, for the number \(\psi(M)\) of divisors of a number \(M\), the asymptotic formula
\[
\sum\psi(M)=M(\log M+0{,}15443)+?.
\]
Entries Nos. 14 and 31 in \textsc{Gauss}'s \textit{diary}, dated 20 June and 6 September 1796, further state two asymptotic laws for which \textsc{Dirichlet} was the first to publish a proof. Using \textsc{Euler}'s sign \(\int n\) for the sum of the divisors of a number \(n\) and \textsc{Euler}'s function \(\varphi(n)\), we can write the first as
\[
\frac{\int1+\int2+\ldots+\int n}{\frac{n(n+1)}2}=\frac{\pi^2}{6},
\]
that is,
\[
\frac{\int1+\int2+\ldots+\int n}{n}=\frac{\pi^2}{12}\mathbin{.}n,
\] \Xleaf{en}{orig}{73}{I 66}\ArithmeticHead{66}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}and the second as
\[
2\mathbin{.}\frac{\varphi(2)+\varphi(3)+\ldots+\varphi(n)}{n^2}=\frac6{\pi^2.}
\]
\textsc{Gauss} also wrote down the latter formula on a slip of paper from the last days of August 1796 headed \textit{Mathematical Exercises} (printed in W. X1, p.~138; see especially p.~140).

Since there is not the slightest hint of a method that could have led to these formulas, it almost looks as though all these results were found by induction alone, hard though it is, on the other hand, to imagine that such hidden relationships could have been recognized without the guidance of some definite theoretical ideas.

\Needspace{7\baselineskip}\begin{center}\textbf{27.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Alongside these theorems, which survive only in manuscript, stand the asymptotic expressions given in the articles of the D. A. cited above: for the ``mean value'', as defined there, of the number of genera of properly primitive binary quadratic forms as a function of their determinant \(\pm D\),
\[
\frac4{\pi^2}\mathbin{.}\log D+\frac8{\pi^2}C+\frac{48}{\pi^4}\mathbin{.}\sum\frac{\log n}{n^2}-\frac{2\log2}{3\pi^2},
\]
where \(C\) denotes the \textsc{Euler}–\textsc{Mascheroni} constant; and for the mean value of the number of their classes when the determinant is negative, \(-D\),
\[
\frac{2\pi}{7\mathbin{.}\displaystyle\sum\frac1{n^3}}\mathbin{.}\sqrt D-\frac2{\pi^2}.
\]
Although here too there is not a hint of the method he used, \textsc{Gauss} does say explicitly (art. 304) that he arrived at these formulas by a theoretical investigation, whose principles he intended to communicate on another occasion; and a handwritten note (W. I, p.~476, note to art. 302) in his own copy of the D. A. dates the formulas to the beginning of 1799. The first of these numbers does in fact appear on p.~19 of \textsc{Gauss}'s little notebook (Ac), begun in November 1799 (printed in W. X1, p.~15), though only in the less definite form \Xleaf{en}{orig}{74}{I 67}\ArithmeticHead{67}{R}{MEAN VALUES. DETERMINATION OF THE CLASS NUMBER.}\HistoricalFoot{}{9*}
\[
a\log D+\beta,
\]
and elsewhere (Eb) it is expressed rather more definitely, with the addition ``The number of genera was found by theoretical investigation'', as
\[
\frac8{\pi^2}\log D+\mathrm{const.}\GPmarkat{en-78}{\footnotemark}.
\]
\begingroup\GPplainnote{en-78}\footnotetext{In the posthumous papers these formulas have \(N\) instead of \(D\), but surely with the same meaning.}\endgroup{} The expression given for the second number, apart from the constant \(\frac{-2}{\pi^2}\), which \textsc{Gauss} also leaves out in a later passage (W. II, p.~284), already occurs on p.~8 of \textsc{Gauss}'s notebook (Ab), begun in November 1798, without any indication of its meaning. The corresponding investigation for forms with positive determinant, whose result is already correctly conjectured in art. 304 of the D. A., was not settled until the end of 1800, according to addendum X to art. 306 (W. I, p.~466) and the note to it (ibid., p.~476). During the intervening time \textsc{Gauss} must have developed the analytic reasoning he set down in two memoirs from 1834 and 1837, which are printed (W. II, p.~269) with detailed explanations by \textsc{Dedekind}, reasoning that had led him to the true value of the class number before \textsc{Dirichlet}.

Their starting point is the same geometric lemma as \textsc{Dirichlet}'s. Imagine, in the rectangular lattice of points with integer coordinates that we have with the complex integers \(a+bi\), a closed curve enclosing an area \(V\), and let \(M\) be the number of lattice points (or squares \(\kappa^2\)) that fall inside it. Then as the curve expands without bound uniformly in all directions, \(\lim\frac MV=1\); or, to put it another way, if \(V\) stays fixed while the squares shrink indefinitely, then
\[
\lim_{\kappa=0}\frac{M\kappa^2}{V}=1.
\]
Since for negative determinant \(-D\) the number of points inside the curve
\[
ax^2+2bxy+cy^2=A
\]
is the number \(F(A)\) of representations of all the numbers \(1,2,3,\ldots A\) by the form \((a,b,c)\), the \Xleaf{en}{orig}{75}{I 68}\ArithmeticHead{68}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETIC WORKS.}\nobreak{}lemma gives the following equation for the mean number of representations of a number \(A\) by that form:
\[
\lim_{A=\infty}\frac{F(A)}A=\frac\pi{\sqrt D}.
\]
Since this depends only on the determinant \(D\), we infer that the mean number of representations of a number \(A\) by the whole system of forms with determinant \(-D\) has the value
\[
h\mathbin{.}\frac\pi{\sqrt D},
\]
where \(h\) denotes the class number of this system.

The two researchers' methods agree so far, but differ in how they derive a second limit for the same mean number, that is, in how they reduce it to the sum
\[
\sum_{n=1}^{\infty}\left(\frac Dn\right)\frac1n,
\]
a point on which the surviving notes of \textsc{Gauss} likewise tell us too little. On one particularly fortunate day, however, 30 November 1800 (No. 114 T.), \textsc{Gauss} succeeded in finding the class number for forms with negative determinant in three guises: first by means of the sum just mentioned, then as an infinite product, and finally by means of trigonometric functions (see W. II, p.~285, where corresponding expressions for the class number with positive determinant are also given). Finally, on 3 December of the same year (No. 115 T.), he found for forms of negative determinant \(-D\) that simple expression formed solely from the counts of numbers below \(D\) that are divisors and nondivisors of the form \(x^2+D\) (see W. II, p.~286, [VII], for the case where \(D\) is a prime of the form \(4n+1\)), which \textsc{Jacobi}\begingroup\GPbothways{en-79}\footnote{\textsc{Crelle}'s Journal für Mathematik \textbf{9} (1832), p.~189, Werke VI, p.~420.}\endgroup{} first published for this simplest case of a prime determinant \(-p\).

With this expression \textsc{Gauss} was able to establish a series of theorems about the \Xleaf{en}{orig}{76}{I 69}\ArithmeticHead{69}{R}{DETERMINATION OF THE CLASS NUMBER.}\nobreak{}distribution of quadratic residues \((\mathrm{mod.}\ p)\) among the eighths and twelfths of the interval from 1 to \(p\) (W. II, pp.~288–291, 301–303). It also allowed him at last to settle (W. II, p.~287), for the case \(p\equiv5\ (\mathrm{mod.}\ 8)\), a question pointed out as a gap when we discussed the \textit{Comm. prima} on biquadratic residues, and still unsolved to this day for the other case \(p\equiv1\ (\mathrm{mod.}\ 8)\): with what sign does the base \(b\) of the decomposition \(p=a^2+b^2\) come out in the final theorem of that memoir? \textsc{Gauss} himself called this link between seemingly very distant subjects and ideas a very intricate and interesting one (letter to \textsc{Dirichlet} of 30 May 1828, W. II, p.~516).

\bigskip
So wherever we turn, we see \textsc{Gauss}'s research reaching deep and breaking new ground in every one of the different fields that the science of higher arithmetic embraces today. There is not one, except perhaps additive number theory, that would not have to point to \textsc{Gauss}'s work as its foundation or as the seed from which it grew. For the theory of ideals in algebraic number fields, too, leads us back to the need for the numbers \(a+bi\) that \textsc{Gauss} recognized, and is simply their analog at a higher level.

\begin{center}\small CONCLUDING REMARK.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Most of the changes in the text and the new footnotes in this reprint of my paper, as compared with the original version published in 1911, came out of communications from Messrs. \textsc{F. Klein}, \textsc{L. Schlesinger}, and \textsc{P. Stäckel}. It is also to Mr. \textsc{Schlesinger} that the paper owes its clear division into sections.
\begin{flushright}\textsc{Bachmann.}\end{flushright}
\endgroup
\begin{center}\rule{.24\textwidth}{.3pt}\end{center}

\par
\Needspace{8\baselineskip}\Xleaf{en}{orig}{77}{I 70}\NoSourceHead
\begin{center}
{\Large APPENDIX.}\par\bigskip
{\Large ON A THEOREM OF GAUSS.}\par\medskip
By M. A. \textsc{Stern.}\par\medskip
\rule{.65\textwidth}{.3pt}\par
{\small Nachrichten von der Königlichen Gesellschaft der Wissenschaften\par
und der G. A.-Universität zu Göttingen, 1869, pp.~330–334.}\par
\rule{.65\textwidth}{.3pt}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Among the scientific papers of my late friend Dr. M. \textsc{Reiss}, which I undertook to go through at his family's request, there is a notebook of 32 quarto pages, undoubtedly written entirely by \textsc{Gauss}. It consists almost entirely of formulas and calculations, with only an occasional word here and there. It is easy to explain how this notebook came to be written. For \textsc{Reiss} studied here in Göttingen from Easter 1823 to Easter 1825 and took private lessons from \textsc{Gauss}. The notebook contains the derivations that \textsc{Gauss} wrote down as he lectured. This is clear from another notebook among \textsc{Reiss}'s papers, written by \textsc{Reiss} himself and bearing the inscription: \textit{Write-up of what was covered in Court Councillor Gauss's lectures, begun 8 November 1824.} As the agreement between the formulas shows, this notebook of \textsc{Reiss}'s, together with some loose leaves belonging to it, contains the write-up of what appears on the first 10 pages of the notebook written by \textsc{Gauss}, including, for example, the proof of \textsc{Harriot}'s theorem that \textsc{Gauss} later published in \textsc{Crelle}'s Journal f. d. Mathematik [\textbf{3}, 1828, p.~1, Werke III, p.~65]. I have found nothing more. At one point \textsc{Reiss}'s notebook mentions a method that \textsc{Gauss} devised in the summer of 1824. From this and the date given above one can conclude that the notebook written by \textsc{Gauss} dates from the winter semester of 1824–1825.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{78}{I 71}\ArithmeticHead{71}{R}{M. A. STERN, ON A THEOREM OF GAUSS.}
Only in one place in this notebook do we find any sizable stretch of continuous prose, and it contains a theorem of higher arithmetic. The words are:
\begin{center}\begin{tabular}{@{}l@{}}
\(a\) integer (pos. or neg.) of the form \(4k+1\)\\
\(n\) arbitrary positive integer odd\\
\(a\) and \(n\) are to have no common divisor\\
\(f\) all odd numbers \(1,3,5,7,\ldots,n-2\)\\
\(q\) integral part of the quotient \(\frac{af}n\).
\end{tabular}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}
Among all the \(q\) there are just as many of the form \(4k+2\) as of the form \(4k+3\).

These are followed by formulas that plainly have nothing to do with these words. But then come hints of a proof of the theorem the words contain, and it is easy to fill them out. I give the proof below, noting that I have enclosed my additions in brackets; everything else is in the notebook.

[Let]
\begin{center}\begin{tabular}{@{}l@{}}
\(f\) the numbers \(1,3,5,7,9,\ldots,n-2\)\\
\(g\) the numbers \(2,4,6,8,10,\ldots,n-1\)\\
\(h\) the numbers \(1,2,3,4,\ldots,\frac12(n-1)\)\\
\(i\) the numbers \(\frac12(n+1),\ \frac12(n+3),\ldots,n-1,\)
\end{tabular}\end{center}
\begin{center}\begin{tabular}{@{}l@{}}
\(f^0\) the numbers \(\frac{af}n\), whose integral part is of the form \(4k\)\\[3pt]
\(f'\) the numbers \(\frac{af}n\), whose integral part is of the form \(4k+1\)\\[3pt]
\([f''\) the numbers \(\frac{af}n\), whose integral part is of the form \(4k+2\)\\[3pt]
\(f'''\) the numbers \(\frac{af}n\), whose integral part is of the form \(4k+3]\)\\[3pt]
\(g^0\) the numbers \(\frac{ag}n\), whose integral part is of the form \(4k,\)
\end{tabular}\end{center}\nopagebreak[4]
\noindent 
[Similarly, let \(g',g'',g'''\) denote the numbers \(\frac{ag}n\) whose integral parts are of the forms \(4k+1,\ 4k+2,\ 4k+3\), in that order; let \(h^0,h',h'',h'''\) denote the numbers \(\frac{ah}n\) whose integral parts are of the forms \(4k,4k+1,4k+2,4k+3\), respectively; and let \(i^0,i',i'',i'''\) denote the numbers \(\frac{ai}n\) whose integral parts are of the forms \(4k,4k+1,4k+2,4k+3\), respectively. Let \(F^0,F',F'',F'''\) be the respective numbers of \(f^0,f',f'',f'''\); the same \Xleaf{en}{orig}{79}{I 72}\ArithmeticHead{72}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETICAL WORKS. APPENDIX.}\nobreak{}meaning is to be given to \(G^0,G',G'',G'''\) for \(g\), \(H^0,H',H'',H'''\) for \(h\), and \(I^0,I',I'',I'''\) for \(i\). Then we have:]
\[
\begin{aligned}
F^0+G^0&=H^0+I^0\\
F'+G'&=H'+I'\\
F''+G''&=H''+I''\\
F'''+G'''&=H'''+I'''.
\end{aligned}
\]
\begin{center}\begin{tabular}{@{}l@{}}
Every \(2h^0\) is either a \(g^0\) or \(g'\)\\
Every \(2h'\) is either a \(g''\) or \(g'''\)\\
Every \(2h''\) is either a \(g^0\) or \(g'\)\\
Every \(2h'''\) is either a \(g''\) or \(g''',\)
\end{tabular}\end{center}
\begin{center}\begin{tabular}{@{}rl@{}}
hence & [the] \(2h^0\) combined with the \(2h''\) [give] \(g^0\) or \(g'\)\\
& [the] \(2h'\) combined with the \(2h'''\) [give] \(g''\) or \(g'''.\)
\end{tabular}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}
[It follows that]
\[
\begin{aligned}
H^0+H''&=G^0+G'\\
H'+H'''&=G''+G'''
\end{aligned}
\]
[and since \(F'''+G'''=H'''+I'''\),]
\[
\begin{aligned}
G'''&=H'''+I'''-F'''\\
&=H'+H'''-G'',
\end{aligned}
\]
so
\[
I'''-F'''=H'-G'',
\]
or
\[
I'''-H'=F'''-G''.
\]
[Now] \(ai^0\) [lies] between \(4kn\) and \(4kn+n\) [, and so] \(a(n-i^0)\) between \(an-(4kn+n)\) and \(an-4kn\).

[If] \(a=4\lambda+1\) [, then] \(a(n-i^0)\) [lies] between \(4(\lambda-k)n\) and \(4(\lambda-k)n+n\) [, that is, there are as many numbers \(i^0\) as \(h^0\). Similarly we find that there are as many \(i'\) as \(h'''\), as many \(i''\) as \(h''\), and as many \(i'''\) as \(h'\). Thus:]
\[
\begin{aligned}
I^0&=H^0\\
I'&=H'''\\
I''&=H''\\
I'''&=H'.
\end{aligned}
\]
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{80}{I 73}\ArithmeticHead{73}{R}{M. A. STERN, ON A THEOREM OF GAUSS.}\HistoricalFoot{X\textsubscript{2}.}{10}\noindent \nobreak{} [From the last equation it follows that]
\[
F'''=G''.
\]
[The same reasoning also shows that]
\[
\begin{aligned}
F^0&=G^0\\
F'&=G'''\\
F''&=G''\\
F'''&=G',
\end{aligned}
\]
[so]
\[
F''=F''',
\]
[as was to be proved, and]
\[
G'=G''[\hbox{\GPmarkat{en-80}{\footnotemark}}].
\]
\begingroup\GaussNewcommand{\thefootnote}{[*)}
\begingroup\GPplainnote{en-80}\footnotetext{The manuscript reads] \(F'=F''',\ G'=G'''\).}\endgroup
\endgroup

Finally, let me add that I proved this theorem in much the same way in \textsc{Crelle}'s Journal für d. Mathematik, vol. 59 [, 1861, p.~146].

\begin{center}\small REMARKS ON THE PRECEDING NOTE.\end{center}
\begingroup\small
\noindent\hspace*{\parindent}I. The theorem of \textsc{Gauss} reported by \textsc{Stern} is very closely related to the theorem printed from \textsc{Gauss}'s posthumous papers in Werke X1, p. 51; so far as the latter concerns an odd \(n\), it follows easily from the former. Keeping the notation of the preceding note and setting
\[
af=qn+r,\ 0\EqualAboveLess r<n;\quad q'=\left[\frac q4\right],
\]
we find that the values
\[
f=f^0,f',f'',f'''
\]
give the corresponding values
\[
\begin{aligned}
\left[\frac{af}{4n}+\frac12\right]&=q',q',q'+1,q'+1\\
\left[\frac{af}{4n}\right]&=q',q',q',q'\\
\left[\frac{af}{4n}+\frac12\right]-\left[\frac{af}{4n}\right]&=0,0,1,1.
\end{aligned}
\]
Hence
\[
\Sigma_f\left(\left[\frac{af}{4n}+\frac12\right]-\left[\frac{af}{4n}\right]\right)=F''+F'''.
\]
In the same way we find
\[
\Sigma_h\left(\left[\frac{ah}{4n}+\frac12\right]-\left[\frac{ah}{4n}+\frac14\right]\right)=H''.
\]
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{81}{I 74}\ArithmeticHead{74}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETICAL WORKS. APPENDIX.}\noindent \nobreak{} But the preceding note gives
\[
F''+G''=H''+I'',
\]
while we also have
\[
G''=F''',\ H''=I'',
\]
so
\[
F''+F'''=2H'',
\]
as stated in the theorem in Werke X1, p.~51. Since \(F''=F'''\), we also have
\[
F''=F'''=H''.
\]
\begin{flushright}\textsc{Bachmann.}\end{flushright}

II. Details of the life and writings of \textsc{Michel Reiss} (born in Frankfurt am Main in 1805, died there in 1869) can be found in the \textit{Allgemeine Deutsche Biographie} XXVIII (1889), p.~143, and in \textsc{Poggendorff}'s \textit{Biograph.-Literar. Handwörterbuch} III (1898), p.~1104. The notebooks mentioned in the introduction to the preceding note were given to the Royal Society of Sciences in Göttingen by M. A. \textsc{Stern}'s son, Professor \textsc{Alfred Stern} (Zurich), after his father's death (1894).
\begin{flushright}\textsc{Schlesinger.}\end{flushright}
\endgroup\ArithmeticHead{74}{L}{BACHMANN, ON GAUSS’S NUMBER-THEORETICAL WORKS. APPENDIX.}
\bigskip\begin{center}\rule{.24\textwidth}{.3pt}\end{center}


\par\medskip\Needspace{3\baselineskip}\NoSourceHead\noindent[\textit{The essay by Ludwig Schlesinger in the 1933 issue is omitted here.}]\par

\par\medskip\Needspace{3\baselineskip}\NoSourceHead\noindent[\textit{The essay by Alexander Ostrowski in the 1933 issue is omitted here.}]\par

\clearpage\begingroup\NoSourceHead\Xleaf{en}{orig}{330}{s330}
\setlength{\fboxsep}{9pt}
\noindent\fbox{\fbox{\begin{minipage}[c][7.5in][c]{\dimexpr\textwidth-4\fboxsep-4\fboxrule\relax}
\begin{center}
{\Large\bfseries CARL FRIEDRICH GAUSS\par}
\vspace{.55in}
{\Huge\bfseries WORKS\par}
\vspace{.55in}
{\large\bfseries SECOND PART OF THE TENTH VOLUME\par}
\medskip ESSAY IV
\vspace{.55in}

{\small PUBLISHED\par}
\vspace{.3in}
{\small BY THE\par}
\vspace{.3in}
{\large SOCIETY OF SCIENCES\par}
\vspace{.3in}
{\small AT\par}
\vspace{.3in}
{\large\bfseries\textls[180]{GÖTTINGEN}\par}
\vspace{.65in}
ON COMMISSION WITH B. G. TEUBNER IN LEIPZIG\par
\medskip 1923.
\end{center}
\end{minipage}}}
\clearpage\pdfbookmark[0]{GAUSS AS GEOMETER BY PAUL STÄCKEL}{en-div-332-0}\hypertarget{en-div-332-0}{}\zlabel{en-div-332-0}\Xleaf{en}{orig}{332}{s332}\NoSourceHead
\HistoricalFoot{X\textsubscript{2} Abh. 4.}{1}
\begin{center}
\vspace*{.5in}
{\LARGE GAUSS AS GEOMETER\par}
\vspace{1in}
BY
\vspace{.6in}

{\large PAUL STÄCKEL\par}
\vfill
\rule{\linewidth}{.4pt}\par
{\small Reprinted from Part 5 of the \textit{Materialien für eine wissenschaftliche Biographie von Gauss}\par
collected by F. \textsc{Klein}, M. \textsc{Brendel} and L. \textsc{Schlesinger}.\par
Nachrichten der K. Gesellschaft der Wissenschaften zu Göttingen. Mathem.-physik. Klasse. 1917.\par
Presented at the session of 26 October 1917.\par}
\rule{\linewidth}{.4pt}
\end{center}
\clearpage\Xleaf{en}{orig}{333}{s333}\Xleaf{en}{orig}{334}{IV 3}\NoSourceHead\HistoricalFoot{}{1\textsuperscript{*}}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-IV-s1}\textbf{1.}\par\medskip\textbf{\textls[80]{Introduction}\GPmarkat{en-81}{\footnotemark[1]}.}\end{center}
\begingroup\GPplainnote{en-81}\footnotetext[1]{\textls[100]{List of abbreviations.}\par
\noindent  W. for C. F. \textsc{Gauss}, Werke I–XI.\par
\noindent  T. for the scientific diary, W. X\textsubscript{1}, pp.~488–572.\par
\noindent  Br. G.-\textsc{Sch.} for the correspondence between \textsc{Gauss} and \textsc{Schumacher} I–VI, Altona 1860–1865.\par
\noindent  Br. G.-O. for the correspondence between \textsc{Gauss} and \textsc{Olbers}, in W. \textsc{Olbers}, Sein Leben und seine Werke II\textsubscript{1} and II\textsubscript{2}, Berlin 1900 and 1909.\par
\noindent  Br. G.-\textsc{Bessel} for the correspondence between \textsc{Gauss} and \textsc{Bessel}, Leipzig 1880.\par
\noindent  Br. G.-\textsc{Bolyai} for the correspondence between \textsc{Gauss} and W. \textsc{Bolyai}, Leipzig 1899.\par
\noindent  P. Th. for P. \textsc{Stäckel} and F. \textsc{Engel}, Die Theorie der Parallellinien von \textsc{Euklid} bis auf \textsc{Gauss}, eine Urkundensammlung zur Vorgeschichte der nichteuklidischen Geometrie, Leipzig 1895.\par
\noindent  \textsc{Bol.} for W. and J. \textsc{Bolyai}, Geometrische Untersuchungen, edited by P. \textsc{Stäckel}; I. Leben und Schriften der beiden \textsc{Bolyai}, II. Stücke aus den Schriften der beiden \textsc{Bolyai}, Leipzig 1913.\par
\noindent  \textsc{Lob.} for N. \textsc{Iv. Lobachevsky}, Zwei geometrische Abhandlungen, translated from the Russian, with notes and a biography of the author by F. \textsc{Engel}, Leipzig 1898–99.\par
\noindent  \textsc{Sartorius} for W. \textsc{Sartorius v. Waltershausen}, \textsc{Gauss} zum Gedächtniss, Leipzig 1856.\par
\noindent  \textsc{Bachmann} for P. \textsc{Bachmann}, Über \textsc{Gauss}' zahlentheoretische Arbeiten, Materialien für eine wissenschaftliche Biographie von \textsc{Gauss}, Part I, 1911; W. X\textsubscript{2}, essay I.\par
\noindent  \textsc{Schlesinger} for L. \textsc{Schlesinger}, Über \textsc{Gauss}' Arbeiten zur Funktionentheorie, Materialien etc., Part III, 1912; W. X\textsubscript{2}, essay II.}\endgroup 
\noindent\hspace*{\parindent}\textsc{Gauss} is one of those great mathematicians whose distinctive gifts showed themselves in exceptional feats of numerical calculation at a very early age. He also did a great deal of calculating while attending the Collegium Carolinum in Braunschweig (1792–1795); as early as 1794 he invented the method of least squares. The investigations in higher arithmetic that began in 1795 and reached their first conclusion in the \textit{Disquisitiones arithmeticae} in 1801 likewise rest on an extensive body of numerical observations. Alongside his investigations in number theory in these years of greatest creative energy came his \Xleaf{en}{orig}{335}{IV 4}\ArithmeticHead{4}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}discoveries in the field of elliptic functions, and algebra too, as the \textit{diary}\begingroup\GPbothways{en-82}\footnote{The scientific diary, or journal of notes, that \textsc{Gauss} kept from 1796 to 1815 is printed in W. X\textsubscript{1}, pp.~488–572; it will be cited below as T.}\endgroup{} shows and his dissertation (1799) confirms, was among the mathematical subjects to which the young \textsc{Gauss} turned. Compared with analysis, geometry stays in the background; yet a note in the \textit{diary} from September 1799 (T. No. 99) already gives a hint of the great question of the foundations of geometry.
\par
The ensuing astronomical period, which lasts until about 1816, brings no substantial outward change, for the only publications that concern us here are his contributions to elementary geometry. But the posthumous papers and correspondence show that the investigations into the foundations of geometry had not stopped, and it was precisely between 1810 and 1816 that \textsc{Gauss} arrived at the fundamental concepts and theorems of the theory of curved surfaces.
\par
The period of geodesy begins in 1816. With his theoretical work on the shortest lines on the spheroid as preparation, \textsc{Gauss} takes part in measurements in the field from 1821 to 1825. He paves the way for greater things with his Copenhagen prize memoir of 1822 on the conformal mapping of curved surfaces. In 1828 the \textit{Disquisitiones generales circa superficies curvas} appear, the ripe fruit of long labors; in them, a new branch of pure mathematics grows out of its applications and takes on a life of its own.
\par
His geodetic work also gave the impetus for a second line of inquiry: very thorough investigations into the foundations of geometry. Here \textsc{Gauss} never got as far as writing out his thoughts in detail, and we have to rely on scant notes and a few passages in his letters.
\par
The period of mathematical physics follows. When it comes to an end, about 1841, geometric research has a late flowering. The two memoirs on topics in higher geodesy take shape (1843 and 1846); he takes up the foundations of geometry again and arrives at broader views, and works on geometric problems of various kinds. \textsc{Gauss} also returns to two fields that \Xleaf{en}{orig}{336}{IV 5}\ArithmeticHead{5}{R}{INTRODUCTION.}\setcounter{footnote}{0}\nobreak{}had always attracted him and to which he attached great importance: Geometria situs and the geometric representation of complex quantities.
\par
As \textsc{Sartorius}\begingroup\GPbothways{en-83}\footnote{\textsc{Sartorius von Waltershausen}, \textit{Gauss zum Gedächtnis}, Leipzig 1856; cited below as \textsc{Sartorius}.}\endgroup{} reports (p.~80), \textsc{Gauss} said that ``in his earliest youth, geometry held little interest for him, an interest that only later grew very strong''. Arithmetic was and remained for him the ``queen of mathematics'', with the other branches of analysis as her court. Geometric intuition was certainly not foreign to him, but in his geometric investigations he preferred analytic methods almost everywhere. ``There is no denying'', he says in his review of \textsc{Monge}'s \textit{Géométrie descriptive} (W. IV, p.~359), ``that the advantages of an analytic over a geometric treatment—its brevity, simplicity, uniformity of procedure, and especially its generality—usually stand out all the more clearly the more difficult and involved the investigations are''. He was well aware, however, that ``the logical tools can accomplish nothing on their own and put forth only barren blossoms if they are not everywhere fertilized by a living intuition of the subject'' (W. IV, p.~366). He thought the cultivation of purely geometric methods ``indispensable in the early years of study, to prevent one-sidedness, sharpen the sense of rigor and clarity, and give insights a vividness and immediacy that analytic methods do far less to foster and sometimes tend instead to endanger'' (W. IV, p.~360), and he wished ``that purely geometric treatments, too, should continue to be cultivated and that geometry should make its own at least some of the new fields that analysis conquers'' (W. II, p.~186).
\begin{center}\rule{.18\linewidth}{.4pt}\end{center}
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{337}{IV 6}\ArithmeticHead{6}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}
\begin{center}
\Xplace{en-IV-h1}\textls[100]{Section I.}\par\medskip
\textbf{The Foundations of Geometry.}\par\medskip
\Xplace{en-IV-s2}\textbf{2.}\par\medskip
\textls[80]{General Remarks on the Way of Working of \textsc{Gauss}.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In his work on the foundations of geometry we see to a marked degree something we meet with again and again in \textsc{Gauss}: the wealth of ideas that streamed in on him, especially in his youth, in such profusion that he could scarcely master them (\textsc{Sartorius}, p.~78), contrasts with how little he wrote down, worked out, and published. The account of \textsc{Gauss}'s way of working that follows may therefore seem to belong less in a discussion of his work in one branch of mathematics than in a portrait of his scientific personality as a whole, which we do not yet have. Even so, it may help us understand what follows, especially since we will not lose sight of the connection with the foundations of geometry.
\par
A first reason for the phenomenon we have pointed out is that the greatness of the mathematical genius that showed itself in \textsc{Gauss} is rooted in the union of creative and critical powers. This trait is apparent already in the dissertation, and no less in the \textit{Disquisitiones arithmeticae}. In the later publications, criticism of the work of others recedes, but ``\textsc{Gauss}'s rigor'' remains a distinguishing mark.
\par
We can already see \textsc{Gauss}'s rigor outwardly, in the form of his exposition. ``At all times, \textsc{Gauss} strove to give his investigations the form of finished works of art. He did not rest until then, and so he never published anything before it had the completely finished form he wanted for it. Once a building was finished, he used to say, its scaffolding should no longer be visible'' (\textsc{Sartorius}, p.~82). The same principle finds expression in the seal \textsc{Gauss} used; it shows a tree bearing a few fruits, with the words around it: Few, but ripe.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{338}{IV 7}\ArithmeticHead{7}{R}{THE FOUNDATIONS OF GEOMETRY.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}In letters to \textsc{Schumacher}, \textsc{Encke}, and \textsc{Bessel}, \textsc{Gauss} explained why he would not and could not depart from this classical style of exposition.
\par
When, after finishing his geodetic measurements in the field, he returns to his theoretical work in the winter of 1825/26, he complains to \textsc{Schumacher} on 21 November 1825: ``The wish I have always had in my work, to bring it to such perfection that nothing more could be desired\begingroup\GPbothways{en-84}\footnote{This turn of phrase occurs in \textsc{Euler}; see, for example, Nova acta acad. sc. Petrop. \textbf{4} (1786), 1789, p.~73.}\endgroup, does make it extraordinarily difficult for me'' (W. VIII, p.~400). \textsc{Schumacher} replies on 2 December 1825: ``As for your work and the principle of leaving nothing more to be desired, I am almost inclined to wish, and to wish it for the good of science, that you did not hold to it so strictly. We would then get more than we do now of the infinite wealth of your ideas, and the substance seems to me more important than the most perfect form of which that substance is capable. But I set down my opinion with some hesitation, since you have surely long since weighed the pros and cons as thoroughly as possible'' (Br. G.-\textsc{Sch.} II, p.~41). \textsc{Gauss} answers on 12 February 1826: ``I was a little surprised at your remark, as though my fault were that I subordinate the substance too much to perfection of form. Throughout my scientific life I have always had just the opposite feeling; that is, I feel that the form could often have been more perfect and that traces of carelessness have been left in it. For surely you do not mean that I would \textls[100]{do more for science} if I contented myself with supplying separate building stones, bricks, etc., instead of a building, be it a temple or a hut, since in a sense the building itself is only the form of the bricks. But I am reluctant to put up a building with essential parts missing, little though I care for the outside decoration. In any event, even if you were otherwise right in your reproach, it does not apply to my complaints about my present work, where it is only what I call substance that is at issue; and I can assure you just as definitely that, though I like to give my work an attractive form as well, \textls[100]{that} takes, or in earlier work took, very little time and effort by comparison'' (Br. G.-\textsc{Sch.} II, p.~46).
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{339}{IV 8}\ArithmeticHead{8}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\noindent\hspace*{\parindent}Soon afterward, when \textsc{Gauss} sends \textsc{Schumacher} a short memoir on the heliotrope for the Astronomische Nachrichten (W. IX, p.~472), he adds: ``This time I surely have not deserved the reproach of having given form \textls[100]{too much} at the expense of substance; if anything, the opposite is true'' (letter of 28 November 1826, Br. G.-\textsc{Sch.} II, p.~81), and \textsc{Schumacher} now feels called on to set out his view at length. He ends by saying: ``I thought someone else could do this polishing just as well, and in that I \textls[100]{may} have been mistaken; but where I was not mistaken was in saying that you cannot hand the inventing over to someone else. Every year of your life adds more hints of new ideas that only you can understand. Is all of this to be lost?'' (letter of 2 December 1826, Br. G.-\textsc{Sch.} II, p.~83).
\par
\textsc{Gauss} was not at all receptive to such suggestions. ``I know'', he writes to \textsc{Encke} on 18 August 1832, ``that some of my friends wish I would work less in this spirit: but that will never happen; I simply cannot take any real pleasure in anything with gaps in it, and work I take no pleasure in is nothing but a torment to me. Let everyone, for their part, work in \textls[100]{the} spirit that suits them best'' (W. XI\textsubscript{1}, p.~84).
\par
On 15 January 1827 he tells his friend \textsc{Schumacher} that he has made good headway in writing up the memoir on curved surfaces. ``I find many difficulties in it, but what one could rightly call \textls[100]{polishing} or \textls[100]{form} is by no means what seriously holds me up (if I leave aside the stiffness of Latin). What holds me up is getting the truths to fit closely together, each in its proper connection, and such a work has only succeeded when the reader can no longer see any of the great labor that went into it. I cannot deny, then, that I have no very clear idea how I could do work of this kind otherwise than as I am used to doing it, without supplying, as I put it once before, building stones instead of a building. I have sometimes tried giving the public no more than hints on one subject or another; but either nobody pays any attention to them or, as with some remarks in a review in G. G. Anz. 1816, p. 619 [W. IV, p.~364, \Xleaf{en}{orig}{340}{IV 9}\ArithmeticHead{9}{R}{THE FOUNDATIONS OF GEOMETRY.}\HistoricalFoot{X\textsubscript{2} Abh. 4.}{2}\nobreak{}VIII, p.~170], people throw muck at them. So, where important subjects are concerned, something complete in its essentials or nothing at all'' (Br. G.-\textsc{Sch.} II, p.~93). There are plenty of hints of this kind in his early works, and they are not absent from the later writings either. How carefully \textsc{Gauss} went about it is clear from his letter to \textsc{Encke} of 18 August 1832, where he says: ``I have always conscientiously followed the principle of giving such hints, which attentive readers will find in great numbers in every one of my writings (see, for example, my \textit{Disquis. arithmet.} p. 593 [art. 335]), only when I have completely settled the subject for myself'' (W. XI\textsubscript{1}, p.~84). It is in this light that we should weigh, in particular, the hints mentioned above, in the Göttinger Anzeigen of 1816, about the impossibility of proving the parallel axiom.
\par
By a curious coincidence, soon after \textsc{Gauss} had complained to \textsc{Schumacher} that his hints had had no effect, he received through his friend, on 24 July and 14 August 1827 (Br. G.-\textsc{Sch.} II, pp.~105, 111), the two letters from \textsc{Jacobi} with which the latter's investigations into elliptic functions begin (\textsc{Jacobi}, Werke I, p.~29); not long afterward he became acquainted with \textsc{Abel}'s \textit{Recherches}, which ``anticipated perhaps a third'' of his own investigations (letter of 30 May 1828, Br. G.-\textsc{Sch.} II, p.~177). The decisive influence that the famous passage in art. 335 of the \textit{Disquisitiones arithmeticae} (W. I, p.~412) had on \textsc{Abel} and \textsc{Jacobi} is acknowledged. Here a seed sown by \textsc{Gauss} bore fruit a hundredfold, and other hints did not fall on stony ground either.
\par
Nearly a quarter of a century later, the same point of dispute came up once more between the two friends. \textsc{Schumacher} published \textsc{Jacobi}'s reworking of \textsc{Carlini}'s memoir on \textsc{Kepler}'s equation in the Astronomische Nachrichten, and \textsc{Gauss} told him (letter of 4 December 1849, Br. G.-\textsc{Sch.} VI, p.~51) that he had solved the problem long before ``in an incomparably shorter way'' (W. X\textsubscript{1}, pp.~420–428). ``If I did not know'', \textsc{Schumacher} had answered, ``how much time it costs you to give your work its final polish, I would ask you for your memoir'' (letter of 5 December 1849, Br. G.-\textsc{Sch.} VI, p.~52). \textsc{Gauss} replies that he would not be averse to devoting any leisure that might come his way \Xleaf{en}{orig}{341}{IV 10}\ArithmeticHead{10}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}to writing up a memoir on the subject; but it would take considerable time to develop the whole theory in a form that satisfied him. ``You are quite mistaken if you think that by this I mean only the final polish in matters of language and elegance of exposition. These take a comparatively insignificant amount of time; what I mean is \textls[100]{inner} perfection. In some of my work there are incidental points of this kind that have cost me years of thought, and afterward, when they are set out in so little space, no one notices the difficulty that first had to be overcome'' (letter of 5 February 1850, Br. G.-\textsc{Sch.} VI, p.~58).
\par
Similar remarks appear in the letter to \textsc{Bessel} of 28 February 1839 (Br. G.-\textsc{Bessel}, p.~524); in his letter of 28 June 1839 (Br. G.-\textsc{Bessel}, p.~526), \textsc{Bessel} replies by defending with great warmth the position \textsc{Schumacher} had taken in his letter of 2 December 1826.
\par
The finished exposition for which \textsc{Archimedes} and \textsc{Newton} were \textsc{Gauss}'s models was to be only the outward sign of inward perfection, and only here does the phrase \textsc{Gauss}'s rigor acquire its true meaning. In their delight at the abundance of new discoveries that the infinitesimal calculus made possible, the geometers of the eighteenth century had neglected to secure the foundations. This is especially marked in \textsc{Euler}, whose reasoning on precisely the fundamental points leaves much to be desired\begingroup\GPbothways{en-85}\footnote{Cf., for example, L. \textsc{Schlesinger} and F. \textsc{Engel} in the preface to \textsc{Euler}'s \textit{Institutiones calculi integralis}, Opera omnia, ser. I, vol. 11, Leipzig 1913, p. XIII.}\endgroup. In \textsc{d'Alembert}, by contrast, we already find the beginnings of a critical, or rather a skeptical, attitude, and in his \textit{Théorie des fonctions analytiques} \textsc{Lagrange} made it his express aim to give proofs the manifest certainty and rigor that distinguish the solutions of the ancients\begingroup\GPbothways{en-86}\footnote{J. L. \textsc{Lagrange}, \textit{Théorie des fonctions analytiques}, Paris 1797; Oeuvres, vol. 9, p.~184.}\endgroup. It was the ``rigor customary among the ancients'' that the young \textsc{Gauss} inscribed on his banner, in deliberate opposition to the practices of the eighteenth century\begingroup\GPbothways{en-87}\footnote{C. F. \textsc{Gauss}, \textit{Disquisitiones arithmeticae}, Leipzig 1801, Preface; W. I, p.~5.}\endgroup. In his old age he expressed his conviction to \textsc{Schumacher} in these \Xleaf{en}{orig}{342}{IV 11}\ArithmeticHead{11}{R}{THE FOUNDATIONS OF GEOMETRY.}\HistoricalFoot{}{2\textsuperscript{*}}\nobreak{}words: ``What distinguishes modern mathematics (as against that of antiquity) is that our language of symbols and our naming of things give us a lever by which we can reduce the most involved arguments to a kind of mechanism. Science has gained immeasurably in richness as a result, but, as the work is usually done, it has lost just as much in beauty and solidity. How often that lever is used merely mechanically, even though the right to use it in most cases implies certain tacit assumptions. I demand that whenever we use the calculus or employ a concept, we always keep the original conditions in mind, and never claim as our own \textls[100]{any} products of the mechanism beyond what we are clearly entitled to. The usual course, though, is to claim generality for analysis and expect \textls[100]{the other person}, who does not yet accept results reached this way as proved, to prove the contrary. But we may make that demand only of someone who for their part \textls[100]{claims} that a result is false, not of someone who does not accept as proved a result resting on a mechanism whose original, essential conditions do not apply at all in the case at hand'' (letter to \textsc{Schumacher} of 1 September 1850, W. X\textsubscript{1}, p.~434).
\par
A second reason for the disproportion between the wealth of ideas that ``surfaced in that mighty brain with its incredible productivity'' (\textsc{Sartorius}, p.~79) and the comparatively small body of \textsc{Gauss}'s purely mathematical publications is that, given the way he worked, obstacles both internal and external stood in the way of getting his work ready for print.
\par
In the letter to \textsc{Bessel} of 28 February 1839 already mentioned, \textsc{Gauss} had stressed with a vehemence unusual for him that to work things out he needed ``time, a great deal of time, much more time than you can probably imagine. And my time is limited in many ways, very limited''. Complaints like these about a lack of time for theoretical investigations recur constantly in the letters. The happiest period of his life was perhaps those nine years from 1799 to 1807 that he spent in Braunschweig as the protégé of the ``noble prince to whom he owed everything he was'' (letter to \textsc{Olbers} \Xleaf{en}{orig}{343}{IV 12}\ArithmeticHead{12}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}of 23 February 1802, Br. G.-O. 1, p.~14). Even in his old age he thought back on those years with emotion and gratitude. Thus on 15 February 1845 he writes to \textsc{Encke} about \textsc{Eisenstein}, who was then free to pursue his mathematical research at leisure with the support of the King of Prussia: ``He is still living in the happy time when he can give himself wholly to his gifts without having to let himself be disturbed by anything extraneous. I am vividly reminded of those years—long gone now—when I lived in similar circumstances. On the other hand, it is precisely pure mathematical speculation that calls for time undiminished and unbroken'' (letter in the \textsc{Gauss} Archive).
\par
The duties of the professorship weighed heavily on \textsc{Gauss}, beginning with his office as director of the Göttingen observatory. ``Much as I love astronomy'', he writes to \textsc{Bessel} on 28 June 1820 (Br. G.-\textsc{Bessel}, p.~353), ``I often feel only too keenly the hardships of the life of a practical astronomer without assistance. What pains me most is that it leaves me almost no chance of undertaking any substantial, sustained theoretical work''.
\par
Then came, from 1821 on, the geodetic measurements, and although for \textsc{Gauss} himself the arduous and time-consuming fieldwork ended in 1825, he still supervised the triangulations as a whole and carried out the final calculations. [\textit{Quotation from Gaede omitted, IV, p.~12.}]\begingroup\GPbothways{en-88}\footnote{\textsc{Gaede}, \textit{Beiträge zur Kenntnis von Gauss' praktisch-geodätischen Arbeiten}, Zeitschrift für Vermessungswesen, vol. 14, 1885; also published as a separate work, Karlsruhe 1885, p.~68.}\endgroup
\par
There was also the obligation to give lectures. ``He has a very decided aversion to a mathematics teaching post'', \textsc{Olbers} \Xleaf{en}{orig}{344}{IV 13}\ArithmeticHead{13}{R}{THE FOUNDATIONS OF GEOMETRY.}\nobreak{}had written to \textsc{Heeren} in Göttingen on 3 November 1802, when an appointment for \textsc{Gauss} at the university there was under discussion, ``his dearest wish is to become an astronomer at some observatory, so that he can divide all his time between observations and subtle, searching investigations to advance science'' (\textsc{Sartorius}, p.~31). But his position at the university meant that he had to practice ``the trade of a professor'' (\textsc{Sartorius}, p.~96). He did so with his usual conscientiousness, but as early as his letter to \textsc{Bessel} of 27 January 1816 (Br. G.-\textsc{Bessel}, p.~232) he calls lecturing ``a very tiresome, thankless business'', and his complaints become especially bitter when the burden of the geodetic measurements is added. The prospect of an appointment in Berlin prompts him in 1824 to exclaim: ``Here, after all, I am so far from being master of my time. I have to divide it between giving lectures (which I have always disliked; the feeling that always comes over me while lecturing, that I am throwing away my time, may not be the source of that dislike, but it has certainly increased it) and practical astronomical work.\ .\ .\ .\quad So what is left for work I myself might value more highly, except fleeting \textls[100]{odd hours}? Someone of a different temperament from mine, less sensitive to unpleasant impressions, or I myself if a number of other things were different from what they are, might perhaps get more out of even these odd hours than, \textls[100]{in general}, I can'' (letter to \textsc{Bessel} of 14 March 1824, Br. G.-\textsc{Bessel}, p.~428). The letters to his close friends would yield many more complaints of this kind. Let us give just one more passage here, from the letter to \textsc{Olbers} of 19 February 1826 (Br. G.-O. 2, p.~438): ``\textls[100]{Independence}, that is the great watchword for intellectual work that goes deep. But when my head is full of mental images hanging in the air and the hour comes for me to lecture, I cannot tell you how exhausting it is for me to make the leap and call a quite different set of ideas back to mind, and how hard I often find things that under other circumstances I would think a wretched bit of ABC work.\ .\ .\ .\quad But, dear \textsc{Olbers}, I will not weary you with complaints about things that cannot be changed; my whole position
\endgroup
\begingroup\Xleaf{en}{orig}{345}{IV 14}\ArithmeticHead{14}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\nobreak{}in life would have to be different if troubles of this kind were not to keep recurring''.
\par
What comes through in these remarks is that it was not only a lack of leisure that held back his theoretical research; \textsc{Gauss}'s own temperament also stood in the way. ``It is true'', he writes to \textsc{Bolyai}, his friend from his youth, on 20 April 1848 (Br. G.-\textsc{Bolyai}, p.~132), ``my life has been adorned with much that the world thinks enviable. But believe me, dear \textsc{Bolyai}, the \textls[100]{bitter} sides of life, of mine at least, which run through it like a red thread and against which we grow more and more defenseless as we grow older, are not even a hundredth part offset by what brings us joy. I readily admit that many others would have found it much easier to bear the very turns of fate that I have found, and still find, so hard to bear. But our temperament is part of who we are; the Creator of our existence gave it to us, and there is little we can do to change it''. This is not the place to speak of the sorrow that befell \textsc{Gauss} in his home more than once. It had ``only too deeply and too often clouded'' the ``serenity of mind'' he needed for his scientific work (letter to \textsc{Bessel} of 28 February 1839, Br. G.-\textsc{Bessel}, p.~524).
\par
The sensitivity to unpleasant impressions that \textsc{Gauss} speaks of in his letter to \textsc{Bessel} of 14 March 1824 surely helped make him avoid touching in print on subjects that might give rise to disputes. How cautiously he handles imaginary quantities in his dissertation, and as for their geometrical interpretation, which by his own account he already had before 1799, he withheld it then and made it public only in 1831. Likewise, he did not work out his anti-Euclidean geometry for publication. ``Perhaps it will not be done at all in my lifetime, for I dread the clamor of the Boeotians if I were to state my view \textls[100]{in full}'' (letter to \textsc{Bessel} of 27 January 1829, W. VIII, p.~200).
\par
This reluctance had been heightened by the bitter experience \textsc{Gauss} had had to endure when, in his 1816 review of the theories of parallels by \textsc{Schwab} and \textsc{Metternich} (W. IV, p.~364, VIII, p.~170), he ventured to hint that \textsc{Euclid}'s eleventh axiom could not be proved: ``They flung \Xleaf{en}{orig}{346}{IV 15}\ArithmeticHead{15}{R}{THE FOUNDATIONS OF GEOMETRY.}\setcounter{footnote}{0}\nobreak{}muck at it'', he writes to \textsc{Schumacher} on 15 January 1827 (Br. G.-\textsc{Sch.} II, p.~94)\begingroup\GPbothways{en-89}\footnote{It has not yet been possible to establish who made the malicious attack.}\endgroup. Such attacks were probably what \textsc{Gauss} had in mind when he wrote to \textsc{Gerling} on 25 August 1818: ``I am glad you have the courage to express yourself [in your textbook] as though you acknowledged the possibility that our theory of parallels, and hence our whole geometry, might be false. But the wasps whose nest you are stirring up will fly around your head'' (W. VIII, p.~179).
\par
There was also the low opinion \textsc{Gauss} held of the great majority of mathematicians. As early as 16 December 1799 he writes to \textsc{Wolfgang Bolyai}, who had sent him an attempt to prove the parallel axiom: ``Do be sure to make your work known soon; you will surely reap for it the thanks, not indeed of the public at large (which includes many a person who passes for a skilled mathematician), for I am growing more and more convinced that the number of true geometers is exceedingly small and that most people can neither judge nor even understand the difficulties of such work—but surely the thanks of all those whose judgment, and theirs alone, can really matter to you'' (W. VIII, p.~159). When \textsc{Wolfgang Bolyai} sent his old friend his son \textsc{Johann}'s \textit{Scientia spatii absolute vera} in 1832, in which the riddle of the question of parallels had been solved, his friend replied on 6 March 1832: ``Most people simply have no real sense of what matters here, and I have found only a few who took any particular interest in what I told them. To do that, you must first have felt quite keenly what is really missing, and most people have no clear idea of that at all'' (W. VIII, p.~221). \textsc{Gauss} speaks still more sharply in a letter to \textsc{Gerling} of 25 June 1815: ``It seems to me important in more ways than one to keep the students' sense of rigor alive, since most people are only too ready to lapse into lax standards. Even our greatest mathematicians generally have rather dull antennae in this respect'' (letter in the \textsc{Gauss} Archive). But there is a good deal of contempt for humankind in the advice \textsc{Gauss} gives his younger friend \textsc{Möbius} on 29 September 1837: ``One \Xleaf{en}{orig}{347}{IV 16}\ArithmeticHead{16}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}must always bear in mind that, where the readers one is writing for take no exception, it may not be at all wise to go deeper than is good for them'' (W. XI\textsubscript{1}, p.~19).
\par
In complaining of a lack of understanding, \textsc{Gauss} probably also had in mind the letters he had exchanged with \textsc{Schumacher} in 1831, when the latter thought he had proved the parallel axiom (W. VIII, pp.~210–219). \textsc{Schumacher} could not be persuaded that his method was inadequate and sent \textsc{Gauss}'s detailed letter of 12 July 1831 to \textsc{Bessel}. ``A wild business, though'', the latter answered on 1 August 1831, ``this in \textsc{Gauss}'s letter (which I return here), that the circumferences of two circles with radii \(r\) and \(r'\) should not be in the ratio \(r:r'\). I do not doubt it, since \textsc{Gauss} says so; but I find this inequality so hard to visualize that, to use \textsc{Kulenkamp}'s old expression\begingroup\GPbothways{en-90}\footnote{\textsc{Andreas Gottlieb Kulenkamp} was the proprietor of the trading house in Bremen where \textsc{Bessel} had worked from 1799 to 1806.}\endgroup{}, I can form no mental picture of it'' (copy of the letter in the \textsc{Gauss} Archive).
\par
The restraint \textsc{Gauss} practiced carried the risk that others might get there ahead of him, and this did in fact happen repeatedly. But \textsc{Gauss} was not sensitive on that score. On 30 January 1812 he writes to \textsc{Laplace}: ``I have many things in my papers for which I may perhaps lose priority of publication, but so be it; I would rather let things \textls[100]{ripen}'' (W. X\textsubscript{1}, p.~374), and when \textsc{Abel} published his \textit{Recherches}, he was content to say that the Norwegian had spared him the trouble of working out about a third of the material, ``especially since he had carried out all the derivations with great elegance and concision'' (letter to \textsc{Bessel} of 30 March 1828, Br. G.-\textsc{Bessel}, p.~477). In the case of \textsc{Johann Bolyai}'s \textit{Scientia spatii}, he was even delighted that it should be his old friend's son who had got there ahead of him in so remarkable a way (letter of 6 March 1832, W. VIII, p.~221).
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{348}{IV 17}\ArithmeticHead{17}{R}{THE FOUNDATIONS OF GEOMETRY.}
\begin{center}
\Xplace{en-IV-h2}\textls[100]{A. From the beginnings of non-Euclidean geometry to the}\\
\textls[100]{discovery of transcendental trigonometry (1792–1817).}\par\medskip
\Xplace{en-IV-s3}\textbf{3.}\par\smallskip
\textls[100]{Introductory remarks. The period of youth (1792–1795).}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}On 5 August 1827, on the strength of a letter \textsc{Schumacher} had written to him, \textsc{Jacobi} told \textsc{Legendre} that \textsc{Gauss} had already known in 1808 some of the theorems \textsc{Jacobi} had published in the Astronomische Nachrichten (\textsc{Jacobi}, Werke I, p.~394). \textsc{Legendre} replied on 30 November: ``How is it that Mr. \textsc{Gauss} dared to have word sent to you that he knew most of your theorems and had discovered them as early as 1808? Such an excess of impudence is incredible in a man with enough merit of his own to have no need to appropriate other people's discoveries'' (p.~398), and on 14 April 1828 he adds: ``There are people like Mr. \textsc{Gauss} who would have no scruples about robbing you, if they could, of the fruit of your researches and claiming that they had long had those results themselves. A thoroughly absurd claim, to be sure: for if Mr. \textsc{Gauss} had hit on discoveries like these, which to my mind surpass everything that has been done in analysis up to now, he would most certainly have hurried to publish them'' (p.~418).
\par
\textsc{Gauss}'s posthumous papers, on the other hand, have shown that he began investigating the lemniscatic functions as early as 1797, that by 1800 he had recognized the essential properties of the general elliptic functions, and that in 1808 he resumed these investigations and turned to the problem of division, to which the theorems discovered by \textsc{Jacobi} relate.
\par
In other cases, too, the accounts \textsc{Gauss} gave of his mathematical discoveries have been confirmed down to the last detail by notes in his posthumous papers or by letters. How could it be otherwise with a man so devoted to the truth and so conscientious? \textsc{Gauss} was helped in this by an unusually faithful memory. He also made frequent use of the entries he had made for himself from 1796 to 1815 in a journal of notes, or \textit{diary} (W. X\textsubscript{1}, pp.~488–572); in later years, the practice was reversed: he used to enter in notebooks 
\Xleaf{en}{orig}{349}{IV 18}\ArithmeticHead{18}{L}{STÄCKEL, GAUSS AS GEOMETER.}\nobreak{}brief remarks on mathematical theorems he had mentioned in letters. To be sure, there are occasional statements that seem to contradict one another, but in the vast majority of cases careful interpretation has made it possible to reconcile them, and so we may have full confidence in what \textsc{Gauss} says about how his ideas arose.
\par
We should judge in this light, too, what \textsc{Gauss} said about the beginnings of his work on the foundations of geometry.
\par
On 28 November 1846 \textsc{Gauss} writes to \textsc{Schumacher} that as early as 1792, when he was 15, he had thought of a geometry ``that would have to hold and could hold in strict consistency if \textsc{Euclid}'s geometry is not the true one'', that is, if the eleventh axiom does not hold (W. VIII, p.~238). This can only mean the first flash of the idea. For just before this, on 2 October 1846, \textsc{Gauss} had told \textsc{Gerling} that the theorem that in any geometry independent of the parallel axiom the area of a polygon is proportional to the deviation of the sum of its exterior angles from \(360^0\) was ``the first theorem of the theory, the one lying, as it were, on the threshold, which I had already seen to be necessary in 1794'' (W. VIII, p.~266). We shall see that this relation between the area and the angle sum of a polygon was a point on which \textsc{Gauss}'s theory turned, and we may therefore assume that the time when he arrived at so fundamental an insight was firmly fixed in his memory.
\par
When \textsc{Wolfgang Bolyai} sent his old friend his son \textsc{Johann}'s \textit{Scientia spatii absolute vera}, \textsc{Gauss} remarked on 6 March 1832 that the contents of the paper agreed almost throughout ``with his own meditations, some of which went back as far as 30 to 35 years'' (W. VIII, p.~221). That takes us back to the years from 1797 to 1802. It was at this time, then, that \textsc{Gauss} began to work out more extensively the consequences of denying the truth of \textsc{Euclid}'s eleventh axiom. And indeed the \textit{diary} has the following entry under September 1799 (T. No. 99): ``We have made excellent progress in the foundations of geometry''. Just what this excellent progress consisted in remains to be discussed.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{350}{IV 19}\ArithmeticHead{19}{R}{THE FOUNDATIONS OF GEOMETRY.}
\noindent\hspace*{\parindent}Let us go on through the evidence. A little earlier, on 17 May 1831, \textsc{Gauss} had reported to \textsc{Schumacher} that he had ``begun to write down some of his meditations on parallel lines, some of which are already nearly 40 years old'' (W. VIII, p.~213). So here he goes all the way back to the first seeds of the idea, for which he had given the years 1792 and 1794. The same dating appears in the letter to \textsc{Taurinus} of 8 November 1824: ``I suspect you have not been working on this subject [the theory of parallels] for very long. I have been at it for over 30 years, and I do not think anyone can have worked more on this second part in particular [where the sum of the angles of a triangle is less than two right angles] than I have, although I have never made anything about it public'' (W. VIII, p.~186).
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{350b}{IV 19b}\ArithmeticHead{19}{R}{THE FOUNDATIONS OF GEOMETRY.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-IV-s4}\textbf{4.}\par\smallskip
\textls[100]{Progress in the foundations of geometry (1795–1799).}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}When \textsc{Gauss} began his studies in Göttingen in October 1795, he had already, as we noted, recognized the weak point in \textsc{Euclid}'s edifice and, at least as far as the area of polygons was concerned, had pursued the consequences of rejecting the parallel axiom.
\par
Toward the end of the eighteenth century, investigations into the foundations of geometry drew the keen interest of mathematicians and, well beyond them, of much of the educated public. The impetus had come from two directions.
\par
From the end of the seventeenth century onward, \textsc{Hume}, \textsc{Leibniz}, and \textsc{d’Alembert}, to name just a few important figures, had raised the question of the nature of mathematical knowledge, and \textsc{Kant}'s \textit{Kritik der reinen Vernunft} (1781, 1787) had brought this question squarely into the center of philosophical discussion. It was the theory of parallels in particular that people qualified and unqualified alike tried their hand at, for \textsc{Euclid}'s eleventh axiom lacked that mark of evident certainty that the a priori was supposed to have\begingroup\GPbothways{en-91}\footnote{I. \textsc{Kant}, \textit{Kritik der reinen Vernunft}, 1st ed. 1781, p.~25, 2nd ed. 1787, p.~39: ``So too, all geometrical principles are .\ .\ . derived never from general concepts .\ .\ ., but from intuition, and indeed \textls[100]{a priori} with apodictic certainty''.}\endgroup; one can see quite clearly 
\Xleaf{en}{orig}{351}{IV 20}\ArithmeticHead{20}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}how, from 1781 on, the flood of publications on the question of parallels swells\begingroup\GPbothways{en-92}\footnote{Cf. the bibliography in P. \textsc{Stäckel} and F. \textsc{Engel}, \textit{die Theorie der Parallellinien von Euklid bis auf Gauss}, Leipzig 1895; cited below as P. Th.}\endgroup.
\par
Influences came from another direction as well. The French Revolution led to the founding of new schools of higher learning in Paris, the École polytechnique and the École normale, to which the country's leading mathematicians were appointed. This prompted them to return to the elements of their science. \textsc{Lagrange} did not think it beneath him to lecture on the elements of arithmetic and algebra\begingroup\GPbothways{en-93}\footnote{J. L. \textsc{Lagrange}, \textit{Leçons élémentaires sur les mathématiques, données à l’École normale en 1795}, Oeuvres vol. 7, p.~183.}\endgroup, and in 1794 \textsc{Legendre} brought out his elements of geometry, which enjoyed unusual success and reached its twelfth edition in 1823\begingroup\GPbothways{en-94}\footnote{A. M. \textsc{Legendre}, \textit{Eléments de géométrie}, Paris 1794; 12th ed., Paris 1823.}\endgroup. In the theory of parallels \textsc{Legendre} had tried to remedy the shortcomings in \textsc{Euclid}, but the continual changes from one edition to the next show that he was on shaky ground; as his final, comprehensive publication of 1833 makes clear\begingroup\GPbothways{en-95}\footnote{A. M. \textsc{Legendre}, \textit{Réflexions sur les différentes manières de démontrer la théorie des parallèles}, Mém. de l’Acad., vol. 12, for 1828, Paris 1833, p.~367.}\endgroup, he was never able to rise to the idea that the eleventh axiom could not be proved\begingroup\GPbothways{en-96}\footnote{In his letter to \textsc{Olbers} of 30 July 1806 (W. VIII, pp.~139, 165), \textsc{Gauss} remarks that it seems to be his fate to compete with \textsc{Legendre} in nearly all his theoretical work, and he gives as examples higher arithmetic, the transcendental functions connected with the rectification of the ellipse, the first principles of geometry, and the method of least squares. 
\par
 In higher arithmetic there is \textsc{Legendre}'s \textit{Essay sur la théorie des nombres}, Paris 1798, whose relation to the \textit{Disquisitiones arithmeticae} \textsc{Chebyshev} has described well in his \textit{Theorie der Kongruenzen} (translated into German by \textsc{Schapira}, Berlin 1889); in particular, the law of reciprocity for quadratic residues should also be mentioned; cf. \textsc{Bachmann}, W. X\textsubscript{2}, essay I, p.~14. \textsc{Legendre} treated elliptic integrals in his foundational \textit{Mémoire sur les transcendantes elliptiques}, Paris 1794, and then devoted two extensive works to them: \textit{Exercices de calcul intégral}, 3 vols., Paris 1811–1816; \textit{Traité des fonctions elliptiques}, 3 vols., Paris 1825–1832. \textsc{Legendre} develops the method of least squares in \textit{Nouvelles méthodes pour la détermination des orbites des comètes}, Paris 1805, while \textsc{Gauss}'s \textit{Theoria motus corporum coelestium} did not appear until 1809 (cf. also W. VIII, pp.~136–141 and X\textsubscript{1}, pp.~373 and 380). 
\par
 We might add that \textsc{Gauss} and \textsc{Legendre} both worked on the theory and practice of geodesy, and that \textsc{Legendre}'s theorem on reducing a small spherical triangle to a plane triangle with sides of the same lengths helped prompt \textsc{Gauss}'s investigations into the general theory of curved surfaces. The two also met on the question of the attraction of homogeneous ellipsoids; for \textsc{Legendre}, we should mention the memoirs in the Mémoires des savants étrangers, vol. 10, Paris 1785, and in the Mémoires de l’Institut, for 1810, part 2, Paris 1814. Finally, there is the work on the \textsc{Euler} integral that \textsc{Gauss} denoted by \(\Pi\) and \textsc{Legendre} by \(\Gamma\) (\textit{Exercices}, vol. I, pp.~222–307). 
\par
 Comparing their achievements shows that \textsc{Legendre} had a keen eye for the places where mathematical research could make headway. His tireless industry and analytical skill earned him a series of fine successes, yet in each case he stopped at a level it was left to \textsc{Gauss}'s genius to surpass. This emerges particularly clearly in the foundations of geometry.}\endgroup.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{352}{IV 21}\ArithmeticHead{21}{R}{THE FOUNDATIONS OF GEOMETRY.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}The University of Göttingen took a lively part in the movement whose rise we have just described. The professor of mathematics at the time was \textsc{Kästner} (1719–1800). He eagerly collected the literature on the theory of parallels and encouraged \textsc{Klügel} to write a dissertation that is still valuable today, his \textit{Recensio conatuum praecipuorum theoriam parallelarum demonstrandi} of 1763. In his afterword \textsc{Kästner} says that a proof of the parallel axiom can be hoped for only through a more precise development of the geometry of position, which had died with \textsc{Leibniz}. For the present, all that can be done is to state \textsc{Euclid}'s demand openly as a postulate; no one in their right mind would want to dispute it. In his later lectures \textsc{Kästner} ``despaired of the possibility of a solution and, with incomprehensible resignation, advised blind acceptance rather than a search for the true proof'' (P. Th. pp.~139–141). His colleague at the neighboring University of Helmstedt, \textsc{Joh. Friedr. Pfaff} (1765–1825), took much the same view as \textsc{Kästner}: he thought all that could be done was to replace the parallel axiom with a simpler one, to simplify it (P. Th. p.~215).
\par
When \textsc{Gauss} came to Göttingen, J. \textsc{Wildt} (1770–1844) was just qualifying to lecture in mathematics with a dissertation on the theory of parallels\begingroup\GPbothways{en-97}\footnote{J. \textsc{Wildt}, \textit{Theses quae de lineis parallelis respondent}, Göttingen 1795. In the Göttinger Gelehrte Anzeigen for 1800, pp.~1769–1772, \textsc{Wildt} published three ``proofs based on pure intuition'' of the eleventh axiom.}\endgroup. The extraordinary professor of astronomy, \textsc{Carl Felix Seyffer} (1762–1822), was also an enthusiast in this field. In 1801 he published in the Göttinger Gelehrte Anzeigen two reviews of attempts to prove the parallel axiom. They show that he had read the papers with understanding and judgment; indeed, \textsc{Seyffer} had come to see \Xleaf{en}{orig}{353}{IV 22}\ArithmeticHead{22}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}that ``it seemed more than doubtful whether the eleventh axiom could be proved at all without calling in a new axiom'' (P. Th. p.~214).
\par
While \textsc{Gauss} never became particularly close to \textsc{Kästner} or \textsc{Wildt}, he saw \textsc{Seyffer} socially and kept up a correspondence with him until the latter's death. Their conversations also touched on the theory of parallels, for on 26 June 1801 \textsc{Seyffer} writes to \textsc{Gauss}: ``Perhaps you would be interested to know that I wrote the review of \textsc{Schwab}'s theory of parallels in the local paper [the Gött. Gel. Anzeigen]. I wish you would tell me your enlightening ideas on the subject sometime'' (letter in the \textsc{Gauss} Archive).
\par
It was at \textsc{Seyffer}'s house that \textsc{Gauss} met the closest friend of his youth, the Hungarian \textsc{Wolfgang Bolyai}. ``When \textsc{Wolfgang} came to Göttingen'', his son \textsc{Johann} relates, ``he met \textsc{Gauss} by chance at the professor's [\textsc{Seyffer}'s] and spoke there frankly and firmly about the carelessness with which mathematics was treated; shortly afterward he came across \textsc{Gauss} while out walking by the rampart, and the two drew closer. My father spoke, among other things, of his ideas about defining the straight line and about possible ways of proving the eleventh axiom, and \textsc{Gauss}, who by then had already grown into a colossus in the higher regions of science, especially in number theory, burst out, delighted and surprised, with the laconic words: You are a genius; you are my friend!—and at once their bond of brotherhood was sealed''\begingroup\GPbothways{en-98}\footnote{\textsc{Wolfgang} and \textsc{Johann Bolyai}, \textit{Geometrische Untersuchungen}, edited by P. \textsc{Stäckel}, Leipzig 1913, part 1: Leben und Schriften der beiden \textsc{Bolyai}, p.~8; cited below as \textsc{Bol.}}\endgroup. Of the time the two friends spent together, \textsc{Wolfgang} says: ``He was very modest and showed little; you could spend not three days with him, as with Plato, but years, without recognizing his greatness. A pity I did not know how to open and read this untitled, silent book. I did not know how much he knew, and once he saw what I was like, he thought highly of me, without knowing how little I am. What bound us together was a genuine (not superficial) passion for mathematics and our agreement in moral outlook, so that often, as we walked together, we would go for hours without a word, each absorbed in his own thoughts'' (\textsc{Bol.} p.~9).
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{354}{IV 23}\ArithmeticHead{23}{R}{THE FOUNDATIONS OF GEOMETRY.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}We do not know what \textsc{Bolyai} and \textsc{Gauss} said to each other about the parallel axiom. What we do know is that, after his friend returned to Braunschweig in the fall of 1798, \textsc{Wolfgang} made strenuous efforts to prove the axiom and that in May 1799 he thought he had reached his goal. Before leaving Germany, \textsc{Bolyai} had in fact met \textsc{Gauss} once more. The two took leave of one another at Klausthal in the Harz on 24 May 1799, and it was at this meeting that \textsc{Wolfgang} spoke of his ``Göttingen theory of parallels''. A passage in \textsc{Gauss}'s letter to \textsc{Wolfgang} of 16 December 1799 refers to this: ``I am very sorry I did not take advantage of our living nearer one another then to learn more about your work on the first principles of geometry. I would surely have spared myself a good deal of wasted effort and had more peace of mind than someone like me can have while there is still so much to be desired in a subject like this. I myself have come a long way in my work on it (though my other, quite unrelated affairs leave me little time for it); but the path I have taken leads not so much to the goal people hope for, and which you assure me you have reached, as to casting doubt on the truth of geometry'' (W. VIII, p.~159).
\par
In the letter \textsc{Gauss} only hints at the results he had reached in September 1799, as the \textit{diary} (T. No. 99) shows. He continues: ``To be sure, I have hit on a number of things that most people would already accept as a proof, but which to my mind prove as good as \textls[100]{nothing}. For example, if one could prove that, given any area, a rectilinear triangle of greater area is possible, I can prove the whole of geometry with complete rigor. Most people would probably let that pass as an axiom; I would not. After all, it might well be that no matter how far apart one took the three vertices of the triangle in space, its area would always remain under (below) a given bound. I have several theorems of this kind, but I find nothing satisfactory in any of them'' (W. VIII, p.~159).
\par
No notes on the investigations \textsc{Gauss} speaks of have come down to us. It is very likely, however, that the letter to
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{355}{IV 24}\ArithmeticHead{24}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}
\noindent\textsc{Bolyai} of 6 March 1832 (W. VIII, p.~220) gives an account of part of these investigations. In this letter, which we have cited several times, \textsc{Gauss} says that he had meditated on the foundations of geometry as early as 30 to 35 years before and that, to his surprise, the results of \textsc{Johann Bolyai}'s \textit{Scientia spatii} agreed with his own almost throughout. In some parts he had taken somewhat different paths, and by way of a specimen he gives the main lines of a purely geometrical proof of the theorem that in anti-Euclidean geometry the difference between the angle sum of a triangle and \(180^0\) is proportional to its area. The proof begins with the theorem that the asymptotic triangle, whose three vertices lie at infinity, has a definite finite area. No derivation is given\begingroup\GPbothways{en-99}\footnote{A simple drawing that uses only the most elementary properties of asymptotic lines turns such a triangle into a wholly finite quadrilateral of the same area. Cf. H. \textsc{Liebmann}, \textit{Zur nichteuklidischen Geometrie}, Leipziger Berichte, vol. 58, 1906, p.~560; \textit{Nichteuklidische Geometrie}, 2nd ed., Leipzig 1912, p.~53.}\endgroup. For the area of a triangle with one finite vertex and with the opposite side asymptotic to the other two sides, he then gets a functional equation that is easily solved among continuous functions. Now a triangle lying wholly in the finite part is formed from an asymptotic triangle by removing triangles with one finite vertex, and so the assertion to be proved finally follows.
\par
However \textsc{Gauss} may have gone about it in 1799, his letter of 16 December 1799 shows in any case that he was then following the path \textsc{Saccheri} (1733) and \textsc{Lambert} (1766) had taken before him: systematically developing the consequences of assuming that \textsc{Euclid}'s parallel axiom does not hold. Since \textsc{Gauss} found no contradiction in doing so, the truth of \textsc{Euclid}ean geometry came to seem doubtful to him. The idea that non-Euclidean geometry could be ``true'' had, incidentally, already been stated openly by \textsc{Lambert} (P. Th. p.~200).
\par
This raises two questions: whether \textsc{Gauss} knew these works, and when he might have come to know them. They were certainly \Xleaf{en}{orig}{356}{IV 25}\ArithmeticHead{25}{R}{THE FOUNDATIONS OF GEOMETRY.}\setcounter{footnote}{0}\nobreak{}available to him in the Göttingen University Library, which he used diligently as a student. But we must bear in mind that these writings remained unknown to \textsc{Wolfgang Bolyai}; that is clear beyond any doubt from what his son says (\textsc{Bol.} pp.~221–223).
\par
On the other hand, \textsc{Lambert}'s theory of parallels was later discussed among \textsc{Gauss}'s students, as letters from \textsc{Bessel} to \textsc{Encke} of 9 July 1821 and from \textsc{Encke} to \textsc{Bessel} of 13 October 1821 show (copies in the \textsc{Gauss} Archive). \textsc{Lambert} is also mentioned in \textsc{Bessel}'s letter to \textsc{Gauss} of 10 February 1829 (W. VIII, p.~201). Finally, \textsc{Gauss} owned J. W. H. \textsc{Lehmann}'s \textit{Mathematische Abhandlungen}, Zerbst 1829, which cites \textsc{Saccheri} and \textsc{Lambert}; marginal notes and signs of use suggest that \textsc{Gauss} had read in it and paid attention to the passages on the theory of parallels\begingroup\GPbothways{en-100}\footnote{Cf. P. \textsc{Stäckel}'s paper: \textit{F. A. Taurinus}, Abhandlungen zur Geschichte der Mathematik, issue 9, Leipzig 1899, p.~427.}\endgroup.
\par
The decisive point in judging \textsc{Gauss}'s achievement is that neither \textsc{Saccheri} nor \textsc{Lambert} had pushed as far as non-Euclidean plane trigonometry, although \textsc{Lambert} had come close to it with the idea that ``the third hypothesis would hold on an imaginary spherical surface'' (P. Th. p.~203); for only trigonometry establishes the consistency of absolute geometry in the plane and so leads to the conviction that all attempts to prove the parallel axiom by constructions in the plane are bound to fail.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{356b}{IV 25b}\ArithmeticHead{25}{R}{THE FOUNDATIONS OF GEOMETRY.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-IV-s5}\textbf{5.}\par\smallskip
\textls[100]{Wavering and doubt (1799–1805).}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}We return to the relations between \textsc{Gauss} and \textsc{Bolyai}. Back in Transylvania in the summer of 1799, \textsc{Wolfgang} was at first taken up with other affairs and put mathematics aside. Only after taking up the professorship in mathematics and physics at the Reformed Protestant college in Maros-Vásárhely in the spring of 1804 did he return to the ``Göttingen theory of parallels'', polish it, and send the draft to \textsc{Gauss} on 16 September 1804. ``I cannot find the error. You examine it, faithful to the truth, and 
\Xleaf{en}{orig}{357}{IV 26}\ArithmeticHead{26}{L}{STÄCKEL, GAUSS AS GEOMETER.}\nobreak{}write to me as soon as you possibly can.\ .\ .\ . If you think this little work worth it (supposing you do), send it to a worthy academy to have it judged'' (Br. G.-\textsc{Bolyai}, p.~65).
\par
How did \textsc{Gauss} respond to his friend's efforts to prove the parallel axiom? Differently from what his letter of 16 December 1799 would lead us to expect. He writes on 25 November 1804: ``I have read through your paper with great interest and attention, and took real delight in the genuine depth and acuteness of your reasoning. But you do not want empty praise from me, which might in any case seem somewhat biased if only because your line of thought has so much in common with the one I followed when I first tried to untie this Gordian knot, as I have gone on trying in vain to do. You want only my honest, unvarnished judgment. And that is that your procedure does \textls[100]{not} yet satisfy me. I shall try to bring to light, as clearly as I can, the stumbling block I still find in it (which again belongs to the same \textls[100]{group} of reefs on which my attempts have foundered so far). I do still hope that one day there will be a passage through those reefs, and before my end at that. But I have so many other things on hand just now that I cannot give it any thought at present, and believe me, I shall be heartily glad if you get there before me and manage to overcome all the obstacles. I would then take the greatest pleasure in doing everything to see that your achievement gets its due and is brought to light, as far as it lies in my power'' (W. VIII, p.~160).
\par
\textsc{Bolyai} took these remarks as encouragement to go on trying to find the proof, and rightly so. ``On the whole he liked my ideas very much, and he drew my attention [in the letter of 25 November 1804] to what a matter of the highest importance the subject of parallels was, though he was by no means satisfied with it [the Göttingen theory of parallels]'' (\textsc{Bol.} p.~90). On 27 December 1808 he sent \textsc{Gauss} an addendum (Br. G.-\textsc{Bolyai}, p.~96, cf. \textsc{Bol.} p.~223). When no answer came, the correspondence broke off until 1816. Until about that year \textsc{Wolfgang} wrestled hard with the two-thousand-year-old problem, and in the end came away with nothing but the realization \Xleaf{en}{orig}{358}{IV 27}\ArithmeticHead{27}{R}{THE FOUNDATIONS OF GEOMETRY.}\nobreak{}that he had wasted all his efforts. ``I have carried out dreadful, gigantic labors, have done far better than anything previously [achieved], but I have never found complete satisfaction; here, though, the rule is: if it falls a little short of the highest, it sinks toward the lowest'' (\textsc{Bol.} p.~77).
\par
When, in the spring of 1820, \textsc{Johann Bolyai} told his father from Vienna, where he had been a student at the military engineering academy since 1818, that he was trying to prove the eleventh axiom, his father was horrified and implored him \textit{in} the most moving words to leave the theory of parallels alone. ``Do not waste an hour on it. It brings no reward, and it poisons your whole life. Even a hundred great geometers racking their brains for centuries could not possibly prove [the eleventh] without a new axiom. I do think I have exhausted every conceivable idea on the subject. If \textsc{Gauss} had gone on spending his time brooding over the eleventh axiom, his results on polygons, his \textit{Theoria motus corporum coelestium}, and all his other work would never have seen the light, and he would have fallen far behind. I can show in writing that he racked his brains over parallels. He said, both in conversation and in writing, that he had thought about it in vain'' (\textsc{Bol.} p.~90).
\par
His father's emphatic warnings did not put \textsc{Johann} off; on the contrary, his desire to break through at any cost grew fiercer than ever (\textsc{Bol.} p.~79). Toward the end of 1823 he managed to cut the Gordian knot. The unexpected solution he found was by then already known to \textsc{Gauss}, who, as we shall see, had reached certainty around 1816 after a long period of doubt.
\par
At the beginning of his letter of 25 November 1804, \textsc{Gauss} had hinted that his line of thought resembled \textsc{Wolfgang}'s. The latter had considered the line formed by erecting perpendiculars of equal length at equally spaced points on the same side of a straight line and joining successive endpoints by straight lines. In Euclidean geometry this gives a parallel to the baseline, whereas in non-Euclidean geometry it gives a broken line made up of segments of equal length meeting at equal angles. \textsc{Bolyai} had tried to show that a 
\Xleaf{en}{orig}{359}{IV 28}\ArithmeticHead{28}{L}{STÄCKEL, GAUSS AS GEOMETER.}\nobreak{}broken line of this kind, if followed far enough, must cross the baseline; this would prove that the assumption that the eleventh axiom does not hold leads to a contradiction. A remark on the last page of the notebook ``\textit{Mathematische Brouillons}'' (W. VIII, p.~163) shows that \textsc{Gauss} had tried going in the same direction, though the entries in that notebook do not begin until October 1805.
\par
Between 1799 and 1804, however, \textsc{Gauss} had also tried to make headway by another route. Notes from 1803 (W. X\textsubscript{1}, p.~451) show him making several attempts to use geometrical constructions and the functional equations derived from them—the same method, then, that \textsc{Gauss} also used for the area of a triangle (see p.~24)—to derive the relations among the parts of a triangle. His efforts came to nothing at the time; perhaps that is why, in contrast to the doubt he expressed in 1799 about the truth of geometry, he speaks in 1804 of hoping to find, before his end, a passage to the harbor of a proof of the parallel axiom.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{359b}{IV 28b}\ArithmeticHead{28}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-IV-s6}\textbf{6.}\par\smallskip
\textls[100]{The Discovery of Transcendental Trigonometry (1805–1817).}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Schumacher} spent the winter semester of 1808/9 in Göttingen to train as an astronomer with \textsc{Gauss}; while there he made notes on his conversations with \textsc{Gauss}. Under November 1808 these ``\textit{Gaussiana}'' contain the remark: ``\textsc{Gauss} has reduced the theory of parallels to this: if the accepted theory were not true, there would have to be a constant line whose length was given a priori, which is absurd. Yet he himself does not think this work sufficient'' (W. VIII, p.~165). This shows that \textsc{Gauss} was still wavering in 1808. ``We will not attach so much as the slightest weight here to the words ‘which is absurd’, for it is highly likely that \textsc{Schumacher} added them himself; what we do attach weight to is the sentence that follows. If \textsc{Gauss} himself did not think his investigations complete, he must \Xleaf{en}{orig}{360}{IV 29}\ArithmeticHead{29}{R}{THE FOUNDATIONS OF GEOMETRY.}\setcounter{footnote}{0}\nobreak{}still have half believed in \textsc{Euclid}; at any rate, even then he was not fully convinced that the parallel axiom could not be proved''\begingroup\GPbothways{en-101}\footnote{F. \textsc{Engel}, \textit{Lobatschefskijs Leben und Schriften}, in \textit{N. I. Lobatschefskij, zwei geometrische Abhandlungen}, edited by F. \textsc{Engel}, Leipzig 1898–99, p.~380; cited below as \textsc{Lob.}}\endgroup.
\par
\textsc{Lambert} had already recognized in 1766 (P. Th. p.~200) that in non-Euclidean geometry, where similarity of figures ceases to hold just as it does in spherical geometry, there is a unit of length given a priori; and in 1794 \textsc{Legendre} had based a proof of the parallel axiom on the supposed absurdity of such an absolute measure.
\par
A remark by \textsc{Gauss} from 1813 is probably to be read in the same sense: ``In the theory of parallels we are still no further along than \textsc{Euclid} was. This is the shameful part of mathematics, which sooner or later must take on quite a different form'' (W. VIII, p.~166). This calls to mind \textsc{d’Alembert}'s remark of 1759: ``The definition and properties of the straight line and of parallel straight lines are the reef and, so to speak, the disgrace (the scandal) of elementary geometry''\begingroup\GPbothways{en-102}\footnote{J. \textsc{d’Alembert}, \textit{Mélanges de littérature, d’histoire et de philosophie}, vol. V, 4th ed., Amsterdam 1767, p.~200.}\endgroup.
\par
A different note is struck in the review of two attempted proofs that \textsc{Gauss} published in the Göttinger Gelehrte Anzeigen of 20 April 1816 (W. IV, p.~364, VIII, p.~170). Here he speaks of the ``vain effort to hide the gap that cannot be filled behind an unsound fabric of sham proofs''. That \textsc{Gauss} meant this as a hint of his conviction that the eleventh axiom could not be proved is confirmed by the letter to \textsc{Schumacher} of 15 January 1827, quoted on pp.~8, 9. Further evidence that he had now reached certainty is his letter to \textsc{Gerling} of 11 April 1816, from the very time when he wrote that review (W. VIII, p.~168). \textsc{Gauss} here comments, at \textsc{Gerling}'s request, on the attempted proof by \textsc{Legendre} mentioned earlier and says: ``It seems a little paradoxical that a constant line should be possible, as it were, a priori; but I find nothing contradictory in it. It would even be desirable for \textsc{Euclid}'s geometry \Xleaf{en}{orig}{361}{IV 30}\ArithmeticHead{30}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}not to be true, since we would then have a universal measure a priori. For example, one could take as the unit of space the side of the equilateral triangle whose angles \(=59^0\,59'\,59''{,}99999\)''.
\par
\textsc{Gauss} could speak with such assurance, for he now had the trigonometry that holds in non-Euclidean geometry. We know this not from \textsc{Gauss}'s notes or letters, but by a stroke of luck. Also in April 1816 \textsc{Gauss} had received a visit from his student \textsc{Wachter}, who passed through Göttingen on his way to Danzig, where he had been appointed professor at the Gymnasium illustre\begingroup\GPbothways{en-103}\footnote{For this and the details that follow, cf. P. \textsc{Stäckel}'s paper: \textit{F. L. Wachter}, Math. Annalen, vol. 54, 1901, pp.~49–85.}\endgroup. Shortly before, \textsc{Wachter} had published in the Zeitschrift für Astronomie und verwandte Wissenschaften a review of the same theory of parallels by \textsc{Metternich} that \textsc{Gauss} had taken up in the Göttinger Gelehrte Anzeigen of 20 April 1816, so it is easy to see why their conversation turned to the foundations of geometry as well. A letter from \textsc{Wachter} to \textsc{Gauss} of 12 December 1816 refers to this: in it he reports on investigations into ``anti-Euclidean geometry'' that he had undertaken as a result of the conversation (W. VIII, p.~175). We learn from it that \textsc{Gauss} had told him about his transcendental trigonometry; \textsc{Wachter} had tried in vain to find a way into it. We may therefore assume that by then \textsc{Gauss} had non-Euclidean geometry ``developed to the point where he could solve all problems completely once the constant \(=C\) is given'', as he says in a letter to \textsc{Gerling} written not long afterward, on 16 March 1819 (W. VIII, p.~182).
\par
The firm position he had now reached comes through in the letter to \textsc{Olbers} of 28 April 1817: ``I am becoming more and more convinced that the necessity of our geometry cannot be proved, at least not \textls[100]{by the human} understanding or for the human understanding. Perhaps in another life we shall reach different insights into the nature of space that are beyond our reach now. Until then, we ought to rank geometry not with arithmetic, which stands entirely a priori, but on a level with, say, mechanics'' (W. VIII, p.~177).
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{362}{IV 31}\ArithmeticHead{31}{R}{THE FOUNDATIONS OF GEOMETRY.}
\noindent\hspace*{\parindent}We cannot say for certain how \textsc{Gauss} arrived at non-Euclidean trigonometry. His posthumous papers contain a derivation of the formulas that was probably written down in 1846 (W. VIII, p.~255). It uses geometrical constructions and the functional equations derived from them, a method that \textsc{Gauss}, as we have seen, had used as early as 1803, though without success. It is therefore natural to suppose that he followed this route between 1813 and 1816; but we must not take this for anything more than a conjecture.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{362b}{IV 31b}\ArithmeticHead{31}{R}{THE FOUNDATIONS OF GEOMETRY.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{en-IV-h3}\textls[100]{B. The development of non-Euclidean geometry (since 1817).}\par\medskip
\Xplace{en-IV-s7}\textbf{7.}\par\smallskip
\textls[100]{The period of geodesy and the theory of surfaces;}\\
\textls[100]{\textsc{Schweikart} and \textsc{Taurinus} (1817–1831).}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The hints at the unprovability of the parallel axiom in the notice of 1816 had not had the effect \textsc{Gauss} had expected, and, dreading the clamor of the Boeotians, he had resolved to make none of his views public in his lifetime. We see him all the more surprised and pleased, then, when on his solitary path he meets others striving for the same thing. That is what happened with \textsc{Schweikart} and \textsc{Taurinus}.
\par
The legal scholar \textsc{Schweikart} (1780–1859) had published a work on the theory of parallels in 1807\begingroup\GPbothways{en-104}\footnote{F. C. \textsc{Schweikart}, \textit{Die Theorie der Parallellinien, nebst dem Vorschlage ihrer Verbannung aus der Geometrie}, Jena and Leipzig 1807. Cf. P. Th. pp.~243–246.}\endgroup{} in which he objected that the usual definition of parallels as straight lines that do not meet brings in infinity, and called for geometry to be built on the existence of squares\begingroup\GPbothways{en-105}\footnote{Similarly, \textsc{Clairaut}, \textit{Éléments de Géométrie}, Paris 1741, had taken the existence of rectangles as given in intuition and had derived from it, with great clarity, the theorems of the first book of \textsc{Euclid}'s Elements.}\endgroup. Later, between 1812 and 1816, he had ``developed, without the aid of \textsc{Euclid}'s eleventh axiom, a geometry that he called \textls[100]{astral geometry}'' (letter from \textsc{Gerling} to W. \textsc{Bolyai} of 31 October 1854, P. Th. p.~243), and in 1818, after being called from Kharkov to the \Xleaf{en}{orig}{363}{IV 32}\ArithmeticHead{32}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}University of Marburg in 1816, he spoke about it with his colleague \textsc{Gerling}. ``I then told him how you had said publicly a few years ago [1816] that essentially we had got no further with this since \textsc{Euclid}'s time; indeed, that you had said to me more than once that even with all your work on this subject, you too had found no proof of the absurdity of such an assumption [of a non-Euclidean geometry]'' (letter from \textsc{Gerling} to \textsc{Gauss} of 25 January 1819, W. VIII, p.~180). \textsc{Schweikart} then asked \textsc{Gerling} to pass on to \textsc{Gauss} a short note on his ``astral theory of quantities'' (W. VIII, p.~180) and to ask him to let him know what he thought when he had a chance. In his reply \textsc{Gauss} says that almost all of it might have come straight from his own soul (letter of 16 March 1819, W. VIII, p.~181). Here he found again the view he had expressed in his letter to \textsc{Olbers} of 28 April 1817 and stressed still more strongly in his letter to \textsc{Bessel} of 9 April 1830 (W. VIII, p.~201): that space is a reality existing outside us, whose laws we cannot prescribe \textls[100]{in full}; rather, its properties can be fully established only from experience\begingroup\GPbothways{en-106}\footnote{Cf. also the remarks directed against \textsc{Kant} in W. II, p.~177 and W. VIII, p.~224.}\endgroup.
\par
\textsc{Schweikart} chose the adjective ``astral'' to convey that departures from \textsc{Euclid}ean geometry could be observed only in measurements of quantities on the scale found in the world of the stars. It seems to have appealed to \textsc{Gauss}, for he used it in later notes (W. VIII, p.~232).
\par
A nephew of \textsc{Schweikart}'s, \textsc{Taurinus} (1794 to 1874), also a legal scholar, had taken up the theory of parallels as a young man, prompted by his uncle's work, and had sent \textsc{Gauss} an attempted proof in October 1824\begingroup\GPbothways{en-107}\footnote{For what follows, cf. P. Th. pp.~246–252 and P. \textsc{Stäckel}'s paper: \textit{F. A. Taurinus}, Abhandlungen zur Geschichte der Mathematik, issue 9, Leipzig 1899, p.~397.}\endgroup; he had known since 1821, from his uncle, that \textsc{Gauss} was working on the foundations of geometry. \textsc{Gauss}, who had recognized in \textsc{Taurinus} ``a thinking mathematical mind'', replied in a fairly long letter of 8 November 1824. In it he set out his views on the parallel axiom in detail, but at the same time required the \Xleaf{en}{orig}{364}{IV 33}\ArithmeticHead{33}{R}{THE FOUNDATIONS OF GEOMETRY.}\setcounter{footnote}{0}\nobreak{}recipient of the letter to make of this ``private communication no public use whatever, nor any use that might lead to its becoming public'' (W. VIII, pp.~186–188).
\par
It must suffice here to quote the main passages of the letter. ``The assumption that the sum of the three angles [of the triangle] is less than \(180^0\) leads to a distinct geometry, quite different from ours (Euclidean), which is entirely self-consistent and which I have worked out to my own complete satisfaction, so that I can solve every problem in it except for finding a constant that cannot be determined a priori. The larger we take this constant, the closer we come to Euclidean geometry, and an infinitely large value makes the two coincide.\ .\ .\ . If non-Euclidean geometry were the true one, and that constant bore some relation to quantities within reach of our measurements on earth or in the heavens, it could be determined a posteriori''.
\par
The friendly reply he received from the foremost mathematician of the day surely encouraged \textsc{Taurinus} to pursue his investigations with greater zeal. In his \textit{Theorie der Parallellinien}, published in 1825, he is, to be sure, convinced of the unconditional validity of the parallel axiom, but he starts to work out the consequences of rejecting it and so arrives in his turn at the constant that a non-Euclidean geometry would have to have; yet he sees sufficient reason to reject them all in the simultaneous possibility of infinitely many such geometries, each consistent in itself.
\par
\textsc{Gauss}, to whom this work was sent, made no comment on it, any more than he did on a second work, the \textit{Geometriae prima elementa} published in 1826\begingroup\GPbothways{en-108}\footnote{This is clear from \textsc{Taurinus}'s letter to \textsc{Gauss} of 29 December 1829 (letter in the \textsc{Gauss} Archive). \textsc{Gauss} had probably taken exception to being mentioned by \textsc{Taurinus} in the preface to the \textit{Theorie der Parallellinien} (p. XIII) and in the preface to the \textit{Elementa} (pp. V–VI).}\endgroup. Here \textsc{Taurinus} went into the ``new geometry'' more closely and found the formulas of its trigonometry, so to speak, at a stroke, by making the radius of the sphere imaginary in the corresponding formulas of spherical trigonometry. But more than that, he at once used these formulas to solve a series of problems 
\Xleaf{en}{orig}{365}{IV 34}\ArithmeticHead{34}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}and correctly calculated, for example, the circumference and area of the circle and the surface area and volume of the sphere.
\par
\textsc{Taurinus}'s ideas went unnoticed. ``The outcome showed me'', he writes to \textsc{Gauss} on 29 December 1829, ``that it takes your authority to win them recognition, and this first effort as an author, instead of doing me credit as I had hoped, has become a rich source of discontent for me'' (letter in the \textsc{Gauss} Archive).
\par
In the fifth section of this paper we shall describe in detail the investigations \textsc{Gauss} made between 1816 and 1827 into the general theory of curved surfaces. Not until then shall we discuss the connections with the foundations of geometry and take up in particular the question whether \textsc{Gauss} knew the relation between absolute geometry and the geometry of surfaces with a constant measure of curvature. \textsc{Gauss}'s views on multidimensional manifolds will also come up then.
\par
Soon after completing the \textit{Disquisitiones generales circa superficies curvas} (October 1827), which, as \textsc{Gauss} wrote to \textsc{Hansen} on 11 December 1825, ``reach deep into much else, I might even say into the metaphysics of the theory of space'' (letter in the \textsc{Gauss} Archive), \textsc{Gauss} again took up the foundations of geometry. On 27 January 1829 he reports to \textsc{Bessel}: ``I have also thought again now and then, in the odd free hour, about another subject that has been with me for almost 40 years now: I mean the first principles of geometry.\ .\ .\ . As it is, it will probably be a long time before I get around to working up my \textls[100]{very extensive} investigations on the subject for publication, and perhaps it will not be done at all in my lifetime, for I dread the clamor of the Boeotians if I were to state my view \textls[100]{in full}'' (W. VIII, p.~200).
\par
Of the investigations \textsc{Gauss} alludes to, all that has come down to us is a short note from November 1828, which proves independently of the eleventh axiom that the sum of the angles of a triangle cannot be greater than two right angles (W. VIII, p.~190)\begingroup\GPbothways{en-109}\footnote{\textsc{Legendre} had already used the same method in the second edition of his \textit{Éléments de géométrie} (1798).}\endgroup. But in April 1831 he began writing down some of his meditations. ``I would like it \Xleaf{en}{orig}{366}{IV 35}\ArithmeticHead{35}{R}{THE FOUNDATIONS OF GEOMETRY.}\setcounter{footnote}{0}\nobreak{}not to die with me, after all'' (letter to \textsc{Schumacher} of 17 May 1831, W. VIII, p.~213).
\par
These writings may be identified with three slips printed from the posthumous papers in W. VIII, pp.~202–209. In note [3], which is probably the earliest and of which [1] and [2] are only more detailed versions\begingroup\GPbothways{en-110}\footnote{[\textit{Reference to a communication by letter from H. S.~Carslaw omitted, IV, p.~35, note~1.}]}\endgroup, the fundamental properties of parallel lines or, in \textsc{Johann Bolyai}'s terminology, asymptotic lines are derived, and in the last numbered item \textsc{Gauss} reaches the paracycle, the curve into which a circle passes when its radius becomes infinite. He calls it a trope, that is, a turning circle (tropic circle), a clear sign that he saw the paracycle as the transition from circles proper to hypercycles. The development proceeds much as it does in \textsc{Johann Bolyai}'s \textit{Scientia spatii}.
\par
The letter to \textsc{Schumacher} of 12 July 1831 serves in place of further notes, though it is scant compensation. In it \textsc{Gauss} discusses what follows when similarity ceases to hold in non-Euclidean geometry and gives the formula for the circumference of the circle in that geometry (W. VIII, p.~215). Unfortunately we know very little about those very extensive investigations, and there will be little more to add from the years that follow.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{366b}{IV 35b}\ArithmeticHead{35}{R}{THE FOUNDATIONS OF GEOMETRY.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{en-IV-s8}\textbf{8.}\par\smallskip
\textls[100]{The further development with \textsc{Gauss};}\\
\textls[100]{\textsc{Johann Bolyai} and \textsc{Lobachevsky} (1831–1846).}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}On 3 November 1823, \textsc{Johann Bolyai} had written to his father from Temesvar, where he was serving as a lieutenant in the engineers, that he had ``created a new, different world out of nothing''. In February 1825 he was able to show him the first draft of his absolute theory of space. \textsc{Wolfgang}, however, did not agree with it; in particular, he took exception to the appearance of a constant that was in itself undetermined, and to the resulting multiplicity of possible hypothetical systems (\textsc{Bol.} p.~87). Father and son could not 
\Xleaf{en}{orig}{367}{IV 36}\ArithmeticHead{36}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}agree, and in the end they settled on having \textsc{Johann} set out the essence of the matter in Latin. The short paper was to be appended to the \textit{Tentamen}\begingroup\GPbothways{en-111}\footnote{W. \textsc{Bolyai}, \textit{Tentamen iuventutem studiosam in elementa matheseos .\ .\ . introducendi}, vol. I, Maros Vásárhely 1832, 2nd ed., Budapest 1897.}\endgroup{} that \textsc{Wolfgang} was planning, and one of the copies to be printed was to be sent to \textsc{Gauss}; both would abide by his judgment as to whether it was worth anything or not.
\par
The offprints of the \textit{Appendix scientiam spatii absolute veram exhibens} were ready in June 1831, and on 20 June one was sent to \textsc{Gauss}. But ``owing to the disastrous cholera situation'', only the letter to \textsc{Gauss} that went out at the same time reached him. At the end of it, as \textsc{Wolfgang} wrote to \textsc{Johann}, he ``gave him a brief, clear idea of the work, so he would not recoil from the subject in advance''. The offprint itself came back to \textsc{Wolfgang} after some considerable time, and in early February 1832 it was handed to \textsc{Gauss} by an acquaintance of the \textsc{Bolyai}s, Baron v. \textsc{Zeyk}, who was studying in Göttingen (\textsc{Bol.} pp.~91–92).
\par
With the impression the paper had made on him still fresh, \textsc{Gauss} wrote to \textsc{Gerling} on 14 February 1832: ``I should also mention that in the last few days I received a short paper from \textls[100]{Hungary} on non-Euclidean geometry, in which I find all \textls[100]{my own ideas and results} again, developed with great elegance, though the account is so condensed that it is rather hard to follow for anyone unfamiliar with the subject. The author is a \textls[100]{very} young Austrian officer, the son of a friend from my youth with whom I often discussed the matter in 1798, though my ideas then were still much further from the development and maturity they have attained through this young man’s own thinking. I consider this young geometer v. \textsc{Bolyai} a genius of the first rank'' (W. VIII, p.~220).
\par
The letter to \textsc{Wolfgang} that has been quoted several times followed on 6 March. In it \textsc{Gauss} expresses his surprise at the agreement between his ideas and \textsc{Johann}’s, and asks \textsc{Wolfgang} to give his son his warm greetings and assure him of his special esteem (W. VIII, pp.~220–224). ``\textsc{Gauss}’s reply concerning your work'', \textsc{Wolfgang} wrote to his son, ``is very fine and does our country and our nation honor. A good friend says \Xleaf{en}{orig}{368}{IV 37}\ArithmeticHead{37}{R}{THE FOUNDATIONS OF GEOMETRY.}\setcounter{footnote}{0}\nobreak{}it would be a great satisfaction'' (\textsc{Bol.} p.~72). \textsc{Johann} himself found it deeply disappointing and hurtful that \textsc{Gauss} did not see fit to give the \textit{Appendix} any public recognition and claimed priority of discovery for himself (\textsc{Bol.} pp.~95–97).
\par
As already mentioned, in the letter \textsc{Gauss} gives, as a sample of his own investigations, a simple proof of the theorem that in non-Euclidean geometry the area of a triangle is proportional to the amount by which the sum of its angles differs from two right angles. The fact that memories of his dealings with \textsc{Wolfgang} were coming back to him at the time makes it likely that he was drawing on his investigations of September 1799. He goes on to urge \textsc{Johann} to tackle the corresponding problem in space, namely ``to determine the volume of the tetrahedron (the region of space bounded by four planes)''. As his father writes to \textsc{Gauss} on 20 April 1835 (Br. G.-\textsc{Bolyai}, p.~115), \textsc{Johann} had solved the problem a year before the \textit{Appendix} was published. \textsc{Johann}’s posthumous papers in fact contain not just one but several procedures that can be used to solve it (\textsc{Bol.} pp.~109–118), including precisely the method that \textsc{Gauss} had in mind and that, in keeping with his habit mentioned above (pp.~17, 18), he outlined in one of his notebooks when he sent off the letter to \textsc{Wolfgang} of 6 March 1832 (W. VIII, p.~228).
\par
A second note by \textsc{Gauss}, dating from about 1841, also concerns the volume of the tetrahedron. It is on a slip of paper found in the offprint of \textsc{Lobachevsky}’s 1836 paper on the application of imaginary geometry to certain integrals; by imaginary geometry the Russian mathematician means non-Euclidean geometry.
\par
In the lectures on geometry he gave at the University of Kazan in 1815/16, \textsc{Lobachevsky} (1793–1856) still stood squarely on the ground of Euclidean geometry, and made several attempts in them to prove the parallel axiom (\textsc{Lob.} pp.~262, 378). These lectures already show how thoroughly he had studied \textsc{Legendre}’s \textit{Elemente der Geometrie} (\textsc{Lob.} p.~454); his later writings show that in the years that followed he subjected \textsc{Legendre} \Xleaf{en}{orig}{369}{IV 38}\ArithmeticHead{38}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}to searching criticism and, by daring to draw conclusions from the assumption that the parallel axiom does not hold, gradually grew accustomed to the idea that it could not be proved. This is the position he takes in a textbook of geometry from 1823 that remained unpublished (\textsc{Lob.} p.~369). In the following years he came to see that there is a geometry, consistent in itself, that does not need the parallel axiom. He developed this geometry to the point where he could treat all its problems purely analytically; he also gave general rules for calculating arc lengths, areas, and volumes. The results of these investigations were presented to the Kazan Learned Society on 12 February 1826, but were not published until 1829 and 1830, in the Kasaner Bote (\textsc{Lob.} p.~371). They were followed by a series of further papers written in Russian (1835–1838).
\par
To spread his ideas in western Europe, \textsc{Lobachevsky} had given a short account of his imaginary geometry in \textsc{Crelle}’s Journal in 1837, though it was not particularly well suited as an introduction to the subject. \textsc{Gauss} seems to have taken no notice of it; instead, it was probably only in 1840 that \textsc{Lobachevsky} came to his attention, when his excellently written German work, \textit{Geometrische Untersuchungen zur Theorie der Parallellinien}, received an unfavorable review in \textsc{Gersdorf}’s Repertorium (letter to \textsc{Encke} of 1 February 1841, W. VIII, p.~232). By a curious coincidence, around the same time he received the 1836 paper already mentioned from the Kazan University physicist \textsc{Knorr}, a friend of \textsc{Lobachevsky}’s who had visited \textsc{Gauss} in Göttingen in 1840. Later the astronomer W. \textsc{Struve} in Pulkovo got him the other papers, which had appeared in the Kasaner Gelehrte Schriften (W. VIII, p.~239); where \textsc{Gauss} got the paper from the Kasaner Bote for 1829/30 remains unclear (\textsc{Lob.} p.~435).
\par
Another stroke of good fortune was that \textsc{Gauss} could read the works written in Russian. ``Looking on the acquisition of any new skill as a kind of rejuvenation'' (letter to \textsc{Schumacher} of 17 August 1839, Br. G.-\textsc{Sch.} III, p.~242), he had begun to learn Russian in the spring of 1839, after finding that he could not develop a taste for Sanskrit. ``In scarcely two years, without \Xleaf{en}{orig}{370}{IV 39}\ArithmeticHead{39}{R}{THE FOUNDATIONS OF GEOMETRY.}\setcounter{footnote}{0}\nobreak{}any outside help, he had so complete a command of it that he could not only read any book in prose or verse with ease, but even write his letters to St. Petersburg in Russian on occasion'' (\textsc{Sartorius}, p.~91).
\par
In his letter to \textsc{Gerling} of 8 February 1844, \textsc{Gauss} says of the Russian papers that they ``are more like a tangled forest, in which it is hard to find a way through and get a view of the whole unless you have first got to know every tree individually'' (W. VIII, p.~237). By contrast, he praises the concinnity and precision of the \textit{Geometrische Untersuchungen}, and repeats this praise in his letter to \textsc{Schumacher} of 28 November 1846: ``In substance, I found .\ .\ .\ . nothing new to me, but the development takes a different path from the one I took myself, and \textsc{Lobachevsky} has carried it out masterfully, in a truly geometrical spirit. I think I must draw your attention to the book; it is sure to give you quite exquisite pleasure'' (W. VIII, p.~238).
\par
A slip of paper found in one of the two copies of the \textit{Geometrische Untersuchungen} that belonged to \textsc{Gauss} contains a concise account of the derivation of the formulas of non-Euclidean trigonometry already mentioned (p.~31) (W. VIII, pp.~255–257); it was presumably written in 1846, when \textsc{Gauss} ``had occasion to look through the little work again'' (W. VIII, p.~238). Although it was noted there (p.~31) that the note probably follows the line of thought that \textsc{Gauss} took in 1816, it must be stressed here that it also reveals a view he arrived at only later. The formulas finally obtained are identical with the equations of spherical trigonometry for a sphere of radius \(1/k\); the corresponding equations of non-Euclidean trigonometry follow if the constant \(k\) is given a purely imaginary value. \textsc{Lobachevsky} had noted that this relation holds at the end of the Geometrische Untersuchungen (p.~60). To him it appears as a curious coincidence. Did \textsc{Gauss} see further? Did he mean the letter \(k\) to suggest that both geometries could be brought under the more general concept of the geometry of a manifold with constant measure of curvature? As will be \Xleaf{en}{orig}{371}{IV 40}\ArithmeticHead{40}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}shown in the fifth section of this paper, there is much to suggest that the answer is yes. If so, it would shed light on an obscure passage in the letter to \textsc{Schumacher} of 28 November 1846 quoted above: ``You know that I have held the same conviction for 54 years now (since 1792) (with a certain later extension, which I will not mention here)'' (W. VIII, p.~238). May we go further still? Did \textsc{Gauss} later extend his original conviction to the point of granting equal standing to all the geometries that arise according to the sign of the measure of curvature? Did he anticipate \textsc{Riemann}’s idea that space need only be conceived as an unbounded manifold, not as an infinite one? The evidence we have allows us only to conjecture.
\par
When \textsc{Johann Bolyai} told his father of his new discoveries on 3 November 1823 (\textsc{Bol.} p.~85), his father urged him to hurry to make them known, because ``some things have, as it were, a season of their own, when they are discovered in several places, just as violets come to light in more than one place in spring'' (\textsc{Bol.} p.~86). The names \textsc{Gauss}, \textsc{Schweikart}, \textsc{Taurinus}, and \textsc{Lobachevsky} show how right \textsc{Wolfgang} had been.
\par
To be sure, an attempt has been made to make this coincidence less remarkable by supposing that \textsc{Bolyai} and \textsc{Lobachevsky} owed the question they investigated to \textsc{Gauss}, who was undoubtedly the first to free himself from the shackles of tradition (\textsc{Lob.} pp.~428, 442). There is no doubt that \textsc{Schweikart} worked independently of \textsc{Gauss}; \textsc{Taurinus}, on the other hand, was influenced by suggestions from \textsc{Schweikart} and \textsc{Gauss}, but that is no reason to deny that he discovered non-Euclidean trigonometry independently.
\par
Now that the posthumous papers of \textsc{Gauss} and the two \textsc{Bolyai}s are accessible, the relations among them can be considered fully clarified. Note above all two facts: after \textsc{Gauss} left Göttingen in the fall of 1798, \textsc{Wolfgang} was trying to prove the parallel axiom; and, as the passage from a letter of \textsc{Wolfgang}’s reproduced on p.~27 shows, it was not until \textsc{Johann} had already begun his investigations that his father told him that \textsc{Gauss} had \Xleaf{en}{orig}{372}{IV 41}\ArithmeticHead{41}{R}{THE FOUNDATIONS OF GEOMETRY.}\setcounter{footnote}{0}\nobreak{}thought about parallels in vain, a warning rather than an encouragement.
\par
In \textsc{Lobachevsky}’s case it has been suggested that \textsc{Bartels} (1769–1836), who taught at the University of Kazan from 1807 to 1821, might have been an intermediary. For \textsc{Bartels} had been an assistant teacher at the school where \textsc{Gauss} received his first instruction and had taken the boy under his wing; later, from 1805 to 1807, when he lived in Braunschweig under the duke’s patronage, as \textsc{Gauss} did, the two were on friendly terms. But quite apart from the fact that the whole development of \textsc{Lobachevsky}’s thinking, as set out above, speaks for his complete independence, \textsc{Bartels}, according to the testimony of his son-in-law O. \textsc{Struve}, saw imaginary geometry as an ingenious speculation rather than a work that advanced science. Nor does \textsc{Struve} recall \textsc{Bartels} ever speaking of any ideas of \textsc{Gauss}’s along the same lines (\textsc{Lob.} pp.~378–382).
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{372b}{IV 41b}\ArithmeticHead{41}{R}{THE FOUNDATIONS OF GEOMETRY.}
\begin{center}
\Xplace{en-IV-s9}\textbf{9.}\par\smallskip
\textls[100]{After-effect of \textsc{Gauss}'s ideas.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Given the reserve that \textsc{Gauss} had made his rule, only a privileged few learned anything of his views on the foundations of geometry during his lifetime, and those who were let into his confidence kept what they knew to themselves. For example, \textsc{Dirichlet}, to whom \textsc{Gauss} had spoken about non-Euclidean geometry during \textsc{Dirichlet}’s visit in March 1827 (W. VIII, p.~188), investigated how potential theory would take shape in non-Euclidean space, but published nothing about it (\textsc{Lob.} p.~444). Nothing of this became known more widely until 1856, when \textsc{Sartorius} reported in his \textit{Gauss zum Gedächtniss} that \textsc{Gauss} had developed a geometry in its own right that would hold if one did not grant the parallel axiom (W. VIII, pp.~267–268). This hint was soon confirmed by the second volume of the correspondence between \textsc{Gauss} and \textsc{Schumacher}, which came out in 1860 (letters from 1831, W. VIII, pp.~210–219); in 1865 the fifth volume appeared, with the letter of 28 November 1846 (W. VIII, p.~238), which drew attention to \textsc{Lobachevsky}. Now that, to use \textsc{Hoüel}’s words, the imposing authority of \textsc{Gauss} 
\Xleaf{en}{orig}{373}{IV 42}\ArithmeticHead{42}{L}{STÄCKEL, GAUSS AS GEOMETER.}\nobreak{} had spoken, readers took notice of the reference to J. \textsc{Bolyai} and \textsc{Lobachevsky} that \textsc{Baltzer} made in 1867 in the second edition of his \textit{Elemente der Mathematik}; prompted by him, \textsc{Hoüel} published French translations of the \textit{Geometrische Untersuchungen} and the \textit{Scientia spatii absolute vera}, making these long-forgotten works generally accessible. This prepared the ground for an informed reception of \textsc{Riemann}’s habilitation lecture of 1854, \textit{Über die Hypothesen, welche der Geometrie zu Grunde liegen}, published at the same time from his posthumous papers; in 1868 came the papers by \textsc{Helmholtz}. Whereas work on the eleventh axiom had until then been considered the prerogative of muddled thinkers and put on a level with attempts to square the circle or build a perpetual motion machine, investigations into the foundations of geometry now drew widespread interest, and when the critique of arithmetic was later added to them, a new branch of mathematics arose, known as axiomatics.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{373b}{IV 42b}\ArithmeticHead{42}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{en-IV-h4}\textls[100]{C. Other contributions to axiomatics.}\par\medskip
\Xplace{en-IV-s10}\textbf{10.}\par\smallskip
\textls[100]{Further investigations on the foundations of geometry.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}When people speak of \textsc{Gauss}’s investigations into the foundations of geometry, they think first of all of the discovery of non-Euclidean geometry. But \textsc{Gauss} by no means confined himself to the parallel axiom; he also took up a number of other questions that today we would likewise assign to axiomatics. These are the subject of the closing pages of this section.
\par
It is no wonder that the usual accounts of Euclidean geometry failed on more than one point to satisfy a man who demanded sharply defined concepts and rigorous deductions. His penetrating eye saw gaps, some of which other geometers uncovered only decades later. For example, in his letter to \textsc{Bolyai} of 6 March 1832, \textsc{Gauss} speaks of the ``part of the plane that lies between three straight lines'' and adds: ``In a complete treatment, such words \Xleaf{en}{orig}{374}{IV 43}\ArithmeticHead{43}{R}{THE FOUNDATIONS OF GEOMETRY.}\setcounter{footnote}{0}\nobreak{}as \textls[100]{between} must first be made conceptually clear too. That is quite possible, but I find it done nowhere'' (W. VIII, p.~222).
\par
The definition of the straight line had been the subject of the conversation \textsc{Gauss} and \textsc{Wolfgang Bolyai} had on their first walk together in the fall of 1796. As \textsc{Johann Bolyai} tells it, \textsc{Gauss} replied to \textsc{Wolfgang}’s remarks: ``Yes, indeed, the straight line is treated disgracefully; it is in fact the line that rotates upon itself'' (\textsc{Bol.} p.~197). \textsc{Gauss} gave the same definition in a lecture on practical astronomy that \textsc{Lübsen} attended in 1830 (W. VIII, p.~196); \textsc{Lübsen}’s further remark that this property is important in practice, for example in adjusting a telescope, boring a cylinder accurately, and so on, probably also goes back to \textsc{Gauss}.
\par
Under 28 July 1797, the \textit{diary} has the entry: ``I proved that a plane is possible'' (T. No. 72). What \textsc{Gauss} meant by this is clear from a passage in his letter to \textsc{Bessel} of 27 January 1829: the definition of the plane as a surface that contains the whole straight line joining any two of its points says more than is needed to specify the surface and tacitly involves a theorem that must first be proved (W. VIII, p.~200); \textsc{Gauss} says much the same thing in a note that probably dates from about the same time (W. VIII, p.~194). In his letter to W. \textsc{Bolyai} of 6 March 1832, \textsc{Gauss} likewise says that it is indispensable ``to prove that a plane is possible'' (W. VIII, p.~224). There is such a proof in Notebook 19, Be, p.~153 (W. VIII, p.~194); the notes just before it, on the area of a triangle and the volume of a tetrahedron in non-Euclidean geometry (W. VIII, pp.~226–228), establish that it was written in March 1832. \textsc{Gauss} pictures the plane as generated by rotating one arm of a right angle about the other, which is held fixed. The papers by \textsc{Deahna} (1837) and \textsc{Gerling} (1840) on the definition of the plane probably also grew out of suggestions from \textsc{Gauss}\begingroup\GPbothways{en-112}\footnote{\textsc{Deahna}, \textit{Demonstratio theorematis esse superficiem planam}, Marburg 1837; \textsc{Chr. L. Gerling}, \textit{Fragment über die Begründung des Begriffs der Ebene}, \textsc{Crelle}’s Journal, vol. 20, 1840, p.~332. In the second edition of his \textit{Elemente}, vol. II, 1867, \S~4, \textsc{Baltzer} notes that \textsc{Gauss} thought some defects in \textsc{Deahna}’s account could be removed; cf. also W. \textsc{Killing}, \textit{Einführung in die Grundlagen der Geometrie}, vol. II, Paderborn 1898, p.~183.}\endgroup.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{375}{IV 44}\ArithmeticHead{44}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}In dealing with polygons one usually assumes, tacitly or expressly, that the boundary does not intersect itself. \textsc{Gauss} turned his attention early to the question of what to understand by the area of an arbitrary polygon; the reader will find more on this in No. 24 of this paper. In his investigations on the general theory of curved surfaces he returned to the subject and considered arbitrary figures whose boundaries intersect themselves (letter to \textsc{Olbers} of 30 October 1825, Br. G.-O. 2, p.~431, W. VIII, p.~399; cf. also W. IV, p.~227). He also investigated how to dissect polygons into triangles (W. VIII, p.~280); his procedure leads to a derivation of the sum of the angles of the \(n\)-gon that is preferable to the usual, inadequate proof by induction.
\par
A question from \textsc{Gerling} on 20 June 1846 about how to distinguish right-handed from left-handed screws (W. VIII, p.~247) led \textsc{Gauss} to discuss the concepts of right and left, a subject he calls ``a central part of a much more extensive system'' (letter of 23 June 1846, W. VIII, p.~249). In the author’s own notice of 15 April 1831 for his second paper on biquadratic residues (W. II, p.~177), in which he sets out his geometric visualization of complex quantities, he had already taken up the distinction between right and left. He had noted that the distinction is ``once we have fixed (as we please) what counts as forward and backward in the plane and as above and below relative to its two sides, completely determined \textls[100]{in itself}, although we can convey our intuition of this distinction to others \textls[100]{only} by pointing it out in material things that actually exist''. In a footnote he had added: ``\textsc{Kant} already made both observations, but it is hard to see how this acute philosopher could have thought he had found in the first a proof of his view that space is \textls[100]{only} the form of our outer intuition, when the second proves so clearly the contrary, and that space must have a real meaning independent of our mode of intuition'' (cf. also W. X\textsubscript{1}, p.~409); a similar remark occurs in the letter to \Xleaf{en}{orig}{376}{IV 45}\ArithmeticHead{45}{R}{THE FOUNDATIONS OF GEOMETRY.}\setcounter{footnote}{0}\nobreak{}\textsc{Schumacher} of 8 February 1846 (W. VIII, p.~247)\begingroup\GPbothways{en-113}\footnote{Cf. also E. \textsc{Study}, \textit{Die Begriffe Links, Rechts, Windungssinn und Drehungssinn}, Archiv der Mathematik und Physik, 3rd series, vol. 21, 1913, p.~193; the correspondence between \textsc{Gauss} and \textsc{Gerling} is discussed there in detail.}\endgroup. \textsc{Gauss} put forward a second reason against \textsc{Kant}’s view in his letter to W. \textsc{Bolyai} of 6 March 1832. ``It is precisely the impossibility of deciding a priori between \(\Sigma\) [Euclidean geometry] and \(S\) [non-Euclidean geometry] that gives the clearest proof that \textsc{Kant} was wrong to maintain that space is only the \textls[100]{form} of our intuition'' (W. VIII, p.~224).
\par
The introduction of directed straight lines (W. VIII, p.~408), the distinction between the two poles associated with a great circle of the sphere (W. VII, p.~177, IV, p.~221), and the theorems that spherical triangles symmetric to one another have equal areas and that portions of space symmetric to one another have equal volumes all belong in the same chapter as the discussion of the concepts of right and left. \textsc{Gerling} had proved the first theorem by dissection into smaller triangles congruent in pairs (letter to \textsc{Gauss} of 25 March 1813, W. VIII, p.~240). When he returned to it on 26 February 1844, \textsc{Gauss} asked him to prove the second (letter of 8 April 1844, W. VIII, p.~241). Here too \textsc{Gerling} was able to show that the figures could be dissected into pyramids congruent in pairs (letter of 15 April 1844, W. VIII, p.~242)\begingroup\GPbothways{en-114}\footnote{\textsc{Gerling}’s proof was simplified by \textsc{Hessel}: \textit{Einige neue Beweise von Lehrsätzen aus der Elementar-Stereometrie}, Archiv der Mathematik und Physik, 1st series, vol. 7, 1846, p.~284; \textsc{Hessel} notes that \textsc{Gauss} had prompted \textsc{Gerling} to undertake these investigations.}\endgroup. \textsc{Gauss} then raised the question whether it could be shown in a similar way, independently of the method of exhaustion, that pyramids with equal base areas and equal heights have equal volumes (letter of 17 April 1844, W. VIII, p.~244)\begingroup\GPbothways{en-115}\footnote{It is not out of the question that \textsc{Gauss} owed this question to \textsc{Wolfgang Bolyai}’s \textit{Tentamen}; its author had investigated the question of ``finite equality'' for portions of surfaces at length, and had remarked that it was not yet clear whether or not an arbitrary triangular pyramid could be reduced to a prism by finite equality (\textit{Tentamen}, vol. II, p.~175, 2nd ed., Budapest 1904, p.~241; cf. \textsc{Bol.} pp.~40 and 188).}\endgroup, but here \textsc{Gerling} did not reach the goal (letter of 7 July 1844, W. VIII, p.~245). The publication of the previously unknown letters of \textsc{Gauss} and \textsc{Gerling} in the eighth volume of the Werke (1900) drew attention to the question of equal volumes of polyhedra, and so, in the end, \Xleaf{en}{orig}{377}{IV 46}\ArithmeticHead{46}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}\textsc{Dehn}’s proof that the method of exhaustion is indispensable in finding volumes\begingroup\GPbothways{en-116}\footnote{M. \textsc{Dehn}, \textit{Über raumgleiche Polyeder}, Göttinger Nachrichten 1900, p.~345; \textit{Über den Rauminhalt}, Math. Annalen, vol. 55, 1901, p.~465; cf., however, the earlier papers by R. \textsc{Bricard}, \textit{Sur une question de géométrie rélative aux polyèdres}, Nouv. ann. de math., series 3, vol. 15, 1896, p.~331, and G. \textsc{Sforza}, \textit{Un’ osservazione sull’ equivalenza dei poliedri per congruenza delle parti}, Periodico di mat., vol. 12, 1897, p.~105.}\endgroup{} might be traced back to a suggestion from \textsc{Gauss}.
\par\medskip\begin{center}\rule{0.18\textwidth}{0.3pt}\end{center}
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{377b}{IV 46b}\ArithmeticHead{46}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{en-IV-h5}\textls[100]{Section II.}\par\medskip
\textbf{Geometria situs.}\par\medskip
\Xplace{en-IV-s11}\textbf{11.}\par\smallskip
\textls[100]{General remarks on the Geometria situs in \textsc{Gauss}.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Of the works \textsc{Gauss} published, none deals directly with Geometria situs, and yet the subject occupied him all his life. From conversations with \textsc{Gauss} in the latter’s final years, from 1847 to 1855, \textsc{Sartorius} v. \textsc{Waltershausen} reports: ``He placed extraordinary hopes in the development of Geometria situs, where there were vast, wholly uncultivated fields over which our present calculus had as yet next to no command'' (\textsc{Sartorius}, p.~88). But he had said much the same thing some 50 years earlier. On 12 October 1802 he wrote to \textsc{Olbers}: ``.\ .\ . a work by \textsc{Carnot}, \textit{Géométrie de position}\begingroup\GPbothways{en-117}\footnote{L. \textsc{Carnot}, \textit{Géométrie de position}, Paris 1803; translated into German by H. C. \textsc{Schumacher}, 2 volumes, Altona 1810. By geometry of position, however, \textsc{Carnot} means something different from Geometria situs, namely investigations of the use of negative numbers in geometry. Later it also became common to call projective geometry the geometry of position and contrast it with the geometry of measure, which likewise has nothing to do with Geometria situs in \textsc{Gauss}’s sense.}\endgroup{}, is also due out shortly, and I am exceedingly eager to see it. This subject, which until now has lain almost entirely fallow and on which we have only a few fragments by \textsc{Euler} and by a geometer I think very highly of, \textsc{Vandermonde}, is bound to open up a whole new field and form a most interesting branch of the sublime theory of quantities in its own right'' (Br. G.-O. 1, p.~103).
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{378}{IV 47}\ArithmeticHead{47}{R}{GEOMETRIA SITUS.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Indeed, \textsc{Euler} had taken up the question whether it is possible to cross the seven bridges that span the branches of the Pregel in Königsberg in Prussia, one after the other and each only once\begingroup\GPbothways{en-118}\footnote{L. \textsc{Euler}, \textit{Solutio problematis ad geometriam situs pertinentis}, Comment. acad. sc. Petrop. 8 (1736), 1741, p.~128 (presented on 26 August 1735); cf. the article \textit{Situation} by \textsc{D’Alembert}, \textit{Encyclopédie méthodique}, Mathematics section, vol. III, Paris 1789, p.~53.}\endgroup. He had also discovered and proved the fundamental relation between the numbers of vertices, edges, and faces of a convex polyhedron\begingroup\GPbothways{en-119}\footnote{L. \textsc{Euler}, \textit{Elementa doctrinae solidorum}, Novi Comment. acad. sc. Petrop. 4 (1752/3), 1758, p.~109 (read in Berlin on 26 November 1750); \textit{Demonstratio nonnullarum proprietatum, quibus solida hedris planis inclusa sunt praedita}, ibid., p.~140 (presented on 6 April 1752); cf. A. L. F. \textsc{Meister}, \textit{Commentatio de solidis geometricis}, Comment. Soc.-sc. Götting. vol. 7 (1784/85) 1786, Comm. Math. p.~1.}\endgroup. Finally, he had worked on knight’s tours of the chessboard\begingroup\GPbothways{en-120}\footnote{L. \textsc{Euler}, \textit{Solution d’une question curieuse qui ne paroit soumise à aucune analyse}, Hist. de l’Acad., for 1759, Berlin 1766, Mémoires, p.~310.}\endgroup. Building on his work, \textsc{Vandermonde} had advanced the mathematical treatment of the knight’s tour and extended his method to the analytic representation of woven fabrics\begingroup\GPbothways{en-121}\footnote{\textsc{Ch. A. Vandermonde}, \textit{Remarques sur les problèmes de situation}, Hist. de l’Acad. for 1771, Paris 1774, p.~566. V. says: ``\textsc{Leibniz} promised a calculus of position and died without publishing anything. It is a subject in which everything remains to be done, and one well worth taking up''. — The following papers should also be mentioned: N. \textsc{Fergola}, \textit{Nuovo metodo da risolvere alcuni problemi di sito e posizione}, Atti dell’ Acad., Naples 1787, p.~119; \textit{Nuove ricerche sulle risoluzioni dei problemi di sito}, ibid., p.~157, and A. N. \textsc{Giordano}, \textit{Nuovo metodo da risolvere alcuni problemi di sito e posizione}, ibid., p.~139.}\endgroup.
\par
Here are two more remarks by \textsc{Gauss} that have come down to us from the middle of his career.
\par
On 30 October 1825 \textsc{Gauss} tells his friend \textsc{Schumacher} that he has made progress in his investigations on the general theory of curved surfaces, and says: ``You have to follow the tree down to every last root fiber, and some of that takes me weeks of hard thought. Much of it even belongs to Geometria situs, a field still almost entirely untouched'' (W. VIII, p.~400).
\par
In a note in \textit{Notebook} 19, Be, dated 22 January 1833, he writes: ``After a century and a half, we still know and have little more than nothing of the Geometria Situs that \textsc{Leibniz} had an inkling of, and of which only a couple of geometers (\textsc{Euler} and \textsc{Vandermonde}) were granted even a dim glimpse. One of the main problems in the \Xleaf{en}{orig}{379}{IV 48}\ArithmeticHead{48}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{} \textls[100]{borderland between Geometria Situs and the geometry of magnitude} will be to count how many times two closed or infinite lines wind around each other'' (W. V., p.~605).
\par
In writing this, \textsc{Gauss} probably had in mind the letter \textsc{Leibniz} sent to \textsc{Huygens} on 8 September 1679, which \textsc{Uylenbroek} had published around that time\begingroup\GPbothways{en-122}\footnote{J. \textsc{Uylenbroek}, \textit{Chr. Hugenii aliorumque seculi XVII. virorum celebrium exercitationes mathematicae et philosophicae}, The Hague 1833, fascicle 1, p.~9; fascicle 2, p.~6, prints the attempt at a geometrical characteristic enclosed with the letter. Both can also be found in \textsc{Leibniz}’s \textit{Mathematische Schriften}, edited by C. J. \textsc{Gerhardt}, 1st division, vol. 2, Berlin 1850, pp.~19, 20, and in \textsc{Grassmann}’s \textit{Gesammelte mathematische und physikalische Werke}, vol. I, part 1, Leipzig 1894, p.~417, in the \textit{Oeuvres complètes} of \textsc{Chr. Huygens}, vol. 8, The Hague 1899, pp.~216, 219, and finally in C. J. \textsc{Gerhardt}, \textit{Der Briefwechsel von Leibniz mit Mathematikern}, vol. I, Berlin 1899, pp.~568, 570.}\endgroup. \textsc{Leibniz} writes there: ``I believe we still need another Analysis, properly geometrical or linear, to express \textls[100]{position} directly for us, as Algebra expresses \textls[100]{magnitude}''.
\par
The Göttinger Gelehrte Anzeigen for 1834 contains a detailed review of \textsc{Uylenbroek}’s publication by M. \textsc{Stern} (an unsalaried lecturer in mathematics at Göttingen since 1829), who had found \textsc{Leibniz}’s essay all the more interesting ``because he recalls hearing the greatest mathematician of our time express some ideas about geometry that agree entirely with some found here'' (p.~1940). Here, however, we should bear in mind that \textsc{Leibniz} was thinking less of Geometria situs in \textsc{Gauss}’s sense [\textit{Quotation from M.~Dehn and P.~Heegaard omitted, IV, p.~48.}]\begingroup\GPbothways{en-123}\footnote{M. \textsc{Dehn} and P. \textsc{Heegaard}, \textit{Analysis situs}, Encyklopädie der mathematischen Wissenschaften, vol. III, part 1, p.~154.}\endgroup.
\par
For Geometria situs, the few surviving notes and occasional remarks that have come down to us give us only traces of the \textls[100]{extensive} investigations that \textsc{Gauss} had carried out. This is also clear from the fact that he repeatedly planned to publish something on the subject. Thus \textsc{Möbius} writes to \textsc{Gauss} on 2 February 1847: ``I hear from W. \textsc{Weber} that a few years ago you were planning to write, as an introduction or preparation for the theory of electric or \Xleaf{en}{orig}{380}{IV 49}\ArithmeticHead{49}{R}{GEOMETRIA SITUS.}\setcounter{footnote}{0}\nobreak{}magnetic currents, a paper on all the possible windings of a thread. Might we not hope that this paper will appear soon? I, and surely many others too, would be very glad to see that hope fulfilled'' (letter in the \textsc{Gauss} Archive). \textsc{Gauss} seems to have come closer to publishing something of the kind, but in the end he dropped the idea. This is clear from a letter to \textsc{Möbius} of 13 August 1849, in which he first thanks him for sending a paper on the shapes of curves of the third order and urges him to investigate in the same way the configurations of the algebraic curves that occur in \textsc{Gauss}’s dissertation (1799), and then continues: ``Other \textls[100]{related} matters have occupied me a great deal, and at first I meant to make an account of the main points of that investigation the third part of the lecture I gave recently [16 July 1849] before the Society of Sciences [\textit{Beiträge zur Theorie der algebraischen Gleichungen}]; but to work out that account I would have needed a great deal more leisure than I had at my disposal'' (W. X\textsubscript{1}, p.~109). One indication of this intention is probably the passage in art. 3 of the \textit{Beiträge} where \textsc{Gauss} remarks that the proof he is about to present of the fundamental theorem of algebra ``belongs, at bottom, to a higher domain, independent of anything spatial, of the general abstract theory of quantities, which deals with combinations of quantities connected by continuity. It is a domain still little cultivated, and even here one cannot move about without a language borrowed from spatial images'' (W. III, p.~79). The fragment of a paper on the convergence of series (W. X\textsubscript{1}, pp.~407–410) may contain part of those investigations (cf. p.~55).
\par
What follows will first set out what can be said about Geometria situs in \textsc{Gauss}’s work, directly from his surviving notes and indirectly from his publications on other subjects. We will then try to trace the influence that \textsc{Gauss}’s spoken hints had on the development of this branch of the theory of quantities.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{381}{IV 50}\ArithmeticHead{50}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{en-IV-s12}\textbf{12.}\par\smallskip
\textls[100]{Knottings and linkings of curves.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}One of the very earliest notes by \textsc{Gauss} to have survived among his posthumous papers is a sheet dated 1794. It is headed \textls[100]{A collection of knots} and contains 13 neatly drawn views of knots with their English names written alongside; we may take it that this is an extract from an English book about knots. With it are two other slips with drawings of knots; one is dated 1819, and the other probably comes from a still later date, for \textsc{Gauss} wrote on it: ``\textsc{Riedl}, \textit{Beiträge zur Theorie des Sehnenwinkels}, Vienna 1827''.
\par
The remarks printed from the posthumous papers in W. VIII, pp.~271–285, concern knottings of closed curves. In particular, in a note from December 1844, \textsc{Gauss} worked out the many forms that closed curves with four crossings can take.
\par
The linking of two curves in space is the subject of the remark of 22 January 1833 already mentioned (W. V, p.~605), which ends by giving the familiar integral formula for the number of windings. [\textit{Quotation from M.~Dehn and P.~Heegaard omitted, IV, p.~50.}]\begingroup\GPbothways{en-124}\footnote{M. \textsc{Dehn} and P. \textsc{Heegaard}, loc. cit., p.~155. The subsequent work is also documented there in detail. One should add that \textsc{Fr. Zöllner}, \textit{Naturwissenschaft und christliche Offenbarung}, Leipzig 1881, p.~100, reports that a certain \textsc{Schürlein}, a student of \textsc{Gauss}, worked on this subject very thoroughly, with \textsc{Gauss}’s continued involvement; unfortunately, it has not been possible to find out more about it.}\endgroup.
\par
Determining the relative position of curves in the plane was the means \textsc{Gauss} had used in his dissertation (1799) to derive the fundamental theorem of algebra\begingroup\GPbothways{en-125}\footnote{In the footnote to art. 21 of the dissertation, \textsc{Gauss} says explicitly that proofs based on Geometria situs are no less conclusive than those that use the principles of the geometry of magnitude.}\endgroup. This point of view comes through even more clearly in the new presentation of 1849: ``I will present the proof in a guise borrowed from the geometry of position, because that is how it \Xleaf{en}{orig}{382a}{IV 51a}\ArithmeticHead{51}{R}{GEOMETRIA SITUS.}\setcounter{footnote}{0}\nobreak{}gains the greatest intuitive clarity and simplicity'' (W. III, p.~79). The remark quoted above (p.~49) about combinations of quantities connected by continuity follows. This, however, entails no restriction, because [\textit{Quotation from M.~Dehn and P.~Heegaard omitted, IV, p.~51.}]\begingroup\GPbothways{en-126}\footnote{M. \textsc{Dehn} and P. \textsc{Heegaard}, loc. cit., p.~170.}\endgroup.
\par
Finally, we should mention \textsc{Gauss}’s investigations into the possible ways in which the geocentric places of a planet may be distributed along the zodiac (W. VI, p.~106), and the cases mentioned there in which two planetary orbits interlock like the links of a chain, as they do in several instances among the asteroids.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{382b}{IV 51b}\ArithmeticHead{51}{R}{GEOMETRIA SITUS.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{en-IV-s13}\textbf{13.}\par\smallskip
\textsc{Möbius, Listing, Riemann.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The question of what influence \textsc{Gauss} had on the further development of Geometria situs brings us onto difficult ground, for any such influence was possible, in the main, only through spoken remarks, some of which seem to have reached the place where they took effect only through intermediaries. They were sparks that caught only where there were dormant energies to awaken, so it is no slight to eminent men such as \textsc{Möbius}, \textsc{Listing}, and \textsc{Riemann} to think that \textsc{Gauss} must be credited with some influence on their discoveries.
\par\medskip
After completing his studies in Leipzig, \textsc{Möbius} (1790–1868) came to Göttingen in the fall of 1813 at the age of twenty-three, and worked there for about a semester under \textsc{Gauss}’s direction at the observatory (letter from \textsc{Gauss} to \textsc{Olbers} of 23 April 1814, Br. G.-O. 1, p.~543). It was a time when one could speak of a school of \textsc{Gauss} in astronomy, which produced \textsc{Encke}, \textsc{Gerling}, \textsc{Nicolai}, \textsc{Schumacher}, \textsc{Seeber}, \textsc{Struve}, and \textsc{Wachter}. The friendly tone of the letters 
\Xleaf{en}{orig}{383}{IV 52}\ArithmeticHead{52}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}they exchanged over many years shows that the young Saxon had grown closer to \textsc{Gauss} at the time. During \textsc{Möbius}’s stay in Göttingen, the two had the sort of relationship that \textsc{Gauss} thought most fruitful. ``In my view, [formal instruction] is quite unsuitable for people who do not merely want to collect a mass of knowledge but care above all about exercising their own powers; you must not take such a person by the hand and lead them to the goal, but only give them hints from time to time so that they can find the shortest way there for themselves'' (letter to \textsc{Schumacher} of 2 October 1808, Br. G.-Sch. I, p.~6). We cannot tell how far the many points of contact between \textsc{Möbius}’s investigations and \textsc{Gauss}’s ideas can be traced back to conversations or even, as \textsc{Listing} once put it, to ``casual remarks'', perhaps in part through an unconscious aftereffect. In one case, to be sure, \textsc{Möbius} explicitly refers to something \textsc{Gauss} had told him, namely in notes from 1858 and 1859 on the topology of curved surfaces, and of polyhedra in particular, which \textsc{Reinhardt} did not publish from the posthumous papers until 1886\begingroup\GPbothways{en-127}\footnote{A. F. \textsc{Möbius}, Gesammelte Werke II, Leipzig 1886, pp.~518–559. \textsc{Möbius} published some of the results in these notes: \textit{Theorie der elementaren Verwandtschaft}, Leipziger Berichte 1863, p.~18, Werke II, p.~433; \textit{Über die Bestimmung des Inhalts eines Polyeders}, ibid. 1865, p.~31, Werke II, p.~473.}\endgroup. In the section on surfaces and polyhedra of higher class [multiply connected], he also considers the properties of a double ring, and writes: ``A double ring of this kind is easy to picture if you cut a sheet of paper into the shape of a
\par\nobreak\noindent
\begin{minipage}[t]{.33\linewidth}
\vspace{0pt}\centering
\begin{tikzpicture}[x=.84cm,y=.84cm,line width=.45pt,
every node/.style={font=\scriptsize,inner sep=1pt}]
\draw (-.35,2.4)--(.35,2.4)--(.37,.85)
 .. controls (.38,.48) and (.61,.30) .. (.95,.30)
 --(2.55,.33)--(2.55,-.35)--(.96,-.37)
 .. controls (.59,-.37) and (.40,-.61) .. (.39,-.97)
 --(.40,-2.45)--(-.31,-2.46)--(-.33,-.99)
 .. controls (-.34,-.61) and (-.54,-.40) .. (-.91,-.40)
 --(-2.35,-.43)--(-2.35,.24)--(-.91,.26)
 .. controls (-.55,.27) and (-.34,.51) .. (-.34,.89)--cycle;
\draw[densely dotted] (-1.08,.26)
 .. controls (-.89,.05) and (-.08,.07) .. (-.07,.87)
 --(-.08,2.4);
\draw[densely dotted] (-1.62,.25)
 .. controls (-1.45,-.13) and (-.05,-.04) .. (-.04,-1.05)
 --(-.03,-2.45);
\draw[densely dotted] (-1.35,.25)
 .. controls (-1.13,-.08) and (-.72,-.06) .. (-.30,-.04)
 --(2.55,.01);
\draw[densely dotted] (-1.90,.25)
 .. controls (-1.89,-.06) and (-2.08,-.05) .. (-2.35,-.04);
\node[anchor=east] at(-.39,2.35){D};
\node[anchor=south] at(-.08,2.43){T};
\node[anchor=west] at(.37,2.35){B};
\node[anchor=south east] at(-.45,.48){E};
\node[anchor=south west] at(.50,.48){A};
\node[anchor=east] at(-2.37,.26){F\('\)};
\node[anchor=east] at(-2.37,-.04){U\('\)};
\node[anchor=east] at(-2.37,-.41){H\('\)};
\node[anchor=south] at(-1.90,.27){S};
\node[anchor=south] at(-1.62,.27){R};
\node[anchor=south] at(-1.35,.27){Q};
\node[anchor=south] at(-1.08,.27){P};
\node[anchor=west] at(2.57,.34){F};
\node[anchor=west] at(2.57,.01){U};
\node[anchor=west] at(2.57,-.35){H};
\node[anchor=north east] at(-.47,-.52){G};
\node[anchor=north west] at(.51,-.52){I};
\node[anchor=east] at(-.34,-2.43){D\('\)};
\node[anchor=north] at(-.03,-2.47){T\('\)};
\node[anchor=west] at(.42,-2.43){B\('\)};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.65\linewidth}
\vspace{0pt}\setlength{\parindent}{1.2em}\noindent
cross and then join the ends \(FH\) and \(F'H'\) (see the figure) of one pair of opposite arms, say above the original plane of the cross, and join the ends \(BD\) and \(B'D'\) of the other pair below that plane. This surface, bounded by just one line \(A\overline{BB'}I\overline{HH'}G\overline{D'D}E\overline{F'F}A\), has the further remarkable property (according to something \textsc{Gauss} told me;
\end{minipage}
\Xleaf{en}{orig}{384}{IV 53}\ArithmeticHead{53}{R}{GEOMETRIA SITUS.}\setcounter{footnote}{0}\nobreak{}I do not know what led G. to consider the surface) that, given any four successive points \(P, Q, R, S\) on its perimeter, one can join the first to the third and the second to the fourth by two lines \(P\overline{TT'}R\) and \(Q\overline{UU'}S\) that lie in the surface itself and yet do not intersect each other, — as they always would, of course, if the surface were a basic form of the first class [simply connected]'' (p.~541).
\par
When the Princely \textsc{Jablonowski} Society of Sciences in Leipzig set the prize problem in 1844 and repeated it in 1845 after no solution had been submitted, ``The geometrical characteristic planned by \textsc{Leibniz} is to be reconstructed from the surviving fragments and developed further'', \textsc{Möbius} drew \textsc{Grassmann}’s attention to it. On 1 July 1846 the latter’s paper, \textit{Geometrische Analyse}, was awarded the prize on the closely argued recommendation of \textsc{Drobisch} and \textsc{Möbius}\begingroup\GPbothways{en-128}\footnote{Cf. \textit{Grassmanns Leben} by F. \textsc{Engel}, \textsc{Grassmann}’s Werke III, part 2, Leipzig 1911, pp.~108–118. The paper is reprinted in the Werke, vol. I, part 1, pp.~321–399.}\endgroup. On 2 February 1847 \textsc{Möbius} sent \textsc{Gauss} an offprint of the prize paper\begingroup\GPbothways{en-129}\footnote{\textsc{Grassmann}’s Werke III, part 2, p.~117.}\endgroup, surely in the belief that he would be interested in the subject.
\par
For more on the connections between ideas of \textsc{Gauss} and of \textsc{Möbius}, see the fourth section of this paper.
\par\medskip
\textsc{Listing} (1806–1882) had studied mathematics and the natural sciences at Göttingen and earned his doctorate there in 1834, while \textsc{Gauss} was dean, with a paper on surfaces of the second order. That same year he joined \textsc{Sartorius} v. \textsc{Waltershausen} on a trip to Sicily and became his assistant in the geological investigations on Etna. After returning to Germany, he taught the theory of machines at the Polytechnic in Hannover from 1837 and was professor of physics at the University of Göttingen from 1839.
\par
\textsc{Listing}’s posthumous papers\begingroup\GPbothways{en-130}\footnote{Some of the notes in question are held by the university library in Göttingen, and some by the author of this paper.}\endgroup{} show that ``knot lore'' and its connections with the practical work of sailors and military engineers \Xleaf{en}{orig}{385}{IV 54}\ArithmeticHead{54}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}occupied him from early on. In a letter to a certain \textsc{Müller} in Göttingen, dated Catania, 1 April 1836, he writes: ``I first got the idea of trying my hand at the subject [Geometria situs] from all sorts of things that happened during practical work at the observatory in Göttingen, and from casual remarks by \textsc{Gauss}''. The \textit{Theorie des Vortrags von Lehren, die Raumverhältnisse betreffen}, W. VIII, pp.~196–199, shows that \textsc{Gauss} touched on Geometria situs in his lectures on practical astronomy.
\par
\textsc{Listing} writes to the same effect in a short account of his life written in 1856: ``Another subject that has occupied me for a long time is the study of modal (nonquantitative) spatial relations, an idea that \textsc{Leibniz} had already conceived. Encouraged in part by \textsc{Gauss}, I have published a first attempt in this almost wholly undeveloped quasi-mathematical discipline in the \textit{Vorstudien zur Topologie}, Göttingen 1847, and I hope to be able to follow it with others in the future''.
\par
\textsc{Listing}’s notes show that he began working on \textls[100]{topology} in 1835, while he was still in Italy; this was what he wanted to call the study of the ``qualitative laws of relations of position'', since the name geometry of position was already used in another sense. The long letter to \textsc{Müller} of 1 April 1836 proves that by then he had already arrived at essentially the results he published in 1847 as a paper in the journal ``Göttinger Studien'' and then in 1848 as a separate publication. That he took up topology again in 1845 and brought his work to a first conclusion is probably due to a suggestion from \textsc{Gauss}, for in the diary-like notes, the ``diaries'', that \textsc{Listing} kept, the entry for 2 January 1845 reads: ``At \textsc{Gauss}’s, Geometria situs''.
\par
A new series of topological investigations began in 1858 and led to the substantial paper on the \textit{Census räumlicher Complexe}, published in 1862. \textsc{Listing}’s aim was to give a generally valid form to \textsc{Euler}’s theorem on the relation between the numbers of vertices, edges, and faces of a polyhedron, which holds only under restrictive assumptions. Curiously, in that same \Xleaf{en}{orig}{386}{IV 55}\ArithmeticHead{55}{R}{GEOMETRY OF POSITION.}\setcounter{footnote}{0}\nobreak{}year, 1858, \textsc{Möbius} too began to work on the Geometria situs of polyhedra\begingroup\GPbothways{en-131}\footnote{Cf. \textsc{Reinhardt}’s remark, \textsc{Möbius}’s Werke II, p.~519.}\endgroup, and both \textsc{Listing} and \textsc{Möbius} arrived at the discovery of one-sided surfaces almost simultaneously and independently of each other\begingroup\GPbothways{en-132}\footnote{Cf. P. \textsc{Stäckel}, \textit{Die Entdeckung der einseitigen Flächen}, Math. Annalen, vol. 52, 1899, p.~598.}\endgroup.
\par
The key to generalizing \textsc{Euler}’s theorem is the concept of the \textls[100]{connectivity} of a portion of a surface with any sort of boundary, or, as \textsc{Listing} calls it with a word that never came into general use, its cyclosis. The fragment on the convergence of expansions of periodic functions, published from the posthumous papers (W. X\textsubscript{1}, pp.~410–412) and written around 1850, shows that \textsc{Gauss} had grasped the concept of connectivity and its significance for the theory of functions of a complex variable. What he told \textsc{Möbius} about the double ring and the curves lying on it, as mentioned above, belongs here too. Whether remarks by \textsc{Gauss} also prompted \textsc{Listing} to continue his investigations in topology must remain an open question. The relation between \textsc{Riemann}’s work on analysis situs\begingroup\GPbothways{en-133}\footnote{B. \textsc{Riemann}, \textit{Grundlagen für eine allgemeine Theorie der Functionen einer veränderlichen complexen Grösse}, dissertation, Göttingen 1851, art. 6; Werke, 1st ed., pp.~9–12; \textit{Theorie der Abelschen Functionen}, second section, \textsc{Crelle}’s Journal, vol. 54, 1857, Werke, 1st ed., pp.~84–89.}\endgroup{} and \textsc{Listing}’s topological investigations is likewise still unclear.
\par
In the cases of \textsc{Möbius} and \textsc{Listing} we have their own testimony that \textsc{Gauss} encouraged them to take up Geometria situs, although it is impossible to say how far that influence went; in the case of \textsc{Riemann} (1826–1866) we have only conjecture to go on. Direct contact with \textsc{Gauss} hardly comes into play, but A. \textsc{Ritter} (1826–1908) and W. \textsc{Weber} (1804–1891) may well have passed on some of \textsc{Gauss}’s ideas. While he was studying at Göttingen, from 1850 to 1853, \textsc{Ritter} was on close terms with \textsc{Riemann}, and remained so afterward; presumably it was through him that \textsc{Riemann} learned, for instance, what \textsc{Gauss} had said about \(n\)-dimensional manifolds in his lectures on the method of least squares in the winter semester of 1850/51 (W. X\textsubscript{1}, \Xleaf{en}{orig}{387a}{IV 56a}\ArithmeticHead{56}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}pp.~473–482). With \textsc{Weber}, on the other hand, \textsc{Riemann} was in close contact as a participant in his seminar in mathematics and physics from 1850 and as an assistant from 1853\begingroup\GPbothways{en-134}\footnote{Cf. \textsc{Dedekind}’s remarks in the account of \textsc{Riemann}’s life, Werke, 1st ed., pp.~512–515.}\endgroup, and we learned from the letter of 2 February 1847 from \textsc{Möbius} to \textsc{Gauss} that \textsc{Gauss} had spoken with \textsc{Weber} about the windings of two curves in space. However that may be, there is no sign that \textsc{Gauss} knew the concept of the many-sheeted surface used to represent the behavior of a multivalued function of a complex variable, so here we certainly have a wholly original creation of \textsc{Riemann}’s.
\par\medskip\centerline{\rule{.2\linewidth}{.35pt}}
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{387b}{IV 56b}\ArithmeticHead{56}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{en-IV-h6}\textls[100]{Section III.}\par\medskip
\textbf{The complex quantities in their relation to geometry.}\par\medskip
\Xplace{en-IV-s14}\textbf{14.}\par\smallskip
\textls[100]{Division of the circle.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The ``representation of imaginary quantities through the relations among points in the plane'' (letter to \textsc{Drobisch} of 14 August 1834, W. X\textsubscript{1}, p.~106) is of such great importance not only for \textsc{Gauss}’s investigations in arithmetic and the theory of functions but also for his investigations in geometry that a section of this paper will be devoted to the relations between complex quantities and the theory of space. It will take up and supplement the discussions in the papers on \textsc{Gauss}’s work in number theory, the theory of functions, and algebra.
\par
Very early on, to use an expression \textsc{Gauss} liked, he tried to penetrate the \textls[100]{metaphysics} of imaginary quantities. In the author’s own notice of his second paper \textit{über die biquadratischen Reste} in 1831, he says that he ``had been considering this highly important part of mathematics for many years'' (W. II, p.~175), and in his letter to \textsc{Drobisch} of 14 August 1834 he expresses his pleasure at finding his correspondent ``receptive to the fundamental views on imaginary quantities that he had held for almost \Xleaf{en}{orig}{388}{IV 57}\ArithmeticHead{57}{R}{THE COMPLEX QUANTITIES IN THEIR RELATION TO GEOMETRY.}\setcounter{footnote}{0}\nobreak{}40 years'' (W. X\textsubscript{1}, p.~106). These fundamental views were presumably, first, that ``complex quantities must be granted exactly the same rights of citizenship as real quantities'' (W. II, p.~171), and second, that these quantities ``have their real, objective meaning, just as negative quantities do'' (W. X\textsubscript{1}, p.~405), which is revealed in their ``visualization by the points of an unbounded plane'' (W. X\textsubscript{1}, p.~407).
\par
If \textsc{Gauss}’s remarks above take us back to about 1795 and 1796, a passage in the \textit{Disquisitiones arithmeticae} can serve as confirmation. It comes from the third section, the substance of which, according to \textsc{Bachmann} (W. X\textsubscript{2}, essay 1, p.~6), had already taken shape in 1796 and was written down in 1797 (printing of the \textit{Disquisitiones} began in April 1798 and lasted, with several interruptions, until 1801). There \textsc{Gauss} says that he plans to take up the theory of imaginary indices, to which one must resort for moduli that have no primitive roots, on another occasion, ``if we should perhaps undertake to treat in greater detail the theory of imaginary quantities, which, at least in our judgment, no one has yet reduced to clear concepts'' (W I, p.~71).
\par
In the \textit{diary}, which begins in March 1796, there is no entry that could be connected with such an intention. And yet the very first entry shows that \textsc{Gauss} had been dealing with imaginary quantities in the preceding period, for here he announces that he has discovered the geometrical division of the circumference of the circle into seventeen parts. That is, as we know from his letter to \textsc{Gerling} of 6 January 1819 (W. X\textsubscript{1}, p.~125), he had solved the corresponding cyclotomic equation by repeatedly extracting square roots, and according to the same letter he had already investigated the cyclotomic equations of arbitrary prime degree in his first semester at Göttingen, which began in October 1795.
\par
The insight that imaginary quantities allow us to reduce the division of the circumference of a circle into \(n\) equal parts to solving the equation \(x^n-1=0\) 
\Xleaf{en}{orig}{389}{IV 58}\ArithmeticHead{58}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}is one we owe to \textsc{Cotes}\begingroup\GPbothways{en-135}\footnote{R. \textsc{Cotes}, \textit{Harmonia mensurarum, sive analysis et synthesis per rationum et angulorum mensuras promota}, Cambridge 1722.}\endgroup{} and \textsc{de Moivre}\begingroup\GPbothways{en-136}\footnote{A. \textsc{de Moivre}, \textit{Miscellanea analytica}, London 1730.}\endgroup, but it was only \textsc{Euler} who clarified it and put it on a firm footing\begingroup\GPbothways{en-137}\footnote{L. \textsc{Euler}, \textit{Introductio in analysin}, Lausanne and Geneva 1748, see especially vol. I, chap. 8: \textit{De quantitatibus transcendentibus ex circulo ortis}.}\endgroup. Later, \textsc{Vandermonde} worked on solving such equations by extracting roots. It is very likely that \textsc{Gauss} knew \textsc{Vandermonde}’s paper while he was writing the \textit{Disquisitiones arithmeticae}, for in his letter to \textsc{Olbers} of 12 October 1802 he says that on Geometria situs we have ``only a few fragments by \textsc{Euler} and by a geometer I think very highly of, \textsc{Vandermonde}'' (Br. G.-O., 1, p.~103). Now the paper on Geometria situs is in the same volume of the Paris memoirs for 1771 as the paper on solving algebraic equations\begingroup\GPbothways{en-138}\footnote{\textsc{Ch. A. Vandermonde}, \textit{Remarques sur les problèmes de situation}, Histoire de l’Acad., for 1771, Paris 1774, Mémoires, p.~566; \textit{Sur la résolution des équations}; ibid., p.~365; the latter paper was published in German by C. \textsc{Itzigsohn}, \textsc{Vandermonde}, \textit{Abhandlungen aus der reinen Mathematik}, Berlin 1887. On p.~375 \textsc{Vandermonde} maintains that the equation \(x^n-1=0\) can be solved by extracting roots for every degree \(n\), and carries out the calculations for several cases, in particular for \(n=11\). For the exponents \(n\leqq10\), \textsc{Euler}, \textit{De extractione radicum ex quantitatibus irrationalibus}, Comment. acad. sc. Petrop. 13 (1741/3) 1751, \S~39 to 48, Opera omnia, ser. I, vol. 6, p.~31, had already expressed the roots by root extraction alone; the case \(n=11\), in contrast, leads in his view to an equation of the fifth degree whose solution is still hidden.}\endgroup.
\par
After \textsc{Gauss} notes in art. 337 of the \textit{Disquisitiones arithmeticae} (W. I, p.~414) that the trigonometric functions of the arcs
\[
2k\pi/n\qquad(k=0,1,2,\mathord{.}\mathord{.}\mathord{.},n-1)
\]
\noindent 
are the roots of equations of the \(n\)th degree, he continues: ``Yet none of these equations is as easy to handle and as well suited to our purpose as this one: \(x^n-1=0\), whose roots, as is well known, are very closely connected with the roots of the others. For if, for brevity, we write \(i\) for the imaginary quantity \(\surd{-1}\), the roots of the equation \(x^n-1=0\) are represented by
\[
\cos 2k\pi/n+i\sin 2k\pi/n,
\]
\noindent 
where \(k\) is to take all the values \(0,1,2,\mathord{.}\mathord{.}\mathord{.},n-1\)''.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{390}{IV 59}\ArithmeticHead{59}{R}{THE COMPLEX QUANTITIES IN THEIR RELATION TO GEOMETRY.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}In this way the complex quantities just given are assigned to the vertices of the regular \(n\)-gon inscribed in the circle of radius one. The quantities \(\cos 2k\pi/n\) and \(\sin 2k\pi/n\) that occur here are the rectangular Cartesian coordinates of the corresponding vertices if the center of the circle is taken as the origin and the axis of abscissas is drawn through the vertex for which \(k=0\). Thus in this case we arrive quite directly at \textsc{Gauss}’s visualization of complex quantities by the points of a plane.
\par
That \textsc{Gauss} was accustomed to thinking about the vertices of the \(n\)-gon is also apparent from his use of the expression ``congruent modulo \(n\)'' for integers that differ by multiples of an integer \(n\): as one goes around the circumference, values of \(k\) that are congruent mod. \(n\) correspond to the same vertices of the \(n\)-gon, and so the term ``congruent'' has a perfectly good geometrical meaning.
\par
Whether the geometrical visualization of complex quantities grew out of the investigations on cyclotomy cannot, to be sure, be decided with certainty. One might object that quantities of the form \(\cos\varphi+i\sin\varphi\) appear more than once in \textsc{Euler}, too, in a way that seems to suggest their geometrical meaning, yet he did not go that far; what matters most is the decision to recognize imaginary quantities as on an equal footing with real ones. Perhaps \textsc{Gauss} meant to signal this recognition by the introduction, already mentioned, of the symbol \(i\) in art. 337 of the \textit{Disq. arith.}\begingroup\GPbothways{en-139}\footnote{The symbol \(i\) for \(\surd{-1}\) already occurs \textls[100]{occasionally} in \textsc{Euler}, namely in the paper presented to the St. Petersburg Academy on 5 May 1777: \textit{De formulis differentialibus angularibus maxime irrationalibus, quas tamen per logarithmos et arcus circulares integrare licet}, printed from the posthumous papers in 1794 in the fourth volume of the \textit{Institutiones calculi integralis}, 3rd ed., St. Petersburg 1845, p.~184. \textsc{Gauss} used the symbol \(i\) consistently from 1801 on, and mathematicians followed his example.}\endgroup. That he confined himself to hints in the Disquisitiones as in the dissertation (1799) is probably due partly to his reluctance to touch on controversial matters, and partly to the fact that, even though his ``fundamental view'' was settled, he did not yet think the new theory mature. In fact, it was only after long and hard work that he reached an understanding of imaginary 
\Xleaf{en}{orig}{391a}{IV 60a}\ArithmeticHead{60}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}quantities that satisfied him. Thus on 11 December 1825 he writes to \textsc{Hansen} that his investigations on the general theory of curved surfaces reach deep into the metaphysics of the theory of space, ``and I have a hard time tearing myself away from consequences that spring from them, such as the true metaphysics of imaginary quantities. The true meaning of \(\surd{-1}\) is very vivid in my mind as I work, but it will be hard to put it into words, which can only ever give a vague picture floating in the air'' (letter in the \textsc{Gauss} Archive). In a note, \textit{Fragen zur Metaphysik der Mathematik} (W. X\textsubscript{1}, p.~396), probably written in the wake of this letter, he tried to give his thoughts shape, and here one can see the beginnings of the account he gave in the author’s own notice of 1831.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{391b}{IV 60b}\ArithmeticHead{60}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{en-IV-s15}\textbf{15.}\par\smallskip
\textls[100]{Elliptic functions, in particular lemniscatic functions.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}A second occasion for \textsc{Gauss} to concern himself with imaginary quantities arose from the double periodicity of the lemniscatic functions. He began to study these functions in January 1797 (T. No. 51), and by March at the latest he had discovered the second, imaginary period. This brought with it ``the necessity of extending the domain of a variable quantity by allowing it to take complex values as well'' (\textsc{Schlesinger}, p.~12). The difficulties this involved became apparent at once when, at the end of 1797, \textsc{Gauss} linked the lemniscatic functions with the arithmetic-geometric mean and went on to the general elliptic integral of the first kind. Only gradually did he get clear about the reality of the periods. A revealing note, apparently from early 1800, reads: ``The radical error on which my efforts so far to embody the spirit of the  \raisebox{.72\baselineskip}[0pt][0pt]{}\hyperlink{gl-term-3}{elliptic function} have foundered seems to be that I tried to give the integral
\[
\int\frac{d\varphi}{\surd(1-e^2\sin\varphi^2)}
\]
\noindent 
the meaning of an expression for a finite part of the surface of the sphere, whereas it probably expresses only an infinitely narrow \Xleaf{en}{orig}{392}{IV 61}\ArithmeticHead{61}{R}{COMPLEX QUANTITIES IN THEIR RELATION TO GEOMETRY.}\setcounter{footnote}{0}\nobreak{}spherical sector'' (W. X\textsubscript{1}, p.~546). Clearly, as \textsc{Schlesinger} remarks, the surface of the sphere means the locus of the complex variable, and the finite part that the integral was supposed to express is the image of the period parallelogram; one would arrive at an infinitely narrow spherical sector if the ratio of the periods turned out to be real; cf. Werke X\textsubscript{1}, p.~515.
\par
The year 1800 also saw investigations of the  \raisebox{.72\baselineskip}[0pt][0pt]{}\hyperlink{gl-term-2}{arithmetic-geometric mean} (T. No. 109). \textsc{Gauss} found the essential properties of the elliptic modular function at that time, but he could do so only by letting the variable range over the complex domain. We may therefore say that the views he expressed in his letter to \textsc{Bessel} of 18 December 1811 (W. VIII, p.~90, X\textsubscript{1}, p.~366) go back to around 1800. He insists here that when a new function is introduced into analysis, one must state whether one will restrict oneself to real values of the variable or subscribe to his principle ``that in the realm of quantities the imaginary quantities \(a+ib\) must be seen as enjoying equal rights with the real ones''. He goes on to discuss what the integral means for functions of a complex variable. Here, says \textsc{Gauss}, one can ``bring before the senses the \textls[100]{whole} realm of \textls[100]{all} quantities, real and imaginary, by means of an infinite plane in which each point, determined by abscissa \(=a\), ordinate \(=b\), represents, as it were, the quantity \(a+ib\)''. This is the first passage we know of in which he set down in writing the geometric visualization of complex quantities.
\par
In a draft of a memoir on the convergence of series dating from around 1851, \textsc{Gauss} summed up his views as follows: ``A complete knowledge of the nature of an analytic function must include an understanding of how it behaves at imaginary values of the argument, and often that understanding is even indispensable if we are to judge correctly how functions behave in the domain of real arguments. It is therefore also indispensable that the original formulation of the concept of a function extend with equal precision over the \textls[100]{whole} domain of quantities, which includes real and imaginary quantities under the common name of complex quantities'' (W. X\textsubscript{1}, p.~405).
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{393a}{IV 62a}\ArithmeticHead{62}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}In a second draft, \textsc{Gauss} began to set out his views more fully (W. X\textsubscript{1}, pp.~407–416). We will come back to that in No. 19 and continue here with the account of the early years.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{393b}{IV 62b}\ArithmeticHead{62}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{en-IV-s16}\textbf{16.}\par\smallskip
\textls[100]{Existence of the roots of algebraic equations.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The year 1797 brought not only the discoveries about lemniscatic functions; the proof of the existence of the roots of algebraic equations that \textsc{Gauss} published in his 1799 dissertation also dates from that year (T. No. 80). He did, however, avoid using imaginary quantities in it. In the title itself he stated the theorem to be proved in the form that every polynomial in one variable [with real coefficients] can be decomposed into real factors of the first or second degree, and in art. 3 he speaks of imaginary quantities very cautiously and with great reserve. ``If imaginary quantities are to be retained in analysis at all, which for several reasons that admittedly must be adequately established seems sounder than rejecting them, then they must necessarily be taken to be just as possible as real quantities . . . . But I will reserve the justification of imaginary quantities, as well as a detailed discussion of this whole subject, for another occasion'' (W. III, p.~6).
\par
Art. 16 (W. III, p.~22) shows that \textsc{Gauss} already had the geometric visualization at his disposal, for the whole argument comes down to separating the function \(f(x+iy)\) into its real and purely imaginary parts and studying the curves in the \(xy\)-plane along each of which one of the two parts vanishes. These are the traces that, as \textsc{Gauss} remarked in his author's own notice of 1831, the attentive reader will find in the dissertation (W. II, p.~175). It should be said, though, that these hints would not in themselves suffice to justify the conclusion that \textsc{Gauss} already had the geometric visualization of imaginary quantities. For \textsc{d’Alembert}, too, used the same procedure in his proof of the existence of the roots\begingroup\GPbothways{en-140}\footnote{J. \textsc{d’Alembert}, \textit{Recherches sur le calcul intégral}, part 1, Histoire de l’Acad. for 1746, Berlin 1748, Mémoires, pp.~182–191; cf. P. \textsc{Stäckel}, \textit{Integration durch imaginäres Gebiet}, Bibliotheca math. (3) 1 (1900), p.~124.}\endgroup, which \textsc{Gauss} reproduces in \Xleaf{en}{orig}{394a}{IV 63a}\ArithmeticHead{63}{R}{COMPLEX QUANTITIES IN THEIR RELATION TO GEOMETRY.}\setcounter{footnote}{0}\nobreak{}art. 5 and assesses in art. 6 (W. III, pp.~7–11), but that is no reason to credit him with the geometric visualization of complex quantities.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{394b}{IV 63b}\ArithmeticHead{63}{R}{COMPLEX QUANTITIES IN THEIR RELATION TO GEOMETRY.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{en-IV-s17}\textbf{17.}\par\smallskip
\textls[100]{Biquadratic residues.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}When \textsc{Gauss} went on from quadratic to cubic and biquadratic residues in 1805, he immediately found by induction a series of simple theorems that bore a striking resemblance to the results he had found for quadratic residues. Yet it took many attempts over a number of years before he found satisfactory proofs of them. For this he had to strike out in a new direction, namely, to ``extend the field of higher arithmetic, which had previously been confined to the real integers, to the imaginary integers as well, and grant the latter exactly the same rights of citizenship as the former'' (W. II, p.~171). This ``liberating inspiration'' seems to date from 1807 (\textsc{Bachmann}, W. X\textsubscript{2}, essay 1, p.~55). It was not until 1813, to be sure, that \textsc{Gauss} saw the investigation through to completion (T. No. 144), and he did not publish it until 1831, in his memoir on biquadratic residues (W. II, p.~93), which he further supplemented with the author's own notice already mentioned several times (W. II, p.~169). ``However simple it may now seem to introduce complex numbers as moduli in this way'', \textsc{Jacobi}\begingroup\GPbothways{en-141}\footnote{C. G. J. \textsc{Jacobi}, \textit{Über die complexen Primzahlen}, \textsc{Crelle}'s Journal, vol. 19, 1839, p.~314, Werke VI, p.~275.}\endgroup{} observed, ``it nonetheless ranks among the most profound ideas in science. Indeed, I do not believe that arithmetic alone led to so deeply hidden an idea, but rather that it was drawn from the study of elliptic transcendents, and specifically from that particular class of them which gives the rectification of arcs of the lemniscate. For in the theory of the multiplication and division of arcs of the lemniscate, complex numbers of the form \(a+bi\) play exactly the role of ordinary numbers. . . . Just as, when one wants to divide an arc of a circle into 15 parts, one divides it into 3 and into 5 parts and finds the desired division from the two \Xleaf{en}{orig}{395a}{IV 64a}\ArithmeticHead{64}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}divisions, so, to divide an arc of the lemniscate into 17 parts, one must divide it into \(1+4i\) and \(1-4i\) parts and put together the division into 17 parts from the two''.
\par
For the progress of higher arithmetic, the representation of complex integers by lattice points in the plane proved just as important as this extension of the domain of numbers, which brought the theory of algebraic numbers into being. This was followed, in the study of the ternary quadratic form, by the use of lattice points in space (W. II, p.~188). It is even likely that \textsc{Gauss} had already considered integer lattices in \(n\)-dimensional space, for the hint \textsc{Eisenstein} gave in this direction in 1844 probably goes back to his stay in Göttingen in the summer of that year\begingroup\GPbothways{en-142}\footnote{\textsc{Eisenstein}, \textit{Geometrischer Beweis des Fundamentaltheorems für die quadratischen Reste}, \textsc{Crelle}'s Journal, vol. 28, 1844, p.~248.}\endgroup. So \textsc{Gauss} must also count as the founder of the geometry of numbers.
\par
The two publications of 1831, however, matter for more than \textls[100]{number theory}. When \textsc{Gauss} says, in the new presentation of the proof of the fundamental theorem of algebra that he gave in 1849, ``now that the concept of \textls[100]{complex quantities} is familiar to everyone'' (W. III, p.~74), he is speaking of an advance that analysis owes to him. To be sure, \textsc{Wessel} (1799), \textsc{Argand} (1806), and others after them had already recognized that complex quantities had a legitimacy of their own, seen how to represent them geometrically, and known how to put them to important uses. But knowledge and appreciation of their investigations remained confined to narrow circles. It took a \textsc{Gauss} to remove the obstacles and carry the new views to victory.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{395b}{IV 64b}\ArithmeticHead{64}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{en-IV-s18}\textbf{18.}\par\smallskip
\textls[100]{Use of complex quantities for geometric investigations.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}It is a curious fact that \textsc{Gauss} encountered complex quantities almost everywhere he undertook research. If that is true, as we have seen, of algebra, the theory of functions, and arithmetic, it is no less true of geometry itself.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{396a}{IV 65a}\ArithmeticHead{65}{R}{COMPLEX QUANTITIES IN THEIR RELATION TO GEOMETRY.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Applying the geometric visualization of complex quantities directly to the triangle, the quadrangle, the circle, the conic sections, and the sphere was something \textsc{Gauss} came back to again and again throughout his life. Indeed, he described this way of treating geometric problems as ``a method peculiar to him'' (letter to \textsc{Schumacher} of 12 May 1843, W. VIII, p.~295). These investigations will be described in detail in the fourth section of this paper, in connection with his work on elementary and analytic geometry.
\par
We should also mention the conformal mapping of curved surfaces. In the Copenhagen prize essay of 1822, to be sure, \textsc{Gauss} offered only hints of the geometric visualization, and these hardly go beyond what can be read in his dissertation. For the rest, see the account in the fifth section of this paper.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{396b}{IV 65b}\ArithmeticHead{65}{R}{COMPLEX QUANTITIES IN THEIR RELATION TO GEOMETRY.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{en-IV-s19}\textbf{19.}\par\smallskip
\textls[100]{Further development of the theory of complex quantities.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In his author's own notice of 1831, \textsc{Gauss} concludes his discussion of imaginary quantities with the words: ``Thus the possibility of showing that \(\surd{-1}\) has an intuitive meaning is fully established, and nothing more is needed to admit this quantity to the domain of the objects of arithmetic'' (W. II, p.~177). He spoke in a similar vein later (around 1850) in the draft of a memoir on the convergence of series already mentioned: ``As long as imaginary quantities rested on nothing but a fiction, they were treated in mathematics as tolerated rather than naturalized and were far from being placed on an equal footing with real quantities. But there is no longer any reason to deny them equal standing, now that the metaphysics of imaginary quantities has been set in its true light and it has been shown that they, just as much as negative quantities, have a real, objective meaning'' (W. X\textsubscript{1}, p.~404).
\par
\textsc{János Bolyai}, in a paper written in 1837 but not published from his posthumous papers until 1899 (Bol. II, p.~233), raised a number of objections to \textsc{Gauss}'s account in the author's own notice of 1831, 
\Xleaf{en}{orig}{397}{IV 66}\ArithmeticHead{66}{L}{STÄCKEL, GAUSS AS GEOMETER.}\nobreak{}including the objection that \textsc{Gauss} ``relies on considerations of space, which one ought to avoid in arithmetic''. He himself had introduced complex quantities by purely arithmetical means, in a way that agrees in substance with \textsc{Hamilton}'s\begingroup\GPbothways{en-143}\footnote{W. R. \textsc{Hamilton}, \textit{Theory of conjugate functions, or algebraic couples}, Transactions of the Royal Irish Academy, vol. 17, Dublin 1837, p.~393.}\endgroup{} contemporary construction by calculation with pairs of quantities. Various remarks by \textsc{Gauss} allow us to conclude that he too, developing an idea present in germ in 1831, later came to a view of complex quantities independent of spatial considerations.
\par
The author's own notice of 1831 explains that complex quantities can serve to represent the relations that hold between the elements of a two-dimensional manifold, and goes on to say that only a representation in the plane can bring these relations before the eye (W. II, p.~176). More emphatically still, \textsc{Gauss} says in the second draft of a memoir on the convergence of series (around 1850): ``First of all, we must recall the familiar visualization of complex quantities. . . . The only purpose of this is to make it easier to move about in the field of abstract complex quantities, which is in itself independent of space, and to furnish it with a language'' (W. X\textsubscript{1}, p.~407).
\par
\textsc{Gauss} gave this language for the theory of ``abstract'' complex quantities its first shape. A succession of complex quantities that proceeds continuously forms a \textls[100]{path}; each of the quantities belonging to the path is a \textls[100]{place} on the path. If the path is closed, the complex quantities that are continuously connected and have the path as their boundary join together to form a \textls[100]{layer}. Notice that the geometric terms line, point, and surface are avoided. A footnote further emphasizes that ``the general abstract theory of complex quantities has nothing to do with the correlation between forward-backward and right-left'' (W. X\textsubscript{1}, p.~408).
\par
What is missing is an explanation of the sense in which the formal constructions \(x+iy\) may be called \textls[100]{quantities}. \textsc{Gauss} probably had his thoughts on this too, for in the letter \Xleaf{en}{orig}{398a}{IV 67a}\ArithmeticHead{67}{R}{COMPLEX QUANTITIES IN THEIR RELATION TO GEOMETRY.}\nobreak{}to \textsc{Bessel} of 21 November 1811 already cited, where he speaks of functions of a complex variable, he says: ``One should never forget that functions, like all combinations of mathematical concepts, are simply our own creations, and that where the definition we started with ceases to make sense, the question to ask is not really \textls[100]{What is it?} but \textls[100]{what is it convenient to assume?} so that I can always remain consistent. The product of \(-\, .\, -\), for example'' (W. X\textsubscript{1}, p.~363). If we add what he says about general arithmetic in the author's own notice of 1831, where the domain of numbers is extended step by step (W. II, p.~175), we can see how close \textsc{Gauss} came to the principle of permanence.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{398b}{IV 67b}\ArithmeticHead{67}{R}{COMPLEX QUANTITIES IN THEIR RELATION TO GEOMETRY.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{en-IV-s20}\textbf{20.}\par\smallskip
\textls[100]{Complex quantities with more than two units.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In his letter to \textsc{Grassmann} of 14 December 1844, \textsc{Gauss} refers to the Ausdehnungslehre that Grassmann had sent him and says ``that its tendencies coincide \textls[100]{in part} with the paths I myself have now been following for almost half a century, and of which, to be sure, only a small part was mentioned, as it were in passing, in 1831 in the Comment. of the Göttingen Society of Sciences and still more in the Göttingische Gelehrte Anzeigen (1831, issue 64); namely the concentrated metaphysics of complex quantities, whereas I have indeed often discussed in my lectures[\begingroup\GPbothways{en-144}\footnote{For example, from December 1839 to Easter 1840 \textsc{Gauss} gave a course of lectures \textit{on the theory of imaginary quantities}, of which two portions are printed in the Werke (W. VIII, pp.~331–334 and pp.~346–347).}\endgroup] the infinite fruitfulness of this principle for investigations of spatial relations, but have communicated examples of it only here and there on other occasions, and only the attentive eye can recognize them \textls[100]{as such}'' (W. X\textsubscript{1}, p.~436). Such examples can be found in the dissertation, in the Copenhagen prize essay, and in several shorter papers on elementary mathematics that will be discussed in the fourth section.
\par
For our purposes the end of the author's own notice in the Göttingische Anzeigen is of particular interest. ``The author has reserved for later a fuller treatment of the subject [of complex quantities], which in the present memoir is 
\Xleaf{en}{orig}{399}{IV 68}\ArithmeticHead{68}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}in fact touched on only in passing. The question why relations between things that form a manifold of more than two dimensions cannot yield still other quantities admissible in general arithmetic will then also be answered'' (W. II, p.~178).
\par
Unfortunately, \textsc{Gauss} did not get to fulfill the promise he made here, and the few notes among his posthumous papers that can be connected with it are not enough, either, to establish what he meant by his hints.
\par
Just as \textls[100]{bicomplex} quantities formed from the units \(1\) and \(i\) may be assigned to points of the plane (W. VIII, p.~354), so \textls[100]{tricomplex} quantities may be used for points in space (W. VIII, pp.~353, 354). At times \textsc{Gauss} went so far as to match the three Cartesian coordinates \(x,y,z\) directly with the three units \(1,i,k\), and, for example, represented the vertices of an icosahedron and a dodecahedron by tricomplex quantities \(x+iy+kz\) (Notebook 16 Bb, p.~166). The question then arises how to calculate with such quantities and, in particular, how to define their product. \textsc{Gauss} got to the heart of the problem as early as 1819 by considering complex quantities with four terms, which he calls mutation scales (W. VIII, pp.~357–362). Their geometric meaning is that they express the rotation of one space within another, combined with an enlargement or reduction, and \textsc{Gauss} came to define the multiplication of two such quantities so that the product represents the geometric result of two mutations carried out in succession. In this way he arrived at a law of multiplication that agrees with that of \textsc{Hamilton}'s quaternions.
\par
For more on multidimensional manifolds in \textsc{Gauss}'s work, see No. 33 of this paper.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{400}{IV 69}\ArithmeticHead{69}{R}{ELEMENTARY AND ANALYTIC GEOMETRY.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{en-IV-h7}\textls[100]{Section IV.}\par\smallskip
\textbf{Elementary and Analytic Geometry.}\par\medskip
\Xplace{en-IV-s21}\textbf{21.}\par\smallskip
\textls[100]{General Remarks.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The first section (No. 10) described several investigations of \textsc{Gauss}'s that either belong directly to elementary geometry or are closely connected with it, but in which axiomatic questions predominate. Other investigations were mentioned in the third section because they involve the use of complex quantities. \textsc{Gauss} had a certain fondness for using them, and this use extended further than one might at first suppose: for a long time \textsc{Gauss} was reluctant to present his geometric visualization of the imaginary in public, and so presented his solutions in a form stripped of it. The way he set up the eight queens problem also shows how much he liked to work with ``\(i\)'': he labels the squares of the chessboard with the numbers \(a+ib\) \((a,b=1,2,\ldotp\,\ldotp\,\ldotp,8)\) (letter to \textsc{Schumacher} of 27 September 1850, Br. G.-Sch. VI, p.~120).
\par
\textsc{Gauss} lived to see the original, purely geometric reasoning and the later practice of calculating with coordinates joined by other ways of solving geometric problems, such as \textsc{Möbius}'s \textit{Barycentrische Calcul} and \textsc{Grassmann}'s \textit{Ausdehnungslehre}. He spoke with great clarity about the value and effectiveness of such methods in his letter to \textsc{Schumacher} of 15 May 1843. ``The general rule with all such calculi is that one cannot do anything with them that could not also be done without them; but the advantage is that when such a calculus answers to the innermost nature of needs that arise repeatedly, anyone who has made it entirely their own can solve the problems that belong to it even without the almost unconscious inspirations of genius, which no one can \textls[100]{force}, and can even solve them almost mechanically in cases so involved that without such help even genius is powerless. So it is with the invention of calculation with letters \Xleaf{en}{orig}{401a}{IV 70a}\ArithmeticHead{70}{L}{STÄCKEL, GAUSS AS GEOMETER.}\nobreak{}in general; so it was with the differential calculus; so it is too (though in more limited spheres) with \textsc{Lagrange}'s calculus of variations, with my calculus of congruences, and with \textsc{Möbius}'s calculus. Through such conceptions, countless problems that otherwise stand isolated and each time demand fresh efforts (smaller or greater) of the inventive mind are brought together, as it were, into an organic realm'' (W. VIII, p.~298).
\par
The work of \textsc{Gauss} to be discussed here covers almost the whole range of elementary geometry, including the beginnings of analytic geometry. A first group deals with the properties of the triangle, the quadrangle, and polygons; a second with the circle and the sphere, the conic sections, and surfaces of the second order. Finally there are the contributions to spherical trigonometry, which are brought together in the concluding subsection.
\par
One could pass over this part of \textsc{Gauss}'s work without diminishing his renown. Yet what his pupil and friend \textsc{Schumacher} said applies to it: ``The master's stamp is plainly enough impressed even on his recreations''\begingroup\GPbothways{en-145}\footnote{L. \textsc{Carnot}, \textit{Geometrie der Stellung}, translated by H. C. \textsc{Schumacher}, part 2, Altona 1810, preface, p. II.}\endgroup.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{401b}{IV 70b}\ArithmeticHead{70}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{en-IV-s22}\textbf{22.}\par\smallskip
\textls[100]{The Triangle.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}The classical proof of the theorem that the three altitudes of a triangle meet at a point (W. IV, p.~396) is purely geometric and has made its way into elementary geometry textbooks; it was published in 1810 in the supplements that \textsc{Gauss} contributed to \textsc{Schumacher}'s translation of \textsc{Carnot}'s \textit{Géométrie de position} (part 2, Supplement II, p.~363). The less familiar proof by \textsc{Naudé} rests on a related idea; he shows that the altitudes are angle bisectors of the triangle formed by their feet\begingroup\GPbothways{en-146}\footnote{\textsc{Ph. Naudé}, \textit{Trigonoscopiae cuiusdam novae conspectus}, Miscellanea Berolinensia, vol. V, 1737, p.~10; see especially p.~17.}\endgroup.
\par
In the same supplements (Supplement I, p.~359), \textsc{Gauss} used the methods of analytic geometry to identify a remarkable point of the triangle \Xleaf{en}{orig}{402a}{IV 71a}\ArithmeticHead{71}{R}{ELEMENTARY AND ANALYTIC GEOMETRY.}\setcounter{footnote}{0}\nobreak{}of which the points of intersection of the altitudes, the perpendicular bisectors, and the medians are special cases (W. IV, p.~393).
\par
A handwritten remark on Supplement II shows how the points of intersection just mentioned are related to the complex numbers assigned to the vertices of the triangle (W. IV, p.~396). It was surely with complex quantities, too, that he solved the problem of finding the position of a point from the ratios of its distances from three points of known position (W. VIII, p.~303).
\par
Finally, we should also mention a proof of the Pythagorean theorem from 1797 (T. No. 81), based on the similarity of triangles\begingroup\GPbothways{en-147}\footnote{\textsc{Gauss}'s proof should be added to the 96 proofs collected by J. \textsc{Versluys}: \textit{Zes en negentig bewijzen voor het theorema van Pythagoras}, Amsterdam 1914; among the proofs given there, the one closest to \textsc{Gauss}'s is that of \textsc{Brand}, \textit{Une nouvelle démonstration de Pythagore}, Journal de mathématiques élémentaires, series 5, vol. 21, 1897, p.~36.}\endgroup.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{402b}{IV 71b}\ArithmeticHead{71}{R}{ELEMENTARY AND ANALYTIC GEOMETRY.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{en-IV-s23}\textbf{23.}\par\smallskip
\textls[100]{The Quadrangle.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}When \textsc{Gauss} was writing the supplements to \textsc{Schumacher}'s translation of \textsc{Carnot}'s work, he also solved a problem that \textsc{Schumacher} had posed in October 1809, when \textsc{Gauss}, \textsc{Bessel}, and Schumacher himself visited their mutual friend \textsc{Olbers} in Bremen: to draw, inside a quadrangle, the ellipse that encloses the greatest possible area. \textsc{Schumacher} had taken it from \textsc{Ozanam}'s \textit{Récréations mathématiques et physiques}, as revised by \textsc{Montucla} (Paris 1778). In December 1809, \textsc{Bessel} reminded \textsc{Gauss} of the problem (Br. G.-\textsc{Bessel} p.~104). ``It is a striking example'', Gauss replied on 7 January 1810, ``of how much can sometimes depend on the choice of the unknown quantities. I sat right down to it and, since I happened to make a lucky choice here, saw at once that the whole problem comes down to nothing more than a quadratic equation'' (Br. G.-\textsc{Bessel} p.~107). The ``lucky choice'' came down to using complex quantities; in the account of the solution that \textsc{Gauss} sent to \textsc{Schumacher}, its origin was indeed veiled, but it still shows through clearly enough.
\par
After \textsc{Gauss} wrote to \textsc{Schumacher} on 10 February 1810 \Xleaf{en}{orig}{403}{IV 72}\ArithmeticHead{72}{L}{STÄCKEL, GAUSS AS GEOMETER.}\nobreak{}that he had found a very nice solution and was not averse to making it known (Br. G-\textsc{Sch.} I, p.~26), the problem was put to mathematicians in the May issue of the Monatliche Correspondenz\begingroup\GPbothways{en-148}\footnote{Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde, edited by v. \textsc{Zach}, vol. 21, 1810, p.~462.}\endgroup, probably at \textsc{Schumacher}'s prompting, and the August issue (pp.~112–121) carried \textsc{Gauss}'s solution (W. IV, p.~385). In particular, he proves the theorem that the locus of the centers of the ellipses tangent to the four sides of the quadrangle is a straight line; as a corollary, the midpoints of the three diagonals of a complete quadrilateral lie on a straight line.
\par
The September issue of the Correspondenz contains two more solutions, by \textsc{J. Fr. Pfaff} and \textsc{Mollweide}\begingroup\GPbothways{en-149}\footnote{Monatliche Correspondenz, vol. 22, 1810, pp.~223 and 227.}\endgroup; a fourth, submitted by \textsc{Buzengeiger}, could not be printed for lack of room\begingroup\GPbothways{en-150}\footnote{Loc. cit., p.~513.}\endgroup. \textsc{Pfaff} points out that the locus can already be found in \textsc{Newton}\begingroup\GPbothways{en-151}\footnote{I. \textsc{Newton}, \textit{Philosophiae naturalis principia mathematica}, London 1687, Book I, Lemma 25; Corollary 3 also states the theorem that the midpoints of the diagonals of a complete quadrilateral lie on a straight line.}\endgroup{} and \textsc{Euler}\begingroup\GPbothways{en-152}\footnote{L. \textsc{Euler}, \textit{Introductio in analysin}, vol. II, Lausanne 1748, \S~123.}\endgroup. Finally, in the November issue\begingroup\GPbothways{en-153}\footnote{Monatliche Correspondenz, vol. 22, 1810, p.~505.}\endgroup, \textsc{Schumacher} added to the discussion by showing that in some circumstances an ellipse lying within the quadrangle and touching only three sides gives the greatest area. The problem was taken up again several times later; \textsc{Plücker}, \textsc{Schläfli}, and \textsc{Steiner} all worked on it\begingroup\GPbothways{en-154}\footnote{J. \textsc{Plücker}, \textit{Analytisch-geometrische Entwicklungen}, vol. II, Essen 1831, p.~208; L. \textsc{Schläfli}, \textit{Anwendungen des barycentrischen Calculs}, Archiv der Mathematik und Physik, vol. 12, 1849, p.~99; J. \textsc{Steiner}, \textit{Teoremi relativi alle coniche inscritte e circoscritte}, Giornale arcadico, vol. 99, p.~147, \textsc{Crelle}'s Journal, vol. 30, 1845, p.~17, Gesammelte Werke, vol. II, p.~334. \textsc{Euler} treated the dual problem of circumscribing the smallest ellipse about a given quadrangle in Nova acta acad. sc. Petrop. 9 (1791), 1795, p.~132; presented on 4 September 1777.}\endgroup.
\par
A note on the last page of \textsc{Gauss}'s copy of the first part of \textsc{Schumacher}'s translation probably also dates from around 1810. In a memoir that appeared in 1806 and that \textsc{Schumacher} included in his edition, \textsc{Carnot} had derived the equation \Xleaf{en}{orig}{404}{IV 73}\ArithmeticHead{73}{R}{ELEMENTARY AND ANALYTIC GEOMETRY.}\setcounter{footnote}{0}\nobreak{}relating the sides and diagonals of a quadrangle (part 2, p.~258), and \textsc{Gauss} gives a simple proof of this relation, which is important for adjustment calculations in geodesy (W. IX, p.~248).
\par
The geodetic measurements that \textsc{Gauss} made from 1821 to 1825 also lie behind his close study of a problem that often goes by the name of a mathematician who neither originated it nor was the first to solve it, but who did make contributions to it: \textsc{Pothenot}'s problem\begingroup\GPbothways{en-155}\footnote{L. \textsc{Pothenot}, \textit{Problème de Géométrie pratique}, Mém. de l’Acad. depuis 1666 jusqu’à 1699, vol. 10, Paris 1730, p.~150 (presented in 1692). For the history, cf. the dissertation by R. \textsc{Wagner}, \textit{Über das Pothenotsche Problem}, Göttingen 1852, and the particulars in J. C. \textsc{Poggendorff}'s Biographisch-literarisches Handwörterbuch, II, Leipzig 1863, col. 509.}\endgroup. The problem is to fix the position of a point in a trigonometric survey by measuring the angles between the directions from it to three known points (control points) (resection). The extensive notes on \textsc{Pothenot}'s problem among \textsc{Gauss}'s posthumous papers, dating from 1832 to 1852, are supplemented by letters to \textsc{Gerling} and \textsc{Schumacher} from 1830 to 1842 and by the written version of a course of lectures \textit{on the theory of imaginary quantities} given in 1840 (W. VIII, pp.~307–334).
\par
Here the use of complex quantities proves especially useful. \textsc{Gauss} assigns to the vertices \(a_0,a_1,a_2,a_3\) of the quadrangle made up of the point to be fixed and the three control points a triangle whose vertices are determined by the combinations familiar from the theory of quartic equations:
\[
a_0a_1+a_2a_3,\quad a_0a_2+a_3a_1,\quad a_0a_3+a_1a_2.
\]
This brings him to his ``neat solution''; \textsc{Collins}, incidentally, had already arrived at the same triangle by a geometric device\begingroup\GPbothways{en-156}\footnote{J. \textsc{Collins}, \textit{A solution of a chorographical problem}, Philosophical transactions, vol. 6, No. 69, London, March 1671.}\endgroup.
\par
It was \textsc{Gauss} who raised the question of the ``physical possibility of the data in \textsc{Pothenot}'s problem''. For when resection is used to find the point from which two given segments meeting at an endpoint subtend measured angles, one can be sure that the 
\Xleaf{en}{orig}{405a}{IV 74a}\ArithmeticHead{74}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}problem has a determinate solution, provided only that the danger circle is avoided. Things are different if those angles are chosen arbitrarily. Then there need not be a solution, and the question arises of a criterion for solvability; \textsc{Gauss} gave a surprisingly simple answer.
\par
Why, one may ask, did \textsc{Gauss} spend so much time and effort on so elementary a subject? The letter to \textsc{Gerling} of 14 January 1842 tells us why. After giving him the criterion, he asks him to keep it to himself, ``because I am saving the theorem connected with it to discuss myself one day on a suitable occasion, less for the elegance of the theorem itself than for the elegance that comes from applying complex quantities to it, and so in particular on an occasion when I can say more about the use of complex quantities'' (W. VIII, p.~315)\begingroup\GPbothways{en-157}\footnote{For the treatment of geometric problems by means of complex quantities, cf. also the dissertation of H. \textsc{zur Nedden}, \textit{Applicatio numeri complexi ad demonstranda nonnulla geometriae theoremata}, Göttingen 1840.}\endgroup.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{405b}{IV 74b}\ArithmeticHead{74}{L}{STÄCKEL, GAUSS AS A GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{en-IV-s24}\textbf{24.}\par\smallskip
\textls[100]{The Polygons.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Prompted by an inquiry from \textsc{Schumacher} of 19 March 1836 (W. X\textsubscript{1}, p.~459), \textsc{Gauss} took up the question of the ``shortest system of connections'' for any number of points, and for four in particular (W. X\textsubscript{1}, pp.~461–467). This is a happy generalization of the sum of the distances of a point from certain given points and would still deserve closer study today\begingroup\GPbothways{en-158}\footnote{Cf. also the dissertation of K. \textsc{Bopp}, \textit{Das kürzeste Verbindungssystem von vier Punkten}, Göttingen 1879.}\endgroup.
\par
The solution to the problem of inscribing in a given circle a polygon each of whose sides passes through a point given for it again grew out of the use of complex quantities (W. IV, p.~398, Supplement V, p.~369).
\par
It was noted in the first section (No. 10) that \textsc{Gauss} asked what we are to \Xleaf{en}{orig}{406}{IV 75}\ArithmeticHead{75}{R}{ELEMENTARY AND ANALYTIC GEOMETRY.}\setcounter{footnote}{0}\nobreak{}understand by the area of an arbitrary polygon. The following passage in Supplement I to \textsc{Schumacher}'s translation of \textsc{Carnot}'s \textit{Géométrie de position}\begingroup\GPbothways{en-159}\footnote{Werke XI\textsubscript{1}.}\endgroup{} (p.~362) concerns the area of a polygon:
\par
\textls[100]{Editor's note} [\textsc{Schumacher}]. ``According to a beautiful theorem of Professor \textsc{Gauss}, if the coordinates of the vertices of a polygon of \(n\) sides, taken in order in one direction, are
\[
x,y;\ x',y';\ \ldotp\,\ldotp\,\ldotp\ x^{(n-1)},y^{(n-1)},
\]
the area of the polygon
\[
=\tfrac12\{x(y'-y^{(n-1)})+x'(y''-y)+x''(y'''-y')+\ldotp\,\ldotp\,\ldotp+x^{(n-1)}(y-y^{(n-2)})\},
\]
on which he himself may perhaps give us a fuller memoir on another occasion''.
\par
The announcement of a fuller memoir makes it likely that \textsc{Gauss} already had in mind at that time the generalization to arbitrary polygons, whose boundaries may accordingly cross themselves, as he hints in the letter to \textsc{Olbers} of 30 October 1825 (W. VIII, p.~398)\begingroup\GPbothways{en-160}\footnote{In the letter to \textsc{Olbers} of 30 October 1825, \textsc{Gauss} remarks that he had ``only recently come across a memoir by \textsc{Meister} in the first volume of the Novi Commentarii Gotting., in which the matter is viewed in almost exactly the same way and worked out very nicely''; he means the memoir by A. L. F. \textsc{Meister}, \textit{Generalia de genesi figurarum planarum et inde pendentibus earum affectionibus}, Novi Commentarii acad. Gotting., vol. I for the years 1769/70, 1771, p.~144.}\endgroup. In a memoir published from his posthumous papers in 1866, \textsc{Jacobi} gave a rule for finding the area\begingroup\GPbothways{en-161}\footnote{C. G. J. \textsc{Jacobi}, \textit{Regel zur Bestimmung des Inhalts der Sternpolygone}, Journal für die r. u. a. Mathematik, vol. 65, 1866, p.~173, Werke VII, p.~40; cf. also W. \textsc{Veltmann}, \textit{Berechnung des Inhalts eines Vielecks aus den Coordinaten der Eckpunkte}, Zeitschrift für Mathematik und Physik, vol. 32, 1887, p.~339. According to L. \textsc{Königsberger}, \textit{C. G. J. Jacobi}, Leipzig 1904, p.~155, \textsc{Jacobi} found his rule in the summer of 1833.}\endgroup.
\par
\textsc{Möbius} came to the same idea as \textsc{Gauss} in assigning signs to areas and volumes, first in the \textit{Barycentrische Calcul} (1827)\begingroup\GPbothways{en-162}\footnote{A. F. \textsc{Möbius}, \textit{Der barycentrische Calcul}, Leipzig 1827, chap. II, \S\S~17 and 18; Werke I, pp.~39–41.}\endgroup, then in the memoir \textit{on the volume of polyhedra} (1865)\begingroup\GPbothways{en-163}\footnote{A. F. \textsc{Möbius}, \textit{Über die Bestimmung des Inhaltes eines Polyeders}, Leipziger Berichte, vol. 17, 1865, p.~31, Werke II, pp.~485–491.}\endgroup. Mathematicians of the twentieth century may take these things for granted, but 
\Xleaf{en}{orig}{407a}{IV 76a}\ArithmeticHead{76}{L}{STÄCKEL, GAUSS AS A GEOMETER.}\setcounter{footnote}{0}\nobreak{}\textsc{Baltzer}, steeped in recollections of \textsc{Gauss}'s day, rightly stressed that when the \textit{Barycentrische Calcul} appeared, determining the sign of a segment by the positive direction fixed in advance for a straight line, of a triangle's area by the positive sense fixed in advance for its plane, and of a tetrahedron's volume by a sense of screw motion fixed in advance had seemed ``new and almost disconcerting''\begingroup\GPbothways{en-164}\footnote{R. \textsc{Baltzer}, \textit{Vorrede über Möbius}, \textsc{Möbius}'s Werke I, p. VIII.}\endgroup.
\par
\textsc{Gauss} also solved a problem posed by \textsc{Möbius}\begingroup\GPbothways{en-165}\footnote{A. F. \textsc{Möbius}, \textit{Beobachtungen auf der Sternwarte zu Leipzig usw.}, Leipzig 1823, p.~57; Werke I, p.~394.}\endgroup: given the areas of the five triangles formed by the segments joining the five vertices of a pentagon, find the area of the pentagon (W. IV, p.~406).
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{407b}{IV 76b}\ArithmeticHead{76}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{2}
\begin{center}
\Xplace{en-IV-s25}\textbf{25.}\par\smallskip
\textls[100]{The Circle and the Sphere.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss}'s \textit{diary} opens with the entry for 30 March 1796: ``Principles on which the division of the circle rests, and its geometric divisibility into seventeen parts, etc.'' According to the letter to \textsc{Gerling} of 6 January 1819, he made the discovery on the morning of 29 March 1796 (W. X\textsubscript{1}, p.~125). ``It was this discovery above all that gave his life a definite direction, for from that day on he was firmly resolved to devote his life to mathematics alone'' (\textsc{Sartorius}, p.~16). The construction of the regular seventeen-gon is geometrically possible, in the sense that it can be carried out with straightedge and compass alone; but in all the different constructions the proof rests on the algebraic basis of the cyclotomic equation\begingroup\GPbothways{en-166}\footnote{Cf. R. \textsc{Goldenring}, \textit{Die elementargeometrischen Konstruktionen des regelmässigen Siebzehnecks}, dissertation, Jena 1915. The earliest construction is \textsc{Pfleiderer}'s, not yet mentioned there and not published until 1917 (Werke X\textsubscript{1}, p.~120).}\endgroup. On 19 December 1825 \textsc{Gauss} published a construction by \textsc{Erchinger} in the Göttinger Anzeigen. \textsc{Erchinger}, he said, had given a purely geometric justification for this construction, ``taking exemplary, painstaking care to avoid anything that is not purely elementary'' (W. II, p.~187). This justification has unfortunately been lost to us, since \textsc{Erchinger}'s memoir was not printed\begingroup\GPbothways{en-167}\footnote{\textsc{Gauss} had received \textsc{Erchinger}'s memoir on 1 September 1825 from an acquaintance from Braunschweig, the jurist E. \textsc{Schrader} in Tübingen. According to this account, \textsc{Erchinger}, who is otherwise quite unknown, was a self-taught mathematician who had lived in Tübingen since about 1813. He had contributed to \textsc{Schrader}'s memoir, \textit{Commentatio de summatione seriei}
\[
\frac{a}{b(b+d)}+\frac{a}{(b+2d)(b+3d)}+\frac{a}{(b+4d)(b+5d)}+\cdotp\,\cdotp\,\cdotp,
\]
Weimar 1818, which had received a prize from the Copenhagen Society of Sciences. According to \textsc{Schrader}'s letter to \textsc{Gauss} of 20 April 1831, \textsc{Erchinger} had died in the meantime (letters in the \textsc{Gauss} Archive). Cf. also \textsc{Klügel}'s \textit{Mathematisches Wörterbuch}, part IV, Leipzig 1823, p.~652 (article Summierung der Reihen).}\endgroup.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{408}{IV 77}\ArithmeticHead{77}{R}{ELEMENTARY AND ANALYTIC GEOMETRY.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Supplement VI to \textsc{Carnot}'s \textit{Geometrie der Stellung} (part 2, p.~371, W. IV, p.~399) gives an analytic solution to the problem of drawing a circle tangent to three circles whose sizes and positions are given, ``perhaps the simplest construction for the problem of Apollonius'', as \textsc{Simon} says\begingroup\GPbothways{en-168}\footnote{M. \textsc{Simon}, \textit{Über die Entwicklung der Elementargeometrie im XIX. Jahrhundert}, supplementary vol. I of the Jahresbericht der Deutschen Mathematiker-Vereinigung, Leipzig 1906, p.~98; here (pp.~97–105) one finds a survey of the extensive literature on the tangency problem of Apollonius.}\endgroup; it too owes its existence to the use of complex quantities.
\par
Around 1840, \textsc{Gauss} generalized the concept of harmonic pairs of points on a straight line by treating the four abscissas as complex quantities represented by points in a plane (W. VIII, pp.~336–337). Here is a fruitful principle of transfer, which \textsc{Möbius} developed further, once again arriving at the same idea as \textsc{Gauss}\begingroup\GPbothways{en-169}\footnote{A. F. \textsc{Möbius}, \textit{Über eine Methode, um von Relationen, welche der Longimetrie angehören, zu den entsprechenden Sätzen der Planimetrie zu gelangen}, Leipziger Berichte, vol. 4, 1852, p.~41, Werke II, p.~189.}\endgroup. Later \textsc{Möbius} went on to the general cross ratio and arrived at his theory of circular transformations, in which two planes are related by a bilinear equation in the complex quantities that specify position\begingroup\GPbothways{en-170}\footnote{A. F. \textsc{Möbius}, \textit{Über eine neue Verwandtschaft zwischen ebenen Figuren}, Leipziger Berichte, vol. 5, 1853, p.~14, Werke II, p.~205; later \textsc{Möbius} put the theory of circular transformations on a purely geometric footing: \textit{Die Theorie der Kreisverwandtschaft in rein geometrischer Darstellung}, Leipziger Abhandlungen, vol. 4, 1855, p.~529; Werke II, p.~243.}\endgroup.
\par
Very early on, \textsc{Gauss} also assigned complex quantities to points on the surface of a sphere, presumably by stereographic projection, as the remark already quoted on the elliptic integral of the first kind from 1800 shows (W. X\textsubscript{1}, p.~546). In a later \Xleaf{en}{orig}{409a}{IV 78a}\ArithmeticHead{78}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}note written before 1819, he examined more closely the relation that stereographic projection establishes between the plane and the sphere and recognized that the ``rotations of the sphere's surface into itself'' can be represented by certain linear fractional substitutions of the complex quantity that specifies position (W. VIII, pp.~354–356); we know how important these substitutions later became\begingroup\GPbothways{en-171}\footnote{For \textsc{Riemann}'s use of the sphere to represent complex quantities, cf. C. \textsc{Neumann}, \textit{Vorlesungen über Riemanns Theorie der Abelschen Integrale}, Leipzig 1865, and for the linear substitutions, F. \textsc{Klein}, \textit{Vorlesungen über das Ikosaeder}, Leipzig 1884, first section, chapter II.}\endgroup.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{409b}{IV 78b}\ArithmeticHead{78}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{en-IV-s26}\textbf{26.}\par\smallskip
\textls[100]{Conic sections and surfaces of the second order.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}As an astronomer, \textsc{Gauss} was led time and again to the theory of conic sections. He pursued it with particular zeal in the spring of 1843. In his letter to \textsc{Schumacher} of 12 May 1843 he relates that, ``at first through chance circumstances'', he had been drawn into some mathematical speculations over the past four to six weeks, ``in which new prospects kept leading me off in other directions, and I achieved much, missed much. . . . For the most part those speculations concerned not so much new things as putting methods of my own to work: most recently, among other things, several matters relating to conic sections. More than once this reminded me how, half a century ago, when I first read \textsc{Newton}'s \textit{Principia}\begingroup\GPbothways{en-172}\footnote{\textsc{Gauss} acquired his copy of the \textit{Principia} in 1794.}\endgroup, I found several things unsatisfactory, especially his theorems on conic sections, splendid in themselves. But I always read with the feeling that what I was learning did not make me \textls[100]{master} of the subject; what especially tormented me was the \textls[100]{straight line} with whose help a conic section can be described\begingroup\GPbothways{en-173}\footnote{This is the construction of a conic section by means of two angles that can turn about their vertices: one pair of arms meets on a straight line, while the point where the other pair meets traces out the conic section; I. \textsc{Newton}, \textit{Philosophiae naturalis principia mathematica}, London 1687, Book I, section 5, Lemma 21. Cf. also C. \textsc{Maclaurin}, \textit{Geometria organica, sive descriptio linearum curvarum universalis}, London 1720, first section.}\endgroup. . . . After all, one is not \textls[100]{master} of the subject until one can answer all the other questions about this magic straight line; in particular one wants to know what relations this straight \Xleaf{en}{orig}{410}{IV 79}\ArithmeticHead{79}{R}{ELEMENTARY AND ANALYTIC GEOMETRY.}\setcounter{footnote}{0}\nobreak{}line bears to the elements of the conic section, and whether one can readily deduce those elements themselves from the position of that straight line and the [given points of the conic section]. I can now do several things of this sort quite neatly, but I do not know whether I can carry the whole thing through myself, since other business forces me to break off'' (W. VIII, p.~295).
\par
What \textsc{Gauss} wrote down at the time about his speculations is printed from his posthumous papers in W. VIII, pp.~341–344. His own distinctive method was once again the use of complex quantities; he had already begun to treat conic sections this way around 1831 (W. VIII, pp.~339–340).
\par
\textsc{Gauss} did not take up the work again after breaking it off, not for lack of time, but because a book happened to fall into his hands in which, as he writes to \textsc{Schumacher} on 15 May 1843, ``the quintessence of the theory of conic sections is put in a nutshell''. It was \textsc{Möbius}'s \textit{Barycentrische Calcul}, which had already appeared in 1827, a book that, when he received it from the author in 1828, he had ``without expecting much of it, set aside at first and later forgotten completely'', but that, as he now found ``with great pleasure'', ``leads by the easiest route to the solution of all the problems in the field'' (W. VIII, p.~297)\begingroup\GPbothways{en-174}\footnote{Cf. also the letter to \textsc{Schumacher} of 19 May 1843, Br. G.-\textsc{Sch.} IV, p.~151.}\endgroup.
\par
That \textsc{Gauss} immersed himself in \textsc{Möbius}'s book can also be seen from the notes printed from his posthumous papers on the \textit{pentagramma mirificum} (fragment [11], W. VIII, pp.~109–111) and on the calculus of resultants (W. VIII, p.~298).
\par
If \textsc{Gauss} saw in the \textit{Barycentrische Calcul} the quintessence of the theory of conic sections, we may infer that the investigations of \textsc{Poncelet}, \textsc{Steiner}, and \textsc{Plücker} had remained unfamiliar to him. To characterize his position on the newer geometry, then, it is not enough to say that he preferred analytic methods; one must add that he never developed an affinity for the conceptions peculiar to projective geometry.
\par
The extracts that \textsc{Gauss} made from two notes \Xleaf{en}{orig}{411}{IV 80}\ArithmeticHead{80}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}by \textsc{Cauchy} in the Paris Comptes rendus of 24 April 1843 likewise date from that year. Some are on a writing tablet that \textsc{Gauss} received as a gift from \textsc{Schumacher} in April 1840 (Br. G.-\textsc{Sch.} III, p.~369) and that is now in the hands of his grandson, Mr. C. \textsc{Gauss} in Hamelin; the others are in Notebook 19, Be, pp.~254–257. The note on circular sections on p.~253 of the same notebook is also connected with them. These extracts deserve all the more attention because the notes among the posthumous papers on memoirs \textsc{Gauss} had read date exclusively from his student days in Göttingen (1795–1798); at least, no notes of this kind survive from his later years, and they are absent from the notebooks too, except in the one case just mentioned. \textsc{Gauss}, then, must have found something special in \textsc{Cauchy}'s theorems, perhaps points of contact with his own investigations.
\par
In the first note\begingroup\GPbothways{en-175}\footnote{A. L. \textsc{Cauchy}, \textit{Mémoire sur la synthèse algébrique}, Comptes rendus, vol. 16, Paris 1843, p.~867, Oeuvres, 1st series, vol. 7, Paris 1892, p.~382.}\endgroup{}, \textsc{Cauchy} considers a polynomial in the rectangular coordinates of a point in the plane and shows that one can give its values a simple geometric meaning; this is then applied to conic sections.
\par
The second note\begingroup\GPbothways{en-176}\footnote{A. L. \textsc{Cauchy}, \textit{Notes annexées au Rapport sur le Mémoire de M. Amyot}, Comptes rendus, ibid., p.~885, Oeuvres, ibid., p.~377.}\endgroup{} contains an analytic solution of \textsc{Amyot}'s problem of representing a surface of the second order as the locus of the points for which the product of the distances from two fixed planes stands in a given ratio to the square of the distance from a fixed point\begingroup\GPbothways{en-177}\footnote{A detailed report by \textsc{Cauchy} on \textsc{Amyot}'s memoir submitted to the Paris Academy, \textit{Nouvelle méthode de génération et de discussion des surfaces du second ordre}, appears in Comptes rendus, ibid., p.~783, Oeuvres, ibid., p.~325; \textsc{Amyot}'s memoir is printed in \textsc{Liouville}'s Journal, 2nd series, vol. 8, 1843, p.~163.}\endgroup. \textsc{Cauchy} shows that, apart from extracting certain square roots, the problem leads to a cubic equation that agrees with the familiar equation for the reciprocal squares of the principal axes, a result easily confirmed by using the circular sections.
\par
On the cubic equation \textsc{Gauss} remarks: ``This result is exactly the same as my own, published 24 years ago, which is also on a \Xleaf{en}{orig}{412a}{IV 81a}\ArithmeticHead{81}{R}{ELEMENTARY AND ANALYTIC GEOMETRY.}\setcounter{footnote}{0}\nobreak{}separate sheet'', and adds the interchange of letters that turns \textsc{Cauchy}'s equation into his own. The memoir he is referring to is the \textit{Determinatio attractionis, quam . . . exerceret planeta . . .}, which appeared in 1818; specifically, he means formula [3] (W. III, p.~341). The separate sheet is p. 114 of Notebook 19, Be; it contains the cubic equation for the reciprocal squares of the principal axes in exactly the notation \textsc{Gauss} gives. This is consistent with a note on p.~103 of the notebook that bears the date 20 February 1817. In a different notation the cubic equation occurs on p.~166 of the same notebook; this note dates from about 1831 and is printed in W. II, p.~307. For the historical record, the cubic equation had already been given by \textsc{Hachette} and \textsc{Petit}\begingroup\GPbothways{en-178}\footnote{\textsc{Hachette} and \textsc{Petit}, \textit{De l’équation qui a pour racines les carrés des demiaxes principaux d’une surface du second ordre}, Correspondance sur l’école polytechnique, vol. 2, 1812, pp.~324, 327.}\endgroup{} in 1812, and \textsc{Cauchy} had derived it in 1826\begingroup\GPbothways{en-179}\footnote{A. L. \textsc{Cauchy}, \textit{Leçons sur les applications du calcul infinitésimal à la géométrie}, vol. I, Paris 1826, p.~240; Oeuvres, 2nd series, vol. 5, p.~250.}\endgroup.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{412b}{IV 81b}\ArithmeticHead{81}{R}{ELEMENTARY AND ANALYTIC GEOMETRY.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{2}
\begin{center}
\Xplace{en-IV-s27}\textbf{27.}\par\smallskip
\textls[100]{Spherical Trigonometry.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{De Gua}\begingroup\GPbothways{en-180}\footnote{J. P. \textsc{de Gua}, \textit{Trigonométrie sphérique}, Mém. de l’Acad., for 1783, Paris 1786, p.~291.}\endgroup{} and \textsc{Lagrange}\begingroup\GPbothways{en-181}\footnote{J. L. \textsc{Lagrange}, \textit{Solution de quelques problèmes relatifs aux triangles sphériques}, Journal de l’école polytechnique, issue 6, 1798, p.~279, Oeuvres, vol. 7, p.~329.}\endgroup{} had shown that the cosine formula suffices to develop all of spherical trigonometry; their derivations, however, apply only to arcs no greater than \(90^0\). In \textit{Supplement} VII (1810) to \textsc{Carnot}'s \textit{Geometrie der Stellung} (part 2, p.~373, W. IV, p.~401), \textsc{Gauss} filled this gap by admitting arcs up to \(180^0\), as actually occur in practice\begingroup\GPbothways{en-182}\footnote{\textsc{Klügel} had already made this extension for right triangles in \textit{Analytische Trigonometrie}, Braunschweig 1770.}\endgroup. But in art. 54 of the \textit{Theoria motus corporum coelestium}, which had appeared in 1809, he had already pointed to the most general conception of a spherical triangle, in which neither the sides nor the angles are subject to any restrictions. The fuller account he envisaged, however, was never published 
\Xleaf{en}{orig}{413}{IV 82}\ArithmeticHead{82}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}, nor has anything on the subject been found in his posthumous papers. Later \textsc{Möbius}, following in \textsc{Gauss}'s footsteps here too, carried out the investigation for arcs and angles extending up to \(360^0\)\begingroup\GPbothways{en-183}\footnote{A. F. \textsc{Möbius}, \textit{Über eine neue Behandlungsweise der analytischen Sphärik}, Abhandlungen bei Begründung der Königl. Sächs. Gesellschaft der Wissenschaften, edited by the \textsc{Jablonowski} Society of Sciences, Leipzig 1846, p.~45, Werke II, p.~1.}\endgroup, but it was not until \textsc{Study} (1893) that full generality was reached\begingroup\GPbothways{en-184}\footnote{E. \textsc{Study}, \textit{Sphärische Trigonometrie, orthogonale Substitutionen und elliptische Funktionen}, Leipziger Abhandlungen, vol. 21, 1893.}\endgroup.
\par
The four fundamental formulas of spherical trigonometry read as follows in the form in which \textsc{Gauss} wrote them down for his own use and which he considered the most suitable (letter to \textsc{Schumacher} of 26 September 1844, Br. G.-Sch., IV, p.~310):
\[
\begin{gathered}
\cos a=\cos b\cos c+\sin b\sin c\cos A,\\
\sin a\sin B=\sin b\sin A,\\
\cos A\cos c=\operatorname{cotang}b\sin c-\operatorname{cotang}B\sin A,\\
\cos A=-\cos B\cos C+\sin B\sin C\cos a.
\end{gathered}
\]
\noindent 
Together with the corresponding differential formulas, also given by \textsc{Gauss}, they were included in the collection of auxiliary tables that \textsc{Warnstorff} published in 1845 as a new edition of the tables \textsc{Schumacher} had published in 1822\begingroup\GPbothways{en-185}\footnote{G. H. L. \textsc{Warnstorff}, \textit{Sammlung von Hülfstafeln}, Altona 1845, p.~132. The formulas are not expressly attributed to \textsc{Gauss} there, whereas his other contributions are, for example the tables for measuring heights barometrically; cf. W. IX, p.~456.}\endgroup. There one also finds a way to commit the third formula to memory that \textsc{Gauss}, as \textsc{Wittstein} reports\begingroup\GPbothways{en-186}\footnote{Th. \textsc{Wittstein}, \textit{Lehrbuch der Elementar-Mathematik}, vol. 2, part 2, Hannover 1862, p.~146: the passage in question is reprinted in W. X\textsubscript{1}, p.~457.}\endgroup, used to pass on to his listeners.
\par
In art. 54 of the \textit{Theoria motus} (1809), \textsc{Gauss} had given without proof four equations relating the six parts of a spherical triangle and described them as useful for solving such a triangle when a side and the adjacent angles are given. He seems to have found these equations by the roundabout route of considering how to reduce equations between the parts of a spherical triangle to equations between the parts of a plane triangle \Xleaf{en}{orig}{414}{IV 83}\ArithmeticHead{83}{R}{ELEMENTARY AND ANALYTIC GEOMETRY.}\setcounter{footnote}{0}\nobreak{}(W. IV, p.~404). Later, in the letter to \textsc{Gerling} of 18 February 1815, he gave a simple derivation (W. VIII, p.~289); it also gives the correct signs of the left-hand sides, which, as \textsc{Gauss} had already remarked in the \textit{Theoria motus}, must be determined separately when the parts are extended beyond \(180^0\).
\par
In his detailed review of the \textit{Theoria motus}, which he published in the \textit{Connaissance des temps pour l’an} 1812, Paris, July 1810, \textsc{Delambre} pointed out (p.~451) that he had already made those formulas public in 1807\begingroup\GPbothways{en-187}\footnote{\textit{Connaissance des temps pour l’an} 1809, Paris April 1807, p.~445. \textsc{Delambre}, too, gave the formulas without proof. The first proof was given by K. B. \textsc{Mollweide}, who found the formulas independently, \textit{Zusätze zur ebenen und sphärischen Trigonometrie}, Monatliche Correspondenz, vol. 18, 1808, p.~394.}\endgroup. He adds: ``When I found these formulas, I looked for applications of them that could be of real use; seeing none, I gave them simply as curiosities'', and repeats three times that he prefers \textsc{Napier}'s analogies (pp.~364, 370, 385). More than a hundred years of experience has shown that ``\textsc{Delambre}'s equations'' really are useful in solving spherical triangles\begingroup\GPbothways{en-188}\footnote{Cf. E. \textsc{Hammer}, \textit{Lehr- und Handbuch der ebenen und sphärischen Trigonometrie}, 4th ed., Stuttgart 1916, pp.~479, 481.}\endgroup; in particular, they are used in geodesy to calculate \textsc{Soldner}'s (rectangular spherical) coordinates\begingroup\GPbothways{en-189}\footnote{Cf. W. \textsc{Jordan}, \textit{Handbuch der Vermessungskunde}, vol. III, 4th ed., Stuttgart 1896, p.~259.}\endgroup.
\par
For \textsc{Legendre}'s theorem on reducing a small spherical triangle to a plane triangle with sides of the same lengths, see the fifth section of this paper (No. 30). Here we need only mention the neat solution to the problem of finding the locus of the apex of a spherical triangle with a given base and a given area, which \textsc{Gauss} worked out in his letter to \textsc{Schumacher} of 6 January 1842 (W. VIII, p.~293). It belongs to the period of his ``late flowering in geometry'', from which most of the investigations discussed in this section date.
\begin{center}\rule{0.24\textwidth}{0.3pt}\end{center}
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{415}{IV 84}\ArithmeticHead{84}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{en-IV-h8}\textls[100]{Section V.}\par\smallskip
\textbf{The general theory of curved surfaces.}\par\medskip
\Xplace{en-IV-s28}\textbf{28.}\par\smallskip
\textls[100]{Development of the fundamental ideas up to the year 1816.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Much as the infinitesimal calculus grew out of the needs of mechanics in the 17th century, so in the 19th century the general theory of curved surfaces owed its origin to geodesy. In both cases a new, viable branch of pure mathematics broke away from applied mathematics, took on a life of its own, and grew into an extensive, richly organized body of theoretical inquiry.
\par
The question of the shape and size of the earth had closely engaged astronomers, physicists, and mathematicians during the 18th century; indeed, the great arc measurements in Lapland (1736–1737) and Peru (1735–1741) had caught the attention of all educated people. So far the matter had been purely scientific, but geodesy soon took on practical importance as well. The introduction of the metric system prompted the arc measurement by \textsc{Méchain} and \textsc{Delambre} between Dunkirk and Barcelona (1792–1798). Then came the demands of the military command and the tax administration, which made it necessary to triangulate the states systematically. The development and refinement of the mathematical tools went hand in hand with the expansion of geodetic measurement.
\par
In 1816 \textsc{Schumacher}, who had directed the Altona observatory since 1815, had been commissioned by King Frederick VI of Denmark to carry out arc measurements along the meridian from Skagen to Lauenburg and along the parallel from Copenhagen to the west coast of Jutland, as a basis for a later triangulation. When \textsc{Schumacher} at once asked \textsc{Gauss} whether it might be possible to extend the meridian arc through the Kingdom of Hanover and so link it to the triangles of the Prussian \Xleaf{en}{orig}{416}{IV 85}\ArithmeticHead{85}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{}General Staff, the latter replied on 5 July 1816 in a tone unusually warm for him:
\par
``First of all, my heartfelt congratulations on the splendid, grand undertaking you announce to me in your last letter. This arc measurement in the royal Danish dominions will in itself give us some fine insights into the shape of the earth. I have no doubt at all, though, that it will be possible in the future to extend your measurements southward through the Kingdom of Hanover.\ .\ .\ .\quad As for how to handle the measured triangles in the calculations, I have devised a method, but it would take far too long to explain in a letter. Later .\ .\ . I shall discuss it with you at length: indeed, I offer to take on the calculation of the principal triangles myself'' (W. IX, p.~345).
\par
That \textsc{Gauss} took pleasure in geodetic measurements and calculations can be traced back to his early years. For example, in August and September 1803 he took part in observing the gunpowder signals that von \textsc{Zach} set off on the Brocken, and at about the same time he supplied calculations for the trigonometric survey of Westphalia undertaken by the Prussian Major General von \textsc{Lecoq}\begingroup\GPbothways{en-190}\footnote{Further details can be found in A. \textsc{Galle}'s paper on \textsc{Gauss}'s geodetic work, Werke XI\textsubscript{2}, essay 3.}\endgroup.
\par
While visiting von \textsc{Zach} at the Seeberg observatory near Gotha in September 1812, \textsc{Gauss} found (T. No. 142) his solution to the problem of determining the attraction of an elliptic spheroid; he published it in 1813 (W. V, p.~1). In his own notice he says that he set out the solution in such detail to make it ``intelligible even to less experienced readers, to whom these investigations, of such interest for the shape of the earth, had until then been entirely inaccessible'' (W V, p.~217).
\par
The letter to \textsc{Schumacher} of 5 July 1816 quoted earlier already shows that \textsc{Gauss} was working on the theory of the shortest lines on the elliptic spheroid between 1812 and 1816. Further evidence comes from the letters to \textsc{Olbers} of 13 January 1821 (W. IX, p.~367) and to \textsc{Bessel} of 11 March 1821 and 15 November 1822 (Br. G.-\textsc{Bessel}, pp.~380 and 410), in which he remarks that he had worked out his theory for treating measurements \Xleaf{en}{orig}{417}{IV 86}\ArithmeticHead{86}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}on the surface of the earth a considerable time before; his hints make it clear that he meant the procedure set out in arts. 11 and 16 of the \textit{Untersuchungen über Gegenstände der höheren Geodäsie} (W. IV, pp.~274 and 286). He also says in his own notice, dated 28 September 1846, of the second memoir on subjects in higher geodesy: ``The author, who had carried out all these investigations for his own use more than thirty years ago and had simply found no occasion to publish them until now .\ .\ .'' (W. IV, p.~353).
\par
But \textsc{Gauss} already had more than that. To begin with, he knew the generalization, mentioned in the letter to \textsc{Schumacher} of 21 November 1825 (W. VIII, p.~401), of \textsc{Legendre}'s theorem on reducing a small spherical triangle to a plane triangle with sides of the same lengths. Moreover, \S~10 of the \textit{Theoria attractionis corporum sphaeroidicorum ellipticorum} (1813) already refers to the theory of mapping curved surfaces (W. V, p.~14). In the spring of 1816, \textsc{Gauss} had proposed the following prize problem for the new ``Zeitschrift für Astronomie und verwandte Wissenschaften'', founded by von \textsc{Lindenau} and \textsc{Bohnenberger}: to map two curved surfaces onto one another while preserving similarity in the smallest parts\begingroup\GPbothways{en-191}\footnote{This is what the letters from von \textsc{Lindenau} to \textsc{Gauss} of 18 and 28 June 1816 refer to (letters in the \textsc{Gauss} Archive); the letters from \textsc{Gauss} to von \textsc{Lindenau} appear to have been destroyed; cf. Br. G.-\textsc{Bolyai}, p.~156 (letter from \textsc{Sartorius} von \textsc{Waltershausen} to W. \textsc{Bolyai} of 12 August 1856).}\endgroup. The letter to \textsc{Schumacher} of 5 July 1816 (W. VIII, p.~370) proves that he had the solution; he also set it down in a note written at the same time (W. VIII, p.~371). Immediately afterward comes (Notebook 16 Bb, p.~71) the ``beautiful theorem'' that corresponding pieces of surfaces related by bending, when mapped onto the celestial sphere by means of parallel normals, yield pieces of equal area on the sphere (W. VIII, p.~372). This amounts to the preservation of the total curvature of a piece of surface under bending. The concept of the measure of curvature, though not the name, can also be traced back to the period between 1813 and 1816, for a note from that time states that in this mapping onto the sphere of radius one the ratio of the image of a surface element to the element itself is equal to the product of the principal curvatures (W. VIII, p.~367).
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{418}{IV 87}\ArithmeticHead{87}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}To sum up and fill in a few points, we can set out the results in the general theory of curved surfaces that \textsc{Gauss} had reached by 1816 roughly as follows:
\par
1. Viewing the Cartesian coordinates of a point on a curved surface as functions of two auxiliary quantities (\textit{Theoria attractionis}, \S~10, W. V, p.~14); mapping curved surfaces (ibid.); mapping onto the sphere of radius one by means of parallel normals (W. VIII, p.~367)\begingroup\GPbothways{en-192}\footnote{The correspondence between directions in space and points on the unit sphere already appears in Scheda Ac, Varia, begun in November 1799, p.~3.}\endgroup; conformal mapping of two curved surfaces onto one another (W. VIII, p.~370).
\par
2. Development or bending of curved surfaces as a special case of mapping; the concept of the total curvature of a piece of surface, the concept of the measure of curvature assigned to a point of the surface, and the preservation of the measure of curvature under bending (W. VIII, pp.~376, 372).
\par
3. The chief properties of the shortest lines on curved surfaces, a closer study in the case of the elliptic spheroid (W. IX, pp.~72–77), and the generalization of \textsc{Legendre}'s theorem to arbitrary surfaces (W. VIII, p.~401).
\par
We can see that the foundations for the edifice of the \textit{Disquisitiones generales} had already been laid between 1812 and 1816. But this achievement appears in its true light only when we recall the full range of \textsc{Gauss}'s work during those years.
\par
In pure mathematics, the year 1812 had begun with the publication of the first part of the investigations on the hypergeometric series (W. III, p.~123). In December 1815 and in January 1816, the two new proofs of the fundamental theorem of algebra were presented to the Göttingen Society (W. III, pp.~31 and 57). In number theory there is the memoir on quadratic residues presented in February 1817, which contains the fifth and sixth proofs of the law of reciprocity (W. II, p.~47); the theory of biquadratic residues also advanced at this time, as the letters to \textsc{Bessel} of 23 December 1816 (W. X\textsubscript{1}, p.~76) and to \textsc{Dirichlet} of 30 May 1828 (W. II, p.~516) show. In geometry, we have already mentioned the investigations on the theory of surfaces. To these we can add two \Xleaf{en}{orig}{419a}{IV 88a}\ArithmeticHead{88}{L}{STÄCKEL, GAUSS AS GEOMETER.}\nobreak{}reviews from 1816 of attempts to prove the parallel axiom (W. IV, p.~363, VIII, p.~170). As we have seen, \textsc{Gauss} knew more here than he thought it wise to say in public; it was just then that he had worked his way through to non-Euclidean trigonometry (W. VIII, p.~176).
\par
The memoir on mechanical quadrature of 16 September 1814 marks the transition to applied mathematics (W. III, p.~163). His work of 18 March 1813, in which he determined the attraction of homogeneous elliptic spheroids, belongs to applied mathematics proper (W. V, p.~1). Following the observations of the comet of 1813, he supplemented the \textit{Theoria motus} to cover parabolic orbits; he presented the memoir on the subject on 10 September 1813 (W. VI, p.~25). There are also many astronomical calculations and observations to mention, most of them published in the Göttinger Anzeigen (W. VI, pp.~354–392). But the investigations to which \textsc{Gauss} probably devoted most of his time and energy from 1810 to 1818, on the perturbations of Pallas, remained unfinished; it was not until 1906 that \textsc{Brendel} published the fragments (W. VII, pp.~439–600).
\par
``At that time,'' writes \textsc{Sartorius von Waltershausen} (p.~50), ``no exertion of mind or body seemed too great to him to carry through a series of works destined to reform the science of the 19th century and lay foundations for it whose solidity only generations to come would recognize and appreciate''.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{419b}{IV 88b}\ArithmeticHead{88}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\begin{center}
\Xplace{en-IV-s29}\textbf{29.}\par\smallskip
\textls[100]{The Copenhagen prize essay} (1822).
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}For all the keen interest \textsc{Gauss} took in arc measurements, and for all the warmth with which he welcomed the news of \textsc{Schumacher}'s undertaking, he still spoke cautiously about the proposal to extend the meridian through Hanover. ``At present,'' he writes on 5 July 1816, ``I cannot yet put forward such a request in Hanover, since astronomy itself still needs so much support: but I am convinced that before long our government, which is also glad to support the sciences, will follow the glorious example of your excellent king'' (W. IX, p.~345). In fact, at this time construction of the new Göttingen observatory, which had long \Xleaf{en}{orig}{420}{IV 89}\ArithmeticHead{89}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{}dragged on, was nearing completion, and in April and May 1816 \textsc{Gauss} had been in Munich to negotiate with \textsc{Reichenbach} and \textsc{Steinheil} about the measuring instruments still to be acquired. In the fall of that year he then moved into the quarters he was to occupy for nearly 40 years.
\par
Drawing on the official records, \textsc{Gaede} has shown how \textsc{Schumacher}, ``experienced in the ways of the world and skilled in business'' (Br. G.-Sch. I, p.~190), overcame in years of negotiations the difficulties that stood in the way of his friend, who had little inclination or aptitude for ``petitioning'' (Br. G.-Sch. I, p.~142), until his friend was finally commissioned to carry out the arc measurement by a cabinet order of 9 May 1820 from George IV, King of England and Hanover\begingroup\GPbothways{en-193}\footnote{Cf. \textsc{Gaede}, \textit{Beiträge zur Kenntnis von Gauss’ praktisch-geodätischen Arbeiten}, Zeitschrift für Vermessungswesen, vol. 14, 1885; also published separately, Karlsruhe 1885.}\endgroup. The field measurements took five years of work, 1821 to 1825, and in the spring of 1827 they were followed by the astronomical determination of the difference in latitude between the observatories at Göttingen and Altona. A cabinet order of 25 March 1828 then called for the triangulation of the entire Kingdom of Hanover, and on 14 April the ministry put \textsc{Gauss} in charge. Although he no longer took part in the field surveys, the measurements left him with a great deal of dreary calculation that was not finished until 1848. Time and again \textsc{Gauss} complained of how much this held back his scientific investigations. ``One thing is certain: if my circumstances stay as they are, I shall take most of my earlier theoretical work with me to the grave; some of it is further from completion, some less so, and it is of a kind that cannot be brought to completion at will. For I simply cannot and will not put out anything unfinished'' (letter to \textsc{Bessel} of 15 November 1822, Br. G.-\textsc{Bessel} p.~410). Only someone who can put themselves in such a situation and frame of mind will understand how it came about that \textsc{Gauss} worked out and made known only part of his extensive investigations into the general theory of curved surfaces.
\par
It was again thanks to \textsc{Schumacher} that \textsc{Gauss} began to publish 
\Xleaf{en}{orig}{421}{IV 90}\ArithmeticHead{90}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}his discoveries. As already mentioned, \textsc{Gauss} had written in his letter of 5 July 1816 about a prize problem he had proposed for the new astronomical journal but that had not been chosen. ``An interesting problem had occurred to me,'' he writes, ``namely: \textls[100]{in general}, to project (map) a given surface onto another (given) one so that the image is similar to the original in the smallest parts. One special case is when the first surface is a sphere and the second a plane. Here the stereographic and Mercator projections are particular solutions. But what we want is the \textls[100]{general} solution, which includes all particular solutions, for every kind of surface. \textsc{Monge} and \textsc{Poinsot} are said to have worked on this already in the Journal philomathique (as \textsc{Burckhardt} wrote to \textsc{Lindenau}), but since I do not know exactly where, I have not yet been able to look it up and so do not know whether those gentlemen's solutions quite match what I had in mind and cover the whole question'' (W. VIII, p.~370)\begingroup\GPbothways{en-194}\footnote{No passage concerning conformal mapping has been found either in the Bulletin de la société philomathique or in the other publications of \textsc{Monge} and \textsc{Poinsot}. Perhaps \textsc{Burckhardt} had in mind \textsc{Poisson}'s note \textit{Sur les surfaces élastiques}, which appears in the Bulletin for 1814, p.~47, and whose first part deals with flexible, inextensible surfaces. The note is an extract from a memoir that \textsc{Poisson} read on 1 August 1814 and that appeared in the second part of the Mémoires de l’Institut for 1812, Paris 1816, p.~167.}\endgroup.
\par
At the first opportunity, \textsc{Schumacher} arranged for the Copenhagen Society of Sciences to set the following prize problem in 1820 for 1821: ``to represent, in general, a given surface on another surface so that the image becomes similar to the original in the smallest parts''. When no memoir was submitted, the problem was set again for 1822. When \textsc{Schumacher} told \textsc{Gauss} of this on 4 June 1822 (Br. G.-Sch. I, p.~267), he replied on 10 June: ``I am sorry to learn only now that your prize problem has been set again .\ .\ . but as long as this year's practical surveying work is still going on, I cannot, of course, even think of undertaking a delicate piece of theoretical work'' (Br. G.-Sch. I, p.~270). On 25 November of that year he asked his friend when the prize essay had to be submitted (Br. G.-Sch. I, p.~293), and after his friend replied that it was due by the end of the year, \textsc{Gauss} sent him his essay on 11 December 1822 (Br. G.-Sch. I, p.~297). On 23 July 1823 \textsc{Gauss} was able to report \Xleaf{en}{orig}{422}{IV 91}\ArithmeticHead{91}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{}that he had received the prize (Br. G.-Sch. I, p.~317). Since the Copenhagen Society did not print the prizewinning essays, the memoir did not appear until 1825, in the third and last issue of the Astronomische Abhandlungen edited by \textsc{Schumacher} (W. IV, p.~189; cf. also Br. G.-Sch. II, pp.~5–7, 17, 22).
\par
The concept of mapping is at the center of \textsc{Gauss}'s theory of curved surfaces. ``You are quite right,'' \textsc{Gauss} writes to \textsc{Hansen} on 11 December 1825, ``that in all map projections similarity in the smallest parts is the \textls[100]{essential} condition, which may be set aside only in very special cases and to meet very special needs. It would probably be useful to give a name of their own to representations that satisfy that condition. Still, broadly speaking, this is only a subdivision of the general concept of representing one surface on another, which in fact means \textls[100]{nothing whatever beyond} the requirement that to each point on one there should correspond a point on the other according to some continuous \textls[100]{law}. It may take a little effort to rise to this general concept; but then one really does feel oneself on higher ground, where everything appears with greater clarity.\ .\ .\ .\quad It is easy to show that, however general this concept may be, every infinitely small part is invariably represented in true perspective (except at singular points or along singular lines), either with complete similarity, as in a perspective representation on a parallel picture plane, or with half similarity, with foreshortening in one direction'' (letter in the \textsc{Gauss} Archive).
\par
For mappings in which there is complete similarity, \textsc{Gauss} proposed the adjective \textls[100]{conformal} in 1843 (W. IV, p.~262); for the special case of mapping the terrestrial spheroid onto the plane, \textsc{Schubert} (1789) had already spoken of a conformal projection\begingroup\GPbothways{en-195}\footnote{F. Th. \textsc{Schubert}, \textit{De projectione sphaeroidis ellipticae geographica}, Nova acta acad. sc. Petrop., vol. 5 for 1787, St. Petersburg 1789, p.~130.}\endgroup. It was probably \textsc{Tissot} (1859) who first made known the theorem that an arbitrary continuous mapping, apart from singularities, is infinitesimally projective\begingroup\GPbothways{en-196}\footnote{A. \textsc{Tissot}, \textit{Sur les cartes géographiques}, C. R. vol. 49, Paris 1859, p.~673.}\endgroup.
\par
Conformal mapping has a prehistory. The Greeks 
\Xleaf{en}{orig}{423}{IV 92}\ArithmeticHead{92}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}already knew and used the stereographic projection of the sphere onto the plane, and \textsc{Gerhard Mercator} (1512–1594) had added the mapping that bears his name. \textsc{Lambert} (1772) had then arrived at the general concept of mappings of the sphere onto a plane that preserve similarity in the smallest parts and had given several new projections of this kind that are still used today in making geographic maps\begingroup\GPbothways{en-197}\footnote{J. H. \textsc{Lambert}, \textit{Anmerkungen und Zusätze zur Entwerfung der Land- und Himmelscharten}, published in the \textit{Beyträge zum Gebrauch der Mathematik}, part 3, Berlin 1772, pp.~195–199.}\endgroup.
\par
In his memoir \textsc{Lambert} also gave the formulas for the general conformal mapping of a sphere onto a plane, which he owed to \textsc{Lagrange}. Lagrange starts from the familiar expression for the square of the line element on the sphere
\begin{equation}ds^2=dp^2+\cos^2 p\mathbin{.}d\lambda^2,\tag*{(1)}\end{equation}
\noindent 
which he puts, by the substitution
\begin{equation}\mu=\log\operatorname{tang}(45^0+\tfrac12 p),\tag*{(2)}\end{equation}
\noindent 
into the form
\begin{equation}ds^2=\cos^2 p\,(d\lambda^2+d\mu^2).\tag*{(3)}\end{equation}
\noindent 
The requirement that the sphere be mapped conformally onto the \(xy\)-plane now leads to the equation
\begin{equation}dx^2+dy^2=\varphi(\lambda,\mu)(d\lambda^2+d\mu^2).\tag*{(4)}\end{equation}
\noindent 
The identity
\begin{equation}(A^2+B^2)(C^2+D^2)=(AD-BC)^2+(AC+BD)^2,\tag*{(5)}\end{equation}
\noindent 
which \textsc{Lagrange} often used in his investigations in number theory, shows that this equation is satisfied if we set
\begin{equation}dx=nd\lambda-md\mu,\quad dy=md\lambda+nd\mu;\tag*{(6)}\end{equation}
\noindent 
hence, as \textsc{d’Alembert}'s method of linear combinations\begingroup\GPbothways{en-198}\footnote{Cf. P. \textsc{Stäckel}, \textit{Beiträge zur Geschichte der Funktionentheorie im 18. Jahrhundert}, Bibliotheca mathem. (3), 2, 1901, pp.~113 and 119.}\endgroup{} shows, \(x+\sqrt{-1}\mathbin{.}y\) is a function of \(\lambda+\sqrt{-1}\mathbin{.}\mu\) and \Xleaf{en}{orig}{424}{IV 93}\ArithmeticHead{93}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{}at the same time \(x-\sqrt{-1}\mathbin{.}y\) is a function of \(\lambda-\sqrt{-1}\mathbin{.}\mu\). This finally gives \(x\) and \(y\) as functions of \(\lambda\) and \(\mu\) that satisfy equation (4).
\par
Soon afterward \textsc{Euler} treated the same subject in a memoir presented to the St. Petersburg Academy on 4 September 1775 and published in 1778\begingroup\GPbothways{en-199}\footnote{L. \textsc{Euler}, \textit{De repraesentatione superficiei sphaericae super plano}, Acta acad. sc. Petrop. vol. 1 for 1777; I, 1778, p.~107.}\endgroup. He avoids the device of invoking identity (5) and gets equations (6), or equations equivalent to them, directly from the requirement of similarity in the smallest parts. This also proves that equations (6) are not only sufficient, as in \textsc{Lagrange}'s treatment, but necessary as well. Moreover, while \textsc{Lambert} had made no use of \textsc{Lagrange}'s formulas, \textsc{Euler} succeeds in using them to derive particular solutions of the problem.
\par
A glance at the preceding formulas shows that \textsc{Lagrange} and \textsc{Euler}'s procedure carries over directly to the more general case in which the square of the line element of the curved surface to be mapped conformally onto the plane can be brought to the form
\begin{equation}ds^2=\psi(\lambda,\mu)(d\lambda^2+d\mu^2).\tag*{(7)}\end{equation}
\noindent 
For surfaces of revolution, where the meridians and parallels give
\begin{equation}ds^2=dp^2+G(p)d\lambda^2,\tag*{(8)}\end{equation}
\noindent 
this can be done at once by the substitution
\begin{equation}\mu=\int\frac{dp}{\sqrt{G(p)}}\mathpunct{\raisebox{.5ex}{.}}\tag*{(9)}\end{equation}
\noindent 
This is how \textsc{Lagrange} arrived in 1781 at the general formulas for mapping a surface of revolution conformally onto a plane; he made some fine applications of them\begingroup\GPbothways{en-200}\footnote{J. L. \textsc{Lagrange}, \textit{Sur la construction des cartes géographiques}, Nouv. Mém. de l’Acad., for 1779, Berlin 1781, pp.~161, 186; Oeuvres, vol. 4, p.~635.}\endgroup.
\par
The advance \textsc{Gauss} made in the prize essay of 1822 was to show how to put the square of the line element of an \textls[100]{arbitrary} (real) curved surface, given in the general \Xleaf{en}{orig}{425a}{IV 94a}\ArithmeticHead{94}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}form
\begin{equation}ds^2=E\,dp^2+2F\,dp\,dq+G\,dq^2,\tag*{(10)}\end{equation}
\noindent 
into the special form
\begin{equation}ds^2=\psi(\lambda,\mu)(d\lambda^2+d\mu^2).\tag*{(11)}\end{equation}
\noindent 
This is done by integrating the equation
\begin{equation}ds^2=0,\tag*{(12)}\end{equation}
\noindent 
or, what amounts to the same thing, by finding \textsc{Euler}'s integrating factors, likewise complex conjugate, for two complex conjugate linear differential forms whose product is \(ds^2\). But this also gives the \textls[100]{general} conformal mapping of the given curved surface onto the plane, so that there is no longer any need for \textsc{Lagrange}'s procedure at all. And whereas in \textsc{Lagrange}'s treatment imaginary quantities figured only as a formal device for integrating equations (6), the equation \(ds^2=0\) now reveals the true reason that functions of complex quantities appear.
\par
Anyone who takes the view set out here will not be able to agree with \textsc{Jacobi}'s judgment that ``there was little to add to \textsc{Lagrange}'s work''\begingroup\GPbothways{en-201}\footnote{C. G. \textsc{Jacobi}, \textit{Vorlesungen über Dynamik}, delivered in the winter semester of 1842/43, 2nd ed., Berlin 1884, p.~215; cf. also Br. G.-Sch., III, p.~173; the name withheld in the printed version is von \textsc{Littrow}.}\endgroup. \textsc{Jacobi} also took issue with \textsc{Gauss} for not mentioning that work; but \textsc{Gauss} did not go into the history of conformal mapping at all, just as \textsc{Euler} had refrained from giving any references.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{425b}{IV 94b}\ArithmeticHead{94}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\begin{center}
\Xplace{en-IV-s30}\textbf{30.}\par\smallskip
\textls[100]{Preliminary work for the General Investigations}\par
\textls[100]{on curved surfaces} (1822–1825).
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss} gave his Copenhagen prize essay a saying of \textsc{Newton}'s as its motto: From these the way is paved to greater things; these words conclude \textit{De quadratura curvarum}, the memoir published in 1704 as an appendix to the Opticks, in which \textsc{Newton} made known earlier investigations that had led him to the calculus of fluxions\begingroup\GPbothways{en-202}\footnote{\textsc{J. Newton}, \textit{Opuscula mathematica}, ed. I. Castillioneus, vol. 1, Lausanne and Geneva 1744, p.~244; the exact words are: ``And by these principles the way is paved to greater things''.}\endgroup.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{426}{IV 95}\ArithmeticHead{95}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}
\indent What were the greater things for which conformal mapping paved the way? There is a hint in art. 4 of the prize essay: ``If, moreover, \(m=1\) for [the scale factor of the mapping], there will be complete equality [of the corresponding line elements], and one surface can be developed onto the other'' (W. IV, p.~195). That he had in mind the theory of developing or bending curved surfaces is proved by a note that \textsc{Gauss} began on 13 December 1822, two days after sending his answer to the prize problem to \textsc{Schumacher}, and finished on 15 December (W. VIII, pp.~374–384). Its title is State of my investigation into the transformation of surfaces, and it shows that, for the special case in which conformal mapping puts the square of the line element into the form
\begin{equation}ds^2=m(dp^2+dq^2),\tag{1}\end{equation}
\noindent 
he had by then carried out the calculations that appear in arts. 9 and 10 of the \textit{Disq. gen.} for the general case in which
\begin{equation}ds^2=E\,dp^2+2F\,dp\,dq+G\,dq^2.\tag{2}\end{equation}
\noindent 
The final result is the theorem that the measure of curvature of the surface can be expressed solely in terms of the function \(m(p,q)\) and its first and second partial derivatives with respect to \(p\) and \(q\). It follows at once that the measure of curvature is preserved when the surface is bent.
\par
We have seen that \textsc{Gauss} knew the ``beautiful theorem'' on the preservation of the measure of curvature, or more precisely of the total curvature of pieces of surface that pass into one another by bending, as early as 1816. If we suppose that he found the proof given above from \textls[100]{conformal mapping}, which appears as the goal of the investigation in the note of December 1822, between 1816 and 1822, the question arises where the theorem came from originally. There are no surviving notes on it from before 1816, but a strong case can be made that the theory of \textls[100]{shortest lines} on curved surfaces opened the way.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{427}{IV 96}\ArithmeticHead{96}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}
\indent The strongest grounds for this claim come from a first draft of the \textit{Disq. gen.}, entitled ``\textit{Neue allgemeine Untersuchungen über die krummen Flächen}'', which dates from the last months of 1825 (W. VIII, pp.~408–442). It makes sense, then, to describe first how the draft came about and to take up that question in the course of our account of its contents.
\par
As early as 28 July 1823, referring to the recent award of the Copenhagen prize, \textsc{Gauss} had remarked to \textsc{Olbers}: ``If I should ever again in this life find myself in circumstances more favorable to my work, I shall incorporate this memoir [the prize essay] as one part of a much more extensive investigation'' (Br. G.-O., 2, p.~252). What he meant was a larger work on the theory and practice of higher geodesy. He mentions such a plan explicitly in his letter to \textsc{Olbers} of 9 October 1825. ``In the last few days I have begun to put some order into my thoughts on a (very) small part of what concerns curved surfaces, with an eye to my future work on Higher Geodesy. But I am finding that, given the particular way I treat the subject as a whole, I am forced, for the sake of coherence, to \textls[100]{begin a very long way back}, so that I must even start by giving my view of the radii of curvature of \textls[100]{plane} curves. It has almost made me wonder whether it might not be better to work out separately first a part of this theory that is purely geometric (in analytic form) and mixes new and familiar material in a new form, perhaps separating it from the work and putting it into our Commentationes as one or two memoirs. For now, though, I can leave the form of publication open and will just go on putting it down on paper'' (W. VIII, p.~397, IX, p.~376)\begingroup\GPbothways{en-203}\footnote{Cf. also the letter to \textsc{Pfaff} of 21 March 1825: ``Once the measurements are finished, I shall prepare a separate work on them, probably of considerable length'' (W. X 1, p.~250).}\endgroup.
\par
The letters to \textsc{Schumacher} of 21 November 1825 (W. VIII, p.~400) and to \textsc{Hansen} of 11 December 1825 (letter in the \textsc{Gauss} Archive) show that \textsc{Gauss} worked on the draft until nearly the end of the year. He broke off after expressing the measure of curvature in geodesic polar coordinates, for which
\begin{equation}ds^2=dp^2+G\,dq^2,\tag{3}\end{equation}
\Xleaf{en}{orig}{428}{IV 97}\ArithmeticHead{97}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{} evidently because he now saw that it was possible to set up a corresponding formula for the general form (2) of the square of the line element. When \textsc{Gauss} set about carrying out this idea, as he did at once, he ran into great difficulties. He did not overcome them until the fall of 1826. We will come to that in the next section; in this one we turn to the \textit{Neue allgemeine Untersuchungen}.
\par
As \textsc{Gauss} had announced in his letter to \textsc{Olbers} of 9 October 1825, the \textit{Neue allgemeine Untersuchungen über die krummen Flächen} begins with his distinctive views on the curvature of plane curves (arts. 1–6). Two points are essential here: first, he introduces directed straight lines and so clears up the question of signs; second, he introduces the curvature of curves by mapping them onto the circle of radius one in such a way that points with parallel normals correspond.
\par
Turning to space, \textsc{Gauss} begins with seven introductory theorems (arts. 7–8), later incorporated into arts. 1, 2 and 4 of the \textit{Disq. gen.}; they prepare the way for mapping the curved surface onto the sphere of radius one by means of parallel normals. The next-to-last theorem is new; it is also found in Notebook 19 Be, p.~78, and dates from around 1810.
\par
Next (arts. 9–11) comes the study of how a curved surface behaves in the neighborhood of a regular point. Here \textsc{Gauss} does not use series expansion as he does in the \textit{Disq. gen.} (art. 8), but considers the curves cut out on the surface by the family of planes through the point in question; this also leads him to \textsc{Meusnier}'s theorem, which does not appear in the \textit{Disq. gen.}
\par
At the end of art. 11 he shows how to map the curved surface onto the unit sphere by means of parallel normals. From here, by generalizing the reasoning about plane curves, we arrive at the concepts of the total curvature of a piece of surface and of the measure of curvature assigned to a point of the surface. The area on the unit sphere corresponding to a piece of surface is not yet called the total curvature of that piece here. So the name probably came 
\Xleaf{en}{orig}{429}{IV 98}\ArithmeticHead{98}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}later. In his letter to \textsc{Olbers} of 20 October 1825, \textsc{Gauss} says that his investigations concern a host of matters he cannot mention, ``because the concepts are not in common use and there are not even names for them yet'' (Br. G.-O. 2, p.~431, W. VIII, p.~398). Finally, he works out the connection between the measure of curvature and the two principal curvatures.
\par
In contrast to the \textit{Disq. gen.}, \textsc{Gauss} now turns at once to the \textls[100]{shortest lines} that lie on the curved surface in question, and here too his approach is quite different from the one he takes there.
\par
The problem of joining two given points on a curved surface by the shortest line had been posed to geometers by \textsc{Johann Bernoulli} in 1697\begingroup\GPbothways{en-204}\footnote{\textsc{Joh. Bernoulli}, Journal des savants, for 1697, p.~394, Opera omnia, Lausanne 1742, vol. I, p.~204.}\endgroup, but it was not until 1732 that \textsc{Euler} published a solution\begingroup\GPbothways{en-205}\footnote{\textsc{L. Euler}, \textit{De linea brevissima in superficie quacunque duo quaelibet puncta iungente}, Comment. acad. sc. Petrop. vol. 3 (1728), 1732, p.~110.}\endgroup; \textsc{Bernoulli} made his own procedure known in 1742\begingroup\GPbothways{en-206}\footnote{\textsc{Joh. Bernoulli}, \textit{In superficie quacunque curva ducere lineam inter duo puncta brevissimam}, Opera omnia, Lausanne 1742, vol. IV, p.~108.}\endgroup. During the 18th century it was above all the shortest lines on the elliptic spheroid that were studied, since they mattered to geodesy. These curves were therefore called geodesic lines; it is only since the middle of the 19th century that it has been customary to speak of geodesic lines on arbitrary curved surfaces\begingroup\GPbothways{en-207}\footnote{Cf. \textsc{P. Stäckel}, \textit{Bemerkungen zur Geschichte der geodätischen Linien}, Leipziger Berichte, 1893, p.~444.}\endgroup.
\par
As we have seen (p.~85), even before 1816 \textsc{Gauss} had been working to develop the theory of the shortest lines on the spheroid for use in geodesy. But even then he had also been working on shortest lines on arbitrary curved surfaces, for in the letter to \textsc{Schumacher} of 21 November 1825 he writes that his general investigations into curved surfaces had been rewarded with more than one fortunate discovery. ``For example, \textsc{Legendre}'s theorem says that on the sphere the sides [of a small spherical triangle] are approximately proportional to the sines of the angles diminished by \(\frac{1}{3}\) of the spherical excess. For many years I had the substance of the generalization to curved surfaces of \textls[100]{every} \Xleaf{en}{orig}{430}{IV 99}\ArithmeticHead{99}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{}kind (where the distribution has to be \textls[100]{unequal}), but had not yet worked it out far enough to communicate it to others; now I have put it into an exceedingly elegant form'' (W. VIII, p.~400; cf. also the letter to \textsc{Olbers} of 20 October 1825, Br. G.-O. 2, p.~431, W. VIII, p.~399). In a note written at the same time, \textsc{Gauss} sketched his procedure (W. VIII, pp.~401–405); it shows that the unequal distribution is determined by the values of the measure of curvature of the surface at the vertices of the triangle.
\par
\textsc{Legendre} had announced his theorem on reducing a small spherical triangle to a plane triangle with sides of the same lengths without proof in 1789\begingroup\GPbothways{en-208}\footnote{\textsc{A. M. Legendre}, \textit{Mémoire sur les opérations trigonométriques dont les résultats dépendent de la figure de la terre}, Histoire de l’Acad., for 1787, Paris 1789, Mémoires, p.~358.}\endgroup{} and supplied the proof in 1798\begingroup\GPbothways{en-209}\footnote{\textsc{A. M. Legendre}, \textit{Résolution des triangles sphériques dont les côtés sont très-petits, pour la détermination d’un arc de méridien}, Note III of \textsc{Delambre}'s work \textit{Méthodes analytiques pour la détermination d’un arc de méridien}, Paris, year VIII; a proof by \textsc{Lagrange}, \textit{Solutions de quelques problèmes relatifs aux triangles sphériques}, appeared soon afterward in the Journal de l’école polytechnique, vol. II, no. 6, Paris 1798, p.~270; Oeuvres, vol. 7, p.~329. As a curiosity, let us mention here the presumptuous criticism that \textsc{Kästner} leveled at \textsc{Legendre}'s theorem in his \textit{Geometrische Abhandlungen}, 2nd collection, Göttingen 1791, pp.~456–458; it may have contributed to the low opinion \textsc{Gauss} formed of \textsc{Kästner} as a mathematician.}\endgroup.
\par
To generalize it to geodesic triangles on arbitrary curved surfaces, the first step had to be to find the sum of the angles of such a triangle. And now we see that in the \textit{Neue allgemeine Untersuchungen}, to which we return, \textsc{Gauss} first proves that at every point of a shortest line the osculating plane contains the corresponding surface normal (art. 12), and then goes straight to the theorem that the sum of the angles of a geodesic triangle differs from two right angles by an amount given by the area of the corresponding triangle on the unit sphere, if the sphere's surface area is set equal to eight right angles.
\par
On 21 November 1825, \textsc{Gauss} writes that he had known the generalization of \textsc{Legendre}'s theorem for many years. We may therefore assume that he took the first steps toward it before 1816, which would mean that he already knew the theorem on the sum of the angles of a geodesic 
\Xleaf{en}{orig}{431}{IV 100}\ArithmeticHead{100}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}triangle. The simplest properties of shortest lines are enough to derive it once one has hit on the inspired idea of mapping by means of parallel normals; and \textsc{Gauss} had already made the connection between directions in space and the unit sphere in 1799, as the note of November 1799 already mentioned on p.~87 shows. We also know that before 1816 he had considered the bending of curved surfaces and asked how to tell whether two given surfaces could be bent into one another (W. VIII, p.~372). But under bending a geodesic triangle becomes another geodesic triangle with the same angles, so the sum of the angles is preserved, and so is the area corresponding to the geodesic triangle on the unit sphere under the mapping by means of parallel normals. If we imagine an arbitrary piece of surface divided into elementary geodesic triangles (triangulation), it follows that under bending any corresponding pieces of surface are assigned pieces of equal area on the unit sphere, and that is exactly the ``beautiful theorem''. Finally, to arrive at a function of position on the surface, we generalize the concept of curvature for curves in the natural way, defining the measure of curvature for surfaces as the limit approached by the ratio of the area on the unit sphere to that of the corresponding piece of surface as the piece shrinks to the point in question. This gives ``the important theorem that when one surface is developed onto another, the measure of curvature remains unchanged at every point'', and this is the final result of the arguments in arts. 13–16 of the \textit{Neue allgemeine Untersuchungen}. We should therefore take the derivation given here to be the original one, found before 1816, and the derivation from form (1) of the square of the line element to be the later one, worked out between 1816 and 1825.
\par
Next comes the proof that the locus of points at the same geodesic distance from a point on the surface is a curve that meets all the geodesic lines issuing from that point at right angles (art. 17). The draft ends with the theorem that, when we introduce geodesic polar coordinates, which give the square of the line element form (3), the measure of curvature can be expressed solely in terms of the \Xleaf{en}{orig}{432a}{IV 101a}\ArithmeticHead{101}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{}function \(G(p,q)\) and its first and second partial derivatives with respect to \(p\) and \(q\) (art. 18).
\par
That gave a third proof that the measure of curvature is preserved under bending. But what had worked for the two special forms (1) and (3) of the line element had to work for the general form (2) as well: that is, it had to be possible to express the measure of curvature solely in terms of the functions \(E(p,q),\ F(p,q),\ G(p,q)\) and their first and second partial derivatives. Until that was done, the theory of the measure of curvature still lacked a satisfactory form, and so at the end of 1825 \textsc{Gauss} set the draft aside, ``thinking he had done nothing if anything remained to be done''.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{432b}{IV 101b}\ArithmeticHead{101}{R}{THE GENERAL THEORY OF CURVED SURFACES.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{en-IV-s31}\textbf{31.}\par\smallskip
\textls[100]{The Origin of the Disquisitiones generales circa superficies}\par
\textls[100]{curvas} (1826–1827).
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Only after a long, hard struggle did \textsc{Gauss} reach the goal he had set himself at the end of 1825: to establish the theory of curved surfaces in full generality. On 19 February 1826 he writes to \textsc{Olbers}: ``I can hardly think of a period in my life when I worked as hard as I have this winter and yet reaped so little net gain in proportion. I have worked out \textls[100]{much}, much that is beautiful, but my efforts on other things have often been fruitless for \textls[100]{months} on end'' (Br. G.-O. 2, p.~438). And on 2 April 1826: ``My theoretical work is so \textls[100]{very} extensive that, unfortunately, there are still many gaps; the simplest way out would be to let myself publish all my computational procedures along with my measurements, but to save their \textls[100]{derivations} from the higher principles on which they rest for an entirely separate work in happier times to come. Then there would be no stumbling block anywhere. For now I shall carry out the precise adjustment of my 32 points, which yield 51 triangles and 146 directions'' (W. IX, p.~376). The fieldwork, it should be noted, had ended in August 1825 and only the calculations remained to be finished, so \textsc{Gauss} gained time for his theoretical work.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{433}{IV 102}\ArithmeticHead{102}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}
\indent \textsc{Gauss} seems to have made the breakthrough in the fall of 1826. He reports to \textsc{Bessel} on 20 November: ``Working up the material for the book I plan to write on my measurements takes a great deal of time. The calculations for my principal triangles, covering 33 points, have long been finished, to be sure, but calculating the many subsidiary points fixed by intersection .\ .\ . is a great deal of work.
.\ .\ . What gives me much more trouble still is the far more extensive theoretical part, which reaches into other parts of mathematics in so many ways. I see no way to deal with this except by taking several substantial main sections out of the work so that they can be developed independently and in proper detail. In a way I have already made a start on this with my paper on mapping surfaces while preserving similarity in the smallest parts; a second memoir, which I presented to the Royal Society of Sciences a couple of months ago and which I hope will soon be printed, contains the principles and methods for adjusting the measurements\begingroup\GPbothways{en-210}\footnote{\textsc{C. F. Gauss}, \textit{Supplementum theoriae combinationis observationum erroribus minimis obnoxiae}, presented on 16 September 1826, W. IV, p.~55.}\endgroup. .\ .\ . Perhaps my next step will be to work out a third memoir, developing various new theorems on curved surfaces, shortest lines, the representation of curved surfaces in the plane, etc. If all these subjects had had to go into my projected work, I would either have had to skim over a number of things or give the work a very motley appearance'' (W. IX, p.~362).
\par
\textsc{Gauss} began writing the third memoir soon afterward. According to the letter to \textsc{Olbers} of 14 January 1827 (Br. G.-O. 2, p.~467), he had by then ``already made quite some headway with it'', and on 1 March 1827 he writes to him that the memoir is finished, but that he will not submit it to the Society yet, since no volume of the memoirs is due out for the Easter fair in any case (W. IX, p.~377). In fact the \textit{Disquisitiones generales circa superficies curvas} was not presented to the Göttingen Society of Sciences until 8 October 1827, and was included in volume VI of the Commentationes recentiores for 1828 (W. IV, p.~217). The author's own detailed notice had appeared earlier in the Göttinger Gelehrte Anzeigen of 5 November 1827 (W. IV, pp.~341–347).
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{434}{IV 103}\ArithmeticHead{103}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}
\indent The \textit{Disquisitiones generales} differs from the Neue allgemeine Untersuchungen chiefly in two respects: first, it gives the expression for the measure of curvature for an arbitrary choice of the variables \(p,q\) that determine position; and second, it generalizes \textsc{Legendre}'s theorem from the sphere to arbitrary surfaces.
\par
As already indicated, \textsc{Gauss} worked out the general formula for the measure of curvature in the course of 1826. Here the notes among his posthumous papers give us, for once, a complete view of how his ideas took shape. Since \textsc{Gauss} builds on earlier investigations into the development of curved surfaces, it will be best to begin with a short historical survey\begingroup\GPbothways{en-211}\footnote{For details see \textsc{P. Stäckel}, \textit{Bemerkungen zur Geschichte der geodätischen Linien}, Leipziger Berichte, 1893, pp.~452–455.}\endgroup.
\par
In the 18th century the development of cylinders and cones onto the plane had repeatedly been considered and used to solve problems. \textsc{Euler} then asked (1770) which curved surfaces could be developed onto a plane at all, and, guided by the intuitive observation that the surfaces sought must be ruled, arrived at their general representation\begingroup\GPbothways{en-212}\footnote{\textsc{L. Euler}, \textit{De solidis, quorum superficiem in planum explicare licet}, Novi Comment. Petrop. 16 (1771), 1772, p.~3; presented on 5 March 1770.}\endgroup. As a note from \textsc{Euler}'s posthumous papers, not printed until 1862, and thus after the death of \textsc{Gauss}\begingroup\GPbothways{en-213}\footnote{\textsc{L. Euler}, \textit{Opera postuma}, St. Petersburg 1862, vol. I, pp.~494–496.}\endgroup{}, shows, Euler arrived about the same time at the problem of ``finding two surfaces such that one can be transformed into the other in such a way that any two points on the one are the same distance apart as the corresponding points on the other'', and for this he set up exactly the equations found in art. 12 of the \textit{Disq. gen.} He also succeeded in integrating them for the bending of cones into cones, and ended by raising the question of how pieces of a spherical surface could be bent.
\par
Independently of \textsc{Euler}, \textsc{Monge} had studied surfaces that could be developed onto a plane. Prompted by \textsc{Euler}'s memoir of 1771, he took these investigations further in a second paper; in \Xleaf{en}{orig}{435}{IV 104}\ArithmeticHead{104}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}this paper we also find the familiar second-order partial differential equation for surfaces developable onto a plane\begingroup\GPbothways{en-214}\footnote{\textsc{G. Monge}, \textit{Sur les développées, les rayons de courbure et les différents genres d’inflexions des courbes à double courbure}, Mém. sav. étr. vol. 10, Paris 1785, p.~511 (submitted in 1771); \textit{Sur les propriétés de plusieurs genres de surfaces courbes, particulièrement sur celles des surfaces développables, avec une application à la théorie des ombres et pénombres}, Mém. sav. étr. vol. 9, Paris 1780, p.~382 (submitted in 1775); cf. also \textsc{J. Meusnier}, \textit{Sur la courbure des surfaces}, Mém. sav. étr. vol. 10, Paris 1785, p.~509 (presented in 1776).}\endgroup.
\par
How \textsc{Gauss} arrived at the general concept of bending curved surfaces, we do not know. The work already mentioned on the shape of elastic surfaces, to which \textsc{Lagrange} (1811) and \textsc{Sophie Germain} (1815) had contributed as well as \textsc{Poisson} (1814)\begingroup\GPbothways{en-215}\footnote{\textsc{J. L. Lagrange}, \textit{Mécanique analytique}, 2nd ed., vol. I, Paris 1812, Statique, sect. V, chap. 3, \S~II; \textit{De l’équilibre d’un fil ou d’une surface flexible et au même temps extensible et contractible}, Oeuvres, vol. 11, p.~156; \textsc{S. Germain}, \textit{Recherches sur la théorie des surfaces élastiques}, Paris 1820 (written in 1815). These investigations were prompted by \textsc{Chladni}'s discoveries about sound figures (\textit{Akustik}, Leipzig 1802).}\endgroup, is unlikely to have influenced him. He did, on the other hand, know the earlier memoirs of \textsc{Euler} and \textsc{Monge}. In the note of December 1822 he had already considered the measure of curvature of ``surfaces capable of development'' onto the plane (W. VIII, pp.~382–384). In the \textit{Neue allgemeine Untersuchungen} (art. 16) he remarks that the preservation of the measure of curvature implies the important theorem, not yet proved as convincingly as one would wish, that on those surfaces the measure of curvature vanishes, and that only then has it been proved that they satisfy the familiar differential equation (cf. also W. VIII, pp.~437 and 444).
\par
As we saw, for two special forms of the line element \textsc{Gauss} had been able to express the measure of curvature in terms of the coefficient that occurs in the line element and its first and second partial derivatives. He knew that the measure of curvature is preserved under bending, so in the general form of the line element it too had to be expressible in terms of the coefficients that appear in it and their partial derivatives. But the calculations that had worked in those cases could not be carried over directly to the case in which the quantities determining position are arbitrary; it was probably this he had in mind when he complained of the fruitlessness \Xleaf{en}{orig}{436}{IV 105}\ArithmeticHead{105}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{}of prolonged efforts in the letter to \textsc{Olbers} of 19 February 1826 already quoted.
\par
In the summer or fall of that year \textsc{Gauss} hit on the idea of using surfaces that can be developed onto the plane. These are characterized, on the one hand, by the vanishing of the measure of curvature and, on the other, by the fact that for them
\[
E\,dp^2+2F\,dp\,dq+G\,dq^2=dt^2+du^2,
\]
\noindent 
which is to say that the expression is the product of the two exact differentials \(d\lambda=dt+idu\) and \(d\mu=dt+idu\). \textsc{Gauss} then found (W. VIII, p.~446, Notebook 16 Bb, p.~114) the equation of condition for the equality
\[
E\,dp^2+2F\,dp\,dq+G\,dq^2=d\lambda\,d\mu.
\]
\noindent 
On the left was an expression made up of the coefficients \(E,F,G\) and their first and second partial derivatives with respect to \(p\) and \(q\), and one could surmise that it differed from the measure of curvature only by an inessential factor.
\par
This gave \textsc{Gauss} the numerator in the general expression for the measure of curvature, and once he knew the result, he also managed to find the direct derivation of the formula given in art. 11 of the \textit{Disq. gen.} In fact the calculations on the ``measure of curvature of surfaces when they are expressed in general form'' are in Notebook 16 Bb, pp.~128–131, a few pages after the note mentioned above on surfaces developable onto the plane.
\par
Seen from the higher standpoint \textsc{Gauss} had now reached, the original proof of the preservation of the measure of curvature lost some of its value in his eyes. More than that, the theorem on the sum of the angles of a geodesic triangle, which had been its starting point, now took its place as a consequence of the main theorem on the measure of curvature, as one sees by applying that theorem to geodesic polar coordinates (\textit{Disq. gen.} art. 20).
\par
\textsc{Gauss} could already have included the generalization of \textsc{Legendre}'s theorem, to which we now turn, in the \textit{Neue allgemeine Untersuchungen} 
\Xleaf{en}{orig}{437a}{IV 106a}\ArithmeticHead{106}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}: in November 1825 he had managed to put it into the elegant form he presents in arts. 25 to 28 of the \textit{Disq. gen.}, and he would certainly have included it had he not broken off work on the draft at the end of 1825. This generalization brings together the theory of shortest lines and the theory of the measure of curvature, the subjects of the two main parts of the memoir, and so the theorem on reducing small geodesic triangles to plane triangles stands as the crown of the edifice of the general theory of curved surfaces. At the same time, in true \textsc{Gauss}ian fashion, it marks the transition to applications. \textsc{Gauss} put it as follows in his letter to \textsc{Olbers} of 1 March 1827: ``That memoir really contains only a couple of theorems for \textls[100]{direct} use in my future work on the survey, namely:
\par
1) what is needed to calculate the excess of the sum of the 3 angles over \(180^0\) in a triangle on a surface that is \textls[100]{not} spherical, with shortest lines as sides,
\par
2) how in this case the excess has to be distributed \textls[100]{unequally} so that the sines are proportional to the opposite sides.
\par
In practice, to be sure, this is of no importance at all, since in fact even in the largest triangles that can be measured on earth the inequality in the distribution is imperceptible; but the dignity of science does require that we understand the nature of this inequality clearly. And so here, as so often, one may indeed exclaim: What an effort it took! to get that far. — But more important than solving these 2 problems is that the memoir establishes several general principles from which, in a later, more specialized investigation, the solutions to a great many important problems can be derived'' (W. IX, p.~378).
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{437b}{IV 106b}\ArithmeticHead{106}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\begin{center}
\Xplace{en-IV-s32}\textbf{32.}\par\smallskip
\textls[100]{Further investigations on curved surfaces.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In his author's own notice of the \textit{Disq. gen.}, \textsc{Gauss} says that the purpose of the memoir is to open up new points of view in the theory of curved surfaces and \Xleaf{en}{orig}{438}{IV 107}\ArithmeticHead{107}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{}to develop some of the new truths that thus become accessible (W. IV, p.~341). The letters to \textsc{Bessel}, \textsc{Olbers}, and \textsc{Schumacher} cited in the preceding section also say that only some of the results he had reached are presented there; indeed, on one occasion he expressly holds out the prospect of a second memoir on curved surfaces (letter to \textsc{Olbers} of 1 March 1827, W. IX, p.~377).
\par
There are hints of more extensive investigations in the \textit{Disq. gen.} itself as well. Thus in art. 6, discussion of the most general conception of the area of figures is put off until another occasion. Further, in art. 13 \textsc{Gauss} distinguishes between the properties of a curved surface that depend on the particular shape it has at the time and those that are preserved no matter what shape the surface is bent into. Among the latter he names the measure of curvature, the theory of shortest lines, and a few other matters that he reserves for later treatment.
\par
The subjects meant in art. 13 include above all the ``lateral curvature'' of curves on curved surfaces, which \textsc{Gauss} had already investigated thoroughly between 1822 and 1825 (W. VIII, pp.~386–395). To begin with, such a curve has an \textls[100]{absolute curvature}, given by the reciprocal of the radius of curvature defined in the usual way. If, however, we resolve the radius of curvature into two components, one along the surface normal and one perpendicular to it, their reciprocals give the measures of \textls[100]{normal curvature} and \textls[100]{lateral curvature}. The shortest lines on the surface have the property that their radius of curvature lies along the corresponding surface normal. Their lateral curvature is therefore zero, and in this respect, too, they correspond to the straight lines of the plane. In a geometry of figures lying on a curved surface, in which shortest lines take the place of straight lines, the \textls[100]{relative curvature} of a curve, that is, the ratio of the geodesic angle of contingence to the line element of the curve, is to be set equal to its lateral curvature. Not long after the \textit{Disq. gen.} appeared, it may be added, \textsc{Minding} published similar views\begingroup\GPbothways{en-216}\footnote{\textsc{F. Minding}, \textit{Über die Kurven kürzesten Perimeters auf krummen Flächen}, \textsc{Crelle}'s Journal, vol. 5, 1830, p.~297.}\endgroup.
\par
In the course of the investigation \textsc{Gauss} transfers the name lateral curvature 
\Xleaf{en}{orig}{439}{IV 108}\ArithmeticHead{108}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}to the integral, taken along the curve, of lateral curvature in its original sense. He probably had in mind the generalization of the theorem on the angle sum of a geodesic triangle that \textsc{Bonnet} later gave\begingroup\GPbothways{en-217}\footnote{\textsc{O. Bonnet}, \textit{Mémoires sur la théorie générale des surfaces}, Journal de l’école polytechnique, vol. 19, no. 32, 1848, p.~131.}\endgroup. According to this theorem, the total curvature of any triangle lying on a curved surface is equal to the difference between its angle sum and two right angles, less the integral of the lateral curvature (in the original sense of the word) taken along the boundary.
\par
Defining shortest lines as curves of zero lateral curvature is important for another reason as well: the calculations \textsc{Gauss} goes on to make give us a glimpse of the devices that led him to the elegant formulas in art. 22 of the \textit{Disq. gen.}
\par
Whether \textsc{Gauss} developed the geometry of figures on a curved surface any further, and in particular whether he recognized the connection between the geometry on surfaces of constant measure of curvature and the non-Euclidean geometry of the plane, cannot be decided with certainty. The connection must have been close enough at hand for someone who knew as early as 1794 that in that geometry the ratio of the area of a triangle to the deviation of its angle sum from two right angles is a constant (W. VIII, p.~266). The remarks that the investigations of curved surfaces reached in so many ways into other parts of mathematics (letter to \textsc{Bessel} of 20 November 1826, W. IX, p.~362) and that they reached deep into the metaphysics of the theory of space (letter to \textsc{Hansen} of 11 December 1825, Gauss Archive) can also be cited in support of such a supposition, together with the fact that soon after completing the \textit{Disq. gen.}, \textsc{Gauss} took up his investigations of the foundations of geometry again (letter to \textsc{Bessel} of 27 January 1829, W. VIII, p.~200). Further, in a note from 1846 (W. VIII, p.~257), the absolute constant peculiar to a non-Euclidean geometry is denoted by \(k\), where \(k\) would stand for the square root of the measure of curvature. There is also a striking turn of phrase in a letter to \textsc{Gerling} from the same year, 1846: ``The theorem Mr. \textsc{Schweikart} mentioned to you, that in \textls[100]{every} geometry the sum of all the exterior angles of a polygon differs from \(360^0\) by a quantity (that is, \Xleaf{en}{orig}{440}{IV 109}\ArithmeticHead{109}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{}the sum is greater than \(360^0\) in astral geometry as \textsc{Schweikart} conceived it) proportional to the area, is the first theorem of the theory, the one that lies at its threshold, as it were, which I recognized as necessary as early as 1794'' (letter of 2 October 1846, W. VIII, p.~266); \textsc{Gauss} thus distinguishes \textsc{Schweikart}'s conception from his own, in which the angle sum of the triangle differs from \(180^0\) in \textls[100]{every} case, so that alongside the geometry in which the angle sum is less than \(180^0\) he has a second in which it is greater than \(180^0\). Given how cautiously \textsc{Gauss} went about making such hints (cf. p.~9), we shall have to give this passage weight as well.
\par
Finally, it deserves mention that in a note written down no later than 1827, the curved surface of constant negative measure of curvature formed by revolving the tractrix (the pseudosphere) is called the ``counterpart of the sphere'' (W. VIII, p.~265). \textsc{Gauss} mentions the pseudosphere in connection with the bending of surfaces of revolution into surfaces of revolution. But there is more: the formulas he sets up lead to the theorem that for the pseudosphere (and only for it) all these surfaces of revolution are congruent to one another. This implies that a geodesic triangle can be moved about on the pseudosphere, while remaining geodesic, just as a spherical triangle can be moved about on the sphere. Is this why \textsc{Gauss} chose the name ``counterpart of the sphere''? In any event, he turned his attention to curved surfaces of constant negative measure of curvature. These results on the bending of surfaces of revolution and on the pseudosphere are also contained in the fine investigations that \textsc{Minding} undertook under the stimulus of the \textit{Disq. gen.}\begingroup\GPbothways{en-218}\footnote{\textsc{F. Minding}, \textit{Über die Biegung gewisser Flächen}, \textsc{Crelle}'s Journal, vol. 18, 1838, p.~367; \textit{Wie sich entscheiden lässt, ob zwei gegebene krumme Flächen auf einander abwickelbar seien oder nicht}, ibid., vol. 19, 1839, p.~378; \textit{Über die kürzesten Linien krummer Flächen}, ibid., vol. 20, 1840, p.~324.}\endgroup.
\par
Another item on the bending of curved surfaces is a brief remark probably written down at the end of 1826. In it \textsc{Gauss} uses the relation between the spherical mappings by parallel normals of two surfaces related by bending as a starting point for solving the general problem of developing curved surfaces onto one another. This approach was not \Xleaf{en}{orig}{441a}{IV 110a}\ArithmeticHead{110}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}published from his posthumous papers until 1900, in the eighth volume of the \textit{Werke} (pp.~447–448). One would like to see this idea, which is \textsc{Gauss}'s own, carried through in full.
\par
Finally, at \textsc{Gauss}'s suggestion, the Faculty of Philosophy of the University of Göttingen set the following prize problem in 1830: Of the lines joining two points, determine the one that, when revolved about a given axis, generates a surface of least area. It was answered by \textsc{Goldschmidt}, his fellow countryman, pupil, and later collaborator at the observatory, who also won the prize\begingroup\GPbothways{en-219}\footnote{\textsc{B. Goldschmidt}, \textit{Determinatio superficiei minimae rotatione curvae data duo puncta jungentis circa datum axem ortae}, Göttingen 1831.}\endgroup.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{441b}{IV 110b}\ArithmeticHead{110}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\begin{center}
\Xplace{en-IV-s33}\textbf{33.}\par\smallskip
\textls[100]{Significance and Influence of the Disquisitiones generales.}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In the \textit{Disquisitiones generales} only one geometer is mentioned by name: \textsc{Euler}. Almost all that he taught about the curvature of surfaces, \textsc{Gauss} says in art. 8 of the \textit{Disq.}, is contained in the theorems I to IV that he gives; evidently he means \textsc{Euler}'s \textit{Recherches sur la courbure des surfaces}\begingroup\GPbothways{en-220}\footnote{Histoire de l’Acad., for 1760, Berlin 1767, Mémoires, p.~119.}\endgroup, written in 1763. But \textsc{Gauss}'s investigations have a number of other points of contact with \textsc{Euler}'s, and although it must remain an open question whether \textsc{Gauss} knew the papers in question or not, it seems all the more appropriate to identify those points of contact, since this brings the advances we owe to \textsc{Gauss} into a clearer light.
\par
Let us first recall \textsc{Euler}'s papers on conformal mapping, on shortest lines, and on the development of curved surfaces onto the plane, mentioned in the preceding sections. For shortest lines, besides the fundamental memoir of 1729, two other publications come into consideration. In one, from 1755, \textsc{Euler} had developed the beginnings of a spheroidal trigonometry, a theory of triangles whose sides are shortest lines of an ellipsoid of revolution. He had also proposed using such triangles in geodesy\begingroup\GPbothways{en-221}\footnote{\textsc{L. Euler}, \textit{Éléments de la trigonométrie sphéroïdique tirés de la méthode des plus grands et plus petits}, Histoire de l’Acad., for 1753, Berlin 1755, Mémoires, p.~258.}\endgroup. In the second memoir, not \Xleaf{en}{orig}{442}{IV 111}\ArithmeticHead{111}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{}printed until 1806, which had been presented to the St. Petersburg Academy on 25 January 1779, he returns to the general theory of shortest lines and sets down their differential equations for the case in which the curved surface is given by an arbitrary equation relating the Cartesian coordinates, whereas previously it had always been assumed that the equation was solved for one coordinate.
\par
The insight that the three Cartesian coordinates stand on an equal footing is also apparent in \textsc{Euler}'s work on the development of curved surfaces: he starts at once by taking the three coordinates to be functions of two auxiliary quantities. As \textsc{Kommerell} rightly remarks\begingroup\GPbothways{en-222}\footnote{\textsc{M. Cantor}, \textit{Vorlesungen über Geschichte der Mathematik}, vol. IV, Leipzig 1908, section XXIV: \textsc{Kommerell}, \textit{Analytische Geometrie des Raumes und der Ebene}, p.~529.}\endgroup, this is the first step toward treating curved surfaces as objects in their own right, a view that only \textsc{Gauss} carried through with full awareness of its significance. Likewise, guided by the general concept of mapping, \textsc{Gauss} made that parametric representation the basis of his general investigations of curved surfaces.
\par
Finally, we should mention a paper, written in 1775 and printed in 1786, on space curves\begingroup\GPbothways{en-223}\footnote{\textsc{L. Euler}, \textit{Methodus facilis omnia symptomata linearum curvarum non in eodem plano sitarum investigandi}, Acta Petrop., vol. 6 for the year 1782: I, 1786, pp.~19, 37.}\endgroup{}. In it \textsc{Euler} investigates the properties of such curves in the neighborhood of a point by drawing lines through the center of the unit sphere parallel to the tangents, much as \textsc{Gauss} uses the unit circle for plane curves in art. 2 of the Neue allgemeine Untersuchungen. As already mentioned, \textsc{Gauss} refers directions in space to points on the unit sphere as early as in a note to be dated to the end of 1799 (Scheda Ac, Varia, begun November 1799, p.~3). In his author's own notice of the \textit{Disq. gen.}, \textsc{Gauss} says: ``This procedure is essentially the same as the one in constant use in astronomy, where all directions are referred to an imaginary celestial sphere of infinitely large radius'' (W. IV, p.~342); we may therefore suppose that the idea of mapping onto the unit sphere (celestial sphere) originated in astronomy.
\par
The mapping of a curved surface onto the unit sphere by means of \Xleaf{en}{orig}{443}{IV 112}\ArithmeticHead{112}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}parallel normals had been considered and connected with the theory of double integrals before \textsc{Gauss}, by \textsc{O. Rodrigues} in a memoir published in 1815\begingroup\GPbothways{en-224}\footnote{\textsc{O. Rodrigues}, \textit{Sur quelques propriétés des intégrales doubles et des rayons de courbure des surfaces}, Correspondance sur l’école polytechnique, vol. 2, 1815, p.~162; reprinted in the Bulletin de la société philomatique, for 1815, p.~34; cf. \textsc{P. Stäckel}, \textit{Bemerkungen zur Geschichte der geodätischen Linien}, Leipziger Berichte 1893, p.~456.}\endgroup, much as \textsc{Gauss} himself does in a note on the surface area of the triaxial ellipsoid, probably written not long after 1813 (W. VIII, p.~367). \textsc{Rodrigues} had already recognized and proved, in exactly the same way as \textsc{Gauss} in art. 7 of the \textit{Disq. gen.}, that the ratio of the image of a surface element on the unit sphere to the surface element itself is equal to the product of the corresponding principal curvatures. He infers that the double integral \textsc{Gauss} called the total curvature of a piece of surface gives the area of the region on the sphere produced by this mapping, and that, since the entire surface of the sphere, covered once or several times, corresponds to a closed surface, the value of the corresponding double integral is a positive or negative multiple of \(2\pi\).
\par
There is an allusion to a second geometer in the \textit{Neue allgemeine Untersuchungen} and the \textit{Disq. gen.} The remark that the second-order partial differential equation for surfaces developable onto the plane ``had not previously been proved with the necessary rigor'' (W. IV, p.~344; cf. W. IV, p.~237, and VIII, p.~437) refers, in fact, to \textsc{Monge}. That \textsc{Monge} is meant is clear from the letter to \textsc{Olbers} of July 1828 (W. VIII, p.~444)\begingroup\GPbothways{en-225}\footnote{The ``ill-mannered attack'' by \textsc{Fayolle} mentioned in that letter appears in the Philosophical Magazine, new series, vol. 4, London 1828, p.~436; it is reprinted in the correspondence G.-O., 2, p.~508.}\endgroup; \textsc{Gauss} rightly says there that \textsc{Monge} had smuggled in the existence of straight lines along which the surface is folded. Apart from that, the French geometer's investigations, which were more concerned with the study of particular classes of surfaces, had no influence on \textsc{Gauss}, and the same is true of his descriptive geometry, which \textsc{Gauss} reviewed in appreciative terms in 1813 (W. IV, p.~359).
\par
If we also count the stimulus that \textsc{Gauss} received from \textsc{Legendre}'s theorem on reducing small spherical triangles \Xleaf{en}{orig}{444}{IV 113}\ArithmeticHead{113}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{}to plane triangles, that exhausts everything from before 1827 that can be connected with his investigations of the general theory of curved surfaces, whether it affected their course or merely surfaced in the current of their development and sank again.
\par
The letters from \textsc{Bessel} and \textsc{Schumacher} show how great an impression the \textit{Disq. gen.} made as soon as it appeared. The important papers of \textsc{Minding} that grew out of it begin a long series of works that take \textsc{Gauss}'s investigations as their starting point. Here, however, it must suffice to single out a few papers not yet mentioned that are particularly closely related to the \textit{Disq. gen.}, and to describe very briefly how its underlying ideas shaped later developments. Geodesy will be left entirely out of account, and for that subject the reader is referred to the paper by \textsc{Galle} already mentioned.
\par
In his memoir on the curvature of surfaces, \textsc{Euler} had already asked what would be a suitable measure (a proper measure) of the curvature of such objects, one that could stand alongside the curvature of curves. Pointing to saddle surfaces, he declared that there was no simple answer to the question: one had instead to take into account all the curvatures of the normal sections at a point\begingroup\GPbothways{en-226}\footnote{That sound insight did not prevent \textsc{Euler} from claiming soon afterward, in 1769, in the \textit{Dioptrica} (Book I, \S~4, Opera omnia, ser. 3, vol. 3, p.~8), that a surface element could always be taken to be spherical, thus falling back into an error that \textsc{Leibniz} had already made (letter to \textsc{Joh. Bernoulli} of 29 July 1698, \textit{Commercium epistolicum}, Lausanne and Geneva 1745, vol. 1, p.~387, \textsc{Leibniz}'s \textit{Mathematische Schriften}, edited by \textsc{C. J. Gerhardt}, part 1, vol. 3, Halle 1855, p.~526). \textsc{D’Alembert} made the same mistake (article \textit{Surfaces courbes} in the Encyclopédie méthodique, Mathematics division, vol. II, Paris 1784, p.~464).}\endgroup. Later, in investigations of flexible surfaces, especially of the shape of liquid films, the arithmetic mean of the two principal curvatures had come up; it had already played a part in the theory of minimal surfaces founded by \textsc{Lagrange} (1765). \textsc{Sophie Germain} proposed the expression mean curvature for it in 1831\begingroup\GPbothways{en-227}\footnote{\textsc{S. Germain}, \textit{Mémoire sur la courbure des surfaces}, \textsc{Crelle}'s Journal, vol. 7, 1831, p.~1.}\endgroup; in a letter to \textsc{Gauss} of 28 March 1829 she remarks that he proceeds geometrically and she herself mechanically, for the elastic force that drives the surface 
\Xleaf{en}{orig}{445}{IV 114}\ArithmeticHead{114}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}back to its original shape is proportional to the mean curvature (letter in the Gauss Archive). According to \textsc{Sturm}\begingroup\GPbothways{en-228}\footnote{\textsc{R. Sturm}, \textit{Ein Analogon zu Gauss’ Satz von der Krümmung der Flächen}, Mathemat. Annalen, vol. 21, 1883, p.~379.}\endgroup{}, mean curvature can be defined in much the same way as \textsc{Gauss}'s measure of curvature: if we draw a sphere about a point of the surface and map the curve it cuts out on the surface onto the unit sphere by means of parallel normals, the limit of the ratio of the lengths of the two curves is the mean curvature. Later, \textsc{Casorati}\begingroup\GPbothways{en-229}\footnote{\textsc{F. Casorati}, \textit{Mesure de la courbure des surfaces suivant l’idée commune}, Acta math. 14, 1890, p.~95; cf. also \textsc{R. v. Lilienthal}, \textit{Zur Theorie des Krümmungsmasses der Flächen}, ibid., 16, 1892, p.~143.}\endgroup{} objected to the word ``curvature'', since a certain curvedness has to be ascribed even to surfaces with zero measure of curvature in \textsc{Gauss}'s sense, and proposed the arithmetic mean of the squares of the principal curvatures as a measure that better accords with intuition. ``In reply, one should note that for a surface there can be no expression at all that fully corresponds to the one for the curvature of a curve and at the same time gives a complete account of its curvature. Rather, from different points of view one can set up expressions that characterize surface curvature more or less well and are likewise to be taken as limits''\begingroup\GPbothways{en-230}\footnote{\textsc{R. v. Lilienthal}, \textit{Die auf einer Fläche gezogenen Kurven}, Encyklopädie der mathematischen Wissenschaften, vol. III, part 3, p.~172 (1902).}\endgroup. In any event, \textsc{Gauss}'s expression has distinguished itself among them by the fruitfulness of its applications.
\par
Over time the importance of the formulas in art. 11 of the \textit{Disq. gen.} has become ever clearer: they express the second derivatives of the Cartesian coordinates of a point on the surface as homogeneous linear functions of the first derivatives and the direction cosines of the normal. \textsc{Weingarten} showed how to derive almost directly from them the second-order partial differential equation for one of the Cartesian coordinates that arises in the problem of bending\begingroup\GPbothways{en-231}\footnote{\textsc{J. Weingarten}, \textit{Über die Theorie der auf einander abwickelbaren Oberflächen}, Festschrift der Technischen Hochschule zu Berlin, 1884.}\endgroup. Following the path opened by \textsc{Gauss}, \textsc{Mainardi}\begingroup\GPbothways{en-232}\footnote{\textsc{Mainardi}, \textit{Su la teoria generale delle superficie}, Giornale dell’Istituto lombardo, vol. 9, 1857, p.~394.}\endgroup{} and \textsc{Codazzi}\begingroup\GPbothways{en-233}\footnote{\textsc{D. Codazzi}, \textit{Sulle coordinate curvilinee d’una superficie e dello spazio}, Ann. di mat. (2), 1, 1867, p.~293; 2, 1868, pp.~101, 269; \textit{Mémoire relatif à l’application des surfaces les unes sur les autres}, Mém. prés. par divers sav., 2nd series, vol. 27, Paris 1883 (presented in 1859).}\endgroup \Xleaf{en}{orig}{446}{IV 115}\ArithmeticHead{115}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{} added two equations to \textsc{Gauss}'s equation relating the fundamental quantities of the first and second orders. These also involve the first partial derivatives of the fundamental quantities of the second order, and \textsc{Bonnet}\begingroup\GPbothways{en-234}\footnote{\textsc{O. Bonnet}, \textit{Mémoire sur la théorie des surfaces applicables sur une surface donnée}, Journal de l’école polytechnique, vol. 25, no. 42, 1867, p.~31.}\endgroup{} proved, conversely, that such fundamental quantities of the first and second orders, if they satisfy the three fundamental equations, determine the surface completely apart from its position in space and a reflection.
\par
Finally, we may mention some investigations undertaken during \textsc{Gauss}'s lifetime with the aim of generalizing his theorem on the angle sum of a geodesic triangle. In 1836 \textsc{Jacobi}\begingroup\GPbothways{en-235}\footnote{\textsc{C. G. J. Jacobi}, \textit{Demonstratio et amplificatio nova theorematis Gaussiani de curvatura integra trianguli in data superficie e lineis brevissimis formati}, \textsc{Crelle}'s Journal, vol. 16, 1837, p.~344; Werke, vol. 7, p.~26.}\endgroup{} extended the theorem to triangles formed by arbitrary space curves, with the sole assumption that at each vertex the two intersecting curves have the same principal normal. The mapping onto the unit sphere is made by means of the principal normals of the curves, which of course coincide with the surface normals for geodesic lines. He gave an unimpeachable proof, independent of \textsc{Gauss}'s theorem. But there was a difficulty with a remark he made before the proof, namely, that the generalization of \textsc{Gauss}'s theorem follows without effort (without trouble) once one observes that any space curve can be viewed as a  \raisebox{.72\baselineskip}[0pt][0pt]{}\hyperlink{gl-term-4}{geodesic line} of some surface. This is indeed true for a single space curve, but, as \textsc{Clausen}\begingroup\GPbothways{en-236}\footnote{\textsc{Th. Clausen}, \textit{Berichtigung eines von Jacobi aufgestellten Theorems}, Astron. Nachrichten, vol. 20, No. 457 of 29 September 1842.}\endgroup{} showed, it is already impossible in general to find a curved surface that contains as geodesic lines two space curves that intersect at a point and have the same principal normal there\begingroup\GPbothways{en-237}\footnote{Cf. also the letters from \textsc{Schumacher} to \textsc{Gauss} of 1 September, 9 November, and 4 December 1842 and Gauss's reply of 3 September 1842, Br. G.-Sch. IV, pp.~82, 92, 101, 83.}\endgroup. In his reply\begingroup\GPbothways{en-238}\footnote{\textsc{C. G. J. Jacobi}, \textit{Über einige merkwürdige Curventheoreme}, Astron. Nachrichten, vol. 20, No. 463 of 15 December 1842; Werke, vol. 7, p.~34.}\endgroup{} \textsc{Jacobi} gives a simpler proof, ``to remove some unfounded 
\Xleaf{en}{orig}{447}{IV 116}\ArithmeticHead{116}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}doubts about the correctness of the theorem'', and remarks in passing that it follows from \textsc{Clausen}'s arguments that his theorem is more general than \textsc{Gauss}'s, thus tacitly giving up that earlier remark (the words ``without trouble'').
\par
We turn now to the influence that the \textit{Disquisitiones generales circa superficies curvas} of 1828 exerted in the course of the nineteenth century. Looking at the development of the mathematical sciences as a whole during this period, we find two points at which \textsc{Gauss}'s investigations in surface theory made a decisive difference. First, whereas until then only finite groups of transformations had been considered in geometry, \textsc{Gauss} took the step of using an infinite group (in \textsc{S. Lie}'s sense) as his basis. Second, he treated the theory of curved surfaces as the geometry of a manifold extended in two dimensions, in a way that opened the path to the general theory of manifolds extended in several dimensions.
\par
\textsc{F. Klein}\begingroup\GPbothways{en-239}\footnote{\textsc{F. Klein}, \textit{Vergleichende Betrachtungen über neuere geometrische Forschungen}, program, Erlangen 1872, Math. Annalen, vol. 43, 1893, p.~67, Gesammelte Mathem. Abhandlungen I, 1921, p.~460.}\endgroup{} formulated the general problem of geometrical research in these words: ``A manifold and a group of transformations in it are given. Develop the theory of invariants relative to the group.'' After taking the group of motions and reflections as their starting point, geometers had moved on to the groups of linear transformations characteristic of projective geometry, and had also drawn on other finite groups, such as the group of transformations by reciprocal radii. A first step toward considering infinite groups had, to be sure, already been taken in Geometria Situs, but the question there was posed too generally to give any foothold for further investigations: the invariants, after all, are only integers. The transformations of binary quadratic differential forms, on the other hand, led to a richly articulated theory of invariants. \textsc{Gauss}'s measure of curvature is the first link in the chain of such invariants. Alongside it comes at once lateral curvature, as an example of a covariant construction. The differential parameter of the first order is also \Xleaf{en}{orig}{448}{IV 117}\ArithmeticHead{117}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{}found as early as art. 21 of the \textit{Disq. gen.}, in the theory of geodesic lines. In the further development of surface theory, \textsc{Minding} in particular deserves mention\begingroup\GPbothways{en-240}\footnote{\textsc{F. Minding}, \textit{Wie sich entscheiden lässt, ob zwei gegebene krumme Flächen auf einander abwickelbar seien oder nicht}, \textsc{Crelle}'s Journal, vol. 19, 1839, p.~370.}\endgroup. Investigations in theoretical physics led \textsc{Lamé}\begingroup\GPbothways{en-241}\footnote{\textsc{G. Lamé}, \textit{Leçons sur les fonctions transcendantes et sur les surfaces isothermes}, Paris 1857.}\endgroup{} to set up the differential parameters of the first and second orders in curvilinear coordinates for points of \textsc{Euclid}ean space. After \textsc{Riemann}'s habilitation lecture of 10 June 1854, \textit{Über die Hypothesen, welche der Geometrie zu Grunde liegen}, appeared in print in 1867, \textsc{Beltrami}\begingroup\GPbothways{en-242}\footnote{\textsc{E. Beltrami}, \textit{Sulla teorica generale dei parametri differenziali}, Memorie dell’Acc. di Bologna, second series, vol. 8, 1869, p.~551, Opere matematiche II, p.~74.}\endgroup{} developed the general theory of differential parameters of quadratic differential forms in arbitrarily many variables. At the same time came the investigations of \textsc{Christoffel}\begingroup\GPbothways{en-243}\footnote{\textsc{E. B. Christoffel}, \textit{Über die Transformation der homogenen Differentialausdrücke zweiten Grades}, Journal f. r. u. a. Math., vol. 70, 1869, p.~46; Gesammelte mathematische Abhandlungen, vol. I, p.~352.}\endgroup{} and \textsc{Lipschitz}\begingroup\GPbothways{en-244}\footnote{\textsc{R. Lipschitz}, \textit{Untersuchungen in Betreff der ganzen homogenen Funktionen von \(n\) Differentialen}, Journal f. r. u. a. Mathematik, vol. 70, 1869, p.~71, vol. 71, 1870, pp.~274, 288, vol. 72, 1870, p.~1; \textit{Bemerkungen zu dem Prinzip des kleinsten Zwanges}, ibid., vol. 82, 1877, p.~316 (following up on \textsc{Riemann}'s Paris prize memoir of 1861, published in 1876).}\endgroup{} on the transformation of such differential forms. This opened up a field of research that to this day has not been fully harvested.
\par
The generalization to arbitrarily many variables brings us to the point of view of manifolds extended in several dimensions.
\par
For \textsc{Gauss}, spaces of several dimensions had a metaphysical significance. We are dealing here with speculations that were widespread in the eighteenth century and carried over into the nineteenth\begingroup\GPbothways{en-245}\footnote{Cf., for example, \textsc{F. Zöllner}, \textit{Naturwissenschaft und christliche Offenbarung}, Leipzig 1881, as well as the numerous publications by \textsc{H. Scheffler} in Braunschweig.}\endgroup. ``In his deepest conviction, which he often expressed, \textsc{Gauss} regarded the three dimensions of space as a feature peculiar to the human soul; on one occasion, in a humorous mood, he called people who could not see this Boeotians. We can, he said, put ourselves, say, in the place of beings who are aware \Xleaf{en}{orig}{449}{IV 118}\ArithmeticHead{118}{L}{STÄCKEL, GAUSS AS GEOMETER.}\setcounter{footnote}{0}\nobreak{}of only two dimensions; beings higher than ourselves might perhaps look down on us in much the same way, and, he continued jokingly, he had set certain problems aside here that he meant to treat geometrically later, in a higher state'' (\textsc{Sartorius}, p.~81). Such thoughts probably go back to his youth, for in his letter to \textsc{Grassmann} of 14 December 1844 (W. X\textsubscript{1}, p. 436) \textsc{Gauss} says that the directions Grassmann had taken in his theory of extension meet in part with paths he himself had now been following for nearly half a century; he refers in this connection to his author's own notice of 1831, which ends by speaking of ``manifolds of more than two dimensions'' (W. II, p.~178). The letter from \textsc{Wachter} to \textsc{Gauss} of 12 December 1816 (W. X\textsubscript{1}, p.~481) also shows that they had spoken of spaces with arbitrarily many dimensions during Wachter's visit in April 1816.
\par
The remark of \textsc{Gauss}'s that \textsc{Sartorius} reports dates from between 1847 and 1855. A passage in the Beiträge zur Theorie der algebraischen Gleichungen of 1849 also shows that it was in the last years of his life that \textsc{Gauss} was closely occupied with manifolds extended in several dimensions: ``At bottom, the real substance of the whole argument [in the proof of the existence of roots] belongs to a higher domain of the general abstract theory of quantities, independent of anything spatial. Its subject is combinations of quantities connected by continuity. It is a domain still little cultivated, and one in which we cannot move without a language borrowed from spatial images'' (W. III, p.~79). In a lecture on the method of least squares that he gave soon afterward, in the winter semester of 1850/51, \textsc{Gauss} took the opportunity to share with his listeners some thoughts on such ``manifolds of several dimensions'', though he confined himself to the generalized metric of \textsc{Euclid}ean space (W. X\textsubscript{1}, pp.~473–481)\begingroup\GPbothways{en-246}\footnote{Cf. \textsc{P. Stäckel}, \textit{Eine von Gauss gestellte Aufgabe des Minimums}, Heidelberger Berichte, 1917, paper 11.}\endgroup.
\par
As is well known, \textsc{Riemann} founded the theory \textsc{Gauss} had called for, the theory of combinations of quantities connected by continuity, in his habilitation lecture of 10 June 1854. In constructing the concept of a manifold extended in \(n\) dimensions, he expressly \Xleaf{en}{orig}{450a}{IV 119a}\ArithmeticHead{119}{R}{THE GENERAL THEORY OF CURVED SURFACES.}\setcounter{footnote}{0}\nobreak{}referred to the publications by \textsc{Gauss} mentioned above (\textit{author's own notice} of 1831, \textit{Beiträge zur Theorie der algebraischen Gleichungen} of 1849), and in going on to investigate the metric relations in manifolds, he named the \textit{Disquisitiones generales circa superficies curvas} as his basis. So it was through \textsc{Riemann} that the ideas whose seeds are to be found in \textsc{Gauss}'s memoir reached their full development. In the decades that followed, the significance of these ideas became increasingly apparent, not only for mathematics but also for analytical mechanics and finally for the foundations of theoretical physics.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{450b}{IV 119b}\ArithmeticHead{119}{R}{THE GENERAL THEORY OF CURVED SURFACES.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-IV-s34}\textbf{34.}\par\smallskip
\textls[100]{Bibliographical Appendix.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}The memoir on the mapping of curved surfaces that \textsc{Gauss} submitted to the Copenhagen Society of Sciences at the end of 1822 had indeed won the prize, but the Society left it to the prizewinners to see to publication. And so the prize memoir did not appear until 1825, in the third and last issue of the Astronomische Abhandlungen, which \textsc{Schumacher} edited as a supplement to the Astronomische Nachrichten. It is reprinted in Werke, vol. IV, 1873, second printing 1880, pp.~189–216. An English translation, probably by \textsc{Francis Baily} (1764–1844), appeared in 1828:
\par
General solution of the problem: to represent the parts of a given surface on another given surface, so that the smallest parts of the representation shall be similar to the corresponding parts of the surface represented. By \textsc{C. F. Gauss}. Answer to the Prize Question proposed by the Royal Society of sciences at Copenhagen. The philosophical magazine, new series, vol. 4, London 1828, pp.~104–113, 206–215.
\par
In 1894 a new edition of the memoir was prepared by \textsc{A. Wangerin}; it is in no. 55 of \textsc{Ostwald}'s Klassiker der exakten Wissenschaften: Über Kartenprojection, Abhandlungen von \textsc{Lagrange} (1779) und \textsc{Gauss} (1822), Leipzig 1894, pp.~57–81.
\par
\textsc{Gauss} presented his memoir on the general theory of curved surfaces to the Göttingen Society of Sciences on 8 October 1827. A notice written by \textsc{Gauss} himself appeared on 5 November 1827 in the Göttingische Gelehrte Anzeigen, issue 177, pp.~1761–1768; it is reprinted in Werke, vol. IV, pp.~341–347. A translation of the author's own notice was published as early as 1828 by \textsc{Francis Baily}:
\par
Account of a paper by Prof. \textsc{Gauss}, intitled: Disquisitiones generales circa superficies curvas, communicated to the Royal Society of Göttingen on the 8th of october 1827, The philosophical magazine, new series, vol. 3, London 1828, pp.~331–336.
\par
On this, cf. the letter from \textsc{Olbers} to \textsc{Gauss} of 2 July 1828 and his reply at the end of July 1828 (Br. G.-O. 2, pp.~508, 511, reprinted in part in W. VIII, pp.~444–445).
\par
The memoir itself appeared in 1828 in the Memoirs of the Göttingen Society of Sciences:
\par\noindent (1)\quad Disquisitiones generales circa superficies curvas, by \textsc{Carl Friedrich Gauss}, presented to the Royal Society of Sciences on 8 October 1827. Commentationes societatis regiae scientiarum Gottingensis recentiores, Commentationes classis mathematicae. Vol. VI (for the years 1823–1827), Göttingen 1828, pp.~99–146.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{451}{IV 120}\ArithmeticHead{120}{L}{STÄCKEL, GAUSS AS GEOMETER.}
\noindent\hspace*{\parindent}There are offprints with page numbers 1 to 50 and a separate title page bearing the imprint: Göttingen, printed by Dieterich, 1828.
\par
The Latin text was reprinted in the fifth edition of \textsc{G. Monge}'s Application de l’analyse à la géométrie, prepared by \textsc{Liouville}, Paris 1850, pp.~505–546, under the title:
\par\noindent (2)\quad Recherches sur la théorie générale des surfaces courbes, by Mr. \textsc{C. F. Gauss}.
\par
Two French translations follow:
\par\noindent (3)\quad Recherches générales sur les surfaces courbes by Mr. \textsc{Gauss}. Translated from the Latin by Mr. \textsc{Tiburce Abadie}, formerly a student at the École polytechnique, Nouvelles annales de mathématiques, vol. 11, Paris 1852, pp.~195–258.
\par\noindent (4)\quad Recherches générales sur les surfaces courbes, by Mr. \textsc{C. F. Gauss}, translated into French and followed by notes and studies on various points of surface theory and on certain classes of curves, by Mr. \textsc{E. Roger}, Paris 1855.
\par
According to \textsc{H. D. Thompson} (see No. 9), a further edition of (4) appeared, Grenoble 1870, Paris 1871.
\par\noindent (5)\quad The Werke of \textsc{Carl Friedrich Gauss}, edited by the Royal Society of Sciences in Göttingen, include the Disq. gen. in vol. IV, Göttingen 1873, pp.~217–258; a second, unchanged printing appeared in 1880.
\par
There are two translations into German. The first forms part of \textsc{O. Böklen}'s Analytische Geometrie des Raumes, second edition, Stuttgart 1884, the second part of which bears the double title:
\par\noindent (6)\quad Disquisitiones generales circa superficies curvas by \textsc{C. F. Gauss}, translated into German, with applications and additions. Die \textsc{Fresnel}sche Wellenfläche.
\par
The translation is on pp.~197–232. The first edition, Stuttgart 1861, does not yet contain the translation of the Disq. gen.
\par
The second to mention is:
\par\noindent (7)\quad Allgemeine Flächentheorie (Disquisitiones generales circa superficies curvas) by \textsc{Carl Friedrich Gauss} (1827). German edition by \textsc{A. Wangerin}. No. 5 of \textsc{Ostwald}'s Klassiker der exakten Wissenschaften, Leipzig 1889, 62 pp.; second revised edition, Leipzig 1900, 64 pp.
\par
In the Budapest mathematical and physical journal, \textsc{Nikolaus Szíjártó} published a Hungarian translation:
\par\noindent (8)\quad A felületek általános elmélete. Written by \textsc{Gauss Károly Frigyes}. Translated by \textsc{Szíjártó Miklós}. Mathematikai és physikai lapok, vol. 6, Budapest 1897, pp.~45–114.
\par
The following book contains an English translation:
\par\noindent (9)\quad \textsc{Karl Friedrich Gauss}, General investigations of curved surfaces of 1827 and 1825. Translated with notes and a bibliography by \textsc{J. C. Morehead} and \textsc{A. M. Hiltebeitel}. The Princeton University Library, 1902.
\par
The introduction by \textsc{H. D. Thompson} gives bibliographical notes. The translation of the Disq. gen. follows on pp.~1–44. Also included are translations of the author's own notice and of the Neue allgemeine Untersuchungen über die krummen Flächen, which had been published from the posthumous papers in 1900 in the eighth volume of the Werke.
\par\bigskip\begin{center}\rule{.18\linewidth}{.3pt}\end{center}
\par
\Needspace{8\baselineskip}\endgroup
\Xleaf{en}{orig}{452}{IV 121}\ArithmeticHead{121}{R}{CONCLUDING REMARK.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-IV-s35}\textbf{CONCLUDING REMARK.}\end{center}
\begingroup\small
\noindent\hspace*{\parindent}Shortly after the foregoing memoir appeared in the \textbf{\textit{Materialien für eine wissenschaftliche Biographie von Gauss}}, its author, \textsc{Paul Stäckel}, in the full vigor of his work, was snatched from science by a sudden death. — His great services in carrying forward the \textsc{Gauss} edition from vol. VIII onward and in giving a worthy account of \textsc{Gauss}'s achievements in the various branches of mathematics are crowned by the paper reproduced here. — When it came, then, to including \textsc{Stäckel}'s memoir on \textit{Gauss als Geometer} in vol. X\textsubscript{2} of the Werke, the only course open was to reprint it from the \textit{Materialien} unchanged in all essentials. Together with \textsc{Friedrich Engel}, the undersigned carefully went over the work of our departed friend and found that minor changes were needed in only a few places. We know, however, that \textsc{Stäckel} himself had intended, when his paper was reprinted in the Werke, to discuss in more detail a point he had not been able to clear up entirely while writing it. The question is what significance \textsc{Gauss} attached to the measurement of the Brocken, Hohenhagen, Inselsberg triangle for deciding whether Euclidean or a non-Euclidean geometry should be taken as the theoretical basis for measurements on the earth and in the heavens. — Since no note on this question has been found among \textsc{Stäckel}'s posthumous papers, we must content ourselves with reproducing here the passages that bear on it from \textsc{Sartorius von Waltershausen}'s \textit{Gauss zum Gedächtnis}.
\par\medskip\begin{center}\rule{.18\linewidth}{.3pt}\end{center}
\endgroup
\noindent\textsc{Sartorius}, p.~53.
\par
``. . . The heliotrope was at once put to full use in the Hanoverian triangulation, and the large triangle, perhaps the largest ever measured, namely the one between the Brocken, the Inselsberg, and the Hohenhagen, was measured so accurately with its help that the sum of the three angles differed from two right angles by only about two tenths of a second.''
\par\medskip\noindent\textsc{Sartorius}, p.~81.
\par
``. . . \textsc{Gauss} regarded geometry as a consistent edifice only once the theory of parallels had been admitted as an axiom at its head; he had come to the conviction, however, that this proposition could not be proved, though one knew from experience, for example from the angles of the Brocken, Hohenhagen, Inselsberg triangle, that it was approximately correct. If, on the other hand, one chose not to admit that axiom, an independent geometry followed, which he had pursued on one occasion and had called anti-Euclidean geometry.''
\par\smallskip\begingroup\small
Cf. also the passage from \textsc{Gauss}'s letter to \textsc{Taurinus} of 8 November 1824, printed above on p.~33.\hfill\textsc{Schlesinger}.
\par\medskip\begin{center}\rule{.23\linewidth}{.3pt}\end{center}
\endgroup
\par\bigskip\Needspace{20\baselineskip}\Xleaf{en}{orig}{453}{IV 122}\NoSourceHead
\Needspace{7\baselineskip}\begin{center}\textbf{Contents.}\end{center}
\begingroup\small

\Xhist{en-IV-s1}{1.}{Introduction}{Page 3}
\Xdivision{en-IV-h1}{\textbf{I. The Foundations of Geometry.}}
\Xhist{en-IV-s2}{2.}{General remarks on the working methods of \textsc{Gauss}}{— 6}
\Xdivision{en-IV-h2}{\textit{A. From the beginnings of non-Euclidean geometry to the discovery of transcendental trigonometry (1792–1817).}}
\Xhist{en-IV-s3}{3.}{Introductory. The years of youth (1792–1795)}{— 17}
\Xhist{en-IV-s4}{4.}{Progress in the foundations of geometry (1795–1799)}{— 19}
\Xhist{en-IV-s5}{5.}{Wavering and doubt (1799–1805)}{— 25}
\Xhist{en-IV-s6}{6.}{The discovery of transcendental trigonometry (1805–1817)}{— 28}
\Xdivision{en-IV-h3}{\textit{B. The development of non-Euclidean geometry (since 1817).}}
\Xhist{en-IV-s7}{7.}{The period of geodesy and of the theory of surfaces; \textsc{Schweikart} and \textsc{Taurinus} (1817–1831)}{— 31}
\Xhist{en-IV-s8}{8.}{The further development in \textsc{Gauss}; \textsc{Johann Bolyai} and \textsc{Lobachevsky} (1831–1846)}{— 35}
\Xhist{en-IV-s9}{9.}{Later influence of \textsc{Gauss}'s ideas}{— 41}
\Xdivision{en-IV-h4}{\textit{C. Other contributions to axiomatics.}}
\Xhist{en-IV-s10}{10.}{Further investigations on the foundations of geometry}{— 42}
\Xdivision{en-IV-h5}{\textbf{II. Geometria situs.}}
\Xhist{en-IV-s11}{11.}{General remarks on the Geometria situs in \textsc{Gauss}}{— 49}
\Xhist{en-IV-s12}{12.}{Knottings and linkings of curves}{— 50}
\Xhist{en-IV-s13}{13.}{\textsc{Möbius}, \textsc{Listing}, \textsc{Riemann}}{— 51}
\Xdivision{en-IV-h6}{\textbf{III. Complex quantities in their relation to geometry.}}
\Xhist{en-IV-s14}{14.}{Division of the circle}{— 56}
\Xhist{en-IV-s15}{15.}{Elliptic, in particular lemniscatic, functions}{— 60}
\Xhist{en-IV-s16}{16.}{Existence of the roots of algebraic equations}{— 62}
\Xhist{en-IV-s17}{17.}{Biquadratic residues}{— 63}
\Xhist{en-IV-s18}{18.}{Use of complex quantities for geometric investigations}{— 64}
\Xhist{en-IV-s19}{19.}{Further development of the theory of complex quantities}{— 65}
\Xhist{en-IV-s20}{20.}{Complex quantities with more than two units}{— 67}
\Xdivision{en-IV-h7}{\textbf{IV. Elementary and analytic geometry.}}
\Xhist{en-IV-s21}{21.}{General remarks}{— 69}
\Xhist{en-IV-s22}{22.}{The triangle}{— 70}

\par\Needspace{3\baselineskip}\Xleaf{en}{orig}{454}{IV 123}\ArithmeticHead{123}{R}{CONTENTS.}

\Xhist{en-IV-s23}{23.}{The quadrilateral}{Page 71}
\Xhist{en-IV-s24}{24.}{The polygons}{— 74}
\Xhist{en-IV-s25}{25.}{The circle and the sphere}{— 76}
\Xhist{en-IV-s26}{26.}{Conic sections and surfaces of the second order}{— 78}
\Xhist{en-IV-s27}{27.}{Spherical trigonometry}{— 81}
\Xdivision{en-IV-h8}{\textbf{V. The general theory of curved surfaces.}}
\Xhist{en-IV-s28}{28.}{Development of the fundamental ideas up to the year 1816}{— 84}
\Xhist{en-IV-s29}{29.}{The Copenhagen prize essay (1822).}{— 88}
\Xhist{en-IV-s30}{30.}{Preliminary work for the General Investigations of Curved Surfaces (1822–1825)}{— 94}
\Xhist{en-IV-s31}{31.}{The origin of the Disquisitiones generales circa superficies curvas (1826–1827)}{— 101}
\Needspace{9\baselineskip}\Xhist{en-IV-s32}{32.}{Further investigations on curved surfaces}{— 106}
\Xhist{en-IV-s33}{33.}{Significance and influence of the Disquisitiones generales}{— 110}
\Xhist{en-IV-s34}{34.}{Bibliographical appendix}{— 119}
\Xhist{en-IV-s35}{}{\textls[100]{Concluding remark}}{— 121}

\par\nobreak\smallskip\noindent\hfill\rule{.25\linewidth}{.3pt}\hfill\null\par\endgroup\endgroup

\par\smallskip \begingroup\NoSourceHead\Needspace{3\baselineskip}\Xleaf{en}{orig}{457}{s457}
\par\noindent[\textit{B.~G.~Teubner's publisher's list omitted, scan leaf~457.}]\par
\clearpage\pdfbookmark[0]{GAUSS AND THE CALCULUS OF VARIATIONS BY OSKAR BOLZA}{en-div-458-0}\hypertarget{en-div-458-0}{}\zlabel{en-div-458-0}\Xleaf{en}{orig}{458}{s458}\NoSourceHead
\begin{center}
\vspace*{.7in}
{\Large GAUSS AND THE CALCULUS OF VARIATIONS}\\[.8in]
BY\\[.8in]
{\large OSKAR BOLZA}
\end{center}
\vfill\noindent{\small X\textsubscript{2} Essay 5.}\hfill{\small 1}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\Xleaf{en}{orig}{460}{V 3}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}\textsc{Gauss}'s connection with the calculus of variations is to be found chiefly in two works: ``\textit{Principia generalia theoriae figurae fluidorum in statu aequilibrii}''\begingroup\GPbothways{en-247}\footnote{Werke, vol. V, p.~29.}\endgroup{} and ``\textit{Disquisitiones generales circa superficies curvas}''\begingroup\GPbothways{en-248}\footnote{Werke, vol. IV, p.~217.}\endgroup. In the first work, \textsc{Gauss} intervened \textls[100]{directly} at an important point in the development of the calculus of variations; in the second, the calculus of variations plays only a subordinate role directly, but the work's \textls[100]{indirect} influence on the calculus of variations was all the greater, since \textsc{Gauss}'s investigations of geodesic lines are intimately bound up with the most fundamental questions of the more recent calculus of variations and in many cases prompted them. There is also an important application of the calculus of variations in the paper ``\textit{Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs- und Abstossungskräfte}''\begingroup\GPbothways{en-249}\footnote{Werke, vol. V, p.~195.}\endgroup, in which \textsc{Gauss} proves an existence theorem in potential theory by a method whose underlying idea is identical to \textsc{Dirichlet}'s principle. The first three parts of the account that follows deal with these three papers in turn. A fourth part then discusses several isolated shorter applications of the calculus of variations that \textsc{Gauss} made from time to time and that were found in his posthumous papers.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup
\emergencystretch=4em\relax\NoSourceHead\Xleaf{en}{orig}{461}{V 4}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\ArithmeticHead{4}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\begin{center}\bfseries
\Xplace{en-V-h1}Part I: The Principia generalia theoriae figurae fluidorum in statu aequilibrii.
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In the memoir \textit{Principia generalia theoriae figurae fluidorum in statu aequilibrii}, the conditions that follow from the vanishing of the first variation for a two-dimensional variational problem with a variable region of integration are stated in full for the first time in the history of the calculus of variations: not only the partial differential equation of the problem but also, in particular, the \textls[100]{boundary condition} that applies at the boundary.

To appreciate the significance of this memoir for the calculus of variations, then, we shall need to begin with a survey of the history of extrema of double integrals before \textsc{Gauss}.

\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-h2}\textls[80]{Section I: Survey of the history of the extrema}\par
\textls[80]{of double integrals before Gauss.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\Xplace{en-V-s1}1. As early as his first fundamental memoir, of 1760/1, \textsc{Lagrange}\begingroup\GPbothways{en-250}\footnote{\textit{Essai d'une nouvelle méthode pour déterminer les maxima et les minima des formules intégrales indéfinies}, Miscell. Taurin., vol. II, 1760–1761, and Oeuvres de \textsc{Lagrange}, vol. I, pp.~353–356.}\endgroup{} had applied his new method of variation to the problem of finding the surface of least area \textls[100]{with a given boundary} and had taken the problem as far as setting up the partial differential equation for minimal surfaces.

To generalize \textsc{Lagrange}'s investigations, \textsc{Euler}\begingroup\GPbothways{en-251}\footnote{Institutiones calculi integralis, vol. III, Appendix de calculo variationum (1770), art. 159–174, Opera, ser. I, vol. 13 (1914), pp.~458–469.}\endgroup{} then made the first attempt at a general theory of extrema of double integrals in 1770. He considers a double integral of the form
\begin{equation*}
J=\iint V(x,y,z,p,q,\ldots)\,dx\,dy,\tag{1}
\end{equation*}
where $z$ is a function of the independent variables $x$, $y$ and
\[
p=\frac{\partial z}{\partial x},\quad q=\frac{\partial z}{\partial y},\quad\ldots,
\]
not, to be sure, with a fixed boundary for the piece of surface sought, but still with a \textls[100]{fixed region of integration}.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{462}{V 5}
\ArithmeticHead{5}{R}{HISTORY OF THE EXTREMA OF DOUBLE INTEGRALS BEFORE GAUSS.}
\noindent\hspace*{\parindent}Since here only the function $z$ has to be varied, while both the limits and the independent variables are left unchanged, \textls[100]{setting up} the first variation of $J$ presents no difficulty. The expression for $\delta J$, found in the usual way, is then transformed, following \textsc{Lagrange}, by means of the formulas underlying integration by parts,
\begin{equation*}
u\frac{\partial v}{\partial x}=\frac{\partial(uv)}{\partial x}-v\frac{\partial u}{\partial x},\quad
u\frac{\partial v}{\partial y}=\frac{\partial(uv)}{\partial y}-v\frac{\partial u}{\partial y},\tag{2}
\end{equation*}
into the form
\begin{equation*}
\delta J=\iint\Omega\omega\,dx\,dy+\iint\left(\frac{\partial A}{\partial x}+\frac{\partial B}{\partial y}\right)dx\,dy.\tag{3}
\end{equation*}
Here $\omega$ is the infinitesimal increment of $z$, and
\begin{equation*}
\left\{\begin{aligned}
&\Omega=N-\frac{\partial P}{\partial x}-\frac{\partial Q}{\partial y}\ldots,\\
&A=P\omega+\ldots,\quad B=Q\omega+\ldots,
\end{aligned}\right.\tag{4}
\end{equation*}
if we write the partial derivatives of $V$ with respect to $z,p,q,\ldots$ as $N,P,Q,\ldots$, in that order.

Carrying out one integration in each term of the second double integral then gives
\begin{equation*}
\iint\left(\frac{\partial A}{\partial x}+\frac{\partial B}{\partial y}\right)dx\,dy=\int A\,dy+\int B\,dx.\tag{5}
\end{equation*}

From the vanishing of $\delta J$ one now concludes that the double integral remaining in $\delta J$ must vanish for an arbitrary choice of $\omega$, which leads first to the partial differential equation of the problem,
\begin{equation*}
\Omega=0,\tag{6}
\end{equation*}
and then to the \textls[100]{boundary equation}
\begin{equation*}
\int A\,dy+\int B\,dx=0.\tag{7}
\end{equation*}

\textsc{Euler} was unable to draw any further conclusions from this equation (7); he says of it\begingroup\GPbothways{en-252}\footnote{\textit{Methodus nova et facilis calculum variationum tractandi}, Novi Comment. Petropol. vol. XVI (1771, 1772, p.~53); reprinted in Institutiones calculi integralis, vol. IV, 3rd ed. (1845), p.~605.}\endgroup:
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{463}{V 6}
\ArithmeticHead{6}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\hspace*{\parindent}``But what each of these terms (namely, of equation (7)) actually means, and to what use they may be put, we cannot yet see at all. This subject, whose first foundations can scarcely be said to have been laid even now, therefore seems to call for the full attention of geometers and a much closer investigation, an undertaking that can scarcely be attempted before some particular cases have been worked out with all care and diligence''.

And even forty years later, another mathematician well versed in the calculus of variations, \textsc{Brunacci}, after reproducing \textsc{Euler}'s investigations in his \textit{Corso di matematica sublime}\begingroup\GPbothways{en-253}\footnote{Vol. IV, Florence 1808, p.~248.}\endgroup{}, breaks out at the very same point with this lament:

``We stand on a shore from which we can see a sea without end, and we cannot yet venture out onto it to make discoveries''.

We are indeed up against one of the main difficulties in the theory of extrema of double integrals, which for nearly sixty years held back the progress of the calculus of variations in this direction and which \textsc{Gauss} was the first to overcome completely\begingroup\GPbothways{en-254}\footnote{We shall not go into a second difficulty connected with integration by parts, which \textsc{Euler} had also already encountered and which was not resolved until \textsc{Poisson}, since it arises only if the second derivatives of $z$ also occur under the integral sign, which is not the case in \textsc{Gauss}'s problem. On this, cf. \textsc{Todhunter}, \textit{A history of the progress of the calculus of variations during the nineteenth century}, Cambridge 1861, art. 27–29.}\endgroup.

\Xplace{en-V-s2}2. Whereas for multidimensional variational problems with a fixed region of integration, \textls[100]{setting up} the first variation presents no difficulty at all and difficulties arise only in \textls[100]{transforming} it by integration by parts, for problems with a \textls[100]{variable region of integration}, or, what comes to the same thing, with variable limits, substantial difficulties arise at once, in setting up the first variation. From the beginning, two essentially different methods were used to overcome them, and these have remained sharply distinct in their subsequent development: the method of varying the limits and the method of varying the independent variables.

What characterizes the method of \textls[100]{varying the limits} is that from the outset it treats the multiple integral as a succession \Xleaf{en}{orig}{464}{V 7}\ArithmeticHead{7}{R}{HISTORY OF THE EXTREMA OF DOUBLE INTEGRALS BEFORE GAUSS.}\nobreak{}of single integrals in a fixed order of integration and varies the unknown functions and the limits, but not the independent variables. By contrast, behind the method of \textls[100]{varying the independent variables}, consciously or not, is the conception of the multiple integral as the limit of a sum; it varies the unknown functions and the independent variables, but not the limits. The method of varying the limits is the more obvious and conceptually simpler one; it is purely analytic in character, and even at an early date it was carried out clearly, precisely, and without error. The method of varying the independent variables, on the other hand, has stayed closer to intuition. Yet from its first appearance in \textsc{Lagrange}'s work, it has been burdened with obscurities and misunderstandings that have often led to outright errors. These disadvantages, however, are offset by decisive advantages: the method of varying the independent variables is not just better suited to treating geometrical problems; one can go so far as to say that the method of varying the limits, at least in the form it took in its historical development, is unfit to give a satisfactory solution to geometrical problems (see No. 5 below).
\endgroup
\begingroup\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{5}
\ArithmeticHead{7}{R}{HISTORY OF THE EXTREMA OF DOUBLE INTEGRALS BEFORE GAUSS.}
\par\Needspace{3\baselineskip}\noindent\hspace*{\parindent}\Xplace{en-V-s3}3. Although \textsc{Gauss} uses the method of varying the independent variables, for completeness we must still say something first about the method of varying the limits. The basic idea of the method appears as early as in a letter from \textsc{Lagrange}\begingroup\GPbothways{en-255}\footnote{Oeuvres de \textsc{Lagrange}, vol. XIV, pp.~147–149.}\endgroup{} to \textsc{Euler} of 20 November 1755, in his solution of the problem of the brachistochrone from a given point to a given curve. Not until seventy years later (1825), however, did \textsc{Ohm}\begingroup\GPbothways{en-256}\footnote{\textsc{Martin Ohm}, \textit{Die Lehre vom Grössten und Kleinsten}, Berlin 1825.}\endgroup{} carry the method through systematically and apply it to double integrals as well. The first thing to stress here is the care that \textsc{Ohm}, unlike his predecessors, takes with his notation. He already uses, for example, a single and a double \textls[100]{substitution sign}—seventeen years before \textsc{Sarrus}—and the limits of definite integrals are always given, as is the
\par\leavevmode \Xleaf{en}{orig}{465}{V 8}
\ArithmeticHead{8}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}order of integration in double integrals. It is largely this care with notation, in turn, that accounts for \textsc{Ohm}'s going considerably further than his predecessors \textsc{Euler} and \textsc{Lagrange} in varying double integrals.

\textsc{Ohm} bases his investigations on \textsc{Euler}'s view of variation as differentiation with respect to a parameter. Accordingly, in the double integral to be varied,
\begin{equation*}
J=\int_{x_0}^{x_1}\left(\int_{y_0(x)}^{y_1(x)}V\left(x,y,z,\frac{\partial z}{\partial x},\frac{\partial z}{\partial y},\ldots\right)dy\right)dx,\tag{8}
\end{equation*}
the quantities
\[
z(x,y),\quad y_0(x),\quad y_1(x),\quad x_0,\quad x_1
\]
are replaced by functions of a parameter $\varkappa$,
\[
\bar z(x,y,\varkappa),\quad\bar y_0(x,\varkappa),\quad\bar y_1(x,\varkappa),\quad\bar x_0(\varkappa),\quad\bar x_1(\varkappa),
\]
which reduce to the former quantities for $\varkappa=0$. The resulting integral $\bar J$ is then differentiated with respect to $\varkappa$, and then we set $\varkappa=0$. Two applications of the rule for differentiating a definite integral with respect to a parameter give the following \textls[100]{first fundamental formula of \textsc{Ohm}}\begingroup\GPbothways{en-257}\footnote{\textsc{Ohm}, loc. cit. 7), pp.~121, 122. \textsc{Ohm} himself derives formula (9) by applying twice the corresponding formula for single integrals that he had proved earlier.}\endgroup:
\begin{equation*}
\begin{aligned}
\delta J={}&\int_{x_0}^{x_1}\int_{y_0}^{y_1}\delta V\,dy\,dx
+\int_{x_0}^{x_1}\delta y_1\Big|^{y_1}V\,dx-\int_{x_0}^{x_1}\delta y_0\Big|^{y_0}V\,dx\\
&+\delta x_1\Big|^{x_1}\int_{y_0}^{y_1}V\,dy-\delta x_0\Big|^{x_0}\int_{y_0}^{y_1}V\,dy.
\end{aligned}\tag{9}
\end{equation*}

We have used the single substitution symbol here in the form familiar from the \textsc{Lindelöf-Moigno} textbook\begingroup\GaussNewcommand{\thefootnote}{8a)}\begingroup\GPbothways{en-258}\footnote{\textsc{F. Moigno, L. Lindelöf}, \textit{Leçons sur le calcul différentiel et intégral}, IV, Calcul des Variations, Paris 1861.}\endgroup\endgroup\setcounter{footnote}{8}, and the symbol $\delta$ generally denotes the operation
\[
\delta\varphi=\left(\frac{\partial\bar\varphi}{\partial\varkappa}\right)_{\varkappa=0}.
\] \Xleaf{en}{orig}{466}{V 9}\ArithmeticHead{9}{R}{HISTORY OF THE EXTREMA OF DOUBLE INTEGRALS BEFORE GAUSS.}\nobreak{}Formula (9) solved the problem of \textls[100]{setting up} the first variation for double integrals with variable limits.

\Xplace{en-V-s4}4. Almost more important is the \textls[100]{transformation} that \textsc{Ohm} now carries out on the double integral appearing in formula (9), after first bringing it into the form (3). — The main difficulty in drawing further conclusions from equation (7) had been that the two single integrals on the left are taken with respect to different variables and between different limits. To remedy this, \textsc{Ohm} uses the following formula, which follows directly from the rule for differentiating a definite integral with respect to a parameter:
\begin{equation*}
\int_{y_0}^{y_1}\frac{\partial A(x,y)}{\partial x}\,dy
=\frac{d}{dx}\int_{y_0}^{y_1}A(x,y)\,dy-A(x,y_1)\frac{dy_1}{dx}+A(x,y_0)\frac{dy_0}{dx}.\tag{10}
\end{equation*}
In place of \textsc{Euler}'s formula (5) we thus get
\begin{equation*}
\int_{x_0}^{x_1}\int_{y_0}^{y_1}\left(\frac{\partial A}{\partial x}+\frac{\partial B}{\partial y}\right)dy\,dx
=\Big|_{x_0}^{x_1}\int_{y_0}^{y_1}A\,dy+\int_{x_0}^{x_1}\Big|_{y_0}^{y_1}\left(B-A\frac{dy}{dx}\right)dx,\tag{11}
\end{equation*}
where, for brevity, we have used both \textsc{Cauchy}'s double substitution sign and \textsc{Lindelöf}'s notation
\begin{equation*}
\Big|_{y_0}^{y_1}A\frac{dy}{dx}=\frac{dy_1}{dx}\Big|^{y_1}A-\frac{dy_0}{dx}\Big|^{y_0}A.\tag{12}
\end{equation*}

Applying formula (11) to the double integral in (9) gives, in the simplest case, where the integral $J$ contains no derivatives of the function $z$ higher than the first, the following \textls[100]{second fundamental formula of \textsc{Ohm}}\begingroup\GPbothways{en-259}\footnote{\textsc{Ohm}, loc. cit. 7), p.~306; \textsc{Todhunter} had already drawn attention to \textsc{Ohm}'s formula (13), loc. cit. 5), p.~32.}\endgroup:
\begin{equation*}
\begin{aligned}
\int_{x_0}^{x_1}\int_{y_0}^{y_1}\delta V\,dy\,dx
={}&\int_{x_0}^{x_1}\int_{y_0}^{y_1}\left(N-\frac{\partial P}{\partial x}-\frac{\partial Q}{\partial y}\right)\omega\,dy\,dx\\
&+\Big|_{x_0}^{x_1}\int_{y_0}^{y_1}P\omega\,dy+\int_{x_0}^{x_1}\Big|_{y_0}^{y_1}\left(Q-P\frac{dy}{dx}\right)\omega\,dx.
\end{aligned}\tag{13}
\end{equation*}
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{467}{V 10}
\ArithmeticHead{10}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\hspace*{\parindent} The expression we now get for $\delta J$ by combining (9) and (13) has the following two properties:

1) The integrations and substitutions are carried out in the same fixed order in every term of $\delta J$.

2) No term contains, under an integral sign, a partial derivative of $\omega$ taken with respect to the variable of integration.

Those, however, are precisely the two characteristics of the normal form to which \textsc{Sarrus}, in his prize memoir\begingroup\GPbothways{en-260}\footnote{\textit{Recherches sur le calcul des variations}, submitted in 1842, but not published until 1848, in the Mémoires présentés par divers savants à l’Académie des Sciences (Paris), vol. X, pp.~1–128.}\endgroup, reduced the first variation of an arbitrary $n$-fold integral. With formulas (9) and (13), then, \textsc{Ohm} had already anticipated \textsc{Sarrus}'s results for the simplest type of double integral.

This had brought \textsc{Ohm} very close to deriving the ``boundary conditions''; the last step, however, he did not take: to formulate a ``fundamental lemma'' that would have allowed him to draw all the conclusions from the vanishing of the first variation. To be sure, he did investigate this question as well, but his investigations led to no satisfactory result\begingroup\GPbothways{en-261}\footnote{\textsc{Ohm}, loc. cit. 7), pp.~75–80; the general theorem on p.~79 is incorrect.}\endgroup. — In his great prize memoir (1842), \textsc{Sarrus} then extended the same method of varying the limits to arbitrary multiple integrals, systematically and with the greatest consistency, and brought the theory as a whole to completion only with his ``general fundamental lemma''\begingroup\GPbothways{en-262}\footnote{\textsc{Sarrus}, loc. cit. 10), pp.~55–84.}\endgroup. The contemporary prize memoir by \textsc{Delaunay}\begingroup\GPbothways{en-263}\footnote{\textit{Mémoire sur le calcul des variations}, submitted in 1842, published in 1843 in the Journal de l’École Polytechnique, no. 29, pp.~37–120.}\endgroup{} likewise uses the method of varying the limits, as do the two most important nineteenth-century textbooks on the calculus of variations, those of \textsc{Jellett}\begingroup\GaussNewcommand{\thefootnote}{13a)}\begingroup\GPbothways{en-264}\footnote{\textsc{J. H. Jellett}, \textit{An elementary treatise on the calculus of variations}, Dublin 1850; translated into German by \textsc{C. H. Schnuse}, Braunschweig 1860.}\endgroup\endgroup\setcounter{footnote}{13} and \textsc{Lindelöf-Moigno}\GPalsoat{en-258}{\textsuperscript{8a)}}, the former following \textsc{Delaunay} and the latter \textsc{Sarrus}.
\endgroup
\begingroup\NoSourceHead
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{13}
\ArithmeticHead{10}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\par\Needspace{3\baselineskip}\noindent\hspace*{\parindent}\Xplace{en-V-s5}5. The method of varying the limits, as developed by \textsc{Ohm} and \textsc{Sarrus}, leaves nothing to be
\par\leavevmode \Xleaf{en}{orig}{468}{V 11}
\ArithmeticHead{11}{R}{HISTORY OF THE EXTREMA OF DOUBLE INTEGRALS BEFORE GAUSS.}\nobreak{}desired in clarity and simplicity. But it has a weakness that we alluded to above (No. 2) and that comes to light as soon as one tries to apply the method to geometric problems. Just look, for example, at the positively monstrous formulas that \textsc{Sarrus}\begingroup\GPbothways{en-265}\footnote{\textsc{Sarrus}, loc. cit. 10), pp.~102–114.}\endgroup{} needs to deal with the simple problem of the solid of greatest volume for a given surface area.

The reason for this weakness, it seems to me, is that the problem the \textsc{Ohm-Sarrus} method solves is in general of no interest to geometry, whereas, conversely, the problems that are of interest to geometry do not fall under the \textsc{Ohm-Sarrus} theory. For the region of integration of the integral (8) is the region of the $x,y$-plane enclosed on the one hand by the straight lines $AB$: $x=x_0$, $CD$: $x=x_1$ and on the other by the two curves $AC$: $y=y_0(x)$, $BD$: $y=y_1(x)$, where we assume that $x_0<x_1$ and $y_0(x)\EqualAboveLess y_1(x)$ for $x_0\EqualAboveLess x\EqualAboveLess x_1$. We will call such a region an ``elementary region'' for short.

Then the region of integration for the varied integral $\bar J$ is also an elementary region $\bar A\bar C\bar D\bar B$, and the problem that the method of varying the limits sets out to solve can be stated in geometric terms as follows (in the case of the double integral):

Among all pieces of surface $z=z(x,y)$ whose projections onto the $x,y$-plane are elementary regions, find the one that gives an extremum for the double integral $J$.

But from the geometric point of view this restriction to elementary regions seems quite unnatural and contrived, and is likely to turn up only in the rarest cases in a problem that arises from geometry itself.

One can now try to remedy this defect by requiring that, in the elementary region, the points $A$ and $B$ coincide, as do $C$ and $D$, and that in addition the two curves $y=y_0(x)$ and $y=y_1(x)$ be tangent to the ordinates $x=x_0$ and $x=x_1$ at the points $A=B$ and $C=D$, respectively, with the analogous requirements for the varied curves.

The trouble then is that the derivatives $dy_0/dx$ and $dy_1/dx$ become infinite at the values $x=x_0$ and $x=x_1$. This does not yet come into play 
\Xleaf{en}{orig}{469}{V 12}
\ArithmeticHead{12}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}in deriving formula (9), but it invalidates the transformation of the first variation by integration by parts — at least in the form in which \textsc{Ohm}, \textsc{Sarrus}, and \textsc{Delaunay} used it. This is an objection that makes even the otherwise excellent textbooks of \textsc{Jellett} and \textsc{Lindelöf-Moigno} seem unsatisfactory as far as geometric applications of the calculus of variations are concerned.

The solution to this difficulty comes, on the one hand, from introducing the notion of a line integral and, on the other, from the method of varying the independent variables, to which we now turn.

\Xplace{en-V-s6}6. The method of \textls[100]{varying the independent variables} follows directly from the definition of the $\delta$-algorithm that \textsc{Lagrange}\begingroup\GPbothways{en-266}\footnote{\textsc{Lagrange}, loc. cit. 1), p.~336. It should be pointed out, however, that \textsc{Lagrange} did not yet vary the variable $x$ in his first communications \textls[100]{by letter} to \textsc{Euler} about his discovery, in 1755; cf. \textsc{Lagrange}, loc. cit. 6), pp.~140, 148.}\endgroup{} gave, initially for single integrals, in his first publication (1760/1) on the calculus of variations:

Here $Z$ stands for an arbitrary function of the variables $x,y,z$ and a number of their \textls[100]{differentials}, and $\delta Z$ is then defined as the differential of this function $Z$ with respect to the quantities $x,y,z,dx,dy,dz,d^2x,d^2y,d^2z,\ldots$, regarded as independent variables. To this are added the equations
\[
\begin{gathered}
\delta\!\int Z=\int\delta Z,\\
\delta dx=d\delta x,\quad\delta d^2x=d^2\delta x,\quad\ldots.
\end{gathered}
\]

There is no doubt that \textsc{Lagrange} thought of the variables $x,y,z$ here as functions of an independent auxiliary variable, which he left unspecified and which we will call $t$, although he never said so explicitly. Strictly speaking, then, one cannot yet speak of \textsc{Lagrange} varying the \textls[100]{independent} variables, since for him $x,y,z$ are on an equal footing and the true independent variable $t$ is not varied.

Things are already somewhat different with \textsc{Euler}\begingroup\GPbothways{en-267}\footnote{\textsc{Euler}, loc. cit. 2), Art. 1–174.}\endgroup, who in the \textit{Institutiones calculi integralis} (1770) gave a detailed and systematic account and \Xleaf{en}{orig}{470}{V 13}\ArithmeticHead{13}{R}{HISTORY OF THE EXTREMA OF DOUBLE INTEGRALS BEFORE GAUSS.}\nobreak{}further development of \textsc{Lagrange}'s method of variation. Unlike \textsc{Lagrange}, he takes the integral to be varied, in the simplest case, in the form
\[
\begin{gathered}
U=\int V(x,y,p,q,\ldots)\,dx,\\
p=\frac{dy}{dx},\quad q=\frac{dp}{dx},\quad\ldots;
\end{gathered}
\]
the variable $x$ thus figures so plainly as the independent variable that one may quite properly speak of \textsc{Euler} varying the \textls[100]{independent} variables, even though he himself may have thought of $x$ and $y$ as functions of an auxiliary variable, as there are various indications that he did.

Now \textsc{Euler} did try to give \textsc{Lagrange}'s algorithm more concrete content by interpreting the process of variation geometrically, but he also encouraged a purely mechanical application of the $\delta$-process, as when, for example, he writes without any further justification
\[
\delta U=\int\delta(V\,dx)=\int(\delta V\,dx+V\delta dx),
\]
or when he justifies the equation
\[
\delta\left(\frac{dy}{dx}\right)=\frac{dx\,\delta dy-dy\,\delta dx}{dx^2}
=\frac{d\delta y}{dx}-\frac{dy}{dx}\frac{d\delta x}{dx}
\]
in these words\begingroup\GPbothways{en-268}\footnote{\textsc{Euler}, loc. cit. 2), Art. 45.}\endgroup: ``The required variation $\delta p$ is found by the familiar rules of differentiation, provided that in place of the differentiation sign $\partial$ one writes the variation sign $\delta$''. This literal, purely mechanical application of \textsc{Lagrange}'s definition of the $\delta$-algorithm — for which we will use the term ``\textit{formal variation}'' from now on — later appeared quite undisguised in \textsc{Lacroix}\begingroup\GPbothways{en-269}\footnote{\textit{Traité du calcul différentiel et du calcul intégral}, vol. II, 2nd ed., Paris 1814. Cf. in particular Arts. 845, 861, 862.}\endgroup{}: the meaning of the operation had disappeared entirely behind the algorithm, and no reference to an auxiliary variable could be made out any longer. From there it went on to exert the most pernicious influence on the further development of the calculus of variations. For this literal application of \textsc{Lagrange}'s definition of the $\delta$-algorithm \Xleaf{en}{orig}{471}{V 14}\ArithmeticHead{14}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}when the independent variables are varied as well is \textls[100]{wrong}, as a direct application to the second derivative $d^2y/dx^2$ already shows. Carried through consistently, it was bound sooner or later to lead to wrong results, as in fact happened with the variation of double integrals.
\endgroup
\begingroup\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{18}
\ArithmeticHead{14}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\par\Needspace{3\baselineskip}\noindent\hspace*{\parindent}\Xplace{en-V-s7}7. The first attempt to apply the method of varying the independent variables to two-dimensional problems was made by \textsc{Euler}\begingroup\GPbothways{en-270}\footnote{\textsc{Euler}, loc. cit. 2), Art. 141–149.}\endgroup{} (1770). He interprets the process of variation geometrically: the variables $x,y,z$, taken as the rectangular coordinates of a point on a surface $z=z(x,y)$, are given infinitely small increments $\delta x$, $\delta y$, $\delta z$, which are functions of the two independent variables $x,y$. This gives a surface infinitely close to the first and pairs the point $x,y,z$ on the original surface with the point $x+\delta x$, $y+\delta y$, $z+\delta z$ on the second. The first thing to do is to compute the variation of the partial derivatives
\[
p=\frac{\partial z}{\partial x},\quad q=\frac{\partial z}{\partial y}.
\]
From the meaning of $\delta p$, \textsc{Euler} concludes that
\[
\delta p=\frac{\partial(z+\delta z)}{\partial(x+\delta x)}-\frac{\partial z}{\partial x}
=\frac{\partial z+\partial\delta z}{\partial x+\partial\delta x}-\frac{\partial z}{\partial x}
\]
and, neglecting infinitely small quantities of higher order, finds
\begin{equation*}
\delta p=\frac{\partial\delta z}{\partial x}-p\frac{\partial\delta x}{\partial x}\tag{14}
\end{equation*}
and the analogous formula for $\delta q$. This is the same result that would follow from a purely mechanical application of the $\delta$-algorithm according to the formula
\[
\delta\left(\frac{\partial z}{\partial x}\right)
=\frac{\partial x\,\delta\partial z-\partial z\,\delta\partial x}{\partial x^2},
\]
using the equations $\delta\partial x=\partial\delta x$, $\delta\partial z=\partial\delta z$,
\par\leavevmode \Xleaf{en}{orig}{472}{V 15}
\ArithmeticHead{15}{R}{HISTORY OF THE EXTREMA OF DOUBLE INTEGRALS BEFORE GAUSS.}\nobreak{}and in fact \textsc{Lagrange}\begingroup\GPbothways{en-271}\footnote{Oeuvres de \textsc{Lagrange}, vol. XI, p.~105: ``We will get, on differentiating'' (namely, with the symbol $\delta$).}\endgroup{} and \textsc{Lacroix}\begingroup\GPbothways{en-272}\footnote{\textsc{Lacroix}, loc. cit. 18), Art. 861: ``differentiating these fractions in the usual way, and changing a $d$ into a $\delta$''.}\endgroup{} later derived formula (14) in just this way.

From the formulas for $\delta p$ and $\delta q$, \textsc{Euler} then derives the variations of the second partial derivatives, writing the latter as
\[
r=\frac{\partial p}{\partial x},\quad s=\frac{\partial p}{\partial y}=\frac{\partial q}{\partial x},\quad t=\frac{\partial q}{\partial y}.
\]

The variation of $\delta s$ can be found in two different ways, but they lead to different results. To clear up the contradiction, \textsc{Euler} now tries to show that \textls[100]{$\delta x$ may depend only on $x$, and $\delta y$ only on $y$}. Under this special assumption the two different values of $\delta s$ then coincide.

But \textsc{Euler} himself is not quite sure of this; he writes: ``But we can best deal with all doubts in this investigation by assigning variations to the quantity $z$ alone, leaving the other two, $x$ and $y$, entirely unchanged, so that both $\delta x=0$ and $\delta y=0$''. To be on the safe side, then, in his further treatment of double integrals, which we have already discussed in No. 1, he gives up varying the independent variables $x,y$ and varies only the function $z$; and he kept to this in his later paper\begingroup\GPbothways{en-273}\footnote{\textsc{Euler}, loc. cit. 3).}\endgroup{} of 1771. Of course, since he does not vary the limits either, this leaves him no way into problems with a variable region of integration, for which, in any case, the time was not yet ripe. —

The reasoning by which \textsc{Euler} tries to show that one must assume that $\delta x$ depends only on $x$ and $\delta y$ only on $y$ does not hold up, and the real reason for the contradiction between the two expressions for $\delta s$ is that \textsc{Euler}'s formulas for $\delta p$ and $\delta q$ are already wrong. The error in \textsc{Euler}'s reasoning was not uncovered until \textsc{M. Ostrogradsky}\begingroup\GPbothways{en-274}\footnote{\textit{Mémoire sur le calcul des variations des intégrales multiples}, Journal für r. u. a. Math., vol. 15 (1836), p.~334.}\endgroup{} did so (1834).

This also confirms that what we called ``formal variation'' above, the purely mechanical application of the $\delta$-algorithm when the independent variables are varied at the same time, can in some circumstances lead to outright false \Xleaf{en}{orig}{473}{V 16}\ArithmeticHead{16}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}results, and is therefore an inadmissible operation unless the limits of its applicability are precisely established.

\Xplace{en-V-s8}8. After this first unsuccessful attempt by \textsc{Euler}, it was forty years before the problem of varying double integrals with a variable region of integration was taken up again, and it was \textsc{Lagrange}\begingroup\GPbothways{en-275}\footnote{Oeuvres de \textsc{Lagrange}, vol. XI, pp.~103–110.}\endgroup{} himself who took it up, in a short digression on the calculus of variations in the second edition of the \textit{Mécanique analytique} (1811).

The problem is to compute the first variation of the double integral
\[
J=\iint V(x,y,z,p,q,\ldots)\,dx\,dy
\]
when $x,y,z$ are varied together. \textsc{Lagrange} makes the same special assumption as \textsc{Euler}, that $\delta x$ depends only on $x$ and $\delta y$ only on $y$, so that
\begin{equation*}
\frac{\partial\delta x}{\partial y}=0,\quad\frac{\partial\delta y}{\partial x}=0.\tag{15}
\end{equation*}
He does not, however, claim that this restriction is necessary; he makes it only ``to simplify the calculation''. The first thing to do, once again, is to compute $\delta p$ and $\delta q$. After deriving \textsc{Euler}'s formula (14) for $\delta p$ by ``formal variation'', as mentioned above, \textsc{Lagrange} recasts it by adding the term
\[
-q\frac{\partial\delta y}{\partial x},
\]
which vanishes under the special assumption (15). This gives him, for $\delta p$ and $\delta q$, the expressions
\begin{equation*}
\left\{\begin{aligned}
\delta p&=\frac{\partial\omega}{\partial x}+\frac{\partial p}{\partial x}\delta x+\frac{\partial q}{\partial x}\delta y,\\
\delta q&=\frac{\partial\omega}{\partial y}+\frac{\partial p}{\partial y}\delta x+\frac{\partial q}{\partial y}\delta y,
\end{aligned}\right.\tag{16}
\end{equation*}
where now
\begin{equation*}
\omega=\delta z-p\delta x-q\delta y.\tag{17}
\end{equation*}

From the formulas for $\delta p$ and $\delta q$ he then derives very simple, transparent expressions for the variations of the higher derivatives of $z$, with which \Xleaf{en}{orig}{474}{V 17}\ArithmeticHead{17}{R}{HISTORY OF THE EXTREMA OF DOUBLE INTEGRALS BEFORE GAUSS.}\nobreak{}he can now put $\delta V$ in the simple form
\begin{equation*}
\delta V=\frac{\partial V}{\partial x}\delta x+\frac{\partial V}{\partial y}\delta y+N\omega
+P\frac{\partial\omega}{\partial x}+Q\frac{\partial\omega}{\partial y}+\ldots.\tag{18}
\end{equation*}

Next, without further explanation and so presumably relying on ``formal variation'', \textsc{Lagrange} gives the following expression for the variation of the integral $J$:
\begin{equation*}
\delta J=\iint\delta(V\,dx\,dy)=\iint(dx\,dy\,\delta V+V\delta(dx\,dy)).\tag{19}
\end{equation*}

The next difficulty is to compute $\delta(dx\,dy)$. Here \textsc{Lagrange} goes back to the geometric meaning of $dx\,dy$ as the area of the rectangle whose vertices have coordinates
\[
x,\ y;\quad x+dx,\ y;\quad x,\ y+dy;\quad x+dx,\ y+dy,
\]
and finds
\begin{equation*}
\delta(dx\,dy)=\left(\frac{\partial\delta x}{\partial x}+\frac{\partial\delta y}{\partial y}\right)dx\,dy.\tag{20}
\end{equation*}

Formula (19) now becomes
\begin{equation*}
\begin{aligned}
\delta J={}&\iint\left(\delta V-\frac{\partial V}{\partial x}\delta x-\frac{\partial V}{\partial y}\delta y\right)dx\,dy\\
&+\iint\left(\frac{\partial(V\delta x)}{\partial x}+\frac{\partial(V\delta y)}{\partial y}\right)dx\,dy;
\end{aligned}\tag{21}
\end{equation*}
here, just as in (18), before differentiating with respect to $x$ and $y$, we are to think of the quantities $z,p,q,\ldots$ as already substituted as functions of $x,y$ in $V$.

In the method of varying the independent variables, this formula is the counterpart of \textsc{Ohm}'s fundamental formula (9); we will call it \textsc{Lagrange}'s \textls[100]{fundamental formula}. It was later generalized to $n$-fold integrals by \textsc{Ostrogradsky}\begingroup\GPbothways{en-276}\footnote{\textsc{Ostrogradsky}, loc. cit. 23), pp.~339, 340.}\endgroup{} (1834) and \textsc{G. M. Pagani}\begingroup\GPbothways{en-277}\footnote{\textit{Résolution d'un problème relatif au calcul des variations}, Journal für r. u. a. Mathematik, vol. 15 (1836), pp.~84~ff., especially p.~92.}\endgroup{} (1834).

Substituting the value (18) of $\delta V$ and using formulas (2) now gives, for $\delta J$, the \textls[100]{final result}\begingroup\GPbothways{en-278}\footnote{Incidentally, \textsc{Lagrange} does not write this final result down explicitly at all, any more than he gives the explicit formula (21); he is content to indicate the course of the calculation that leads to it.}\endgroup:
\begin{equation*}
\delta J=\iint\Omega\omega\,dx\,dy+\iint\left(\frac{\partial(A+V\delta x)}{\partial x}+\frac{\partial(B+V\delta y)}{\partial y}\right)dx\,dy,\tag{22}
\end{equation*}
\Xleaf{en}{orig}{475}{V 18}
\ArithmeticHead{18}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{} where the quantities $\Omega,A,B,\omega$ are defined by equations (4) and (17).

Formula (22) is the exact analog of a corresponding formula proved by \textsc{Euler}\begingroup\GPbothways{en-279}\footnote{\textsc{Euler}, loc. cit. 2), Art. 86.}\endgroup{} for single integrals, which presumably served as a guide to \textsc{Lagrange} in his investigation, particularly in deriving formulas (16).

\textsc{Lagrange} did not pursue the second double integral in (22) any further; it is enough for him to establish that it vanishes when the boundary is fixed, since his sole aim in the whole derivation is to prove that varying $x,y,z$ together leads to the same partial differential equation as varying $z$ alone.
\endgroup
\begingroup\NoSourceHead
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{28}
\ArithmeticHead{18}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\par\Needspace{3\baselineskip}\noindent\hspace*{\parindent}\Xplace{en-V-s9}9. \textsc{Lagrange} had derived formula (16) for $\delta p$ and $\delta q$, and with it the final result (22), only under the restrictive assumption (15), which is quite foreign to the problem itself; moreover, he had used the questionable operation of ``formal variation''. This gap was filled soon afterward (1816) by \textsc{Poisson}\begingroup\GPbothways{en-280}\footnote{\textit{Sur le calcul des variations, relativement aux intégrales multiples}, Bulletin des Sciences, par la Société Philomatique de Paris, year 1816, pp.~82–86; reproduced in \textsc{Lacroix}, \textit{Traité etc.}, vol. III (1819), pp.~717–721.}\endgroup. He begins, like \textsc{Lagrange}, by deriving formula (19) by ``formal variation''. But then, in place of $x,y$, he introduces two auxiliary variables $u,v$ as the independent variables. This makes $z$ and the partial derivatives
\[
p=\frac{\partial z}{\partial x},\quad q=\frac{\partial z}{\partial y}
\]
functions of $u,v$ as well. The functions $x,y,z$ of $u,v$ are now varied, while $u,v$ are left unvaried. The variations of $\delta p$ and $\delta q$ are then found first as functions of $u,v$ and then, on going back from the variables $u,v$ to the original variables $x,y$, as functions of $x,y$. The simplest way to do this is to set $x=u$, $y=v$ at once, which is no restriction on generality. As a result \textsc{Poisson} finds \textsc{Lagrange}'s expressions (16) for $\delta p$ and $\delta q$,
\par\leavevmode \Xleaf{en}{orig}{476}{V 19}
\ArithmeticHead{19}{R}{HISTORY OF THE EXTREMA OF DOUBLE INTEGRALS BEFORE GAUSS.}\nobreak{}which have now been shown to be not merely valid under the restrictive assumption (15), but \textls[100]{valid in full generality}.

At the same time this confirmed the formula (20) that \textsc{Lagrange} had found by a geometric infinitesimal argument for the variation of the area element, which now takes the form
\[
dx\,dy=\left(\frac{\partial x}{\partial u}\frac{\partial y}{\partial v}-\frac{\partial x}{\partial v}\frac{\partial y}{\partial u}\right)du\,dv.
\]

But the fundamental importance of \textsc{Poisson}'s paper goes well beyond these improvements on \textsc{Lagrange}'s investigations, for it gives us the means to compute the variation of the double integral entirely without the questionable operation of ``formal variation''. In this first paper \textsc{Poisson} did not, it is true, yet use these means in deriving equation (19). But, to anticipate, we should mention here that in his later major paper ``\textit{Mémoire sur le calcul des variations}''\begingroup\GPbothways{en-281}\footnote{Mémoires de l'Académie royale des Sciences de l'Institut de France, vol. XII (1833), pp.~287–293. The paper is dated 10 November 1831.}\endgroup{} (1831) he removed this last trace of ``formal variation'' as well, by introducing the independent variables $u,v$ directly into the integral $J$. It then becomes
\begin{equation*}
J=\iint V\left(\frac{\partial x}{\partial u}\frac{\partial y}{\partial v}-\frac{\partial x}{\partial v}\frac{\partial y}{\partial u}\right)du\,dv,\tag{24}
\end{equation*}
taken over a certain region in the domain of the variables $u,v$. Now $x,y,z$ are replaced by $x+\delta x$, $y+\delta y$, $z+\delta z$, where $\delta x$, $\delta y$, $\delta z$ are arbitrary infinitely small functions of $u,v$, while $u,v$ are restricted to the same region as in the integral $J$. This makes it possible to pass from a given piece of surface to any neighboring one without changing the region of integration. In varying $J$ we therefore no longer have to vary either the limits or the independent variables, but only the functions $x,y,z$, which no longer presents any conceptual difficulties.

This finally disposed of the difficulties and ambiguities that went with varying the independent variables, though 
\Xleaf{en}{orig}{477}{V 20}
\ArithmeticHead{20}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}only by doing away with the whole notion of varying the independent variables.

\textsc{Poisson}, too, did not go into the difficulties of integration by parts in his paper of 1816. He is content with \textsc{Euler}'s equation (5), and the problem of the boundary condition remained unsolved.

A striking light is thrown on the gap that still remained by the discussion prompted by a problem that \textsc{Gergonne} set in that same year, 1816\begingroup\GPbothways{en-282}\footnote{Annales de Mathématiques pures et appliquées, vol. VII (1816/7), pp.~99, 148–155, 283–287, and the footnote on pp.~284/5.}\endgroup: Cut a cube into two parts in such a way that the cutting surface passes through two nonparallel diagonals of two opposite faces of the cube and has the least possible area. \textsc{Tédénat}\begingroup\GaussNewcommand{\thefootnote}{31a)}\begingroup\GPbothways{en-283}\footnote{Ibid., p.~283.}\endgroup\endgroup\setcounter{footnote}{31} offered a helicoid as the solution. \textsc{Gergonne} voices doubts about the correctness of this solution. But he did not yet have the means to prove directly that it was wrong, since even for this simplest example one could imagine, which could be dealt with without varying the limits\begingroup\GPbothways{en-284}\footnote{Cf. the remarks of \textsc{H. A. Schwarz} on \textsc{Gergonne}'s problem, Monatsberichte der Berliner Akademie, 1872, pp.~3~ff., Gesammelte Abhandlungen, vol. I, pp.~126–129.}\endgroup, he did not know the boundary condition: along the parts of its boundary that are not prescribed, the required surface must meet the walls of the cube at right angles.

\begin{center}
\Xplace{en-V-h5}\textls[100]{Section II: The “Principia generalia theoriae figurae fluidorum}\par
\textls[100]{in statu aequilibrii.”}
\end{center}

\Xplace{en-V-s10}10. The two fundamental formulas (9) and (13) of \textsc{Ohm}, on the one hand, and \textsc{Lagrange}'s formula (22), proved by \textsc{Poisson}, on the other, mark the farthest points the theory of the variation of multiple integrals had reached when \textsc{Gauss} took a hand in the calculus of variations with his paper \textit{Principia generalia theoriae figurae fluidorum in statu aequilibrii}\begingroup\GPbothways{en-285}\footnote{Presented to the Göttingen Society of Sciences on 28 September 1829, published separately in 1830 and in the Commentationes societatis regiae scientiarum Gottingensis recentiores, vol. VII (1832), Class. math. pp.~39–88; Werke, vol. V, pp.~29–77.}\endgroup. In this paper \textsc{Gauss} derives from the principle of virtual displacements the following condition for the equilibrium \Xleaf{en}{orig}{478}{V 21}\ArithmeticHead{21}{R}{GAUSS’S PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}\nobreak{}of a homogeneous, incompressible liquid whose freedom of motion is limited by a fixed rigid body (the vessel) and whose particles are subject, in addition to gravity, both to their mutual attraction and to the attraction of the particles of the vessel:

Let $s$ denote the volume of the liquid, $T$ the area of the part of the liquid's surface that touches the vessel, $U$ the area of the other (free) part of its surface, $z$ the vertical distance of a point of the liquid above a fixed horizontal plane, and finally $\alpha$, $\beta$ two positive physical constants. Then, at equilibrium, the expression
\begin{equation*}
W=\int z\,ds+(\alpha^2-2\beta^2)T+\alpha^2U\tag{25}
\end{equation*}
must be a minimum among all infinitely small changes in the shape of the liquid that are compatible with the shape of the vessel and leave the liquid's volume unchanged.

If, with \textsc{Gauss}, we assume that the free surface of the liquid, which, like its area, is denoted by $U$, can be represented in rectangular coordinates in the form $z=z(x,y)$, and if we make the same assumption for the wall of the vessel and write its equation as $z=g(x,y)$, then $W$ can be expressed as the following sum of double integrals
\begin{equation*}
\begin{aligned}
W={}&\tfrac12\iint[z^2-g^2(x,y)]\,dx\,dy\\
&+(\alpha^2-2\beta^2)\iint\sqrt{1+g_x^2+g_y^2}\,dx\,dy\\
&+\alpha^2\iint\sqrt{1+p^2+q^2}\,dx\,dy,
\end{aligned}\tag{26}
\end{equation*}
while the given volume is expressed by
\begin{equation*}
s=\iint[z-g(x,y)]\,dx\,dy.\tag{27}
\end{equation*}
Here the region of integration is the projection $\mathfrak{A}$ of the free surface $U$ onto the $x,y$-plane.

So this is a \textls[100]{two-dimensional isoperimetric problem with a variable region of integration}, and if \textsc{Gauss} had wanted to use his predecessors' results (assuming he knew them), he could have computed $\delta W$ and $\delta s$ \Xleaf{en}{orig}{479}{V 22}\ArithmeticHead{22}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}starting from the formulas (9) and (13) already available in \textsc{Ohm}, or from \textsc{Lagrange}'s formula (22).

But \textsc{Gauss} did not take this route. He seems not to have known of \textsc{Ohm}'s investigations, as one may perhaps infer from the following sentence (Art. 20): ``But since the calculus of variations of double integrals has so far been little developed for the case in which the limits too must be treated as variable, we must go a little deeper into this delicate inquiry'', as well as from the following passage, in which \textsc{Gauss} gives preference to the method of varying the independent variables over the method of varying the limits (Art. 21): ``If it were enough to consider only changes in which the boundary $P$ always remained unchanged, or at least remained in the same vertical surface, then obviously only the third coordinate $z$ would have to be varied, and the problem would be much easier; but since we must deal with the problem in full generality, considering the variability of the limits in this way of proceeding would lead us into awkward complications and spoil the elegance of the argument. It will therefore be better to vary all three coordinates from the very outset''.

But \textsc{Gauss} makes no use of \textsc{Lagrange}'s formulas (21) and (22) either. Instead, independently of all previous investigations on the variation of double integrals and setting aside the whole apparatus of the $\delta$-algorithm, he chose to compute the variation of these quantities directly from the geometric meaning of the integrals $U$, $T$, $s$, $\int z\,ds$.

Let us now look in detail at how \textsc{Gauss} solves the variational problem he set himself. We will distinguish three stages, corresponding to the main difficulties we have encountered in the history of extrema of double integrals before \textsc{Gauss}:
\par\noindent\hspace*{\parindent}A) Setting up the first variation,
\par\noindent\hspace*{\parindent}B) Transformation of the first variation by integration by parts,
\par\noindent\hspace*{\parindent}C) Derivation of the partial differential equation and the boundary condition.
\par\noindent\hspace*{\parindent}We should add that \textsc{Gauss} did not investigate the second variation\begingroup\GPbothways{en-286}\footnote{With a single exception: In Art. 19, before taking up the general problem, \textsc{Gauss} treats the special case of communicating tubes with vertical cylindrical arms. By considering a special kind of variation in which the free pieces of the liquid surface are shifted vertically, remaining parallel to themselves, he derives the law for the heights of rise in a very simple way. Here he also considers the terms of second order.}\endgroup{}; he does not mention it at all.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup
\emergencystretch=4em\relax\NoSourceHead\Xleaf{en}{orig}{480}{V 23}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{34}
\ArithmeticHead{23}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-h6}\textls[100]{A) Setting up the first variation.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\Xplace{en-V-s11}11. For the calculus of variations, by far the most important part of \textsc{Gauss}'s investigation is the one that deals with computing the variation of the area $U$.

The free surface $U$, assumed to be given in the form
\begin{equation*}
z=z(x,y),\tag{28}
\end{equation*}
is varied by replacing each point $x,y,z$ of the surface with a neighboring point\begingroup\GPbothways{en-287}\footnote{The symbols $\bar x$, $\bar y$, $\bar z$, $\bar U$, $\mathfrak{A}$ do not occur in \textsc{Gauss}; nor do the symbols $M$, $M_1$, $M_2$, etc., used below.}\endgroup
\begin{equation*}
\bar x=x+\delta x,\quad\bar y=y+\delta y,\quad\bar z=z+\delta z,\tag{29}
\end{equation*}
where $\delta x$, $\delta y$, $\delta z$ are ``unspecified but infinitely small functions of $x$ and $y$'' whose first partial derivatives are tacitly assumed to be infinitely small as well.

Let $\bar U$ denote both the varied surface that results and its area. We get both pieces of surface $U$ and $\bar U$ by letting the independent variables $x,y$ range over one and the same region of the $x,y$-plane, namely the projection $\mathfrak{A}$ of the piece of surface $U$ onto the $x,y$-plane.

The variation $\delta U$ — by which we always mean the first variation — is then the increment $\bar U-U$ with infinitely small quantities of higher order neglected. In calculating $\delta U$, \textsc{Gauss}, in his effort to assume as little as possible in the derivation and to build the proof from the very simplest elements, goes so far as not even to assume that the general expression for the area of a piece of surface is known. Instead, he directly computes the area of an element of the original surface $U$ and of the corresponding element of the varied surface $\bar U$. From this he first finds the variation of the area element and only then, by integrating, the variation of the total area $U$. Here is how \textsc{Gauss} proceeds in detail (Art. 21):
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{481}{V 24}
\ArithmeticHead{24}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\hspace*{\parindent}If $M$, $M_1$, $M_2$ are the points on the surface $U$ with respective abscissas
\[
(x,y),\quad (x+dx,\ y+dy),\quad (x+d'x,\ y+d'y),
\]
and $N_1$, $N_2$ are the points in space obtained from $M_1$, $M_2$ by replacing, in their $z$-coordinates, the full increments of $z$ by the corresponding differentials, that is, by replacing
\[
z(x+dx,\ y+dy)\quad\text{by}\quad z(x,y)+p\,dx+q\,dy
\]
and
\[
z(x+d'x,\ y+d'y)\quad\text{by}\quad z(x,y)+p\,d'x+q\,d'y,
\]
respectively, then \textsc{Gauss} takes the triangle $MN_1N_2$ as an element of the original surface and computes its area $dU$ from the familiar formula for the area of a triangle. The correspondence (29) now pairs the three points $M$, $M_1$, $M_2$ on the surface $U$ with three points $\bar M$, $\bar M_1$, $\bar M_2$ on the varied surface $\bar U$; let $\bar N_1$, $\bar N_2$ denote the points obtained from $\bar M_1$, $\bar M_2$ when the full increments of $z$, $\delta x$, $\delta y$, $\delta z$ in the expressions for the coordinates are again replaced by the differentials. \textsc{Gauss} then takes the triangle $\bar M\bar N_1\bar N_2$ as an element of the varied surface and again computes its area from the general formula for the area of a triangle. The higher powers of $\delta x$, $\delta y$, $\delta z$ and their partial derivatives are now neglected; let $d\bar U$ denote the result. Then
\[
d\bar U-dU=\delta dU.
\]
From this we finally get $\delta U$ by integrating over the surface $U$.

In doing this \textsc{Gauss} introduces, in place of the partial derivatives $p,q$, the direction cosines $\xi$, $\eta$, $\zeta$ of the normal to the surface $U$ at the point $x,y,z$, directed outward from the liquid, and so finally arrives at the result in the form
\begin{equation*}
\begin{aligned}
\delta U={}&\int dU\left((\eta^2+\zeta^2)\frac{\partial\delta x}{\partial x}-\xi\eta\frac{\partial\delta y}{\partial x}-\xi\zeta\frac{\partial\delta z}{\partial x}\right)\\
&+\int dU\left(-\xi\eta\frac{\partial\delta x}{\partial y}+(\xi^2+\zeta^2)\frac{\partial\delta y}{\partial y}-\eta\zeta\frac{\partial\delta z}{\partial y}\right).
\end{aligned}\tag{30}
\end{equation*}

We note that the same result follows if we set $V=\sqrt{1+p^2+q^2}$ in \textsc{Lagrange}'s fundamental formula (21).
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{482}{V 25}
\ArithmeticHead{25}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}
\noindent\hspace*{\parindent}\Xplace{en-V-s12}12. To see what the procedure of \textsc{Gauss} just described means for the \textls[100]{general} calculus of variations, we must first disentangle the two kinds of difficulty that it interweaves in a peculiar way: computing the area of a curved surface and varying double integrals. We do this by taking as known the general formula for the area of a surface given in parametric form, which \textsc{Gauss}\begingroup\GPbothways{en-288}\footnote{\textit{Theoria attractionis corporum sphaeroidicorum etc.}, Comm. Soc. Reg. sc. Gotting. rec. vol. II, 1813, Art. 10; Werke, vol. V, p.~15.}\endgroup{} had already given in 1813, and assuming that it holds for the two pieces of surface $U$ and $\bar U$. If we use this formula to compute the area of the surface $U$ given by equation (28) and of the surface $\bar U$ given in parametric form by equations (29), with $x,y$ as parameters, restricting the independent variables to the same region $\mathfrak{A}$ in both integrals, and then form the difference $\bar U-U$, we get, after neglecting terms of higher order in $\delta x$, $\delta y$, $\delta z$ and their partial derivatives, \textsc{Gauss}'s expression (30) for $\delta U$. This, so to speak, is the part of \textsc{Gauss}'s reasoning that belongs to the calculus of variations.

We now try to carry the same line of reasoning over to the general integral
\[
J=\iint\limits_{\mathfrak{A}}V(x,y,z,p,q)\,dx\,dy
\]
with a variable region of integration. We must first form the same integral $J$ for the surface $\bar U$, that is, marking all quantities that refer to the surface $\bar U$ with a bar,
\[
\bar J=\iint\limits_{\bar{\mathfrak{A}}}V(\bar x,\bar y,\bar z,\bar p,\bar q)\,d\bar x\,d\bar y.
\]
Here we take the surface $\bar U$ to be written in the form
\begin{equation*}
\bar z=\bar z(\bar x,\bar y)\tag{31}
\end{equation*}
that results from eliminating $x,y$ from equations (29). The quantities $\bar p$ and $\bar q$ are the derivatives of $\bar z$ with respect to $\bar x$ and $\bar y$, and $\bar{\mathfrak{A}}$ is the projection of $\bar U$ onto the $x,y$-plane.

If we now go back from representation (31) of the surface $\bar U$ to the parametric representation 
\Xleaf{en}{orig}{483}{V 26}
\ArithmeticHead{26}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}(29), then in the double integral $\bar J$ we use the substitution
\[
\bar x=x+\delta x,\quad\bar y=y+\delta y
\]
to introduce $x,y$ as the independent variables. But this gives
\[
\bar J=\iint\limits_{\mathfrak{A}}V(\bar x,\bar y,\bar z,\bar p,\bar q)
\left(\frac{\partial\bar x}{\partial x}\frac{\partial\bar y}{\partial y}-\frac{\partial\bar x}{\partial y}\frac{\partial\bar y}{\partial x}\right)dx\,dy,
\]
so that $\bar J$ now has the same region of integration as $J$.

But once we bring the region of integration for the integral $\bar J$ back to that for $J$, we have overcome the fundamental difficulties that go with varying the region of integration, and computing $\delta J$ presents no further difficulty. The result is \textsc{Lagrange}'s formula (21), with the values given earlier in (18), (16) for $\delta V$, $\delta p$, $\delta q$. This generalization of \textsc{Gauss}'s procedure is in fact very closely related to \textsc{Poisson}'s method of parametric representation, yet it deserves to be listed as a distinct method of treating double integrals; we will call it the \textls[100]{method of substitution}. It was first clearly stated and carried out in the account of the calculus of variations (excellent despite a few errors) that \textsc{Bordoni}\begingroup\GPbothways{en-289}\footnote{\textsc{A. M. Bordoni}, \textit{Lezioni di calcolo sublime}, Milan 1831, vol. II, Art. 398.}\endgroup{} gave, following on from the account by \textsc{Lagrange}\begingroup\GaussNewcommand{\thefootnote}{37a)}\begingroup\GPbothways{en-290}\footnote{\textsc{J. L. Lagrange}, \textit{Leçons sur le calcul des fonctions}, Journal de l'École Polyt., no. 12, 1804, new edition 1806, Oeuvres vol. X.}\endgroup\endgroup\setcounter{footnote}{37} and carrying it further in the most varied directions, and that has received far too little attention in the literature on the calculus of variations.

By all appearances, \textsc{Bordoni} wrote his account without any influence from \textsc{Gauss} and presumably without knowing of \textsc{Gauss}'s paper.

Later \textsc{Sabinine}\begingroup\GPbothways{en-291}\footnote{\textit{Démonstration d'une formule de M. Ostrogradsky relative au calcul des variations des intégrales multiples}, Journal für r. u. a. Mathematik, vol. 59 (1861), pp.~185–189.}\endgroup{} used the same method in generalized form to prove \textsc{Ostrogradsky} and \textsc{Pagani}'s formula for the $n$-fold integral that corresponds to \textsc{Lagrange}'s fundamental formula. \textsc{C. Jordan}, too, bases his account of the variation of multiple integrals\begingroup\GPbothways{en-292}\footnote{\textsc{C. Jordan}, \textit{Cours d'Analyse de l'École Polyt.}, vol. III (1896), No. 396.}\endgroup{} on this method.
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{484}{V 27}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{39}
\ArithmeticHead{27}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}
\noindent\hspace*{\parindent}\Xplace{en-V-s13}13. Leaving the further transformation of $\delta U$ until later, we turn to the calculation of the \textls[100]{variations of the integrals}
\begin{equation*}
s,\ \int z\,ds,\ T.\tag{32}
\end{equation*}

Here the method \textsc{Gauss} uses (Art. 27) is tailored to the particular problem at hand even more closely than in the calculation of $\delta U$. The increment in the volume $s$ in passing from the surface $U$ to the varied surface $\bar U$ is the volume of the space enclosed by the two surfaces $U$, $\bar U$ on the one hand and the wall of the vessel on the other, provided that the different parts of this space enter the calculation with the proper signs. This space is then divided into elements as follows: Corresponding points on the sides of the two triangles $MN_1N_2$ and $\bar M\bar N_1\bar N_2$ introduced in No. 11 are joined by straight lines. The resulting solid can then be approximated by a prism whose volume, taken with the proper sign, is the product of the base $dU$ and the projection of the variation vector $M\bar M$ onto the outward normal to the surface $U$ at the point $M$. This prism is taken as an element of the volume in question, which gives, for $\delta s$, the value
\begin{equation*}
\delta s=\int dU\mathbin{.}\delta e\mathbin{.}\cos(4,5),\tag{33}
\end{equation*}
where
\[
\delta e=\sqrt{(\delta x)^2+(\delta y)^2+(\delta z)^2}=|M\bar M|
\]
and, in \textsc{Gauss}'s notation, 4 denotes the direction of the outward normal to the surface $U$ at the point $M$, and 5 the direction $M\bar M$.

The same subdivision gives
\begin{equation*}
\delta\int z\,ds=\int z\,dU\mathbin{.}\delta e\mathbin{.}\cos(4,5).\tag{34}
\end{equation*}

The variation of the surface $T$ is computed directly in much the same way. If $P$ denotes the common boundary curve of the two surfaces $T$ and $U$, then the nature of the problem requires that the boundary curve $\bar P$ of the surface $\bar U$ also lie on the wall of the vessel. An element $dP$ of the curve $P$, the element $d\bar P$ of the curve $\bar P$ corresponding to it under (29), and the two straight lines joining corresponding 
\Xleaf{en}{orig}{485}{V 28}
\ArithmeticHead{28}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}endpoints of the two elements then form an element of the increment in the surface $T$ under variation, one that can be treated approximately as a parallelogram. So if 8 denotes the direction from the initial point of the element $dP$ that is perpendicular to this element, lies in the tangent plane to the wall of the vessel, and points outward with respect to the space $s$, the variation of $T$ is given by
\begin{equation*}
\delta T=\int dP\mathbin{.}\delta e\mathbin{.}\cos(5,8).\tag{35}
\end{equation*}

This method of \textsc{Gauss}'s for computing the variations of the three integrals (32) can hardly be surpassed for elegance and simplicity. But the difficulties of integral calculus on the one hand and the calculus of variations on the other are here so inextricably entangled that it would be hard to use the method as the basis of a proof that meets present-day standards of rigor, and it is so exclusively suited to the particular problem that it does not seem easy to draw conclusions of a general nature for the calculus of variations.

In closing, we can characterize \textsc{Gauss}'s method of computing the first variation of a double integral as a vigorous reaction against the formalism of the $\delta$-algorithm that was overrunning everything, a return from ``formal'' to ``concrete'' thinking. \textsc{Lagrange}'s introduction of the process of variation had, to be sure, been an enormous advance over the laborious infinitesimal arguments of \textsc{Euler} and his predecessors; but to apply the process purely mechanically while varying the independent variables as well was to overstep the limits of its validity, and this had led to obscurities and errors. True, \textsc{Poisson} had removed the difficulties by the method of parametric representation, but only by throwing the variation of the independent variables overboard altogether. In contrast, \textsc{Gauss} restored the method of varying the independent variables to its place of honor by replacing ``formal variation'' with a method that took its sense and its foundation from the meaning of the operation underlying the formalism\begingroup\GaussNewcommand{\thefootnote}{39a)}\begingroup\GPbothways{en-293}\footnote{Cf. in this connection the following passage from a letter from \textsc{Gauss} to \textsc{Schumacher} dated 29 January 1829: ``\textsc{Lagrange}, like almost all analysts of recent times, can sometimes be faulted for not \textls[100]{always} keeping the thing itself vividly in mind as he plays with the symbols'', \textit{Briefwechsel zwischen C. F. Gauss und H. C. Schumacher}, vol. II, p.~200.}\endgroup\endgroup\setcounter{footnote}{39}.
\par
\Needspace{8\baselineskip}\Xleaf{en}{orig}{486}{V 29}
\ArithmeticHead{29}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-h7}\textls[100]{B) Transformation of the first variation by integration by parts.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\Xplace{en-V-s14}14. We now return to the surface integral (30) that expressed the variation $\delta U$. To transform it by integration by parts, \textsc{Gauss} (Art. 22, 23) divides the surface $U$ into elements in a second way, unlike the division used in No. 11: he uses two systems of planes, the first perpendicular to the $y$-axis and the second perpendicular to the $x$-axis. With this division the expression for the area element becomes
\begin{equation*}
dU=\frac{dx\,dy}{\zeta},\tag{36}
\end{equation*}
if $dx,dy$ are taken as positive and $\zeta$ is also assumed to be positive over the whole surface.

After this expression for $dU$ has been put into (30), the resulting double integral for $\delta U$ can be put in the following form\begingroup\GPbothways{en-294}\footnote{The quantities $A,B$ here correspond to the quantities $A+V\delta x$, $B+V\delta y$ in equation (22).}\endgroup{} using formulas (2), on which integration by parts is based:
\begin{equation*}
\delta U=\iint\left(\frac{\partial A}{\partial x}+\frac{\partial B}{\partial y}\right)dx\,dy+\iint C\,dx\,dy,\tag{37}
\end{equation*}
where $A,B,C$ are certain homogeneous linear functions of $\delta x$, $\delta y$, $\delta z$.

What chiefly interests us here is the further transformation of the first integral
\begin{equation*}
\iint\left(\frac{\partial A}{\partial x}+\frac{\partial B}{\partial y}\right)dx\,dy.\tag{38}
\end{equation*}
We saw earlier (No. 1) how \textsc{Euler} (1770) had already come to a standstill at this point: nothing could be inferred about the boundary condition from the form
\[
\int A\,dy+\int B\,dx
\]
into which he put the double integral. We also saw how \textsc{Lagrange} (1811) and \textsc{Poisson} (1816) got no further.

We then saw (No. 4) how \textsc{Ohm} (1825) found a first solution \Xleaf{en}{orig}{487}{V 30}\ArithmeticHead{30}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}to this difficulty in formula (11), but at the same time we saw that it turns out to be illusory for precisely the kind of region of integration that is almost the only one of interest in geometric problems.

Now at last we find the definitive solution in \textsc{Gauss}, who transforms the double integral (38) into a \textls[100]{line integral} — not a line integral over the boundary of the region of integration $\mathfrak{A}$, as we are now accustomed to doing with \textsc{Green}'s formula, but one taken over the boundary $P$ of the piece of surface $U$. Here is how \textsc{Gauss} proceeds. In the integral
\[
\iint\frac{\partial A}{\partial x}\,dx\,dy,
\]
he integrates first with respect to $x$, that is, he sums over the elements of the surface lying between two planes $y$ and $y+dy$ of the first of the systems mentioned above. Let the $x$-coordinates of the intersections of the curve $P$ with the plane $y$, of which there are an even number, be $x^0,x',x'',\ldots$ in order. The result of the summation is then
\[
[A(x',y)-A(x^0,y)+A(x''',y)-A(x'',y)\ldots]dy.
\]

If $dP^0$, $dP'$, $dP''$, $\ldots$ are the elements of the curve $P$ lying between the two planes $y$ and $y+dy$, and $X,Y,Z$ are the direction cosines of the positive tangent to the curve $P$ at a general point on it, then with \textsc{Gauss}'s convention for the positive direction around the curve $P$ we have
\begin{equation*}
dy=-Y^0dP^0=+Y'dP'=-Y''dP''\ldots.\tag{39}
\end{equation*}

So the sum above can be written
\[
A(x_0,y)Y^0dP^0+A(x',y)Y'dP'+A(x'',y)Y''dP''+\ldots,
\]
and on summing with respect to $y$ as well, we get the result
\[
\iint\frac{\partial A}{\partial x}\,dx\,dy=\int AY\,dP,
\]
where the line integral on the right is taken over the whole boundary curve $P$ in the positive \Xleaf{en}{orig}{488}{V 31}\ArithmeticHead{31}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}\nobreak{}direction. The analogous procedure, now integrating first with respect to $y$, gives
\[
\iint\frac{\partial B}{\partial y}\,dx\,dy=-\int BX\,dP,
\]
since here, in the corresponding notation,
\begin{equation*}
dx=+X^0dP^0=-X'dP'=+X''dP''\ldots;\tag{40}
\end{equation*}
combining the two results gives the \textls[100]{theorem}
\begin{equation*}
\iint\left(\frac{\partial A}{\partial x}+\frac{\partial B}{\partial y}\right)dx\,dy=\int(AY-BX)\,dP,\tag{41}
\end{equation*}
if $P$ is any closed space curve whose projection onto the $x,y$-plane is the boundary curve of the region of integration $\mathfrak{A}$ of the double integral, traversed once in the positive direction.

\textsc{Gauss} does not, it is true, state this as a general theorem for arbitrary functions $A,B$, but only for the particular functions $A,B$ that occur in calculating $\delta U$. Even so, we have every right to call the theorem \textsc{Gauss}'s form of \textsc{Green}'s formula, for \textsc{Green}'s formula for the plane is contained in (41) as the special case where the curve $P$ is planar and lies in the $x,y$-plane.
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{488b}{V 31b}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{40}
\ArithmeticHead{31}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}
\noindent\hspace*{\parindent}\Xplace{en-V-s15}15. The question arises here whether \textsc{Gauss} deserves credit only for being the first to \textls[100]{apply} a theorem already known (``\textsc{Green}'s formula''), in a somewhat modified form, to the transformation of the first variation of the double integral, or whether we may also credit him with \textsc{Green}'s formula itself.

As far as I have been able to find out, then, \textsc{Green}'s formula for the plane occurs here for the very first time (as a special case of formula (41)), if we set aside \textsc{Ohm}'s formula (11), which after all must count only as a precursor, since it lacks precisely the distinctive feature, the notion of a line integral. The analogous theorem that transforms a volume integral into a surface integral, on the other hand, had already appeared in two\begingroup\GPbothways{en-295}\footnote{In this connection the \textit{Encyklopädie der Mathematischen Wissenschaften}, vol. II$_1$, p.~477, footnote 78), also cites a paper by \textsc{Lagrange}. But all that is involved there are formulas such as
\[
\iiint L\frac{\partial u}{\partial x}\,dx\,dy\,dz
=\iint Lu\,dy\,dz-\iiint u\frac{\partial L}{\partial x}\,dx\,dy\,dz,
\]
in which precisely the distinctive feature is missing, the transformation of the double integral into a surface integral. So this paper is no more relevant to us here than \textsc{Euler}'s formula (5). For the same reason \textsc{Lamé}'s paper of 8 May 1829, cited in the same place in footnote 79), may also be set aside.}\endgroup{} earlier papers:
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{489}{V 32}
\ArithmeticHead{32}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\textls[100]{First}, \textsc{Gauss} himself had already proved the theorem
\begin{equation*}
\int\frac{\partial W(x,y,z)}{\partial x}\,d\tau
=\int W(x,y,z)\cos(n,x)\,d\sigma\tag{42}
\end{equation*}
and the two corresponding ones for $y$ and $z$ in 1813, in the paper \textit{Theoria attractionis etc.}\begingroup\GPbothways{en-296}\footnote{\textsc{Gauss}, loc. cit. 36), Art. 3–5.}\endgroup{} cited above, for the special cases $W=x$ and
\[
W=F(r),\quad r=\sqrt{(x-a)^2+(y-b)^2+(z-c)^2};
\]
here $d\tau$ denotes a volume element, $d\sigma$ a surface element, and $n$ the outward normal to the surface. \textls[100]{Second}, in a paper\begingroup\GPbothways{en-297}\footnote{\textit{An essay on the application of mathematical analysis to the theories of electricity and magnetism}, Nottingham 1828, reprinted in Journal für r. u. a. Mathematik, vols. 39 (1850), 44 (1852), 47 (1854). The theorem that concerns us here is in vol. 44, pp.~360–362.}\endgroup{} dated 29 March 1828, \textsc{Green} had proved the same theorem (42) and the two corresponding ones with $W=V\frac{\partial U}{\partial x}$, and had used them to derive the theorem that bears his name on transforming the integral
\[
\int\left(\frac{\partial U}{\partial x}\frac{\partial V}{\partial x}
+\frac{\partial U}{\partial y}\frac{\partial V}{\partial y}
+\frac{\partial U}{\partial z}\frac{\partial V}{\partial z}\right)d\tau.
\]
The theorem \textls[100]{in the plane} usually called \textsc{Green}'s formula does not occur in \textsc{Green} at all.

The answer to the question raised above, then, would seem to be that we may credit \textsc{Gauss} not only with the application of \textsc{Green}'s formula, but with the formula itself.

\Xplace{en-V-s16}16. Let us mention here two other authors who, only a little later than \textsc{Gauss}, also worked on \textsc{Green}'s formula and used it to transform the first variation of the general double integral (1), \textsc{Bordoni} and \textsc{Poisson}. — \textsc{Bordoni} (1831) derived the same formula (41) as \textsc{Gauss} in his \textit{Calcolo sublime}\begingroup\GPbothways{en-298}\footnote{\textsc{Bordoni}, loc. cit. 37), vol. II, Art. 424.}\endgroup{} mentioned earlier, \Xleaf{en}{orig}{490}{V 33}\ArithmeticHead{33}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}\nobreak{}but with a sign error ($+B$ instead of $-B$ on the right). He first writes, in imprecise notation,
\begin{equation*}
\begin{aligned}
\iint\frac{\partial A}{\partial x}\,dx\,dy&=\int[A(x_1,y)-A(x_0,y)]\,dy,\\
\iint\frac{\partial B}{\partial y}\,dx\,dy&=\int[B(x,y_1)-B(x,y_0)]\,dx,
\end{aligned}\tag{43}
\end{equation*}
and goes on: The two integrals
\[
\int Ay'(t)\,dt,\quad\int Bx'(t)\,dt,
\]
taken over the entire boundary line $P$ (along which the arc length $t$ is measured), are evidently equal to the two single integrals on the right-hand side of (43). Nothing is said about the direction of traversal, and one consequence of ignoring it is the wrong sign in one of the two equations thus obtained. \textsc{Bordoni} does not mention \textsc{Gauss}, and in fact this very sign error is probably the best evidence that \textsc{Bordoni} wrote his arguments without knowing of \textsc{Gauss}'s paper, as all the other indications suggest as well.

Unlike \textsc{Gauss} and \textsc{Bordoni}, \textsc{Poisson}\begingroup\GPbothways{en-299}\footnote{\textsc{Poisson}, loc. cit. 30), p.~300.}\endgroup{} derived \textsc{Green}'s formula in the plane in his paper of 1831 in the following form:
\begin{equation*}
\iint\left(\frac{\partial A}{\partial x}+\frac{\partial B}{\partial y}\right)dx\,dy
=\int(A\cos\alpha+B\cos\beta)\,ds,\tag{44}
\end{equation*}
with the integral taken over the boundary of the region of integration of the double integral in the $x,y$-plane, with $ds$ as the element of arc length, and with $\alpha,\beta$ denoting the angles the outward normal to the curve makes with the positive $x$- and $y$-axes, respectively. \textsc{Poisson}'s proof rests on the equations
\[
\begin{aligned}
dx&=-\cos\beta^0\,ds^0=+\cos\beta'\,ds'\ldots\\
dy&=-\cos\alpha^0\,ds^0=+\cos\alpha'\,ds'\ldots,
\end{aligned}
\]
analogous to \textsc{Gauss}'s formulas (39) and (40).

\textsc{Poisson}'s paper seems to be the earliest place where \textsc{Green}'s formula in the plane appears in the form familiar to us today. We will take up below (No. 23) the question of whether \textsc{Poisson} was influenced by \textsc{Gauss}'s paper in setting up formula (44).
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{491}{V 34}
\ArithmeticHead{34}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\hspace*{\parindent}\Xplace{en-V-s17}17. After this digression we return to expression (37) for $\delta U$, where the first double integral is now to be replaced by the line integral in eq. (41). If we substitute the values of $A,B,C$ and use equation (36) to turn the double integral that remains in (37) back into a surface integral over the surface $U$, we finally arrive at the following expression\begingroup\GPbothways{en-300}\footnote{Cf. also below, Nos. 24 and 25, at the beginning.}\endgroup{} for the \textls[100]{first variation of the area} $U$:
\begin{equation*}
\delta U=-\int\delta e\mathbin{.}\cos(5,7)\mathbin{.}dP
+\int\delta e\mathbin{.}\cos(4,5)\mathbin{.}\left(\frac{1}{R}+\frac{1}{R'}\right)dU;\tag{45}
\end{equation*}
here 7 denotes a direction perpendicular to the element $dP$, tangent to the surface $U$, and pointing toward the interior of the surface $U$, while $R,R'$ denote the two principal radii of curvature at the point of the surface in question, with the sign convention opposite to the one usual today.

Equations (34), (35), and (45) now give the value of $\delta W$ by (25). A simplification comes from introducing the ``contact angle'' $(7,8)=i$ and noting that
\begin{equation*}
\cos(5,7)=\cos(5,8)\cos i.\tag{46}
\end{equation*}

So \textsc{Gauss} finds the final result
\begin{equation*}
\begin{aligned}
\delta W={}&\int dU\mathbin{.}\delta e\mathbin{.}\cos(4,5)\mathbin{.}\left[z+\alpha^2\left(\frac{1}{R}+\frac{1}{R'}\right)\right]\\
&-\int dP\mathbin{.}\delta e\mathbin{.}\cos(5,8)\mathbin{.}(\alpha^2\cos i-\alpha^2+2\beta^2).
\end{aligned}\tag{47}
\end{equation*}

We stress in particular the invariant character of the formula: it is invariant under changes of coordinates\begingroup\GPbothways{en-301}\footnote{$z$ here is not to be taken as a coordinate, but as the perpendicular distance above a horizontal plane.}\endgroup{} as well as with respect to the form in which the surfaces $U$ and $T$ are represented. Every quantity in the formula has a geometric meaning directly connected with the problem at hand. What makes this possible is the initially rather surprising step of writing the double integrals as surface integrals over the surface $U$, and the line integrals as line integrals over the boundary $P$ of the surface $U$, not over the projection of that boundary onto the $x,y$-plane. \textsc{Gauss}'s proof of the formulas for $\delta U$, $\delta s$, and $\delta W$ \Xleaf{en}{orig}{492}{V 35}\ArithmeticHead{35}{R}{GAUSS’ PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}\nobreak{}was later improved several times to make it simpler, more general, and more rigorous; but the results themselves have remained unsurpassed for simplicity and elegance: they bear the stamp of absolute perfection.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup
\emergencystretch=4em\relax\NoSourceHead\Xleaf{en}{orig}{492b}{V 35b}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{47}
\GaussNewcommand{\BolzaVerticalNotEqual}{\mathrel{\vcenter{\hbox{\begin{tikzpicture}[x=1em,y=1ex,line width=.05em]
\draw(0,.18)--(.68,.18);\draw(0,-.18)--(.68,-.18);\draw(.34,-.6)--(.34,.6);
\end{tikzpicture}}}}}
\ArithmeticHead{35}{R}{GAUSS’S PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-h8}\textls[100]{C) The partial differential equation for the liquid surface and the boundary condition.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\Xplace{en-V-s18}18. Now that the first variations of $W$ and $s$ had been put in their simplest form, the task was to derive from them the first-order conditions for a minimum of the expression $W$ for a given value of $s$. Here \textsc{Gauss} could have used \textsc{Euler}'s rule. To be sure, \textsc{Euler}\begingroup\GPbothways{en-302}\footnote{\textsc{Euler}, Institutiones calculi integralis, vol. III (1770), Appendix de calc. var., art. 90, Opera, Ser. I, vol. 13, p.~409.}\endgroup{} and \textsc{Lagrange}\begingroup\GPbothways{en-303}\footnote{\textsc{Lagrange}, Misc. Taurinensia 1760/61, part III, pp.~173~ff., Oeuvres, vol. I, p.~356.}\endgroup{} had derived the rule only for single integrals, but it had already been applied to double integrals as well, in the problem of the solid of least surface area for a given volume. But here too \textsc{Gauss} preferred to go his own way, quite independently of his predecessors. Since the reasoning here is of fundamental importance, it is worth following him in detail.

\textsc{Gauss} reasons as follows (Art. 28): If the surface $U$ is to make the expression $W$ a minimum for a given value of $s$, then $W$ must not undergo a negative increment for any infinitely small change in the shape of the surface for which the boundary curve stays on the wall of the vessel and the volume $s$ stays unchanged, ``that is, for which $\delta s=0$''. Therefore at every point of the surface the element of the double integral in the expression for $W$, namely
\[
dU\mathbin{.}\delta n\mathbin{.}\left[z+\alpha^2\left(\frac{1}{R}+\frac{1}{R'}\right)\right]
\]
(where we have set, for brevity,
\begin{equation*}
\delta e\mathbin{.}\cos(4,5)=\delta n),\tag{48}
\end{equation*}
must be proportional 
\Xleaf{en}{orig}{493}{V 36}
\ArithmeticHead{36}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}to the corresponding element of $\delta s$, namely $dU\mathbin{.}\delta n$; that is, \textls[100]{the partial differential equation}
\begin{equation*}
z+\alpha^2\left(\frac{1}{R}+\frac{1}{R'}\right)=\text{Const.}\tag{49}
\end{equation*}
\textls[100]{must be satisfied by the free surface of the liquid}. ``For if this proportionality did not hold, we could obviously decrease the value of $W$ by a suitable change in the shape of the surface, leaving the boundary unchanged''. Unfortunately, \textsc{Gauss} does not spell out this inference. What he meant was probably the following\begingroup\GPbothways{en-304}\footnote{The inference is carried out in almost exactly this way in the dissertation by R. \textsc{Reiff}, \textit{Über den Einfluss der Capillarkräfte auf die Form der Oberfläche einer bewegten Flüssigkeit}, Tübingen 1879, p.~8. The proof in Art. 31 of the paper ``\textit{Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung wirkenden . . . Kräfte}'' (1840), Werke, vol. V, p.~233, also makes it likely that \textsc{Gauss} had something like this line of reasoning in mind; cf. below, Part III, No. 2.}\endgroup: Suppose the function
\[
M=z+\alpha^2\left(\frac{1}{R}+\frac{1}{R'}\right)
\]
(tacitly assumed continuous) were not constant on the surface $U$, and let 1 and 2 be two points of $U$ not on the boundary $P$ where $M$ takes different values $M_1$ and $M_2$. Replace the definite integrals by the finite sums whose limits they are, then vary only two elements $dU_1$ and $dU_2$ of the surface $U$, containing the points 1 and 2, respectively, but in such a way that $\delta s=0$, leaving the whole rest of the surface, and in particular the boundary, unchanged. For such a variation of the surface we then have
\[
\delta s=\delta n_1\mathbin{.}dU_1+\delta n_2\mathbin{.}dU_2=0,\quad
\delta W=M_1\delta n_1\mathbin{.}dU_1+M_2\delta n_2\mathbin{.}dU_2,
\]
where $\delta n_1$ and $\delta n_2$ denote the values of $\delta n$ at points 1 and 2. It follows that
\[
\delta W=(M_1-M_2)\delta n_1\mathbin{.}dU_1,
\]
and this quantity can be made negative by a suitable choice of sign of the quantity $\delta n_1$, which remains arbitrary. So the assumption $M_1\BolzaVerticalNotEqual M_2$ must be false, that is, $M$ must be constant over the whole surface $U$.

Combining the main idea of this proof with the mean value theorem for double integrals readily gives a proof that meets even present-day standards \Xleaf{en}{orig}{494}{V 37}\ArithmeticHead{37}{R}{GAUSS’S PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}\nobreak{}of rigor. The proof that H. \textsc{Weber}\begingroup\GPbothways{en-305}\footnote{\textsc{Ostwald}s Klassiker der exakten Wissenschaften, No. 135, pp.~70, 71.}\endgroup{} gave in the notes to the German edition of \textsc{Gauss}'s paper is closely related; he uses a trick to avoid applying the mean value theorem.

The same idea also underlies the two proofs of the fundamental lemma for isoperimetric problems given by J. \textsc{Bertrand} (1842) and P. \textsc{du Bois Reymond} (1879)\begingroup\GPbothways{en-306}\footnote{Cf. \textit{Encyklopädie der mathematischen Wissenschaften}, vol. II 1 (\textsc{Kneser}), p.~581. The reference is to \textsc{du Bois Reymond}'s first proof; \textsc{du Bois Reymond} himself traces its main idea to the dissertation by \textsc{Reiff} mentioned above, so it seems we can identify an indirect influence of \textsc{Gauss} here.}\endgroup, as well as A. \textsc{Kneser}'s proof of \textsc{Euler}'s rule for double integrals in \S~64 of his \textit{Lehrbuch der Variationsrechnung} (Braunschweig 1900).

\Xplace{en-V-s19}19. We now assume (Art. 29) that the surface $U$ satisfies the partial differential equation (49), which has been shown to be necessary. Then the variation of $W$ reduces to
\begin{equation*}
\delta W=-\int dP\mathbin{.}\delta\nu\mathbin{.}(\alpha^2\cos i-\alpha^2+2\beta^2),\tag{50}
\end{equation*}
where for brevity we have set $\delta e\mathbin{.}\cos(5,8)=\delta\nu$. If $\beta^2\EqualAboveLess \alpha^2$, the expression for $\delta W$, on introducing the angle $A$ defined by the conditions
\begin{equation*}
\sin\frac{A}{2}=\frac{\beta}{\alpha},\quad 0<A<\pi,\tag{51}
\end{equation*}
becomes
\[
\delta W=\alpha^2\int dP\mathbin{.}\delta\nu\mathbin{.}(\cos A-\cos i).
\]

Now, given what the directions 5 and 8 mean, the function $\delta\nu$ is positive or negative at a point of the boundary $P$ according as, in the virtual motion under consideration, the liquid advances past the boundary $P$ at that point or recedes from it. From this \textsc{Gauss} concludes that the boundary condition
\begin{equation*}
i=A\tag{52}
\end{equation*}
must hold along the whole boundary curve $P$. For if on a piece $L$ of the boundary we had $i<A$ (or $i>A$), we could make $\delta W$ negative by a virtual motion of the liquid \Xleaf{en}{orig}{495}{V 38}\ArithmeticHead{38}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}that left the whole boundary curve $P$ unchanged except for the piece $L$ and was of the first (or the second) kind on that piece.

It is interesting that here too \textsc{Gauss} is not content with the usual inference: $\delta W$ must vanish, so, since $\delta\nu$ is arbitrary, the factor multiplying $\delta\nu$ must vanish identically. Instead, he thinks a proof is needed, and the main idea of this proof is the same as the one behind \textsc{du Bois Reymond}'s proof\begingroup\GPbothways{en-307}\footnote{Mathematische Annalen, vol. XV (1879), pp.~297, 300.}\endgroup{} of the fundamental lemma for single integrals.

If $\beta^2>\alpha^2$, the factor multiplying $\delta\nu$ in the integral (50) is always positive, so $\delta W$ can always be made negative by a virtual motion of the first kind. In this case, then, the integral $W$ cannot have a minimum.

\textls[100]{With the equation} $i=A$, \textls[100]{the boundary condition for a two-dimensional variational problem had been proved for the first time in the history of the calculus of variations.} At the same time, we may note as a by-product that \textsc{Gauss} brought the proofs of the fundamental lemma of the calculus of variations and of \textsc{Euler}'s rule to a higher standard of rigor than had been reached before him. —
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{495b}{V 38b}
\makeatletter\tagsleft@true\let\veqno\@@leqno\makeatother
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{53}
\GaussNewcommand{\BolzaEqualAboveGreater}{\mathrel{\vcenter{\hbox{\begin{tikzpicture}[x=1em,y=1ex,line width=.04em]
\draw(0,.95)--(.65,.95);\draw(0,.70)--(.65,.70);\draw(0,.40)--(.65,.04)--(0,-.32);
\end{tikzpicture}}}}}
\ArithmeticHead{38}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\hspace*{\parindent}\Xplace{en-V-s20}20. In deriving the boundary condition for \textsc{Gauss}'s particular variational problem, one had at the same time essentially solved the general problem of finding the boundary condition for an extremum of a double integral of the form
\begin{equation*}
J=\iint V(x,y,z,p,q)\,dx\,dy\tag{53}
\end{equation*}
when the boundary curves of the admissible surfaces are to lie on a given surface
\begin{equation*}
z=g(x,y).\tag{54}
\end{equation*}
For when \textsc{Lagrange}'s partial differential equation is satisfied, combining \textsc{Lagrange}'s formula (22) with \textsc{Gauss}'s fundamental theorem (41) gives the ``boundary equation''
\begin{equation*}
\int[(Py'-Qx')(\delta z-p\delta x-q\delta y)+V(y'\delta x-x'\delta y)]\,dt=0,\tag{55}
\end{equation*}
\Xleaf{en}{orig}{496}{V 39}
\ArithmeticHead{39}{R}{GAUSS’S PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}\nobreak{} where the line integral is to be taken over the boundary curve $P$ of the surface patch sought, and the variable $t$ and the derivatives $x',y'$ have the same meanings as in No. 16. All that remained, then, was to draw the final conclusions from equation (55). We shall give a brief account of this as well.

Equation (55) first appears in \textsc{Bordoni}\begingroup\GPbothways{en-308}\footnote{\textsc{Bordoni}, loc. cit. 37), Art. 424.}\endgroup{} (1831), though the sign error mentioned in No. 16 gives it the wrong sign in front of the terms multiplied by $x'$. To go from here to the boundary condition, \textsc{Bordoni} uses the equation that follows by varying (54),
\begin{equation*}
\delta z=g_x\delta x+g_y\delta y,\tag{56}
\end{equation*}
to express $\delta z$ in terms of $\delta x$ and $\delta y$. He then concludes that the coefficients of the variations $\delta x$ and $\delta y$, which are still arbitrary, must vanish. This gives the two equations
\begin{equation*}
\left\{\begin{aligned}
\mp(g_x-p)Qx'+((g_x-p)P+V)y'&=0,\\
\mp((g_y-q)Q+V)x'+(g_y-q)Py'&=0.
\end{aligned}\right.\tag{57}
\end{equation*}
The upper sign is the correct one, the lower \textsc{Bordoni}'s. By eliminating $x',y'$, \textsc{Bordoni} deduces the equation
\begin{equation*}
(g_x-p)P+(g_y-q)Q+V=0.\tag{58}
\end{equation*}

This is indeed the correct boundary condition, and \textsc{Bordoni} deserves credit for being the first to state it. He was also the first to apply it to the special case of minimal surfaces. But he reached this result only by adding a second error to the first. With either the correct or the incorrect signs, the eliminant of the two equations (57) is
\[
V[(g_x-p)P+(g_y-q)Q+V]=0,
\]
and \textsc{Bordoni} quite arbitrarily sets the second factor equal to zero, whereas, as we shall see, he ought to have set the first equal to zero.

For there is a third equation in addition to the two equations (57). \Xleaf{en}{orig}{497}{V 40}\ArithmeticHead{40}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}The equation $z(x,y)=g(x,y)$ holds along the boundary $P$, and differentiating it with respect to $t$ gives the following equation, first used by \textsc{Poisson}\begingroup\GPbothways{en-309}\footnote{\textsc{Poisson}, loc. cit. 30), p.~314.}\endgroup{}:
\begin{equation*}
(g_x-p)x'+(g_y-q)y'=0.\tag{59}
\end{equation*}
With \textsc{Bordoni}'s signs, however, eliminating $x',y'$ from the three equations (57) and (59) gives in general two independent boundary conditions, namely
\[
V=0,\quad(g_x-p)P-(g_y-q)Q=0.
\]
This is a false result, as one would expect from the false starting point. With the correct signs, on the other hand, the same elimination gives only the \textls[100]{one} condition (58). It is simpler, however, as \textsc{Poisson} in fact does, to use equation (59) directly to rewrite the line integral (55), after expressing $\delta z$ in it in terms of $\delta x$ and $\delta y$. This gives
\[
\int[P(g_x-p)+Q(g_y-q)+V](y'\delta x-x'\delta y)\,dt=0,
\]
from which equation (58) follows immediately. In fact, it was \textsc{Poisson} who first correctly \textls[100]{proved} the general boundary condition (58)\begingroup\GPbothways{en-310}\footnote{To be sure, the boundary condition (58) does not appear in this form in \textsc{Poisson}. It is included as a special case in the corresponding result for the more general case he treats, in which the second derivatives $r,s,t$ of $z$ also occur under the double integral. \textsc{Poisson}'s formulas for this general case contain an error in calculation that E. G. \textsc{Björling} already noticed and corrected (\textit{Calculi variationum integralium duplicium exercitationes}, Uppsala 1842). The correct formulas are also given by \textsc{Todhunter}, loc. cit. 5), pp.~85, 86.}\endgroup.

\Xplace{en-V-s21}21. If we ask, finally, what \textls[100]{objections} might be raised to \textsc{Gauss}'s reasoning from the standpoint of the modern critical calculus of variations, the first point to make is that \textsc{Gauss} does not use \textsc{Euler}'s view of the process of variation as differentiation with respect to a parameter. And yet it was only this view that put the calculus of variations on a firm footing. For only by considering one-parameter (or multiparameter) families of admissible variations can one draw a rigorous conclusion from the sign of the first variation about the sign of the total variation and thus \Xleaf{en}{orig}{498}{V 41}\ArithmeticHead{41}{R}{GAUSS’S PRINCIPIA GENERALIA THEORIAE FIGURAE FLUIDORUM.}\nobreak{}prove that the first variation must vanish. In fact, \textsc{Lagrange} too took this method of \textsc{Euler}'s as the basis for his treatment in his later instructional writings on the calculus of variations\begingroup\GPbothways{en-311}\footnote{\textsc{Lagrange}, \textit{Théorie des fonctions analytiques}, Oeuvres, vol. IX, p.~298; \textit{Leçons sur le calcul des fonctions}, Oeuvres, vol. X, p.~400.}\endgroup{}. \textsc{Gauss}, instead, goes back to the standpoint of \textsc{Lagrange} and \textsc{Euler} before \textsc{Euler}'s foundational paper\begingroup\GPbothways{en-312}\footnote{\textsc{Euler}, loc. cit. 3).}\endgroup{} of 1771.

This is also connected with the fact that \textsc{Gauss} does not expressly distinguish between the \textls[100]{total} variation and the \textls[100]{first} variation. For him the variations $\delta x$, $\delta y$, $\delta z$ are arbitrary ``infinitely small'' functions of $x$, $y$, and the quantities $\delta W$, $\delta s$, which are in fact first variations, are treated as though they were total variations. Thus he concludes: For a minimum, we must have $\delta W\BolzaEqualAboveGreater0$ for all infinitesimal changes in the shape of the liquid that are compatible with the shape of the vessel and for which $\delta s=0$. This is clear straight away for the \textls[100]{total} variations, but not for the \textls[100]{first} variations. Here there is indeed a fundamental gap, one that runs through the whole pre-\textsc{Weierstrass} calculus of variations. For if one starts by considering a family of admissible surfaces
\begin{equation*}
\bar x=X(x,y,\varepsilon),\quad\bar y=Y(x,y,\varepsilon),\quad\bar z=Z(x,y,\varepsilon)\tag{60}
\end{equation*}
and defines
\begin{equation*}
\delta x=\varepsilon X_{\varepsilon}(x,y,0),\quad
\delta y=\varepsilon Y_{\varepsilon}(x,y,0),\quad
\delta z=\varepsilon Z_{\varepsilon}(x,y,0),\tag{61}
\end{equation*}
then the functions $\delta x,\delta y,\delta z$ satisfy the equation
\begin{equation*}
\left\{\begin{gathered}
\delta s=0\\
\text{and moreover, along the boundary, the equation}\\
\delta z=g_x\delta x+g_y\delta y.
\end{gathered}\right.\tag{62}
\end{equation*}

But the conclusion that
\[
\delta W\BolzaEqualAboveGreater0
\]
must hold for all functions $\delta x,\delta y,\delta z$ satisfying equations (62) 
\Xleaf{en}{orig}{499}{V 42}
\ArithmeticHead{42}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}is not justified until it has been shown that for every system of functions $\delta x,\delta y,\delta z$ satisfying equations (62), one can construct a family of admissible surfaces (60) for which equations (61) hold.

It is to \textsc{Weierstrass} that we owe the insight that considering the first variations is not enough, and that one must go from the first variations up to the total variations. Since then, constructing families of admissible variations has formed an essential part of the investigation in every rigorous proof concerning variational problems with side conditions (boundary conditions included). None of this is yet to be found in \textsc{Gauss}.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{499b}{V 42b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{58}
\ArithmeticHead{42}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-h9}\textls[100]{Section III: Effects of \textsc{Gauss}'s Work.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\Xplace{en-V-s22}22. Soon after \textsc{Gauss}'s paper was published (1830)\begingroup\GPbothways{en-313}\footnote{On 18 April 1830, \textsc{Gauss} writes to \textsc{Schumacher}: ``I enclose one of the offprints I have just received of my Principia generalia . . .'', \textit{Briefwechsel zwischen C. F. Gauss und H. C. Schumacher}, vol. II, p.~230.}\endgroup{}, there began a series of substantial and important papers on the general theory of extrema of double and multiple integrals. We have already mentioned most of them briefly: \textsc{Bordoni} (1831), \textsc{Poisson} (1833; dated 10 November 1831), \textsc{Pagani} (1835; dated 15 December 1834), \textsc{Ostrogradsky} (1836; dated 24 January 1834), \textsc{Delaunay} (1843; submitted before 1 April 1842), \textsc{Cauchy}\begingroup\GPbothways{en-314}\footnote{\textit{Mémoires sur le calcul des variations}, Exercices d’analyse et de physique mathématique, vol. III (1844), pp.~50–130.}\endgroup{} (1844), \textsc{Sarrus} (1848; submitted before 1 April 1842), \textsc{Lindelöf}\begingroup\GPbothways{en-315}\footnote{\textit{Variationskalkylens theori och dess användning}, Helsinki 1856.}\endgroup{} (1856).

The conjecture naturally suggests itself that \textsc{Gauss}'s paper set this whole chain of developments in motion. Against this, however, the first thing to note is that none of these papers mentions \textsc{Gauss}, except for \textsc{Pagani}'s. Given how lax people were then about citing their predecessors, this admittedly does not prove much.

Taking the papers one by one, in \textsc{Bordoni}'s case the internal evidence already given above (No. 16) tells against the assumption that he knew \textsc{Gauss}'s paper. Nor is he likely to have written his own paper \Xleaf{en}{orig}{500}{V 43}\ArithmeticHead{43}{R}{EFFECTS OF GAUSS'S WORK.}\nobreak{}much later than the publication of \textsc{Gauss}'s. Things stand differently with \textsc{Poisson}. More than a year and a half separates the appearance of \textsc{Gauss}'s paper from the date on \textsc{Poisson}'s. It is at least possible, then, that \textsc{Poisson}, who had already worked successfully on the variation of double integrals in 1816 without, however, getting past the difficulties of integration by parts, found the solution to those difficulties in \textsc{Gauss} and was thus prompted to take up the theory of extrema of double integrals again. Some support for this conjecture comes from the fact that \textsc{Poisson} cites \textsc{Gauss}'s paper in the preface to his book \textit{Nouvelle théorie de l’action capillaire}, which appeared in 1831\begingroup\GPbothways{en-316}\footnote{loc. cit. p.~7: ``Since writing this book, I have learned of a memoir by Mr. \textsc{Gauss} that is now appearing under the title Principia generalia theoriae figurae fluidorum in statu aequilibrii (Göttingen 1830).'' \textsc{Poisson} then gives a brief account of \textsc{Gauss}'s paper, ending with the words: ``By the familiar rules of the calculus of variations we determine the unknown surface of the liquid that makes this sum [namely, the sum that \textsc{Gauss} denotes by $W$] a minimum, and, as we know, we find both the general equation of this surface and the particular equation of its boundary, which is the characteristic advantage of the method Mr. \textsc{Gauss} followed.'' Here the words ``as we know'' are incomprehensible, since before \textsc{Gauss} people had precisely \textls[100]{not} known how to find the boundary conditions. \textsc{Todhunter} had already expressed surprise that \textsc{Poisson} mentions \textsc{Gauss} in his work on capillarity but not in his paper on the calculus of variations; cf. \textsc{Todhunter}, loc. cit. 5), p.~54.}\endgroup. But as long as we do not know the date of this preface or when \textsc{Poisson} began his substantial paper on the calculus of variations (and by now these dates can hardly be established), the question whether the conjecture is right must remain open.

\textsc{Pagani} takes up \textsc{Gauss}'s work directly. He sets himself the problem of deriving \textsc{Gauss}'s results from the general theory of the variation of multiple integrals, a theory that he had carried beyond \textsc{Poisson} on several points. He first extends \textsc{Lagrange}'s fundamental formula (21) to multiple integrals, then shows how to transform the first variation for double and triple integrals by integration by parts, using \textsc{Gauss}'s formulas (41) and (42), and finally applies his general results to \textsc{Gauss}'s problem, as we shall discuss further below. Here, then, there is an unmistakable direct influence from \textsc{Gauss}. Unfortunately, \textsc{Pagani}'s paper has received little attention in the history of the calculus of variations, 
\Xleaf{en}{orig}{501}{V 44}
\ArithmeticHead{44}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}although it anticipated a considerable part of \textsc{Ostrogradsky}'s results in order of publication. By contrast, \textsc{Ostrogradsky}'s paper and the other papers listed above show no direct influence from \textsc{Gauss}; there is no doubt, though, that they were prompted, directly or indirectly, by \textsc{Poisson}'s paper.

All in all, the question of how far \textsc{Gauss}'s paper affected the general theory of extrema of multiple integrals hinges entirely on whether \textsc{Poisson}'s paper was influenced by \textsc{Gauss}. If it was, \textsc{Gauss} did in fact exert a lasting influence, for through \textsc{Poisson} he set in motion the whole series of papers on extrema of double integrals named above. If not, however, one must say that \textsc{Gauss}'s paper had almost no influence on the development of the general theory. This would presumably be because \textsc{Gauss} himself took no account of his predecessors' work and because his methods were too closely tailored to the particular variational problem that arises in the theory of capillarity.

\Xplace{en-V-s23}23. What we have said so far concerns the effect of \textsc{Gauss}'s paper on the \textls[100]{general} theory of extrema of double integrals. It remains to discuss the papers that deal with \textsc{Gauss}'s \textls[100]{particular} variational problem. They are concerned mainly with simplifying or generalizing \textsc{Gauss}'s proofs.

We should first mention some papers in which the general theory of the variation of double integrals is applied to \textsc{Gauss}'s variational problem. This is done by \textsc{Pagani}\begingroup\GPbothways{en-317}\footnote{\textsc{Pagani}, loc. cit. 26), pp.~96–99.}\endgroup{} in the paper already mentioned several times and by \textsc{Mainardi} (1851) in a section of a longer paper, \textit{Ricerche sul calcolo delle variazioni}\begingroup\GPbothways{en-318}\footnote{Annali di scienze matematiche e fisiche (\textsc{Tortolini}), vol. III (1852), pp.~187–190. In doing so, \textsc{Mainardi} makes the same sign error in \textsc{Green}'s formula as \textsc{Bordoni} (No. 16) and gets the correct final result only by canceling out this first error with a second one in equation (59) (above, p.~40).}\endgroup. Neither uses the formula (58) already available \Xleaf{en}{orig}{502}{V 45}\ArithmeticHead{45}{R}{EFFECTS OF GAUSS'S WORK.}\nobreak{}from \textsc{Bordoni} and \textsc{Poisson}; instead, each derives the boundary condition by a separate argument.

By contrast, \textsc{Jellett}\begingroup\GPbothways{en-319}\footnote{loc. cit. 13a), p.~280.}\endgroup{} (1850) finds the boundary condition not for \textsc{Gauss}'s problem, which, curiously, he does not mention, but for the more general problem of extremizing the double integral
\[
\iint[\mu(x,y,z)\sqrt{1+p^2+q^2}+\mu'(x,y,z)]\,dx\,dy.
\]
He does so by applying formula (58) directly, which gives the boundary condition with a minimum of calculation in the form
\[
\frac{1+pg_x+qg_y}{\sqrt{1+p^2+q^2}\sqrt{1+g_x^2+g_y^2}}=\text{Const.}
\]
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{502b}{V 45b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{65}
\ArithmeticHead{45}{R}{EFFECTS OF GAUSS'S WORK.}
\noindent\hspace*{\parindent}\Xplace{en-V-s24}24. At the end of his calculation of $\delta U$ (Art. 26), \textsc{Gauss} remarks that the value of $\delta U$ could have been found more easily by geometric reasoning. J. \textsc{Bertrand} (1848) gave such a more geometric solution of \textsc{Gauss}'s variational problem\begingroup\GPbothways{en-320}\footnote{\textit{Mémoire sur la théorie des phénomènes capillaires}, Journal de Mathématiques, vol. 13 (1848), pp.~196–198; cf. also J. \textsc{Bertrand}, \textit{Sur les surfaces isothermes orthogonales}, ibid., vol. 9 (1844), p.~119.}\endgroup. He imagines passing from the surface $U$ to the varied surface $\overline U$ by moving each point of $U$ an infinitesimal distance $\delta n$ along the normal through it. This gives the surface $\overline U$ except for an infinitesimally narrow strip between the vessel wall and the ruled surface formed by the normals along the boundary curve $P$. Let $\delta_2 U$ be the area of this strip, and let $\overline U_1$ be the rest of $\overline U$. To calculate first the increment $\delta_1 U=\overline U_1-U$, \textsc{Bertrand} divides the surface $U$ into elements by its two families of lines of curvature, and then infers from the properties of the lines of curvature the proportion
\begin{equation*}\tag{63}
\frac{d\overline U}{dU}=\frac{(R+\delta n)(R'+\delta n)}{RR'},
\end{equation*}
from which he gets
\begin{equation*}\tag{64}
\delta_1 U=\int dU\mathpunct{.}\delta n\mathpunct{.}\left(\frac{1}{R}+\frac{1}{R'}\right).
\end{equation*}
To calculate $\delta_2 U$, he divides the strip of the \Xleaf{en}{orig}{503}{V 46}\ArithmeticHead{46}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}surface $\overline U$ described above into elements by planes perpendicular to the boundary curve $P$. A simple infinitesimal geometric argument then gives
\[
\delta_2 U=-\int dP\mathpunct{.}\delta n\mathpunct{.}\operatorname{cotg} i.
\]

This gives at the same time a geometric interpretation of each of the two integrals that make up \textsc{Gauss}'s expression (45) for $\delta U$. The variations of the remaining terms of $\delta W$ and $\delta s$ are calculated by the same subdivisions.

E. \textsc{Lamarle}\begingroup\GPbothways{en-321}\footnote{\textit{Exposé géométrique du calcul différentiel et intégral}, Mémoires couronnés et autres mémoires publiés par l’Académie de Belgique, vol. XV (1863), pp.~572–573. \textsc{Lamarle} does not mention \textsc{Gauss}'s formula (45).}\endgroup{} (1863) gives a somewhat different derivation of equation (64). He too moves each point of the surface along the normal, but instead of dividing the surface patch into elements by its two families of lines of curvature, he uses any two mutually orthogonal families of curves. He calculates the variation in the area of an element with sides $d\sigma$, $d\sigma'$ from the formula
\[
\delta dU=d\sigma\mathpunct{.}\delta d\sigma'+d\sigma'\mathpunct{.}\delta d\sigma,
\]
by applying to $\delta d\sigma$ and $\delta d\sigma'$ the general formula for the variation of a curve element under normal displacement. — Closely related to these arguments of \textsc{Bertrand} and \textsc{Lamarle} is the derivation of \textsc{Gauss}'s formula for $\delta U$ that H. \textsc{Weber}\begingroup\GPbothways{en-322}\footnote{\textsc{Weber}, loc. cit. 51), pp.~69–70.}\endgroup{} (1903) gave in the notes to the German edition of \textsc{Gauss}'s paper. He differs from \textsc{Bertrand} mainly in that he does not divide the surface $U$ by its two families of lines of curvature or in any other special way, but derives the proportion (63) from the relation between a surface element $dU$ and its spherical image $d\omega$: $dU=RR'd\omega$.

\Xplace{en-V-s25}25. At the end of his calculation of $\delta U$ (Art. 26), \textsc{Gauss} also points out that throughout the derivation he had tacitly assumed that on the whole surface $U$ the ordinate $z$ is a single-valued function of $x,y$ and that $\zeta$ is always positive. He shows how a suitable subdivision of the surface lets one dispense with this restrictive assumption \Xleaf{en}{orig}{504}{V 47}\ArithmeticHead{47}{R}{EFFECTS OF GAUSS'S WORK.}\nobreak{}and adds that the same degree of generality might have been achieved from the outset by using a somewhat different method. As H. \textsc{Weber} already noted, \textsc{Gauss} undoubtedly meant treating the whole problem in parametric representation. H. \textsc{Weber} (1903) carried out the calculation of $\delta U$ in this form in his notes to the German edition of \textsc{Gauss}'s paper\begingroup\GPbothways{en-323}\footnote{\textsc{Weber}, loc. cit. 51), pp.~63–69.}\endgroup. But even earlier (1900), in his \textit{Lehrbuch der Variationsrechnung} (\S\S~64, 65), \textsc{Kneser} had applied the general theory of extrema of double integrals in parametric representation to \textsc{Gauss}'s variational problem, giving what is probably the finest solution to the problem in point of generality, elegance, and rigor.

In this approach, which seems to have been used first by \textsc{Weierstrass} in his lectures, the admissible surfaces are taken in parametric representation, as \textsc{Poisson} had already done. But unlike \textsc{Poisson}, for whom parametric representation was only a temporary aid that he discarded as soon as possible, here one keeps it from beginning to end. Accordingly, the double integral to be investigated is taken from the outset in the form
\[
J=\iint\Phi(x,y,z;\ x_u,y_u,z_u;\ x_v,y_v,z_v)\,du\,dv,
\]
where the function $\Phi$ must satisfy a certain condition, first stated by G. \textsc{Kobb}\begingroup\GPbothways{en-324}\footnote{\textit{Sur les maxima et les minima des intégrales doubles}, Acta Mathematica, vol. 16 (1892), p.~68.}\endgroup{} (1892), so that the value of the integral depends only on the surface and not on the particular choice of parameter. Only the functions $x,y,z$ are varied, not the independent variables $u,v$.

For the integral $U$ one then puts $\Phi=\sqrt{EG-F^2}$, and \textsc{Gauss}'s formula (45) for $\delta U$ follows without difficulty. \textsc{Kneser} then applies the same formula, with the necessary changes, to calculate $\delta T$ as well, as \textsc{Pagani} had already done. One need only keep in mind that here $\cos(4,5)=0$ and that direction 7 is now replaced by the direction opposite to direction 8. The triple integrals $s$ and $\int z\,ds$ are \Xleaf{en}{orig}{505}{V 48}\ArithmeticHead{48}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}reduced by \textsc{Kneser}, using \textsc{Gauss}'s formula (42), to surface integrals taken over the entire surface of the liquid, that is, over $U$ and $T$. Thus, if $d\sigma$ is an element of this entire surface, he finds for $s$ the formula already given in essentials by \textsc{Gauss},
\[
s=\tfrac13\int[x\cos(n,x)+y\cos(n,y)+z\cos(n,z)]\,d\sigma,
\]
and further
\[
\int z\,ds=\int\frac{z^2}{2}\cos(n,z)\,d\sigma.
\]

To derive the boundary condition in the end, \textsc{Kneser} uses a procedure modeled on \textsc{Lagrange}'s method of multipliers, which \textsc{Pagani} had already used for the same purpose.
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{505b}{V 48b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{70}
\ArithmeticHead{48}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\hspace*{\parindent}\Xplace{en-V-s26}26. In this connection we should also mention a distinctive and elegant method that H. \textsc{Minkowski} (1907) used to calculate $\delta U$ in his encyclopedia article\begingroup\GPbothways{en-325}\footnote{\textit{Encyklopädie der Mathematischen Wissenschaften}, vol. V 1, pp.~561–563.}\endgroup{} on capillarity.

In keeping with \textsc{Euler}'s view of the process of variation, the surface $U$ is taken as a member of a family of surface patches with surface parameters $u,v$ and family parameter $\varepsilon$, all the patches corresponding to the same region in the $u,v$ plane. On every surface in the family the two families of lines of curvature are now chosen as parameter curves. The variables $u,v,\varepsilon$ can then also be taken as curvilinear coordinates in space. In these coordinates the square of the line element can be written in the form
\begin{equation*}\tag{65}
dx^2+dy^2+dz^2=L_1^2(du-l_1\,d\varepsilon)^2+L_2^2(dv-l_2\,d\varepsilon)^2+N^2\,d\varepsilon^2.
\end{equation*}

For any surface of the family, the expression for the area is then
\[
U(\varepsilon)=\iint L_1 L_2\,du\,dv,
\]
and hence
\begin{equation*}\tag{66}
\frac{dU(\varepsilon)}{d\varepsilon}=\iint\left(L_1\frac{\partial L_2}{\partial\varepsilon}+L_2\frac{\partial L_1}{\partial\varepsilon}\right)du\,dv.
\end{equation*}

To transform the integrand, one now uses an infinitesimal geometric argument that draws on the characteristic property of lines of curvature and has at its center \Xleaf{en}{orig}{506}{V 49}\ArithmeticHead{49}{R}{EFFECTS OF GAUSS'S WORK.}\nobreak{}\textsc{Bertrand}'s proportion (63). It gives the relation
\[
\frac{N}{R}=\frac{1}{L_1}\left(\frac{\partial L_1}{\partial u}l_1+\frac{\partial L_2}{\partial v}l_2+\frac{\partial L_1}{\partial\varepsilon}+L_1\frac{\partial l_1}{\partial\varepsilon}\right)
\]
for one principal radius of curvature and an analogous relation for $R'$. The two together give the following expression for the mean curvature:
\begin{equation*}\tag{67}
L_1 L_2 N\left(\frac{1}{R}+\frac{1}{R'}\right)
=L_1\frac{\partial L_2}{\partial\varepsilon}+L_2\frac{\partial L_1}{\partial\varepsilon}
+\frac{\partial(L_1 L_2 l_1)}{\partial u}+\frac{\partial(L_1 L_2 l_2)}{\partial v}.
\end{equation*}

If one now replaces the integrand in (66) by its value from this equation and uses \textsc{Green}'s formula, a short calculation gives \textsc{Gauss}'s formula (45) for $\delta U$.

H. A. \textsc{Schwarz}\begingroup\GPbothways{en-326}\footnote{\textit{Ueber ein die Flächen kleinsten Flächeninhalts betreffendes Problem der Variationsrechnung} (1885), Gesammelte mathematische Abhandlungen, vol. I, pp.~229–233; cf. also No. 27 below.}\endgroup{}, incidentally, had already derived the formula corresponding to \textsc{Minkowski}'s formula (67) by purely analytical means, under somewhat different restrictions on the curvilinear coordinates $u,v,\varepsilon$. He writes in general
\begin{equation*}\tag{68}
dx^2+dy^2+dz^2=E\,du^2+2F\,du\,dv+G\,dv^2+2H\,du\,d\varepsilon+2I\,dv\,d\varepsilon+K\,d\varepsilon^2
\end{equation*}
and then makes the special assumption that $H=0$, $I=0$. Under this assumption he proves the equation
\begin{equation*}\tag{69}
\sqrt{EG-F^2}\sqrt K\left(\frac{1}{R}+\frac{1}{R'}\right)
=\frac{\partial\sqrt{EG-F^2}}{\partial\varepsilon}.
\end{equation*}

Both \textsc{Minkowski}'s formula (67) and \textsc{Schwarz}'s formula (69) are, incidentally, special cases of the following general formula, which holds for arbitrary families of surfaces without any special restriction when the square of the line element is taken in the form (68):
\begin{equation*}\tag{70}
J\left(\frac{1}{R}+\frac{1}{R'}\right)
=\frac{\partial}{\partial\varepsilon}\sqrt{EG-F^2}
-\frac{\partial}{\partial u}\left(\frac{GH-FI}{\sqrt{EG-F^2}}\right)
-\frac{\partial}{\partial v}\left(\frac{EI-FH}{\sqrt{EG-F^2}}\right).
\end{equation*}
Here $J$ denotes the Jacobian determinant
\[
J=\frac{\partial(x,y,z)}{\partial(u,v,\varepsilon)}.
\]
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{507}{V 50}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{72}
\ArithmeticHead{50}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\hspace*{\parindent}\Xplace{en-V-s27}27. The investigations we have discussed in the preceding numbers were concerned with simplifying or generalizing \textsc{Gauss}'s proofs. To conclude, we have still to discuss some \textls[100]{applications} of \textsc{Gauss}'s formula for the variation of area \textls[100]{to families of minimal surfaces}.

First to be mentioned is the following theorem, which \textsc{Lamarle}\begingroup\GPbothways{en-327}\footnote{\textsc{Lamarle}, loc. cit. 67), p.~576.}\endgroup{} (1863) derived from formula (64): ``Let $A$ be a one-parameter family of minimal surfaces. Draw a closed curve on one of them and pass through it a surface $B$ that meets every surface of the family orthogonally. Then the patches that the tubular surface $B$ cuts out of the different surfaces of the family $A$ all have the same area.''

Still more important for the calculus of variations is a closely related theorem of H. A. \textsc{Schwarz}\begingroup\GPbothways{en-328}\footnote{\textsc{Schwarz}, loc. cit. 72), pp.~224–227. We have kept our notation as close as possible to \textsc{Gauss}'s.}\endgroup{} (1885). \textsc{Schwarz} starts from the observation that in the special case where $U$ is a minimal surface, expression (45) for $\delta U$ reduces to the line integral and can therefore be written, using (46), as
\begin{equation*}\tag{71}
\delta U=-\int\delta p\mathpunct{.}\cos i\mathpunct{.}dP,
\end{equation*}
if $\delta p$ denotes the projection of the variation vector onto direction 8. \textsc{Schwarz} now considers a one-parameter family of minimal surface patches $U(\varepsilon)$ whose boundary curves $P(\varepsilon)$ are all to lie on the vessel wall. Assume further that no two minimal surface patches have a point in common when $\varepsilon$ is restricted to a definite interval, say $(0,1)$. Let the surfaces $U_0$ and $U$ correspond to the values $\varepsilon=0$ and $\varepsilon=1$. As $\varepsilon$ increases from 0 to 1, the family of boundary curves $P(\varepsilon)$ sweeps out a belt-shaped strip $F$ of the vessel wall $T$. Now, corresponding to the increasing sequence
\[
\varepsilon=0,\ \varepsilon',\ \varepsilon'',\ .\, .\, .,\ \varepsilon^{(n)},\ 1,
\]
we pick out from the family a sequence of minimal surface patches \Xleaf{en}{orig}{508}{V 51}
\ArithmeticHead{51}{R}{EFFECTS OF GAUSS'S WORK.}
\begin{equation*}\tag{72}
U_0,\ U',\ U'',\ .\, .\, .\ \ U^{(n)},\ U.
\end{equation*}
Formula (71) then holds approximately for the difference in area between two successive patches of the sequence. At the same time, the boundary curves of the surface patches (72), together with a number of orthogonal trajectories of the family $P(\varepsilon)$, divide the strip $F$ into elements. The area $dF$ of such an element is given by
\[
dF=\delta p\mathpunct{.}dP.
\]

Summing and passing to the limit gives
\begin{equation*}\tag{73}
U-U_0=-\int\cos i(\varepsilon)\,dF,
\end{equation*}
where the surface integral is to be taken over the strip $F$, and $i(\varepsilon)$ denotes the ``contact angle'' for the minimal surface $U(\varepsilon)$ that passes through the location of the element $dF$.

If, in particular, the surface $U_0$ shrinks to a point and the strip $F$ accordingly becomes the surface $T$, then equation (73) becomes
\[
U=-\int\cos i(\varepsilon)\,dT,
\]
with the integral taken over the surface $T$. If we also put $\omega=\pi-i(\varepsilon)$, we get \textsc{Schwarz}'s fundamental theorem:
\[
T-U=\int(1-\cos\omega)\,dT.
\]

For the problem of minimal surfaces, this theorem corresponds to \textsc{Weierstrass}'s fundamental theorem on expressing the total variation of a definite integral in terms of the $E$-function. \textsc{Schwarz} also gave a purely analytical proof of his theorem, based on formula (69) mentioned in the preceding number.
\par\begin{center}\rule{24mm}{0.3pt}\end{center}
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{509}{V 52}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\ArithmeticHead{52}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\Needspace{7\baselineskip}\begin{center}\bfseries \Xplace{en-V-h10}Part II: The Disquisitiones generales circa superficies curvas.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}1. The connections between the \textit{Disquisitiones generales circa superficies curvas} and the calculus of variations all come through the theory of geodesic lines. The points to consider are
\begin{list}{}{\setlength{\leftmargin}{2.8em}\setlength{\labelwidth}{1.8em}\setlength{\labelsep}{.5em}\setlength{\topsep}{0pt}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}}
\item[1)] the derivation of the differential equation of geodesic lines (Arts. 14, 18),
\item[2)] the theorems on geodesic polar and parallel coordinates (Arts. 15, 16, 19, 22),
\item[3)] the theorem on the total curvature of a geodesic triangle (Art. 20).
\end{list}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-h11}\textls[100]{A. The differential equation of geodesic lines.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}2. The history of geodesic lines before \textsc{Gauss} has been set out in detail by \textsc{Stäckel}\begingroup\GPbothways{en-329}\footnote{P. \textsc{Stäckel}, \textit{Bemerkungen zur Geschichte der geodätischen Linien}, Leipziger Berichte, vol. 45 (1893), p.~444; cf. also G. \textsc{Eneström}, \textit{Sur la découverte de l’équation générale des lignes géodesiques}, Bibliotheca mathematica (2), vol. 13 (1899), p.~19 and P. \textsc{Stäckel}, \textit{Gauss als Geometer}, Materialien für eine wissenschaftl. Biographie von Gauss, no. 5, 1918 and Werke X 2, essay 4, No. 30. At the end of the last-named paper there is also a bibliography of \textsc{Gauss}'s \textit{Disquisitiones}.}\endgroup. We can therefore confine ourselves to pointing out the places where \textsc{Gauss} went beyond his predecessors.

\textsc{Gauss} derived the differential equation of geodesic lines in two different ways, taking the surface in one case to be given by an equation between the coordinates (Art. 14), and in the other in parametric representation (Art. 19).
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-s28}\textls[100]{a) The surface is given by an equation.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}3. Here \textsc{Gauss} follows \textsc{Lagrange}. In the \textit{Leçons sur le calcul des fonctions} (1806 edition)\begingroup\GPbothways{en-330}\footnote{Oeuvres de \textsc{Lagrange}, vol. X, p.~435.}\endgroup, \textsc{Lagrange} had derived the differential equation of geodesic lines from the variational problem
\[
\int\sqrt{1+\left(\frac{dy}{dx}\right)^2+\left(\frac{dz}{dx}\right)^2}\,dx=\text{minimum}
\] \Xleaf{en}{orig}{510}{V 53}\ArithmeticHead{53}{R}{THE DIFFERENTIAL EQUATION OF GEODESIC LINES.}\nobreak{}with the side condition
\begin{equation*}\tag{1}
F(x,y,z)=0,
\end{equation*}
arriving at the form
\[
R\frac{d}{dx}\left(\frac{dy}{ds}\right)-Q\frac{d}{dx}\left(\frac{dz}{ds}\right)=0,
\]
where
\[
P=\frac{\partial F}{\partial x},\quad Q=\frac{\partial F}{\partial y},\quad R=\frac{\partial F}{\partial z}.
\]
From this he then deduced the fundamental property of geodesic lines: the osculating plane of the curve is perpendicular to the tangent plane of the surface.

\textsc{Gauss} departs from this only in taking the admissible curves in parametric representation and therefore writing the length integral in the form
\[
\int\sqrt{\left(\frac{dx}{dw}\right)^2+\left(\frac{dy}{dw}\right)^2+\left(\frac{dz}{dw}\right)^2}\,dw.
\]
The advantage is that he gets the differential equation of geodesic lines in the \textls[100]{symmetric} form
\begin{equation*}\tag{2}
\frac{d^2x}{ds^2}:\frac{d^2y}{ds^2}:\frac{d^2z}{ds^2}=P:Q:R,
\end{equation*}
which directly expresses their characteristic property.

As to the rigor of the variational argument, \textsc{Gauss} does not go beyond \textsc{Lagrange}. From the vanishing of the first variation in the form
\[
\int\left(\delta x\,d\left(\frac{dx}{ds}\right)+\delta y\,d\left(\frac{dy}{ds}\right)+\delta z\,d\left(\frac{dz}{ds}\right)\right)=0,
\]
he concludes, with an ``it is clear'' that evidently refers to \textsc{Lagrange}, that
\[
\delta x\,d\left(\frac{dx}{ds}\right)+\delta y\,d\left(\frac{dy}{ds}\right)+\delta z\,d\left(\frac{dz}{ds}\right)=0.
\]
Together with the equation
\[
P\delta x+Q\delta y+R\delta z=0
\]
that follows from (1), this equation leads to the proportion (2).
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{511}{V 54}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{2}
\ArithmeticHead{54}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-s29}\textls[100]{b) The surface is given in parametric representation.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}4. In the second derivation of the differential equation of geodesic lines, which \textsc{Gauss} gives in Art. 19, the surface is assumed to be given in parametric representation. We have a variational problem of the simplest type, without side conditions:
\begin{equation*}\tag{4}
\int\sqrt{E\,dp^2+2F\,dp\,dq+G\,dq^2}=\text{minimum.}
\end{equation*}

\textsc{Gauss} chooses $q$ as the independent variable and thus gets the following differential equation for $p$ as a function of $q$:
\begin{equation*}\tag{5}
\frac{\partial E}{\partial p}\,dp^2+2\frac{\partial F}{\partial p}\,dp\,dq+\frac{\partial G}{\partial p}\,dq^2
=2\,ds\mathpunct{.}d\frac{E\,dp+F\,dq}{ds}.
\end{equation*}
After carrying out the differentiation and introducing the angle $\theta$ that the geodesic line makes with the $p$ direction, he brings it to the form
\begin{equation*}\tag{6}
\sqrt{EG-F^2}\,d\theta=\tfrac12\frac{F}{E}\,dE+\tfrac12\frac{\partial E}{\partial q}\,dp
-\frac{\partial F}{\partial p}\,dp-\tfrac12\frac{\partial G}{\partial p}\,dq.
\end{equation*}

Here too, to be sure, \textsc{Gauss} was not altogether without predecessors. For not only had \textsc{Euler}\begingroup\GPbothways{en-331}\footnote{L. \textsc{Euler}, \textit{Methodus inveniendi lineas curvas maximi minimive proprietate gaudentes}, Lausanne 1744, p.~138.}\endgroup{} already derived the differential equation corresponding to (5) in 1744 for the special case where the surface is given in the form
\[
z=f(x,y),
\]
starting from the variational problem
\[
\int\sqrt{dx^2+dy^2+(T\,dx+V\,dy)^2}=\text{minimum},
\]
with
\[
dz=T\,dx+V\,dy,
\]
but in a later paper\begingroup\GPbothways{en-332}\footnote{L. \textsc{Euler}, \textit{Accuratior evolutio problematis de linea brevissima in superficie quacunque ducenda}, Nova Acta Acad. Petropol., vol. 15 (1799–1802), 1806, p.~46 (presented on 25 January 1779).}\endgroup{} (1779) he had also brought the differential equation to the remarkable form
\begin{equation*}\tag{7}
\frac{ds}{1+s^2}=\frac{dk}{(1+k^2)\sqrt{1+h^2}},
\end{equation*}
\Xleaf{en}{orig}{512}{V 55}
\ArithmeticHead{55}{R}{GEODESIC POLAR AND PARALLEL COORDINATES.}\nobreak{} where
\[
k=\frac{V}{T},\quad h^2=T^2+V^2,\quad s\sqrt{1+h^2}=\frac{V\,dx-T\,dy}{T\,dx+V\,dy}.
\]

Now M. \textsc{Cantor}\begingroup\GPbothways{en-333}\footnote{M. \textsc{Cantor}, \textit{Vorlesungen über Geschichte der Mathematik}, vol. 4, Leipzig 1908, p.~539. \textsc{Cantor} writes $\operatorname{tg} w$ instead of $\operatorname{cotg} w$.}\endgroup{} had already pointed out that $s=\operatorname{cotg} w$ if $w$ denotes the angle that the geodesic line makes with the curve of the family $z=\text{const.}$ passing through the point in question. And indeed, in the special case of a parametric representation in which $z=q$, \textsc{Gauss}'s formula (6) becomes identical with \textsc{Euler}'s formula (7).
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-s30}\textls[100]{B. The theorems on geodesic polar and parallel coordinates.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}5. These are the only places where \textsc{Gauss} himself applies the calculus of variations directly. But this accounts for only the tiniest part of the connections between the \textit{Disquisitiones} and the calculus of variations.

For the problem of geodesic lines in the form (4) is a special case of the more general variational problem of making the integral
\begin{equation*}\tag{8}
J=\int F(x,y,x',y')\,dt
\end{equation*}
with
\[
x'=\frac{dx}{dt},\quad y'=\frac{dy}{dt}
\]
(where the function $F$ is positively homogeneous of degree one in the variables $x',y'$) an extremum by choosing a curve
\[
x=x(t),\quad y=y(t).
\]
All theorems about geodesic lines can therefore be divided into two classes:
\par\noindent\hspace*{\parindent}1) those that are special cases of corresponding general theorems about this variational problem, and
\par\noindent\hspace*{\parindent}2) those for which this is not the case.

Now a number of \textsc{Gauss}'s theorems on geodesic lines belong to the first category, and these in turn bore fruit in the calculus of variations when later authors recognized them as special cases of \Xleaf{en}{orig}{513}{V 56}\ArithmeticHead{56}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}more general variational theorems. Alongside these are further theorems that, without directly generalizing \textsc{Gauss}'s theorems, may be called ``related'' in the sense that they and his are special cases of one and the same general variational theorem.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{513b}{V 56b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{5}
\ArithmeticHead{56}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-h12}\textls[100]{1) The transversal theorem.}\end{center}\nopagebreak[4]
\par\Needspace{5\baselineskip}\noindent\hspace*{\parindent}\Xplace{en-V-s31}a) \textsc{Gauss}'s theorem for geodesic lines.
\par\noindent\hspace*{\parindent}6. Here we should mention first \textsc{Gauss}'s theorem on geodesic polar coordinates (Art. 15): ``If geodesic lines of equal length are drawn on a surface in all directions from the same starting point, then the curve joining their endpoints meets all the geodesic lines at right angles'', and the analogous theorem on geodesic parallel coordinates (Art. 16): ``If geodesic lines of equal length are drawn from the points of a given curve on a surface, at right angles to the curve and toward the same side, then the curve joining their endpoints meets all the geodesic lines at right angles.'' As \textsc{Gauss} himself noted, one can take the first theorem as a special case of the second by shrinking the given curve to a point (an infinitesimal circle).

\textsc{Gauss}'s proof\begingroup\GPbothways{en-334}\footnote{This proof already appears in the first draft of the \textit{Disquisitiones}, from 1825, \textit{Neue allgemeine Untersuchungen über die krummen Flächen}, Art. 17, \textsc{Gauss}'s Werke, vol. VIII, p.~437.}\endgroup{} of the two theorems amounts to introducing geodesic polar or parallel coordinates $r,\varphi$ on the surface and then showing that for such a system of curvilinear coordinates the quantity
\begin{equation*}\tag{9}
S(r,\varphi)=\frac{\partial x}{\partial r}\frac{\partial x}{\partial\varphi}
+\frac{\partial y}{\partial r}\frac{\partial y}{\partial\varphi}
+\frac{\partial z}{\partial r}\frac{\partial z}{\partial\varphi}
\end{equation*}
(which \textsc{Gauss} otherwise denotes by $F$) vanishes. For the partial derivative
\[
\begin{aligned}
\frac{\partial S}{\partial r}={}&\frac{\partial^2x}{\partial r^2}\frac{\partial x}{\partial\varphi}
+\frac{\partial^2y}{\partial r^2}\frac{\partial y}{\partial\varphi}
+\frac{\partial^2z}{\partial r^2}\frac{\partial z}{\partial\varphi}\\
&+\frac12\frac{\partial}{\partial\varphi}\left(\left(\frac{\partial x}{\partial r}\right)^2+\left(\frac{\partial y}{\partial r}\right)^2+\left(\frac{\partial z}{\partial r}\right)^2\right)
\end{aligned}
\]
vanishes because, on the one hand, the geometric meaning of $r$ as arc length along a geodesic line gives \Xleaf{en}{orig}{514}{V 57}
\ArithmeticHead{57}{R}{THE TRANSVERSAL THEOREM.}
\begin{equation*}\tag{10}
\left(\frac{\partial x}{\partial r}\right)^2+\left(\frac{\partial y}{\partial r}\right)^2+\left(\frac{\partial z}{\partial r}\right)^2=1,
\end{equation*}
and on the other hand, the fundamental property (2) of geodesic lines makes the first sum vanish as well. Hence
\begin{equation*}\tag{11}
S(r,\varphi)=S(0,\varphi),
\end{equation*}
and the latter quantity is zero, as follows for the second theorem from the construction and for the first from the passage to the limit indicated above.
\par\par\Needspace{5\baselineskip}\noindent\hspace*{\parindent}\Xplace{en-V-s32}b) \textsc{Kneser}'s transversal theorem.
\par\noindent\hspace*{\parindent}7. In trying to extend these theorems to the general integral (8), everything depends on what one takes to generalize the intersection of a geodesic line by a curve at right angles. \textsc{Kneser}\begingroup\GPbothways{en-335}\footnote{A. \textsc{Kneser}, \textit{Lehrbuch der Variationsrechnung}, Braunschweig 1900, \S~15.}\endgroup{} recognized that the \textls[100]{transversal} intersection of an extremal by a curve is the right generalization, and accordingly arrived at the \textls[100]{transversal theorem} as a generalization of \textsc{Gauss}'s second theorem: ``If on the various extremals of a family we mark off arcs in the positive direction from their intersections with a transversal $\mathfrak C_0$, such that the arcs give the same constant value for the integral $J$, then the curve joining their endpoints is again a transversal of the family'', and a corresponding theorem for the special case where the initial curve $\mathfrak C_0$ shrinks to a point. To prove this theorem, \textsc{Kneser} starts with a field of extremals and deduces it from \textsc{Hamilton}'s formulas (24) for the partial derivatives of the field integral, which we shall discuss below. The theorem, however, does not depend on the assumption that the family of extremals under consideration forms a field, and it can be proved without using formulas (24) by a direct generalization of \textsc{Gauss}'s reasoning.

Indeed, let a family of extremals with parameter $v$ be given, and let $\mathfrak C_0$ be a curve that meets each extremal of the family at one point. If the function $F$ is positive along the extremals of the family, we can then mark off an arc $QP$ on the extremal $v$, starting from its point of intersection $Q$ with the curve $\mathfrak C_0$ and proceeding in the positive direction, for which the integral $J$ takes a prescribed positive value $u$. The coordinates $x,y$ 
\Xleaf{en}{orig}{515}{V 58}
\ArithmeticHead{58}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{} of the point $P$ are then single-valued functions of $u$ and $v$,
\begin{equation*}\tag{12}
x=X(u,v),\quad y=Y(u,v),
\end{equation*}
and by the meaning of $u$ we have, as the counterpart of equation (10),
\begin{equation*}\tag{13}
F(X,Y,X_u,Y_u)=1.
\end{equation*}

Now form the expression
\begin{equation*}\tag{14}
S(u,v)=F_{x'}(X,Y,X_u,Y_u)X_v+F_{y'}(X,Y,X_u,Y_u)Y_v,
\end{equation*}
whose vanishing means that the curve $u=\text{const.}$ through the point $P$ cuts the extremal $QP$ transversally at $P$. Then
\begin{equation*}\tag{15}
\frac{\partial S}{\partial u}=\frac{\partial F}{\partial v}
-\left[X_v\left(F_x-\frac{\partial}{\partial u}F_{x'}\right)+Y_v\left(F_y-\frac{\partial}{\partial u}F_{y'}\right)\right].
\end{equation*}
Since the curve $QP$ is an extremal, we have
\begin{equation*}\tag{16}
\frac{\partial S}{\partial u}=\frac{\partial F}{\partial v},
\end{equation*}
so by (13), $\frac{\partial S}{\partial u}=0$, and hence
\begin{equation*}\tag{17}
S(u,v)=S(0,v).
\end{equation*}

If, in particular, the curve $\mathfrak C_0$ is a transversal of the family of extremals, then $S(0,v)=0$ and hence, in general, $S(u,v)=0$. This proves the theorem.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{515b}{V 58b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{7}
\GaussNewcommand{\BolzaEqualAboveLess}{\mathrel{\vcenter{\offinterlineskip\hbox{$\scriptstyle=$}\kern-.15ex\hbox{$<$}}}}
\ArithmeticHead{58}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\par\Needspace{5\baselineskip}\noindent\hspace*{\parindent}\Xplace{en-V-s33}c) Related theorems and further generalizations.
\par\noindent\hspace*{\parindent}8. Alongside \textsc{Kneser}'s transversal theorem, which appears as a direct generalization of \textsc{Gauss}'s theorem, stand, as ``related'' theorems in the sense defined above, the theorem on \textls[100]{parallel surfaces}, which concerns an extremum of the integral
\begin{equation*}\tag{18}
\int\sqrt{x'^2+y'^2+z'^2}\,dt,
\end{equation*}
and the theorem of \textsc{Thomson} and \textsc{Tait}\begingroup\GPbothways{en-336}\footnote{W. \textsc{Thomson} and P. G. \textsc{Tait}, \textit{Treatise on Natural Philosophy}, Oxford 1867, vol. 1, p.~244; German translation by \textsc{Helmholtz} and \textsc{Wertheim} under the title \textit{Handbuch der theoretischen Physik}, vol. I, part I, Braunschweig 1871, p.~272.}\endgroup{} on surfaces of equal \Xleaf{en}{orig}{516}{V 59}\ArithmeticHead{59}{R}{THE TRANSVERSAL THEOREM.}\nobreak{}action and the theorem of \textsc{Malus}\begingroup\GPbothways{en-337}\footnote{First stated by W. R. \textsc{Hamilton}, \textit{Theory of systems of rays}, Transactions of the Royal Irish Academy, vol. 15 (1828), Introduction No. 106. Cf. also H. \textsc{Weber}, \textit{Ueber den Satz von Malus für krummlinige Lichtstrahlen}, Rendiconti del Circolo Matematico di Palermo, vol. 29 (1910), p.~404.}\endgroup{} for curved light rays in a medium with continuously varying refractive index, in which the preceding integral is replaced by the somewhat more general integral
\[
\int n(x,y,z)\sqrt{x'^2+y'^2+z'^2}\,dt.
\]

These theorems and \textsc{Gauss}'s theorem are all special cases of the transversal theorem for the integral
\begin{equation*}\tag{19}
J=\int F(x_1,x_2,\ldots,x_n,x'_1,x'_2,\ldots,x'_n)\,dt\equiv\int F(x,x')\,dt,
\end{equation*}
where $F$ is again positively homogeneous of degree one in $x'_1,x'_2,\ldots,x'_n$. In the most general case we have an $m$-parameter family of extremals of this integral $(1\BolzaEqualAboveLess m\BolzaEqualAboveLess n-1)$, with parameters $v_1,v_2,\ldots,v_m$, and an $m$-dimensional manifold
\[
\mathfrak C_0:x_k=\xi_k(v_1,v_2,\ldots,v_m),\qquad k=1,2,\ldots,n
\]
that cuts the family of extremals transversally. That is, at its intersection with the extremal $v_1,v_2,\ldots,v_m$, the $m$ equations
\[
\sum_{i=1}^n F_{x'_i}(x,x')\frac{\partial\xi_i}{\partial v_h}=0,\qquad h=1,2,\ldots,m
\]
are satisfied. Accordingly, in place of the single function $S(u,v)$ we now have the $m$ functions
\begin{equation*}\tag{20}
S_h(u,v_1,v_2,\ldots,v_m)=\sum_{i=1}^n F_{x'_i}(X,X')\frac{\partial X_i}{\partial v_h},\qquad h=1,2,\ldots,m,
\end{equation*}
if the given family of extremals is represented by the equations
\[
x_k=X_k(u,v_1,v_2,\ldots,v_m),\qquad k=1,2,\ldots,n
\]
and $u$ has a meaning analogous to its meaning above, so that
\[
F(X,X')=1.
\]

Here too, \textsc{Gauss}'s fundamental equation
\begin{equation*}\tag{21}
\frac{\partial S_h}{\partial u}=0,\qquad h=1,2,\ldots,m
\end{equation*}
holds, and from it the transversal theorem follows just as in the case $n=2$.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{517}{V 60}
\ArithmeticHead{60}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\hspace*{\parindent}A further ``related'' theorem is the theorem of \textsc{Malus} and \textsc{Dupin}\begingroup\GPbothways{en-338}\footnote{On the history of the theorem, cf. G. \textsc{Darboux}, \textit{Leçons sur la théorie générale des surfaces}, vol. II (Paris 1889), p.~280. According to this account, \textsc{Malus}'s first paper dates from 1808.}\endgroup{} on systems of reflected and refracted straight rays, with the addition by \textsc{Hamilton}\begingroup\GPbothways{en-339}\footnote{loc. cit. 9), Art. 13.}\endgroup{} that in the case of reflections the length $\Sigma\rho$ of the polygonal path of a light ray between any two surfaces orthogonal to the rays is constant, while in the case of refractions $\Sigma\rho$ must be replaced by $\Sigma n\rho$, where $n$ denotes the refractive index of the medium in question.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{517b}{V 60b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{11}
\ArithmeticHead{60}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-s34}\textls[100]{2) Relations to the independence theorem.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}9. \textsc{Gauss}'s investigations in Arts. 21 and 22 take us deeper still into the very heart of the modern calculus of variations.

Suppose we are given a field of extremals for the integral
\begin{equation*}\tag{8}
J=\int F(x,y,x',y')\,dt
\end{equation*}
and a transversal $\mathfrak C_0$ of that field. If $p(x,y),q(x,y)$ denote the direction cosines of the extremal of the field that passes through the point $x,y$, taken at the point $x,y$, and $V(x,y)$ denotes the \textls[100]{field integral}\begingroup\GPbothways{en-340}\footnote{That is, the value of the integral $J$ taken along the field extremal that passes through the point $x,y$, from its intersection with the curve $\mathfrak C_0$ to the point $x,y$.}\endgroup{} referred to the initial curve $\mathfrak C_0$, then for the partial derivatives of the function $V$ we have ``\textsc{Hamilton}'s formulas''\begingroup\GPbothways{en-341}\footnote{Included as a special case in \textsc{Hamilton}'s more general formulas (35); see \textsc{Hamilton}, loc. cit. 9), First supplement, vol. 16, Art. 3; cf. also \textsc{Kneser}, \textit{Lehrbuch} (1900), \S\S~15, 19.}\endgroup
\begin{equation*}\tag{24}
\frac{\partial V}{\partial x}=F_{x'}(x,y,p,q),\quad\frac{\partial V}{\partial y}=F_{y'}(x,y,p,q).
\end{equation*}
These give, on the one hand, the integrability condition
\begin{equation*}\tag{25}
\frac{\partial F_{x'}(x,y,p,q)}{\partial y}=\frac{\partial F_{y'}(x,y,p,q)}{\partial x}
\end{equation*}
and, on the other, by eliminating $p,q$, the ``\textsc{Jacobi-Hamilton} partial differential equation''
\begin{equation*}\tag{26}
\Phi\left(x,y,\frac{\partial V}{\partial x},\frac{\partial V}{\partial y}\right)=0
\end{equation*}
for the function $V$. From here one then comes directly to \Xleaf{en}{orig}{518}{V 61}\ArithmeticHead{61}{R}{RELATIONS TO THE INDEPENDENCE THEOREM.}\nobreak{}the proof of sufficiency for an extremum of the integral $J$, either by \textsc{Weierstrass}'s construction or by \textsc{Hilbert}'s invariant integral
\begin{equation*}\tag{27}
J^*=\int[F_{x'}(x,y,p,q)\,dx+F_{y'}(x,y,p,q)\,dy].
\end{equation*}

The first seeds of this theory are already to be found in \textsc{Gauss} (Art. 22) and in the paper by \textsc{Hamilton} mentioned above, which appeared almost simultaneously with the \textit{Disquisitiones}.
\par\par\Needspace{5\baselineskip}\noindent\hspace*{\parindent}\Xplace{en-V-s35}a) \textsc{Gauss}'s formulas.
\par\noindent\hspace*{\parindent}10. In Art. 22, using his general results on passing from one system of curvilinear coordinates $p,q$ to a second system $p',q'$, \textsc{Gauss} proves for the special case of geodesic parallel coordinates $r,\varphi$ the formulas
\begin{equation*}\tag{28}
\frac{\partial r}{\partial p}=\sqrt E\cos(\omega-\psi),\quad\frac{\partial r}{\partial q}=\sqrt G\cos\psi,
\end{equation*}
\begin{equation*}\tag{29}
E\left(\frac{\partial r}{\partial q}\right)^2-2F\frac{\partial r}{\partial p}\frac{\partial r}{\partial q}+G\left(\frac{\partial r}{\partial p}\right)^2=EG-F^2.
\end{equation*}

Here $r$ is the perpendicular geodesic distance from a fixed initial curve $\mathfrak C_0$ and so is identical with the field integral for the geodesic integral (4). In the family orthogonal to $\mathfrak C_0$, the geodesic line through the point $p,q$ makes the angle $\psi$ with the $q$ direction at $p,q$, while $\omega$ denotes the angle between the $p$ direction and the $q$ direction at the point $p,q$. This shows that \textsc{Gauss}'s formula (29) is identical with the \textsc{Jacobi-Hamilton} partial differential equation (26) for the integral (4), as F. \textsc{Minding} already recognized\begingroup\GaussNewcommand{\thefootnote}{13a)}\begingroup\GPbothways{en-342}\footnote{F. \textsc{Minding}, \textit{De formae, in quam geometra britannicus Hamilton integralia mechanices analyticae redegit, origine genuina}, Dorpat 1864, reprinted in Mathematische Annalen, vol. 55 (1902), pp.~119–135; cf. especially pp.~122 and 131.}\endgroup\endgroup, while formulas (28) give \textsc{Hamilton}'s formulas (24) in an unexpanded form. To bring out the full agreement between the two, one need only use the formulas \textsc{Gauss} gives in Art. 17 to express the trigonometric functions of $\omega$ and $\psi$ in (28) in terms of the three fundamental quantities $E,F,G$ and the differentials $dp,dq$ along the geodesic line through the point $p,q$. This gives, in agreement with (24),
\begin{equation*}\tag{30}
\frac{\partial r}{\partial p}=\frac{E\,dp+F\,dq}{ds},\quad\frac{\partial r}{\partial q}=\frac{F\,dp+G\,dq}{ds}.
\end{equation*}
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{519}{V 62}
\ArithmeticHead{62}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\hspace*{\parindent} This formula (30), incidentally, does not appear explicitly in \textsc{Gauss}.

Throughout the investigation it is tacitly assumed that one restricts oneself to a patch of the surface such that through each point of the patch only one geodesic line can be drawn perpendicular to the initial curve $\mathfrak C_0$, so that the family of geodesic lines under consideration forms a field.
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{519b}{V 62b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{13}
\ArithmeticHead{62}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\par\Needspace{5\baselineskip}\noindent\hspace*{\parindent}\Xplace{en-V-s36}b) The investigations of \textsc{Beltrami} and \textsc{Hilbert}.
\par\noindent\hspace*{\parindent}11. The first to state formulas (30) explicitly was \textsc{Beltrami}\begingroup\GPbothways{en-343}\footnote{E. \textsc{Beltrami}, \textit{Sulla teoria delle linee geodetiche}, Rendiconti del Reale Istituto Lombardo (II), vol. I (1868), p.~708; also Opere matematiche, vol. I, p.~366.}\endgroup{}, in a paper from 1868. He recognized them, together with partial differential equation (29), as special cases of general variational theorems and derived them from those theorems. \textsc{Beltrami} first proves\begingroup\GPbothways{en-344}\footnote{\textsc{Beltrami}, and later \textsc{Hilbert} as well, take the integral $J$ not in the parametric form (8), but with $x$ as the independent variable:
\[
J=\int f(x,y,y')\,dx,\quad y'=\frac{dy}{dx}.
\]
In formulas (24) to (27) the replacements for the functions $F_{x'},F_{y'}$ are then, in that order,
\[
f(x,y,p)-pf_{y'}(x,y,p),\quad f_{y'}(x,y,p),
\]
where $p$ now denotes the slope function of the field.}\endgroup{} partial differential equation (25) and concludes from it that there exists a function $V(x,y)$ for which equations (24) and partial differential equation (26) hold. He writes this function $V$ in the form of the line integral (27). Its geometric meaning as a field integral, however, escapes him in the general case, since he does not yet have the concept of a transversal. He then applies these general results to the case of geodesic lines. This gives him equations (29) and (30), and for this special case he now shows that the function corresponding to the function $V$ is the perpendicular geodesic distance from an orthogonal trajectory of the family of geodesic lines under consideration.

This paper by \textsc{Beltrami} seems to have gone entirely unnoticed by those working in the calculus of variations. It was not until more than thirty years later that \textsc{Hilbert}\begingroup\GPbothways{en-345}\footnote{D. \textsc{Hilbert}, \textit{Mathematische Probleme}, Göttinger Nachrichten 1900, p.~292 and Archiv der Mathematik und Physik (3), vol. 1 (1901), pp.~231–236.}\endgroup{} rediscovered the same results and based on them his \Xleaf{en}{orig}{520}{V 63}\ArithmeticHead{63}{R}{RELATIONS TO THE INDEPENDENCE THEOREM.}\nobreak{}well-known proof of sufficiency for an extremum of the integral $J$. It is not entirely clear from \textsc{Beltrami}'s account whether he took his cue for this investigation from \textsc{Gauss}. But this may well be taken as likely, and in that case there would be not only an internal logical connection but also an external historical connection between \textsc{Gauss}'s investigations and the fundamental theorems of the modern calculus of variations.
\par\par\Needspace{5\baselineskip}\noindent\hspace*{\parindent}\Xplace{en-V-s37}c) Related investigations by \textsc{Hamilton} and further generalizations.
\par\noindent\hspace*{\parindent}12. ``Related'' to the theorems discussed here are the investigations of \textls[100]{systems of rays} that \textsc{Hamilton}\begingroup\GPbothways{en-346}\footnote{W. R. \textsc{Hamilton}, loc. cit. 9), Arts. 8, 9, 19, 20.}\endgroup{} published almost simultaneously with \textsc{Gauss}'s \textit{Disquisitiones}, and that concern the special variational problem
\[
\int\sqrt{x'^2+y'^2+z'^2}\,dt=\text{minimum}.
\]
Any mutual influence between \textsc{Gauss} and \textsc{Hamilton} is ruled out, since \textsc{Hamilton}'s paper is dated 3 December 1824 and \textsc{Gauss}'s 8 October 1827, and both papers appeared in the course of 1828.

\textsc{Hamilton} considers a system of rays, tacitly assumed to form a field, and denotes by $\alpha(x,y,z),\beta(x,y,z)$, $\gamma(x,y,z)$ the direction cosines of the field, that is, the direction cosines of the ray through the point $x,y,z$. He then proves the fundamental theorem: ``For the system of rays under consideration to form a \textls[100]{normal system}, the differential expression $\alpha(x,y,z)\,dx+\beta(x,y,z)\,dy+\gamma(x,y,z)\,dz$ must be the exact differential of a function $V(x,y,z)$'', which \textsc{Hamilton} calls the \textls[100]{characteristic function} of the normal system, so that
\begin{equation*}\tag{31}
\alpha=\frac{\partial V}{\partial x},\quad\beta=\frac{\partial V}{\partial y},\quad\gamma=\frac{\partial V}{\partial z}.
\end{equation*}

If this condition is satisfied, the surfaces $V=\text{const.}$ cut the rays of the system at right angles. The function $V$ is nothing other than the perpendicular distance $\rho$ of the point $x,y,z$ from the surface $V=0$ of this family. Finally, the function $V$ satisfies the partial differential equation \Xleaf{en}{orig}{521}{V 64}
\ArithmeticHead{64}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\begin{equation*}\tag{32}
\left(\frac{\partial V}{\partial x}\right)^2+\left(\frac{\partial V}{\partial y}\right)^2+\left(\frac{\partial V}{\partial z}\right)^2=1.
\end{equation*}
\textsc{Hamilton} further proves the following partial differential equations for the functions $\alpha,\beta,\gamma$:
\begin{equation*}\tag{33}
\left\{\begin{array}{@{}r@{}l@{}l@{}l@{}}
&\beta\left(\frac{\partial\alpha}{\partial y}-\frac{\partial\beta}{\partial x}\right)&+\gamma\left(\frac{\partial\alpha}{\partial z}-\frac{\partial\gamma}{\partial x}\right)&=0,\\[1.1ex]
\alpha\left(\frac{\partial\beta}{\partial x}-\frac{\partial\alpha}{\partial y}\right)&&+\gamma\left(\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}\right)&=0,\\[1.1ex]
\alpha\left(\frac{\partial\gamma}{\partial x}-\frac{\partial\alpha}{\partial z}\right)&+\beta\left(\frac{\partial\gamma}{\partial y}-\frac{\partial\beta}{\partial z}\right)&&=0.
\end{array}\right.
\end{equation*}
These give a second proof of the fundamental theorem.

In the later parts of his substantial paper on systems of rays, \textsc{Hamilton}\begingroup\GPbothways{en-347}\footnote{loc. cit. 9), First supplement, vol. 16, Part I (1830); Second supplement, vol. 16, Part II (1831, dated 1830); Third supplement, vol. 17 (1837, dated 1832).}\endgroup{} extended his investigations to the much more general case of an extremum of the integral
\[
\int n\left(x,y,z,\frac{dx}{ds},\frac{dy}{ds},\frac{dz}{ds}\right)\,ds
\]
\begingroup\GPbothways{en-348}\footnote{G. \textsc{Prange} points this out in his habilitation lecture, W. R. \textsc{Hamilton}s \textit{Bedeutung für die geometrische Optik}, Jahresbericht der Deutschen Mathematikervereinigung, vol. 30 (1921), p.~72. Cf. also G. \textsc{Prange}'s paper \textit{W. R. Hamiltons Arbeiten zur Optik und Mechanik. Ihre Bedeutung und ihr Einfluss auf die Entwicklung dieser Wissenschaften}, which is to appear shortly in the Acta der Leopoldinisch-Carolinischen Akademie der Naturforscher.}\endgroup, that is, of the integral (19) for $n=3$.
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{521b}{V 64b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{19}
\ArithmeticHead{64}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\hspace*{\parindent}13. These theorems of \textsc{Hamilton}, together with the theorems of \textsc{Gauss}, \textsc{Beltrami}, \textsc{Hilbert}, and \textsc{Kneser} given above, are special cases of the following general theorems\begingroup\GPbothways{en-349}\footnote{For $n=3$, already in \textsc{Hamilton}, loc. cit. 18); for the generalization of the theory to the \textsc{Lagrange} problem, cf. A. \textsc{Mayer}, \textit{Ueber den Hilbertschen Unabhängigkeitssatz in der Theorie der Maxima und Minima der einfachen Integrale}, Leipziger Berichte, vol. 55 (1903), pp.~131–145 and vol. 57 (1905), pp.~49–67, 313–314; D. \textsc{Hilbert}, \textit{Zur Variationsrechnung}, Göttinger Nachrichten 1905, pp.~159–180; H. \textsc{Hahn}, \textit{Ueber den Zusammenhang zwischen den Theorien der zweiten Variation und der Weierstrassschen Theorie der Variationsrechnung}, Rendiconti del Circolo Matematico di Palermo, vol. 29 (1910), pp.~49–78; O. \textsc{Bolza}, \textit{Ueber den Hilbertschen Unabhängigkeitssatz beim Lagrangeschen Variationsproblem}, Rendiconti del Circolo Matematico di Palermo, vol. 31 (1911), pp.~257–272; J. \textsc{Radon}, \textit{Zur Theorie der Mayerschen Felder beim Lagrangeschen Variationsproblem}, Wiener Berichte, vol. 120 (1911), pp.~1337–1360. Cf. also the treatment in the first part of G. \textsc{Prange}'s dissertation, \textit{Die Hamilton-Jacobische Theorie für Doppelintegrale (mit einer Uebersicht der Theorie für einfache Integrale)}, Göttingen 1915.}\endgroup{} about extremals of the integral \Xleaf{en}{orig}{522}{V 65}
\ArithmeticHead{65}{R}{RELATIONS TO THE INDEPENDENCE THEOREM.}
\begin{equation*}\tag{19}
\int F(x_1,x_2,\ldots,x_n,x'_1,x'_2,\ldots,x'_n)\,dt\equiv\int F(x,x')\,dt:
\end{equation*}
For an $(n-1)$-parameter family of extremals of the integral (19) that forms a field to have a transversal hypersurface, the differential expression
\begin{equation*}\tag{34}
\sum_{i=1}^n F_{x'_i}(x,p)\,dx_i,
\end{equation*}
in which $p_1,p_2,\ldots,p_n$ are the ``direction cosines'' of the field extremal through the point $x_1,x_2,\ldots,x_n$, must be the exact differential of a function $V(x_1,x_2,\ldots,x_n)$, so that
\begin{equation*}\tag{35}
F_{x'_k}(x,p)=\frac{\partial V}{\partial x_k},\qquad k=1,2,\ldots,n.
\end{equation*}

If this condition is satisfied, in which case the field is called a \textsc{Mayer} field, all the hypersurfaces $V(x_1,x_2,\ldots,x_n)=\text{const.}$ cut the family of extremals transversally. The function $V$ is identical with the field integral taken from the hypersurface $V=0$. The direction cosines of the field $p_1,p_2,\ldots,p_n$ satisfy the partial differential equations
\begin{equation*}\tag{36}
\sum_{i=1}^n p_i\left(\frac{\partial F_{x'_k}(x,p)}{\partial x_i}-\frac{\partial F_{x'_i}(x,p)}{\partial x_k}\right)=0,
\end{equation*}
which include equations (25) and (33) as special cases.

The partial differential equation corresponding to partial differential equations (26), (29), (32) follows by eliminating $p_1,p_2,\ldots,p_n$ from the $n$ equations (35) together with the relation $p_1^2+p_2^2+\cdots+p_n^2=1$.

The theorems stated are special cases of corresponding, more general theorems about the so-called \textsc{Lagrange} problem, to which the papers cited in footnote 20) relate. More recently, \textsc{Kneser}\begingroup\GaussNewcommand{\thefootnote}{20a)}\begingroup\GPbothways{en-350}\footnote{A. \textsc{Kneser}, \textit{Beiträge zur Theorie der Variationsrechnung: Die Methode von Weierstrass im Zusammenhang mit der Jacobi-Hamiltonschen und einer Integrationstheorie von Cauchy}, Archiv der Mathematik und Physik (3), vol. 24 (1915), pp.~26–57. According to G. \textsc{Prange} (habilitation lecture, loc. cit. 19), p.~72), even \textsc{Hamilton} had already applied his general method to a \textsc{Mayer} variational problem in the paper \textit{Calculus of principal relations}, Reports of the British Association for the advanc. of science 5 (1836, pt. 2), pp.~41–44.}\endgroup\endgroup{} has given a still further generalization to the so-called \textsc{Mayer} problem.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup
\emergencystretch=4em\relax\NoSourceHead\Xleaf{en}{orig}{523}{V 66}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{20}
\GaussNewcommand{\BolzaEqualAboveLess}{\mathrel{\vcenter{\offinterlineskip\hbox{$\scriptstyle=$}\kern-.15ex\hbox{$<$}}}}
\ArithmeticHead{66}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-s38}\textls[100]{3) The \textsc{Darboux-Kneser} sufficiency proof.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}14. The calculus of variations received a further important impetus from \textsc{Gauss}'s normal form for the line element (Arts. 19, 22) in geodesic polar or parallel coordinates. It was on this normal form that \textsc{Darboux}\begingroup\GPbothways{en-351}\footnote{G. \textsc{Darboux}, \textit{Leçons sur la théorie générale des surfaces}, vol. 2, (Paris 1889), No. 521. The basic idea of the method, incidentally, is already found in F. \textsc{Minding} (1864) in the paper cited in footnote 13a); on this, cf. footnote 23b).}\endgroup{} based a simple proof that a geodesic line is the shortest line between two points on a surface. Let $AB$ be an arc of a geodesic line of length $r_1$, and make the point $A$ the origin of a system of geodesic polar coordinates $r,\varphi$. If one then draws any other curve on the surface from $A$ to $B$, its length, according to \textsc{Gauss}, is given by the integral
\[
\int_0^{r_1}\sqrt{dr^2+m^2d\varphi^2},
\]
and this integral is certainly greater than the length
\[
r_1=\int_0^{r_1}dr
\]
of the geodesic arc $AB$. The proof assumes that the curves to be compared lie in the interior of a region in which no two of the geodesic lines issuing from $A$ intersect a second time, an assumption equivalent to \textsc{Jacobi}'s condition. \textsc{Darboux}\begingroup\GPbothways{en-352}\footnote{G. \textsc{Darboux}, loc. cit. 21), No. 545.}\endgroup{} also applied the same argument to the action integral
\[
\int\sqrt{2(U+h)}\,ds
\]
for the motion of a material point in a plane.
\par\noindent\hspace*{\parindent}15. \textsc{Kneser}\begingroup\GPbothways{en-353}\footnote{\textsc{Kneser}, \textit{Lehrbuch}, \S~16.}\endgroup{} later developed this idea of \textsc{Darboux}'s into a proof of sufficiency for an extremum of the general integral
\begin{equation*}\tag{8}
J=\int F(x,y,x',y')\,dt,
\end{equation*}
not only for the case of fixed endpoints but \Xleaf{en}{orig}{524}{V 67}\ArithmeticHead{67}{R}{THE SUFFICIENCY PROOF.}\nobreak{}also for the case where one of the two endpoints is fixed and the other can move on a given curve. For this purpose \textsc{Kneser} replaces the rectangular coordinates $x,y$ in the integral $J$ with curvilinear coordinates $u,v$ by a transformation
\begin{equation*}\tag{12}
x=X(u,v),\quad y=Y(u,v)
\end{equation*}
in which the curves $v=\text{const.}$ are a family of extremals of the integral $J$ forming a field, while the curves $u=\text{const.}$ are the transversals of this family. This turns the integral $J$ into a new integral
\[
J'=\int G(u,v,u',v')\,dt
\]
of the same type. Because of the special character of the transformation (12), the function $G$ satisfies the following relations, corresponding to the relations $E=1$, $F=0$ in the case of geodesic lines:
\begin{equation*}\tag{38}
G(u,v,u',0)=u',\quad G_{v'}(u,v,u',0)=0.
\end{equation*}

Now consider in the $x,y$ plane an arc $AB$ of an extremal, defined by $u_0\BolzaEqualAboveLess u\BolzaEqualAboveLess u_1$, $v=v_0$, and any other curve $CB$ that runs from any point $C$ of the transversal $u=u_0$ (the one through the point $A$) to the same endpoint $B$ and lies entirely in the field. If $A'B'$ and $C'B'$ are the images of the two curves in the $u,v$ plane, then the increment $\Delta J$ of the integral $J$ on going from $AB$ to $CB$ equals the increment $\Delta J'$ of the integral $J'$ on going from $A'B'$ to $C'B'$. But
\[
\Delta J'=\int_{t_0}^{t_1}G(u,v,u',v')\,dt-(u_1-u_0),
\]
with the integral taken along the curve $C'B'$, and since the positions of the endpoints of the arc $CB$ give $u(t_0)=u_0$, $u(t_1)=u_1$, one can write
\[
u_1-u_0=\int_{t_0}^{t_1}u'\,dt
\]
and thus turn the total variation $\Delta J'$ into an integral taken along the curve $C'B'$:
\begin{equation*}\tag{39}
\Delta J'=\int_{t_0}^{t_1}[G(u,v,u',v')-u']\,dt.
\end{equation*}
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{525}{V 68}
\ArithmeticHead{68}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\hspace*{\parindent} Now the properties (38) of the function $G$ let one draw conclusions about the sign of the integrand, leading to sufficient conditions for an extremum of the integral $J'$ and hence of the integral $J$ as well. Incidentally, relations (38) also show at once that equation (39) is nothing other than \textsc{Weierstrass}'s expression for the total variation in terms of the $E$-function, applied to the integral $J'$.

More recently, \textsc{Kneser} has extended his generalization of \textsc{Gauss}'s theory of geodesic lines, sketched briefly here, to the so-called \textsc{Mayer} problem\begingroup\GaussNewcommand{\thefootnote}{23a)}\begingroup\GPbothways{en-354}\footnote{\textit{Die Gausssche Theorie der geodätischen Linie übertragen auf das Mayersche Problem der Variationsrechnung}, Journal für r. u. a. Math., vol. 146 (1915), p.~116.}\endgroup\endgroup. Since this paper shows a direct and strong influence from \textsc{Gauss}, let us give a brief account of it here too, though only for the simplest case of the \textsc{Mayer} problem, with two unknown functions $y,z$ of $x$ linked by a differential equation. The initial values $x_0,y_0,z_0$ are given, as are the terminal values $x_1,y_1$; the terminal value $z_1$ is to be made an extremum.

Taking $x,y,z$ as functions of a parameter $t$, we write the given differential equation in the form
\[
z'=F(x,y,z,x',y'),
\]
with $F$ homogeneous of degree one in $x',y'$.

\textsc{Kneser} now considers a one-parameter family of extremals
\begin{equation*}\tag{$12'$}
x=X(t,a),\quad y=Y(t,a),\quad z=Z(t,a)
\end{equation*}
and forms the expression
\begin{equation*}\tag{$14'$}
S(t,a)=\Omega_{x'}X_a+\Omega_{y'}Y_a+\Omega_{z'}Z_a,
\end{equation*}
corresponding to \textsc{Gauss}'s function $S$, where
\[
\Omega=\lambda\bigl(z'-F(x,y,z,x',y')\bigr)
\]
and the arguments of the derivatives of $\Omega$ are taken on the family of extremals $(12')$. He then proves the equation
\begin{equation*}\tag{$15'$}
\frac{\partial S}{\partial t}=0,
\end{equation*}
corresponding to equation (15), and from it the following theorem: If the family of extremals $(12')$ is cut by one curve \Xleaf{en}{orig}{526}{V 69}\ArithmeticHead{69}{R}{THE SUFFICIENCY PROOF.}\nobreak{}transversally, then every curve that cuts it at all cuts it transversally. Here ``transversal'' is to be understood in the following sense: a curve
\[
x=X(\tau(a),a)\equiv\tilde x(a),\quad y=Y(\tau(a),a)\equiv\tilde y(a),\quad Z(\tau(a),a)\equiv\tilde z(a)
\]
cuts the family of extremals $(12')$ transversally if
\[
\left.\Omega_{x'}\tilde x_a+\Omega_{y'}\tilde y_a+\Omega_{z'}\tilde z_a\right|^{t=\tau(a)}=0.
\]

As a counterpart to \textsc{Gauss}'s geodesic parallel coordinates, \textsc{Kneser} now introduces curvilinear coordinates $u,v$ in the $x,y$ plane as follows. He takes an arbitrary curve $\mathfrak K$ in the $x,y$ plane and at its points erects perpendiculars up to $z=z_0$, whose endpoints form a space curve $\mathfrak K'$. One can then always find a one-parameter family of extremals $(12')$ that this space curve cuts transversally. By the theorem above, all the curves in which the family of planes $z=\text{const.}$ cuts the family of extremals also cut the latter transversally. The projections onto the $x,y$ plane of the extremals, on the one hand, and of these curves of intersection, on the other, give the system of curves $u=\text{const.}$, $v=\text{const.}$ that defines the curvilinear coordinates $u,v$ in the $x,y$ plane.

When $u,v$ are introduced in place of $x,y$, the differential equation for $z$ takes the form
\[
z'=G(u,v,z,u'\mathpunct{.}v'),
\]
where $G$ is again homogeneous of degree one in $u',v'$ and has the two characteristic properties corresponding to equations (38):
\begin{equation*}\tag{$38'$}
G(u,v,u,1,0)=1,\quad G_{v'}(u,v,u,1,0)=0.
\end{equation*}
From these \textsc{Kneser} then derives an expression for the total variation of the terminal value $z_1$, corresponding to equation (39), from which one can infer the sign of that total variation. This applies not only when the initial values $x_0,y_0,z_0$ are given, but also when the point $x_0,y_0$ can move freely on the curve $\mathfrak K$.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{527}{V 70}
\ArithmeticHead{70}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\hspace*{\parindent}F. \textsc{Minding}\begingroup\GaussNewcommand{\thefootnote}{23b)}\begingroup\GPbothways{en-355}\footnote{loc. cit. 13a); the passage concerning the minimum of the integral $(19')$ is on p.~131 and reads, with a few omissions: ``The true foundation of this theory plainly lies in the decomposition of the aggregate $\Omega\,dt^2$ into several squares, one of which has a root that is itself integrable. This decomposition cannot fail to show not only the differential equations of the minimum, which in our notation will be $L_1=0$, $L_2=0$, $\ldots$, $L_{p-1}=0$, and the minimum $\int dV$ itself, but also the bounds beyond which the integration cannot be extended without the minimum ceasing to be a minimum.'' 
\par  In the same connection one should also mention R. \textsc{Lipschitz}, \textit{Untersuchung eines Problems der Variationsrechnung, in welchem das Problem der Mechanik enthalten ist}, Journal für die r. u. a. Mathematik, vol. 74 (1872), pp.~116–149, especially pp.~119 and 129.}\endgroup\endgroup{} generalized \textsc{Gauss}'s normal form for the square of the line element in a different direction, by solving the problem of transforming a positive quadratic differential form in $n$ variables $p_1,p_2,\ldots,p_n$ into a sum of $n$ squares of linear differential forms, one of which is an exact differential:
\[
\Omega\,dt^2\equiv\sum_{i,k}E_{ik}\,dp_i\,dp_k=(dV)^2+(L_1^2+L_2^2+\cdots+L_{n-1}^2)\,dt^2,
\]
where
\[
L_i=C_{ii}\,dp_i+C_{i,i+1}\,dp_{i+1}+\cdots+C_{in}\,dp_n,
\]
and where the quantities $E_{ik}$ are given functions and the quantities $V,C_{ik}$ are the functions sought, all of $p_1,p_2,\ldots,p_n$.

He then applies his results to the variational problem of making the integral
\begin{equation*}\tag{$19'$}
\int\sqrt{\Omega}\,dt
\end{equation*}
a minimum. He gives only a brief indication, to be sure, but it shows that as early as 1864 he was familiar with the basic idea of the later \textsc{Darboux-Kneser} proof of sufficiency.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{527b}{V 70b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{23}
\ArithmeticHead{70}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-h13}\textls[100]{C. Geodesic curvature and the theorem on total}\\
\textls[100]{curvature.}\end{center}\nopagebreak[4]
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-s39}\textls[100]{1. Geodesic curvature and its generalization.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}16. Geodesic curvature does not appear in the \textit{Disquisitiones generales circa superficies curvas}, but it does appear in an earlier paper, probably dating from between 1822 and 1825, which we may take as a preliminary study \Xleaf{en}{orig}{528}{V 71}\ArithmeticHead{71}{R}{GEODESIC CURVATURE.}\nobreak{}for the \textit{Disquisitiones} and which was found among \textsc{Gauss}'s posthumous papers\begingroup\GPbothways{en-356}\footnote{C. F. \textsc{Gauss}, Werke, vol. VIII, pp.~386–395. On the dating, cf. \textsc{Stäckel}'s remark, ibid., p.~395.}\endgroup. In it \textsc{Gauss} defines the geodesic curvature—or, as he calls it, the ``lateral curvature''—of a curve lying on a surface as the product of the absolute curvature of the curve at the point in question and the sine of the angle $\psi$ between the direction of the principal normal to the curve and the (negative) normal to the surface
\[
K_g=\frac{\sin\psi}{r}.
\]
\par\noindent\hspace*{\parindent}
He calculates its value when the surface is represented by two parameters $p$, $q$ and the curve on the surface is given by taking $p$ and $q$ as functions of an independent variable $t$\begingroup\GPbothways{en-357}\footnote{\textsc{Gauss} writes $t$, $\theta$; $u$; $P$, $Q$, $R$; $\chi$ in place of $p$, $q$; $t$; $E$, $F$, $G$; $\theta$.}\endgroup. The result is the familiar expression for geodesic curvature, which \textsc{Minding}\begingroup\GPbothways{en-358}\footnote{F. \textsc{Minding}, \textit{Bemerkungen über die Abwickelung krummer Linien auf Flächen}, Journal für r. u. a. Mathematik, vol. 6 (1830), p.~160.}\endgroup{} was later the first to publish. Besides the first and second derivatives of $p$ and $q$ with respect to $t$, it involves only the fundamental quantities of the first order $E$, $F$, $G$ and their first derivatives with respect to $p$ and $q$.
\par\noindent\hspace*{\parindent}The connections between geodesic curvature and the calculus of variations emerge when we apply \textsc{Weierstrass}'s formula for the first variation of the general integral (8)
\begin{equation*}\tag{8}
J=\int_{t_0}^{t_1}F(x,y,x',y')\,dt,
\end{equation*}
namely
\[
\delta J=[F_{x'}\delta x+F_{y'}\delta y]_{t_0}^{t_1}+\int_{t_0}^{t_1}T(y'\delta x-x'\delta y)\,dt,
\]
with
\[
\begin{aligned}
T&=F_{xy'}-F_{yx'}+F_1(x'y''-y'x''),\\
F_1&=\frac{F_{x'x'}}{y'^2}=-\frac{F_{x'y'}}{x'y'}=\frac{F_{y'y'}}{x'^2},
\end{aligned}
\]
to the length integral (4)
\begin{equation*}\tag{4}
s=\int_{t_0}^{t_1}\sqrt{Ep'^2+2Fp'q'+Gq'^2}\,dt.
\end{equation*}
\Xleaf{en}{orig}{529}{V 72}
\ArithmeticHead{72}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{} We then find\begingroup\GPbothways{en-359}\footnote{Cf. O. \textsc{Bolza}, \textit{Lectures on the Calculus of Variations}, Chicago 1904, p.~129.}\endgroup
\[
T=\sqrt{EG-F^2}\,K_g,
\]
and from this, for the first variation of the arc\begingroup\GPbothways{en-360}\footnote{T. J. I'A. \textsc{Bromwich}, Bulletin of the American Mathematical Society, vol. 9 (1905), p.~547.}\endgroup,
\begin{equation*}\tag{41}
\delta s=[\cos\varphi\,\delta e]_0^1-\int_{s_0}^{s_1}K_g\sin\varphi\mathpunct{.}\,\delta e\mathpunct{.}\,ds,
\end{equation*}
where $\varphi$ denotes the angle between the tangent to the curve and the variation vector $(\delta x,\delta y,\delta z)$, and
\[
\delta e=\sqrt{(\delta x)^2+(\delta y)^2+(\delta z)^2}.
\]
\par\noindent\hspace*{\parindent}
In the special case
\[
\varphi=-\frac{\pi}{2},\quad\delta e=1,
\]
the expression (41) reduces to the formula
\begin{equation*}\tag{42}
\delta s=\int_{s_0}^{s_1}K_g\,ds,
\end{equation*}
on which \textsc{Landsberg}\begingroup\GPbothways{en-361}\footnote{G. \textsc{Landsberg}, \textit{Ueber die Krümmung in der Variationsrechnung}, Mathematische Annalen, vol. 65 (1908), p.~316.}\endgroup{} bases his ``intrinsic'' definition of geodesic curvature.
\par\noindent\hspace*{\parindent}The expression
\begin{equation*}\tag{43}
K_e=\frac{T}{F_1^{\frac12}F^{\frac32}}
\end{equation*}
thus appears as the generalization of geodesic curvature when we pass from the length integral (4) to the general integral (8); this is why \textsc{Landsberg} calls it the ``extremal curvature'' of the curve in question at the point $x$, $y$. It is an absolute invariant\begingroup\GPbothways{en-362}\footnote{G. \textsc{Landsberg}, loc. cit. 29), p.~329, and A. L. \textsc{Underhill}, \textit{Invariants of the Function $F(x,y,x',y')$ in the Calculus of Variations}, Transactions of the American Mathematical Society, vol. 9 (1908), pp.~332, 337. Cf. also P. \textsc{Funk}, Mathematische Zeitschrift, vol. 3 (1919), p.~87.}\endgroup{} under all point transformations of the $x,y$-plane and their extensions, as well as under all transformations of the curve parameter $t$. This includes the \Xleaf{en}{orig}{530}{V 73}\ArithmeticHead{73}{R}{THE THEOREM ON TOTAL CURVATURE.}\nobreak{}corresponding invariance properties of geodesic curvature as a special case.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{530b}{V 73b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{30}
\ArithmeticHead{73}{R}{THE THEOREM ON TOTAL CURVATURE.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-s40}\textls[100]{2. \textsc{Gauss}'s theorem on total curvature}\\
\textls[100]{and its generalization given by \textsc{Bonnet}.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}17. In the last section\begingroup\GPbothways{en-363}\footnote{\textsc{Gauss}, loc. cit. 24), pp.~394–395.}\endgroup{} of the posthumous paper mentioned in the preceding number, \textsc{Gauss} gives a remarkable rewriting of the expression he had found for geodesic curvature. It contains the very core not only of \textsc{Gauss}'s theorem on total curvature but also of the generalization given later by \textsc{Bonnet}\begingroup\GPbothways{en-364}\footnote{O. \textsc{Bonnet}, \textit{Mémoire sur la théorie générale des surfaces}, Journal de l'École Polytechnique, fascicle 32 (1848), p.~131.}\endgroup. The expression \textsc{Gauss} originally derived for geodesic curvature has the following form
\begin{equation*}\tag{44}
\begin{aligned}
K_g\,ds&=\frac{\sqrt{EG-F^2}(p'\,dq'-q'\,dp')}{Ep'^2+2Fp'q'+Gq'^2}\\
&\quad+\frac{\Phi(p,q,p',q')\,dt}{(Ep'^2+2Fp'q'+Gq'^2)\sqrt{EG-F^2}},
\end{aligned}
\end{equation*}
where $\Phi$ is a cubic form in the variables $p'$, $q'$, with coefficients that are rational functions of $E$, $F$, $G$ and their first derivatives with respect to $p$ and $q$. Now \textsc{Gauss} makes the important observation that an exactly analogous expression holds for the differential of the angle $\theta$ between the positive $p$-direction and the positive tangent to the curve at the point in question. The only difference is that the function $\Phi$ is replaced by another cubic form in $p'$, $q'$, so that when we subtract the two expressions the first term, which contains the second derivatives of $p$ and $q$, drops out, and we get a result of the following form
\begin{equation*}\tag{45}
K_g\,ds-d\theta=\frac{\Psi(p,q,p',q')\,dt}{(Ep'^2+2Fp'q'+Gq'^2)\sqrt{EG-F^2}},
\end{equation*}
where $\Psi$ denotes a new cubic form in $p'$, $q'$.
\par\noindent\hspace*{\parindent}But \textsc{Gauss} goes further and establishes the surprising fact that \textls[100]{the cubic form} $\Psi$ \textls[100]{is divisible by} $Ep'^2+2Fp'q'+Gq'^2$, so that the result finally takes the form
\begin{equation*}\tag{46}
K_g\,ds-d\theta=P\,dp+Q\,dq,
\end{equation*}
\Xleaf{en}{orig}{531}{V 74}
\ArithmeticHead{74}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{} where $P$, $Q$ are the following functions of $p$, $q$:
\[
P=\frac{EF_p-\frac12EE_q-\frac12FE_p}{E\sqrt{EG-F^2}},\quad
Q=\frac{\frac12EG_p-\frac12FE_q}{E\sqrt{EG-F^2}}.
\]
\par\noindent\hspace*{\parindent}
Now this formula (46) does in fact contain \textsc{Gauss}'s theorem on total curvature, already in \textsc{Bonnet}'s generalized form. For in the special case of a system of geodesic parallel or polar coordinates, for which $ds^2=dp^2+m^2dq^2$, (46) takes the simple form
\[
d\theta-K_g\,ds=-\frac{\partial m}{\partial p}\,dq.
\]
\par\noindent\hspace*{\parindent}
If we integrate this equation in the positive direction around the boundary $\mathfrak C$ of a simply connected piece $\sigma$ of the given surface, we get the theorem on total curvature in \textsc{Bonnet}'s generalized form
\begin{equation*}\tag{47}
\int K\,d\sigma=\int\limits_{\mathfrak C}d\theta-\int\limits_{\mathfrak C}K_g\,ds,
\end{equation*}
where $K$ denotes the measure of curvature of the surface\begingroup\GPbothways{en-365}\footnote{Even without using a special coordinate system $p$, $q$, we get equation (47) directly from (46) by the integration just described, if we use the expression for the measure of curvature given by L. \textsc{Bianchi}, \textit{Vorlesungen über Differentialgeometrie} (2nd ed., 1910), p.~67, equation (17).}\endgroup. This natural connection can hardly have escaped \textsc{Gauss}, so we may fairly assume that \textsc{Gauss} already knew \textsc{Bonnet}'s generalization of his theorem. R. von \textsc{Lilienthal}\begingroup\GPbothways{en-366}\footnote{\textit{Encyklopädie der Mathematischen Wissenschaften}, vol. III, D 3, p.~134.}\endgroup{} and P. \textsc{Stäckel}\begingroup\GPbothways{en-367}\footnote{P. \textsc{Stäckel}, \textit{Gauss als Geometer} (1918), Werke X 2, essay 4, No. 32, Materialien für eine wiss. Biogr. von Gauss, no. V, p.~126.}\endgroup{} had already drawn the same conclusion from the fact that \textsc{Gauss} writes the expression $K_g\,ds$ as a differential $df$ and calls it the ``differential of lateral curvature''.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{531b}{V 74b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{35}
\ArithmeticHead{74}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-s41}\textls[100]{3. \textsc{Landsberg}'s generalization of the \textsc{Gauss-Bonnet}}\\
\textls[100]{theorem.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}18. The \textsc{Gauss-Bonnet} theorem on total curvature is itself contained in a more general theorem of the calculus of variations, as \Xleaf{en}{orig}{532}{V 75}\ArithmeticHead{75}{R}{THE THEOREM ON TOTAL CURVATURE.}\nobreak{}\textsc{Landsberg}\begingroup\GPbothways{en-368}\footnote{G. \textsc{Landsberg}, loc. cit. 29), pp.~330–333. Cf. also P. \textsc{Funk} and L. \textsc{Berwald}, Lotos, Prague 67/68 (1920), p.~45.}\endgroup{} was the first to show. Here, to be sure, we are \textls[100]{not} extending the theorem to the \textls[100]{general} integral
\[
J=\int_{t_0}^{t_1}F(x,y,x',y')\,dt,
\]
as in the generalizations of theorems about geodesic lines considered earlier; instead, the function $F$ has to satisfy very strong restrictions. In the generalization we are looking for, just as in subsection 1 above, we start by taking the ``extremal curvature'' defined by (43) to correspond to geodesic curvature, the integral $J$ to the length integral $s$, and hence the integrand $Fdt$ to the differential $ds$, so that equation (44) is replaced by
\[
K_eFdt=\sqrt{\frac{F_1}{F}}(x'\,dy'-y'\,dx')+\frac{(F_{xy'}-F_{yx'})\,dt}{F_1^{\frac12}F^{\frac12}}.
\]
\par\noindent\hspace*{\parindent}
The generalization of \textsc{Gauss}'s angle $\theta$ will then be a function $\Theta(x,y,x',y')$ whose differential, in its terms corresponding to $x'$, $y'$, agrees with the first term of the expression just written down; that is, $\Theta$ must satisfy the two conditions
\[
\frac{\partial\Theta}{\partial x'}=-y'\sqrt{\frac{F_1}{F}},\quad
\frac{\partial\Theta}{\partial y'}=x'\sqrt{\frac{F_1}{F}}.
\]
Since the integrability condition is satisfied, this determines $\Theta$ up to an arbitrary additive function of $x$, $y$. We thus get the following generalization of equation (45)
\begin{equation*}\tag{48}
K_eFdt-d\Theta=S(x,y,x',y')\,dt,
\end{equation*}
where
\[
S(x,y,x',y')=\frac{F_{xy'}-F_{yx'}}{F_1^{\frac12}F^{\frac12}}-\frac{\partial\Theta}{\partial x}x'-\frac{\partial\Theta}{\partial y}y'.
\]
But here the attempt to carry the analogy any further while keeping the function $F$ fully general breaks down, since in general the function $S(x,y,x',y')$ is \textls[100]{not} homogeneous and linear in $x'$, $y'$, as it was in the special case of the problem of geodesic lines.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{533}{V 76}
\ArithmeticHead{76}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\hspace*{\parindent}In the special case, however, in which $S(x,y,x',y')$ is homogeneous and linear in $x'$, $y'$, a generalization of theorem (47) does indeed hold, as \textsc{Landsberg} shows in detail. If we integrate equation (48) in the positive direction around the boundary $\mathfrak C$ of a simply connected region $\mathfrak R$ of the $x,y$-plane, we get
\begin{equation*}\tag{49}
\iint\limits_{\mathfrak R}(P_y-Q_x)\,dx\,dy=\int\limits_{\mathfrak C}d\Theta-\int\limits_{\mathfrak C}K_eFdt.
\end{equation*}
\par\noindent\hspace*{\parindent}
The three integrals that appear here, like their counterparts in formula (47), are absolute invariants of the function $F$ under all point transformations of the $x,y$-plane and their extensions. The measure of curvature $K$ is also an absolute invariant, whereas the difference $P_y-Q_x$ is not an absolute invariant but only an invariant of index\begingroup\GPbothways{en-369}\footnote{On the terminology, cf. A. L. \textsc{Underhill}, loc. cit. 30), p.~320.}\endgroup{} 1. If, then, there is a second invariant $\mathfrak I$ of $F$ of index 1, we can make the analogy with the case of geodesic lines complete by taking the quotient
\begin{equation*}\tag{50}
K=\frac{P_y-Q_x}{\mathfrak I},
\end{equation*}
which is now also an absolute invariant, as the generalization of the measure of curvature and, at the same time, the product $\mathfrak I\,dx\,dy$ as the generalization of the surface element $d\sigma$. Equation (49) then does indeed appear as a natural generalization of the \textsc{Gauss-Bonnet} theorem (47).
\par\begin{center}\rule{.18\linewidth}{.3pt}\end{center}
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{534}{V 77}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\GaussNewcommand{\BolzaEqualAboveGreater}{\mathrel{\vcenter{\offinterlineskip\hbox{$\scriptstyle=$}\kern-.15ex\hbox{$>$}}}}
\ArithmeticHead{77}{R}{AN EXISTENCE THEOREM OF POTENTIAL THEORY.}
\Needspace{7\baselineskip}\begin{center}\bfseries \Xplace{en-V-h14}Part III: The paper "Allgemeine Lehrsätze in Beziehung auf die im verkehrten\\
Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs-\\
und Abstossungskräfte"\GPmarkat{en-370}{\footnotemark}.\end{center}
\begingroup\GPplainnote{en-370}\footnotetext{\textsc{Gauss}'s Werke, vol. V, p.~197.}\endgroup 
\noindent\hspace*{\parindent}\Xplace{en-V-s42}1. In the paper named in the heading, published in 1840, \textsc{Gauss} proves in arts. 29–34 a fundamental \textls[100]{existence theorem in potential theory} by a distinctive method that is significant for the calculus of variations in several ways. The theorem states that the density $m$ of a continuous distribution of mass over a given surface $s$ can always be chosen, and in only one way, so that its potential
\[
V=\int\frac{m\,ds}{r}
\]
is equal on the surface to a prescribed continuous function $U$ of the coordinates of a point on the surface. Here $r$ denotes the distance from a point of the surface element $ds$ to the attracted point, and the integral is to be taken over the entire surface.
\par\noindent\hspace*{\parindent}To prove this theorem \textsc{Gauss} starts from the following variational problem: Among all continuous distributions of a given positive mass $M$ that are of constant sign (that is, for which the density $m$ does not change sign on the surface) and therefore satisfy
\begin{equation*}\tag{1}
m\BolzaEqualAboveGreater0,\quad\int m\,ds=M,
\end{equation*}
find the one for which the integral
\[
\Omega=\int(V-2U)m\,ds,
\]
taken over the whole surface $s$, attains its smallest value.
\par\noindent\hspace*{\parindent}\Xplace{en-V-s43}2. First, in arts. 30 and 31, he shows that, because of the assumption $m\BolzaEqualAboveGreater0$, the value of the integral $\Omega$ has a positive lower bound for all admissible distributions. He then takes it for granted that the integral must attain a minimum for at least one of these distributions. Next, using the \Xleaf{en}{orig}{535}{V 78}\ArithmeticHead{78}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}calculus of variations, he derives the properties of a distribution that gives the minimum, and finally infers from this that there exists a distribution with these properties.
\par\noindent\hspace*{\parindent}Thus as early as 1840 we find in \textsc{Gauss} the very line of reasoning later used by W. \textsc{Thomson}\begingroup\GPbothways{en-371}\footnote{\textit{Sur une équation aux différences partielles qui se présente dans plusieurs questions de physique mathématique}, Journal de mathématique, vol. 12 (1847), p.~496.}\endgroup{} (1847), \textsc{Dirichlet}\begingroup\GPbothways{en-372}\footnote{In lectures; \textsc{Riemann} says of this in 1857: ``\textsc{Dirichlet} has been in the habit of presenting this principle in his lectures for a number of years'', \textsc{Riemann}'s Werke, 2nd ed., 1892, p.~97.}\endgroup{}, and \textsc{Riemann}\begingroup\GPbothways{en-373}\footnote{\textsc{Riemann}'s Werke, 1892, pp.~30 and 97~ff.}\endgroup{} (1851) to prove related existence theorems. \textsc{Riemann} called it ``\textsc{Dirichlet}'s principle'' and the English ``\textsc{Thomson}'s principle'', but ``\textsc{Gauss}'s principle'' would be a more fitting name. Indeed, \textsc{Riemann}\GPalsoat{en-372}{\footnotemark[3]}  himself already surmised that in formulating his principle \textsc{Dirichlet} had ``been prompted by a similar idea of \textsc{Gauss}'s''. As is well known, one cannot infer the existence of a minimum from the existence of a lower bound. Curiously enough, \textsc{Gauss} himself was the first to raise doubts about this line of reasoning on another occasion, in his dissertation\begingroup\GaussNewcommand{\thefootnote}{4a)}\begingroup\GPbothways{en-374}\footnote{\textsc{Gauss}'s Werke, vol. III, p.~10. The passage in question reads: ``From the supposition that $X$ can take the value $S$ but not the value $U$, it does not yet follow that there must lie between $S$ and $U$ a value $T$ that $X$ can reach but cannot exceed. There is still another case: there might be a limit between $S$ and $U$ that $X$ can come as close to as you please and yet never reach''. The last paragraph of art. 24 of the dissertation (loc. cit., p.~30) and a letter to \textsc{Schumacher} of 20 June 1840 (Werke, vol. X 1, p.~108) also deal with this objection; cf. L. \textsc{Schlesinger}'s note, ibid., p.~110, and A. \textsc{Fränkel}, \textit{Zahlbegriff und Algebra bei Gauss} (1920), Materialien für eine wiss. Biogr. von \textsc{Gauss}, no. VIII, p.~12.}\endgroup\endgroup\setcounter{footnote}{4}, when criticizing \textsc{D'Alembert}'s proof of the existence of roots of an algebraic equation. Later (1870) \textsc{Weierstrass}\begingroup\GPbothways{en-375}\footnote{K. \textsc{Weierstrass}, ``\textit{Ueber das sogenannte Dirichletsche Prinzip}'', Werke, vol. II, p.~49. On the history of \textsc{Dirichlet}'s principle, cf. also \textit{Encyklopädie der Mathematischen Wissenschaften}, II A 7 b, nos. 17, 23–25.}\endgroup{} laid particular stress on this gap in \textsc{Dirichlet}'s principle and illustrated it with a concrete example. This takes away the foundation of \textsc{Gauss}'s existence proof as well as of the others cited.
\par\noindent\hspace*{\parindent}It is equally well known that more recently \textsc{Hilbert}\begingroup\GPbothways{en-376}\footnote{D. \textsc{Hilbert}, \textit{Über das Dirichletsche Prinzip}, Jahresbericht der Deutschen Mathematikervereinigung, vol. 8 (1899), p.~184.}\endgroup{} (1899) laid out methods \Xleaf{en}{orig}{536}{V 79}\ArithmeticHead{79}{R}{AN EXISTENCE THEOREM OF POTENTIAL THEORY.}\nobreak{}for filling this gap, by showing how, under certain assumptions, the existence of a solution to a variational problem can be proved a priori.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{536b}{V 79b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{6}
\GaussNewcommand{\BolzaEqualAboveGreater}{\mathrel{\vcenter{\offinterlineskip\hbox{$\scriptstyle=$}\kern-.15ex\hbox{$>$}}}}
\ArithmeticHead{79}{R}{AN EXISTENCE THEOREM OF POTENTIAL THEORY.}
\noindent\hspace*{\parindent}\Xplace{en-V-s44}3. To solve the variational problem itself, \textsc{Gauss} replaces the minimizing mass distribution $m$, which he assumes has been found, with a neighboring distribution $m+\mu$, where $\mu$ is a continuous function on the surface and, by (1), is subject to the conditions
\begin{gather*}
m+\mu\BolzaEqualAboveGreater0,\tag{2}\\
\int\mu\,ds=0.\tag{3}
\end{gather*}
The corresponding first variation of $V$ is then
\[
\delta V=\int\frac{\mu\,ds}{r}.
\]
This integral is itself a potential, namely the potential of the mass distribution $\mu$ on the surface $s$, so by a theorem of potential theory proved by \textsc{Gauss} in art. 19 of his paper, we have the equation
\[
\int\delta V\mathpunct{.}\,m\,ds=\int V\mu\,ds.
\]
Taking this into account, the first variation of the integral $\Omega$ takes the form
\[
\delta\Omega=2\int W\mu\,ds,
\]
if we put $W=V-U$ for brevity. For a minimum it is now necessary that $\delta\Omega\BolzaEqualAboveGreater0$ for every continuous function $\mu$ of sufficiently small absolute value that satisfies both (2) and (3). If we restrict ourselves at first to those parts of the surface where $m>0$, then $\mu$ can take negative as well as positive values. It follows that $W=\mathrm{Const.}$ must hold at every point of the surface where $m>0$. \textsc{Gauss} derives this result by reasoning as follows. Suppose $W$ were not constant on the parts of the surface carrying mass. Let $A$ then be a constant between the greatest and least values of $W$; we can always find two pieces $p$ and $q$ of the surface, both carrying mass and of equal area, such that $W-A>0$ in $p$ and $W-A<0$ in $q$. Now, with $\nu$ a positive constant, take $\mu=-\nu$ in $p$, $\mu=\nu$ in $q$, and $\mu=0$ on all the other parts \Xleaf{en}{orig}{537}{V 80}\ArithmeticHead{80}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}of the surface. For this choice of $\mu$, which satisfies condition (3), we would have $\delta\Omega<0$, since by (3) we can write $\delta\Omega$ in the form
\begin{equation*}\tag{4}
\delta\Omega=2\int(W-A)\mu\,ds.
\end{equation*}
\par\noindent\hspace*{\parindent}This at the same time implicitly proves the following general lemma of the calculus of variations: If the function $N(x)$ is continuous on the interval $(x_0x_1)$ and
\[
\int_{x_0}^{x_1}N(x)\zeta(x)\,dx=0
\]
for all functions $\zeta(x)$ that are continuous on $(x_0x_1)$ and satisfy the condition
\[
\int_{x_0}^{x_1}\zeta(x)\,dx=0,
\]
then $N(x)=\mathrm{Const.}$ always holds on $(x_0x_1)$. This theorem, a special case of the fundamental lemma for isoperimetric problems, is equivalent to the so-called \textsc{du Bois-Reymond} lemma. P. \textsc{du Bois-Reymond}\begingroup\GPbothways{en-377}\footnote{P. \textsc{du Bois-Reymond}, \textit{Erläuterungen zu den Anfangsgründen der Variationsrechnung}, Mathematische Annalen, vol. 15 (1879), p.~313.}\endgroup{} proved it in a different way when he modified the proof of \textsc{Euler}'s differential equation, and \textsc{Hilbert}\begingroup\GPbothways{en-378}\footnote{In lectures; cf., for example, \textsc{Bolza}, \textit{Vorlesungen über Variationsrechnung}, p.~28. Cf. also E. \textsc{Zermelo}'s generalization of the theorem, \textit{Über die Herleitung der Differentialgleichung bei Variationsproblemen}, Mathematische Annalen, vol. 58 (1904), p.~558.}\endgroup{} later proved it by a method whose underlying idea agrees with that of \textsc{Gauss}'s proof.
\par\noindent\hspace*{\parindent}To be sure, one objection to \textsc{Gauss}'s proof is that the function $\mu$ he uses is not continuous on the surface. But the proof is easily modified to satisfy the continuity condition as well. Choose the pieces $p$, $q$ of the surface as above, except that they need not have equal areas. Then set $\mu=-\varepsilon\varphi$ in $p$, where $\varepsilon$ is a small positive constant and $\varphi$ is continuous, zero on the boundary of $p$, and positive elsewhere in $p$; further, let $\mu=\varepsilon'\psi$ in $q$, where $\varepsilon'$ and $\psi$ are defined for $q$ in the same way as $\varepsilon$ and $\varphi$ are for $p$; everywhere else let $\mu=0$. Then use equation (3) to express $\varepsilon'$ in terms of $\varepsilon$. For sufficiently small $\varepsilon$, the function $\mu$ thus \Xleaf{en}{orig}{538}{V 81}\ArithmeticHead{81}{R}{AN EXISTENCE THEOREM OF POTENTIAL THEORY.}\nobreak{}defined satisfies all the conditions and makes $\delta\Omega<0$.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{538b}{V 81b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{8}
\GaussNewcommand{\BolzaEqualAboveGreater}{\mathrel{\vcenter{\offinterlineskip\hbox{$\scriptstyle=$}\kern-.15ex\hbox{$>$}}}}
\ArithmeticHead{81}{R}{AN EXISTENCE THEOREM OF POTENTIAL THEORY.}
\noindent\hspace*{\parindent}\Xplace{en-V-s45}4. We have now shown that the function $W$ must be constant on the parts of the surface carrying mass, say
\begin{equation*}\tag{5}
W=A.
\end{equation*}
It remains to consider any parts of the surface that carry no mass. On these parts, by (2), $\mu$ must satisfy not only the earlier conditions but also the further condition that $\mu\BolzaEqualAboveGreater0$. From this \textsc{Gauss} finds that on the parts of the surface without mass we must have
\begin{equation*}\tag{6}
W\BolzaEqualAboveGreater A.
\end{equation*}
He leaves the proof to the reader; it does indeed follow at once by slightly modifying the earlier reasoning. For if $W<A$ on a piece $q$ of the surface without mass, no matter how small, take for $p$ one of the pieces carrying mass, of which there is certainly at least one. Then, with $p$ and $q$ understood in this new sense, choose the function $\mu$ exactly as in the previous case. Formula (4), together with equation (5), which holds on the parts that carry mass, then gives a negative value of $\delta\Omega$, proving the assertion (6).
\par\noindent\hspace*{\parindent}It is precisely this second part of \textsc{Gauss}'s result that is of particular interest for the calculus of variations, since here we have what is probably the first example of a \textls[100]{variational problem with an inequality as a side condition}, a class of problems that \textsc{Weierstrass}\begingroup\GPbothways{en-379}\footnote{Cf. \textsc{Kneser}, \textit{Lehrbuch der Variationsrechnung}, \S~44; \textsc{Bolza}, \textit{Vorlesungen über Variationsrechnung}, \S~52, and \textsc{Hadamard}, \textit{Leçons sur le calcul des variations}, nos. 161–164, 213 bis.}\endgroup{} later treated in his lectures.
\par\noindent\hspace*{\parindent}\textsc{Weierstrass} also derived, by examining the first variation, the conditions that must hold at the transition points where the equality sign gives way to the inequality sign, and that serve to determine these points. One might be tempted to try to determine the extent of the part of the surface without mass by a procedure analogous to \textsc{Weierstrass}'s. But one can see a priori that this would not work, since the 
\Xleaf{en}{orig}{539}{V 82}\ArithmeticHead{82}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}conditions (5) and (6), conversely, also imply that $\delta\Omega\BolzaEqualAboveGreater0$ for every admissible function $\mu$, so that no further conclusions can be drawn from the first variation. On the other hand, \textsc{Gauss} showed, using a theorem of potential theory he had proved in an earlier section (art. 28), that \textls[100]{in the special case} $U=0$, which is particularly important for his later deductions, there are \textls[100]{no pieces of the surface without mass at all} in the distribution that gives the minimum, so that in this case the equation $V=A$ holds over the entire surface without exception.
\par\noindent\hspace*{\parindent}\Xplace{en-V-s46}5. We shall not go into the ingenious arguments that take \textsc{Gauss} from these results to a proof of the existence theorem of potential theory stated at the outset, since they belong entirely to potential theory, not to the calculus of variations. We do, however, want to point out one aspect of \textsc{Gauss}'s variational problem that is especially important for the calculus of variations. Other problems treated in the calculus of variations generally lead to differential equations as the first necessary condition for an extremum. Here, by contrast, we have a variational problem that leads to an \textls[100]{integral equation}, namely equation (5), which reads in full
\[
\int\frac{m\,ds}{r}=U+A.
\]
\par\noindent\hspace*{\parindent}
Indeed, \textsc{Gauss}'s variational problem does not fit any of the usual types, but is an example of a distinctive new type\begingroup\GPbothways{en-380}\footnote{D. \textsc{Hilbert} treats a similar problem in his \textit{Grundzüge einer allgemeinen Theorie der linearen Integralgleichungen} (Göttinger Nachrichten 1904, pp.~78, 232, 257; 1906, p.~460; 1910, pp.~9, 22), under the name \textsc{Gauss}'s variational problem: to maximize the integral
\[
\int_a^b\int_a^b K(s,t)u(s)u(t)\,ds\,dt
\]
subject to the side condition
\[
\int_a^b(u(s))^2\,ds=1.
\]
}\endgroup. If we think of the coordinates of a point on the surface as expressed in terms of two independent parameters $u$, $v$ ranging over a definite region $\mathfrak A$, we see that \textsc{Gauss}'s problem is of the following type: Among all continuous, non\Xleaf{en}{orig}{540}{V 83}
\ArithmeticHead{83}{R}{AN EXISTENCE THEOREM OF POTENTIAL THEORY.}\nobreak{}negative functions $m(u,v)$ satisfying an isoperimetric condition of the form
\[
\iint G(u,v)m(u,v)\,du\,dv=M,
\]
find the one that minimizes a quadruple integral of the form
\[
\Omega=\iiiint F(u,v;u',v')m(u,v)m(u',v')\,du\,dv\,du'\,dv',
\]
where the region of integration is the same region $\mathfrak A$ for $u$, $v$ as for $u'$, $v'$. \textsc{Gauss}'s procedure works for this more general problem as well. For the first variation we get
\[
\begin{aligned}
\delta\Omega={}&\iiiint F(u,v;u',v')\bigl[m(u',v')\mu(u,v)\\
&\qquad+m(u,v)\mu(u',v')\bigr]\,du\,dv\,du'\,dv'.
\end{aligned}
\]
If we exchange the names of the two sets of integration variables and at the same time interchange the order of integration in the second term on the right—which corresponds to using the theorem of art. 19 in \textsc{Gauss}'s problem—we can put this expression in the form
\[
\delta\Omega=\iiiint K(u,v;u',v')m(u',v')\mu(u,v)\,du\,dv\,du'\,dv',
\]
if for brevity we set
\[
F(u,v;u',v')+F(u',v';u,v)=K(u,v;u',v').
\]
\par\noindent\hspace*{\parindent}Reasoning exactly like \textsc{Gauss}'s then leads to the following \textls[100]{integral equation of the first kind} as the first necessary condition for the minimum, with $\lambda$ denoting the isoperimetric constant:
\[
\iint K(u,v;u',v')m(u',v')\,du'\,dv'=\lambda G(u,v).
\]
It must hold on those parts of the surface where $m>0$, while the equality sign must be replaced by $\BolzaEqualAboveGreater$ on those parts where $m=0$.
\par\noindent\hspace*{\parindent}\Xplace{en-V-s47}6. To sum up, then, we can say that the following points in \textsc{Gauss}'s paper are particularly important for the calculus of variations:
\par\noindent\hspace*{\parindent}1) the line of reasoning later called \textsc{Dirichlet}'s principle is already used here;
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{541}{V 84}
\ArithmeticHead{84}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\noindent\hspace*{\parindent}2) a distinctive type of variational problem is treated here, leading not to a differential equation but to an integral equation of the first kind as the first necessary condition for an extremum;
\par\noindent\hspace*{\parindent}3) here, probably for the first time, we find a variational problem with an inequality as a side condition;
\par\noindent\hspace*{\parindent}4) the proof of the so-called \textsc{du Bois-Reymond} lemma.
\par\noindent\hspace*{\parindent}For all its lasting influence on the development of potential theory, however, \textsc{Gauss}'s paper does not seem to have had any appreciable effect on the calculus of variations.
\par\begin{center}\rule{.18\linewidth}{.3pt}\end{center}
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{541b}{V 84b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\ArithmeticHead{84}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\Needspace{7\baselineskip}\begin{center}\bfseries \Xplace{en-V-h15}Part IV: Isolated Shorter Applications of the Calculus of Variations.\end{center}\nopagebreak[4]
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-s48}\textls[100]{1. Fragment: On the Extremum of the Integral} $\int n(x,y)\,ds$.\\
\small (Notebook 21, p.~48. Werke, vol. XI, 1.)\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In this fragment \textsc{Gauss} derives \textsc{Euler}'s differential equation for the plane variational problem
\[
\int n(x,y)\,ds=\mathrm{Min.},\quad ds=\sqrt{dx^2+dy^2}.
\]
He takes $x$ as the independent variable, so that the integral reads
\[
\int n(x,y)\sqrt{1+p^2}\,dx,\quad p=\frac{dy}{dx}.
\]
\par\noindent\hspace*{\parindent}
After introducing the tangent angle $\varphi$, he arrives at the differential equation in the form
\begin{equation*}\tag{1}
\frac{\partial n}{\partial y}\cos\varphi-\frac{\partial n}{\partial x}\sin\varphi=n\frac{d\varphi}{ds},
\end{equation*}
that is,
\begin{equation*}\tag{2}
\frac{\partial n}{\partial y}\cos\varphi-\frac{\partial n}{\partial x}\sin\varphi=\frac{n}{r},
\end{equation*}
where $\frac1r$ denotes the curvature.
\par\noindent\hspace*{\parindent}Two things are distinctive about the derivation: first, \textsc{Gauss} does not use the ready-made form of \textsc{Euler}'s differential equation for the general type \Xleaf{en}{orig}{542}{V 85}\ArithmeticHead{85}{R}{ISOLATED APPLICATIONS OF THE CALCULUS OF VARIATIONS.}\nobreak{}$\int f(x,y,p)\,dx$, but derives it himself for this special case by varying the integral and using \textsc{Lagrange}'s integration by parts; second, he introduces the tangent angle $\varphi$.
\par\noindent\hspace*{\parindent}One can also get differential equation (2) directly by putting the problem in parametric form and writing down \textsc{Weierstrass}'s form of \textsc{Euler}'s differential equation for it.
\par\noindent\hspace*{\parindent}Differential equation (2) reappears in a slightly different form in \textsc{Jellett}\begingroup\GPbothways{en-381}\footnote{\textit{An elementary Treatise on the Calculus of Variations}, Dublin 1850, p.~140.}\endgroup, who introduces the angles the normal to the curve makes with the two coordinate axes instead of the tangent angle. W. \textsc{Thomson}\begingroup\GPbothways{en-382}\footnote{\textit{Isoperimetrical Problems}, Nature 1894, p.~517; cf. also von \textsc{Schrutka}, \textit{Die ökonomischste Trassenführung für den Fall, dass die Kosten für den laufenden Kilometer mit dem Orte wechseln}, Österreichische Wochenschrift für den öffentlichen Baudienst, no. 37 (1911), pp.~1–8.}\endgroup{} finally put \textsc{Jellett}'s result in the simple form
\[
\frac1r=\frac{\partial\log n}{\partial\nu},
\]
where $\nu$ denotes the direction of the normal to the curve obtained by rotating the positive tangent direction through $\frac\pi2$ in the positive direction.
\par\noindent\hspace*{\parindent}As the choice of the letter $n$ shows, \textsc{Gauss} was undoubtedly thinking of using the problem to find the path of light in a transparent medium with a continuously varying refractive index $n$.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{542b}{V 85b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{2}
\ArithmeticHead{85}{R}{ISOLATED APPLICATIONS OF THE CALCULUS OF VARIATIONS.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-s49}\textls[100]{2. On the Elastic Curve.}\\
\small (Single slip, Werke, vol. XI 1.)\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Daniel Bernoulli} had first laid down the principle, and communicated it to \textsc{Euler}\begingroup\GPbothways{en-383}\footnote{\textsc{Euler}, \textit{Methodus inveniendi} etc., Lausanne 1744, p.~246: ``When \textsc{Daniel Bernoulli} had told me that he could express the whole force residing in a bent elastic strip in a single formula which he calls the \textls[120]{potential force}; and that this expression must be least for the elastic curve; .\ .\ .''.}\endgroup{}, that the elastic curve, as the equilibrium configuration of an elastic strip, must minimize the potential energy (``potential force'') of the strip, that is, the integral
\begin{equation*}\tag{3}
\int\frac{ds}{\rho^2},
\end{equation*}
where $\rho$ denotes the radius of curvature and $ds$ the \Xleaf{en}{orig}{543}{V 86}\ArithmeticHead{86}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}arc element of the curve. Taking this as his starting point, \textsc{Euler} had then applied his general methods, in the appendix to his \textit{Methodus inveniendi lineas curvas maximi minimive proprietate gaudentes} (pp.~245–310), to the variational problem: Among all (plane) curves of the same length that not only pass through two given points $A$ and $B$ but are also tangent at those points to given straight lines, find the one that minimizes the integral (3). In rectangular coordinates $x,y$, with $x$ as the independent variable, the problem takes the following form: Minimize the integral
\[
\int\frac{q^2\,dx}{(1+p^2)^{\frac52}},\quad p=\frac{dy}{dx},\quad q=\frac{d^2y}{dx^2}
\]
subject to the isoperimetric side condition
\[
\int\sqrt{1+p^2}\,dx=S.
\]
\par\noindent\hspace*{\parindent}
Since $x$ and $y$ do not occur under the integral sign, two integrals of \textsc{Euler}'s differential equation can be written down at once, by a general observation of \textsc{Euler}'s. A further integration leads \textsc{Euler} to the equation
\begin{equation*}\tag{4}
\frac{2\sqrt{\alpha\sqrt{1+p^2}+\beta p+\gamma}}{(1+p^2)^{\frac14}}=\beta x-\gamma y+\delta,
\end{equation*}
where $\alpha$ is the isoperimetric constant and $\beta$, $\gamma$, and $\delta$ are constants of integration. He simplifies this equation by choosing the coordinate system so that $\gamma$ and $\delta$ vanish. Solving equation (4), so simplified, for $p$ then gives the result in the familiar form
\[
dy=\frac{(x^2+b)\,dx}{\sqrt{a^4-(x^2+b)^2}}.
\]
\par\noindent\hspace*{\parindent}
From this \textsc{Euler} derives the shape of the elastic curve, distinguishing nine different cases in all. If we set aside the limiting cases, they all fall under two main cases: the elastic curve with points of inflection and the elastic curve without them.
\par\noindent\hspace*{\parindent}In this fragment \textsc{Gauss} gives a solution to the same variational problem that would be hard to surpass for elegance. By \Xleaf{en}{orig}{544}{V 87}\ArithmeticHead{87}{R}{ISOLATED APPLICATIONS OF THE CALCULUS OF VARIATIONS.}\nobreak{}taking arc length $s$ as the independent variable and the tangent angle $\varphi$ as the unknown function\begingroup\GPbothways{en-384}\footnote{M. \textsc{Born} used the same device in his dissertation ``\textit{Untersuchungen über die Stabilität der elastischen Linie in Ebene und Raum}'' (Göttingen 1906), p.~15. Cf. also the treatment of the problem in \textsc{Kneser}, \textit{Lehrbuch der Variationsrechnung} (1900), pp.~223–226.}\endgroup, he manages to reduce the problem to an isoperimetric problem of the simplest type, with two isoperimetric conditions and only one unknown function and its first derivative appearing under the integral signs. The original problem thus becomes that of finding $\varphi$ as a function of $s$ so that the integral
\[
\int_0^S\left(\frac{d\varphi}{ds}\right)^2ds
\]
is a minimum under the two isoperimetric conditions
\[
\int_0^S\cos\varphi\,ds=x_1-x_0,\quad\int_0^S\sin\varphi\,ds=y_1-y_0
\]
and the initial condition
\[
\varphi(0)=\varphi_0,\quad\varphi(S)=\varphi_1,
\]
where $x_0,y_0$ and $x_1,y_1$ are the coordinates of the given points, and $\varphi_0$ and $\varphi_1$ are the given initial and final directions. This gives the differential equation
\[
\frac{d^2\varphi}{ds^2}+A\cos\varphi+B\sin\varphi=0,
\]
where $A$ and $B$ are the two isoperimetric constants. A first integration gives the equation
\[
\frac1\rho=-Ax-By-C,
\]
in which the coordinate system can be suitably chosen to make
\[
A=0,\quad C=0,\quad B>0.
\]
A second integration then gives the equation
\begin{equation*}\tag{5}
\cos\varphi=\frac B2\,y^2+D,
\end{equation*}
\Xleaf{en}{orig}{545}{V 88}
\ArithmeticHead{88}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{} which, with a suitable change of notation, is identical to \textsc{Euler}'s equation (4) simplified as above.
\par\noindent\hspace*{\parindent}At this point one would have had to distinguish two cases, according as the constant of integration $D$, which is always $\EqualAboveLess1$, is greater than or equal to, or less than, $-1$. By setting $D=\cos2\vartheta$, \textsc{Gauss} confines himself to the first of these two cases, which he then reduces to elliptic integrals. If we put
\[
u=\frac\pi2-\psi,\quad\sin\vartheta=k
\]
in \textsc{Gauss}'s formulas, they become the usual representation of the elastica with points of inflection.
\par\noindent\hspace*{\parindent}To investigate the second case $D<-1$, which \textsc{Gauss} set aside, put $\frac\varphi2=\psi$, $\frac2{1-D}=k^2$ in equation (5). A procedure analogous to the one \textsc{Gauss} used for the first case then gives the usual formulas for the elastica without points of inflection.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\NoSourceHead\Xleaf{en}{orig}{545b}{V 88b}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{4}
\ArithmeticHead{88}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-V-s50}\textls[100]{3. On the homogeneous body of greatest attraction}\\
\textls[100]{for a given mass.}\\
\small (Notebook 16, Bb, p.~107, Werke, vol. XI 1.)\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}\textsc{Gauss} gives the solutions to the following \textls[120]{four problems} in very compressed form, with only a few hints of proof:
\begin{list}{\arabic{enumi})}{\usecounter{enumi}\setlength{\leftmargin}{2.4em}\setlength{\itemsep}{0pt}\setlength{\topsep}{0pt}}
\item Find the homogeneous body of given mass that exerts the greatest attraction on a given point in a given direction, assuming \textsc{Newton}'s law of attraction;
\item Compare the attraction of this body with that of a sphere of the same mass;
\item Find the spheroid of given mass that exerts the greatest attraction on one of its poles;
\item Compare the attraction of this spheroid with that of a sphere of the same mass.
\end{list}
\par\noindent\hspace*{\parindent}At the end \textsc{Gauss} remarks: ``Mr. \textsc{Playfair} is said to have made a similar investigation in vol. VI of the Transactions of the Royal Society of Edinburgh (1812)''. This remark is based on a very brief notice of J. \textsc{Playfair}'s paper in the Göttinger Gelehrte Anzeigen \Xleaf{en}{orig}{546}{V 89}\ArithmeticHead{89}{R}{ISOLATED APPLICATIONS OF THE CALCULUS OF VARIATIONS.}\nobreak{}for 1818, p.~860, from which one could learn little more than what the title of \textsc{Playfair}'s paper itself said (the paper, incidentally, had already been read before the Society in 1807): \textit{Of the Solids of Greatest Attraction, or those which, among all the Solids that have certain Properties, attract with the greatest Force in a given Direction.} \textsc{Gauss}'s conjecture was correct: among other things, \textsc{Playfair} does indeed address the first three of the problems listed above in the paper in question and, as we shall see, solves them correctly—with one exception. —
\par\noindent\hspace*{\parindent}\textsc{Gauss} disposes of the \textls[120]{first problem} with the laconic remark: ``It is easy to see that every particle on the surface of the body of greatest attraction must contribute equally to the attraction. The body is therefore generated by revolving a curve whose equation is
\begin{equation*}\tag{6}
\frac{\cos u}{rr}=A\text{\GPmarkat{en-385}{\textsuperscript{5)}}''}.
\end{equation*}
\setcounter{footnote}{5}\begingroup\GPplainnote{en-385}\footnotetext{For consistency with \textsc{Gauss}'s subsequent formulas for the mass and the attraction of this body, we should write $\frac1{A^2}$ here instead of $A$.}\endgroup{} Here $r,u$ are polar coordinates with the given point as pole and the given direction as axis.
\par\noindent\hspace*{\parindent}What he has in mind is no doubt the same argument by which R. J. \textsc{Boscovich}\begingroup\GPbothways{en-386}\footnote{\textit{Problema mecanicum de solido maximae attractionis}, Memorie sopra la fisica e istoria naturale di diversi valentuomini, vol. I, Lucca 1743, pp.~63–88 (available at the State Library in Stuttgart). The problem had been put to \textsc{Boscovich} two years earlier by \textsc{De Montigni}, in the following form: ``Given a quantity of matter that attracts a point, find, under any law of distance, the solid containing that quantity which, of all solids, attracts the point most strongly when the point is placed on the extension of the axis of the solid, at a given distance from the nearer vertex of the solid itself''. \textsc{Boscovich} says that he found the ``geometric'' solution described in the text without difficulty, whereas solving the same problem by integral calculus gave him considerable difficulty. This second, ``analytic'' solution, based on \textsc{Jacob Bernoulli}'s method of varying two neighboring ordinates of the meridian curve, also stands out for its great simplicity and elegance and clearly shows the underlying connection between the geometric and analytic solutions. At the end of his paper \textsc{Boscovich} points out an advantage of the geometric method over the analytic: it can also be applied when the bodies brought into comparison are not restricted to solids of revolution.}\endgroup{} (1743) had already solved the problem, initially restricting it to solids of revolution, in a slightly modified formulation and on the assumption of an arbitrary force of attraction depending only on distance. Suppose the component of attraction in the direction of the axis were different at 
\Xleaf{en}{orig}{547}{V 90}
\ArithmeticHead{90}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}two points on the surface of the body of greatest attraction. If we cut a small piece out of the body near the point of lesser attraction and add it to the outside of the body near the point of greater attraction, we get a body of the same mass but greater attraction. \textsc{Boscovich} also uses this argument to give a proof of sufficiency. He observes that, when the force of attraction increases as distance decreases, the attraction on the given point in the direction of the axis is greater for points inside the body just found, and less for those outside it, than for points on the surface. It follows that any change to the body that leaves its mass the same diminishes the attraction.
\par\noindent\hspace*{\parindent}In the special case of \textsc{Newton}'s law of attraction, the first part of this argument reappears in \textsc{Saint Jacques de Silvabelle}\begingroup\GPbothways{en-387}\footnote{\textit{Problème: Supposant la loi d’attraction en raison inverse du carré de la distance, trouver la nature du solide de la plus grande attraction}, Mémoires de Mathématiques et de Physiques, presentés à l’Académie Royale des Sciences par divers Sçavans, vol. I, Paris 1750, pp. XVII and 175/176. The paper is dated 7 July 1745.}\endgroup{} (1745), both parts in J. \textsc{Playfair} (1807), and the second part in K. H. \textsc{Schellbach}\begingroup\GPbothways{en-388}\footnote{\textit{Probleme der Variationsrechnung}, Journal für die reine und angewandte Mathematik, vol. 41 (1851), pp.~343–345.}\endgroup{} (1851). All these authors, including \textsc{Gauss}, seem to have arrived independently at this solution to the problem without using the calculus of variations.
\par\noindent\hspace*{\parindent}Finally, \textsc{Spijker}\begingroup\GPbothways{en-389}\footnote{\textit{Der Körper grösster Anziehung eines Ellipsoides}, dissertation, Zurich 1904.}\endgroup{} has more recently used the same idea to prove a more general result without using the calculus of variations: if a body, taken as the region of integration, makes the integral $\iiint F_1(x,y,z)\,dx\,dy\,dz$ an extremum while the integral $\iiint F_2(x,y,z)\,dx\,dy\,dz$ is to have a given value, then its boundary must satisfy the equation
\[
F_1(x,y,z)-kF_2(x,y,z)=0,
\]
where $k$ is a constant.
\par\noindent\hspace*{\parindent}Once the meridian curve of the body of greatest attraction has been found, the \textls[120]{second problem}, that of calculating the ratio of the \Xleaf{en}{orig}{548}{V 91}\ArithmeticHead{91}{R}{ISOLATED APPLICATIONS OF THE CALCULUS OF VARIATIONS.}\nobreak{}attraction of this body on the given point to the attraction of a sphere of equal mass on a point on its surface, presents no difficulties. \textsc{Gauss} finds that the ratio is $3:\sqrt[3]{25}=1{,}025985$. He also gives the same result in a footnote to the introduction to his \textit{Principia generalia theoriae figurae fluidorum in statu aequilibrii}\begingroup\GPbothways{en-390}\footnote{Werke, vol. V, p.~31.}\endgroup{} (1829), explicitly calling it a known result, but without citing any reference. No doubt this refers to the fact that \textsc{Playfair}\begingroup\GPbothways{en-391}\footnote{loc. cit., p.~198.}\endgroup{} had derived the same result in the paper cited above, which \textsc{Gauss} had presumably seen by then. Later the same theorem was proved again by \textsc{Schellbach}\begingroup\GPbothways{en-392}\footnote{loc. cit. 8), p.~345.}\endgroup{} and then found its way into the textbooks\begingroup\GPbothways{en-393}\footnote{\textsc{Moigno-Lindelöf}, \textit{Calcul des variations}, Paris 1861, p.~247.}\endgroup. —
\par\noindent\hspace*{\parindent}To solve the \textls[120]{third problem}, that of finding the spheroid of given mass with the greatest attraction at the pole, \textsc{Gauss} denotes the ratio of the minor to the major axis of the spheroid by $\cos\varphi$, and then calculates the ratio of the attraction of the spheroid at the pole to the attraction of a sphere of equal mass at a point on its surface. He finds the value
\begin{equation*}\tag{7}
\frac{3\cos\varphi^{\frac53}}{\sin\varphi^3}(\operatorname{tg}\varphi-\varphi).
\end{equation*}
``This expression attains a maximum for
\begin{equation*}\tag{8}
\varphi=\frac{9\operatorname{tg}\varphi+2\operatorname{tg}\varphi^3}{9+5\operatorname{tg}\varphi^2},
\end{equation*}
hence for $\varphi=43^0\,59'\,2''$.'' From this \textsc{Gauss} goes on to calculate the ratio of the two attractions, $1{,}02204$ (\textls[120]{fourth problem}).
\par\noindent\hspace*{\parindent}\textsc{Playfair}\begingroup\GPbothways{en-394}\footnote{loc. cit., pp.~220–225.}\endgroup{} had already worked on the same problem. He too introduces the angle $\varphi$, then calculates the attraction of the spheroid of the given mass $\frac{4\pi n^3}3$ on one of its poles. As is clear a priori, this differs from \textsc{Gauss}'s expression (7) only by the constant factor $\frac{4\pi n}3$, and it leads him to the same equation (8) for $\varphi$ as 
\Xleaf{en}{orig}{549}{V 92}
\ArithmeticHead{92}{L}{BOLZA, GAUSS AND THE CALCULUS OF VARIATIONS.}\nobreak{}\textsc{Gauss} found. But then, without investigating whether the equation has any other roots, he settles for the obvious solution $\varphi=0$, which he claims gives the maximum, without examining the second derivative. Thus, in contrast to \textsc{Gauss}, he concludes that of all spheroids of equal mass the sphere exerts the greatest attraction on a point at the pole.
\par\noindent\hspace*{\parindent}In view of this disagreement, let us examine the maximization problem here. If, following \textsc{Playfair}, we replace the angle $\varphi$ by the quantity $t=\operatorname{tg}\varphi$, the expression for the attraction of the spheroid of mass $\frac{4\pi n^3}3$ at one of its poles becomes
\[
F(t)=\frac{4\pi n(1+t^2)^{\frac23}(t-\operatorname{Arc\,tg}t)}{t^3}.
\]
From this we get for the derivative
\[
F'(t)=\frac{4\pi n}3\,\frac{(9+5t^2)\operatorname{Arc\,tg}t-(9t+2t^3)}{t^4(1+t^2)^{\frac13}},
\]
and hence as the condition for an extremum
\[
f(t)\equiv\operatorname{Arc\,tg}t-\frac{9t+2t^3}{9+5t^2}=0,
\]
in agreement with equation (8) of \textsc{Gauss} and \textsc{Playfair}. Now since
\[
f'(t)=\frac{2t^4(3-5t^2)}{(1+t^2)(9+5t^2)^2},
\]
we can conclude that as $t$ increases from $0$ to $\infty$, the function $f(t)$ starts at $0$, increases to a positive maximum reached at $t=\sqrt{\frac35}$, and from there decreases steadily to $-\infty$. It must therefore vanish once more at a value $t_0$ that must be a little less than $1$, since $f(1)=-0{,}0003$. It follows that the function $F(t)$ has a (relative) minimum at $t=0$ and an (absolute) maximum at $t=t_0$, in agreement with \textsc{Gauss}, while \textsc{Playfair}'s result proves incorrect.
\par\noindent\hspace*{\parindent}Quite analogous formulas hold for the prolate ellipsoid of revolution. If here we set the ratio of the polar to the equatorial axis equal to $\cosh\varphi$, the expression for the attraction of the prolate ellipsoid of revolution of \Xleaf{en}{orig}{550}{V 93}\ArithmeticHead{93}{R}{ISOLATED APPLICATIONS OF THE CALCULUS OF VARIATIONS.}\nobreak{}mass $\frac{4\pi n^3}3$ at the pole is
\[
F=\frac{4\pi n\cosh\varphi^{\frac53}(\varphi-\tanh\varphi)}{\sinh\varphi^3}.
\]
Treating this in just the same way shows that the attraction decreases steadily as $\varphi$ increases from $0$ to $\infty$, a result that \textsc{Playfair} puts forward as a conjecture at the end of his investigation.
\begin{center}\small CONCLUDING REMARK.\end{center}
{\small\noindent\hspace*{\parindent}In writing this paper I have had a great deal of help from F. \textsc{Klein}, A. \textsc{Kneser}, G. \textsc{Prange}, L. \textsc{Schlesinger}, and P. \textsc{Stäckel} ($\dagger$), who did much for the paper, whether by helping to read the proofs or by offering valuable references and critical remarks. Let me express my warmest thanks to all these gentlemen here as well.\hfill\textsc{Bolza}.\par}
\begin{center}\rule{3.5cm}{.25pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\Xleaf{en}{orig}{551}{V 94}

\begin{center}\bfseries Contents.\end{center}
\small
\Xdivision{en-V-h1}{\textbf{Part I: The Principia generalia theoriae figurae fluidorum in statu aequilibrii.}}
\Xdivision{en-V-h2}{\textit{Section I: Survey of the history of the extrema of double integrals before Gauss.}}
\Xhist{en-V-s1}{1.}{Extrema of double integrals with a fixed region of integration: \textsc{Lagrange} and \textsc{Euler}}{Page 4}
\Xhist{en-V-s2}{2.}{General characterization of the method of variation of the limits and of the method of variation of the independent variables}{— 6}
\Xdivision{en-V-s3}{A) Method of variation of the limits:}
\Xhist{en-V-s3}{3.}{\textsc{Ohm}'s first fundamental formula}{— 7}
\Xhist{en-V-s4}{4.}{\textsc{Ohm}'s second fundamental formula}{— 9}
\Xhist{en-V-s5}{5.}{Weakness of the method of variation of the limits}{— 10}
\Xdivision{en-V-s6}{B) Method of variation of the independent variables:}
\Xhist{en-V-s6}{6.}{Method of variation of the independent variables for simple integrals}{— 12}
\Xhist{en-V-s7}{7.}{\textsc{Euler}'s first attempt at the extension to double integrals}{— 14}
\Xhist{en-V-s8}{8.}{\textsc{Lagrange}'s fundamental formula}{— 16}
\Xhist{en-V-s9}{9.}{\textsc{Poisson}'s proof of it}{— 18}
\Xdivision{en-V-h5}{\textit{Section II: Gauss's paper “Principia generalia theoriae figurae fluidorum in statu aequilibrii”.}}
\Xhist{en-V-s10}{10.}{\textsc{Gauss}'s variational problem. Preliminary remarks}{— 20}
\Xdivision{en-V-h6}{A) Setting up the first variation.}
\Xhist{en-V-s11}{11.}{Setting up the first variation $\delta U$ of the surface area}{— 23}
\Xhist{en-V-s12}{12.}{Significance of \textsc{Gauss}'s method for the general calculus of variations}{— 25}
\Xhist{en-V-s13}{13.}{Computation of $\delta s$, $\delta\int z\,ds$, $\delta T$}{— 27}
\Xdivision{en-V-h7}{B) Transformation of the first variation by integration by parts.}
\Xhist{en-V-s14}{14.}{\textsc{Gauss}'s form of \textsc{Green}'s formula}{— 29}
\Xhist{en-V-s15}{15.}{Question of priority between \textsc{Gauss} and \textsc{Green}}{— 31}
\Xhist{en-V-s16}{16.}{\textsc{Green}'s formula in \textsc{Bordoni} and \textsc{Poisson}}{— 32}
\Xhist{en-V-s17}{17.}{\textsc{Gauss}'s formula for $\delta W$}{— 34}
\Xdivision{en-V-h8}{C) The partial differential equation for the surface of the fluid and the boundary condition.}
\Xhist{en-V-s18}{18.}{Derivation of the partial differential equation}{— 35}
\Xhist{en-V-s19}{19.}{Derivation of the boundary condition}{— 37}
\Xhist{en-V-s20}{20.}{Significance of \textsc{Gauss}'s results for the general theory; the boundary condition in \textsc{Bordoni} and \textsc{Poisson}}{— 38}
\Xhist{en-V-s21}{21.}{Possible objections to \textsc{Gauss}'s reasoning}{— 40}
\Xdivision{en-V-h9}{\textit{Section III: Effects of Gauss's paper:}}
\Xhist{en-V-s22}{22.}{Effect of \textsc{Gauss}'s paper on the general theory of the extrema of double integrals}{— 42}
\par\Needspace{3\baselineskip}\Xleaf{en}{orig}{552}{V 95}
\ArithmeticHead{95}{R}{CONTENTS.}
\Xhist{en-V-s23}{23.}{Derivation of \textsc{Gauss}'s results from the general theory: \textsc{Pagani}, \textsc{Mainardi}, \textsc{Jellett}}{Page 44}
\Xhist{en-V-s24}{24.}{Geometric proofs of \textsc{Gauss}'s results: \textsc{Bertrand}, \textsc{Lamarle}, \textsc{Weber}}{— 45}
\Xhist{en-V-s25}{25.}{Solution of \textsc{Gauss}'s problem in parametric representation: \textsc{Weber}, \textsc{Kneser}}{— 46}
\Xhist{en-V-s26}{26.}{Method of computing $\delta U$ due to \textsc{Minkowski}}{— 48}
\Xhist{en-V-s27}{27.}{Applications of \textsc{Gauss}'s formula for $\delta U$ to families of minimal surfaces: \textsc{Lamarle}, \textsc{Schwarz}}{— 50}
\Xdivision{en-V-h10}{\textbf{Part II: The Disquisitiones generales circa superficies curvas.}}
\Xdivision{en-V-h11}{\textit{A. The differential equation of the geodesic lines.}}
\Xhist{en-V-s28}{a)}{The surface is given by an equation}{— 52}
\Xhist{en-V-s29}{b)}{The surface is given in parametric representation}{— 54}
\Xhist{en-V-s30}{\textit{B.}}{\textit{The theorems on geodesic polar and parallel coordinates}}{— 55}
\Xdivision{en-V-h12}{\hspace*{1em}1) The transversal theorem.}
\Xhist{en-V-s31}{\hspace*{1em}a)}{\textsc{Gauss}'s theorem for geodesic lines}{— 56}
\Xhist{en-V-s32}{\hspace*{1em}b)}{\textsc{Kneser}'s transversal theorem}{— 57}
\Xhist{en-V-s33}{\hspace*{1em}c)}{Related theorems and further generalizations}{— 58}
\Xhist{en-V-s34}{2)}{Relations to the independence theorem}{— 60}
\Xhist{en-V-s35}{\hspace*{1em}a)}{\textsc{Gauss}'s formulas}{— 61}
\Xhist{en-V-s36}{\hspace*{1em}b)}{The investigations of \textsc{Beltrami} and \textsc{Hilbert}}{— 62}
\Xhist{en-V-s37}{\hspace*{1em}c)}{Related investigations of \textsc{Hamilton} and further generalizations}{— 63}
\Xhist{en-V-s38}{3)}{The \textsc{Darboux}–\textsc{Kneser} sufficiency proof}{— 66}
\Xdivision{en-V-h13}{\textit{C. The geodesic curvature and the theorem on the total curvature.}}
\Xhist{en-V-s39}{1)}{The geodesic curvature and its generalization}{— 70}
\Xhist{en-V-s40}{2)}{\textsc{Gauss}'s theorem on the total curvature and its generalization by \textsc{Bonnet}}{— 73}
\Xhist{en-V-s41}{3)}{\textsc{Landsberg}'s generalization of the \textsc{Gauss}-\textsc{Bonnet} theorem}{— 74}
\Xdivision{en-V-h14}{\textbf{Part III: The paper “Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs- und Abstossungskräfte.}}
\Xhist{en-V-s42}{1.}{Formulation of \textsc{Gauss}'s variational problem}{— 77}
\Xhist{en-V-s43}{2.}{A priori proof of the existence of a solution}{— 77}
\Xhist{en-V-s44}{3.}{The minimum condition for the covered parts of the surface}{— 79}
\Xhist{en-V-s45}{4.}{The minimum condition for the uncovered parts of the surface}{— 81}
\Xhist{en-V-s46}{5.}{Characterization of the general type of variational problems to which \textsc{Gauss}'s problem belongs}{— 82}
\Needspace{9\baselineskip}\Xhist{en-V-s47}{6.}{Summary}{— 83}
\Xdivision{en-V-h15}{\textbf{Part IV: Isolated shorter applications of the calculus of variations.}}
\Xhist{en-V-s48}{1.}{On the extremum of the integral $\int n(x,y)\,ds$}{— 84}
\Xhist{en-V-s49}{2.}{On the elastic curve}{— 85}
\Xhist{en-V-s50}{3.}{On the homogeneous body of given mass and greatest attraction}{— 88}
\begin{center}\rule{3.5cm}{.25pt}\end{center}
\clearpage\endgroup

\clearpage\begingroup\NoSourceHead\Xleaf{en}{orig}{554}{s554}
\begin{center}
\setlength{\fboxsep}{1em}
\fbox{\begin{minipage}[c][7.6in][s]{.88\textwidth}
\hrule\vspace{1.8em}\centering
{\Large CARL FRIEDRICH GAUSS\par}
\vspace{2em}{\Huge WORKS\par}
\vspace{2em}TENTH VOLUME, SECOND PART\par
\vspace{1em}ESSAY 6\par
\vspace{4em}PUBLISHED\par
\vspace{.8em}BY THE\par
\vspace{.8em}SOCIETY OF SCIENCES\par
\vspace{.8em}IN\par
\vspace{.8em}{\large GÖTTINGEN\par}
\vfill{\small ON COMMISSION WITH JULIUS SPRINGER IN BERLIN\par}
\vspace{.8em}1930\par
\end{minipage}}
\end{center}
\clearpage\NoSourceHead\pdfbookmark[0]{GAUSS AS A NUMERICAL CALCULATOR BY PHILIPP MAENNCHEN}{en-div-556-0}\hypertarget{en-div-556-0}{}\zlabel{en-div-556-0}\Xleaf{en}{orig}{556}{s556}
\begin{center}
\vspace*{.7in}{\Large GAUSS AS A NUMERICAL CALCULATOR}\\[.8in]
BY\\[.8in]
{\large PHILIPP MAENNCHEN}
\end{center}
\vfill
\noindent\rule{\textwidth}{.3pt}\par
\begin{center}\small
Revised reprint of the paper: \textit{Die Wechselwirkung zwischen Zahlenrechnen und Zahlentheorie bei C. F. Gauss, Materialien für eine wissenschaftliche Biographie von Gauss}, collected by \textsc{F. Klein, M. Brendel} and \textsc{L. Schlesinger}, no. VII, 1918; Nachrichten von der Königl. Gesellschaft der Wissenschaften zu Göttingen, Mathematisch-physikalische Klasse, 1918.\\
 Presented at the meeting of 8 February 1918.
\end{center}
\noindent\rule{\textwidth}{.3pt}\par
\vspace{.7in}\noindent{\small X\textsubscript{2} Essay 6.}\hfill{\small 1}\par
\clearpage\NoSourceHead\Xleaf{en}{orig}{558}{VI 3}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s1}{\large\bfseries Introductory.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}When we survey the life's work of the prince of mathematicians, what stands out perhaps most, next to its extraordinary range and depth, is how many results he reached by numerical calculation—and often by painstakingly accurate calculation at that. Nor are these merely examples that serve, as it were, to illustrate the general theorems \textsc{Gauss} discovered. We find whole tables whose compilation alone would fill the working life of many an ordinary calculator. What is more, these calculations and tables are carried out to far more places than are needed in practice. For now we mention only the construction of logarithm tables, the complete decimal expansions of the reciprocals of all primes and prime powers within the first thousand\begingroup\GPbothways{en-395}\footnote{Werke II, pp.~411–434.}\endgroup, the table of arithmetic-geometric means\begingroup\GPbothways{en-396}\footnote{Werke III, p.~403.}\endgroup, the tables on cyclotechny\begingroup\GPbothways{en-397}\footnote{Werke II, pp.~477–495.}\endgroup{}, and the fragment \textit{Quadratorum Myrias prima}\begingroup\GPbothways{en-398}\footnote{Werke II, pp.~504–505.}\endgroup.

How is it, then, that \textsc{Gauss} not only managed to carry out all these apparently so laborious and mind-numbing calculations but still had time left for his penetrating investigations, for his practical work as an astronomer, geodesist, and physicist, and even for work in insurance, all of which again called for an enormous amount of numerical calculation? There can be only one explanation: the calculations 
\Xleaf{en}{orig}{559}{VI 4}\ArithmeticHead{4}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}\nobreak{}were neither laborious nor mind-numbing for him. Wherever he could, \textsc{Gauss} used shortcuts, ``devices'', that very soon suggested themselves to him, especially when he was compiling tables, and made it far easier to carry the table in question further. Before long these shortcuts in turn proved to be special cases of new theorems in number theory, so he continually gained new material for his investigations in elementary and higher number theory and at the same time kept finding new ways to handle numerical calculations simply and in ways of his own.

The aim of this paper is to trace the trains of thought of this master of numbers as he worked at his calculations, and to uncover and explain the shortcuts that let him make light work of what for other calculators would have meant only trouble and toil, and certainly no pleasure. Now, often the closer a paper comes to being ready for print, the more the traces of the original trains of thought disappear. So the evidence had to be sought at the source, among the manuscripts in his posthumous papers. The intention was also to identify the stages through which \textsc{Gauss}'s skill in calculation had gradually passed. But this plan could not be followed strictly, for two reasons. For one thing, \textsc{Gauss}, as a true genius, shows many sudden leaps in his development; for another, it is hard to sort the manuscripts in the posthumous papers by stage of development because many sheets were undoubtedly written on again and again at different periods in the master's life, so that in many cases they cannot be placed in chronological order. Even so, it was possible to shed some light on this point as well.
\endgroup
\begingroup
\ArithmeticHead{4}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s2}I.\\[3pt]{\large\textls[100]{Stage of Empiricism.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}It is no wonder that \textsc{Gauss} took on extensive numerical calculations at the beginning of his research. Many mathematicians of the time were empiricists; they discovered new theorems and properties of numbers and functions chiefly by induction, and at a rather naive stage of development one took a theorem
\par\leavevmode \Xleaf{en}{orig}{560}{VI 5}\ArithmeticHead{5}{R}{I. STAGE OF EMPIRICISM.}\nobreak{}to be established if only the chosen examples agreed to a good number of decimal places.

That \textsc{Gauss}, too, took this path can be seen, for example, from the fragment of an exercise from his youth that he wrote on the flyleaf of his copy of \textsc{Leiste}'s\begingroup\GPbothways{en-399}\footnote{\textsc{Chr. Leiste}, \textit{Die Arithmetik und Algebra}, Wolfenbüttel 1790; cited below simply as \textsc{Leiste}. This book was probably meant at first to serve him as a ready reference, so he had it interleaved with writing paper. But his mind sped so quickly beyond the horizon of this book that the writing pages mostly contain things that have nothing at all to do with the printed text beside them.}\endgroup{} \textit{Algebra}:
\[
\GaussNewcommand{\arraystretch}{1.7}
\begin{array}{r@{\quad}l}
[1]&1+\frac{1}{4}+\frac{1}{9}+\frac{1}{16}+\ldots=\frac{\pi^2}{6}\text{\GPmarkat{en-400}{\textsuperscript{2)}}}\\\cline{2-2}
{}[2]&1+\frac{1}{9}+\frac{1}{25}+\frac{1}{49}+\ldots=\frac{\pi^2}{8}\text{\GPmarkat{en-401}{\textsuperscript{3)}}}\\
{}[3]&\frac{1}{4}+\frac{1}{16}+\frac{1}{36}+\frac{1}{64}+\ldots=\frac{\pi^2}{24}\\\cline{2-2}
{}[4]&1+\frac{1}{16}+\frac{1}{49}+\frac{1}{100}+\ldots\\
{}[5]&\frac{1}{4}+\frac{1}{25}+\frac{1}{64}+\frac{1}{121}+\ldots\\
{}[6]&\frac{1}{9}+\frac{1}{36}+\frac{1}{81}+\frac{1}{144}+\ldots=\frac{\pi^2}{54}\\\cline{2-2}
{}[7]&1+\frac{1}{25}+\frac{1}{81}+\frac{1}{169}+\ldots=1{,}074833\text{\GPmarkat{en-402}{\textsuperscript{4)}}}\\
{}[8]&\frac{1}{8}+\frac{1}{36}+\frac{1}{100}+\frac{1}{196}+\ldots=\frac{1}{32}\pi^2\\
{}[9]&\frac{1}{9}+\frac{1}{49}+\frac{1}{121}+\frac{1}{225}+\ldots=0{,}15886\\
{}[10]&\frac{1}{16}+\frac{1}{64}+\frac{1}{144}+\frac{1}{256}+\ldots=\frac{1}{96}\pi^2.\\\cline{2-2}.
\end{array}
\]
\setcounter{footnote}{2}
\begingroup\GPplainnote{en-400}\footnotetext{Cf. \textsc{Euler}, \textit{Introductio in analysin infinitorum}, 1748, vol. 1, chap. 10; \textsc{Leonhardi Euleri}, Opera omnia, ser. I, vol. VIII, p.~181.}\endgroup
\setcounter{footnote}{3}\begingroup\GPplainnote{en-401}\footnotetext{Proved by \textsc{Euler}, loc. cit.}\endgroup
\setcounter{footnote}{4}\begingroup\GPplainnote{en-402}\footnotetext{We checked the value 1,074833 using a rapidly convergent series expansion and found it correct. So \textsc{Gauss} already knew then how to handle slowly convergent series.}\endgroup This early exercise still belongs to the empirical period. \textsc{Gauss} takes formula [1] as his starting point for deriving new formulas. He succeeds with formulas [2], [3], [6], [8], and [10] by comparing them \Xleaf{en}{orig}{561}{VI 6}\ArithmeticHead{6}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}\setcounter{footnote}{0}\nobreak{}with the starting formula, but not with the others. So for [7] and [9] he works out the numerical values to a few decimal places, and presumably went on to try whether a value of this kind could be made to agree with an aliquot part of a power of $\pi$. — The problem remained unsolved, although the series of reciprocal squares appears in the 1812 memoir\begingroup\GPbothways{en-403}\footnote{Werke III, p.~153.}\endgroup{} in the theory of the $\Pi$-function; but we can already see plainly here \textsc{Gauss}'s skill in laying things out clearly, a mark of all his work.

This gift for clear presentation also shows itself in another exercise from his youth (\textsc{Leiste}, p.~47):
\[
\GaussNewcommand{\arraystretch}{1.25}
\begin{array}{l@{\qquad}l}
\sqrt[3]{1{,}024}= &\\
\begin{array}[t]{r}
+1{,}00000\,00000\phantom{000000}\\
80000000\phantom{000000}\\
853333\phantom{0000}\\
2402953\\\hline
1{,}008000853573\phantom{0000}\\
64013657\phantom{0000}\\\hline
1{,}00793683992\phantom{00000}
\end{array}
&\begin{array}[t]{r}
-0{,}0000640000\phantom{000}\\
13653\phantom{0}\\
44
\end{array}
\end{array}
\]
\begin{center}hence\end{center}
\[
\sqrt[3]{2}=1{,}2599210499.
\]
\par\noindent\hspace*{\parindent}
The explanation is simple:
\[
\sqrt[3]{2}=\sqrt[3]{\frac{2\mathpunct{.}8^3}{8^3}}
=\sqrt[3]{\frac{1024}{8^3}}=\frac{10}{8}(1{,}024)^{\frac{1}{3}}.
\]
\noindent 
The shortcuts for extracting square and cube roots of integers with the aid of the binomial series were probably in common use before \textsc{Gauss}; \textsc{Euler}\GPmarkat{en-404}{\textsuperscript{1)}}  in particular, of course, showed great skill with them. But the practical arrangement of the calculation deserves admiration: everything is laid out so clearly, and the number of decimal places can be increased at will without difficulty.
\setcounter{footnote}{2}\begingroup\GPplainnote{en-404}\footnotetext{\textsc{L. Euler}, \textit{De inventione quotcunque mediarum proportionalium citra radicum extractionem}, Novi Comment. acad. Petrop. 14 (1769): I, 1770, pp.~188–214; \textit{Comment. arithm.} 1, 1849, pp.~401–413; \textsc{Leonhardi Euleri}, Opera omnia, ser. I, vol. VI, p.~240.}\endgroup
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{562}{VI 7}\ArithmeticHead{7}{R}{I. STAGE OF EMPIRICISM.}
\setcounter{footnote}{0}
\noindent\hspace*{\parindent}To appreciate properly some other exercises from his youth that have come down to us, a word of background is in order:

Even as a boy \textsc{Gauss} had, as it were, played with two problems that occupied him all his life and were to be important to his development. They are the arithmetic-geometric mean and the law of progression, or distribution, of the primes. Logarithms played an important part in his calculations on both problems. Now in 1791, when \textsc{Gauss} was 14, patrons gave him some mathematical books, including \textsc{Schulze}'s table of logarithms\begingroup\GPbothways{en-405}\footnote{\textsc{J. C. Schulze}, \textit{Neue und erweiterte Sammlung logarithmischer .\, .\, .\enspace .\, .\, . Tafeln}, I, II, Berlin 1778.}\endgroup, which gave the common logarithms to 7 places and, through the tireless work of the artillery officer \textsc{Wolfram}, the natural (hyperbolic) logarithms of the primes up to 10000 to 48 decimal places. This was the first table of logarithms to come into \textsc{Gauss}'s hands; before that he presumably managed without logarithms or with tables of his own devising. Drafts of logarithm tables occupied him later as well, and we have already mentioned in the introduction the logarithm tables he worked out himself. In compiling such tables he takes decidedly practical paths, though very similar ideas had already occurred to \textsc{Huygens}, without \textsc{Gauss} knowing of them at the time. As a sample we give here part of the table found in Werke II, p.~502:
\[
\GaussNewcommand{\arraystretch}{1.65}
\begin{array}{l@{\quad}c@{\quad}l}
a,&\frac{81}{8}&\frac{81}{80}\left(\frac{3^4}{2^4\mathpunct{.}5}\right)\\
b,&\frac{41}{4}&\frac{6561}{6560}\left(\frac{3^8}{2^5\mathpunct{.}5\mathpunct{.}41}\right)\\
c,&2&\frac{1025}{1024}\left(\frac{5^2\mathpunct{.}41}{2^{10}}\right)\\
\multicolumn{3}{c}{.\quad .\quad .\quad .\quad .\quad .\quad .\quad .}
\end{array}
\]
\noindent 
The essential point, as one can see, is that the numerator and denominator differ by 1, so the logarithmic series converges rapidly. The numbers are chosen so that each new fraction brings in at most one new prime factor. In the part of the table above, $c$ even brings in no new prime factor at all. If we form $\frac{a^2}{bc}$, we get: \Xleaf{en}{orig}{563}{VI 8}\ArithmeticHead{8}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\[
\frac{a^2}{bc}=\frac{3^8}{2^8\mathpunct{.}5^2}\mathpunct{.}
\frac{2^5\mathpunct{.}5\mathpunct{.}41}{3^8}\mathpunct{.}
\frac{2^{10}}{5^2\mathpunct{.}41}=\frac{2^{10}}{10^3}.
\]
\noindent 
We can now readily find the common logarithm of 2:
\[
10\mathpunct{.}\log 2-3=2\log a-\log b-\log c,
\]
\noindent 
that is,
\[
\begin{aligned}
\log 2={}&\frac{1}{10}\Bigl\{3+M\Bigl[2\Bigl(\frac{1}{81}-\frac{1}{2\mathpunct{.}81^2}+\frac{1}{3\mathpunct{.}81^3}-\ldots\Bigr)-\\
&\qquad-\Bigl(\frac{1}{6560}-\frac{1}{2\mathpunct{.}6560^2}+\ldots\Bigr)
-\Bigl(\frac{1}{1024}-\frac{1}{2\mathpunct{.}1024^2}+\ldots\Bigr)\Bigr]\Bigr\},
\end{aligned}
\]
\noindent 
where $M$ denotes the modulus of the system of common logarithms.

Once we have the logarithm of 2, we can calculate all the subsequent ones in order.

Once \textsc{Gauss} had \textsc{Wolfram}'s table of logarithms, he could venture on a variety of further problems, themselves in the spirit of his time as well. The idea is to find the logarithms of quantities that arise when one evaluates series numerically. Since these quantities had been worked out to many decimal places, the number itself was of course not listed in full in the table.

At first \textsc{Gauss} followed exactly the instructions he found in \textsc{Lambert}'s \textit{Zusätzen zu den logarithmischen etc. Tabellen}, Berlin 1770, pp.~53 to 65. Take, by way of illustration, the example written in \textsc{Gauss}'s hand on the flyleaf of his copy of \textsc{Lambert}'s \textit{Tabellen}:
\[
\pi=\frac{22}{7}\mathpunct{.}\frac{2484}{2485}\mathpunct{.}\frac{12983008}{12983009}.
\]
\noindent 
\textsc{Gauss} did not carry the calculation any further, at least not here. Evidently we are to imagine the calculation continued by setting
\[
\begin{aligned}
\ln\pi={}&\ln 22+\ln 2484-\ln 7-\ln 2485\\
&-\Bigl(\frac{1}{129830008}-\frac{1}{2\mathpunct{.}1298308^2}+{-}\ldots\Bigr),
\end{aligned}
\]
\noindent 
in which just the first two terms of the series in parentheses already give a high degree of accuracy.

\textsc{Gauss} arrived at this expression for $\pi$ by starting with the familiar approximation $\frac{22}{7}$ and first dividing $3{,}14159265\ldots$ by it. He subtracts the quotient from 1 and \Xleaf{en}{orig}{564}{VI 9}\ArithmeticHead{9}{R}{II. THE GAUSSIAN METHOD OF DIVISION.}\nobreak{}turns the remainder into a fraction with numerator 1. The denominator is about 2485. Then he does the same with $\frac{22}{7}\mathpunct{.}\frac{2484}{2485}$.
\endgroup
\begingroup
\ArithmeticHead{9}{R}{II. GAUSS'S METHOD OF DIVISION.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\GaussNewcommand{\MLowComma}{\mathord{\raisebox{-.45ex}{,}}}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s3}II.\\[3pt]{\large\textls[100]{\textsc{Gauss}'s Method of Division.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Why did \textsc{Gauss} stop here? Dividing by 12983008 probably held little appeal for him. This brings us to another peculiarity of \textsc{Gauss}'s numerical calculation. Calculating by shortcuts can be defined as the art of avoiding disagreeable calculations as far as possible. Chief among these disagreeable calculations is division by large numbers. \textsc{Gauss} found an ingenious way around this nuisance. If \textsc{Gauss} has a fraction $\frac{a}{p_1p_2}$, where $p_1$ and $p_2$ are distinct primes, he knows how to split it easily into two partial fractions $\frac{u_1}{p_1}+\frac{u_2}{p_2}$. There is nothing unusual about that in itself, of course: it is a \textsc{Diophantine} problem, and its solution is very old.\begingroup\GPbothways{en-406}\footnote{Cf. \textsc{G. Loria}, \textit{Studî intorno alla logistica greco-egiziana.} Giornale di matematiche, \textbf{32} (1894), p.~28.}\endgroup{} But \textsc{Gauss} knows methods that get him to the answer so quickly that, with one- and two-digit values, he can do the calculations at once in his head. He does give general directions in his \textit{Disquisitiones}, Section Six\begingroup\GPbothways{en-407}\footnote{Werke I, p.~381.}\endgroup, but in practice he used tricks not described in that work. In \textsc{Leiste}, mentioned above, we find the following entry on p.~79:
\[
\begin{array}{c@{\quad}c}
\frac{2}{31831}=\frac{a}{139}+\frac{b}{229}&\frac{2}{90}=\frac{28}{9}=\frac{34}{1}\\[5pt]
&\frac{2}{-90}=\frac{46}{-9}=\frac{-56}{1}.
\end{array}
\]
\par\noindent\hspace*{\parindent}
It can be read as follows:
\par\noindent\hspace*{\parindent}From the equation
\[
229a+139b=2
\]
\Xleaf{en}{orig}{565}{VI 10}\ArithmeticHead{10}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\setcounter{footnote}{0}\nobreak{} it follows that
\begingroup\makeatletter\tagsleft@true\let\veqno\leqno\makeatother
\begin{equation*}
a\equiv\frac{2}{229}\equiv\frac{2}{229-139}\; (\mathrm{mod}\;139)\text{\GPmarkat{en-408}{\textsuperscript{1)}}}.\tag*{(1)}
\end{equation*}
\setcounter{footnote}{1}
\begingroup\GPplainnote{en-408}\footnotetext{Here $\frac{a}{b}\equiv\frac{c}{d}$ is to mean $a\equiv\lambda c\;(\mathrm{mod}\,n)$ and $b\equiv\lambda d\;(\mathrm{mod}\,n)$.}\endgroup
\par\noindent\hspace*{\parindent}It follows likewise from the same equation that
\begin{equation*}
b\equiv\frac{2}{139}\equiv\frac{2}{139-229}\; (\mathrm{mod}\;229).\tag*{(2)}
\end{equation*}
\endgroup
\par\noindent\hspace*{\parindent}
From (1) we get
\[
\frac{2}{90}\equiv\frac{280}{90}\equiv\frac{28}{9}\;(\mathrm{mod}\;139),
\]
\noindent 
and then
\[
\frac{28}{9}\equiv\frac{306}{9}\equiv\frac{34}{1}\;(\mathrm{mod}\;139).
\]
\par\noindent\hspace*{\parindent}
In the same way, (2) gives
\[
\frac{2}{-90}\equiv\frac{460}{-90}\equiv\frac{46}{-9}\;(\mathrm{mod}\;229),
\]
\noindent 
and then
\[
\frac{46}{-9}\equiv\frac{1557}{9}\equiv\frac{173}{1}\equiv\frac{-56}{1}\;(\mathrm{mod}\;229).
\]
\par\noindent\hspace*{\parindent}
The denominators in this example are already fairly large; and yet it seems that with this algorithm \textsc{Gauss} made light work of examples with still larger numbers.

Next comes the rest of the calculation for $\frac{u_1}{p_1}+\frac{u_2}{p_2}$. To carry it out, \textsc{Gauss} first drew up his \textit{Table for Converting Common Fractions with Denominators in the First Thousand into Decimals}\GPmarkat{en-409}{\textsuperscript{1)}}. This table gives the decimal period of the reciprocal of every prime and prime power between 1 and 200; he later extended the table to 1000. There is now no need to find $\frac{u_1}{p_1}$ by multiplying by $u_1$; for once we know which power of 10 is congruent to $u_1\;(\mathrm{mod}\,p_1)$, we need only multiply $\frac{1}{p_1}$ by that power of 10, and the period of $\frac{u_1}{p_1}$ follows the decimal comma. To make this calculation easier, \textsc{Gauss} drew up a separate table for it as well.
\setcounter{footnote}{2}\begingroup\GPplainnote{en-409}\footnotetext{Werke II, pp.~411~ff.}\endgroup

But, one may ask, how did he manage the enormous task of drawing up the \Xleaf{en}{orig}{566}{VI 11}\ArithmeticHead{11}{R}{II. GAUSS'S METHOD OF DIVISION.}\setcounter{footnote}{0}\nobreak{}table for converting common fractions? Surely that must take a great deal of division, sometimes to hundreds of decimal places, to get the complete period. He admits himself that he used tricks to construct this table ``as quickly as possible''\begingroup\GPbothways{en-410}\footnote{Werke I, p.~388.}\endgroup; what the tricks were he does not say, and he refers instead to \textsc{Robertson}\begingroup\GPbothways{en-411}\footnote{\textsc{Robertson}, \textit{Theory of circulating fractions.} Philos. Transact. 1768, p.~207.}\endgroup{} and \textsc{Bernoulli}, who, he says, had used similar shortcuts before him. \textsc{Bernoulli}\begingroup\GPbothways{en-412}\footnote{\textsc{Johann Bernoulli III}, \textit{Sur les fractions décimales périodiques.} Nouv. Mémoires de l’Acad., Berlin 1771 (1773), p.~273. Cf. also \textsc{Lambert}, Acta Eruditorum 1769, pp.~107–128.}\endgroup{} points out the following shortcuts:

1) If the period of the reciprocal of the prime $p$ has the maximum number of places, $p-1$, then each digit in the first half of the period adds to 9 with the corresponding digit in the second half. Thus only one half need be calculated.

2) If the quotient for $\frac{10^m+1}{p}$ is $q$, then the quotient for $\frac{10^{2m}-1}{p}$ is $(10^m-1)q$, so to get the period of $\frac{1}{p}$ it is enough to subtract $q$ from $10^m\mathpunct{.}q$. For since $\frac{10^{2m}-1}{p}=10^m\mathpunct{.}q-q$, we have $\frac{1}{p}=\frac{10^m\mathpunct{.}q-q}{10^{2m}-1}$. Example:
\[
\frac{10^3+1}{13}=77;\quad 77000-77=76923;\quad \frac{1}{13}=0{,}\overline{076923}.
\]
\par\noindent\hspace*{\parindent}
3) As soon as a remainder turns up that is $\frac{1}{2}$, $\frac{1}{3}$, $\frac{1}{4}$, etc., of a remainder already encountered, the part of the period that follows is $\frac{1}{2}$, $\frac{1}{3}$, $\frac{1}{4}$, etc., of the period starting at the original remainder. For example:
\[
\frac{1}{71}=0{,}0\MLowComma14^{\prime}0845\MLowComma07^{\prime}04225352112676056338028169\vert01408.
\]
\noindent 
The remainder at the first place after the decimal comma is 10, and at the 7th place it is 5; so from the 8th place on we get half the period from the 2nd place on. For the same reason, after the 9th place comes half the period that follows the 3rd place. After the 4th place the remainder is 60, and after the 30th place it is 20; so what follows from here is one third of the period after the 4th place, and so on. This reduces the work to an easy division by a one-digit divisor.

There are other shortcuts of much the same kind, but we shall not go 
\Xleaf{en}{orig}{567}{VI 12}\ArithmeticHead{12}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\setcounter{footnote}{0}\nobreak{}into them here, especially since it is scarcely possible to determine which of these tricks \textsc{Gauss} may have used. At any rate, methods of this sort reduce the work of making a table of decimal periods to modest proportions.

Now when \textsc{Gauss} had a division problem $\frac{a}{p_1\mathpunct{.}p_2\mathpunct{.}p_3\mathpunct{.}p_4}$, he quickly turned it into the problem $\frac{\alpha_1}{p_1}+\frac{\alpha_2}{p_2}+\frac{\alpha_3}{p_3}+\frac{\alpha_4}{p_4}$, looked up the decimal values of these 4 terms in the table of periods, wrote them one below the other, and added them. We can now see, too, why 10 places more or less need not have mattered to him.

The speed with which he did the whole calculation is clear from what he says about it in his \textit{Disquisitiones}\begingroup\GPbothways{en-413}\footnote{Werke I, p.~387.}\endgroup: ``For when a few [decimal places] suffice, ordinary division or logarithms can generally be used \textls[100]{just as quickly}''.

The speed with which he handled his method probably came from the considerable practice he had gained by using it constantly. We may probably count the following, too, among his early exercises:
\par\smallskip\noindent\hspace*{3em}\textsc{Leiste}, p.~54.
\[
\GaussNewcommand{\arraystretch}{1.35}
\begin{array}{r@{\quad}l}
[0{,}]14159\MLowComma26535&[=a]\text{\GPmarkat{en-414}{\textsuperscript{2)}}}\\
353981633&[\frac{1}{4}a]\\
2831853&[\frac{1}{500}a]\\
356813486&[0{,}252a]\\
35681348_{6}&[0{,}0252a]\\
392494835&[0{,}2772a]\\
{}[0{,}0]3925\;[\mathbin{:}5]\phantom{00000}&\\
{}[0{,}00]785\phantom{000000000}&[0{,}05544a].
\end{array}
\]
\setcounter{footnote}{2}
\begingroup\GPplainnote{en-414}\footnotetext{The remarks in square brackets were added by us.}\endgroup
\[
\pi=3\,\frac{785}{5544}=1+\frac{1}{7}+\frac{5}{8}+\frac{5}{9}+\frac{9}{11}.
\]
\par\noindent\hspace*{\parindent}
The most remarkable thing about this example is the unusual procedure by which he arrives at the approximation $\frac{785}{5544}$. Here he uses the ``Italian practice'' customary in commercial arithmetic.\begingroup\GPbothways{en-415}\footnote{``It was chiefly Italian merchants who, following a pattern that originated in ancient Egypt, made a practice of reducing the results they sought to ones they had already found by adding or subtracting simple fractions of those results. Through them the method became known throughout Europe by the 15th century at the latest.'' (\textsc{M. Cantor}, \textit{Politische Arithmetik}, 2nd ed., Leipzig 1903, p.~7.) 
\par  Here is a simple example from commercial practice: 200 lb. cost 8,40 Mk.; what do 162 lb. cost?
\begin{center}\begin{tabular}{r@{\enspace}c@{\quad}c@{\quad}r@{\enspace}l}
200&lb.&.\quad .\quad .&8,40&Mk.\\
20&»&.\quad .\quad .&0,84&»\\\hline
180&»&.\quad .\quad .&7,56&»\\
18&»&.\quad .\quad .&0,76&»\\\hline
162&»&.\quad .\quad .&6,80&» .
\end{tabular}\end{center}
\par 
\textsc{Gauss} must have got the idea of using the Italian practice from \textsc{Remer}'s \textit{Arithmetica Theoretico-Practica}, Braunschweig 1737. \textsc{Gauss} already had this book at the age of 8 and had probably worked through its directions for \textit{calculating by shortcuts} early on. Particularly skillful examples of multiplication can be found in Chapter IV of this arithmetic book, pp.~120~ff. 
\par  On the ``Italian practice'', cf. \textsc{J. Tropfke}, \textit{Geschichte der Elementarmathematik} I, 1921, pp.~122 and 154, or \textsc{M. Cantor}, \textit{Geschichte der Mathematik} II, 1900, p.~226.}\endgroup{} We shall \Xleaf{en}{orig}{568}{VI 13}\ArithmeticHead{13}{R}{III. PRACTICE OF THE DIVISION PROCEDURE ON CONTINUED FRACTIONS.}\nobreak{}see later, from another example, how uncommonly skillful he was in using it. The entry may date from a time when he was not yet familiar with continued fractions; otherwise he would probably have preferred $\frac{355}{113}$. It is even more likely, though, that the whole entry is simply a practice problem.
\endgroup
\begingroup
\ArithmeticHead{13}{R}{III. PRACTICE OF THE METHOD OF DIVISION ON CONTINUED FRACTIONS.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\GaussNewcommand{\MDown}[2]{\mathord{\raisebox{#1}{$\displaystyle #2$}}}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s4}III.\\[3pt]{\large\textls[100]{Practice of the Method of Division on Continued Fractions.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Another early exercise is finding $\sqrt{5}$\begingroup\GPbothways{en-416}\footnote{Posthumous papers, box 44.}\endgroup:
\[
\sqrt{5}=3-\frac{1}{4}-\frac{6}{13}+\frac{6}{29}+\frac{34}{211}-\frac{177}{421}=\frac{299537289}{133957148}.
\]
\noindent 
Here he is already using the continued fraction expansion of $\sqrt{5}$, specifically the 12th convergent. He factors the denominator into $4\mathord{.}13\mathord{.}29\mathord{.}211\mathord{.}421$, splits the fraction into partial fractions as described above, and so gets the sum to the right of $\sqrt{5}$. Underneath he also gives the 8th convergent of the same continued fraction expansion:
\[
\sqrt{5}=\frac{930249}{416020}\qquad 416020=4\mathord{.}5\mathord{.}11\mathord{.}31\mathord{.}61.
\] \Xleaf{en}{orig}{569}{VI 14}\ArithmeticHead{14}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}\setcounter{footnote}{0}\nobreak{}We find a fully worked exercise of this kind in \textsc{Leiste}, p.~50. It concerns $\sqrt{17}=4+\frac{1}{8}\MDown{-.4ex}{+\frac{1}{8}}\MDown{-.8ex}{+\ldots\ \text{to infinity}}$. Notice again the practical layout.
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{ccccccccc}
\scriptstyle1&\scriptstyle2&\scriptstyle3&\scriptstyle4&\scriptstyle5&\scriptstyle6&\scriptstyle7&\scriptstyle8&\scriptstyle9\\
\frac{4}{1}&\frac{33}{8}&\frac{268}{65}&\frac{2177}{528}&\frac{17684}{4289}&\frac{143649}{34840}&\frac{1166876}{283009}&\frac{9478657}{2298912}&\frac{}{65\mathord{.}287297}\\
&&&&\text{pr.}&&\text{pr.}&&
\end{array}
\]
\endgroup
\[
\frac{9478657}{2298912}=\frac{5}{7}+\frac{2}{3}+\frac{4}{11}+\frac{1}{32}+\frac{730}{311}
\]
\begingroup\small
\[
\begin{array}{r@{\;}l}
\frac{730}{311}={}&2{,}347266881028938906752411575562\\[5pt]
\frac{1}{32}={}&\phantom{0{,}0}3125\\[5pt]
\text{The rest}={}&1{,}744588744588744588744588744588\\\hline
&4{,}12310562561768349549
\end{array}\text{\GPmarkat{en-417}{\textsuperscript{1)}}}.
\]
\endgroup
\setcounter{footnote}{1}
\begingroup\GPplainnote{en-417}\footnotetext{He first adds $\frac{2}{3}+\frac{4}{11}=1+\frac{1}{33}=1{,}030303$, and then adds this result to $\frac{5}{7}=0{,}714285714285$ in the decimal table.}\endgroup
\par\noindent\hspace*{\parindent}We can see that he had already tested the 5th convergent to see whether it was usable, but the denominator turned out to be prime (pr.). So did the denominator of the 7th convergent. The 6th was usable, to be sure, since its denominator is $40\mathord{.}13\mathord{.}67$; but he probably set it aside for the time being. An approximation to a square root seems unusable if the denominator cannot be factored into primes less than 1000, since in that case the decimal table cannot be used. But if the numerator can be factored in this way, one can calculate
\[
\frac{1}{N}\approx\frac{1}{\sqrt{17}}=\frac{1}{17}\sqrt{17}
\]
\noindent 
and then multiply by 17, or more generally by the radicand. We occasionally find \textsc{Gauss} trying to factor the numerator in this way.

\textsc{Gauss} now goes beyond this stage by trying to \textls[100]{increase the accuracy}. On a sheet in box 44 of the posthumous papers we find the following example:
\[
\begin{aligned}
\sqrt{2}&=\frac{275807^2+2\mathord{.}195025^2}{2\mathord{.}195025\mathord{.}275807}=\frac{152139002499}{107578520350}\quad\text{as nearly as possible}\\
&=\frac{7}{50}+\frac{1}{7}+\frac{2}{29}+\frac{37}{41}+\frac{134}{269}+\frac{636}{961}-1.
\end{aligned}
\] \Xleaf{en}{orig}{570}{VI 15}\ArithmeticHead{15}{R}{III. PRACTICE OF THE DIVISION METHOD ON CONTINUED FRACTIONS.}\nobreak{}His reasoning was probably as follows: for
\[
\sqrt{2}=1+\frac{1}{2}\MDown{-.4ex}{+\frac{1}{2}}\MDown{-.8ex}{+\ldots\ \text{in inf.}}
\]
\noindent 
the 14th convergent is $\frac{275807}{195025}$. Now let $\frac{u}{v}$ be an approximation to $\sqrt{n}$, with $\frac{u}{v}>\sqrt{n}$; then $\frac{u}{v\sqrt{n}}>1$ and $\frac{v\sqrt{n}}{u}<1$. The following equation then holds with a much smaller error:
\[
\frac{u}{v\sqrt{n}}+\frac{v\sqrt{n}}{u}=2,
\]
\noindent 
from which it follows that
\[
\frac{u}{v}+\frac{nv}{u}=2\sqrt{n},
\]
\noindent 
and hence
\[
\frac{u^2+nv^2}{2uv}=\sqrt{n}.
\]
\par\noindent\hspace*{\parindent}
It is even more likely, though, that he reasoned as follows, which gives a better idea of the accuracy attained:
\[
\begin{aligned}
&\sqrt{n}\approx\frac{u}{v};\quad v^2\mathord{.}n=u^2\pm\varepsilon\\
&\hspace{3em}n=\frac{u^2\pm\varepsilon}{v^2}=\frac{u^2}{v^2}\left(1\pm\frac{\varepsilon}{u^2}\right)\\
&\hspace{2em}\sqrt{n}=\frac{u}{v}\left(1\pm\frac{\varepsilon}{u^2}\right)^{\frac12}=\frac{u}{v}\left(1\pm\frac{\varepsilon}{2u^2}+\ldots\right)=\frac{u}{v}\pm\frac{\varepsilon}{2uv}\\
&\hspace{2em}\sqrt{n}=\frac{2u^2\pm\varepsilon}{2uv},
\end{aligned}
\]
\noindent 
and since $u^2\pm\varepsilon=v^2\mathord{.}n$,
\[
\sqrt{n}=\frac{u^2+nv^2}{2uv}.
\]
\par\noindent\hspace*{\parindent}
At the next stage \textsc{Gauss} already shows a skill in calculation that is hard to keep up with. The continued fraction expansion gives him the following for $\sqrt{15}$:
\begingroup\small
\[
\begin{aligned}
\text{1)}\quad\sqrt{15}\ \text{as nearly as possible}&=\frac{457470751}{118118440}=4+\frac{3}{8}+\frac{2}{5}-\frac{2}{11}-\frac{9}{19}-\frac{20}{71}+\frac{7}{199}\\[4pt]
\text{2)}\quad\sqrt{15}\ \text{as nearly as possible}&=\frac{28355806081}{7321437648}=5+\frac{5}{16}-\frac{1}{7}+\frac{1}{9}-\frac{9}{23}-\frac{11}{31}-\frac{21}{61}-\frac{53}{167}.
\end{aligned}
\]
\endgroup
\noindent 
Now he writes down the result and the interpolations:
\begingroup\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{r@{\;}r@{\;}l}
\text{for 1)}&3{,}872983\,346207\,416894\,432401\,917939\,315825\,708500\,721817\,8635&\text{etc.}\\
&-\quad9\,253136\,518156\,916248\,036269\,795441\,7885&\text{etc.}\\
&416885\,179265\,399782\,399577\,672230\,926376\,0750&\text{etc.}\\
&+\qquad33\,160690\,778915\,5160&\text{etc.}\\[-2pt]
&\overline{399610\,832921\,705291\,5910}.&
\end{array}
\]
\endgroup
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{571}{VI 16}\ArithmeticHead{16}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\begingroup
\small\setlength{\arraycolsep}{2pt}
\[
\begin{array}{r@{\;}r@{\;}l}
\text{for 2)}&3{,}872983\,346207\,416885\,181673\,816530\,193032\,929862\,629624\,3505&\text{etc.}\\
&-\quad2408\,416747\,793422\,096943\,170845\,6075&\text{etc.}\\
&179265\,399782\,399610\,832919\,458778\,7430&\text{etc.}\\
&+\qquad2\,246512\,8480&\text{etc.}\\[-2pt]
&\overline{832921\,705291\,5910}&\text{etc.}
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}
We can see what happens: the first approximation gives $\sqrt{15}$ to 16 decimal places; the second to 19; and the two successive interpolations to more than 50 places! No hint of the method was to be found anywhere, so let us try to retrace the path \textsc{Gauss} may have taken.

If we call the value that \textsc{Gauss} gives under 1), found from the continued fraction expansion
\[
\sqrt{15}=4-\frac{1}{8}\MDown{-.4ex}{-\frac{1}{8}}\MDown{-.8ex}{-\ \text{in inf.}},
\]
\noindent 
$\frac{Z}{N}$, then by that expansion we have the equation
\[
15N^2=Z^2-1,
\]
\noindent 
and so
\[
\begin{aligned}
15&=\frac{Z^2-1}{N^2}=\frac{Z^2}{N^2}\left(1-\frac{1}{Z^2}\right);\\
\sqrt{15}&=\frac{Z}{N}\left(1-\frac{1}{Z^2}\right)^{\frac12}.
\end{aligned}
\]
\noindent 
If we keep only the first three terms of the binomial series, we get the equation
\[
\sqrt{15}=\frac{Z}{N}\left(1-\frac{1}{2}\mathord{.}\frac{1}{Z^2}-\frac{1}{8}\mathord{.}\frac{1}{Z^4}\right).
\]
\par\noindent\hspace*{\parindent}
This expansion was naturally not ``neat'' enough for \textsc{Gauss}. For there was no avoiding division by $Z^2$, here $457470751^2$, and we can see that he had already got around dividing by $N$, that is, by 118118440, by splitting $\frac{Z}{N}$ into partial fractions that he could easily write out to as many places as he liked with the help of his table of prime reciprocals. For that purpose he had factored 118118440 into primes; now he would have to factor 457470751 in the same way. First, that would be cumbersome, and second, there was no telling whether it would work.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{572}{VI 17}\ArithmeticHead{17}{R}{III. PRACTICE OF THE DIVISION PROCEDURE ON CONTINUED FRACTIONS.}
\noindent\hspace*{\parindent}Division by $Z^2-1$, on the other hand, looks promising, since by our first formula this number equals $15N^2$, and $N$ has already been factored. So instead of division by $457470751^2$, we choose division by
\[
457470751^2-1=15\mathord{.}(8\mathord{.}5\mathord{.}11\mathord{.}19\mathord{.}71\mathord{.}199)^2.
\]
\noindent 
\par\noindent\hspace*{\parindent}Now
\[
\begin{gathered}
\frac{1}{Z^2-1}=\frac{\frac{1}{Z^2}}{1-\frac{1}{Z^2}}=\frac{1}{Z^2}\left(1+\frac{1}{Z^2}+\frac{1}{Z^4}+\ldots\right);\quad\text{hence}\quad\frac{1}{Z^2}=\frac{1}{Z^2-1}-\frac{1}{Z^4}-\ldots\\[6pt]
\begin{aligned}
\sqrt{15}&=\frac{Z}{N}-\frac{1}{2}\mathord{.}\frac{Z}{N}\left(\frac{1}{Z^2}+\frac{1}{4}\mathord{.}\frac{1}{Z^4}\right)=\frac{Z}{N}-\frac{1}{2}\mathord{.}\frac{Z}{N}\mathord{.}\frac{1}{Z^2}\left(1+\frac{1}{4}\mathord{.}\frac{1}{Z^2}\right)\\
&=\frac{Z}{N}-\frac{1}{2}\mathord{.}\frac{Z}{N}\mathord{.}\frac{1}{Z^2-1}\left(1-\frac{3}{4}\mathord{.}\frac{1}{Z^2}\right).
\end{aligned}
\end{gathered}
\]
\noindent 
Inside the parentheses we replace $\frac{1}{Z^2}$ by $\frac{1}{Z^2-1}$ without affecting the degree of accuracy fixed above. This gives
\[
\sqrt{15}=\frac{Z}{N}-\left(\frac{Z}{N}\right)\mathord{.}\frac{1}{2}\mathord{.}\frac{1}{Z^2-1}+\left(\frac{Z}{N}\mathord{.}\frac{1}{2}\mathord{.}\frac{1}{Z^2-1}\right)\mathord{.}\frac{3}{4}\mathord{.}\frac{1}{Z^2-1}.
\]
\par\noindent\hspace*{\parindent}
The parentheses are meant to show that a quantity already calculated is used to carry the calculation further: first the approximation $\frac{Z}{N}$, then the first interpolation term.
\par\noindent\hspace*{\parindent}After this theoretical discussion, let us work through the whole calculation.
\begingroup\small\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\[
\begin{array}{r@{\;}l}
\frac{Z}{N}={}&3{,}872983\,346207\,416894\,432401\,917939\,315825\,708500\,721817\,8635\\
{}[:\;40]&0{,}096824\,583655\,185422\,360810\,047948\,482895\,642712\,518045\,4465\\
{}[:\;40]&0{,}002420\,614591\,379635\,559020\,251198\,712072\,391067\,812951\,1361\\
{}[:\;11]&0{,}000220\,055871\,943603\,232638\,204654\,428370\,217369\,801177\,3760\\
{}[:\;11]&0{,}000020\,005079\,267600\,293876\,200423\,129851\,837942\,709197\,9432\\
{}[:\;19]&0{,}000001\,052898\,908821\,068098\,747390\,691044\,833575\,932063\,0496\\
{}[:\;19]&0{,}000000\,055415\,732043\,214110\,460388\,983739\,201767\,154319\,1078\\
{}[:\;71]&0{,}000000\,000780\,503268\,214283\,245920\,971601\,960588\,269779\,1423\\
{}[:\;71]&0{,}000000\,000010\,993003\,777665\,961210\,154529\,605078\,708025\,0583\\
{}[:\;199]&0{,}000000\,000000\,055241\,225013\,396790\,000776\,530678\,787477\,5128\\
{}[:\;199]&0{,}000000\,000000\,000277\,594095\,544707\,487441\,088093\,863253\,6558\\
{}[:\;30]&0{,}000000\,000000\,000009\,253136\,518156\,916248\,036269\,795441\,7885.
\end{array}
\]
\endgroup
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{573}{VI 18}\ArithmeticHead{18}{L}{PHILIPP MAENNCHEN, GAUSS AS A CALCULATOR.}
\noindent\hspace*{\parindent} This gives us the first interpolation value
\[
J_1=\frac{Z}{N}\mathord{.}\frac{1}{2}\mathord{.}\frac{1}{Z^2-1}=\frac{Z}{N}\mathord{.}\frac{1}{2}\mathord{.}\frac{1}{15}\mathord{.}\frac{1}{(8\mathord{.}5\mathord{.}11\mathord{.}19\mathord{.}71\mathord{.}199)^2}.
\]
\noindent 
We get the second by multiplying the first by $\frac{3}{4}\mathord{.}\frac{1}{15}\mathord{.}\frac{1}{(8\mathord{.}5\mathord{.}11\mathord{.}19\mathord{.}71\mathord{.}199)^2}$. Let us do this calculation too and, as \textsc{Gauss} often used to do, pay no attention to the leading zeros.
\begingroup\small\setlength{\arraycolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\[
\begin{array}{r@{\;}l}
J_1={}&.\quad.\quad.\quad9253136\,518156\,916248\,036269\,795441\,7885\\
{}[:\;40]&.\quad.\quad.\quad231328\,412953\,922906\,200906\,744886\,0447\\
{}[:\;40]&.\quad.\quad.\quad.\quad5783\,210323\,848072\,655022\,668622\,1511\\
{}[:\;11]&.\quad.\quad.\quad.\quad.\quad525\,746393\,077097\,514092\,969874\,7410\\
{}[:\;11]&.\quad.\quad.\quad.\quad.\quad47\,795126\,643372\,501281\,179079\,5219\\
{}[:\;19]&.\quad.\quad.\quad.\quad.\quad2\,515532\,981230\,131646\,377847\,3432\\
{}[:\;19]&.\quad.\quad.\quad.\quad.\quad.\quad132396\,472696\,322718\,440939\,3338\\
{}[:\;71]&.\quad.\quad.\quad.\quad.\quad.\quad.\quad1864\,739052\,060883\,358323\,0892\\
{}[:\;71]&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad26\,263930\,310716\,667018\,6350\\
{}[:\;199]&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad131979\,549300\,083753\,8624\\
{}[:\;199]&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad663\,213815\,578310\,3209\\
{}[:\;20]&.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad.\quad33\,160690\,778915\,5160.
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}
We now have the second interpolation value $J_2$, which agrees exactly with the one \textsc{Gauss} calculated. Anyone who wants a particularly clear picture of the skill, assurance, and perseverance of the 16- to 17-year-old \textsc{Gauss} should work through the whole example for themselves. A few more remarks on how the calculation is carried out are in order.

Here again, as in other examples discussed in this paper, the calculation is laid out so that the number of places can be increased at will without repeating any calculations already done. For there is surely no need to explain in detail how one finds the remainder corresponding to any given place of a quotient by using the places before and after it. The young \textsc{Gauss} certainly had this method at his command, and it \Xleaf{en}{orig}{574}{VI 19}\ArithmeticHead{19}{R}{III. PRACTICE OF THE DIVISION PROCEDURE ON CONTINUED FRACTIONS.}\setcounter{footnote}{0}\nobreak{}no doubt stood him in good stead, among other things, when he used his decimal table.\begingroup\GPbothways{en-418}\footnote{Werke II, pp.~411~ff.}\endgroup{} \textsc{Gauss} most likely ``kept in mind'' the remainders from dividing by 40, 11, 19, 71, 199, though it is possible that now and then, to give himself a rest, he jotted down one remainder or another on a small slate. Now the primes that turn up in our example are, admittedly, quite well suited to this. There is no need to show it for 11 and 19; multiples of 71 are easy to form, and $199=200-1$ lets one work out the remainders easily in one's head. The working, then, is ``neat'' in \textsc{Gauss}'s sense, though it takes a \textsc{Gauss}'s delight in calculation to go to 52 decimal places.

For the approximation that \textsc{Gauss} gives under 2),
\[
\frac{Z'}{N'}=\frac{28355806081}{7321437648}=5+\frac{5}{16}-\frac{1}{7}+\frac{1}{9}-\frac{9}{23}-\frac{11}{31}-\frac{21}{61}-\frac{53}{167},
\]
\noindent 
the same relations hold among $Z'$, $N'$, $J'_1$, and $J'_2$ as among $Z$, $N$, $J_1$, and $J_2$. The working looks less agreeable, since division by 23 is daunting, and division by 167 still more so.

But we can be sure that \textsc{Gauss} found a way around this nuisance too. For example, one can use the relations
\[
3\mathord{.}23=70-1
\]
\noindent 
and
\[
3\mathord{.}167=500+1
\]
\noindent 
to make the divisions much easier. To be sure, there is no telling whether \textsc{Gauss} used these very relations or hunted out others; at any rate, using the two just mentioned again reduces the difficulties of the calculation to modest proportions.

Why did \textsc{Gauss} solve the problem twice? Was it the pleasure of calculating, was it to improve his skill by practice, was one calculation a check on the other, did he want to find out the degree of accuracy by calculation? At the time, all these reasons probably still played a part. And there may have been another reason as well. Of the two values $\frac{Z}{N}$ and $\frac{Z'}{N'}$, the second is the more accurate, being a later convergent in the continued fraction expansion, and the question 
\Xleaf{en}{orig}{575}{VI 20}\ArithmeticHead{20}{L}{PHILIPP MAENNCHEN, GAUSS AS A CALCULATOR.}\nobreak{}naturally arises how the two approximations might be used to get as close as possible to the true value. In a more general form this question, as we know, occupied him intensely and found its resolution in the famous method of least squares.
\endgroup
\begingroup
\ArithmeticHead{20}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s5}IV.\\[3pt]{\large\textls[100]{Calculations with Logarithms.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}We return now to the first stage to look a little more closely at how \textsc{Gauss} calculated logarithms. It has already been mentioned that \textsc{Wolfram} calculated the natural logarithms in \textsc{Schulze}'s tables to 48 places, for all numbers up to 2200 and for the primes and a few selected composite numbers up to 10009. When \textsc{Gauss} got hold of this fine table of logarithms, he seems to have tried to extend it still further. One calculation was largely worked out, and we shall discuss it here. It concerns $\ln10037$. We find (\textsc{Leiste}, pp.~110 and 109):
\[
\begin{gathered}
10037\mathord{.}97\mathord{.}691+1=672750000=225\mathord{.}10000\mathord{.}299,\\
\ln10037=\ln10000+\ln225+\ln299-\ln97-\ln691\\
-\frac{1}{a}=\frac{1}{1000000}\left(\frac{2}{9}+\frac{9}{13}+\frac{2}{23}-1\right)\text{\GPmarkat{en-419}{\textsuperscript{1)}}}.
\end{gathered}
\]
\setcounter{footnote}{1}
\begingroup\GPplainnote{en-419}\footnotetext{\textsc{Gauss} entered the result in his copy of \textsc{Lambert}'s table of logarithms, at the bottom of p.~258.}\endgroup This example is particularly instructive. \textsc{Gauss} means to calculate $\ln10037$ as ``neatly'' as possible—he is fond of the expression—and so looks for a factor that will give a product as close as possible to a number ending in several zeros. No doubt the first thought that flashes through his mind is $37\mathord{.}27=999$; so the factor must end in 027. Now let it have $a$ thousands. Then the product has $7a$ thousands; the thousands digit is to be 9 again, hence $a=7$. The factor we want must therefore end in 7027. He chooses 67027, for that is $(700-9)(100-3)=691\mathord{.}97$. Now luck is especially kind to him, as he comes close to 672750000, that is, $\frac14\mathord{\cdot}2691000000$. Hence, for the correction:
\[
-\frac{1}{a}=\frac{1}{1000000}\mathord{\cdot}\frac{4}{2692}=\frac{1}{1000000}\mathord{\cdot}\frac{4}{9\mathord{.}13\mathord{.}23}=\frac{1}{1000000}\left(\frac{2}{9}+\frac{9}{13}+\frac{2}{23}-1\right).
\] \Xleaf{en}{orig}{576}{VI 21}\ArithmeticHead{21}{R}{IV. CALCULATIONS WITH LOGARITHMS.}\nobreak{}It is clear that all he wanted from this calculation was to get the hang of a new procedure; only a thoroughly impractical calculator could miss the fact that $10000\left(1+\frac{37}{10000}\right)$ leads to the result much more easily and quickly. He wanted to be ready for the case in which a number whose logarithm he wanted to find was not close to another number that could be factored into primes less than 1000. Since no other example turned up in the posthumous papers, let us make up one ourselves so that we can add a few explanations.

We choose the number 13553, which occurs in an example of \textsc{Gauss}'s to be discussed below. The reasoning is the same as before, except that this time we write the calculation out:
\[
\begin{array}{r}
13553\\
783\\\hline
40659\\
108424\phantom{0}\\
94871\phantom{00}\\\hline
10611999.
\end{array}
\]
\par\noindent\hspace*{\parindent}
First we see that the multiplier must end in 3. To the 5 tens of $13553\mathord{.}3$ we must add another 4 tens, so the multiplier we want must have 8 tens. $13553\mathord{.}83$ has $6+2=8$ hundreds; one more hundred must be added, so the multiplier must have 7 hundreds. Here we stop, for 783 is $3\mathord{.}3\mathord{.}3\mathord{.}29$ and
\[
10611999=1000\mathord{.}4\mathord{.}7\mathord{.}379-1.
\]
\noindent 
Thus
\begingroup\small
\[
\begin{aligned}
\ln13553&=\ln1000+\ln4+\ln7+\ln379-3\ln3-\ln29-\frac{1}{1000\mathord{.}4\mathord{.}7\mathord{.}379}-\ldots\\
&=\ln1000+\ln4+\ln7+\ln379-3\ln3-\ln29-\left(\frac{173}{379}-\frac{683}{4000}-\frac{2}{7}\right).
\end{aligned}
\]
\endgroup
\par\noindent\hspace*{\parindent}
The point is to stop at a suitable place, so that both the multiplier and the result increased by 1 can be factored into primes that are not too large. If that does not work, one tries in the same way to reach a number ending in $\ldots\,0001$. No doubt these calculations have a certain charm, since the constant occasion \Xleaf{en}{orig}{577}{VI 22}\ArithmeticHead{22}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}\setcounter{footnote}{0}\nobreak{}to test the multiplier and the result for factorability keeps the work from becoming dreary and mechanical.\begingroup\GPbothways{en-420}\footnote{A longer example appears in \textsc{Leiste}, p.~79:
\[
\begin{array}{r@{\;}l@{\qquad}l}
&\multicolumn{2}{l}{1585682973\mathord{.}10037=15915500000001}\\
81)&19576333&\\
49)&399517&31831=139\mathord{.}229.\\
17)&23501&\\
71)&331.&
\end{array}
\]
\noindent 
This is probably, as in the example explained on pages 20 and 21, an attempt to calculate the logarithm of 10037 more accurately. The suitable factor yielded the factorization $81\mathord{.}49\mathord{.}17\mathord{.}71\mathord{.}331$. The product is greater by 1 than $5\mathord{.}31831\mathord{.}10^8$. This is followed by the decomposition of $\frac{2}{31831}$ explained on pp.~9 and 10.}\endgroup

The number 13553 in the example we have just worked through occurs in the following example of \textsc{Gauss}'s\begingroup\GPbothways{en-421}\footnote{Slip of paper in section E, box 44.}\endgroup:
\par\noindent\hspace*{\parindent}Find the hyperbolic logarithm of
\[
\tfrac12+\tfrac12\sqrt{2}=1{,}207106781186547\ .\,.\,.\,.
\]
\noindent 
Now \textsc{Gauss} probably began by trying to factor the number made up of the first 6 digits of this number $A$. Since the result was not satisfactory, he tried the same thing with the reciprocal, which he wrote down straight away:
\[
\frac{1}{A}=0{,}82842712474619\text{\GPmarkat{en-422}{\textsuperscript{3)}}}.
\]
\setcounter{footnote}{3}
\begingroup\GPplainnote{en-422}\footnotetext{For we have
\[
\frac{1}{A}=\frac{1}{\frac12+\frac12\sqrt{2}}=2\sqrt{2}-2=4A-4.
\]}\endgroup
\[
6627417\quad\text{[Mult. by 8]}
\]
\[
\left.\begin{aligned}
2209139&=3\mathord{.}1209^2+115\mathord{.}17^2\\
&=3\mathord{.}\phantom{1}401^2+115\mathord{.}185^2
\end{aligned}\right\}
\begin{array}{l}\text{[gives twice the}\\\text{number standing on the left].}\end{array}
\]
\[
\begin{array}{r@{\quad}l}
1209\phantom{00}&\\
9672\phantom{0}&[1209\mathord{.}185]\\
6045&\\\cline{1-1}
223665&\\
6817&[401\mathord{.}17]\\\cline{1-1}
216848&\text{[Div. by 16]}\\
13553&
\end{array}
\]
\[
[2209139]=163\mathord{.}13553.
\]
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{578}{VI 23}\ArithmeticHead{23}{R}{IV. CALCULATIONS WITH LOGARITHMS.}
\setcounter{footnote}{0}
\noindent\hspace*{\parindent} The calculation breaks off here, and the example we worked through earlier might have been its continuation. Even then, of course, we have only a rough approximation, and we still have to discuss the further interpolation. For this purpose, though, we choose an example that \textsc{Gauss} worked out on a slip in the posthumous papers.\begingroup\GPbothways{en-423}\footnote{Section E d, box 44.}\endgroup{} This time, admittedly, it is the inverse problem: to find the number corresponding to a logarithm given to many places.
\[
\begin{aligned}
&\sqrt[4]{2}\ \text{in passing}\ 1{,}189207115\\
&\phantom{\sqrt[4]{2}}118920711=3\mathord{.}7\mathord{.}13\mathord{.}435607\\
&\phantom{\sqrt[4]{2}1189}435607=7+660^2\\
&\phantom{\sqrt[4]{2}1189435607}=7\mathord{.}249^2+40^2\\
&\phantom{\sqrt[4]{2}1189435607}=53\mathord{.}8219.
\end{aligned}
\]
\par\noindent\hspace*{\parindent}
He has now split the number into factors whose logarithms appear in \textsc{Wolfram}'s table. Next comes the interpolation between this logarithm and $\frac14\mathord{\cdot}\ln2$, and with that as a basis the calculation of $\sqrt[4]{2}$ itself. Notice how exceptionally skillfully he uses the Italian practice.
\begingroup\footnotesize\GaussNewcommand{\arraystretch}{1.4}
\begin{center}
\begin{tabular}{@{}r@{\quad}p{.37\linewidth}@{}}
$\log8219=9{,}0142038261485000124342426$&\\
$\log159=5{,}0689042022202315255397144$&\\
$\log91=4{,}5108595065168500411588402$&\\
$\text{Compl. }9\log10=1{,}5793192560476345278560684$&[i.e. $\log10-9\log\log10=-8\log10$]\\\cline{1-1}
$0{,}1732867909332161069888656$&$[\log A]$\\
$0{,}1732867951399863273543080$&[i.e. $\frac14\log2=\log(A+\varepsilon)$]\\\cline{1-1}
$42067702203654424$&$[=\delta,$ i.e. $\log(A+\varepsilon)-\log A=\frac{\varepsilon}{A}-\frac12\frac{\varepsilon^2}{A^2}]$\\
$88484582$&$[=\frac{\delta^2}{2},$ the last digit too large by 3 units]\\\cline{1-1}
$42067702292139006$&[i.e. $\delta+\frac{\delta^2}{2}=\frac{\varepsilon}{A}]$\\
$4206770229213900_{6}$&\\\cline{1-1}
$46274472521352906_{6}$&$[=\frac{\varepsilon}{A}\mathord{\cdot}1{,}1]$\\
$3701957801708232_{5}$&$[=\frac{\varepsilon}{A}\mathord{\cdot}1{,}1\mathord{\cdot}0{,}08]$\\
$50481242750566_{8}$&$[=\frac{\varepsilon}{A}\mathord{\cdot}0{,}0012]$\\\cline{1-1}
$50026911565811705_{9}$&$[=\frac{\varepsilon}{A}\mathord{\cdot}1{,}1892]$
\end{tabular}
\end{center}
\endgroup
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{579}{VI 24}\ArithmeticHead{24}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\setcounter{footnote}{0}
\begingroup
\small
\[
\begin{array}{r@{\quad}l}
294473916044_{9}&[=\frac{\varepsilon}{A}\mathord{\cdot}0{,}000007]\\
4627447252_{1}&[=\frac{\varepsilon}{A}\mathord{\cdot}0{,}00000011]\\\cline{1-1}
\sqrt[4]{2}=1{,}18920711500272106671\,(75002_{9})&[=A+\frac{\varepsilon}{A}\mathord{\cdot}A]\\
74999705685.&
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}
The addition is correct; yet \textsc{Gauss} crossed out the last 6 places (put in parentheses here) and supplied a correction that goes 5 places further. We shall discuss this peculiarity later. Multiplications as skillfully carried out as this one by 1,18920711, using the Italian practice, occur elsewhere too in \textsc{Gauss}'s posthumous papers; some particularly brilliant examples are printed in the \textit{Sammlung von Rechnungen}\begingroup\GPbothways{en-424}\footnote{Werke III, pp.~426~ff.}\endgroup. The first example treated loc. cit. also bears a certain resemblance to the one just shown, only it is on a considerably grander scale both in its arrangement and in the goal it sets, and goes 25 decimal places beyond the one we have given. To be sure, more than 10 years also passed between his working on the two problems.
\endgroup
\begingroup
\ArithmeticHead{24}{L}{PHILIPP MAENNCHEN, GAUSS AS A CALCULATOR.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s6}V.\\[3pt]{\large\textls[100]{Computation of reciprocal values.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In the last example it was the number itself—or rather a 6-digit piece of it—that lent itself to factorization; in the preceding example \textsc{Gauss} had to take the reciprocal, which in that case was of course easy to find. Would he have done the same if it had not been? Well, we find examples where he calculated reciprocals even in less favorable circumstances. Here too he had acquired considerable skill, and once again it was empirical work that made such practice necessary. Once a constant of real or supposed importance had been found, its square, its square root, its logarithm, its reciprocal, or something of the kind might have some recognizable \Xleaf{en}{orig}{580}{VI 25}\ArithmeticHead{25}{R}{V. COMPUTATION OF RECIPROCAL VALUES.}\nobreak{}connection with other constants already found. That could lead to new theorems and investigations.

For \textsc{Gauss} there was also one quite particular reason. Among other things, his studies of the arithmetic-geometric mean led him to try to find the mean by a series expansion. He did succeed in expressing $M(1+x,\;1-x)$ as a power series in $x$, but the coefficients of $x$ in this expansion followed no readily recognizable pattern. Only when he thought of expanding the reciprocal instead, that is, $\frac{1}{M(1+x,\;1-x)}$, in a series did he arrive at the beautiful result:
\[
\frac{1}{M(1+x,\;1-x)}=1+\frac14x^2+\frac9{64}x^4+\frac{25}{256}x^6+\frac{1225}{16384}x^8+\cdots.
\]
\noindent 
The coefficients of the successive terms are now the squares of $\frac12$, $\frac12\mathord{\cdot}\frac34$, $\frac12\mathord{\cdot}\frac34\mathord{\cdot}\frac56$, $\frac12\mathord{\cdot}\frac34\mathord{\cdot}\frac56\mathord{\cdot}\frac78$, etc.\begingroup\GPbothways{en-425}\footnote{Werke III, pp.~366~ff.}\endgroup

Here again he first inferred the rule for forming the coefficients by induction; but he does not stop there, and at once gives a rigorous proof that it holds. At the same time, he also practices calculating arithmetic-geometric means numerically by his new method, and to compare them with the corresponding value found by the method he had used up to then, he has to find the reciprocal of one of the two results.

On a sheet in the posthumous papers\begingroup\GPbothways{en-426}\footnote{In box 50, Elliptic Functions, Fi, No. 5.}\endgroup{} we find a fully worked example:
\[
\begin{array}{rr}
\multicolumn{2}{c}{M\sqrt{0{,}96}\text{\GPmarkat{en-427}{\textsuperscript{3)}}}}\\[3pt]
1{,}00000\,00000&0{,}00000\,00000\\
0{,}97979\,58971&9{,}99113\,56165\\
0{,}98984\,64001&9{,}99559\,04242\rlap{\text{\GPmarkat{en-428}{\textsuperscript{4)}}}}\\
0{,}98989\,79485&9{,}99556\,78082\\
0{,}98987\,21743&9{,}99557\,91162.
\end{array}
\]
\setcounter{footnote}{3}
\begingroup\GPplainnote{en-427}\footnotetext{$M\sqrt{0{,}96}$ means $M(1,\;\sqrt{0{,}96})$, which comes from $M(1+\frac15,\;1-\frac15)$; here, then, the variable $x$ has the value $\frac15$.}\endgroup
\setcounter{footnote}{4}\begingroup\GPplainnote{en-428}\footnotetext{In the manuscript \textsc{Gauss} had interchanged the logarithms of the second and third numbers and indicated this with a sign.}\endgroup
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{581}{VI 26}\ArithmeticHead{26}{L}{PHILIPP MAENNCHEN, GAUSS AS A CALCULATOR.}
\noindent\hspace*{\parindent}The latter calculation is confirmed with the aid of the series
\[
M\cos\varphi=\frac{1}{1+\frac14xx+\frac{1\mathord{.}9}{4\mathord{.}16}\mathord{\cdot}x^4+\text{etc.}}
\]
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{rl}
1{,}00000\,00000\mathord{.}00&\\
0{,}01000\,00000\mathord{.}00&\\
\mathord{.}\;\mathord{.}\;\mathord{.}\;22\,50000\mathord{.}00&\\
\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;62500\mathord{.}00&\\
\mathord{.}\;\mathord{.}\;1914\mathord{.}06&\\
\mathord{.}\;\mathord{.}\;\mathord{.}\;62\mathord{.}02&\\
\mathord{.}\;\mathord{.}\;\mathord{.}\;\mathord{.}\;2\mathord{.}08&\\
\mathord{.}7&\\\cline{1-1}
1{,}01023\,14478\mathord{.}23&\times0{,}99\\
1010\,23144\;78&\\\cline{1-1}
1{,}00012\,91333\;45&\times0{,}9999\\
10\,00129\;13&\\\cline{1-1}
1{,}00002\,91204\;32&\text{Rec.}\\[3pt]
0{,}99997\,08804\;16&\left[\frac{1}{1+\varepsilon}=1-\varepsilon+\varepsilon^2-+\cdots\right]\\[3pt]
9\,99970\;88&[\times\,0{,}99\ \text{as above}]\\\cline{1-1}
0{,}99987\,08833\;28&[\times\,0{,}9999\ \text{as above}]\\
999\,87088\;33&\\\cline{1-1}
0{,}98987\,21744\mathord{.}95.&
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}
This is the reciprocal we were looking for; it agrees to 9 places with the value found by the first method. As we can see, he begins by using suitable multipliers, again making skillful use of the Italian practice, to get a number greater than 1 by only a very small amount $\varepsilon$. Its reciprocal is then very nearly $1-\varepsilon+\varepsilon^2$, and the remaining terms of the infinite series can be neglected. He now applies the same multipliers to the resulting number $1-\varepsilon+\varepsilon^2$ as to the original number, and so gets the reciprocal he wants.

Another calculation of this kind, requiring more effort this time but without so much as a word of explanation, appears on a slip in the \Xleaf{en}{orig}{582}{VI 27}\ArithmeticHead{27}{R}{VI. GAUSS’S METHODS OF FINDING THE FACTORS OF LARGE NUMBERS.}\setcounter{footnote}{0}\nobreak{}posthumous papers.\begingroup\GPbothways{en-429}\footnote{Arithmetic a 5, box 40.}\endgroup{} The remarks on the preceding example make this calculation, which was left unfinished, easier to follow.
\begingroup\footnotesize\setlength{\arraycolsep}{2pt}
\[
\begin{array}{rl}
603[{,}]5533905\,9327376220\,042218105&[=x]\\
1207\;1067811\,8654752440\,084436211&[=2x]\\
18\;1066017\,1779821286\,601266543&[=0{,}03x]\\
1189\;0001794\,6874931153\,483169668&[=1{,}97x=2x-0{,}03x]\\
41\;0000061\,8857756246\,671833436\;83&[:29]\\
1{,}\;0000001\,5094091615\,772483742\;3617&[:41]\\
1\,5000002264\,113742365\,8725&[\times15\mathord{.}10^{-8}]\\\cline{1-1}
1{,}\;0000000\,0094089351\,658741376\;4892.&
\end{array}
\]
\endgroup
\noindent 
Dwelling on the interesting lines of thought behind this calculation would take us too far into particulars, so, referring once more to the preceding example, we can leave them to the reader.\begingroup\GPbothways{en-430}\footnote{We shall come back to $29\mathord{.}41=1189$ later. Notice that \textsc{Gauss} divides by 29 and 41 here without writing down any remainders.}\endgroup{} \textsc{Gauss} broke off here, probably because he went wrong in multiplying by $15\mathord{.}10^{-8}$ (the manuscript has $150000225141137423658\ldots$ instead of $1500000226\ldots$). He seems to have caught the error by some check or other, and so did not go on to find the reciprocal.
\par
\Needspace{3\baselineskip}\endgroup
\begingroup
\ArithmeticHead{27}{R}{VI. GAUSS’S METHODS OF FINDING THE FACTORS OF LARGE NUMBERS.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s7}VI.\\[3pt]{\large\textls[80]{\textsc{Gauss}’s Methods of Finding the Factors of Large Numbers.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In most of the examples discussed so far, the calculation begins with a factorization. This brings us to one of the most remarkable parts of \textsc{Gauss}'s work as a calculator, the point at which number theory and numerical calculation perhaps fit together most perfectly. The main results in this area are set out in the \textit{Disquisitiones arithmeticae} and have long been familiar to all number theorists. We can therefore confine ourselves, without going into general developments, to the particular shortcuts he used from case to case. 
\Xleaf{en}{orig}{583}{VI 28}\ArithmeticHead{28}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\noindent\hspace*{\parindent} In calculating $\sqrt[4]{2}$ (p.~23), the number 435607 turns up, and the question is whether it can be factored. \textsc{Gauss} first finds, and this surely takes him only a few seconds,
\[
435607=7+660^2.
\]
\noindent 
Then he looks for a second way to express 435607 as $7\alpha^2+1\mathord{.}\beta^2$. His reasoning probably did not strictly follow the method of excludents given in the \textit{Disquisitiones}\begingroup\GPbothways{en-431}\footnote{Werke I, pp.~391~ff. \textsc{Gauss} seems to have followed this method strictly only when he had to show that the number under investigation was prime.}\endgroup, but may have gone as follows:
\[
\begin{gathered}
7\alpha^2+1\mathord{.}\beta^2=7\mathord{.}1^2+1\mathord{.}660^2\\
7(\alpha^2-1)=660^2-\beta^2=(660+\beta)(660-\beta).
\end{gathered}
\]
\noindent 
One of the two factors on the right must now be divisible by 7. Choose the first. The least value of $\beta$ is 5, and the general value is $5+7k$; for $665=95\mathord{.}7$. Carry out the division by 7 to get
\[
\alpha^2-1=\frac{660+\beta}{7}(660-\beta),
\]
\noindent 
or
\[
\alpha^2=\frac{660+\beta}{7}(660-\beta)+1.
\]
\par\noindent\hspace*{\parindent}
For $\beta=5$ we get $95\mathord{.}655+1$; this cannot be a square, since it leaves a remainder of 2 on division by 4, a quadratic nonresidue. Let us stick to multiples of five for now, so we have to set $k=5$. We then get $660+40=700$. Thus
\[
\alpha^2=100\mathord{.}620+1=62001=\frac{1000}{4}\mathord{.}248+1=249^2.
\]
\noindent 
It follows that
\[
435607=7\mathord{.}249^2+1\mathord{.}40^2.
\]
\par\noindent\hspace*{\parindent}
From the system of equations
\[
\begin{aligned}
7\mathord{.}\phantom{249}1^2+1\mathord{.}660^2&=435607\\
7\mathord{.}249^2+1\mathord{.}\phantom{6}40^2&=435607
\end{aligned}
\]
\noindent 
we see that if 435607 can be factored into primes, those primes must also occur in $(249\mathord{.}660+40)(249\mathord{.}660-40)$. The first factor is
\[
\frac14\mathord{.}660000-660+40=164380=20\mathord{.}8219.
\] \Xleaf{en}{orig}{584}{VI 29}\ArithmeticHead{29}{R}{VI. GAUSS’S METHODS OF FINDING THE FACTORS OF LARGE NUMBERS.}\setcounter{footnote}{0}\nobreak{}The factors 2 and 5 are out of the question, so we try dividing by 8219. The division does in fact come out even, and that gives us the factorization on p.~23.\begingroup\GPbothways{en-432}\footnote{The method is due to \textsc{Euler}, \textit{Quomodo numeri praemagni sint explorandi, utrum sint primi nec ne}, Novi Comment. Acad. Petropol. \textbf{13} (1768), 1769, p.~67, \textsc{Leonhard Euler}, Opera Omnia, ser. I, vol. III, p.~112; but since most of the exercises from his youth that we reproduce here must be dated \textls[100]{before 1795}, that is, before the momentous occasion when \textsc{Gauss} became acquainted with \textsc{Euler}'s works in Göttingen, in all probability \textsc{Gauss} found this path, too, for himself}\endgroup

The proof is simple, of course:
\[
\begin{array}{c}
a\mathord{.}\alpha_1^2+b\mathord{.}\beta_1^2=n\\
a\mathord{.}\alpha_2^2+b\mathord{.}\beta_2^2=n\\\hline
a(\alpha_1^2\beta_2^2-\alpha_2^2\beta_1^2)=n(\beta_2^2-\beta_1^2).
\end{array}
\]
\par\noindent\hspace*{\parindent}
If $a$ is relatively prime to $n$, all the factors of $n$ must occur in the expression in parentheses on the left, as was to be shown.

The proof shows at once that instead of $n$ we can also put any multiple of $n$ in the form $a\alpha_1^2+b\beta_1^2$. In the other example on p.~22, \textsc{Gauss} expressed twice the number 2209139, rather than the number itself, as $3\mathord{.}1209^2+115\mathord{.}17^2$. We now get again:
\[
\begin{gathered}
3(1209^2-\alpha^2)=115(\beta^2-17^2)\\
3\mathord{.}\frac{1209+\alpha}{115}(1209-\alpha)+17^2=\beta^2.
\end{gathered}
\]
\noindent 
$\alpha$ has the form $56+\varkappa\mathord{.}115$, and for $\varkappa=0,\;1,\;2,\;3$ we have
\[
\alpha=56,\;171,\;286,\;401\ \ldots\ \text{and}\ \frac{1209+\alpha}{15}=11,\;12,\;13,\;14\ \ldots.
\]
\begingroup\footnotesize\setlength{\tabcolsep}{2.5pt}
\begin{center}
\begin{tabular}{rlllllllll}
1)&$\varkappa=0$&$3\mathord{.}11\mathord{.}(\ldots\ 3)+17^2$&ends in&8,&so&it&cannot&be a&square.\\
2)&$\varkappa=1$&$3\mathord{.}12\mathord{.}(\ldots\ 8)+17^2$&»\quad »&7,&»&»&»&»&»\\
3)&$\varkappa=2$&$3\mathord{.}13\mathord{.}(\ldots23)+17^2$&»\quad »&86,&»&»&»&»&»\\
\multicolumn{10}{l}{4)\quad $\varkappa=3\quad 3\mathord{.}14\mathord{.}808+17^2=202\mathord{.}168+17^2=(185+17)(185-17)+17^2=185^2.$}
\end{tabular}
\end{center}
\endgroup
\noindent 
The rest of the calculation is carried out on p.~22.

This kind of factorization is important to \textsc{Gauss} for another reason as well. We have already pointed out that \textsc{Gauss} had been looking from early youth for a law governing the distribution of the primes, so he needed to know the primes over as large a range of numbers as possible. At the beginning of his career this \Xleaf{en}{orig}{585}{VI 30}\ArithmeticHead{30}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}\setcounter{footnote}{0}\nobreak{}range was still small; later, chiefly under the influence of \textsc{Euler}'s writings, it grew wider and wider. At first his task was thus to extend the range; later it was useful to make spot checks on completed tables of primes. In addition, he used to test large numbers that turned up in his investigations to see whether they could be factored. That, too, probably explains how the numbers he had looked at in so many ways impressed themselves so deeply on a memory already formidable by nature that he could always call on them. So the written list of the numbers he examined is not particularly extensive. On a slip in the posthumous papers\begingroup\GPbothways{en-433}\footnote{Arithmetic a 5, box 40.}\endgroup{} we find one such list, which we reproduce here:

Numbers whose divisors we have investigated by our methods.\begingroup\GPbothways{en-434}\footnote{Cf. \textit{Calculus numerico-exponentialis}, Werke III, pp.~426~ff. and X, 1, p.~551. Item 5), that is, 317827, comes, as \textsc{Goldscheider} has pointed out, from 12071067811865 by division by $2\mathord{.}9\mathord{.}211$; here $1{,}2071067811865$ is the approximation to $\frac12+\frac12\sqrt2$ that we discussed on p.~22, with its last two decimal places cut off.}\endgroup
\begingroup\footnotesize\setlength{\arraycolsep}{3pt}
\[
\begin{array}{rl}
1)&2969257\left(\text{approx. }e^{\frac{-25\pi}{4}}:10\ldots\right)=1657^2+11^2\mathord{.}1848\ \text{and hence prime.}\\
2)&\phantom{2}556027=33\mathord{.}87^2+10\mathord{.}175^2\ \text{prime.}\\
3)&\phantom{2}119443=11\mathord{.}29^2+35\mathord{.}81^2.\\
&\phantom{2119443}\left.\begin{aligned}
&=\left[\tfrac12\right]\mathord{.}11\mathord{.}29^2+35\mathord{.}81^2\\
&=\phantom{\left[\tfrac12\right]\mathord{.}}11\mathord{.}69^2+35\mathord{.}73^3
\end{aligned}\right\}\,31\mathord{.}3853.\\
4)&\phantom{2}274691=521^2+130\mathord{.}5^2=311^2+130\mathord{.}37^2=31\mathord{.}8861.\\
5)&\phantom{2}317827=3\mathord{.}81^2+22^2\mathord{.}616\ \text{prime.}\\
6)&\phantom{2}270071.\\
7)&\phantom{2}208321=\\
8)&\phantom{2}241403=\frac{29692569}{123}=491^2+322=475^2+322\mathord{.}49=163\mathord{.}1481.
\end{array}
\]
\endgroup
\par\noindent\hspace*{\parindent}
On this occasion \textsc{Gauss} was probably gathering material for his \textit{Disquisitiones}. For again what is characteristic is that the theorems were found by induction, to be derived afterward by deduction from more general points of view.

No earlier collection of material gathered by induction has turned up in the posthumous papers; there is only the following example\GPalsoat{en-433}{\textsuperscript{1)}}, perhaps \Xleaf{en}{orig}{586}{VI 31}\ArithmeticHead{31}{R}{VI. GAUSS’S METHODS OF FINDING THE FACTORS OF LARGE NUMBERS.}\nobreak{}a remnant of a once fuller collection, probably destroyed after the material had been dealt with deductively:

Proposition awaiting proof. If there is a square that leaves the remainder $r$ on division by $z$, there is also a square that leaves the same remainder on division by $4r+z$: provided $4r+z$ is prime.

The slip originally had a further remark that seems to have left open the possibility that the number $4r+z$ might also be a power of a prime; this addition is crossed out.

It is not clear in the manuscript whether it says ``datur idem quadratum'' (there is the same square) or ``item quadratum'' (there is also a square). \textsc{Gauss} probably first wrote \textit{idem} and then changed the d to t. On this reading we get a theorem that is easily proved by the law of reciprocity. It says: If $r$ is a quadratic residue mod $z$, then $r$ is also a quadratic residue mod $4r+z$, provided $4r+z$ is prime. For the proof we have to distinguish four cases:

a) $r$ is of the form $4n+1$, so is $z$, and hence so is $4r+z$. By hypothesis $r$ is a quadratic residue mod $z$, so by the law of reciprocity $z$ is a quadratic residue mod $r$. Hence $4r+z$ is also a quadratic residue mod $r$ and, conversely again, $r$ is a quadratic residue mod $4r+z$, provided $4r+z$ is prime.

b) $r$ is of the form $4n+1$, $z$ of the form $4n+3$, $4r+z$ of the form $4n+3$; $r$ a quad. res. mod $z$, $z$ a quad. res. mod $r$, $4r+z$ a quad. res. mod $r$, $r$ a quad. res. mod $4r+z$.

c) $r$ is of the form $4n+3$, $z$ of the form $4n+1$, $4r+z$ of the form $4n+1$; $r$ a quad. res. mod $z$, $z$ a quad. res. mod $r$, $4r+z$ a quad. res. mod $r$, $r$ a quad. res. mod $4r+z$.

d) $r$ is of the form $4n+3$, so is $z$; hence so is $4r+z$; $r$ a quad. res. mod $z$, $z$ a nonresidue mod $r$, $4r+z$ a nonresidue mod $r$, $r$ a quad. res. mod $4r+z$, Q.E.D. It is easy to see that the proof would also work for any prime modulus of the form $4k+z$.

When \textsc{Gauss} wrote down the ``proposition'', he did not yet know the law of reciprocity; the addition ``awaiting proof'' shows that. He thus found it empirically, and it may have served as a check on his table of the quadratic character of the prime numbers, to which we now turn.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{587}{VI 32}
\ArithmeticHead{32}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s8}VII.\\[3pt]{\large\textls[80]{The table of the quadratic character of the prime numbers.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In his efforts to factor large numbers, the approach described in the preceding section was neither the first nor the only one. His earliest attempts probably consisted in setting up groups of numbers of the forms $a^2+1$, $a^2+2$, $a^2+3$, $a^2+4$, $a^2+5$, $a^2+7$, $a^2+9$, $a^2+11$, in general $a^2+p$ or $a^2+p^2$, and factoring all the numbers in these groups into primes. The observations he made on this occasion led him both to the theory of quadratic residues now to be discussed and to the \textit{Table for Cyclotechny}, which we shall come to in the next section.

To be sure, \textsc{Fermat}, \textsc{Euler}, and \textsc{Legendre} had already made the observations about quadratic residues and nonresidues before \textsc{Gauss}, but at the time the young investigator had no literature at his disposal.\begingroup\GPbothways{en-435}\footnote{\textsc{Euler}'s most important papers in this area: 
\begin{list}{\arabic{enumi}.}{\usecounter{enumi}\setlength{\leftmargin}{1.5em}\setlength{\itemsep}{0pt}\setlength{\topsep}{1pt}}
\item  \textit{Theoremata circa divisores numerorum in hac forma $paa+qbb$ contentorum.} Comm. acad. Petrop. \textbf{14} (1744/6), 1757, pp.~151–181; \textsc{Leonhard Euler}, Opera omnia, series I, vol. II, pp.~194–222. 
\item  \textit{De numeris qui sunt aggregata duorum quadratorum.} Novi comm. acad. Petrop. \textbf{4} (1752/3), 1758, pp.~3–40; Opera, ibid., pp.~295–327. 
\item  \textit{Specimen de usu observationum in mathesi pura.} Novi comm. acad. Petrop. \textbf{6} (1756/7), 1761, pp.~185–230; Opera, ibid., pp.~459–492. 
\item  \textit{Observationes circa divisionem quadratorum per numeros primos.} Opuscula analytica I, 1783, pp.~64–84; Opera, series I, vol. III, p.~497.
\end{list}}\endgroup

\textsc{Gauss} probably soon noticed that each number has certain residues and nonresidues, that the product of two residues, like that of two nonresidues, is a residue, whereas the product of a residue and a nonresidue is a nonresidue, and that using a composite number as modulus gives the same residues and nonresidues as using its least prime divisor. To put these observations to practical use, and perhaps to see still further into this new field, he undertook a piece of work that is again highly characteristic of his skill and perseverance. He drew up a table giving the primes from 2 to 997 as residues with respect to the primes from 3 to \Xleaf{en}{orig}{588}{VI 33}\ArithmeticHead{33}{R}{VII. THE TABLE OF THE QUADRATIC CHARACTER OF THE PRIME NUMBERS.}\setcounter{footnote}{0}\nobreak{}503 as divisors. To give some idea of the size of this undertaking, a simple count shows that \textls[120]{16320 times one had to test whether a number was a quadratic residue or a nonresidue}. Was the gain worth this enormous labor? We may well answer yes. For apart from the skill he had acquired in finding quadratic residues, \textsc{Gauss} could now give his method of excludents a much wider reach, and we shall shortly show by an example how to factor a number with the help of this table. Beyond that, his trouble was handsomely repaid by what he gained in number theory, namely the discovery of the famous theorem he called the ``fundamental theorem in the theory of quadratic residues''. This law, \textsc{Legendre}'s law of reciprocity for quadratic residues, was found by induction by him and before him by \textsc{Euler}, but it was \textsc{Gauss} who now proved it for the first time. \textsc{Gauss} gives eight different proofs of this theorem in all, from which we may judge how much importance he attached to it.\begingroup\GPbothways{en-436}\footnote{Cf. P. \textsc{Bachmann}, \textit{Über Gauss’ zahlentheoretische Arbeiten}, essay 1 of this volume, pp.~14~ff. and 45~ff.}\endgroup

But now for its practical use in factoring numbers! We choose the example that \textsc{Gauss} uses repeatedly in his \textit{Disquisitiones}, 997331, that is, $314159265:(9\mathord{.}5\mathord{.}7)$. For this number he finds the quadratic residues $-6,\;+13,\;-14,\;+17,\;+37,\;-53$. From the table he finds that, of all primes up to 997, only 127 has the quadratic residues found for 997331, so no other prime in that range can divide 997331 without remainder.

In a letter to \textsc{Zimmermann}\begingroup\GPbothways{en-437}\footnote{Werke X, 1, p.~20.}\endgroup{}, \textsc{Gauss} talks about this method and remarks, ``for this is only One single application of the table''. He thus seems to have had several other applications in mind; but nothing about them has turned up in the posthumous papers. Yet we are probably not far wrong in supposing that with this table he could make his method of excludents as effective as possible, so that he could use it in solving the problem 
\Xleaf{en}{orig}{589}{VI 34}\ArithmeticHead{34}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\setcounter{footnote}{0}\nobreak{}$n=ax^2+by^2$, in dealing with \textsc{Pell}'s equation, and in a problem that will come up in the next section. The table can also often show very simply that a number is composite. For example, 997331 has the quadratic residue $-53$, so by the law of reciprocity $-997331$ would have to be a residue mod 53. $-997331$ leaves the remainder $-30$ mod 53, so $-30$ would have to be a quadratic residue mod 53, and thus $53-30=23$ would have to be a quadratic residue mod 53. But the table shows 23 to be a nonresidue, so 997331 cannot be prime.

In the letter to \textsc{Zimmermann} just quoted, \textsc{Gauss} also mentions that one could \textls[120]{put the quadratic residues on rods}, which would make the table still more convenient to use. In the \textit{Disquisitiones}\begingroup\GPbothways{en-438}\footnote{Werke I, pp.~404, 405.}\endgroup{} he likewise says: ``The use of such a table will be raised to the highest pitch of convenience if its individual vertical columns are cut out and pasted onto strips or rods (like \textsc{Napier}'s), so that those needed in any given case, that is, those corresponding to the numbers $r,\;r',\;r''$ etc., the residues of the given number to be resolved into factors, can be examined separately..''. Now \textsc{Gauss} did not stop at discussing the idea in theory: he put it into practice and \textls[120]{made such an apparatus himself}; it is now in the \textsc{Gauss} archive. We can therefore describe it from having seen it ourselves.

Of the 13 narrow wooden rods, all the same length and covered with paper, the first is very carefully divided into equal parts, so that the primes from 7 to 503 could be marked on it at equal intervals. On the other 12 there are bands where there is a quadratic residue and blanks where there is a nonresidue.

Oddly enough, though, these are not rods for consecutive primes, but for $-1,\;2,\;-2,\;3,\;-3,\;5,\;-5,\;-6,\;7,\;11,$ $13,\;17$. This seems to suggest that \textsc{Gauss} had some trick for getting certain of these residues especially easily. We could find no mention of such a trick, but it is highly likely that he could take large numbers and very \Xleaf{en}{orig}{590}{VI 35}\ArithmeticHead{35}{R}{VII. THE TABLE OF THE QUADRATIC CHARACTER OF THE PRIME NUMBERS.}\setcounter{footnote}{0}\nobreak{}quickly put them in the form $a^2+b^2$, or $a^2\pm xb^2\ (x=2,\;3,\;5,\;7,\;11,\;13,\;17)$, or finally $2a^2+3b^2$. If, for example, he found $n=a^2+5b^2$, he multiplied by 5 and got $5n=5a^2+25b^2$, $5n-5a^2=(5b)^2$, so $-5a^2$, and hence also $-5$, is a quadratic residue. The conjecture gains in probability from the fact that before taking up the general problem (\textit{Disqu. Arithm.}, art. 146\GPmarkat{en-439}{\textsuperscript{1}}\setcounter{footnote}{1}\begingroup\GPplainnote{en-439}\footnotetext{Werke I, p.~111.}\endgroup), ``Given any two numbers $P,\;Q$, to find whether the latter, $Q$, is a residue or a nonresidue modulo the former, $P$'', \textsc{Gauss} deals with particular cases, namely: Residue $-1$ (p.~82), Residues $+2$ and $-2$ (p.~84), Residues $+3$ and $-3$ (p.~88), Residues $+5$ and $-5$ (p.~90), On $\pm7$ (p.~93).

The rods are made with the wonderful care that marks \textsc{Gauss}'s other work as well; the lines and dots are painted so precisely that at first sight one might take them for printing.

The full table that \textsc{Schering} published under the title \textit{Table of the Quadratic Character of the Prime Numbers}\begingroup\GPbothways{en-440}\footnote{Werke II, p.~399.}\endgroup{} (in the manuscript the title is \textit{Lateral Residues of Squares Divided by Prime Numbers}) is also executed with painstaking care. \textsc{Schering} found 190 errors in \textsc{Gauss}'s table and corrected them when he prepared it for print. We had hoped to infer from the distribution of these errors something about the methods used to calculate the table, but that hope was not fulfilled. Only one noteworthy fact emerged, namely that \textsc{Gauss} \textls[120]{did not use the law of reciprocity to check it}.

It is therefore not unlikely that he did not yet know this law when he made the table, and that it was only in making it that he found the law by induction. Of course, we cannot rule out the possibility that he did not check the calculation at all in this case. We shall take up this question in a later section.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{591}{VI 36}
\ArithmeticHead{36}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s9}VIII.\\[3pt]{\large\textls[80]{On Cyclotechny.}}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}We come now to the most remarkable tables \textsc{Gauss} drew up, tables that have remained a riddle to this day both as to their real purpose and as to how he went about making them. These are the \textit{Tables for Cyclotechny}\begingroup\GPbothways{en-441}\footnote{Werke II, p.~477.}\endgroup.

The original purpose of these tables, as their name already suggests, was probably to make it easier to calculate accurately the arcs whose cotangents are given rational numbers. But \textsc{Schering} already writes in his remarks on these tables\begingroup\GPbothways{en-442}\footnote{Ibid., pp.~499 and 500.}\endgroup:

``The developments to this end found in the manuscripts among the posthumous papers are not very extensive.''

This suggests that \textsc{Gauss} made little use of them for that purpose. But set beside this the fact that the first calculations for the tables date from the time when he was working out the \textit{Disquisitiones Arithmeticae}, and that as late as 1846 and 1847 work was still going on to review, arrange, and complete them, and there is good reason to conclude that \textsc{Gauss} had other plans for these tables. It will be best, however, to look first at how the tables were made and only then to venture any guesses about their purpose.

\textsc{Gauss} used special tricks in making the tables, as \textsc{Schering} had already rightly surmised. All \textsc{Schering} could find in the manuscripts among the posthumous papers, however, was a rule that tells how to find a fourth number from three in the table, whereas the main problem is to find a third from two. Let us now try to show how the tables were probably made.

The first table contains the \textls[120]{factorable} $a^2+1$. By factorable \textsc{Gauss} means those numbers of the form $a^2+1$ whose prime divisors are all less than 200. On the left are the numbers $a$, on the right the prime factors of $a^2+1$; notice also that the prime factor 2 has been left out throughout. \par
\Needspace{8\baselineskip}\Xleaf{en}{orig}{592}{VI 37}\ArithmeticHead{37}{R}{VIII. ON CYCLOTECHNY.}
\setcounter{footnote}{0}
\begin{center}\GaussNewcommand{\arraystretch}{1.13}\setlength{\tabcolsep}{5pt}
\begin{tabular}{r|l@{\qquad}r|l@{\qquad}r|l@{\qquad}r|l}
2 & $5$ & 19 & $181$ & 46 & $29\mathord{.}73$ & 93 & $5\mathord{.}5\mathord{.}173$\\
3 & $5$ & 21 & $17\mathord{.}13$ & 47 & $5\mathord{.}3\mathord{.}17$ & 98 & $5\mathord{.}17\mathord{.}113$\\
4 & $17$ & 22 & $5\mathord{.}97$ & 50 & $41\mathord{.}61$ & 99 & $13\mathord{.}13\mathord{.}29$\\
5 & $13$ & 23 & $5\mathord{.}53$ & 55 & $17\mathord{.}89$ & 100 & $37\mathord{.}137$\\
6 & $37$ & 27 & $5\mathord{.}73$ & 57 & $5\mathord{.}5\mathord{.}5\mathord{.}13$ & 105 & $37\mathord{.}149$\\
7 & $5\mathord{.}5$ & 28 & $5\mathord{.}157$ & 68 & $5\mathord{.}5\mathord{.}5\mathord{.}37$ & 111 & $61\mathord{.}101$\\
8 & $5\mathord{.}13$ & 30 & $17\mathord{.}53$ & 70 & $13^2\mathord{.}29$ & 112 & $5\mathord{.}13\mathord{.}193$\\
9 & $41$ & 31 & $13\mathord{.}37$ & 72 & $5\mathord{.}17\mathord{.}61$ & 117 & $5\mathord{.}37\mathord{.}37$\\
10 & $101$ & 32 & $5\mathord{.}5\mathord{.}41$ & 73 & $5\mathord{.}13\mathord{.}41$ & 119 & $73\mathord{.}97$\\
11 & $61$ & 33 & $5\mathord{.}109$ & 75 & $29\mathord{.}97$ & 123 & $5\mathord{.}17\mathord{.}89$\\
12 & $5\mathord{.}29$ & 34 & $13\mathord{.}89$ & 76 & $53\mathord{.}109$ & 128 & $5\mathord{.}29\mathord{.}113$\\
13 & $5\mathord{.}17$ & 37 & $5\mathord{.}137$ & 80 & $37\mathord{.}173$ & 129 & $53\mathord{.}157$\\
14 & $197$ & 38 & $5\mathord{.}17\mathord{.}17$ & 81 & $17\mathord{.}193$ & 132 & $5\mathord{.}5\mathord{.}17\mathord{.}41$\\
15 & $113$ & 41 & $29\mathord{.}29$ & 83 & $5\mathord{.}13\mathord{.}53$ & 133 & $5\mathord{.}29\mathord{.}61$\\
17 & $5\mathord{.}29$ & 43 & $5\mathord{.}5\mathord{.}37$ & 91 & $41\mathord{.}101$ & 142 & $5\mathord{.}37\mathord{.}109$\\
18 & $5\mathord{.}5\mathord{.}13$ & 44 & $13\mathord{.}149$ & & & &
\end{tabular}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}
\textsc{Gauss} left out the numbers $a$ for which $a^2+1$ is not factorable. — For the first hundred values of $a$, a good method is one that surely did not escape \textsc{Gauss}'s notice and that he warmly recommended on another occasion\begingroup\GPbothways{en-443}\footnote{Review of \textsc{Burckhardt}, \textit{Tables des Diviseurs}, 1814, Werke II, p.~183.}\endgroup{}, namely, the use of a \textls[120]{sieve}. For it is easy to see that the factor 5 goes with 2, 7, 12, 17, 22, and so on, that is, with all numbers of the form $5n+2$; it goes likewise with all numbers of the form $5n-2$. The factor 13 occurs first at 5; we can be sure of finding it at $13n+5$ and at $13n-5$. The factor 17 occurs first at 4, hence at all numbers of the form $17n+4$ and $17n-4$\begingroup\GPbothways{en-444}\footnote{By this method \textsc{Euler} factored all $a^2+1$ up to $a=1500$ into primes: \textit{De numeris primis valde magnis.} Nov. Comm. \textbf{9} (1762/3), \textsc{Leonhard Euler}, Opera omnia, ser. I, vol. IV, pp.~1–45. It can be taken for certain that \textsc{Gauss} knew this paper and was influenced by it.}\endgroup.

The proof is simple. If $a^2+1$ has the prime divisor $p$, then, since $(a\pm p)^2+1-(a^2+1)$ is plainly always divisible by $p$, the minuend $(a\pm p)^2+1$ also has the prime divisor $p$; so the divisor $p$ goes with all $np+a$ and $np-a$. Other interesting properties already show up in the little opening fragment of the first table above.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{593}{VI 38}\ArithmeticHead{38}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\noindent\hspace*{\parindent}First of all, it is easy to see that the same factors go with 7 as with 2 and 3; with 13 as with 3 and 4; with 21 as with 4 and 5; \mbox{.\ .\ .} with 111 as with 10 and 11. In general, $a^2+1$ and $(a+1)^2+1$ give the factors of $[a(a+1)+1]^2+1$. For
\[
\begin{aligned}
\relax[a(a+1)+1]^2+1&=a^2(a+1)^2+2a(a+1)+2,\\
(a^2+1)\mathord{.}[(a+1)^2+1]&=a^2(a+1)^2+a^2+a^2+2a+1+1\\
&=a^2(a+1)^2+2a(a+1)+2,
\end{aligned}
\]
\noindent 
so
\[
[a(a+1)+1]^2+1=(a^2+1)\mathord{.}[(a+1)^2+1].
\]

It is just as easy to find:

$a=3$ and $a=5$ give the factors for $a=8$; 5 and 7 for 18; 7 and 9 for 32; 9 and 11 for 50, etc. In general: $a$ (odd) and $a+2$ give those for $\frac{a(a+2)+1}{2}$. For
\[
(a^2+1)[(a+2)^2+1]=4\left[\left(\frac{a(a+2)+1}{2}\right)^2+1\right].
\]

Here is a similar observation:

7 and 12 give the factors for $\frac{7\mathord{.}12+1}{5}=17$, except that the factor 5 has to be left out twice. Likewise 8 and 13 for 21, with the same proviso about the factor 5; 12 and 17 for $\frac{12\mathord{.}17+1}{5}=41$; in general, $a$ (not divisible by 5) and $a+5$ for $\frac{a(a+5)+1}{5}$. For
\[
(a^2+1)[(a+5)^2+1]=25\left[\left(\frac{a(a+5)+1}{5}\right)^2+1\right].
\]
\noindent 
All these theorems are special cases of the following more general formula:
\[
(a^2+1)[(a+p)^2+1]=[a(a+p)+1]^2+p^2.
\]
\noindent 
If $a(a+p)+1$ is divisible by $p$ (as it is whenever the factor $p$ goes with $a$), then the right-hand side is divisible by $p^2$, and we get
\[
(a^2+1)[(a+p)^2+1]=p^2\left[\left(\frac{a(a+p)+1}{p}\right)^2+1\right],
\]
\noindent 
a formula that contains all the properties discussed so far. If, on the other hand, $a(a+p)+1$ is not divisible by $p$, then the factors that go with $a$ and $a+p$ in the table for $a^2+1$ go with the number $a(a+p)+1$ \Xleaf{en}{orig}{594}{VI 39}\ArithmeticHead{39}{R}{VIII. ON CYCLOTECHNY.}
\setcounter{footnote}{0}\nobreak{} \textls[120]{in the table for} $a^2+p^2$. For example, 41 goes with 9, $5\mathord{.}29$ with 12, and $5\mathord{.}29\mathord{.}41$ with $9\mathord{.}12+1=109$ in the table of factorable $a^2+3^2$.

The results so far suggest various shortcuts in calculation, of which we shall give only one here: if two numbers corresponding to $a_1$ and $a_2$ among the factorable $a^2+1$ have the factor $\rho$ in common, then $a_1a_2+1$ leaves a remainder of either 0 or 2 on division by $\rho$, namely 0 if $a_1-a_2$ is divisible by $\rho$, and 2 if $a_1+a_2$ is divisible by $\rho$. For example, $233\mathord{.}1568+1$ must be divisible by 89, for $1568-233=1335=15\mathord{.}89$. $743\mathord{.}8307+1$ leaves a remainder of 2 on division by 181, for $8307+743=9050=50\mathord{.}181$. Plainly, this too can be put to various practical uses.\begingroup\GPbothways{en-445}\footnote{Proof: If $a_1^2+1$ and $a_2^2+1$ have the factor $\rho$ in common, then either $a_2=n\rho+a_1$ or $a_2=n\rho-a_1$. In the first case $a_1a_2+1=a_1(n\rho+a_1)+1=a_1n\rho+(a_1^2+1)$; in the second $a_1a_2-1=a_1(n\rho-a_1)-1=a_1n\rho-(a_1^2+1)$.}\endgroup

But let us carry the construction of the tables further. We have seen that, depending on the choice of the difference and of the common factor, we can either stay in Table I (factorable $a^2+1$) or go to another table. Thus Table I lets us put together certain parts of the other tables. Conversely, we can also get back to Table I from one of the tables that follow. I begin with an example:

The factors for 63 in Table II are $29\mathord{.}137$; $63:2=31$, remainder 1; the factors for 31 in Table I are $13\mathord{.}37$; now I calculate $63\mathord{.}31+2=1955$, and the factors for this in Table I are $13\mathord{.}29\mathord{.}37\mathord{.}137$.

Another example:

For 96 in Table VII the factors are $5\mathord{.}17\mathord{.}109$; $96:7=13$, remainder 5; for 13 in Table I the factors are $5\mathord{.}17$; $13\mathord{.}96=1248$; $1248+7=1255$; $1255:5=251$; for 251 in Table I the factors are $17\mathord{.}17\mathord{.}109$.

This brings us to methods that \textsc{Gauss} \textls[120]{certainly used}, whereas for the shortcuts mentioned above it is only highly probable that he did. Among \textsc{Gauss}'s posthumous papers there is a sheet covered all over with hurried calculations that at first glance look like simple divisions. That is probably why the sheet has so far received less attention than it deserves.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{595}{VI 40}
\ArithmeticHead{40}{L}{PHILIPP MAENNCHEN, GAUSS AS A CALCULATOR.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\GaussNewcommand{\MCurve}[1]{\underset{\smash{\scriptscriptstyle\smile}}{#1}}
\GaussNewcommand{\MCot}{\operatorname{arc\,cotg}}
\noindent\hspace*{\parindent}We begin with the example that \textsc{Gauss} labeled 5).
\begin{center}\small\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}p{.18\linewidth}p{.32\linewidth}X@{}}
5) $8273:9$ & $5\mathord{.}29\mathord{.}53\mathord{.}61\mathord{.}73$ & [i.e. $8273^2+9^2$ has the factors $5\mathord{.}29\mathord{.}53\mathord{.}61\mathord{.}73$]\\
\hspace*{1em}$919\frac{2}{9}$ & [$37\mathord{.}101\mathord{.}113$ in Tab. I]; & [$919\frac{2}{9}$ is the result of $8273:9$; hence the whole sheet looks like a chaos of division problems].
\end{tabularx}
\begin{tabularx}{\linewidth}{@{\hspace{1em}}p{5em}X@{}}
8273 &\\
\hspace*{.5em}919 &\\
74457 & [note here again the application of the Italian practice]\\
\hspace*{.5em}148914 &\\
\hspace*{1.5em}8273 &\\\cline{1-1}
7602896 & $[:2]$\\
3801448 & $5\mathord{.}29\mathord{.}37\mathord{.}53\mathord{.}61\mathord{.}73\mathord{.}101\mathord{.}113$.
\end{tabularx}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}
Before giving any more examples, we set out the general theorem that can be read from the hastily dashed-off record of these auxiliary calculations.

Suppose two numbers $a$ and $b$ have the property that $b$ divided by $a$ leaves the remainder $r$; then $b=an+r$. Suppose further that $b$ occurs in the table of $a^2+n^2$ and $a$ in the table of $a^2+1$. Then, if $r$ is prime, either $ab+n$ in the table for $a^2+r^2$ must have the same factors as $a$ and $b$ in the tables indicated above, or, if $ab+n$ is divisible by $r$, $\frac{ab+n}{r}$ in Table I must have the same factors, except of course that $r^2$ must be struck out if the factor $r$ goes with both $a$ and $b$. The proof is in the easily verified identity:
\[
(a^2+1)\mathord{.}[(na+r)^2+n^2]=[a(an+r)+n]^2+r^2.
\]

Now a few more examples:
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}p{.57\linewidth}|X@{}}
{\begin{tabularx}{\linewidth}[t]{@{}Xr@{}}
$96:7=13$, remainder 5, for 96 Tab. VII: & $5\mathord{.}17\mathord{.}109$\\
\hspace*{1em}for 13 in Tab. I: & $5\mathord{.}17$\\
$13\mathord{.}96+7=1255$ &\\
\hspace*{2em}$1255:5=251$ &\\
\hspace*{1em}for 251 in Tab. I: & $17\mathord{.}17\mathord{.}109$
\end{tabularx}}
& {\begin{tabularx}{\linewidth}[t]{@{}Xr@{}}
\multicolumn{2}{@{}l@{}}{\textsc{Gauss}'s presentation:}\\
\hspace*{.5em}$\MCurve{5}$ &\\
$96:7$ & $5\mathord{.}17\mathord{.}109$\\
$13:1$ & $5\mathord{.}17$\\
\multicolumn{2}{@{}l@{}}{$1248+7=1255$}\\
251 & $17\mathord{.}17\mathord{.}109$
\end{tabularx}}
\end{tabularx}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}
If $r$ is not prime, it is also possible that $ab+n$ is not divisible by $r$ but is divisible by a divisor $t$ of $r$. Now let \Xleaf{en}{orig}{596}{VI 41}\ArithmeticHead{41}{R}{VIII. ON CYCLOTECHNY.}\nobreak{}$r=t\mathord{.}r'$. Then we find the number $\frac{ab+n}{t}+r'$ in the table of $a^2+r^{\prime2}$, and this number again has the same factors as $a$ and $b$ in their tables, except that $t^2$ or the square of a factor of $t$ must again be struck out if $t$ or that factor goes with $a$ and $b$.

By way of illustration, here is a more complicated example, whose separate pieces one first has to gather from \textsc{Gauss}'s slip. Between these pieces are the beginnings of calculations that apparently did not lead to a usable result.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\GaussNewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l l|l@{}}
229 & & \hspace*{7em}Explanation:\\
\hspace*{.5em}34 & & $229:7=34$, remainder $-9$;\\
687 & & 229 in Tab. VII: $5\mathord{.}29\mathord{.}181$\\
\hspace*{.5em}916 & & \hspace*{.6em}34\quad »\quad »\qquad I:\quad $13\mathord{.}89$\\
$7793:9$ & $5\mathord{.}13\mathord{.}29\mathord{.}89\mathord{.}181$ & $229\mathord{.}34+7=7793$\\
\hspace*{1em}$\substack{\mathord{.}\\\mathord{.}\\\mathord{.}\\\mathord{.}}$ & & \hspace*{2em}7793 in Tab. IX: $5\mathord{.}13\mathord{.}29\mathord{.}89\mathord{.}181$\\
\hspace*{.8em}$\MCurve{58}$ & &\\
$7793:9$ & $5\mathord{.}13\mathord{.}[29]\mathord{.}89\mathord{.}181$ & $7793:9=853$, remainder $2\mathord{.}58$\\
\hspace*{.5em}853 & $5\mathord{.}13\mathord{.}[29]\mathord{.}193$ & \hspace*{.5em}853 in Tab. I: $5\mathord{.}13\mathord{.}29\mathord{.}193$\\
62344 & &\\
\hspace*{.5em}38965 & & $7793\mathord{.}853+9=6647438$\\
\hspace*{1em}23379 & & $6647438:(2\mathord{.}58)=6647438:(29\mathord{.}2\mathord{.}2)$\\
6647438 & & $6647438:29=229222$\\
\hspace*{1em}$\substack{\mathord{.}\\\mathord{.}\\\mathord{.}}$ & &\\
\hspace*{.5em}229222 & & \hspace*{1em}$229222:2=114611$\\
\multicolumn{2}{@{}l|}{\hspace*{1em}$114611:2$ is already there} & \hspace*{1em}114611 in Tab. II: $5\mathord{.}5\mathord{.}13\mathord{.}13\mathord{.}89\mathord{.}181\mathord{.}193$.
\end{tabular}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}
On another sheet we find the following formulas:
\[
\begin{aligned}
(2n)-(3n)-(6n)&=(36n^3+7n)\\
\left(\frac{2n}{3}\right)-(n)-(2n)&=\frac{(4n^3+7)n}{3}\\
(n)-(3n)-\left(\frac{3n}{2}\right)&=\frac{9n^3+7n}{2},
\end{aligned}
\]
\noindent 
for example, $n=33$:
\[
\begin{gathered}
\frac{9808\mathord{.}33}{2}=161832=5^2\mathord{.}13^2\mathord{.}29\mathord{.}37\mathord{.}53\mathord{.}109\\
[9808=9\mathord{.}33^2+7].
\end{gathered}
\]
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{597}{VI 42}\ArithmeticHead{42}{L}{PHILIPP MAENNCHEN, GAUSS AS A CALCULATOR.}
\noindent\hspace*{\parindent} The prime factors belonging to $\left(\frac{9n^3+7n}{2}\right)$ are thus made up of those belonging to $(33)$, $(99)$, and $\left(\frac{99}{2}\right)$. \textsc{Gauss} probably used this method too, like those described just before, to find gaps and fill them in.

For it mattered particularly to \textsc{Gauss} that all the tables should be \textls[120]{complete}, that is, that not a single factorable number $a^2+n^2$ ($a$ and $n$ relatively prime) should be missing. There were two reasons for this, which we shall now discuss. In the first place, completeness was needed for \textls[120]{practical use}. On p.~36 we suggested that \textsc{Gauss} had other plans for the \textit{Tables for Cyclotechny} than their name would at first lead one to suppose. If \textsc{Gauss} wanted to divide by a large number or find its logarithm, he had, as explained above, to factor it. To do so he put it in the form $a\alpha^2+b\beta^2$, probably trying first to get $a=b=1$ and $\beta\leqq9$. So the problem was to solve
\[
u\mathord{.}n=x^2+y^2\hspace{6em}(y\leqq9).
\]
\noindent 
In solving it, the table of quadratic residues described in the preceding section was certainly very well suited to ruling out possibilities. If this attempt succeeded, all he had to do was look up the number $x$ in the table for $a^2+y^2$. If it stood there, he had its complete factorization then and there; if it did not, that was a sign that it contained prime factors greater than 200. With a table that had gaps, though, this conclusion would not hold.

The other reason, by contrast with the first, had a wholly \textls[120]{scientific character}. The man who from his tender youth to his advanced old age had pondered the law governing the distribution of the primes again and again surely asked himself, while making the \textit{Tables for Cyclotechny}: How many factorable $a^2+1$, $a^2+4$, etc., are there from $a=1$ to $a\leqq100$, or how many in the first thousand, in the first million? Is there a formula for finding this number? Is there a test for detecting a gap?

We have been unable to find an entry in the posthumous papers that \Xleaf{en}{orig}{598}{VI 43}\ArithmeticHead{43}{R}{VIII. ON CYCLOTECHNY.}\setcounter{footnote}{0}\nobreak{}points with any certainty to such a formula or such a test; but in very many places in the papers there are lists of counts made systematically. Even the auxiliary tables that \textsc{Schering} printed, and that he supposes\begingroup\GPbothways{en-446}\footnote{Werke II, p.~499.}\endgroup{} were meant to make the tables easier to consult, were drawn up by \textsc{Gauss} solely in order to make counts. And here still more specific questions arise: How many factorable $a^2+1$ are there in the first million with 17 as their largest prime divisor? And the like.\begingroup\GPbothways{en-447}\footnote{It looks as though \textsc{Gauss} gave this very question a great deal of thought. There are always only \textls[120]{finitely} many factorable $a^2+1$ that have a given prime as their largest prime divisor. \textsc{Störmer} supplied the proof: \textit{Quelques théorèmes sur l’équation de Pell}, Videnskabsselskabets Skrifter I. Mathem.-naturvid. Klasse 1897, No. 2. For the other $a^2+p^2$, \textsc{Pólya}, Math. Zeitschr. \textbf{1}, 1918, p.~143, proves the same property. But while these authors show only that there is an upper bound on the number of factorable $a^2+1$ with largest prime factor $n$, \textsc{Gauss} seems to have tried to express this count as a function of the position of that largest prime factor in the list of primes. If the procedures described earlier are suitably modified, one can arrange to reach only those $a^2+1$ that have $n$ as their largest prime divisor. One thus stays in a \textls[120]{cycle}, and it may have been precisely these cycles that led \textsc{Gauss} to keep the name Cyclotechny, although its original meaning (a method for calculating cyclometric functions) had long since receded into the background.}\endgroup

Perhaps, then, as in the days of his youth, the idea was once again to discover the suspected law of number theory by induction. We need not investigate how far \textsc{Gauss} got here with his empirical method, since we happened to find that the tables are not complete, even though \textsc{Gauss} evidently believed them to be.

To show this, we make the following calculation:
\[
\begin{array}{r@{\;}l}
\MCurve{5}\hphantom{{}:9}&\\
98:9&[5\mathord{.}13\mathord{.}149]\\
31:3&[5\mathord{.}97]\\
98\hphantom{{}:3}&\\
294\hphantom{{}:3}&\\
3038\hphantom{{}:3}&\\
27\hphantom{{}:3}&\\
3065:5&\\
613:3&[13\mathord{.}97\mathord{.}149].
\end{array}
\]
\Xleaf{en}{orig}{599}{VI 44}\ArithmeticHead{44}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\setcounter{footnote}{0}\nobreak{} The number 613 does \textls[120]{not} occur in \textsc{Gauss}'s table for $a^2+9$, yet it belongs there; for the only prime factors of $613^2+9$ are 2 and those given above.\begingroup\GPbothways{en-448}\footnote{Another example is 6853 in Table III $[13\mathord{.}53\mathord{.}173\mathord{.}197]$. A third: 160754 in Table III $[5\mathord{.}5\mathord{.}29\mathord{.}29\mathord{.}73\mathord{.}113\mathord{.}149]$. No gaps have yet been found in Table I, however. A few years ago \textsc{Goldscheider} filled the following further gaps: $46^2+9^2=13^2$; $524^2+7^2=65^3$; $285^2+8^2=13^3\mathord{.}37$.}\endgroup

So we see that \textsc{Gauss} used his \textit{Tables for Cyclotechny} for practical as well as scientific purposes. Although he did not reach the goal described above (page 43), or at least not in all the tables, there is no doubt that with their help he found a wealth of results in number theory and results of practical use. Indeed, the tables seem to have been a vast pool from which he fished out theorems in number theory from time to time. And since $a^2+n^2$ also gives the absolute value of every complex integer, the tables probably played a prominent part in his investigations of complex integers and biquadratic residues. This would readily explain why \textsc{Gauss} worked on these tables for more than four decades.

The \textit{Tables for Cyclotechny} can also be seen as a large-scale extension of the table mentioned on p.~8 for \textls[120]{calculating logarithms}. To illustrate this, we need only recast slightly a calculation that \textsc{Gauss} made with a different aim. We take the following from Table I:
\[
\begin{array}{r|l}
5257&2\mathord{.}5^2\mathord{.}13\mathord{.}17\mathord{.}41\mathord{.}61\\
9466&29\mathord{.}37^3\mathord{.}61\\
12943&2\mathord{.}5^4\mathord{.}13^3\mathord{.}61\\
34208&5\mathord{.}13^2\mathord{.}17\mathord{.}29\mathord{.}53^2\\
44179&2\mathord{.}13^3\mathord{.}17^2\mathord{.}29\mathord{.}53\\
85353&2\mathord{.}5\mathord{.}13\mathord{.}17\mathord{.}37\mathord{.}41^2\mathord{.}53\\
114669&2\mathord{.}17\mathord{.}37\mathord{.}53^2\mathord{.}61^2\\
330182&5^5\mathord{.}13\mathord{.}29\mathord{.}37\mathord{.}41\mathord{.}61\\
485298&5\mathord{.}13^4\mathord{.}29^2\mathord{.}37\mathord{.}53.
\end{array}
\]

The 9 numbers $a$ have the property that the corresponding $a^2+1$ contain only the 9 prime factors 2, 5, 13, 17, 29, 37, 41, 53, 61. So if we know \Xleaf{en}{orig}{600}{VI 45}\ArithmeticHead{45}{R}{VIII. ON CYCLOTECHNY.}\nobreak{}the logarithms of these 9 primes, we can find those of the 9 numbers $a$ with the help of rapidly converging series.

This example comes from a compilation that \textsc{Gauss} made to find the values of $\MCot$ for the 9 prime factors. He denotes $\MCot(a^2+\varepsilon^2)$ by $(a^2+\varepsilon^2)$ or by $\left[\frac{a}{\varepsilon}\right]$. From
\[
\begin{aligned}
18^2+1&=5^2\mathord{.}13\\
57^2+1&=2\mathord{.}5^3\mathord{.}13\\
239^2+1&=2\mathord{.}13^4
\end{aligned}
\]
\noindent 
he finds (by factoring $18+i$, $57+i$, $239+i$ into their complex prime factors):
\[
\begin{array}{r@{\;}c@{\;}r@{\;}r@{\;}r}
(18)&=&2[2]&-2[5]&-[13]\\
(57)&=&-[2]&+3[5]&-[13]\\
(239)&=&3[2]&&-4[13].
\end{array}
\]
\noindent 
From these he works out $[2]$, $[5]$, and $[13]$, and gets
\[
\begin{gathered}
\relax[2]=12(18)+8(57)-5(239)\\
\text{etc.}
\end{gathered}
\]
\noindent 
Now, since by the above we can also put $[1^2+1]$ or $(1)$ for $[2]$, we have
\[
(1)=\frac{\pi}{4}=12(18)+8(57)-5(239).
\]
\noindent 
By further factorization and elimination he also gets
\[
(1)=\frac{\pi}{4}=12(38)+20(57)+7(239)+24(268).
\]
\noindent 
Thus \textsc{Gauss} has found two new series expansions for calculating $\pi$, a result that, to be sure, is of theoretical interest only. For in practice the series of \textsc{Machin},
\[
(1)=4(5)-(239),
\]
\noindent 
is better, whereas the series of \textsc{Euler},
\[
(1)=(2)+(3),
\]
\noindent 
and that of \textsc{Vega},
\[
(1)=2(3)+(7),
\]
\noindent 
are simpler but converge poorly.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{601}{VI 46}\ArithmeticHead{46}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\noindent\hspace*{\parindent}Nor does it look as though \textsc{Gauss} meant merely to increase the number of series for calculating $\pi$. It is much more likely that here too theorems of number theory come into play. Number theory already plays a part, for instance, in expressing $\MCot\frac{a}{b}$ as an algebraic sum of $\MCot$ values.

For if
\[
\text{I)}\qquad a+bi=(\alpha_1\pm\beta_1i)(\alpha_2\pm\beta_2i)(\alpha_3\pm\beta_3i)\;\mathord{.}\;\mathord{.}\;\mathord{.},
\]
\noindent 
then
\[
\text{II)}\qquad a^2+b^2=(\alpha_1^2+\beta_1^2)(\alpha_2^2+\beta_2^2)(\alpha_3^2+\beta_3^3)\;\mathord{.}\;\mathord{.}\;\mathord{.}
\]
\noindent 
and
\[
\text{III)}\quad \MCot\frac{a}{b}=\pm\MCot\frac{\alpha_1}{\beta_1}\pm\MCot\frac{\alpha_2}{\beta_2}\pm\MCot\frac{\alpha_3}{\beta_3}\mathord{\cdots}.
\]
\noindent 
This gives a simple explanation of the notes reproduced on p.~41.

It is hardly possible to say how far \textsc{Gauss} used for his own purposes the method by which \textsc{Euler}, \textsc{Vega}, and \textsc{Machin} found their series for $\pi$. The idea is to apply the formula
\[
\MCot u\pm\MCot v=\MCot\frac{uv\mp1}{v\pm u}
\]
\noindent 
repeatedly; the same formula can also be used to find a third number from two. For example:
\[
\begin{gathered}
(v)=\left(\tfrac{6}{7}\right)\big|5\mathord{.}17;\qquad
(u)=\left(\tfrac{4}{5}\right)\big|41;\\
\frac{\frac{4}{5}\mathord{.}\frac{6}{7}+1}{\frac{6}{7}-\frac{4}{5}}=\left|\left(\frac{59}{2}\right)\right.;\qquad
\left(\frac{59}{2}\right)\big|\;5\mathord{.}17\mathord{.}41.
\end{gathered}
\]
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{601b}{VI 46b}
\ArithmeticHead{46}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\large \Xplace{en-VI-s10}IX.\par\textls[120]{How \textsc{Gauss} individualized numbers.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}What his investigations in number theory yielded for numerical calculation is of particular interest to us here. \textsc{Gauss} once\begingroup\GPbothways{en-449}\footnote{Letter to \textsc{Schumacher} of 6 January 1842, Werke XII, p.~37.}\endgroup{} remarked that his work in number theory had made him so familiar with many relations between numbers that he always had them at his fingertips. On that occasion he gives two examples: $13\mathord{.}29=377$ and $19\mathord{.}53=1007$, \Xleaf{en}{orig}{602}{VI 47}\ArithmeticHead{47}{R}{IX. HOW GAUSS INDIVIDUALIZED NUMBERS.}\nobreak{}as well as the relations that can in turn be derived from them. What he probably meant was that these results had been permanently impressed on his memory by the particular way he arrived at them, by the frequency with which he encountered them, or finally by the practical use he could make of them. With the first example, $13\mathord{.}29=377$, it presumably happened this way: he probably first came across this relation while studying how to calculate common logarithms. We have already spoken of these studies on p.~7, so here we need only call attention to the fraction
\[
\frac{377}{376}=\frac{13\mathord{.}29}{2\mathord{.}2\mathord{.}2\mathord{.}47}.
\]
\noindent 
In the \textit{Tables for Cyclotechny} he encountered the same relation in a much more striking form:
\[
13=3^2+4;\quad 29=5^2+4,
\]
\noindent 
and hence
\[
13\mathord{.}29=(3\mathord{.}5+4)^2+16=361+16=377.
\]
\noindent 
Perhaps it was the first example, or at least one of the first, that he found by induction, so that it came to mind especially readily; or perhaps, in writing the letter just mentioned, he simply picked it at random from his inexhaustible stock. This relation seems less suited to practical use; even so, in problems like $77\mathord{.}377$ it pays to use the factorization of 377. For $77\mathord{.}377=7\mathord{.}11\mathord{.}13\mathord{.}29=1001\mathord{.}29=29029$. So one can easily work out $377^2$ as well. For $377^2=300\mathord{.}377+77\mathord{.}377=111000$ $+2100+29029=142129$.

The second example, $19\mathord{.}53=1007$, no doubt stayed in \textsc{Gauss}'s memory because it came in handy on so many occasions. For with it one can immediately solve problems like $57\mathord{.}212=3\mathord{.}4\mathord{.}1007$ $=12084$, and others besides. He presumably first came across this relation, too, in his work on common logarithms, namely when he considered the fraction $\frac{1008}{1007}=\frac{2^4\mathord{.}3^2\mathord{.}7}{19\mathord{.}53}$. Another starting point for this relation may \Xleaf{en}{orig}{603}{VI 48}\ArithmeticHead{48}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}\setcounter{footnote}{0}\nobreak{}have been the following observation\begingroup\GPbothways{en-450}\footnote{He probably knew a whole group of products close to 1000. $42\mathord{.}48=2016$; hence $21\mathord{.}48=42\mathord{.}24=12\mathord{.}84=36\mathord{.}28=1008$; $44\mathord{.}46$ $=2024$; hence $22\mathord{.}46=44\mathord{.}23=1012$. Also $51\mathord{.}59=3009$; $17\mathord{.}59=1003$. The other composite numbers close to 1000 simply have to be factored systematically, unless some special trick can again be used. — \textsc{Gauss} looked for such factorizations close to a million as well, as a note on the flyleaf of \textsc{Lambert}'s tables shows: \textit{Analysis of numbers above a million}.}\endgroup:
\[
57\mathord{.}53=50\mathord{.}60+21=3021,
\]
\noindent 
and hence
\[
19\mathord{.}53=1007.
\]
\noindent 
As we saw on p.~27, he was also familiar with $29\mathord{.}41=1189$. He came across this relation, too, on several occasions: $(30-1)(40+1)$ $=1200-20+9$, or $29\mathord{.}41=35^2-6^2$, or finally in cyclotechny as a special case of the formula
\[
(a^2+b^2)(c^2+d^2)=(ac+bd)^2+(ad-bc)^2.
\]
\noindent 
This gives
\[
29\mathord{.}41=(5^2+2^2)(5^2+4^2)=33^2+10^2=30^2+17^2=1189.
\]
\noindent 
This way of individualizing numbers, together with Italian practice, also served him well in many problems in written calculation, particularly in multiplication. If, for instance, he had had to solve the problem (cf. \textsc{Remer}, loc. cit., pp.~120~ff.)
\[
423219\mathord{.}272673,
\]
\noindent 
then, recognizing at once that $2673=2700-27=27\mathord{.}99$, he would have calculated as follows:
\[
\begin{array}{r@{\quad}l}
423219\mathord{.}27\hphantom{0}&(27=9\mathord{.}3)\\\cline{1-1}
3808971\hphantom{0000}&\\\cline{1-1}
114269130000&[x\mathord{.}270000]\\
1142691300&[x\mathord{.}2700]\\\cline{1-1}
115411821300&[x\mathord{.}272700]\\
11426913&[-x\mathord{.}27]\\\cline{1-1}
115400394387.&
\end{array}
\] \Xleaf{en}{orig}{604}{VI 49}\ArithmeticHead{49}{R}{X. CHRONOLOGICAL WORKS.}\setcounter{footnote}{0}\nobreak{}Compare this with the usual way of doing the calculation:
\[
\begin{array}{l}
\hphantom{0}423219\mathord{.}272673\\\hline
\hphantom{0}846438\\
\hphantom{0}2962533\\
\hphantom{000}846438\\
\hphantom{000}2539314\\
\hphantom{0000}2962533\\
\hphantom{00000}1269657\\\hline
115400394387.
\end{array}
\]
\noindent 
We shall return to this example later.

As we have noted more than once, many of the numbers \textsc{Gauss} investigated (sums of series, logarithms, roots, reciprocals, arithmetic-geometric means) were permanently impressed on his naturally extraordinary memory because he examined so many numbers, groups of numbers, and relations between numbers from every side. And when, in evaluating a constant, he came upon a number he already knew, he probably recognized it without even looking at a table. The most famous example is probably the arithmetic-geometric mean of 1 and $\sqrt{2}$, whose value turned out\begingroup\GPbothways{en-451}\footnote{\textit{Diary} No. 98, Werke X, 1, p.~542.}\endgroup{} to be equal to that of $\frac{\pi}{\tilde{\omega}}$, where $\tilde{\omega}$ is the constant that plays the same role for the lemniscatic functions as $\pi$ does for the circular functions.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{604b}{VI 49b}
\ArithmeticHead{49}{R}{X. CHRONOLOGICAL WORKS.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\Needspace{7\baselineskip}\begin{center}\large \Xplace{en-VI-s11}X.\par\textls[120]{Chronological Works.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In the August 1800 issue of the Monatliche Correspondenz zur Beförderung der Erd- und Himmelskunde, edited by Baron von \textsc{Zach}, there is a paper by \textsc{Gauss} on a method of calculating the date of Easter\begingroup\GPbothways{en-452}\footnote{Werke VI, p.~73.}\endgroup. He made the discovery a few months earlier, as entry No. 107 in the \textit{diary}\begingroup\GPbothways{en-453}\footnote{Werke X, 1, p.~547.}\endgroup{} shows:

``About the same time (16 May [1800]) we found an elegant solution to the chronological problem of Easter.''
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{605}{VI 50}\ArithmeticHead{50}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\setcounter{footnote}{0}
\noindent\hspace*{\parindent}As the introduction to that paper makes clear, the chronological problem is one of number theory, not of astronomy. \textsc{Gauss} writes: ``The purpose of this paper is not to discuss the usual method of determining the date of Easter, which can be found in any manual of mathematical chronology and is in itself easy enough once one knows the meaning and use of the technical terms customary in it, \textls[120]{golden number}, \textls[120]{epact}, \textls[120]{paschal limit}, \textls[120]{solar cycle}, and \textls[120]{dominical letter}, and has the necessary auxiliary tables at hand. It is, rather, to give a purely analytical solution to the problem, independent of those auxiliary notions and based solely on the simplest operations of arithmetic.'' The question naturally arises what outside circumstance may have led him to take up this problem.

Did he find the problem in the literature? He might have, for \textsc{Joh. H. Lambert} had already attempted an analytical solution of this kind. The solution appears in the Astronomisches Jahrbuch für das Jahr 1778 under the title \textit{Einige Anmerkungen über die Kirchenrechnung}. \textsc{Lambert} calculates in turn the golden number, from it the epact, and from that the paschal limit, following the church rules in all their cumbersome detail. He follows this with a rule for getting from the paschal limit to the next Sunday. This rule, too, is purely analytical, to be sure, once it has been explained, but it is not practical, and above all it offers no workable route to the Gregorian reform. \textsc{Lambert} realized this himself, for in the paper just mentioned he says the following about the Gregorian calendar:

``A general formula is, for one thing, too lengthy in itself; for another, it ceases to be general to the extent that \textsc{Clavius}, who drew up the Gregorian calendar, himself departed a few times from the general rules on which it was based.''

It is possible that \textsc{Gauss} read this paper and was prompted by it to come up with something better. But a suggestion of \textsc{Brendel}'s\begingroup\GPbothways{en-454}\footnote{Oral communication.}\endgroup{} is much more likely: \textsc{Gauss} wanted to find out the exact \Xleaf{en}{orig}{606}{VI 51}\ArithmeticHead{51}{R}{X. CHRONOLOGICAL WORKS.}\setcounter{footnote}{0}\nobreak{}date of his birth, for which there was probably no written record in his parents' home\begingroup\GPbothways{en-455}\footnote{The entry recording \textsc{Gauss}'s birth in the parish register of St. Catherine's in Braunschweig is reproduced in facsimile in H. \textsc{Mack}'s \textit{C. F. Gauss und die Seinen} (Braunschweig 1927); it reads: 
\par\noindent\hspace*{\parindent}``Master \textsc{Gebhard Diterich Gass}, citizen and street butcher, has by his wife \textsc{Dorothea} née \textsc{Benzen} begotten a son \{on 30 April\} whose godparents are 1) \textsc{Christine Margaretha Friderica Sieversen} 2) Mr. \textsc{Johann Gottlieb Wagenknecht} 3) Mr. \textsc{Georg Carl Ritter}. The child is named: 
\par\centerline{\textsc{Johann Friderich Carl}.''} 
\par\noindent\hspace*{\parindent}The date given here in \{braces\} is written in a smaller hand above the main text of the manuscript; \textsc{Mack} says of it (loc. cit., p. X) that the keeper of the parish register at the time had at first forgotten to give the date of birth and, though he himself added it, by all appearances did so only some time later.}\endgroup, and all his mother could tell him was that he was born in 1777 on the Wednesday before Rogation Sunday. It seems very likely that \textsc{Gauss} used the instructions and auxiliary tables available to him, and that it occurred to him then that a formula derived by number theory could do away with these aids.

\textsc{Gauss} chose not to justify his Easter formula. He excuses omitting the proof in these words\begingroup\GPbothways{en-456}\footnote{Werke VI, p.~75.}\endgroup: ``The analysis by which the above formula is found really rests on principles of higher arithmetic for which I cannot at present refer to any work, and so of course I cannot present it here in all its simplicity .\ .\ ..''

If we want to follow the traces of his reasoning, there are two possible routes: 1) Start from the calendar rules laid down by the Council of Nicaea, or from the Gregorian reform of those rules, and proceed by number theory. 2) Draw up a formula by examining the available tables of Easter dates and paschal limits\begingroup\GPbothways{en-457}\footnote{In chronology the expression ``paschal limit'' means the date of the spring full moon.}\endgroup.

It is very likely that \textsc{Gauss} took the second route at first and only later turned here and there to the first to give his conclusions the force of proof. We shall now try to reconstruct such a route.

We shall first derive a formula for the Julian calendar 
\Xleaf{en}{orig}{607}{VI 52}\ArithmeticHead{52}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}\nobreak{}and then adapt it to the Gregorian calendar. For our observations we use tables of Easter dates and paschal limits that were no doubt available to \textsc{Gauss}.

A quick glance at an Easter table is enough to see that all the Easter dates of the Julian calendar recur in the same order after 532 years. It follows that the date of Easter depends solely on the residues of the year number $(\mathrm{mod}\ 19)$, $(\mathrm{mod}\ 4)$, and $(\mathrm{mod}\ 7)$.

If we denote these residues in order by $a$, $b$, $c$, the date of Easter must then be a function of $a$, $b$, and $c$.

The table of paschal limits is especially simple. These dates recur in the same order after only 19 years and follow a rule that is apparent at once, namely:

If we begin the 19-year cycle with a year that leaves remainder zero when divided by 19, the paschal limit for that year is 5 April, which I shall call 36 March in what follows. For each succeeding year we must either add 19 days or subtract 11 days (since there is an upper and a lower bound for the spring full moon) to find the paschal limit for that year. The table for one such cycle, known as the \textls[120]{Metonic cycle}, is thus:
\begin{center}\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{c|c|c||c|c|c}
Residue $(\mathrm{mod}\ 19)$ & Easter limit & $d$ & Residue $(\mathrm{mod}\ 19)$ & Easter limit & $d$\\
0&36&15&10&46&25\\
1&25&4&11&35&14\\
2&44&23&12&24&3\\
3&33&12&13&43&22\\
4&22&1&14&32&11\\
5&41&20&15&21&0\\
6&30&9&16&40&19\\
7&49&28&17&29&8\\
8&38&17&18&48&27\\
9&27&6&&&
\end{tabular}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}
When we pass to the new cycle we subtract 12 days (instead of 11) to get back to the initial date. This arrangement rests \Xleaf{en}{orig}{608}{VI 53}\ArithmeticHead{53}{R}{X. CHRONOLOGICAL WORKS.}\nobreak{}on the fact that 19 years are nearly an integer multiple of the synodic month. Under the rulings of the Council of Nicaea, Easter falls on the first Sunday after the spring full moon. Accordingly, \textsc{Gauss} builds up the date of Easter $O$ from the paschal limit, which he denotes by $d+21$, and the number of days to the next Sunday, $e+1$. This gives
\[
O=22+d+e.
\]
\noindent 
This notation ensures that $d<30$ and $e<7$. For $d=0$ we get 21 March as the paschal limit, and in the table above we find it at $a=15$ as the earliest limit. For $d=29$ we would get 50 March, but our table shows that 49 March (for $a=7$) is the latest paschal limit. He chose $e+1$ because if the paschal limit falls on a Sunday, we must add 7 days, whereas $e$ can reach only 6.

In the table (p.~52), beside the column of paschal limits, we put a column with the corresponding values of $d$. It is easy to see that these values can also be derived independently of the paschal limits from the first value $d=15$, by adding 19 each time and taking the residue of the result $(\mathrm{mod}\ 30)$. Hence
\[
d\equiv19a+k\; (\mathrm{mod}\ 30),
\]
\noindent 
and from $d=15$ for $a=0$ we see that $k\equiv15$ must hold. Hence the formula:
\[
d\equiv19a+15\; (\mathrm{mod}\ 30).
\]

We now examine how the quantity $e$ depends on the other quantities $a$, $b$, $c$, $d$ that we have introduced. We can eliminate one of the quantities $a$ and $d$, since the formula above links them. We eliminate $a$, for we can use the final Easter formula
\[
O=22+d+e
\]
\noindent 
to determine how $d$ and $e$ depend on one another. To do this we start from the fact that in the year $J+28$ every date falls on the same day of the week as in the year $J$. The congruence
\[
O_J\equiv O_{J+28}\; (\mathrm{mod}\ 7)
\]
must therefore hold. \Xleaf{en}{orig}{609}{VI 54}\ArithmeticHead{54}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}\nobreak{}Since $28=4\mathord{.}7$, $b$ and $c$ have the same values for $J$ as for $J+28$, and of course for $J+\lambda\mathord{.}28$ $(\lambda=1,2,3,\mathord{.}\mathord{.}\mathord{.})$ as well.

Thus for the years $J+\lambda\mathord{.}28$ the residue of $O_{J+\lambda\mathord{.}28}$ modulo seven is independent of $a$ and $d$ once we have fixed the residue of $O_J$ modulo seven, which we shall denote by $\nu$. We therefore have
\[
22+d+e\equiv\nu\; (\mathrm{mod}\ 7),
\]
\noindent 
from which it follows that
\[
e\equiv\nu-22-d\qquad(\mathrm{mod}\ 7),
\]
\noindent 
or
\[
e\equiv\nu+6+6d\; (\mathrm{mod}\ 7).
\]
\noindent 
Here $e$ depends only on the values of $b$ and $c$ for the year $J$ and is certainly independent of $d$. We see, then:
\begin{center}$e$ is a linear function of $d$.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Let us now put together a group of 28 consecutive years, a so-called solar cycle, starting with a year for which $b=0$. Beside each year we write the weekday number of some date; of course, all the weekday numbers in the table refer to that same date.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}c||c||c||c@{}}
\begin{tabular}[t]{@{}c|c@{}}
&\shortstack{Weekday\\number}\\
$J+0$&$n$\\
$J+1$&$n+1$\\
$J+2$&$n+2$\\
$J+3$&$n+3$\\
$J+4$&$n+5$\\
$J+5$&$n+6$\\
$J+6$&$n$\\
$J+7$&$n+1$
\end{tabular}&
\begin{tabular}[t]{@{}c|c@{}}
&\shortstack{Weekday\\number}\\
$J+8$&$n+3$\\
$J+9$&$n+4$\\
$J+10$&$n+5$\\
$J+11$&$n+6$\\
$J+12$&$n+1$\\
$J+13$&$n+2$\\
$J+14$&$n+3$\\
$J+15$&$n+4$
\end{tabular}&
\begin{tabular}[t]{@{}c|c@{}}
&\shortstack{Weekday\\number}\\
$J+16$&$n+6$\\
$J+17$&$n$\\
$J+18$&$n+1$\\
$J+19$&$n+2$\\
$J+20$&$n+4$\\
$J+21$&$n+5$\\
$J+22$&$n+6$
\end{tabular}&
\begin{tabular}[t]{@{}c|c@{}}
&\shortstack{Weekday\\number}\\
$J+23$&$n$\\
$J+24$&$n+2$\\
$J+25$&$n+3$\\
$J+26$&$n+4$\\
$J+27$&$n+5$
\end{tabular}
\end{tabular}\end{center}\nopagebreak[4]
\noindent 
We see that the weekday number increases by 1 if the integer part of one fourth of the new year number stays the same, but by 2 if that integer part increases by 1. The weekday number for the year $J+\lambda$ therefore takes the following form for $\lambda=4k+\nu$ $(\nu=0,1,2,3)$:
\[
n_{J+\lambda}\equiv n_J+\lambda+k\; (\mathrm{mod}\ 7).
\]
\noindent 
We now form the following group: \par
\Needspace{8\baselineskip}\Xleaf{en}{orig}{610}{VI 55}\ArithmeticHead{55}{R}{X. CHRONOLOGICAL WORKS.}
\begin{center}
$\left.\begin{array}{l}J\\J+133\\J+266\\J+399\end{array}\right\}$
\begin{minipage}{.39\linewidth}For these years\newline
$a$ and $c$ have the same\newline values. $d$ too has\newline the same value.\end{minipage}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}
Since $133\equiv21\; (\mathrm{mod}\ 28)$, it follows that
\[
n_{J+133}\equiv n_{J+21}\equiv n_J+21+5\equiv n_J+5\; (\mathrm{mod}\ 7).
\]
\noindent 
This still assumes, of course, that $b_J=0$.

Since $d$ is constant within the chosen group, we have
\[
d_{J+133}=d_J.
\]
\noindent 
Now
\[
n_{J+133}\equiv n_J+5,
\]
\noindent 
so
\[
e_{J+133}\equiv e_J-5\equiv e_J+2\; (\mathrm{mod}\ 7).
\]
\noindent 
That is, if $b$ increases from 0 to 1 (since $133\equiv1\; (\mathrm{mod}\ 4)$), while $a$, $c$, $d$ stay unchanged, $e$ increases by 2. Let us follow the group further:
\[
\begin{gathered}
n_{J+266}\equiv n_{J+42}\equiv n_{J+14}\equiv n_J+14+3\equiv n_J+3\; (\mathrm{mod}\ 7)\\
e_{J+266}\equiv e_J-3\equiv e_J+4\; (\mathrm{mod}\ 7)
\end{gathered}
\]
\noindent 
and
\[
\begin{gathered}
n_{J+399}\equiv n_{J+63}\equiv n_{J+7}\equiv n_J+7+1=n_J+1\; (\mathrm{mod}\ 7)\\
e_{J+399}\equiv e_J-1\equiv e_J+6\; (\mathrm{mod}\ 7).
\end{gathered}
\]
\noindent 
The result: $e$ is a linear function of $b$; specifically,
\[
e\equiv2b+\rho\; (\mathrm{mod}\ 7),
\]
\noindent 
where $\rho$ is independent of $b$. As we know, at $J+532$ the same values recur as at $J$, so $e_{J+532}=e_J$ as well. $b$ has gone back by 3 and $e$ by 6, just as the result we have found would lead us to expect.

Finally we choose the group:
\begin{center}
$\left.\begin{array}{l}J\\J+76\\J+152\\J+228\\J+304\\J+380\\J+456\end{array}\right\}$
\begin{minipage}{.81\linewidth}Here too $d$ has the same value for all year numbers of the group.
The residue modulo seven $c$ increases each time by 6, or, what
amounts to the same, decreases by 1. Now
\[
n_{J+76}\equiv n_{J+20}\equiv n_J+20+5\equiv n_J+4\; (\mathrm{mod}\ 7),
\]
\noindent hence
\[
e_{J+76}\equiv e_J-4\; (\mathrm{mod}\ 7).
\]
\end{minipage}
\end{center}
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{611}{VI 56}
\ArithmeticHead{56}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}Thus when $c$ decreases by 1, $e$ decreases by 4. The same holds as we continue through the group:
\[
\begin{gathered}
n_{J+152}\equiv n_{J+40}\equiv n_{J+12}\equiv n_J+12+3\equiv n_J+1\; (\mathrm{mod}\ 7)\\
e_{J+152}\equiv e_J-1\equiv e_J-8\; (\mathrm{mod}\ 7)\quad\text{etc.}
\end{gathered}
\]
\noindent 
The result: $e$ is a linear function of $c$; specifically,
\[
e\equiv4c+\sigma\; (\mathrm{mod}\ 7),
\]
\noindent 
where $\sigma$ is independent of $c$.

Putting the three results together, we find:
\par\noindent $e$ is a linear function of $b$, $c$, $d$, and in fact
\[
e\equiv2b+4c+6d+\tau\; (\mathrm{mod}\ 7),
\]
\noindent 
where $\tau$ is a constant. We can readily determine this constant either by calculating the weekday of the spring full moon for any year or by taking the Easter date for any year from an Easter table and inserting it in the formulas above. For the year 980, for example, we have $b=0$, $c=0$, $d=14$, $O=42$, hence $e=6$, and thus
\[
6\equiv0+0+84+\tau\; (\mathrm{mod}\ 7).
\]
\noindent 
So $\tau\equiv6$, and the formula in its final form is
\[
e\equiv2b+4c+6d+6\; (\mathrm{mod}\ 7).
\]

We have thus found a method for calculating Julian Easter, in exactly the form \textsc{Gauss} gave it. It has a substantial advantage over \textsc{Lambert}'s formula: it can be adapted not only to the changed conditions of the Gregorian calendar but even to the curious exceptions prescribed for Gregorian Easter.

In making this adaptation we alter only the formulas for $d$ and $e$ a little; everything else stays the same. Following \textsc{Gauss}, we get
\[
d\equiv19a+M\; (\mathrm{mod}\ 30)
\]
\noindent 
and
\[
e\equiv2b+4c+6d+N\; (\mathrm{mod}\ 7).
\]
\noindent 
The values of $M$ and $N$ are constant over a century; they undergo certain changes only in passing from one century to the next. The change in $N$ is due to what is called the \textls[120]{solar equation of the epact}, introduced in the \Xleaf{en}{orig}{612}{VI 57}\ArithmeticHead{57}{R}{X. CHRONOLOGICAL WORKS.}\nobreak{}Gregorian reform. This has the effect that, because the leap day is omitted in the years 1700, 1800, 1900, 2100, .\ .\ .\ . the epact decreases by 1 (a jump in the epact), and the date of the spring full moon accordingly shifts one day later. The change in $M$ is also affected by this solar equation, but in addition by the \textls[120]{lunar equation}. This quantity arises from the fact that the 19-year Metonic cycle is not exactly an integer multiple of the synodic month: after such a cycle the epact has become $0{,}0609$ days too small, that is, the actual new moon now comes $0{,}0609$ days earlier than the calculated \textls[120]{ecclesiastical} new moon. After $16{,}42$ such cycles the error would have grown to a full day, and so after $16{,}42\mathord{.}19=312$ years the epact would have had to be increased by 1 to restore agreement. This has been done only since the Gregorian reform, and in such a way that the epact is increased by 1 every 300 years. The century years chosen are those in which the number of hundreds is divisible by 3, thus 1800, 2100, and so on. This increase in the epact owing to the lunar equation moves the paschal limit one day earlier, whereas the decrease in the epact owing to the solar equation moves it one day later. These are the facts of chronology on which the calculation of $M$ and $N$ is based.

Following \textsc{Gauss}, let us denote the number of hundreds in a given century by $k$ and make up the number $M$ in the Easter formula from the two summands $k$ and $\nu$. Let us then write the values of $k$ from 15 to 24 one under the other, and beside each $k$ put the corresponding value of $M$, allowing for the solar and lunar equations. In the next column we write the corresponding values of $\nu$, and beside these the values $p$ and $q$, which are the integer parts of $\frac{k}{4}$ and $\frac{k}{3}$. For the first of these integer parts changes every 4 years and the second every 3 years; the
\begin{center}\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|l|c|c|c}\hline\hline
$k$&\multicolumn{1}{c|}{$M$}&$\nu$&$p$&$q$\\\hline\hline
15&$22\hphantom{{}+0-0}=22$&7&3&5\\
16&$22+0-0=22$&6&4&5\\
17&$22+1-0=23$&6&4&5\\
18&$23+1-1=23$&5&4&6\\
19&$23+1-0=24$&5&4&6\\
20&$24+0-0=24$&4&5&6\\
21&$24+1-1=24$&3&5&7\\
22&$24+1-0=25$&3&5&7\\
23&$25+1-0=26$&3&5&7\\
24&$26+0-1=25$&1&6&8
\end{tabular}\end{center}
\Xleaf{en}{orig}{613}{VI 58}\ArithmeticHead{58}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\setcounter{footnote}{0}\nobreak{} effect of the solar equation is that every 4 years there is \textls[120]{no} change, and that of the lunar equation is that every 3 years there is a change. We see at a glance that $\nu+p+q=15$ and hence that \textsc{Gauss}'s formula is correct:
\[
M=k+15-p-q.
\]
\noindent 
The value $M=22$ for $k=15$ is easy to find if we look, for $k=15$, for a year in which Easter fell on its earliest possible date (22 March). That was 1598. In that case we must have had $d=e=0$, from which we readily find $M=22$ and $N=2$.

For $N$ we get the following table:
\begin{center}\setlength{\tabcolsep}{5pt}\GaussNewcommand{\arraystretch}{1.15}
\begin{tabular}{c|l|c}\hline\hline
$k$&\multicolumn{1}{c|}{$N$}&$p$\\\hline\hline
15&2&3\\
16&$2+0=2$&4\\
17&$2+1=3$&4\\
18&$3+1=4$&4\\
19&$4+1=5$&4\\
20&$5+0=5$&5\\
21&$5+1=6$&5\\
22&$6+1=7$&5\\
23&$7+1=8$&5\\
24&$8+0=8$&6
\end{tabular}\end{center}\nopagebreak[4]
\noindent 
Here we see at once that
\[
\begin{gathered}
k-N-p=10\\
N=k-p-10,
\end{gathered}
\]
\noindent 
or, since all we need is the residue of $N$ $(\mathrm{mod}\ 7)$,
\[
N\equiv k-p+4\; (\mathrm{mod}\ 7).
\]

This completes the derivation of the general rule. The only point one might still add is that at first \textsc{Gauss} took no account of a more exact rule. For if the lunar equation is taken into account every 300 years rather than every 312, the correction will have been applied 8 times after only 2400 years, whereas that many corrections suffice for nearly 2500 years. When \textsc{Français} (1813) and \textsc{Tittel} (1816) drew his attention to this, he corrected the original version as follows:

``$p$ is determined as the quotient on dividing $8k+13$ by 25''\begingroup\GPbothways{en-458}\footnote{Werke VI, p.~73, at the end.}\endgroup.
\par\noindent Why, one might ask, did \textsc{Gauss} not choose the more exact way of determining $p$ from the start? There are two possible explanations. The first is that in devising his formula he paid no attention, or as little as possible, to the rules for calculating epacts, and that here, too, he read the formula off the tables. The other, and surely the likelier, is that the distant centuries \Xleaf{en}{orig}{614}{VI 59}\ArithmeticHead{59}{R}{X. CHRONOLOGICAL WORKS.}\setcounter{footnote}{0}\nobreak{}did not matter to him, because he was convinced that the Gregorian reform, too, would not last forever. He also gives expression to this thought at the end of his paper \textit{Noch etwas über die Bestimmung des Osterfestes} (Werke VI, pp.~82~ff., Braunschw. Magazin, 12 September 1807).

We still have to take account of the two peculiar exceptions, and for \textsc{Gauss} it may have been particularly tempting to express the two arbitrary rules about where Easter can fall in terms of number theory.

One rule can be put briefly: 25 April is the latest possible date for Easter. Julian Easter satisfies this rule automatically, since 49 March is the latest paschal limit. The formula for the Gregorian calendar, on the other hand, does not satisfy it automatically, since $M$ is no longer constant. But all we need is the following formulation, proposed by \textsc{Gauss}\begingroup\GPbothways{en-459}\footnote{Werke VI, p.~79.}\endgroup{}: ``If the calculation gives 26 April as the date of Easter, then Easter actually falls on 19 April'', a case that occurred in 1609 and will recur in 1981\begingroup\GPbothways{en-460}\footnote{In Werke VI, p.~79, line 11, 1989 is given in error for 1981; the correct year is found, for example, ibid., p.~85, line 15 from the bottom.}\endgroup{}.

The second arbitrary rule is more complicated: the spring full moon may not fall on the same day twice in a Metonic cycle. This rule, too, may have been prompted by the fact that in the Julian calendar this condition was automatically met, whereas in most cycles some Easter dates occur twice. By Metonic cycles in the Gregorian calendar, of course, we must mean only cycles that contain no transition to a new century at which $\nu$ is different from zero; otherwise duplicate dates could not be avoided. Let us write out one such cycle in general form. Beside each $a$ we put the corresponding value of $d$, and since $d+21$ represents the paschal limit, a duplicate paschal limit also means a duplicate value of $d$.
\begin{center}\setlength{\tabcolsep}{7pt}\GaussNewcommand{\arraystretch}{1.12}
\begin{tabular}{c|l}\hline\hline
$a$&\multicolumn{1}{c}{$d$}\\\hline\hline
0&$d_0$\\
1&$d_0+19$\\
2&$d_0+8$\\
3&$d_0+27$\\
4&$d_0+16$\\
5&$d_0+5$\\
6&$d_0+24$\\
7&$d_0+13$\\
8&$d_0+2$\\
9&$d_0+21$\\
10&$d_0+10$\\
11&$d_0+29$\\
12&$d_0+18$\\
13&$d_0+7$\\
14&$d_0+26$\\
15&$d_0+15$\\
16&$d_0+4$\\
17&$d_0+23$\\
18&$d_0+12$
\end{tabular}\end{center}
\par
\Needspace{3\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{615}{VI 60}
\ArithmeticHead{60}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\noindent\hspace*{\parindent}We see that
\[
\begin{gathered}
d_{11}=d_0-1\\
d_{12}=d_1-1\\
\mathord{.}\quad\mathord{.}\quad\mathord{.}\quad\mathord{.}\quad\mathord{.}\quad\mathord{.}\quad\mathord{.}\\
d_{18}=d_7-1,
\end{gathered}
\]
\noindent\hspace*{3em}
and in general\quad $d_{\nu+11}=d_\nu-1$.

It follows that $d=18$, the only value that can occur twice (once in the ordinary way and once when the value 19 is pushed down by 1), may occur only for $a>10$ if the $d$ eleven places back is to have the value 19 and thus have to be pushed down to 18\begingroup\GPbothways{en-461}\footnote{For the first exception is stated in the Gregorian rules as follows: the spring full moon can fall no later than 18 April. So if the calculation gives 19 April, the date must be moved back by one day.}\endgroup.

This brings us to the arithmetical rule: if the calculation gives 25 April as the date of Easter, and $a>10$ and $d=28$ (hence $e=6$), then take 18 April.

\textsc{Gauss} gave this rule a somewhat different form. We find it already in his first publication, where (Werke VI, p.~79) it reads as follows:

``If the calculation gives $d=28$, $e=6$, and if in addition $11M+11$, divided by 30, leaves a remainder less than 19, then Easter falls not on 25 April, as the calculation indicates, but on 18 April.''

Why does \textsc{Gauss} choose this curious formulation when the one developed above is, first, much more natural and, second, more practical to use? It seems that he meant to sift out the centuries in which the second exception does not arise at all. For in the passage just quoted he goes on to say: ``It is easy to see that this case can occur only in those centuries in which $M$ has one of the following eight values:
\[
2,\ 5,\ 10,\ 13,\ 16,\ 21,\ 24,\ 29.\text{''}
\]

Let us first show that the conditions $d=28$ and $a>10$ are equivalent to $d=28$ and $11M+11<19\; (\mathrm{mod}\ 30)$.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{616}{VI 61}\ArithmeticHead{61}{R}{X. CHRONOLOGICAL WORKS.}
\setcounter{footnote}{0}
\noindent\hspace*{\parindent}By definition
\[
d\equiv19a+M\; (\mathrm{mod}\ 30),
\]
\noindent 
and since we require $d=28$, we have
\[
28\equiv19a+M\; (\mathrm{mod}\ 30),
\]
\noindent 
or
\[
M\equiv28-19a\equiv28+11a\; (\mathrm{mod}\ 30).
\]
\noindent 
This gives
\[
11M+11\equiv19+a\; (\mathrm{mod}\ 30).
\]
\noindent 
Now as $a$ runs from 0 to 10, the residue of $11M+11$ modulo 30 runs from 19 to 29. For all the other values of $a$, then, this residue is less than 19, which proves the connection.

The values of $M$ corresponding to
\[
a=11,\ 12,\ 13,\ 14,\ 15,\ 16,\ 17,\ 18
\]
\noindent 
are
\[
M=29,\ 10,\ 21,\ 2,\ 13,\ 24,\ 5,\ 16,
\]
\noindent 
and \textsc{Gauss} arranged them by size in the statement above. With the formula
\[
M\equiv15+k-p-q\; (\mathrm{mod}\ 30)
\]
\noindent 
we can now easily do the sifting indicated above. We find that the second exception can occur for $k=19,\ 20,\ 21$, and then not again until $31,\ 32,\ 33$; it cannot occur for $k=16,\ 17,\ 18$ or for $k=22,\ .\ .\ .,\ 30$.

Although \textsc{Gauss} gives both exceptions quite correctly in his \textls[120]{first} publication, strangely enough in a later account\begingroup\GPbothways{en-462}\footnote{Astron. Jahrb. f. d. J. 1814, Berlin 1811, p.~273, Werke XI, 1, p.~199.}\endgroup{} he puts the second case in a simpler form, but not the correct one. He says:

If the calculation in the Gregorian calendar puts Easter on 25 April, always take the 18th\begingroup\GPbothways{en-463}\footnote{\textsc{Delambre} makes the same mistake; cf. A. \textsc{Loewy}'s \textit{Bemerkung}, Werke XI, 1, p.~200.}\endgroup.

Easter falls on 25 April only once in the 19th century, in 1886, and only once in the 20th as well, in 1943. \Xleaf{en}{orig}{617}{VI 62}\ArithmeticHead{62}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}\setcounter{footnote}{0}\nobreak{}It is possible that \textsc{Gauss} made a quick calculation and found no year in those two centuries when Easter fell on 25 April, and so ventured to state the simpler rule, especially since in the article mentioned he meant to give ``an easy method'' for ``determining the date of Easter''.

After \textsc{Gauss} had solved this chronological problem ``elegantly'', he was drawn to a very similar problem, namely how to determine the date of the Jewish Passover by number theory alone. He solved it about a year later. We find an entry about it in the diary (No. 117) dated 1 April 1801\begingroup\GPbothways{en-464}\footnote{Werke X, 1, p.~560.}\endgroup.

``In those same days we showed how to determine the date of the Jewish Passover by a new method.''

He published this \textls[120]{Passover formula} in the Monatliche Correspondenz as well, in the May 1802 issue\begingroup\GPbothways{en-465}\footnote{Werke VI, p.~80.}\endgroup. In this case, too, he expressly notes\begingroup\GPbothways{en-466}\footnote{Werke VI, p.~86.}\endgroup{} that with it

``a purely arithmetical rule is given for calculating the Passover, and its use requires no further knowledge of how the Jewish calendar is arranged.''

We find nothing in the posthumous papers on calculating the date of Passover, though they do contain\begingroup\GPbothways{en-467}\footnote{Werke XI, 1, p.~215.}\endgroup{} brief notes on the calculation, more important for chronology, of the ``new moon of Tishri'' for each Jewish year $A$, a date that also serves as the basis for the date of the preceding Passover.

These notes show that \textsc{Gauss} started from the ``Molad Tohu'', that is, the new moon of Tishri in year 1 of the Jewish era, and found the number of days that had elapsed from that point to the new moon of Tishri in year $A$. The only question of interest from the standpoint of number theory is how many intercalary months there are in these $A$ years. To find this number \textsc{Gauss} starts by observing a rule for the distribution of the 7 intercalary months among the 19 years of a Metonic cycle. He finds that of the 19 successive groups of 8 years each (1 to 8; 9 to 16; 17 to 5; 6 to 13; 13 to 1; 2 to 9, etc.) \Xleaf{en}{orig}{618}{VI 63}\ArithmeticHead{63}{R}{XI. CONCLUDING CONSIDERATIONS.}\setcounter{footnote}{0}\nobreak{}only one group (9–16) contains 2 leap years, and all the rest contain 3. How he probably derived the required number from this is explained in \textsc{Loewy}'s remarks on the surviving fragments of the calculation\begingroup\GPbothways{en-468}\footnote{Werke XI, 1, pp.~216~ff.}\endgroup.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{618b}{VI 63b}
\ArithmeticHead{63}{R}{XI. CONCLUDING CONSIDERATIONS.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{1}
\GaussNewcommand{\MSecondsComma}{\mathord{\overset{\scriptscriptstyle\prime\prime}{,}}}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s12}XI.\\[3pt]\textls[120]{Concluding Considerations.}\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}In the extensive numerical calculations that \textsc{Gauss} carried out from his earliest youth well into old age, generally without help, there were bound to be mistakes, and we have already noted at several points that \textsc{Gauss} made a mistake in a calculation or partly crossed out a result and changed it. In considering these errors we must distinguish two periods, one covering \textsc{Gauss}'s youth, the other his later years.

In his formative years, when, as we have seen, he generally went at problems by calculation and by working at calculation equipped himself both for deeper study and for practical work, we are struck by his astonishing sureness in numerical calculation. It kept the number of errors remarkably low given the mass of material he worked through. One might therefore suppose that at the time he guarded against errors by \textls[120]{check calculations}.

On pp.~15~ff. we gave a calculation from his formative years that might be called a check calculation. But even in that example it is clear that checking was most probably not the main purpose of the work. We have also seen that, for instance, he made no check calculations in his tables of quadratic residues, and none, or at least none that were adequate, in the \textit{Tables for Cyclotechny}. And since, as we shall see, he avoided check calculations in later years too\begingroup\GPbothways{en-469}\footnote{We should not leave unmentioned that he calculated both the special and the general perturbations of Pallas twice, probably not so much to use more accurate elements the second time as to check that the results were correct. It would obviously have been simpler to carry out the calculation once and check for arithmetic errors as he went. But nowhere did he make such a check.}\endgroup, we may assume that he was not particularly fond of them in his youth either.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{619}{VI 64}\ArithmeticHead{64}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\setcounter{footnote}{0}
\noindent\hspace*{\parindent}His memorable critique of \textsc{Vega}'s \textit{Thesaurus Logarithmorum} shows how admirably adept he was at carrying out check calculations on the largest scale when it mattered. He established with great ingenuity that, of the 68038 logarithms in this work, no fewer than 47746 could be expected to be inaccurate\begingroup\GPbothways{en-470}\footnote{Werke III, pp.~257–264.}\endgroup. We also find occasional check calculations in the \textit{Calculus numerico-exponentialis} already mentioned and in his work on finding the arithmetic-geometric mean, but these usually serve mainly to compare different methods for their scope and practical usefulness. That in general he did \textls[120]{not} use them is clear from the fact that it is precisely here that F. \textsc{Goldscheider} has shown a number of results to be wrong\begingroup\GPbothways{en-471}\footnote{As a check \textsc{Goldscheider} carried out each calculation by several methods.}\endgroup.

By and large, even in his youth he did without \textls[120]{exact} checks. Yet his mastery of calculation by estimation is beyond anything one might expect, and here his innate feel for how to round the numbers he is working with helps him just as much as his highly developed ability to individualize numbers.

Nor should we overlook that certain habits made him much less liable to error than someone who calculates by a set routine. A great many arithmetic errors occur when a fairly large number of terms are added, probably because there is no chance to pause in the middle of adding up a column of digits. \textsc{Gauss} knew how to break up and arrange a calculation so that he seldom had to add more than two numbers. Many of the examples of calculation that we have reproduced from his posthumous papers show this; cf. also the multiplication worked out above on p.~48.

That he carries out additions of this kind, and all subtractions too, from left to right is a peculiarity he discusses in detail \Xleaf{en}{orig}{620}{VI 65}\ArithmeticHead{65}{R}{XI. CONCLUDING CONSIDERATIONS.}\setcounter{footnote}{0}\nobreak{}in a letter to \textsc{Schumacher}\begingroup\GPbothways{en-472}\footnote{Of 3 October 1844, Werke XII, p.~38; cf. A. \textsc{Galle}'s paper \textit{Gauss als Zahlenrechner}, Materialien für eine wissenschaftliche Biographie von \textsc{Gauss}, part IV, 1918, pp.~10, 11.}\endgroup; it also protects him from arithmetic errors by making the figures easier to write down.

Finally, we may safely assume that his immense tables gave him various ways to check the results of his calculations quickly.

In his later work, by contrast, \textls[120]{a great many arithmetic errors} crept in, particularly in the geodetic work and above all in the astronomical work.

\textsc{Brendel} gives a detailed list\begingroup\GPbothways{en-473}\footnote{Cf. \textsc{Galle}, loc. cit., p.~13.}\endgroup{} of the discrepancies in the numerical calculations of the \textit{Theoria motus}, Werke VII, pp.~281~ff. In Werke IX \textsc{Krüger} likewise lists the discrepancies throughout his notes, and \textsc{Schering} has pointed out inaccuracies in the annuity calculations in Werke IV, p.~188. A few slips in the \textit{Bestimmung des Breitenunterschiedes} (Werke IX, pp.~1~ff.) were discovered in \textsc{Gauss}'s own lifetime\begingroup\GPbothways{en-474}\footnote{Cf. the following passages from the letters: \textsc{Gauss} to \textsc{Schumacher}, 4 May 1829. ``.\ .\ . He [Dr. \textsc{Schmidt}] then brought me figures that differed from mine, but added by way of explanation that the figures printed in the \textit{Best. des Br. Untersch.} were slightly off owing to a small error in the calculation.\ .\ .\ .'' 
\par\hspace*{1em}\textsc{Gauss} to \textsc{Schumacher}, 30 April 1830. ``.\ .\ . To give you greater confidence in \textsc{Schmidt}'s calculation, let me mention that he calculated the two principal elements of the earth's dimensions four times; but only once did he do the calculation over because of an arithmetic error. Namely 
\par\hspace*{2em}1. Figures in my \textit{Breitenbestimmung etc.} 
\par\hspace*{3em}These had contained an arithmetic error, which he later corrected, .\ .\ .''}\endgroup.

To explain this, we may begin with the fact that \textsc{Gauss} \textls[120]{calculated unusually fast}. This is shown\begingroup\GPbothways{en-475}\footnote{Cf. \textsc{Galle}, loc. cit., p.~9.}\endgroup{} most clearly by his \textit{Journal über die Rechnungen an den Pallasstörungen} (Werke VII, pp.~605~ff.). After the discovery of Vesta he found the first elements of this planet in only 10 hours of work (Werke VI, p.~288).

Another reason is that he was overburdened with professional duties and undertook investigations on such a scale that they far exceeded what one person, even a \textsc{Gauss}, could manage. In the 
\Xleaf{en}{orig}{621}{VI 66}\ArithmeticHead{66}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\setcounter{footnote}{0}\nobreak{}extracts from his correspondence given below in the appendix, we find characteristic evidence of this\begingroup\GPbothways{en-476}\footnote{Letters from \textsc{Bessel} to \textsc{Gauss} of 8 and 19 September 1805 and from \textsc{Gauss} to \textsc{Bessel} of 7 October 1805, \textit{Briefwechsel Gauss-Bessel}, 1880, pp.~17–21.}\endgroup.

Besides the errors we have discussed so far, one peculiarity stands out that would seem impossible in a man so outstanding in theory and in practice alike, and overburdened with work into the bargain.

He calculates with decimals he has no need of. In particular, he gives just as many places after the comma in the logarithms of small numbers as in those of large ones, though in this case errors in the last decimals make no difference. Of course, it is not always just the last decimals that are wrong here; sometimes the important leading places are wrong as well.

\textsc{Gauss} took account of values for the perturbations of Pallas (Werke VII, p.~543 and elsewhere\begingroup\GPbothways{en-477}\footnote{Cf. the letters from \textsc{Nicolai} to \textsc{Gauss}, Werke VII, pp.~579–586.}\endgroup) down to $0\MSecondsComma1$ and gave them to $0\MSecondsComma01$. This accuracy too is illusory, since the neglected perturbations of higher order may well approach a minute of arc.

\textsc{Gauss} calculated the \textit{Tabulae novae motus parabolici} (Werke VII, pp.~357~ff.\begingroup\GPbothways{en-478}\footnote{Cf. \textsc{Brendel}'s remarks, ibid., p.~374.}\endgroup) to 5 decimal places of a second of arc, though 3 would have been enough for the interpolation to be correct to 2 decimal places. It must be borne in mind, though, that if the 3rd decimal is a 5, a further calculation may be needed to decide how to round. In any case, it would have been enough to give the table to whole seconds of arc.

It is also striking that \textsc{Gauss} calculated this table, like a number of others, at fairly wide intervals, so that in fact the interpolation is the main part of the work. He calculated the table we have just discussed (Werke VII, p.~357) at intervals of 200 in the argument and meant to print it to $\relax{}^{1}\!/\!_{1000}$\begingroup\GPbothways{en-479}\footnote{Cf. the remarks in the same place.}\endgroup. What a dreadful interpolation!

Similar observations have been made about his geodetic work. \textsc{Frischauf} puts it as follows in a letter to \textsc{Brendel}: [\textit{Excerpt from the letter omitted, VI, pp.~66--67.}]
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{622}{VI 67}\ArithmeticHead{67}{R}{XI. CONCLUDING CONSIDERATIONS.}
\setcounter{footnote}{0}
\noindent[\textit{References to the omitted letter excerpt, VI, p.~67.}]\begingroup\GPbothways{en-480}\footnote{Werke IV, p.~330, Ostw. Klass. 177, p.~67.}\endgroup\,\begingroup\GPbothways{en-481}\footnote{Werke IV, p.~272, Ostw. Klass. 177, p.~15.}\endgroup\par

In his \textit{Elemente der Theorie des Erdmagnetismus} (Werke V, pp.~150~ff.), \textsc{Gauss} comments\begingroup\GPbothways{en-482}\footnote{Cf. \textsc{Galle}, loc. cit., p.~13.}\endgroup{} on the excessive precision he used in this very work: ``To anyone versed in calculation it goes without saying that these fractions have no value in themselves, since we are still far from being able to determine even the whole units reliably; but it is important to compare the observations precisely with one and the same fixed system of elements, and there was no reason to change what the calculation had given, since leaving out the decimal fractions would make the comparison calculations no easier at all.''

It is clear that such a cumbersome procedure took up even more of his already scant time, although he occasionally denies it\begingroup\GPbothways{en-483}\footnote{He maintains that, with his way of calculating, it makes little difference if he works out a string of extra places. He is probably alluding to his method of division, which we explained above on pp.~9~f.
}\endgroup.

We must still mention\begingroup\GPbothways{en-484}\footnote{Cf. A. \textsc{Galle}, loc. cit., pp.~4, 7.}\endgroup{} the help he received in his extensive calculations. For the perturbation calculations (for tables of the perturbations of Pallas, \textsc{Gauss} thought 6 to 8 calculators necessary) and the auxiliary tables for calculating the magnetic forces, he enlisted the help of several astronomers (\textsc{Westphal}, \textsc{Encke}, \textsc{Nicolai}, \textsc{Goldschmidt})\begingroup\GPbothways{en-485}\footnote{Cf. Werke VII, p.~602 and V, pp.~152, 177.}\endgroup. We may also mention the help \textsc{Bessel}\begingroup\GPbothways{en-486}\footnote{Cf. the letters of 21 and 29 December 1804, \textit{Briefwechsel Gauss-Bessel}, 1880, pp.~1–3.}\endgroup{} gave by calculating the places of the sun and the coefficients in the expansion of the reciprocal of the distance between two celestial bodies.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{623}{VI 68}\ArithmeticHead{68}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\setcounter{footnote}{0}
\noindent\hspace*{\parindent}It is hard to tell what \textsc{Gauss}'s attitude would have been toward the use of \textls[120]{mechanical} aids from the favorable testimonial he gave the inventor of a model of a calculating machine, Professor \textsc{Schiereck} (Werke X, 1, p.~6).

When he was offered the help of the expert calculator \textsc{Dase}, he flatly declined: of the many large calculations he had done in his life, he could scarcely recall a case in which someone with nothing but mechanical skill in calculation could have been of any use to him. When pressed further, he pointed \textsc{Dase} to a field in which sustained calculation could still fill a considerable gap, namely finding the primes in the \textls[120]{7th, 8th, and 9th millions}, which had not yet been done\begingroup\GPbothways{en-487}\footnote{Cf. the letters printed in Werke XII, pp.~39–48, and the letter from \textsc{Gauss} to \textsc{Encke} reproduced below in the appendix [4.].}\endgroup.

Nor did he overlook \textls[120]{graphical methods}. In a letter to \textsc{Gerling} dated 29 May 1851, in assessing \textsc{Klinkerfues}, who had joined him as an assistant, he mentions an elegant graphical construction for solving the main equation in the calculation of a planet's orbit, an equation of the form
\[
a\mathord{.}\sin^4 z=\sin(z+b).
\]

To sum up, we may say that, on the whole, it was probably his work as an observing astronomer and as a geodesist in the field, work that trained assistants unfortunately did not take off his hands, that kept him from carrying out and checking his large-scale calculations with the quiet he needed. \textsc{Gauss} often complains of this, too, and even more of the fact that these things, along with his teaching, rob him of his best time and the right frame of mind for sustained work\begingroup\GPbothways{en-488}\footnote{\textsc{Gauss} to \textsc{Olbers}, 13 February 1821, excerpt in the appendix [5.].}\endgroup. — For it was in the very field in which he had opened up new paths with his \textit{Disquisitiones arithmeticae} that he had immense plans, which he hinted at here and there in his correspondence. Thus when \textsc{Olbers} urged him to tackle the great problem of \textsc{Fermat}, he said\begingroup\GPbothways{en-489}\footnote{See Werke X, 1, p.~75.}\endgroup{} that he hoped to develop a theory from \Xleaf{en}{orig}{624}{VI 69}\ArithmeticHead{69}{R}{XI. CONCLUDING CONSIDERATIONS.}\setcounter{footnote}{0}\nobreak{}which \textsc{Fermat}'s theorem would follow as a quite insignificant corollary. But what he himself had foretold with foreboding in the letter to \textsc{Olbers} just mentioned (appendix [5.]) did come to pass: some of his work in number theory is lost to us, and with it the chance to investigate how far its results influenced his methods of numerical calculation.

To sum up briefly once more, what we have seen suggests the following course for \textsc{Gauss}'s development as a calculator:

In early youth, playing with the arithmetic-geometric mean and trying to find the law governing the distribution of the primes. The result: considerable skill in addition\begingroup\GPbothways{en-490}\footnote{By his own account (letter to \textsc{Olbers} of 7 January 1815, quoted in \textsc{Galle}, loc. cit., p.~12), he can go straight to the entry in a table for the sum of two given numbers without having the sum itself before him. We gave a simple example in the footnote on p.~14.}\endgroup, multiplication, extracting roots, and breaking up large numbers into sums of squares and thus also into prime factors.

Next he puts the skill he has acquired to use in drawing up tables: squares, a table of decimal fractions, logarithms, the beginnings of cyclotechny, and so on. The result: a still greater facility in numerical calculation, in evaluating infinite series (roots, logarithms, and so on), and in factoring large numbers or recognizing them as prime; a wealth of number-theoretic properties, the basis of the \textit{Disquisitiones}.

The incomparable wealth of ideas that he draws, from 1795 on, from studying \textsc{Lagrange}, \textsc{Legendre}, and above all \textsc{Euler}, deepens his understanding of number theory and sharpens his skill in calculation in equal measure.

He now puts his highly developed skill in numerical calculation to use, with wonderful success, in discovering mathematical laws empirically in the most diverse fields, as well as in his practical work as an astronomer, physicist, and geodesist.

The results in pure mathematics discovered by induction are proved through hard work, but that work takes time, and once he has taken on his all too time-consuming posts, he has only a limited amount of it to give.
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{625}{VI 70}\ArithmeticHead{70}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\setcounter{footnote}{0}
\noindent\hspace*{\parindent}From this point on, then, the tracks of this giant in the realm of numbers grow fainter and fainter, and it will be hard to follow them farther. But this much we can say for certain: the interplay that already marks his formative years (observations made in numerical calculation, inquiry into the reasons for what he observed, discovery of theorems in number theory, use of these theorems to simplify numerical calculation, then new observations based on that, and so on) continued well into his old age\begingroup\GPbothways{en-491}\footnote{That \textsc{Gauss} retained into old age the pleasure in calculation that marked him as a boy and a young man is clear from a piece only recently found among his posthumous papers (Werke XII, p.~10). In 1852 \textsc{Gauss} happened to take up a riddle whose solution led to an equation of degree 5; but only positive integer solutions were of use. Two solutions were easy to spot, and after the corresponding factors had been removed, the following cubic equation remained:
\[
x^3+180x^2+366x+182=0.
\]
\noindent 
Although this equation plainly cannot have any more positive roots, \textsc{Gauss} solved it all the same—and with extraordinary skill—and found the roots to 7 decimal places.}\endgroup; not only his profession but also his natural inclination brought him back time and again to the pure numerical calculation from which he had once set out and to which he owed so many of his finest discoveries. So he touched the ground again and again, and each time he touched it he drew fresh strength.
\par
\Needspace{8\baselineskip}\endgroup
\begingroup\Xleaf{en}{orig}{625b}{VI 70b}
\ArithmeticHead{70}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\GaussNewcommand{\thefootnote}{\arabic{footnote})}\setcounter{footnote}{0}
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s13}\hypertarget{en-letters}{}\zlabel{en-letters}\textls[120]{Appendix.}\end{center}\nopagebreak[4]
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s14}[1.]\\[3pt]
\textsc{Bessel} to \textsc{Gauss}. Bremen, 8 Sept. 1805.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . ``I have already made a little start on the calculations. The logarithms of the fractions you sent me are wrong in a few cases:
\[
\begin{array}{rclcl}
\log\dfrac{1}{528}&\text{must be}&7{,}2773661&\text{instead of}&7{,}3151546\\[5pt]
\log\dfrac{121}{120}&\text{must be}&0{,}0036041&\text{instead of}&0{,}0036042\\[5pt]
\log\dfrac{49}{48}&\text{must be}&0{,}0089548&\text{instead of}&0{,}0089549\\[5pt]
\log\dfrac{9}{8}&\text{must be}&0{,}0511525&\text{instead of}&0{,}0511225.
\end{array}
\]
\par
\Needspace{3\baselineskip}\Xleaf{en}{orig}{626}{VI 71}\ArithmeticHead{71}{R}{APPENDIX.}
\noindent\hspace*{\parindent} The last logarithm was simply copied wrong; it is already correct in the example you sent me. I point out these discrepancies because they might affect the calculations you have kept for yourself; evidently, in place of $\log 528$ you used $\log 484$.'' . . .
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s15}[2.]\\[3pt]
\textsc{Bessel} to \textsc{Gauss}. Bremen, 19 September 1805.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}Enclosed, my most esteemed friend, you will find a table containing the coefficients you entrusted me with calculating. I would only add that I left the second column entirely as you calculated it, and that the figures written in red are from my calculation. Only once (at $30^0\,12'$) did I take the mean of your result and mine, for only there was there a difference of 2 or nearly $2\frac{1}{2}$ in the last decimal place. If one or two units in the last digit matter to you, I suggest you check your calculation for this value of $W$. For the rest, I believe the coefficients are correct, though this can be true only so far as we neglect the accumulation of small errors in the logarithms of $\frac{1}{1+f^2}$ or in $2\log\cos W$, which is bound to show up in the higher coefficients. If ever again, my honored friend, you have a calculation you would be glad to be spared, you have only to ask me; I am amply repaid for the little trouble by the thought of working for you, and then also by the letter you will write me about it, even if it is only half as instructive as the last. . . .

[An enclosure contains the table of coefficients for expanding $(a^2+a'^2-2aa'\cos\varphi)^{-\frac{1}{2}}$ into an infinite series.]
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s16}[3.]\\[3pt]
\textsc{Gauss} to \textsc{Bessel}. Braunschweig, 7 October 1805.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}I still owe you, my dear friend, my warmest thanks for kindly taking on that troublesome calculation. I would have thanked you \Xleaf{en}{orig}{627}{VI 72}\ArithmeticHead{72}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}\setcounter{footnote}{0}\nobreak{}much sooner had a change now taking place in my circumstances at home\begingroup[\GPmarkat{en-492}{\footnotemark}]\GaussNewcommand{\thefootnote}{[\arabic{footnote})}\begingroup\GPplainnote{en-492}\footnotetext{On 9 October 1805 \textsc{Gauss} married \textsc{Johanna Osthoff}.]}\endgroup\endgroup not involved me in so many distractions that I could not think of putting in order the various remarks I would have liked to send with my thanks. I still cannot do so; but so as not to keep silent for too long, I will just add a couple of remarks, leaving a fuller discussion, particularly of how I calculate the first two coefficients, for another time.

First let me thank you for kindly calling my attention to the erroneous logarithms. In $\log\frac{1}{528}$ I really did make a slip, and it would probably have cost me some needless work had your warning not luckily reached me before I began that calculation. With $\frac{121}{120}$ and $\frac{49}{48}$, though, the discrepancy probably comes only from my having taken the logarithms from larger tables (I cannot say for certain, because \textsc{Vega}'s \textit{Thesaurus} is still packed away just now); the discrepancy is of no consequence at all in any case. In much the same way, the difference at $30^0\,12'$, where on looking over my calculation again I find no error, would at once be smaller by one unit if twice the logarithm of the cosine had been derived from larger tables.

As for my own share of the work, I have now got so far that I have finished all the calculations for $\log B'',\,B'''$ etc. for the remaining values of $W$, and have already done the whole business of interpolating $\log B^0,\,B',\,B''$ and $B'''$. This work too is troublesome, to be sure, but I can make all the less use of anyone else's help with it, since there is little more to it than the writing. I use the formula
\[
\varphi(x)=\frac{9}{16}\{\varphi(x+\Delta)+\varphi(x-\Delta\}
-\frac{1}{16}\{\varphi(x+3\Delta)+\varphi(x-3\Delta)\},
\]
\noindent 
which I put in the following form, and which should be intelligible without further explanation: \par
\Needspace{8\baselineskip}\Xleaf{en}{orig}{628}{VI 73}\ArithmeticHead{73}{R}{APPENDIX.}
\begin{center}
\begin{tabular}{c@{\qquad}l}
sequence to be interpolated&\\
$*$&\\
$a$&\\
$*$&$b+c=A$\\
$b$&\\
$*$&$a+d=A\mp B$\\
$c$&\\
$*$&term between $b$ and $c=\dfrac{A\pm\frac{1}{8}B}{2}$\\
$d$&\\
$*$&\\
etc.&
\end{tabular}
\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}
The fourth differences are the only ones neglected, and here that is entirely permissible.

In the course of this interpolation any errors there may be must then show up of their own accord, if they amount to more than a couple of units. That is how I found that there must have been a slip in your calculation for $22^0\,12'$, and when I worked it through again myself for that angle, I found the logarithms from $B'''$ onward to be larger by 21 units. Perhaps when you have a moment you could look over your calculation for that angle. . . .
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s17}[4.]\\[3pt]
\textsc{Gauss} to \textsc{Encke}. Göttingen, 11 March 1851.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . The young \textsc{Dase} I mention in the other letter was here last fall, but he by no means lived up to my expectations. His ability to count quickly, lentils and such things, for instance, is a very remarkable talent, but I find nothing wonderful in any of his feats of calculation. His showpiece, multiplying two numbers of many digits \textls[120]{in his head}, is nothing wonderful at all, because in fact it \textls[120]{is not calculation in his head} at all. He simply has to have the two factors in front of him the whole time. Of course, when you hear that he multiplies a 100-digit number by another just as long \textls[120]{in his head} (in $8^{\mathrm h}\,45'$ in Munich, as he tells everyone), and you suppose that he has all the operations before him in his imagination alone, without having seen the factors for more than a couple of 
\Xleaf{en}{orig}{629}{VI 74}\ArithmeticHead{74}{L}{PHILIPP MAENNCHEN, GAUSS AS A NUMERICAL CALCULATOR.}
\setcounter{footnote}{0}\nobreak{}seconds, then it looks miraculous. But that is not how it is at all. Since he has the factors in front of him the whole time, for example
\[
\begin{array}{ccccccccc}
. & . & . & . & . & . & c & b & a\\
. & . & . & . & . & . & \gamma & \beta & \alpha,
\end{array}
\]
\noindent 
he calculates $a\alpha$, writes down the last digit and adds the first to $a\beta$ and $b\alpha$; again he writes down only the last digit of the sum and adds the first in turn to $a\gamma,\,b\beta,\,c\alpha$, etc.\begingroup[\GPmarkat{en-493}{\footnotemark}]\GaussNewcommand{\thefootnote}{[\arabic{footnote})}\begingroup\GPplainnote{en-493}\footnotetext{We can see here that \textsc{Gauss} also knew the so-called symmetric multiplication and was at home with it. He does not seem to have thought highly of the \textls[120]{practical} value of this method.]}\endgroup\endgroup. So you only have to keep a very few digits in mind for a very short time at each step, and any child who knows the multiplication table soon learns to do it just as well, if not as quickly. His skill in calculation is limited to the mechanical performance of the four operations of arithmetic. Given a problem (quite easy in itself) in which calculation repeatedly alternates with other kinds of reasoning, he is easily confused and may give quite wrong results.

This judgment, by the way, is just between us. I fear that the many clumsy flatterers who wrote in his album have only done him a disservice by putting a quite foolish idea of the importance of his skills into his head and fixing it there. . . .
\Needspace{7\baselineskip}\begin{center}\Xplace{en-VI-s18}[5.]\\[3pt]
\textsc{Gauss} to \textsc{Olbers}. 13 February 1821.\end{center}\nopagebreak[4]
\noindent\hspace*{\parindent}. . . But even afterward I confined myself to observing the comets and the transits of a few stars, taking advantage of a chance interruption in one of my lecture courses to take up again a theoretical work that I had begun as early as 1818, but often put aside again for long stretches because my time was broken up and my duties were so varied, some of them disagreeable, and did not always leave me the free and untroubled mind that \textls[120]{such} work requires. It is the new foundation for the so-called method of least squares, or rather a fairly extensive, more general investigation of which this is \Xleaf{en}{orig}{630}{VI 75}\ArithmeticHead{75}{R}{APPENDIX.}\nobreak{}only one part. The first half is now quite finished, and I mean to submit it to the Society of Sciences shortly; the second, which is also finished except for a few things that still need revising, can probably go to press with it before Easter. You will find some neat things in it. It saddens me to feel how little of what I might have accomplished under happier circumstances I can accomplish in my position, with \textls[120]{all} that is wrong with it, and that probably even the greater part of my earlier lucubrations will perish with me. — Forgive me, dearest \textsc{Olbers}, for expressing a feeling that has come back to me so vividly just now on receiving a letter written with youthful fire by an 18-year-old Florentine named \textsc{Libri}, who sent me a promising little memoir on higher arithmetic. . . .
\begin{center}\rule{.24\linewidth}{.35pt}\end{center}
\par\endgroup

\par\bigskip\Needspace{32\baselineskip}\begingroup\NoSourceHead\Xleaf{en}{orig}{631}{VI 76}

\begin{center}\bfseries Table of Contents.\end{center}
\small
\noindent\hfill Page.\par
\Xhist{en-VI-s1}{}{Introductory remarks}{3}
\Xhist{en-VI-s2}{I.}{The stage of empiricism}{4}
\Xhist{en-VI-s3}{II.}{\textsc{Gauss}'s method of division}{9}
\Xhist{en-VI-s4}{III.}{Practice of the method of division on continued fractions}{13}
\Xhist{en-VI-s5}{IV.}{Computations with logarithms}{20}
\Xhist{en-VI-s6}{V.}{Computation of reciprocal values}{24}
\Xhist{en-VI-s7}{VI.}{\textsc{Gauss}'s methods of finding the factors of large numbers}{27}
\Xhist{en-VI-s8}{VII.}{The table of the quadratic character of the prime numbers}{32}
\Xhist{en-VI-s9}{VIII.}{On cyclotechny}{36}
\Xhist{en-VI-s10}{IX.}{How \textsc{Gauss} individualized the numbers}{46}
\Xhist{en-VI-s11}{X.}{Chronological works}{49}
\Xhist{en-VI-s12}{XI.}{Concluding considerations}{63}
\Xhist{en-VI-s13}{}{Appendix}{70}
\Xhist{en-VI-s14}{1.}{\textsc{Bessel} to \textsc{Gauss}, 1805, Sept. 8}{70}
\Xhist{en-VI-s15}{2.}{\textsc{Bessel} to \textsc{Gauss}, 1808, Sept. 19}{71}
\Xhist{en-VI-s16}{3.}{\textsc{Gauss} to \textsc{Bessel}, 1805, Oct. 7}{71}
\Xhist{en-VI-s17}{4.}{\textsc{Gauss} to \textsc{Encke}, 1851, March 11}{73}
\Xhist{en-VI-s18}{5.}{\textsc{Gauss} to \textsc{Olbers}, 1821, Feb. 13}{74}
\par\smallskip \endgroup

\par\smallskip \begingroup\NoSourceHead\Needspace{3\baselineskip}\Xleaf{en}{orig}{633}{s633}
\par\noindent[\textit{Julius Springer's publisher's list omitted, scan leaf~633.}]\par
\par\endgroup

\par\medskip\Needspace{3\baselineskip}\NoSourceHead\noindent[\textit{The essay by Harald Geppert in the 1933 issue is omitted here.}]\par

\par\medskip\Needspace{3\baselineskip}
\NoSourceHead\par\noindent[\textit{The editors' closing remarks, signed by M.~Brendel and L.~Schlesinger in the 1933 issue, are omitted here.}]\par

\clearpage\NoSourceHead\begingroup\sloppy
\pdfbookmark[0]{About this translation}{en-translation-notice}\hypertarget{en-translation-notice}{}\zlabel{en-translation-notice}
\begin{center}\large About this translation\end{center}\nopagebreak[4]
\noindent This part gives an English translation of essays I, IV, V and VI of Carl Friedrich Gauss, \textit{Werke}, Volume X, Part 2 (Göttingen, 1922--1933), with the accompanying texts described at the front of the book. Its source is the original-language edition (\nolinkurl{original-language/volume-X2/edition-20261209} in the repository gauss-collected-works, as corrected on 24~December 2026).
\par\medskip\noindent \textbf{Translation.} OpenAI GPT-6.2 Sol at reasoning effort max translated the running text and the notes from the original on 24~December 2026. Claude Opus~5.6 (Anthropic) prepared the translation, read it beside the original and corrected it. Headings, contents, tables and the words inside displayed formulas come from the first translation, by Claude Opus~5.5 (Anthropic, 15~December 2026); OpenAI GPT-6.3 Astra corrected it and edited the volume. \hyperlink{deposit-about}{About this edition} tells how the two were made.
\par\medskip\noindent \textbf{Comparison with the print.} The words of the transcription were compared with the scan on 24~December 2026, the formulas only where something looked wrong. For the wording and notation of the source, consult the printed pages cited in the text.
\par\medskip\noindent \textbf{Rights.} Any rights we hold in the AI-produced translation, corrections and typesetting are dedicated to the public domain under CC0 1.0.
\par\medskip\noindent \textbf{Scope.} This deposit omits the essays of Ludwig Schlesinger, Alexander Ostrowski and Harald Geppert as issued in 1933, together with the editors' closing remarks and associated material listed in the opening chapter. The same omissions apply to both parts, including the shorter passages marked in essays IV and VI and the publisher’s lists.
\par\endgroup

\clearpage\NoSourceHead
\begin{center}\large The digital edition\end{center}
This edition contains Paul Bachmann's \textit{Über Gauss’ zahlentheoretische Arbeiten}, with M.\,A.~Stern's appendix and the remarks by Bachmann and L.~Schlesinger, Paul Stäckel's \textit{Gauss als Geometer}, with Schlesinger's concluding note, Oskar Bolza's \textit{Gauss und die Variationsrechnung} and Philipp Maennchen's \textit{Gauss als Zahlenrechner}, with extracts from letters in the appendix. The source is \textit{Carl Friedrich Gauss, Werke}, Volume X, Part 2, published by the Göttingen Society of Sciences. References in the source files are to scan leaves \SourceScope. Only an anchor represents leaf~333. The publishers' lists on leaves 83, 457 and 633 are omitted. On leaves 457 and 633 a note stands in their place. Shorter omissions are marked in Stäckel on pp.~12, 35, 48, 50 and 51 and in Maennchen on pp.~66--67. The essays by Ludwig Schlesinger, Alexander Ostrowski and Harald Geppert in their 1933 form and the editors' concluding remarks are omitted. The preliminary leaf, general title with portrait, wrappers for essays 2, 3 and 7, general contents and publishers' lists on leaves 329 and 701 are also omitted.

The title notes refer to the \textit{Materialien für eine wissenschaftliche Biographie von Gauss}. Bachmann's essay is a revised reprint from issue~I (1911), Stäckel's a reprint from issue~5 (1917). Maennchen reworked his article \textit{Die Wechselwirkung zwischen Zahlenrechnen und Zahlentheorie bei C. F. Gauss} from issue~VII (1918). F.~Klein and M.~Brendel compiled issue~I. F.~Klein, M.~Brendel and L.~Schlesinger compiled issues 5 and VII.

The text, formulas and diagrams were AI-transcribed and typeset in editable LaTeX from the \href{https://gdz.sub.uni-goettingen.de/id/PPN236019856}{Göttingen scan PPN236019856}, with reference also to the \href{https://lbezone.hkust.edu.hk/obj/4/o/b761099/v10,2/pg00009.jpg}{HKUST Library scan}. This edition uses modern type and new page breaks. The margin gives the essay and printed page. The number in the footer counts the PDF pages from the title page.

The transcription follows the historical spelling and formulas. The sign in the description of \(\varphi(m)\) on printed p.~9 of Bachmann's essay and in the two inequalities on p.~24 has two horizontal strokes above a less-than sign. This edition offers no mathematical or factual emendation of the historical text. The source edition records AI transcription of leaves 4 and 333 by Claude Opus~5.5 at xhigh effort (Message Batches API, 8~December 2026), followed by comparison with the Göttingen scan and typesetting by Claude Opus~5.5 at max effort (9~December 2026). Leaf~4 is omitted here. OpenAI GPT-6.3 Astra (max) translated this notice into English.

\clearpage
\endgroup
\clearpage
\clearpage
\begingroup\markboth{}{}\pagestyle{fancy}\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[L]{\small\hyperlink{x2-guide}{Contents}}\fancyfoot[C]{\thepage}\fancyfoot[R]{\small\hyperlink{deposit-about}{About the edition}}
\pdfbookmark[-1]{Misprints and slips of the print}{misprints-mark}\hypertarget{misprints}{}\zlabel{misprints}
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}\normalfont\normalsize
{\small\scshape Editorial appendix\par}\medskip
{\LARGE\bfseries Misprints and slips of the print\par}\medskip

The original text of this edition keeps what is printed. The English has what is meant where a word is misprinted and in a few plain cases of dates and numbers; its formulas, and most of its dates and numbers, are those of the print. This list says what stands in the print and, after the arrow, what is meant, with the reason where it is not plain at sight. The page number is that of the print and leads to the original; in the margin of the texts an \textbf{M} leads from a page to its entries here.\par\smallskip
The translator and the readers of the English marked these places. Each was looked up in the scan and worked out a second time, from the sentence, from the formulas around it or by a new calculation. This is the work of AI models: GPT-6.2 Sol (OpenAI) at reasoning effort max and Claude Opus~5.6 (Anthropic) at efforts high and max. No person has checked the list. Remarks on a few statements that need a condition or a further step stand in the file \texttt{remarks.tsv} beside this edition on GitHub.\par\bigskip
\rightskip=0pt plus 5em\emergencystretch=3em\tolerance=3000\hbadness=10000\relax
\providecommand{\GPmisrow}{}%
\renewcommand{\GPmisrow}[6]{\par\addvspace{4.5pt plus 1.5pt}\Needspace{2\baselineskip}\noindent\hangindent=4.1em\hangafter=1
  \makebox[4.1em][l]{\raisebox{.8\baselineskip}[0pt][0pt]{\if\relax\detokenize{#1}\relax\else\hypertarget{mis-#1}{}\fi}\hyperlink{orig-native-#2}{#3}}#4 {\color{black!60}$\longrightarrow$} #5%
  \if\relax\detokenize{#6}\relax\else\unskip\quad{\footnotesize\color{black!72}#6}\fi\par}
\GPmisrow{14}{14}{I 7}{vom 20. November und 24. Dezember 1797}{vom 22. November und 24. Dezember 1797}{the misprint is in the text, not in the footnote: the footnote and W. X 1, p.~19, both have 22 November}
\GPmisrow{18}{18}{I 11}{Novi Comment. Acad. Petropol. 5 (1754/56) 1760}{Novi Comment. Acad. Petropol. 5 (1754/55) 1760}{the volume is for 1754 and 1755, as it is cited in the other place}
\GPmisrow{31}{31}{I 24}{Verhältnis der Anzahl der Klassen in irgend einer Ordnung $O$ zur Anzahl der eigentlich primitiven Klassen}{Verhältnis der Anzahl der eigentlich primitiven Klassen zur Anzahl der Klassen in irgend einer Ordnung $O$}{if $r$ properly primitive classes reproduce a class of $O$, there are $r$ times as many properly primitive classes as classes of $O$; the next sentence gives $r$ as the ratio}
\GPmisrow{34}{34}{I 27}{$aa'a''<2\Delta$}{$aa'a''\leqq-2\Delta$}{with $\Delta$ as defined on p.~I 25, positive forms have $\Delta<0$; for $a=a'=a''=2$, $b=b'=b''=1$ one has $\Delta=-4$ and $aa'a''=8$, so equality occurs}
\GPmisrow{42}{42}{I 35}{indem man $e=e'\cdot f'$ setzt}{indem man $f=e'\cdot f'$ setzt}{the periods of $f$ terms are divided into $e'$ periods of $f'$ terms}
\GPmisrow{}{42}{I 35}{$\eta'_i=r^{g^i}+r^{g^{i+ee'}}+\ldots+r^{g^{i+(f'-1)ee'}}$}{$\eta'_i=r^{g^{ie}}+r^{g^{ie+ee'}}+\ldots+r^{g^{ie+(f'-1)ee'}}$}{$\eta_0$ contains only the powers $r^{g^{ke}}$; with $i=0,1,\ldots,e'-1$ the printed sums do not add up to $\eta_0$}
\GPmisrow{45}{45}{I 38}{$[r,R^i]\cdot[r,R^{-i}]=(-1)^i\cdot p$}{$[r,R^i]\cdot[r,R^{-i}]=(-1)^{if}\cdot p$}{$p-1=ef$; for $p=5$, $e=2$, $i=1$ the product is $+5$. The printed form is right only when $f$ is odd}
\GPmisrow{}{45}{I 38}{ob $T_1=[r,R]$ auch nicht Null sei}{ob $T_1=[r,R]^e$ auch nicht Null sei}{$T_i=[r,R^i]^e$ on the page before}
\GPmisrow{46}{46}{I 39}{$x^2+x+\frac12\bigl(1-(-1)^{\frac{p-1}{2}}p\bigr)=0$}{$x^2+x+\frac14\bigl(1-(-1)^{\frac{p-1}{2}}p\bigr)=0$}{for $p=5$ the two periods satisfy $x^2+x-1=0$}
\GPmisrow{48}{48}{I 41}{$\eta_i=r^\rho+r^{\rho^{e+i}}+\ldots$}{$\eta_i=r^{\rho^i}+r^{\rho^{e+i}}+\ldots$}{the exponents are $\rho^{ke+i}$ for $k=0,1,\ldots,f-1$}
\GPmisrow{}{48}{I 41}{Setzt man ferner $e=e'f'$}{Setzt man ferner $f=e'f'$}{$\eta_i$ has $f$ terms and is divided into $e'$ periods of $f'$ terms}
\GPmisrow{49}{49}{I 42}{$\ldots\eta_{e-1,i}'^{\,m}$}{$\ldots+\eta_{e'-1,i}'^{\,m}$}{$\eta_i$ has the $e'$ parts $\eta'_{0i},\ldots,\eta'_{e'-1,i}$}
\GPmisrow{53}{53}{I 46}{$(1-x^{m-+1})$}{$(1-x^{m-i+1})$}{the letter $i$ has dropped out}
\GPmisrow{}{53}{I 46}{$1+\sum_{i=1}^{\infty}x^{\frac{i(i-1)}{2}}$}{$1+\sum_{i=1}^{\infty}x^{\frac{i(i+1)}{2}}$}{the product begins $1+x+x^3+x^6+\ldots$; as printed the constant term would be 2}
\GPmisrow{}{53}{I 46}{$(r^q-r^{-q})(r^{2q}-r^{-2q})\ldots(r^{(n-2)q}-r^{-(n-2)q})$}{$(r^q-r^{-q})(r^{3q}-r^{-3q})\ldots(r^{(n-2)q}-r^{-(n-2)q})$}{only the odd multiples of $q$ occur; tested with numbers for $n=5,7,9$}
\GPmisrow{55}{55}{I 48}{Einmutlich führte ihn}{Vermutlich führte ihn}{there is no such word; the sentence states a conjecture}
\GPmisrow{59}{59}{I 52}{vorgelegt am 5. April 1828}{vorgelegt am 5. April 1825}{1828 is the year of printing; W. X 1 gives 5 April 1825 for the presentation}
\GPmisrow{61}{61}{I 54}{$(x^4+1)^{\frac{p-1}{4}}$}{$(x^4+1)^{\frac{p-1}{2}}$}{$\frac{r}{s}$ is the binomial coefficient of $\frac{p-1}{2}$ over $\frac{p-1}{4}$, the coefficient of $x^{p-1}$ in this power}
\GPmisrow{65}{65}{I 58}{und $a,A$ ungerade sind}{und $a\equiv A\equiv1$ (mod. 4) sind}{for $m=3$, $M=1+2i$ the symbols are $-i$ and $i$, although $bB=0$; with $a\equiv A\equiv1$ (mod. 4) the formula is right and agrees with the one for $\mu,\mu'$ on the same page}
\GPmisrow{69}{69}{I 62}{Ist $a+b\nu+c\nu^2$ eine solche}{Ist $a+br+cr^2$ eine solche}{the cube root was called $r=\sqrt[3]{n}$ in the sentence before}
\GPmisrow{334}{334}{IV 3}{die 1775 beginnenden Untersuchungen}{die 1795 beginnenden Untersuchungen}{Gauss was born in 1777}
\GPmisrow{335}{335}{IV 4}{während der Jahre 1799 bis 1815 geführte}{während der Jahre 1796 bis 1815 geführte}{as on p.~IV 17; the diary begins on 30 March 1796 (its last entry is of 9 July 1814)}
\GPmisrow{350}{350}{IV 19}{2. Aufl. 1777, S. 39}{2. Aufl. 1787, S. 39}{the text above has 1781 and 1787}
\GPmisrow{359}{359}{IV 28}{nach vor seinem Ende eine Durchfahrt}{noch vor seinem Ende eine Durchfahrt}{as in Gauss's letter on p.~IV 26}
\GPmisrow{}{359}{IV 28}{(siehe S. 45)}{(siehe S. 24)}{the area of the triangle is treated on p.~IV 24; the number was left over from the first printing}
\GPmisrow{361}{361}{IV 30}{in den Göttinger Nachrichten vom 20. April 1816}{in den Göttinger Gelehrten Anzeigen vom 20. April 1816}{as on p.~IV 29}
\GPmisrow{371}{371}{IV 40}{die S. 48 wiedergegebene Stelle}{die S. 27 wiedergegebene Stelle}{the letter of Wolfgang Bolyai is quoted on p.~IV 27; the number was left over from the first printing}
\GPmisrow{374}{374}{IV 43}{unter dem 28. Juli 1798}{unter dem 28. Juli 1797}{No. 72 of the diary stands among the entries of 1797}
\GPmisrow{375}{375}{IV 44}{Brief an Olbers vom 20. Oktober 1825}{Brief an Olbers vom 30. Oktober 1825}{W. VIII, p.~398, and p.~IV 75 have 30 October; the same misprint is on pp.~IV 98 and IV 99}
\GPmisrow{}{375}{IV 44}{pflegt man stillschweigend oder ausdrücklich voraussetzen}{pflegt man stillschweigend oder ausdrücklich vorauszusetzen}{}
\GPmisrow{378}{378}{IV 47}{Am 30. Oktober 1825 berichtet Gauss seinem Freunde Schumacher}{Am 21. November 1825 berichtet Gauss seinem Freunde Schumacher}{date of the letter in W. VIII, p.~400; that of 30 October went to Olbers}
\GPmisrow{384}{384}{IV 53}{Listing (1806—1882)}{Listing (1808—1882)}{born on 25 July 1808}
\GPmisrow{397}{397}{IV 66}{R. W. Hamilton}{W. R. Hamilton}{William Rowan Hamilton}
\GPmisrow{398b}{398b}{IV 67}{bis Ostern 1740}{bis Ostern 1840}{the course began in December 1839}
\GPmisrow{409a}{409a}{IV 78}{W. VIII, S. 854—356}{W. VIII, S. 354—356}{}
\GPmisrow{411}{411}{IV 80}{Liouvilles Journal, 2. série, t. 8, 1843}{Liouvilles Journal, 1. série, t. 8, 1843}{the second series began only in 1856}
\GPmisrow{421}{421}{IV 90}{am 11. Dezember 1825 seine Ausarbeitung}{am 11. Dezember 1822 seine Ausarbeitung}{the question was asked on 25 November 1822 and the prize reported on 23 July 1823; p.~IV 95 has December 1822}
\GPmisrow{430}{430}{IV 99}{Paris, an VIII}{Paris, an VII}{Delambre's book is of the year VII (1799); the text itself has 1798}
\GPmisrow{431}{431}{IV 100}{die spätere, zwischen 1816 und 1825 entstandene}{die spätere, zwischen 1816 und 1822 entstandene}{this derivation is already in the note of December 1822; p.~IV 95 has “zwischen 1816 und 1822”}
\GPmisrow{435}{435}{IV 104}{Meusnier, Sur la courbure des surfaces, t. 10, Paris 1785, S. 509}{Meusnier, Sur la courbure des surfaces, t. 10, Paris 1785, S. 477}{the paper fills pp.~477 to 510}
\GPmisrow{}{435}{IV 104}{Mécanique analytique, 2. éd., t. I, Paris 1812}{Mécanique analytique, 2. éd., t. I, Paris 1811}{the text above has Lagrange (1811)}
\GPmisrow{}{435}{IV 104}{et au même temps extensible}{et en même temps extensible}{}
\GPmisrow{}{435}{IV 104}{Paris 1820 (verfasst 1815)}{Paris 1821 (verfasst 1815)}{year on the title page of Sophie Germain's book}
\GPmisrow{436}{436}{IV 105}{$d\mu=dt+i\,du$}{$d\mu=dt-i\,du$}{the product with $d\lambda=dt+i\,du$ must be $dt^2+du^2$}
\GPmisrow{437a}{437a}{IV 106}{wenn er nicht Ende 1826 die Arbeit an dem Entwurf abgebrochen hätte}{wenn er nicht Ende 1825 die Arbeit an dem Entwurf abgebrochen hätte}{pp. IV 96 and IV 101 have the end of 1825}
\GPmisrow{439}{439}{IV 108}{Mémoires sur la théorie générale des surfaces}{Mémoire sur la théorie générale des surfaces}{title of Bonnet's paper}
\GPmisrow{440}{440}{IV 109}{ebenda, Bd. 19, 1839, S. 378}{ebenda, Bd. 19, 1839, S. 370}{the paper begins on p.~370, as cited on p.~IV 117}
\GPmisrow{443}{443}{IV 112}{Vielfachen von $2\pi$}{Vielfachen von $4\pi$}{the whole sphere, covered once or several times, has the area $4\pi$}
\GPmisrow{}{443}{IV 112}{Correspondance sur l'école polytechnique, t. 2, 1815, S. 162}{Correspondance sur l'école polytechnique, t. 3, 1815, S. 162}{volume 2 ends before 1814; the paper of Rodrigues is in volume 3 (1814 to 1816)}
\GPmisrow{}{443}{IV 112}{die Anregung hinzunimmt, dass Gauss}{die Anregung hinzunimmt, die Gauss}{relative pronoun, object of “erfahren hat”}
\GPmisrow{444}{444}{IV 113}{von Lagrange (1765) begründeten}{von Lagrange (1762) begründeten}{Lagrange's paper is in the Miscellanea Taurinensia for 1760/61, printed in 1762}
\GPmisrow{448}{448}{IV 117}{Crelles Journal, Bd. 19, 1893, S. 370}{Crelles Journal, Bd. 19, 1839, S. 370}{as on p.~IV 109}
\GPmisrow{450b}{450b}{IV 119}{ist schon 1829 von Francis Baily}{ist schon 1828 von Francis Baily}{the reference that follows has London 1828}
\GPmisrow{463}{463}{V 6}{una mar senza fine}{un mar senza fine}{“mare” is masculine}
\GPmisrow{471}{471}{V 14}{dasselbe Resultat, dass sich auch}{dasselbe Resultat, das sich auch}{relative pronoun}
\GPmisrow{472}{472}{V 15}{Die Variation von $\delta s$}{Die Variation $\delta s$}{$\delta s$ is itself the variation of $s$}
\GPmisrow{475}{475}{V 18}{die Variationen von $\delta p$, $\delta q$}{die Variationen $\delta p$, $\delta q$}{$\delta p$, $\delta q$ are themselves the variations of $p$, $q$}
\GPmisrow{487}{487}{V 30}{$A(x_0,y)Y^0dP^0$}{$A(x^0,y)Y^0dP^0$}{the abscissas of the points of intersection are called $x^0,x',x'',\ldots$ just before}
\GPmisrow{492}{492}{V 35}{das Element des Doppelintegrals in dem Ausdruck für $W$}{das Element des Doppelintegrals in dem Ausdruck für $\delta W$}{the element given is that of formula (47) for $\delta W$}
\GPmisrow{506}{506}{V 49}{$\frac{\partial L_2}{\partial v}l_2$ in the formula for $\frac{N}{R}$}{$\frac{\partial L_1}{\partial v}l_2$}{only so does (67) follow from this formula and the analogous one for $R'$}
\GPmisrow{}{506}{V 49}{$L_1\frac{\partial l_1}{\partial\varepsilon}$ in the formula for $\frac{N}{R}$}{$L_1\frac{\partial l_1}{\partial u}$}{(67) contains the derivative of $l_1$ with respect to $u$}
\GPmisrow{509}{509}{V 52}{in Parameterdarstellung annimmt (Art. 19)}{in Parameterdarstellung annimmt (Art. 18)}{the derivation is in art.~18, as in the list at the top of the page; art.~19 itself refers to art.~18 for it}
\GPmisrow{511}{511}{V 54}{die Gauss in Art. 19 gibt}{die Gauss in Art. 18 gibt}{equations (5) and (6) stand in art.~18}
\GPmisrow{526}{526}{V 69}{$Z(\tau(a),a)\equiv\tilde z(a)$}{$z=Z(\tau(a),a)\equiv\tilde z(a)$}{as for $x$ and $y$}
\GPmisrow{}{526}{V 69}{$z'=G(u,v,z,u'.v')$}{$z'=G(u,v,z,u',v')$}{$u'$ and $v'$ are two arguments, not a product}
\GPmisrow{527}{527}{V 70}{$L_i=C_{ii}dp_i+C_{i,i+1}dp_{i+1}+\cdots+C_{in}dp_n$}{$L_i\,dt=C_{ii}dp_i+C_{i,i+1}dp_{i+1}+\cdots+C_{in}dp_n$}{the squares enter as $L_i^2dt^2$ in the formula before}
\GPmisrow{529}{529}{V 72}{Bulletin of the American Mathematical Society, Bd. 9 (1905), S. 547}{Bulletin of the American Mathematical Society, Bd. 11 (1905), S. 547}{Bromwich's note is in vol. 11, July 1905, p.~547}
\GPmisrow{534}{534}{V 77}{eine positive untere Grenze}{eine endliche untere Grenze}{$\Omega=\int(V-2U)m\,ds$ is negative when $U$ is positive and large enough; the proof needs only that it stays above a fixed bound}
\GPmisrow{539}{539}{V 82}{Grundzügen einer allgemeinen Theorie der linearen Differentialgleichungen}{Grundzügen einer allgemeinen Theorie der linearen Integralgleichungen}{title of Hilbert's papers}
\GPmisrow{542}{542}{V 85}{hat dann schliesslich W. Thomson in die einfache Form setzt}{hat dann schliesslich W. Thomson in die einfache Form gesetzt}{}
\GPmisrow{548}{548}{V 91}{$\varphi=43^0\,59'\,2''$}{$\varphi=43^0\,59'\,4''$}{the root of equation (8) is $43^0\,59'\,4{,}2''$; the value 1,02204 is not affected}
\GPmisrow{560}{560}{VI 5}{[8] $\frac18+\frac1{36}+\frac1{100}+\frac1{196}+\ldots$}{[8] $\frac14+\frac1{36}+\frac1{100}+\frac1{196}+\ldots$}{the first term is $\frac{1}{2^2}$; only so is the sum $\frac{1}{32}\pi^2$}
\GPmisrow{563}{563}{VI 8}{$\frac{1}{81}-\frac{1}{2\cdot81^2}+\frac{1}{3\cdot81^3}-\ldots$}{$\frac{1}{80}-\frac{1}{2\cdot80^2}+\frac{1}{3\cdot80^3}-\ldots$}{it is the logarithm of $\frac{81}{80}=1+\frac{1}{80}$}
\GPmisrow{}{563}{VI 8}{$\frac{1}{129830008}-\frac{1}{2\cdot1298308^2}$}{$\frac{1}{12983008}-\frac{1}{2\cdot12983008^2}$}{the factor is $\frac{12983008}{12983009}$; one zero too many in the first denominator, one missing in the second}
\GPmisrow{573}{573}{VI 18}{2 515532 981230 131646 377847 3432}{2 515532 981230 131646 377846 2906}{the line above divided by 19}
\GPmisrow{}{573}{VI 18}{132396 472696 322718 440939 3338}{132396 472696 322718 230412 9627}{the line above divided by 19; the last figures of the next four lines are wrong with it, the final result is right}
\GPmisrow{575}{575}{VI 20}{$\frac{4}{2692}$}{$\frac{4}{2691}$}{$9\cdot13\cdot23=2691$}
\GPmisrow{}{575}{VI 20}{$-\frac1a=\frac1{1000000}\left(\frac29+\frac9{13}+\frac2{23}-1\right)$, twice}{$\frac1a=\frac1{1000000}\left(\frac29+\frac9{13}+\frac2{23}-1\right)$}{the bracket is $+\frac{4}{2691}$, and $a=672750000$; the correction to be added to the logarithm is $-\frac1a$, so it is negative}
\GPmisrow{579}{579}{VI 24}{74999705685}{74999705605}{$\sqrt[4]{2}=1{,}18920711500272106671\,7499970560476\ldots$}
\GPmisrow{}{579}{VI 24}{ein 6stelliges Stück derselben}{ein 9stelliges Stück derselben}{the piece taken is 118920711; 435607 is a factor of it}
\GPmisrow{581}{581}{VI 26}{[× 0,99 wie oben], then [× 0,9999 wie oben]}{[× 0,9999 wie oben], then [× 0,99 wie oben]}{the two remarks are interchanged: $0{,}9999708804\cdot0{,}9999=0{,}9998708833$, and this times 0,99 is 0,9898721745}
\GPmisrow{584}{584}{VI 29}{$\frac{1209+\alpha}{15}=11,12,13,14$}{$\frac{1209+\alpha}{115}=11,12,13,14$}{$1209+56=1265=11\cdot115$}
\GPmisrow{585}{585}{VI 30}{$11\cdot69^2+35\cdot73^3$}{$11\cdot69^2+35\cdot73^2$}{both sums are $238886=2\cdot119443$; the factor $[\frac12]$ belongs to the whole of each}
\GPmisrow{586}{586}{VI 31}{von der Form $4k+z$}{von der Form $4kr+z$}{the proof needs a modulus $\equiv z$ (mod. $r$); 3 is a residue of 11, but not of $19=4\cdot2+11$}
\GPmisrow{588}{588}{VI 33}{16320mal}{15960mal}{there are 168 primes from 2 to 997 and 95 from 3 to 503, and $168\cdot95=15960$}
\GPmisrow{589}{589}{VI 34}{die Primzahlen von 7 bis 553}{die Primzahlen von 7 bis 503}{$553=7\cdot79$ is no prime; the table goes to 503}
\GPmisrow{592}{592}{VI 37}{47: $5\cdot3\cdot17$}{47: $5\cdot13\cdot17$}{$47^2+1=2210=2\cdot5\cdot13\cdot17$}
\GPmisrow{593}{593}{VI 38}{$a$ (nicht durch 5 teilbar) und $a+5$}{$a$ (von der Form $5n\pm2$) und $a+5$}{5 must divide $a^2+1$; for $a=1$ one gets $\frac75$}
\GPmisrow{596}{596}{VI 41}{die Zahl $\frac{ab+n}{t}+r'$}{die Zahl $\frac{ab+n}{t}$}{$(ab+n)^2+r^2=t^2\left[\left(\frac{ab+n}{t}\right)^2+r'^2\right]$; so also in the example, $229222:2=114611$}
\GPmisrow{}{596}{VI 41}{$\frac{(4n^3+7)n}{3}$}{$\frac{(4n^2+7)n}{3}$}{for $n=3$ the value is 43}
\GPmisrow{}{596}{VI 41}{$(2n)-(3n)-(6n)=(36n^3+7n)$ and the two formulas below it}{$-(2n)+(3n)+(6n)=(36n^3+7n)$, and the signs on the left changed in the same way in the other two}{with $(x)=\operatorname{arccot}x$ the left sides are negative; the factors found with the formulas are not affected}
\GPmisrow{}{596}{VI 41}{$161832=5^2\cdot13^2\cdot29\cdot37\cdot53\cdot109$}{$161832^2+1=5^2\cdot13^2\cdot29\cdot37\cdot53\cdot109$}{the factors are those belonging to $a=161832$ in the table of $a^2+1$}
\GPmisrow{599}{599}{VI 44}{$46^2+9^2=13^2$}{$46^2+9^2=13^3$}{$2116+81=2197$}
\GPmisrow{}{599}{VI 44}{den absoluten Betrag einer jeden komplexen ganzen Zahl}{die Norm einer jeden komplexen ganzen Zahl}{$a^2+n^2$ is the square of the absolute value}
\GPmisrow{601}{601}{VI 46}{$(\alpha_3^2+\beta_3^3)$}{$(\alpha_3^2+\beta_3^2)$}{}
\GPmisrow{609}{609}{VI 54}{Hierbei ist $e$ nur von den Werten von $b$ und $c$ abhängig}{Hierbei ist $\nu$ nur von den Werten von $b$ und $c$ abhängig}{$e\equiv\nu+6+6d$ depends on $d$}
\GPmisrow{612}{612}{VI 57}{erfahren alle 4 bezw. 3 Jahre eine Veränderung}{erfahren alle 4 bezw. 3 Jahrhunderte eine Veränderung}{$k$ counts the centuries; so also in the next sentence, “alle 4 Jahre” and “alle 3 Jahre” (p. VI 58)}
\GPmisrow{614}{614}{VI 59}{bei dem $\nu$ von Null verschieden ist}{bei dem sich $M$ ändert}{in the table on p.~VI 57 $\nu$ is never zero; what matters is whether $M$ changes with the century}
\GPmisrow{615}{615}{VI 60}{$d=18$ ... den Wert 19 ... auf 18 herabgedrückt}{$d=28$ ... den Wert 29 ... auf 28 herabgedrückt}{18 and 19 are the dates in April; $d+21=49$ (18 April) gives $d=28$, as in the next paragraph}
\GPmisrow{617}{617}{VI 62}{13 bis 1; 2 bis 9}{14 bis 2; 3 bis 10}{groups of 8 consecutive years in the cycle of 19, after 6 to 13}
\GPmisrow{}{617}{VI 62}{in diesen $A$ Jahren}{in diesen $A-1$ Jahren}{from the beginning of year 1 to the beginning of year $A$ there are $A-1$ years}
\clearpage\endgroup

\begingroup\markboth{}{}\pagestyle{fancy}\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[L]{\small\hyperlink{x2-guide}{Contents}}\fancyfoot[C]{\thepage}\fancyfoot[R]{\small\hyperlink{deposit-about}{About the edition}}
\pdfbookmark[-1]{Terminology and notation}{reading-key}\hypertarget{x2-terms}{}\zlabel{x2-terms}
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}\normalfont\normalsize\raggedright
{\small\scshape Editorial appendix\par}\medskip
{\LARGE\bfseries Terminology and notation\par}\medskip

In the arithmetic-geometric mean the arithmetic and geometric means are formed from the same pair at each step. The two sequences converge to a common limit for positive real starting values.\par\medskip
Each headword is followed by the English translation. Numbers link to sources. Italic links return to the terms.\par\smallskip
\smallskip\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-term-1}{}}\textbf{biquadratische Reste}\enspace{\footnotesize [\hyperlink{gl-ref-1}{1},~\hyperlink{gl-ref-2}{2}]}\par biquadratic residues\par
\smallskip\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-term-2}{}}\textbf{arithmetisch-geometrisches Mittel}\enspace{\footnotesize [\hyperlink{gl-ref-3}{3},~\hyperlink{gl-ref-4}{4}]}\par arithmetic-geometric mean\par
\smallskip\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-term-3}{}}\textbf{elliptische Funktion}\enspace{\footnotesize [\hyperlink{gl-ref-5}{5},~\hyperlink{gl-ref-6}{6}]}\par elliptic function\par
\smallskip\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-term-4}{}}\textbf{geodätische Linie}\enspace{\footnotesize [\hyperlink{gl-ref-7}{7},~\hyperlink{gl-ref-8}{8}]}\par geodesic line\par
\medskip{\small The collection glossary lists \emph{medium arithmetico-geometricum}, \emph{elliptische Function} and \emph{linea geodetica}. Here the German text has \emph{arithmetisch-geometrische Mittel} (\hyperlink{usage-392}{PDF p.~\zref[abspage]{usage-392}}), \emph{elliptischen Funktion} (\hyperlink{usage-391b}{p.~\zref[abspage]{usage-391b}}) and \emph{geodätische Linie} (\hyperlink{usage-446}{p.~\zref[abspage]{usage-446}}).\par}
\medskip{\small\bfseries\leavevmode\Xplace{bachmann-terms}Prime functions\par}\smallskip
{\footnotesize Bachmann counts \hyperlink{orig-bachmann-term}{\emph{Primfunktionen}} (\hyperlink{en-bachmann-term}{\emph{prime functions}}) on p.~43 of essay~I. As in Volume~II, \emph{Analysis Residuorum}, arts.~340--343, these are irreducible polynomials modulo a prime. Compare \emph{functio prima} in the diary, Volume~X.1, nos.~75--76. On p.~42 the words \emph{relative Primfunktionen} mean relatively prime polynomials. The identity involving \(A,B,C,D\) says that \(A\) and \(B\) have no common nonconstant factor. See \href{https://dummit.cos.northeastern.edu/teaching_sp20_3527/3527_lecture_25_finite_fields.pdf\#page=34}{E.~Dummit, \emph{Finite Fields}, slide~34}.\par}
\medskip{\small\bfseries Historical references\par}\smallskip
{\small The essays use \emph{W.} for the \emph{Werke} of Gauss, \emph{Bd.} for \emph{Band} (volume) and \emph{S.} for \emph{Seite} (page). In Bachmann, \emph{D.~A.} denotes the \emph{Disquisitiones arithmeticae}, \emph{A.~R.} the \emph{Analysis Residuorum} and \emph{T.} the mathematical diary. See \hyperlink{orig-native-10}{essay~I, p.~3} and its \hyperlink{en-native-10}{English translation}.\par}
\medskip{\small\bfseries Reading the notation\par}\smallskip
\begingroup\small
For odd \(f\) from \(1\) to \(n-2\), Stern groups the numbers \(af/n\) by the residue of their integer part modulo~\(4\). The labels \(f^0,f^{\prime},f^{\prime\prime},f^{\prime\prime\prime}\) correspond to residues \(0,1,2,3\) in order. The capital letters \(F^0,F^{\prime},F^{\prime\prime},F^{\prime\prime\prime}\) give the sizes of these groups.\par\smallskip
{\footnotesize Source. \hyperlink{orig-native-78}{M.~A.~Stern, essay~I, p.~71} in the original text.\par}
\endgroup
\medskip{\small\bfseries Further reading\par}\smallskip\footnotesize
\hangindent=1.7em\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-ref-1}{}}\makebox[1.7em][l]{[1]}\href{https://encyclopediaofmath.org/index.php?title=Power_residue}{Encyclopedia of Mathematics, Power residue}\hfill \hyperlink{gl-term-1}{\textit{residues}}\par\smallskip
\hangindent=1.7em\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-ref-2}{}}\makebox[1.7em][l]{[2]}\href{https://books.google.com/books/about/Carl_Friedrich_Gauss_Untersuchungen_\%C3\%BCbe.html?id=0nezp0bp3UcC}{C. F. Gauss, Untersuchungen über höhere Arithmetik, trans. H. Maser}\hfill \hyperlink{gl-term-1}{\textit{residues}}\par\smallskip
\hangindent=1.7em\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-ref-3}{}}\makebox[1.7em][l]{[3]}\href{https://dlmf.nist.gov/19.8}{NIST, DLMF §19.8}\hfill \hyperlink{gl-term-2}{\textit{mean}}\par\smallskip
\hangindent=1.7em\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-ref-4}{}}\makebox[1.7em][l]{[4]}\href{https://www.spektrum.de/lexikon/mathematik/arithmetisch-geometrisches-mittel/773}{Spektrum, Arithmetisch-geometrisches Mittel}\hfill \hyperlink{gl-term-2}{\textit{mean}}\par\smallskip
\hangindent=1.7em\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-ref-5}{}}\makebox[1.7em][l]{[5]}\href{https://dlmf.nist.gov/22.20}{NIST, DLMF §22.20}\hfill \hyperlink{gl-term-3}{\textit{elliptic function}}\par\smallskip
\hangindent=1.7em\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-ref-6}{}}\makebox[1.7em][l]{[6]}\href{https://www.spektrum.de/lexikon/mathematik/elliptische-funktion/4485}{Spektrum, Elliptische Funktion}\hfill \hyperlink{gl-term-3}{\textit{elliptic function}}\par\smallskip
\hangindent=1.7em\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-ref-7}{}}\makebox[1.7em][l]{[7]}\href{https://geographiclib.sourceforge.io/2009-03/geodesic.html}{Karney, Geodesics on the Ellipsoid}\hfill \hyperlink{gl-term-4}{\textit{geodesic}}\par\smallskip
\hangindent=1.7em\noindent\raisebox{.72\baselineskip}[0pt][0pt]{\hypertarget{gl-ref-8}{}}\makebox[1.7em][l]{[8]}\href{https://www.spektrum.de/lexikon/geowissenschaften/geodaetische-hauptaufgaben/5590}{Spektrum, Geodätische Hauptaufgaben}\hfill \hyperlink{gl-term-4}{\textit{geodesic}}\par\smallskip
\vfill\smallskip\footnotesize AI-produced editorial glossary, corrections and typesetting by Codex (OpenAI GPT-6.3 Astra, reasoning effort max).\par
\clearpage\endgroup
\end{document}